\documentclass[11pt,oneside,openany]{book}
\usepackage[paperwidth=7in,paperheight=10in,margin=.75in,headheight=20pt]{geometry}
\usepackage[X2,LGR,T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{textcomp}
\usepackage[latin,french,ngerman,english]{babel}
\usepackage{textalpha}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{graphicx}
\usepackage{microtype}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{longtable}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor={blue!50!black},urlcolor={blue!50!black},bookmarksnumbered=false,bookmarksopen=true,bookmarksopenlevel=-1,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage[user,abspage]{zref}
\newcommand{\DepositEntry}[3]{\par\noindent\ifnum#1<0 \medskip\textbf{\hyperlink{#3}{#2}}\else\hspace*{1.6em}\hyperlink{#3}{#2}\fi\dotfill\zref[abspage]{#3}\par}
\hypersetup{pdftitle={Carl Friedrich Gauss, Collected Works (Werke), Volume IV (1873): Probability and Geometry, original Latin and German text with English and modern German translations},pdfauthor={Carl Friedrich Gauss}}
\newcommand{\EdPrefix}{}
\makeatletter\NewCommandCopy\Gauss@pdfbookmark*{\pdfbookmark}[3][0]{\begingroup\def\ {-}\def~{-}\let\protect\@empty\edef\x{\endgroup\noexpand\Gauss@pdfbookmark[#1]{\unexpanded{#2}}{#3}}\x}\makeatother
\makeatletter\newcommand{\GaussNewcommand}{\@ifstar{\Gauss@nc{*}}{\Gauss@nc{}}}\def\Gauss@nc#1#2{\let#2\@undefined\newcommand#1{#2}}\makeatother

\makeatletter\@ifpackageloaded{graphicx}{}{\usepackage{graphicx}}\@ifpackageloaded{microtype}{}{\usepackage{microtype}}\@ifpackageloaded{adjustbox}{}{\usepackage{adjustbox}}\makeatother
\providecommand{\addfontfeatures}[1]{\lsstyle}\providecommand{\addfontfeature}[1]{\lsstyle}
\DeclareFontFamily{U}{wasy}{}
\DeclareFontShape{U}{wasy}{m}{n}{<-5.5> wasy5 <5.5-6.5> wasy6 <6.5-7.5> wasy7 <7.5-8.5> wasy8 <8.5-9.5> wasy9 <9.5-> wasy10}{}
\DeclareFontShape{U}{wasy}{b}{n}{<-> ssub * wasy/m/n}{}
\DeclareFontShape{U}{wasy}{bx}{n}{<-> ssub * wasy/m/n}{}

\input{glyphtounicode}
\pdfglyphtounicode{tfm:wasy5/ascnode}{260A}
\pdfglyphtounicode{tfm:wasy5/descnode}{260B}
\pdfglyphtounicode{tfm:wasy5/opposition}{260D}
\pdfglyphtounicode{tfm:wasy5/jupiter}{2643}
\pdfglyphtounicode{tfm:wasy5/earth}{2641}
\pdfglyphtounicode{tfm:wasy5/mercury}{263F}
\pdfglyphtounicode{tfm:wasy5/taurus}{2649}
\pdfglyphtounicode{tfm:wasy5/virgo}{264D}
\pdfglyphtounicode{tfm:wasy5/aquarius}{2652}
\pdfglyphtounicode{tfm:wasy5/rightmoon}{263D}
\pdfglyphtounicode{tfm:wasy6/ascnode}{260A}
\pdfglyphtounicode{tfm:wasy6/descnode}{260B}
\pdfglyphtounicode{tfm:wasy6/opposition}{260D}
\pdfglyphtounicode{tfm:wasy6/jupiter}{2643}
\pdfglyphtounicode{tfm:wasy6/earth}{2641}
\pdfglyphtounicode{tfm:wasy6/mercury}{263F}
\pdfglyphtounicode{tfm:wasy6/taurus}{2649}
\pdfglyphtounicode{tfm:wasy6/virgo}{264D}
\pdfglyphtounicode{tfm:wasy6/aquarius}{2652}
\pdfglyphtounicode{tfm:wasy6/rightmoon}{263D}
\pdfglyphtounicode{tfm:wasy7/ascnode}{260A}
\pdfglyphtounicode{tfm:wasy7/descnode}{260B}
\pdfglyphtounicode{tfm:wasy7/opposition}{260D}
\pdfglyphtounicode{tfm:wasy7/jupiter}{2643}
\pdfglyphtounicode{tfm:wasy7/earth}{2641}
\pdfglyphtounicode{tfm:wasy7/mercury}{263F}
\pdfglyphtounicode{tfm:wasy7/taurus}{2649}
\pdfglyphtounicode{tfm:wasy7/virgo}{264D}
\pdfglyphtounicode{tfm:wasy7/aquarius}{2652}
\pdfglyphtounicode{tfm:wasy7/rightmoon}{263D}
\pdfglyphtounicode{tfm:wasy8/ascnode}{260A}
\pdfglyphtounicode{tfm:wasy8/descnode}{260B}
\pdfglyphtounicode{tfm:wasy8/opposition}{260D}
\pdfglyphtounicode{tfm:wasy8/jupiter}{2643}
\pdfglyphtounicode{tfm:wasy8/earth}{2641}
\pdfglyphtounicode{tfm:wasy8/mercury}{263F}
\pdfglyphtounicode{tfm:wasy8/taurus}{2649}
\pdfglyphtounicode{tfm:wasy8/virgo}{264D}
\pdfglyphtounicode{tfm:wasy8/aquarius}{2652}
\pdfglyphtounicode{tfm:wasy8/rightmoon}{263D}
\pdfglyphtounicode{tfm:wasy9/ascnode}{260A}
\pdfglyphtounicode{tfm:wasy9/descnode}{260B}
\pdfglyphtounicode{tfm:wasy9/opposition}{260D}
\pdfglyphtounicode{tfm:wasy9/jupiter}{2643}
\pdfglyphtounicode{tfm:wasy9/earth}{2641}
\pdfglyphtounicode{tfm:wasy9/mercury}{263F}
\pdfglyphtounicode{tfm:wasy9/taurus}{2649}
\pdfglyphtounicode{tfm:wasy9/virgo}{264D}
\pdfglyphtounicode{tfm:wasy9/aquarius}{2652}
\pdfglyphtounicode{tfm:wasy9/rightmoon}{263D}
\pdfglyphtounicode{tfm:wasy10/ascnode}{260A}
\pdfglyphtounicode{tfm:wasy10/descnode}{260B}
\pdfglyphtounicode{tfm:wasy10/opposition}{260D}
\pdfglyphtounicode{tfm:wasy10/jupiter}{2643}
\pdfglyphtounicode{tfm:wasy10/earth}{2641}
\pdfglyphtounicode{tfm:wasy10/mercury}{263F}
\pdfglyphtounicode{tfm:wasy10/taurus}{2649}
\pdfglyphtounicode{tfm:wasy10/virgo}{264D}
\pdfglyphtounicode{tfm:wasy10/aquarius}{2652}
\pdfglyphtounicode{tfm:wasy10/rightmoon}{263D}
\pdfglyphtounicode{tfm:wasyb10/ascnode}{260A}
\pdfglyphtounicode{tfm:wasyb10/descnode}{260B}
\pdfglyphtounicode{tfm:wasyb10/opposition}{260D}
\pdfglyphtounicode{tfm:wasyb10/jupiter}{2643}
\pdfglyphtounicode{tfm:wasyb10/earth}{2641}
\pdfglyphtounicode{tfm:wasyb10/mercury}{263F}
\pdfglyphtounicode{tfm:wasyb10/taurus}{2649}
\pdfglyphtounicode{tfm:wasyb10/virgo}{264D}
\pdfglyphtounicode{tfm:wasyb10/aquarius}{2652}
\pdfglyphtounicode{tfm:wasyb10/rightmoon}{263D}
\newcommand{\GaussGlyph}[2]{\leavevmode\pdfliteral page{/Span<</ActualText<FEFF#1>>>BDC}%
\ifnum\pdfstrcmp{#1}{03D0}=0 \raisebox{-0.0100em}{\includegraphics[height=0.7260em]{#2}}%
\else\raisebox{-0.1255em}{\includegraphics[height=0.8569em]{#2}}\fi\pdfliteral page{EMC}}
\begin{document}
\frontmatter
\pdfbookmark[-1]{About this deposit}{deposit-about}
\begin{titlepage}
\centering
\vspace*{2.2cm}
{\Large Carl Friedrich Gauss\par}
\vspace{1.2em}
{\Huge Collected Works\par}
\vspace{0.4em}
{\large (Werke)\par}
\vspace{1.4em}
{\LARGE Volume IV\par}
\vspace{0.6em}
{\large G\"ottingen, 1873\par}
\vspace{2em}
{\large Probability and geometry: the theory of observations,\\ the widows' fund, conformal mapping, curved surfaces,\\ higher geodesy, the geometrical papers and the survey records\par}
\vspace{2.5em}
{\large \hyperlink{part-orig}{Part I. Original text (Latin and German)}\par\medskip \hyperlink{part-en}{Part II. English translation}\par\medskip \hyperlink{part-de}{Part III. Modern German translation}\par\medskip \hyperlink{part-notes}{Part IV. Editorial notes on the sources}\par}
\vfill
{\small \textbf{AI-transcribed original; AI-translated English and modern German, under the coordination of Floris Alderliefste.}\par\medskip
Original transcription and editable figures: GPT-6 Astra (6.0), OpenAI Codex, reasoning effort max. Translations: GPT-6.1 Sol, OpenAI Codex, reasoning effort max. Second-pass checks and corrections: GPT-6 Astra (OpenAI), ChatGPT Pro mode. This one-document form: Claude Opus 5.5 (Anthropic), effort max; assembled from the corrected sources by Claude Fable 5.2 (Anthropic), effort max.\par\medskip
Gauss's text and Schering's editorial matter are in the public domain. Where any rights exist in the AI-produced transcription, translations, corrections and typesetting, they are dedicated to the public domain under CC0~1.0.\par}
\end{titlepage}

\chapter*{Contents}
\markboth{Contents}{Contents}
\noindent\emph{Page numbers here count the pages of this PDF; each part keeps its own page numbers inside.}\par\medskip
\DepositEntry{0}{About this deposit}{deposit-about}
\DepositEntry{-1}{Part I. Original text}{part-orig}
\DepositEntry{0}{Theoria combinationis observationum. Pars prior}{orig-theoria-prior}
\DepositEntry{0}{Theoria combinationis observationum. Pars posterior}{orig-theoria-posterior}
\DepositEntry{0}{Supplementum theoriae combinationis observationum}{orig-supplementum}
\DepositEntry{0}{Anzeigen}{orig-anzeigen}
\DepositEntry{0}{Bestimmung der Genauigkeit der Beobachtungen}{orig-genauigkeit}
\DepositEntry{0}{Nachlass. Anwendung der Wahrscheinlichkeitsrechnung auf die Bestimmung der Bilanz für Witwenkassen}{orig-witwen}
\DepositEntry{0}{Tafeln zur Bestimmung des Zeitwerthes von einfachen Leibrenten und von Verbindungsrenten}{orig-tafeln-leibrenten}
\DepositEntry{0}{Allgemeine Auflösung der Aufgabe, die Theile einer gegebnen Fläche auf einer andern abzubilden}{orig-abbildung}
\DepositEntry{0}{Disquisitiones generales circa superficies curvas}{orig-superficies}
\DepositEntry{0}{Untersuchungen über Gegenstände der höhern Geodaesie. Erste Abhandlung}{orig-geodaesie1}
\DepositEntry{0}{Tafeln.}{orig-geodaesie1-tafeln}
\DepositEntry{0}{Untersuchungen über Gegenstände der höhern Geodaesie. Zweite Abhandlung}{orig-geodaesie2}
\DepositEntry{0}{Tafel.}{orig-geodaesie2-tafel}
\DepositEntry{0}{Anzeigen. Disquisitiones generales circa superficies curvas.}{orig-anzeigen-curvas}
\DepositEntry{0}{Anzeigen. Untersuchungen über Gegenstände der höhern Geodaesie. 1843.}{orig-anzeigen-geodaesie-erste}
\DepositEntry{0}{Anzeigen. Untersuchungen über Gegenstände der höhern Geodaesie. 1846.}{orig-anzeigen-geodaesie-zweite}
\DepositEntry{0}{Anzeigen. Mollweide: Archimedes. 1808.}{orig-anzeigen-mollweide-1808}
\DepositEntry{0}{Anzeigen. Monge: Géométrie descriptive. 1813.}{orig-anzeigen-monge-1813}
\DepositEntry{0}{Anzeigen. Herschel: Cotesischer Lehrsatz. 1814.}{orig-anzeigen-herschel-1814}
\DepositEntry{0}{Anzeigen. Mollweide: Commentationes mathematico-philologicae. 1814.}{orig-anzeigen-mollweide-1814}
\DepositEntry{0}{Anzeigen. Kries: Mathematische Geographie. 1814.}{orig-anzeigen-kries-1814}
\DepositEntry{0}{Anzeigen. Schwab und Metternich: Parallel-Linien. 1816.}{orig-anzeigen-schwab-metternich-1816}
\DepositEntry{0}{Anzeigen. Müller: Theorie der Parallelen. 1822.}{orig-anzeigen-mueller-1822}
\DepositEntry{0}{Anzeigen. Opérations géodésiques et astronomiques. 1830.}{orig-anzeigen-operations-1830}
\DepositEntry{0}{Anzeigen. Mémorial du dépôt général de la guerre. 1830.}{orig-anzeigen-memorial-1830}
\DepositEntry{0}{Verschiedene Aufsätze.}{orig-verschiedene-aufsaetze}
\DepositEntry{0}{Allgemeines Coordinaten-Verzeichniss.}{orig-coordinaten-verzeichniss}
\DepositEntry{0}{Abrisse}{orig-abrisse}
\DepositEntry{0}{Bericht über die Resultate der trigonometrischen Messungen.}{orig-bericht-resultate-1848}
\DepositEntry{0}{Entwurf zur Gradmessung. 30. Mai 1819.}{orig-entwurf-gradmessung-mai1819}
\DepositEntry{0}{Entwurf zur Gradmessung. 1819.}{orig-entwurf-gradmessung-1819}
\DepositEntry{0}{Anzeige betreffend die Fortsetzung der Dänischen Gradmessungen. 1820.}{orig-anzeige-gradmessung-1820}
\DepositEntry{0}{P. M. betreffend die Gegenwart des Hofr. Gauss bei einem Theil der Dänischen Gradmessung.}{orig-pm-gradmessung}
\DepositEntry{0}{P. M. betreffend die Hannoversche Gradmessung.}{orig-pm-hannoversche-gradmessung}
\DepositEntry{0}{Druckfehler.}{orig-druckfehler}
\DepositEntry{0}{Inhalt.}{orig-inhalt}
\DepositEntry{-1}{Part II. English translation}{part-en}
\DepositEntry{0}{Theory of the Combination of Observations. Second Part}{en-theoria-posterior}
\DepositEntry{0}{Supplement to the Theory of the Combination of Observations}{en-supplementum}
\DepositEntry{0}{Notices}{en-anzeigen}
\DepositEntry{0}{Determination of the Accuracy of Observations}{en-genauigkeit}
\DepositEntry{0}{Posthumous papers. Application of the calculus of probabilities to determining the balance sheet of widows' funds}{en-witwen}
\DepositEntry{0}{Tables for determining the present value of single life annuities and joint life annuities}{en-tafeln-leibrenten}
\DepositEntry{0}{General solution of the problem of mapping parts of a given surface to another}{en-abbildung}
\DepositEntry{0}{General investigations of curved surfaces}{en-superficies}
\DepositEntry{0}{Investigations into Topics in Higher Geodesy. First Memoir}{en-geodaesie1}
\DepositEntry{0}{Tables.}{en-geodaesie1-tafeln}
\DepositEntry{0}{Investigations into Topics in Higher Geodesy. Second Memoir}{en-geodaesie2}
\DepositEntry{0}{Table.}{en-geodaesie2-tafel}
\DepositEntry{0}{Notices. Disquisitiones generales circa superficies curvas.}{en-anzeigen-curvas}
\DepositEntry{0}{Notices. Investigations into Topics in Higher Geodesy. 1843.}{en-anzeigen-geodaesie-erste}
\DepositEntry{0}{Notices. Investigations into Topics in Higher Geodesy. 1846.}{en-anzeigen-geodaesie-zweite}
\DepositEntry{0}{Notices. Mollweide: Archimedes. 1808.}{en-anzeigen-mollweide-1808}
\DepositEntry{0}{Notices. Monge: Géométrie descriptive. 1813.}{en-anzeigen-monge-1813}
\DepositEntry{0}{Notices. Herschel: Cotes’s theorem. 1814.}{en-anzeigen-herschel-1814}
\DepositEntry{0}{Notices. Mollweide: Commentationes mathematico-philologicae. 1814.}{en-anzeigen-mollweide-1814}
\DepositEntry{0}{Notices. Kries: Mathematical Geography. 1814.}{en-anzeigen-kries-1814}
\DepositEntry{0}{Notices. Schwab and Metternich: Parallel Lines. 1816.}{en-anzeigen-schwab-metternich-1816}
\DepositEntry{0}{Notices. Müller: Theory of Parallels. 1822.}{en-anzeigen-mueller-1822}
\DepositEntry{0}{Notices. Opérations géodésiques et astronomiques. 1830.}{en-anzeigen-operations-1830}
\DepositEntry{0}{Notices. Mémorial du dépôt général de la guerre. 1830.}{en-anzeigen-memorial-1830}
\DepositEntry{0}{Miscellaneous papers.}{en-verschiedene-aufsaetze}
\DepositEntry{0}{General register of coordinates.}{en-coordinaten-verzeichniss}
\DepositEntry{0}{Outlines}{en-abrisse}
\DepositEntry{0}{Report on the results of the trigonometric measurements.}{en-bericht-resultate-1848}
\DepositEntry{0}{Plan for the degree survey. May 30, 1819.}{en-entwurf-gradmessung-mai1819}
\DepositEntry{0}{Plan for the degree survey. 1819.}{en-entwurf-gradmessung-1819}
\DepositEntry{0}{Notice on the continuation of the Danish degree surveys. 1820.}{en-anzeige-gradmessung-1820}
\DepositEntry{0}{Memorandum on Court Councillor Gauss’s presence at part of the Danish degree survey.}{en-pm-gradmessung}
\DepositEntry{0}{Memorandum on the Hanoverian degree survey.}{en-pm-hannoversche-gradmessung}
\DepositEntry{0}{Errata.}{en-druckfehler}
\DepositEntry{0}{Contents.}{en-inhalt}
\DepositEntry{-1}{Part III. Modern German translation}{part-de}
\DepositEntry{0}{Theorie der Kombination von Beobachtungen. Zweiter Teil}{de-theoria-posterior}
\DepositEntry{0}{Ergänzung zur Theorie der Kombination von Beobachtungen}{de-supplementum}
\DepositEntry{0}{Anzeigen}{de-anzeigen}
\DepositEntry{0}{Bestimmung der Genauigkeit der Beobachtungen}{de-genauigkeit}
\DepositEntry{0}{Nachlass. Anwendung der Wahrscheinlichkeitsrechnung auf die Bestimmung der Bilanz für Witwenkassen}{de-witwen}
\DepositEntry{0}{Tafeln zur Bestimmung des Zeitwerts von einfachen Leibrenten und von Verbindungsrenten}{de-tafeln-leibrenten}
\DepositEntry{0}{Allgemeine Lösung der Aufgabe, die Teile einer gegebenen Fläche auf eine andere abzubilden}{de-abbildung}
\DepositEntry{0}{Allgemeine Untersuchungen über gekrümmte Flächen}{de-superficies}
\DepositEntry{0}{Untersuchungen über Themen der höheren Geodäsie. Erste Abhandlung}{de-geodaesie1}
\DepositEntry{0}{Tafeln.}{de-geodaesie1-tafeln}
\DepositEntry{0}{Untersuchungen über Themen der höheren Geodäsie. Zweite Abhandlung}{de-geodaesie2}
\DepositEntry{0}{Tafel.}{de-geodaesie2-tafel}
\DepositEntry{0}{Anzeigen. Disquisitiones generales circa superficies curvas.}{de-anzeigen-curvas}
\DepositEntry{0}{Anzeigen. Untersuchungen über Themen der höheren Geodäsie. 1843.}{de-anzeigen-geodaesie-erste}
\DepositEntry{0}{Anzeigen. Untersuchungen über Themen der höheren Geodäsie. 1846.}{de-anzeigen-geodaesie-zweite}
\DepositEntry{0}{Anzeigen. Mollweide: Archimedes. 1808.}{de-anzeigen-mollweide-1808}
\DepositEntry{0}{Anzeigen. Monge: Géométrie descriptive. 1813.}{de-anzeigen-monge-1813}
\DepositEntry{0}{Anzeigen. Herschel: Satz von Cotes. 1814.}{de-anzeigen-herschel-1814}
\DepositEntry{0}{Anzeigen. Mollweide: Commentationes mathematico-philologicae. 1814.}{de-anzeigen-mollweide-1814}
\DepositEntry{0}{Anzeigen. Kries: Mathematische Geographie. 1814.}{de-anzeigen-kries-1814}
\DepositEntry{0}{Anzeigen. Schwab und Metternich: Parallel-Linien. 1816.}{de-anzeigen-schwab-metternich-1816}
\DepositEntry{0}{Anzeigen. Müller: Theorie der Parallelen. 1822.}{de-anzeigen-mueller-1822}
\DepositEntry{0}{Anzeigen. Opérations géodésiques et astronomiques. 1830.}{de-anzeigen-operations-1830}
\DepositEntry{0}{Anzeigen. Mémorial du dépôt général de la guerre. 1830.}{de-anzeigen-memorial-1830}
\DepositEntry{0}{Verschiedene Aufsätze.}{de-verschiedene-aufsaetze}
\DepositEntry{0}{Allgemeines Koordinatenverzeichnis.}{de-coordinaten-verzeichniss}
\DepositEntry{0}{Abrisse}{de-abrisse}
\DepositEntry{0}{Bericht über die Ergebnisse der trigonometrischen Messungen.}{de-bericht-resultate-1848}
\DepositEntry{0}{Entwurf zur Gradmessung. 30. Mai 1819.}{de-entwurf-gradmessung-mai1819}
\DepositEntry{0}{Entwurf zur Gradmessung. 1819.}{de-entwurf-gradmessung-1819}
\DepositEntry{0}{Anzeige über die Fortsetzung der dänischen Gradmessungen. 1820.}{de-anzeige-gradmessung-1820}
\DepositEntry{0}{P. M. über die Anwesenheit des Hofrats Gauss bei einem Teil der dänischen Gradmessung.}{de-pm-gradmessung}
\DepositEntry{0}{P. M. über die hannoversche Gradmessung.}{de-pm-hannoversche-gradmessung}
\DepositEntry{0}{Druckfehler.}{de-druckfehler}
\DepositEntry{0}{Inhalt.}{de-inhalt}
\DepositEntry{-1}{Part IV. Editorial notes on the sources}{part-notes}

\chapter*{About this deposit}\hypertarget{deposit-about}{}\zlabel{deposit-about}
\markboth{About this deposit}{About this deposit}

\section*{This volume}
Volume~IV of Gauss's collected works (\emph{Carl Friedrich Gauss Werke, Band~IV}, K\"onigliche Gesellschaft der Wissenschaften zu G\"ottingen, 1873; edited by Ernst Schering) holds the \emph{Theoria combinationis observationum erroribus minimis obnoxiae} with its supplement and notices; Gauss's writings on the widows' fund and annuities; the paper on conformal mapping; the \emph{Disquisitiones generales circa superficies curvas}; the two memoirs \emph{Untersuchungen \"uber Gegenst\"ande der h\"oheren Geod\"asie}; his geometrical papers and notices; the coordinate register, outlines and reports of the survey; the errata, contents and imprint. This deposit gives the volume three times, followed by the editorial notes, in this order:
\begin{itemize}
\item Part I, the original text, Latin and German, transcribed from the scan;
\item Part II, an English translation;
\item Part III, a modern German translation;
\item Part IV, the editorial notes on the sources that the two translations attach to individual pieces.
\end{itemize}
Each part keeps its own title pages and page numbers. The contents page links to each part and its sections, and the PDF opens with its bookmarks, which lead to the same places. Marks of the form \emph{native-NNN} in the source files record where a page of the scan begins.

\section*{Source}
The text follows the copy of the 1873 volume at the G\"ottinger Digitalisierungszentrum, PPN236005081 (\url{https://gdz.sub.uni-goettingen.de/id/PPN236005081}).

\section*{Who made it}
The transcription, the translations, the corrections and the typesetting are AI-produced:
\begin{itemize}
\item the original-language transcription and its editable figures: OpenAI Codex, GPT-6 Astra (6.0) at reasoning effort max (October--November 2026);
\item the English and modern German translations: OpenAI Codex, GPT-6.1 Sol at reasoning effort max (October--November 2026);
\item the second-pass checks and corrections: GPT-6 Astra (OpenAI), ChatGPT Pro mode (12--14 December 2026);
\item this one-document form for Hexagon, which accepts pdfLaTeX sources only: Claude Opus~5.5 (Anthropic) at effort max, 7~December 2026. The three editions were typeset as separate books; here they are set with pdfLaTeX in Latin Modern, on one page size, with the editions' words unchanged. The widows' fund tables, wider than the line, are scaled down to its width. It was assembled from the corrected sources by Claude Fable~5.2 (Anthropic) at effort max, 15~December 2026.
\end{itemize}

\section*{How the editions were made}
\emph{Transcription.} The Codex sessions worked in bounded, non-overlapping assignments. Their returns were spot-checked against the scan, each observed error was recorded, and the working instructions were revised and tested again on fresh pages. Historical wording, spellings, numerical irregularities and printed references keep the source's sequence; the historical errata stay separate from the passages they correct.

\emph{Translations.} They were made from Gauss's original-language text, which remains the mathematical source. Terminology and usage follow named human references (listed below). Passages that Gauss or his editors wrote in German appear in modern German in the German translation, with the historical originals in Part I; historical editorial contributions keep their authorship and signatures.

\section*{Check state}
The editions were spot-checked against the scan in November 2026. In December 2026 the 28 places of this volume that the first pass had marked as doubtful were checked against the scans a second time, each change with an independent second reading, and damaged print was settled from a second copy where one exists (GPT-6 Astra (OpenAI), ChatGPT Pro mode, 12--14 December 2026). Not every page was read a second time. Corrections are welcome.

\section*{Human work used}
The translations credit H.~Maser; James Caddall Morehead and Adam Miller Hiltebeitel; and Paul Taylor and Bernard Leak, with the other terminology references below, for their stated roles. Our translations are not attributed to them.

\section*{Rights}
Gauss's text and Schering's editorial matter are in the public domain. The AI-produced transcription, translations, corrections and typesetting are dedicated to the public domain under CC0~1.0 (\url{https://creativecommons.org/publicdomain/zero/1.0/}).

\section*{The XeLaTeX editions}
The three editions as separate books with their PDFs, together with the other volumes, are at \url{https://github.com/KokunoYumeto/gauss-collected-works}.

{\raggedright

\selectlanguage{english}
\section*{Translation sources and terminology}
These English and German texts are translated from Gauss's original-language editions. Earlier translations are consulted to standardize mathematical terminology and usage; they are not reproduced as this edition's running text. The original mathematical formulations remain those of Gauss's source.
\begin{itemize}
\item H. Maser, German editor and translator, \emph{Carl Friedrich Gauss' Untersuchungen über höhere Arithmetik}, Berlin: Julius Springer, 1889. Reference for German arithmetical terminology and corresponding passages. \url{https://archive.org/details/carlfriedrichga00gausgoog}
\item James Caddall Morehead and Adam Miller Hiltebeitel, translators, \emph{General Investigations of Curved Surfaces of 1827 and 1825}, Princeton University Library, 1902; Project Gutenberg 36856. Reference for English mathematical terminology and usage. \url{https://www.gutenberg.org/ebooks/36856}
\item Paul Taylor with Bernard Leak, English translation of Gauss's second proof of the fundamental theorem of algebra, 1983. Reference for English mathematical terminology and usage. \url{https://www.paultaylor.eu/misc/gauss.html}
\item Ulrich Görtz, \emph{Algebra}, Wintersemester 2021/22, Section 3.1; \emph{Lineare Algebra II}, Sommersemester 2021, Section 18.4. References for contemporary German terminology. \url{https://math.ug/a-ws2122/sect0006.html} and \url{https://math.ug/la2-ss21/sec-quotient-ring.html}
\item Nikolay Moshchevitin, \emph{Eine Bemerkung über positiv definite quadratische Formen und rationale Punkte}, arXiv:1510.06214v3. Reference for German quadratic-form terminology. \url{https://arxiv.org/abs/1510.06214v3}
\end{itemize}
The geometrical and algebraic references are used for language in their respective subjects. They do not supply replacement text or proofs for these arithmetic papers.
\selectlanguage{ngerman}
\section*{Quellen und Terminologie der Übersetzungen}
Die englischen und deutschen Texte sind aus Gauss' originalsprachlichen Ausgaben übersetzt. Frühere Übersetzungen dienen dem Abgleich der mathematischen Terminologie und des Sprachgebrauchs; ihr Wortlaut wird nicht als fortlaufender Text dieser Ausgabe übernommen. Die mathematischen Formulierungen bleiben die der Originalvorlage. Die oben genannten Übersetzer und Autoren werden für diese terminologische Nutzung gewürdigt.

}

\clearpage
\markboth{}{}
\renewcommand{\EdPrefix}{orig-}
\pdfbookmark[-1]{Part I. Original text}{orig-edition}
\hypertarget{part-orig}{}\zlabel{part-orig}
\begingroup
\providecommand{\GaussBetaFont}{}
\GaussNewcommand{\varbeta}{\mathord{\text{\GaussGlyph{03D0}{GaussBetaSymbol.pdf}}}}
\setlength{\parindent}{1.2em}\setlength{\parskip}{0pt plus .3pt}
\setlength{\emergencystretch}{1.4em}
\pagestyle{fancy}\fancyhf{}
\fancyhead[L]{\small THEORIA COMBINATIONIS OBSERVATIONUM}
\fancyfoot[C]{\thepage}\GaussNewcommand{\headrulewidth}{.25pt}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{native-#1}{}\label{native-#1}}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{theoria-prior-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\GaussNewcommand{\thefootnote}{*)}
\GaussNewcommand{\HistoricalNote}[1]{\footnote{\csname HistoricalNoteText#1\endcsname}}
\widowpenalty=10000\clubpenalty=10000\displaywidowpenalty=10000
\raggedbottom
\GaussNewcommand{\BareRoot}[2][]{\mathord{{}^{#1}\!\surd}#2}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}}


\frontmatter
\thispagestyle{empty}\SourceLeaf{002}
\vspace*{1in}
\begin{center}
{\Large\bfseries CARL FRIEDRICH GAUSS WERKE\par}
\vspace{.45in}
{\large\bfseries BAND IV.\par}
\end{center}
\clearpage
\thispagestyle{empty}\SourceLeaf{004}
\begin{center}
{\Large\bfseries CARL FRIEDRICH GAUSS\par}
\vspace{.25in}
{\Huge\bfseries WERKE\par}
\vspace{.3in}
{\large\bfseries VIERTER BAND.\par}
\vspace{.4in}
\includegraphics[height=2.45in]{orig_native004_original_portrait.png}
\vspace{.4in}

{\small HERAUSGEGEBEN\par}
\medskip
{\small VON DER\par}
\medskip
{\normalsize KÖNIGLICHEN GESELLSCHAFT DER WISSENSCHAFTEN\par}
\smallskip
{\small ZU\par}
\medskip
{\large GÖTTINGEN\par}
\smallskip
1873.
\end{center}
\clearpage
\thispagestyle{empty}\SourceLeaf{006}
\begin{center}
\vspace*{.25in}
{\Large THEORIA\par}
\vspace{.3in}
{\Large\bfseries COMBINATIONIS OBSERVATIONUM\par}
\vspace{.2in}
{\large ERRORIBUS MINIMIS OBNOXIAE\par}
\vspace{.4in}
{\large PARS PRIOR\par}
\vspace{.45in}
{\small AUCTORE\par}
\vspace{.3in}
{\large CAROLO FRIDERICO GAUSS\par}
\vspace{.45in}
{\small SOCIETATI REGIAE SCIENTIARUM EXHIBITA 1821. FEBR. 15.\par}
\vspace{.4in}
\rule{.9\linewidth}{.3pt}\par
\smallskip
{\small Commentationes societatis regiae scientiarum Gottingensis recentiores. Vol.\,v.\par}
\smallskip
{\small Gottingae \textsc{mdcccxxiii}.\par}
\smallskip
\rule{.9\linewidth}{.3pt}
\end{center}
\clearpage

\mainmatter
\pdfbookmark[0]{Theoria combinationis observationum. Pars prior}{orig-theoria-prior}\hypertarget{orig-theoria-prior}{}\zlabel{orig-theoria-prior}
\SourceLeaf{008}
\begin{center}
{\large THEORIA\par}
\medskip
{\Large\bfseries COMBINATIONIS OBSERVATIONUM\par}
\medskip
{\large ERRORIBUS MINIMIS OBNOXIAE.\par}
\medskip
{\large\textsc{Pars Prior.}\par}
\medskip
\rule{.22\linewidth}{.3pt}
\end{center}
\Article{1}
Quantacunque cura instituantur observationes, rerum naturalium magnitudinem spectantes, semper tamen erroribus maioribus minoribusve obnoxiae manent. Errores observationum plerumque non sunt simplices, sed e pluribus fontibus simul originem trahunt: horum fontium duas species probe distinguere oportet. Quaedam errorum caussae ita sunt comparatae, ut ipsarum effectus in qualibet observatione a circumstantiis variabilibus pendeat, inter quas et ipsam observationem nullus nexus essentialis concipitur: errores hinc oriundi irregulares seu fortuiti vocantur, quatenusque illae circumstantiae calculo subiici nequeunt, idem etiam de erroribus ipsis valet. Tales sunt errores ab imperfectione sensuum provenientes, nec non a caussis extraneis irregularibus, e. g. a motu tremulo aeris visum tantillum turbante: plura quoque vitia instrumentorum vel optimorum huc trahenda sunt, e. g. asperitas partis interioris libellularum, defectus firmitatis absolutae etc. Contra aliae errorum caussae in omnibus observationibus ad idem genus relatis natura sua effectum vel absolute constantem exserunt, vel saltem talem, cuius magnitudo secundum legem determinatam unice a circumstantiis, quae tamquam essentialiter cum observatione nexae spectantur, pendet. Huiusmodi errores constantes seu regulares appellantur.

Ceterum perspicuum est, hanc distinctionem quodammodo relativam esse, et a sensu latiore vel arctiore, quo notio observationum ad idem genus pertinentium accipitur, pendere. E. g. vitia irregularia in divisione instrumentorum ad \SourceLeaf{009}angulos mensurandos errorem constantem producunt, quoties tantummodo de observatione anguli determinati indefinite repetenda sermo est, siquidem hic semper eaedem divisiones vitiosae adhibentur: contra error ex illo fonte oriundus tamquam fortuitus spectari potest, quoties indefinite de angulis cuiusvis magnitudinis mensurandis agitur, siquidem tabula quantitatem erroris in singulis divisionibus exhibens non adest.

\Article{2}
Errorum regularium consideratio proprie ab instituto nostro excluditur. Scilicet observatoris est, omnes caussas, quae errores constantes producere valent, sedulo investigare, et vel amovere, vel saltem earum rationem et magnitudinem summo studio perscrutari, ut effectus in quavis observatione determinata assignari. adeoque haec ab illo liberari possit, quo pacto res eodem redit, ac si error omnino non affuisset. Longe vero diversa est ratio errorum irregularium, qui natura sua calculo subiici nequeunt. Hos itaque in observationibus quidem tolerare, sed eorum effectum in quantitates ex observationibus derivandas per scitam harum combinationem quantum fieri potest extenuare oportet. Cui argumento gravissimo sequentes disquisitiones dicatae sunt.

\Article{3}
Errores observationum ad idem genus pertinentium, qui a caussa simplici determinata oriuntur, per rei naturam certis \textit{limitibus} sunt circumscripti, quos sine dubio exacte assignare liceret, si indoles ipsius caussae \textit{penitus} esset perspecta. Pleraeque errorum fortuitorum caussae ita sunt comparatae, ut secundum legem continuitatis omnes errores intra istos limites comprehensi pro possibilibus haberi debeant, perfectaque caussae cognitio etiam doceret, utrum omnes hi errores aequali facilitate gaudeant an inaequali. et quanta probabilitas relativa, in casu posteriore, cuivis errori tribuenda sit. Eadem etiam respectu erroris totalis, e pluribus erroribus simplicibus conflati, valebunt, puta inclusus erit certis limitibus, (quorum alter aequalis erit aggregato omnium limitum superiorum partialium, alter aggregato omnium limitum inferiorum); omnes errores intra hos limites possibiles quidem erunt, sed prout quisque infinitis modis diversis ex erroribus partialibus componi potest, qui ipsi magis minusve probabiles sunt, alii maiorem, alii minorem facilitatem tribuere debebimus, eruique poterit lex probabilitatis re\SourceLeaf{010}%
lativae, si leges errorum simplicium cognitae supponuntur, salvis difficultatibus analyticis in colligendis omnibus combinationibus.

Exstant utique quaedam errorum caussae, quae errores non secundum legem continuitatis progredientes, sed discretos tantum, producere possunt, quales sunt errores divisionis instrumentorum, (siquidem illos erroribus fortuitis annumerare placet): divisionum enim multitudo in quovis instrumento determinato est finita. Manifesto autem, hoc non obstante, si modo non omnes errorum caussae errores discretos producant, complexus omnium errorum totalium possibilium constituet seriem secundum legem continuitatis progredientem, sive plures eiusmodi series interruptas, si forte, omnibus erroribus discretis possibilibus secundum magnitudinem ordinatis, una alterave differentia inter binos terminos proximos maior evadat, quam differentia inter limites errorum totalium, quatenus e solis erroribus continuis demanant. Sed in praxi casus posterior vix umquam locum habebit, nisi divisio vitiis crassioribus laboret.

\Article{4}
Designando facilitatem relativam erroris totalis \(x\), in determinato observationum genere, per characteristicam \(\varphi x\), hoc, propter errorum continuitatem, ita intelligendum erit, probabilitatem erroris inter limites infinite proximos \(x\) et \(x+\mathrm{d}x\) esse \(=\varphi x.\mathrm{d}x\). Vix, ac ne vix quidem, umquam in praxi possibile erit, hanc functionem a priori assignare: nihilominus plurá generalia eam spectantia stabilire possunt, quae deinceps proferemus. Obvium est. functionem \(\varphi x\) eatenus ad functiones discontinuas referendam esse, quod pro omnibus valoribus ipsius \(x\) extra limites errorum possibilium iacentibus esse debet \(=0\); intra hos limites vero ubique valorem positivum nanciscetur (omittendo casum, de quo in fine art. praec. locuti sumus). In plerisque casibus errores positivos et negativos eiusdem magnitudinis aeque faciles supponere licebit, quo pacto erit \(\varphi(-x)=\varphi x\). Porro quum errores leviores facilius committantur quam graviores, plerumque valor ipsius \(\varphi x\) erit maximus pro \(x=0\), continuoque decrescet, dum \(x\) augetur.

Generaliter autem valor integralis \(\int\varphi x.\mathrm{d}x\), ab \(x=a\) usque ad \(x=b\) extensi exprimet probabilitatem, quod error aliquis nondum cognitus iaceat inter limites \(a\) et \(b\). Valor itaque istius integralis a limite inferiore omnium errorum possibilium usque ad limitem superiorem semper erit \(=1\). Et quum \(\varphi x\)

\SourceLeaf{011}pro omnibus valoribus ipsius \(x\) extra hos limites iacentibus semper sit \(=0\), manifesto etiam

\textit{valor integralis \(\int\varphi x.\mathrm{d}x\) ab \(x=-\infty\) usque ad \(x=+\infty\) extensi semper fit \(=1\).}

\Article{5}
Consideremus porro integrale \(\int x\varphi x.\mathrm{d}x\) inter eosdem limites, cuius valorem statuemus \(=k\). Si omnes errorum caussae simplices ita sunt comparatae, ut nulla adsit ratio, cur errorum aequalium sed signis oppositis affectorum alter facilius producatur quam alter, hoc etiam respectu erroris totalis valebit, sive erit \(\varphi(-x)=\varphi x\), et proin necessario \(k=0\). Hinc colligimus, quoties \(k\) non evanescat, sed e. g. sit quantitas positiva, necessario adesse debere unam alteramve errorum caussam, quae vel errores positivos tantum producere possit, vel certe positivos facilius quam negativos. Haecce quantitas \(k\), quae revera est medium omnium errorum possibilium, seu valor medius ipsius \(x\), commode dici potest erroris pars constans. Ceterum facile probari potest, partem constantem erroris totalis aequalem esse aggregato partium constantium, quas continent errores e singulis caussis simplicibus prodeuntes. Quodsi quantitas \(k\) nota supponitur, a quavis observatione resecatur, errorque observationis ita correctae designatur per \(x^{\prime}\), ipsiusque probabilitas per \(\varphi^{\prime} x^{\prime}\), erit \(x^{\prime}=x-k\), \(\varphi^{\prime} x^{\prime}=\varphi x\) ac proin \(\int x^{\prime}\varphi^{\prime} x^{\prime}.\mathrm{d}x^{\prime}=\int x\varphi x.\mathrm{d}x-\int k\varphi x.\mathrm{d}x=k-k=0\), i. e. errores observationum correctarum partem constantem non habebunt, quod et per se clarum est.

\Article{6}
Perinde ut integrale \(\int x\varphi x.\mathrm{d}x\), seu valor medius ipsius \(x\), erroris constantis vel absentiam vel praesentiam et magnitudinem docet, integrale
\[
\int xx\varphi x.\mathrm{d}x
\]
ab \(x=-\infty\) usque ad \(x=+\infty\) extensum (seu valor medius quadrati \(xx\)) aptissimum videtur ad incertitudinem observationum in genere definiendam et dimetiendam, ita ut e duobus observationum systematibus, quae quoad errorum facilitatem inter se differunt, eae praecisione praestare censeantur, in quibus integrale \(\int xx\varphi x.\mathrm{d}x\) valorem minorem obtinet. Quodsi quis hanc rationem pro arbitrio, nulla cogente necessitate, electam esse obiiciat, lubenter assentiemur.

\SourceLeaf{012}Quippe quaestio haec per rei naturam aliquid vagi implicat, quod limitibus circumscribi nisi per principium aliquatenus arbitrarium nequit. Determinatio alicuius quantitatis per observationem errori maiori minorive obnoxiam, haud inepte comparatur ludo, in quo solae iacturae, lucra nulla, dum quilibet error metuendus iacturae affinis est. Talis ludi dispendium aestimatur e iactura probabili, puta ex aggregato productorum singularum iacturarum possibilium in probabilitates respectivas. Quantae vero iacturae quemlibet observationis errorem aequiparare conveniat, neutiquam per se clarum est; quin potius haec determinatio aliqua ex parte ab arbitrio nostro pendet. Iacturam ipsi errori aequalem statuere manifesto non licet; si enim errores positivi pro iacturis acciperentur, negativi lucra repraesentare deberent. Magnitudo iacturae potius per talem erroris functionem exprimi debet, quae natura sua semper fit positiva. Qualium functionum quum varietas sit infinita, simplicissima, quae hac proprietate gaudet, prae ceteris eligenda videtur, quae absque lite est quadratum: hoc pacto principium supra prolatum prodit.

Ill. \textsc{Laplace} simili quidem modo rem consideravit, sed errorem ipsum semper positive acceptum tamquam iacturae mensuram adoptavit. At ni fallimur haecce ratio saltem non minus arbitraria est quam nostra: utrum enim error duplex aeque tolerabilis putetur quam simplex bis repetitus, an aegrius, et proin utrum magis conveniat, errori duplici momentum duplex tantum, an maius, tribuere, quaestio est neque per se clara, neque demonstrationibus mathematicis decidenda, sed libero tantum arbitrio remittenda. Praeterea negari non potest, ista ratione continuitatem laedi: et propter hanc ipsam caussam modus ille tractationi analyticae magis refragatur, dum ea, ad quae principium nostrum perducit, mira tum simplicitate tum generalitate commendantur.

\Article{7}
Statuendo valorem integralis \(\int xx\varphi x.\mathrm{d}x\) ab \(x=-\infty\) usque ad \(x=+\infty\) extensi \(=mm\), quantitatem \(m\) vocabimus \textit{errorem medium metuendum}, sive simpliciter \textit{errorem medium} observationum, quarum errores indefiniti \(x\) habent probabilitatem relativam \(\varphi x\). Denominationem illam non ad observationes immediatas limitabimus, sed etiam ad determinationes qualescunque ex observationibus derivatas extendemus. Probe autem cavendum est, ne error medius confundatur cum medio arithmetico omnium errorum, de quo in art. 5 locuti sumus.

\SourceLeaf{013}Ubi plura observationum genera, seu plures determinationes ex observationibus petitae, quibus haud eadem praecisio concedenda est, comparantur. \textit{pondus} earum relativum nobis erit quantitas ipsi \(mm\) reciproce proportionalis, dum \textit{praecisio} simpliciter ipsi \(m\) reciproce proportionalis habetur. Quo igitur pondus per numerum exprimi possit, pondus certi observationum generis pro unitate acceptum esse debet.

\Article{8}
Si observationum errores partem constantem implicant, hanc auferendo error medius minuitur, pondus et praecisio augentur. Retinendo signa art. 5, designandoque per \(m^{\prime}\) errorem medium observationum correctarum, erit
\[
\begin{aligned}
m^{\prime}m^{\prime}&=\int x^{\prime}x^{\prime}\varphi^{\prime}x^{\prime}.\mathrm{d}x^{\prime}=\int(x-k)^2\varphi x.\mathrm{d}x\\
&=\int xx\varphi x.\mathrm{d}x-2k\int x\varphi x.\mathrm{d}x+kk\int\varphi x.\mathrm{d}x\\
&=mm-2kk+kk=mm-kk.
\end{aligned}
\]
Si autem loco partis constantis veri \(k\) quantitas alia \(l\) ab observationibus ablata esset, quadratum erroris medii novi evaderet \(=mm-2kl+ll=m^{\prime}m^{\prime}+(l-k)^2\).

\Article{9}
Denotante \(\lambda\) coëfficientem determinatum, atque \(\mu\) valorem integralis \(\int\varphi x.\mathrm{d}x\) ab \(x=-\lambda m\) usque ad \(x=+\lambda m\), erit \(\mu\) probabilitas, quod error alicuius observationis sit minor quam \(\lambda m\) (sine respectu signi), nec non \(1-\mu\) probabilitas erroris maioris quam \(\lambda m\). Si itaque valor \(\mu=\tfrac12\) respondet valori \(\lambda m=\rho\), error aeque facile infra \(\rho\) quam supra \(\rho\) cadere potest, quocirca \(\rho\) commode dici potest error \textit{probabilis}. Relatio quantitatum \(\lambda\), \(\mu\) manifesto pendet ab indole functionis \(\varphi x\), quae plerumque incognita est. Operae itaque pretium erit, istam relationem pro quibusdam casibus specialibus propius considerare.

I. Si limites omnium errorum possibilium sunt \(-a\) et \(+a\), omnesque errores intra hos limites aeque probabiles, erit \(\varphi x\) inter limites \(x=-a\) et \(x=+a\) constans, et proin \(=\tfrac{1}{2a}\). Hinc \(m=a\BareRoot{\tfrac13}\), nec non \(\mu=\lambda\BareRoot{\tfrac13}\), quamdiu \(\lambda\) non maior quam \(\BareRoot{3}\); denique \(\rho=m\BareRoot{\tfrac34}=0{,}8660254m\), probabilitasque, quod error prodeat errore medio non maior, erit \(=\BareRoot{\tfrac13}=0{,}5773503\).

II. Si ut antea \(-a\) et \(+a\) sunt errorum possibilium limites, errorumque ipsorum probabilitas inde ab errore \(0\) utrimque in progressione arithmetica decrescere supponitur, erit
\SourceLeaf{014}
\[
\begin{aligned}
\varphi x&=\frac{a-x}{aa},\quad\text{pro valoribus ipsius }x\text{ inter }0\text{ et }+a\\[3pt]
\varphi x&=\frac{a+x}{aa},\quad\text{pro valoribus ipsius }x\text{ inter }0\text{ et }-a
\end{aligned}
\]
Hinc deducitur \(m=a\BareRoot{\tfrac16}\), \(\mu=\lambda\BareRoot{\tfrac23}-\tfrac16\lambda\lambda\), quamdiu \(\lambda\) est inter \(0\) et \(\BareRoot{6}\); denique \(\lambda=\BareRoot{6}-\BareRoot{(6-6\mu)}\), quamdiu \(\mu\) inter \(0\) et \(1\), et proin
\[
\rho=m(\BareRoot{6}-\BareRoot{3})=0{,}7174389m
\]
Probabilitas erroris medium non superantis erit in hoc casu
\[
=\BareRoot{\tfrac32}-\tfrac16=0{,}6498299
\]
III. Si functionem \(\varphi x\) proportionalem statuimus huic \(e^{-\frac{xx}{hh}}\) (quod quidem in rerum natura proxime tantum verum esse potest), esse debebit
\[
\varphi x=\frac{e^{-\frac{xx}{hh}}}{h\BareRoot{\pi}}
\]
denotante \(\pi\) semiperipheriam circuli pro radio \(1\), unde porro deducimus
\[
m=h\BareRoot{\tfrac12}
\]
(V. \textit{Disquis. generales circa seriem infinitam} etc. art. 28). Porro si valor integralis
\[
\frac{2}{\BareRoot{\pi}}\int e^{-zz}\mathrm{d}z
\]
a \(z=0\) inchoati denotatur per \(\Theta z\), erit
\[
\mu=\Theta(\lambda\BareRoot{\tfrac12})
\]
\Needspace{14\baselineskip}
Tabula sequens exhibet aliquot valores huius quantitatis:
\begin{center}
\begin{tabular}{r|l}
\multicolumn{1}{c|}{\(\lambda\)}&\multicolumn{1}{c}{\(\mu\)}\\\hline
\(0{,}6744897\)&\(0{,}5\)\\
\(0{,}8416213\)&\(0{,}6\)\\
\(1{,}0000000\)&\(0{,}68268\mathord{\cdot}95\)\\
\(1{,}0364334\)&\(0{,}7\)\\
\(1{,}2815517\)&\(0{,}8\)\\
\(1{,}6448537\)&\(0{,}9\)\\
\(2{,}5758293\)&\(0{,}99\)\\
\(3{,}2918301\)&\(0{,}999\)\\
\(3{,}8905940\)&\(0{,}9999\)\\
\(\infty\)&\(1\)
\end{tabular}
\end{center}

\SourceLeaf{015}\Article{10}
Quamquam relatio inter \(\lambda\) et \(\mu\) ab indole functionis \(\varphi x\) pendet, tamen quaedam generalia stabilire licet. Scilicet qualiscunque sit haec functio, si modo ita est comparata, ut ipsius valor, crescente valore absoluto ipsius \(x\), semper decrescat, vel saltem non crescat, certo erit
\begin{quote}
\(\lambda\) minor vel saltem non maior quam \(\mu\BareRoot{3}\), quoties \(\mu\) est minor quam \(\tfrac23\);

\(\lambda\) non maior quam \(\frac{2}{3\BareRoot{(1-\mu)}}\), quoties \(\mu\) est maior quam \(\tfrac23\).
\end{quote}
Pro \(\mu=\tfrac23\) uterque limes coincidit, puta \(\lambda\) nequit esse maior quam \(\BareRoot{\tfrac43}\).

Ut hoc insigne theorema demonstremus, denotemus per \(y\) valorem integralis \(\int\varphi z.\mathrm{d}z\) a \(z=-x\) usque ad \(z=+x\) extensi, quo pacto \(y\) erit probabilitas, quod error aliquis contentus sit intra limites \(-x\) et \(+x\). Porro statuamus
\[
x=\psi y,\quad \mathrm{d}\psi y=\psi^{\prime}y.\mathrm{d}y,\quad \mathrm{d}\psi^{\prime}y=\psi^{\prime\prime}y.\mathrm{d}y
\]
Erit itaque \(\psi0=0\), nec non
\[
\psi^{\prime}y=\frac{1}{\varphi x+\varphi(-x)}
\]
quare per hyp. \(\psi^{\prime}y\) ab \(y=0\) usque ad \(y=1\) semper crescet, saltem nullibi decrescet, sive, quod idem est, valor ipsius \(\psi^{\prime\prime}y\) semper erit positivus, vel saltem non negativus. Porro habemus \(\mathrm{d}.y\psi^{\prime}y=\psi^{\prime}y.\mathrm{d}y+y\psi^{\prime\prime}y.\mathrm{d}y\), adeoque
\[
y\psi^{\prime}y-\psi y=\int y\psi^{\prime\prime}y.\mathrm{d}y
\]
integratione ab \(y=0\) inchoata. Valor expressionis \(y\psi^{\prime}y-\psi y\) itaque semper erit quantitas positiva, saltem non negativa, adeoque
\[
1-\frac{\psi y}{y\psi^{\prime}y}
\]
quantitas positiva unitate minor. Sit \(f\) eius valor pro \(y=\mu\), i. e. quum habeatur \(\psi\mu=\lambda m\), sit
\[
f=1-\frac{\lambda m}{\mu\psi^{\prime}\mu}\quad\text{sive}\quad\psi^{\prime}\mu=\frac{\lambda m}{(1-f)\mu}
\]
His ita praeparatis, consideremus functionem ipsius \(y\) hanc
\[
\frac{\lambda m}{(1-f)\mu}(y-\mu f)
\]
quam statuemus \(=Fy\), nec non \(\mathrm{d}Fy=F^{\prime}y.\mathrm{d}y\). Perspicuum est, fieri

\SourceLeaf{016}
\[
\begin{aligned}
F\mu&=\lambda m=\psi\mu\\[3pt]
F^{\prime}\mu&=\frac{\lambda m}{(1-f)\mu}=\psi^{\prime}\mu
\end{aligned}
\]
Quare quum \(\psi^{\prime}y\), aucta ipsa \(y\), continuo crescat (saltem non decrescat, quod semper subintelligendum), \(F^{\prime}y\) vero constans sit, differentia \(\psi^{\prime}y-F^{\prime}y=\frac{\mathrm{d}(\psi y-Fy)}{\mathrm{d}y}\) erit positiva pro valoribus ipsius \(y\) maioribus quam \(\mu\), negativa pro minoribus. Hinc facile colligitur, \(\psi y-Fy\) semper esse quantitatem positivam, adeoque \(\psi y\) semper erit absolute maior, saltem non minor, quam \(Fy\), certe quamdiu valor ipsius \(Fy\) est positivus, i. e. ab \(y=\mu f\) usque ad \(y=1\). Hinc valor integralis \(\int(Fy)^2\mathrm{d}y\) ab \(y=\mu f\) usque ad \(y=1\) erit minor valore integralis \(\int(\psi y)^2\mathrm{d}y\) inter eosdem limites, adeoque a potiori minor valore huius integralis ab \(y=0\) usque ad \(y=1\), qui fit \(=mm\). At valor integralis prioris invenitur
\[
=\frac{\lambda\lambda mm(1-\mu f)^3}{3\mu\mu(1-f)^2}
\]
unde colligimus, \(\lambda\lambda\) esse minorem quam \(\frac{3\mu\mu(1-f)^2}{(1-\mu f)^3}\), ubi \(f\) est quantitas inter \(0\) et \(1\) iacens. Iam valor fractionis \(\frac{3\mu\mu(1-f)^2}{(1-\mu f)^3}\), cuius differentiale, si \(f\) tamquam quantitas variabilis consideratur, fit \(=\)
\[
-\frac{3\mu\mu(1-f)}{(1-\mu f)^4}.(2-3\mu+\mu f)\mathrm{d}f
\]
continuo decrescit, dum \(f\) a valore \(0\) usque ad valorem \(1\) transit, quoties \(\mu\) minor est quam \(\tfrac23\), adeoque valor maximus possibilis erit is, qui valori \(f=0\) respondet, puta \(=3\mu\mu\), ita ut in hoc casu \(\lambda\) certo fiat minor vel non maior quam \(\mu\BareRoot{3}\). Q.~E.~P. Contra quoties \(\mu\) maior est quam \(\tfrac23\), valor istius fractionis erit maximus pro \(2-3\mu+\mu f=0\), i. e. pro \(f=3-\tfrac2\mu\), unde ille fit \(=\frac4{9(1-\mu)}\), adeoque in hoc casu \(\lambda\) non maior quam \(\frac2{3\BareRoot{(1-\mu)}}\). Q~E.~S.

Ita e. g. pro \(\mu=\tfrac12\) certo \(\lambda\) nequit esse maior quam \(\BareRoot{\tfrac34}\), i. e. error probabilis superare nequit limitem \(0{,}8660254m\), cui in exemplo primo art. 9 aequalis inventus est. Porro facile e theoremate nostro concluditur, \(\mu\) non esse minorem quam \(\lambda\BareRoot{\tfrac13}\), quamdiu \(\lambda\) minor sit quam \(\BareRoot{\tfrac43}\), contra \(\mu\) non esse minorem quam \(1-\frac4{9\lambda\lambda}\), pro valore ipsius \(\lambda\) maiore quam \(\BareRoot{\tfrac43}\).

\Article{11}
Quum plura problemata infra tractanda etiam cum valore integralis \(\int x^4\varphi x.\mathrm{d}x\) nexa sint, operae pretium erit, eum pro quibusdam casibus speciali\SourceLeaf{017}bus evolvere. Denotabimus valorem huius integralis ab \(x=-\infty\) usque ad \(x=+\infty\) extensi per \(n^4\).

I. Pro \(\varphi x=\tfrac1{2a}\), quatenus \(x\) inter \(-a\) et \(+a\) continetur, habemus \(n^4=\tfrac15a^4=\tfrac95m^4\).

II. In casu secundo art. 6, ubi \(\varphi x=\frac{a\mp x}{aa}\), pro valoribus ipsius \(x\) inter \(0\) et \(\pm a\), fit \(n^4=\tfrac1{15}a^4=\tfrac{12}{5}m^4\).

III. In casu tertio, ubi
\[
\varphi x=\frac{e^{-\frac{xx}{hh}}}{a\BareRoot{\pi}}
\]
invenitur per ea, quae in commentatione supra citata exponuntur, \(n^4=\tfrac34h^4=3m^4\).

Ceterum demonstrari potest, valorem ipsius \(\frac{n^4}{m^4}\) certo non esse minorem quam \(\tfrac95\), si modo suppositio art. praec. locum habeat.

\Article{12}
Denotantibus \(x,x^{\prime},x^{\prime\prime}\) etc. indefinite errores observationum eiusdem generis ab invicem independentes, quorum probabilitates relativas exprimit praefixa characteristica \(\varphi\); nec non \(y\) functionem datam rationalem indeterminatarum \(x,x^{\prime},x^{\prime\prime}\) etc.: integrale multiplex (I)
\[
\int\varphi x.\varphi x^{\prime}.\varphi x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathrm{d}x.\mathrm{d}x^{\prime}.\mathrm{d}x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}
\]
extensum per omnes valores indeterminatarum \(x,x^{\prime},x^{\prime\prime}\), pro quibus valor ipsius \(y\) cadit intra limites datos \(0\) et \(\eta\), exprimet probabilitatem valoris ipsius \(y\) indefinite intra \(0\) et \(\eta\) siti. Manifesto hoc integrale erit functio ipsius \(\eta\), cuius differentiale statuemus \(=\psi\eta.\mathrm{d}\eta\), ita ut integrale ipsum fiat aequale integrali \(\int\psi\eta.\mathrm{d}\eta\) ab \(\eta=0\) incepto. Hoc pacto simul characteristica \(\psi\eta\) probabilitatem relativam cuiusvis valoris ipsius \(y\) exprimere censenda est. Quum \(x\) considerari possit tamquam functio indeterminatarum \(y,x^{\prime},x^{\prime\prime}\) etc., quam statuemus
\[
=f(y,x^{\prime},x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.})
\]
integrale (I) fiet
\[
\begin{aligned}
=\int\varphi.f(y,x^{\prime},x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}).\frac{\mathrm{d}f(y,x^{\prime},x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.})}{\mathrm{d}y}.{}\\
\varphi x^{\prime}.\varphi x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathrm{d}y.\mathrm{d}x^{\prime}.\mathrm{d}x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}
\end{aligned}
\]
ubi \(y\) extendi debet ab \(y=0\) usque ad \(y=\eta\), indeterminatae reliquae vero per omnes valores, quibus respondet valor realis ipsius \(f(y,x^{\prime},x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.})\). Hinc \SourceLeaf{018}colligitur
\[
\begin{aligned}
\psi y=\int\varphi.f(y,x^{\prime},x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}).\frac{\mathrm{d}f(y,x^{\prime},x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.})}{\mathrm{d}y}.{}\\
\varphi x^{\prime}.\varphi x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathrm{d}x^{\prime}.\mathrm{d}x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}
\end{aligned}
\]
integratione, in qua \(y\) tamquam constans considerari debet, extensa per omnes valores indeterminatarum \(x^{\prime},x^{\prime\prime}\) etc., qui ipsi \(f(y,x^{\prime},x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.})\) valorem realem conciliant.

\Article{13}
Ad hanc integrationem reipsa exsequendam cognitio functionis \(\varphi\) requireretur, quae plerumque incognita est: quin adeo, etiamsi haec functio cognita esset, in plerisque casibus integratio vires analyseos superaret. Quae quum ita sint, probabilitatem quidem singulorum valorum ipsius \(y\) assignare non poterimus: at secus res se habebit, si tantummodo desideratur valor medius ipsius \(y\), qui oritur ex integratione \(\int y\psi y.\mathrm{d}y\) per omnes valores ipsius \(y\), quos quidem assequi potest, extensa. Et quum manifesto pro omnibus valoribus, quos \(y\) assequi nequit, vel per naturam functionis, quam exprimit (e. g. pro negativis, si esset \(y=xx+x^{\prime}x^{\prime}+x^{\prime\prime}x^{\prime\prime}+\text{etc.}\)), vel ideo, quod erroribus ipsis \(x,x^{\prime},x^{\prime\prime}\) etc. certi limites sunt positi, statuere oporteat \(\psi y=0\), manifesto res perinde se habebit, si integratio illa extendatur per omnes valores reales ipsius \(y\), puta ab \(y=-\infty\) usque ad \(y=+\infty\). Iam integrale \(\int y\psi y.\mathrm{d}y\) inter limites determinatos, puta ab \(y=\eta\) usque ad \(y=\eta^{\prime}\) sumtum aequale est integrali
\[
\begin{aligned}
\int y\varphi.f(y,x^{\prime},x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.})\frac{\mathrm{d}f(y,x^{\prime},x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.})}{\mathrm{d}y}.{}\\
\varphi x^{\prime}.\varphi x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathrm{d}y.\mathrm{d}x^{\prime}.\mathrm{d}x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}
\end{aligned}
\]
integratione extensa ab \(y=\eta\) usque ad \(y=\eta^{\prime}\), atque per omnes valores indeterminatarum \(x^{\prime},x^{\prime\prime}\) etc., quibus respondet valor realis ipsius \(f(y,x^{\prime},x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.})\), sive quod idem est, valori integralis
\[
\int y\varphi x.\varphi x^{\prime}.\varphi x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathrm{d}x.\mathrm{d}x^{\prime}.\mathrm{d}x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}
\]
adhibendo in hac integratione pro \(y\) eius valorem per \(x,x^{\prime},x^{\prime\prime}\) etc. expressum, extendendoque eam per omnes harum indeterminatarum valores, quibus respondet valor ipsius \(y\) inter \(\eta\) et \(\eta^{\prime}\) situs. Hinc colligimus, integrale \(\int y\psi y.\mathrm{d}y\) per omnes valores ipsius \(y\), ab \(y=-\infty\) usque ad \(y=+\infty\) extensum obtineri ex integratione
\[
\int y\varphi x.\varphi x^{\prime}.\varphi x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathrm{d}x.\mathrm{d}x^{\prime}.\mathrm{d}x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}
\]

\SourceLeaf{019}per omnes valores reales ipsarum \(x,x^{\prime},x^{\prime\prime}\) etc. extensa, puta ab \(x=-\infty\) usque ad \(x=+\infty\), ab \(x^{\prime}=-\infty\) usque ad \(x^{\prime}=+\infty\) etc.

\Article{14}
Reducta itaque functione \(y\) ad formam aggregati talium partium
\[
Ax^\alpha x^{\prime}{}^\beta x^{\prime\prime}{}^\gamma\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}
\]
valor integralis \(\int y\psi y.\mathrm{d}y\) per omnes valores ipsius \(y\) extensi, seu valor medius ipsius \(y\), aequalis erit aggregato partium
\[
A\times\int x^\alpha\varphi x.\mathrm{d}x\times\int x^{\prime}{}^\beta\varphi x^{\prime}.\mathrm{d}x^{\prime}\times\int x^{\prime\prime}{}^\gamma\varphi x^{\prime\prime}.\mathrm{d}x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}
\]
ubi integrationes extendendae sunt ab \(x=-\infty\) usque ad \(x=+\infty\), ab \(x^{\prime}=-\infty\) usque ad \(x^{\prime}=+\infty\) etc.; sive quod eodem redit, aggregato partium quae oriuntur, dum pro singulis potestatibus \(x^\alpha,x^{\prime}{}^\beta,x^{\prime\prime}{}^\gamma\) etc. ipsarum valores medii substituuntur, cuius theorematis gravissimi veritas etiam ex aliis considerationibus facile derivari potuisset.

\Article{15}
Applicemus ea, quae in art. praec. exposuimus, ad casum specialem, ubi
\[
y=\frac{xx+x^{\prime}x^{\prime}+x^{\prime\prime}x^{\prime\prime}+\text{etc.}}{\sigma}
\]
denotante \(\sigma\) multitudinem partium in numeratore. Valor medius ipsius \(y\) hic illico invenitur \(=mm\), accipiendo characterem \(m\) in eadem significatione ac supra. Valor verus quidem ipsius \(y\) in casu determinato maior minorve evadere potest medio, perinde ac valor verus termini simplicis \(xx\): sed probabilitas quod valor fortuitus ipsius \(y\) a medio \(mm\) haud sensibiliter aberret, continuo magis ad certitudinem appropinquabit crescente multitudine \(\sigma\). Quod quo clarius eluceat, quum probabilitatem ipsam exacte determinare non sit in potestate, investigemus errorem medium metuendum, dum supponimus \(y=mm\). Manifesto per principia art. 6 hic error erit radix quadrata valoris medii functionis
\[
\left(\frac{xx+x^{\prime}x^{\prime}+x^{\prime\prime}x^{\prime\prime}+\text{etc.}}{\sigma}-mm\right)^2
\]
ad quem eruendum sufficit observare, valorem medium termini talis \(\frac{x^4}{\sigma\sigma}\) esse \(=\frac{n^4}{\sigma\sigma}\) (utendo charactere \(n\) in significatione art. 11), valorem medium autem termini \SourceLeaf{020}talis \(\frac{2xxx^{\prime}x^{\prime}}{\sigma\sigma}\) fieri \(=\frac{2m^4}{\sigma\sigma}\), unde facillime deducitur valor medius istius functionis
\[
=\frac{n^4-m^4}{\sigma}
\]

Hinc discimus, si copia satis magna errorum fortuitorum ab invicem independentium \(x,x^{\prime},x^{\prime\prime}\) etc. in promtu sit, magna certitudine inde peti posse valorem approximatum ipsius \(m\) per formulam
\[
m=\BareRoot{\frac{(xx+x^{\prime}x^{\prime}+x^{\prime\prime}x^{\prime\prime}+\text{etc.})}{\sigma}}
\]
erroremque medium in hac determinatione metuendum, respectu quadrati \(mm\), esse
\[
=\BareRoot{\frac{n^4-m^4}{\sigma}}
\]
Ceterum, quum posterior formula implicet quantitatem \(n\), si id tantum agitur, ut idea qualiscunque de gradu praecisionis istius determinationis formari possit, sufficiet, aliquam hypothesin respectu functionis \(\varphi\) amplecti. E. g. in hypothesi tertia art. 9, 11 iste error fit \(=mm\BareRoot{\frac2\sigma}\). Quod si minus arridet, valor approximatus ipsius \(n^4\) ex ipsis erroribus adiumento formulae
\[
\frac{x^4+x^{\prime}{}^4+x^{\prime\prime}{}^4+\text{etc.}}{\sigma}
\]
peti poterit. Generaliter autem affirmare possumus, praecisionem duplicatam in ista determinatione requirere errorum copiam quadruplicatam, sive pondus determinationis ipsi multitudini \(\sigma\) esse proportionale.

Prorsus simili modo, si observationum errores partem constantem involvunt, huius valor approximatus eo tutius e medio arithmetico multorum errorum colligi poterit, quo maior horum multitudo fuerit. Et quidem error medius in hac determinatione metuendus exprimetur per
\[
\BareRoot{\frac{mm-kk}{\sigma}}
\]
si \(k\) designat partem constantem ipsam atque \(m\) errorem medium observationum parte constante nondum purgatarum, sive simpliciter per \(\frac{m}{\BareRoot{\sigma}}\), si \(m\) denotat errorem medium observationum a parte constante liberatarum (v. art. 8).

\Article{16}
In artt. 12---15 supposuimus, errores \(x,x^{\prime},x^{\prime\prime}\) etc. ad idem observationum genus pertinere, ita ut singulorum probabilitates per eandem functionem expri\SourceLeaf{021}mantur. Sed sponte patet, disquisitionem generalem artt. 12---14 aeque facile ad casum generaliorem extendi, ubi probabilitates errorum \(x,x^{\prime},x^{\prime\prime}\) etc. per functiones diversas \(\varphi x,\varphi^{\prime}x^{\prime},\varphi^{\prime\prime}x^{\prime\prime}\) etc. exprimantur, i. e. ubi errores illi pertineant ad observationes praecisionis seu incertitudinis diversae. Supponamus, \(x\) esse errorem observationis talis, cuius error medius metuendus sit \(=m\); nec non \(x^{\prime},x^{\prime\prime}\) etc. esse errores aliarum observationum, quarum errores medii metuendi resp. sint \(m^{\prime},m^{\prime\prime}\) etc. Tunc valor medius aggregati \(xx+x^{\prime}x^{\prime}+x^{\prime\prime}x^{\prime\prime}+\text{etc.}\) erit \(mm+m^{\prime}m^{\prime}+m^{\prime\prime}m^{\prime\prime}+\text{etc.}\) Iam si aliunde constat, quantitates \(m,m^{\prime},m^{\prime\prime}\) etc. esse in ratione data, puta numeris \(1,\mu^{\prime},\mu^{\prime\prime}\) etc. resp. proportionales, valor medius expressionis
\[
\frac{xx+x^{\prime}x^{\prime}+x^{\prime\prime}x^{\prime\prime}+\text{etc.}}{1+\mu^{\prime}\mu^{\prime}+\mu^{\prime\prime}\mu^{\prime\prime}+\text{etc.}}
\]
erit \(=mm\). Si vero valorem eiusdem expressionis determinatum, prout fors errores \(x,x^{\prime},x^{\prime\prime}\) etc. offert, ipsi \(mm\) aequalem ponimus, error medius, cui haec determinatio obnoxia manet, simili ratione ut in art. praec. invenitur
\[
=\frac{\BareRoot{(n^4+n^{\prime}{}^4+n^{\prime\prime}{}^4+\text{etc.}-m^4-m^{\prime}{}^4-m^{\prime\prime}{}^4-\text{etc.})}}{1+\mu^{\prime}\mu^{\prime}+\mu^{\prime\prime}\mu^{\prime\prime}+\text{etc.}}
\]
ubi \(n^{\prime},n^{\prime\prime}\) etc. respectu observationum, ad quas pertinent errores \(x^{\prime},x^{\prime\prime}\) etc., idem denotare supponuntur, atque \(n\) respectu observationis primae. Quodsi itaque numeros \(n,n^{\prime},n^{\prime\prime}\) etc. ipsis \(m,m^{\prime},m^{\prime\prime}\) etc. proportionales supponere licet, error ille metuendus medius fit
\[
=\frac{\BareRoot{(n^4-m^4)}.\BareRoot{(1+\mu^{\prime}{}^4+\mu^{\prime\prime}{}^4+\text{etc.})}}{1+\mu^{\prime}\mu^{\prime}+\mu^{\prime\prime}\mu^{\prime\prime}+\text{etc.}}
\]

At haecce ratio, valorem approximatum ipsius \(m\) determinandi non est ea, quae maxime ad rem facit. Quod quo clarius ostendamus, consideremus expressionem generaliorem
\[
y=\frac{xx+\alpha^{\prime}x^{\prime}x^{\prime}+\alpha^{\prime\prime}x^{\prime\prime}x^{\prime\prime}+\text{etc.}}{1+\alpha^{\prime}\mu^{\prime}\mu^{\prime}+\alpha^{\prime\prime}\mu^{\prime\prime}\mu^{\prime\prime}+\text{etc.}}
\]
cuius valor medius quoque erit \(=mm\), quomodocunque eligantur coëfficientes \(\alpha^{\prime},\alpha^{\prime\prime}\) etc. Error autem medius metuendus, dum valorem determinatum ipsius \(y\), prout fors errores \(x,x^{\prime},x^{\prime\prime}\) etc. offert, ipsi \(mm\) aequalem supponimus, invenitur per principia supra tradita
\[
=\frac{\BareRoot{(n^4-m^4+\alpha^{\prime}\alpha^{\prime}(n^{\prime}{}^4-m^{\prime}{}^4)+\alpha^{\prime\prime}\alpha^{\prime\prime}(n^{\prime\prime}{}^4-m^{\prime\prime}{}^4)+\text{etc.})}}{1+\alpha^{\prime}\mu^{\prime}\mu^{\prime}+\alpha^{\prime\prime}\mu^{\prime\prime}\mu^{\prime\prime}+\text{etc.}}
\]

\SourceLeaf{022}Ut hic error medius fiat quam minimus, statuere oportebit
\[
\begin{aligned}
\alpha^{\prime}&=\frac{n^4-m^4}{n^{\prime}{}^4-m^{\prime}{}^4}.\mu^{\prime}\mu^{\prime}\\[4pt]
\alpha^{\prime\prime}&=\frac{n^4-m^4}{n^{\prime\prime}{}^4-m^{\prime\prime}{}^4}.\mu^{\prime\prime}\mu^{\prime\prime}\text{ etc.}
\end{aligned}
\]
Manifesto hi valores evolvi nequeunt, nisi insuper ratio quantitatum \(n,n^{\prime},n^{\prime\prime}\) etc. ad \(m,m^{\prime},m^{\prime\prime}\) etc. aliunde nota fuerit: qua cognitione exacta deficiente, saltem tutissimum videtur\footnote{Scilicet cognitionem quantitatum \(\mu^{\prime},\mu^{\prime\prime}\) etc. in eo solo casu in potestate esse concipimus, ubi per rei naturam errores \(x,x^{\prime},x^{\prime\prime}\) etc. ipsis \(1,\mu^{\prime},\mu^{\prime\prime}\) etc. proportionales, aeque probabiles censendi sunt, aut potius ubi
\[
\varphi x=\mu^{\prime}\varphi^{\prime}(\mu^{\prime}x)=\mu^{\prime\prime}\varphi^{\prime\prime}(\mu^{\prime\prime}x)\text{ etc.}
\]
}, illas his proportionales supponere (v. art. 11), unde prodeunt valores
\[
\alpha^{\prime}=\frac1{\mu^{\prime}\mu^{\prime}},\quad\alpha^{\prime\prime}=\frac1{\mu^{\prime\prime}\mu^{\prime\prime}}\text{ etc.}
\]
i. e. coëfficientes \(\alpha^{\prime},\alpha^{\prime\prime}\) etc. aequales statui debent ponderibus relativis observationum, ad quas pertinent errores \(x^{\prime},x^{\prime\prime}\) etc., assumto pondere observationis, ad quam pertinet error \(x\), pro unitate. Hoc pacto, designante ut supra \(\sigma\) multitudinem errorum propositorum, habebimus valorem medium expressionis
\[
\frac{xx+\alpha^{\prime}x^{\prime}x^{\prime}+\alpha^{\prime\prime}x^{\prime\prime}x^{\prime\prime}+\text{etc.}}{\sigma}
\]
\(=mm\), atque errorem medium metuendum, dum valorem fortuito determinatum huius expressionis pro valore vero ipsius \(mm\) adoptamus
\[
\frac{\BareRoot{(n^4+\alpha^{\prime}\alpha^{\prime}n^{\prime}{}^4+\alpha^{\prime\prime}\alpha^{\prime\prime}n^{\prime\prime}{}^4+\text{etc.}-\sigma m^4)}}{\sigma}
\]
et proin, siquidem licet, ipsas \(n,n^{\prime},n^{\prime\prime}\) etc. ipsis \(m,m^{\prime},m^{\prime\prime}\) proportionales supponere,
\[
\mathord{\cdot}=\BareRoot{\frac{n^4-m^4}{\sigma}}
\]
quae formula identica est cum ea, quam supra pro casu observationum eiusdem generis inveneramus.

\Article{17}
Si valor quantitatis, quae ab alia quantitate incognita pendet, per observa\SourceLeaf{023}tionem praecisione absoluta non gaudentem determinata est, valor incognitae hinc calculatus etiam errori obnoxius erit, sed nihil in hac determinatione arbitrio relinquitur. At si \textit{plures} quantitates ab eadem incognita pendentes per observationes haud absolute exactas innotuerunt, valorem incognitae vel per quamlibet harum observationum eruere possumus, vel per aliquam plurium observationum combinationem, quod infinitis modis diversis fieri potest. Quamquam vero valor incognitae tali modo prodiens errori semper obnoxius manet, tamen in alia combinatione maior, in alia minor error metuendus erit. Similiter res se habebit, si plures quantitates a pluribus incognitis simul pendentes sunt observatae: prout observationum multitudo multitudini incognitarum vel aequalis, vel hac minor vel maior fuerit, problema vel determinatum, vel indeterminatum, vel plus quam determinatum erit (generaliter saltem loquendo), et in casu tertio ad incognitarum determinationem observationes infinitis modis diversis combinari poterunt. E tali combinationum varietate eas eligere, quae maxime ad rem faciant, i. e. quae incognitarum valores erroribus minimis obnoxios suppeditent, problema sane est in applicatione matheseos ad philosophiam naturalem longe gravissimum.

In Theoria motus corporum coelestium ostendimus, quomodo valores incognitarum \textit{maxime probabiles} eruendi sint, si lex probabilitatis errorum observationum cognita sit; et quum haec lex natura sua in omnibus fere casibus hypothetica maneat, theoriam illam ad legem maxime plausibilem applicavimus, ubi probabilitas erroris \(x\) quantitati exponentiali \(e^{-hhxx}\) proportionalis supponitur, unde methodus a nobis dudum in calculis praesertim astronomicis, et nunc quidem a plerisque calculatoribus sub nomine methodi quadratorum minimorum usitata demanavit.

Postea ill. \textsc{Laplace}, rem alio modo aggressus, idem principium omnibus aliis etiamnum praeferendum esse docuit, quaecunque fuerit lex probabilitatis errorum, si modo observationum multitudo sit permagna. At pro multitudine observationum modica, res intacta mansit, ita ut si lex nostra hypothetica respuatur, methodus quadratorum minimorum eo tantum nomine prae aliis commendabilis habenda sit, quod calculorum concinnitati maxime est adaptata.

Geometris itaque gratum fore speramus, si in hac nova argumenti tractatione docuerimus, methodum quadratorum minimorum exhibere combinationem ex omnibus optimam. non quidem proxime, sed absolute, quaecunque fuerit lex probabilitatis errorum, quaecunque observationum multitudo, si modo notionem \SourceLeaf{024}erroris medii non ad mentem ill. \textsc{Laplace}, sed ita, ut in artt. 5 et 6 a nobis factum est, stabiliamus.

Ceterum expressis verbis hic praemonere convenit, in omnibus disquisitionibus sequentibus tantummodo de erroribus irregularibus atque a parte constante liberis sermonem esse, quum proprie ad perfectam artem observandi pertineat, omnes errorum constantium caussas summo studio amovere. Quaenam vero subsidia calculator tales observationes tractare suscipiens, quas ab erroribus constantibus non liberas esse iusta suspicio adest, ex ipso calculo probabilium petere possit, disquisitioni peculiari alia occasione promulgandae reservamus.

\Article{18}
\textsc{Problema.} \textit{Designante \(U\) functionem datam quantitatum incognitarum \(V,V^{\prime},V^{\prime\prime}\) etc., quaeritur error medius \(M\) in determinatione valoris ipsius \(U\) metuendus, si pro \(V,V^{\prime},V^{\prime\prime}\) etc. adoptentur non valores veri, sed ii, qui ex observationibus ab invicem independentibus, erroribus mediis \(m,m^{\prime},m^{\prime\prime}\) etc. resp. obnoxiis prodeunt.}

\textit{Sol.} Denotatis erroribus in valoribus observatis ipsarum \(V,V^{\prime},V^{\prime\prime}\) etc. per \(e,e^{\prime},e^{\prime\prime}\) etc., error inde redundans in valorem ipsius \(U\) exprimi poterit per functionem linearem
\[
\lambda e+\lambda^{\prime}e^{\prime}+\lambda^{\prime\prime}e^{\prime\prime}+\text{etc.}=E
\]
ubi \(\lambda,\lambda^{\prime},\lambda^{\prime\prime}\) etc. sunt valores quotientium differentialium \(\frac{\mathrm{d}U}{\mathrm{d}V},\frac{\mathrm{d}U}{\mathrm{d}V^{\prime}},\frac{\mathrm{d}U}{\mathrm{d}V^{\prime\prime}}\) etc. pro valoribus veris ipsarum \(V,V^{\prime},V^{\prime\prime}\) etc. siquidem observationes satis exactae sunt, ut errorum quadrata productaque negligere liceat. Hinc primo sequitur, quoniam observationum errores a partibus constantibus liberi supponuntur, valorem medium ipsius \(E\) esse \(=0\). Porro error medius in valore ipsius \(U\) metuendus erit radix quadrata e valore medio ipsius \(EE\), sive \(MM\) erit valor medius aggregati
\[
\begin{aligned}
\lambda\lambda ee+\lambda^{\prime}\lambda^{\prime}e^{\prime}e^{\prime}+\lambda^{\prime\prime}\lambda^{\prime\prime}e^{\prime\prime}e^{\prime\prime}+\text{etc.}{}\\
{}+2\lambda\lambda^{\prime}ee^{\prime}+2\lambda\lambda^{\prime\prime}ee^{\prime\prime}+2\lambda^{\prime}\lambda^{\prime\prime}e^{\prime}e^{\prime\prime}+\text{etc.}
\end{aligned}
\]
At valor medius ipsius \(\lambda\lambda ee\) fit \(\lambda\lambda mm\), valor medius ipsius \(\lambda^{\prime}\lambda^{\prime}e^{\prime}e^{\prime}\) fit \(=\lambda^{\prime}\lambda^{\prime}m^{\prime}m^{\prime}\) etc.; denique valores medii productorum \(2\lambda\lambda^{\prime}ee^{\prime}\) etc. omnes fiunt \(=0\). Hinc itaque colligimus
\[
M=\BareRoot{(\lambda\lambda mm+\lambda^{\prime}\lambda^{\prime}m^{\prime}m^{\prime}+\lambda^{\prime\prime}\lambda^{\prime\prime}m^{\prime\prime}m^{\prime\prime}+\text{etc.})}
\]

\SourceLeaf{025}\par
Huic solutioni quasdam annotationes adiicere conveniet.

I. Quatenus spectando observationum errores tamquam quantitates primi ordinis, quantitates ordinum altiorum negliguntur, in formula nostra pro \(\lambda,\lambda^{\prime},\lambda^{\prime\prime}\) etc. etiam valores eos quotientium \(\frac{\mathrm{d}U}{\mathrm{d}V}\) etc. adoptare licebit, qui prodeunt e valoribus observatis quantitatum \(V,V^{\prime},V^{\prime\prime}\) etc. Quoties \(U\) est functio linearis, manifesto nulla prorsus erit differentia.

II. Si loco errorum mediorum observationum, harum pondera introducere malumus, sint haec, secundum unitatem arbitrariam, resp. \(p,p^{\prime},p^{\prime\prime}\) etc., atque \(P\) pondus determinationis valoris ipsius \(U\) e valoribus observatis quantitatum \(V,V^{\prime},V^{\prime\prime}\) etc. prodeuntis. Ita habebimus
\[
P=\frac{1}{\dfrac{\lambda\lambda}{p}+\dfrac{\lambda^{\prime}\lambda^{\prime}}{p^{\prime}}+\dfrac{\lambda^{\prime\prime}\lambda^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}}
\]

III. Si \(T\) est functio alia data quantitatum \(V,V^{\prime},V^{\prime\prime}\) etc. atque, pro harum valoribus veris,
\[
\frac{\mathrm{d}T}{\mathrm{d}V}=\kappa,\quad\frac{\mathrm{d}T}{\mathrm{d}V^{\prime}}=\kappa^{\prime},\quad\frac{\mathrm{d}T}{\mathrm{d}V^{\prime\prime}}=\kappa^{\prime\prime}\text{ etc.}
\]
error in determinatione valoris ipsius \(T\), e valoribus observatis ipsarum \(V,V^{\prime},V^{\prime\prime}\) etc. petita, erit \(=\kappa e+\kappa^{\prime}e^{\prime}+\kappa^{\prime\prime}e^{\prime\prime}+\text{etc.},\ =E^{\prime}\), atque error medius in ista determinatione metuendus \(=\BareRoot{(\kappa\kappa mm+\kappa^{\prime}\kappa^{\prime}m^{\prime}m^{\prime}+\kappa^{\prime\prime}\kappa^{\prime\prime}m^{\prime\prime}m^{\prime\prime}+\text{etc.})}\). Errores \(E,E^{\prime}\) vero manifesto ab invicem iam non erunt independentes, valorque medius producti \(EE^{\prime}\). secus ac valor medius producti \(ee^{\prime}\), non erit \(=0\), sed \(=\kappa\lambda mm+\kappa^{\prime}\lambda^{\prime}m^{\prime}m^{\prime}+\kappa^{\prime\prime}\lambda^{\prime\prime}m^{\prime\prime}m^{\prime\prime}+\text{etc.}\)

IV. Problema nostrum etiam ad casum eum extendere licet, ubi valores quantitatum \(V,V^{\prime},V^{\prime\prime}\) etc. non immediate per observationes inveniuntur, sed quomodocunque ex observationum combinationibus derivantur, si modo singularum determinationes ab invicem sunt independentes, i. e. observationibus diversis superstructae: quoties autem haec conditio locum non habet, formula pro \(M\) erronea evaderet. E. g. si una alterave observatio, quae ad determinationem valoris ipsius \(V\) inserviit, etiam ad valorem ipsius \(V^{\prime}\) determinandum adhibita esset, errores \(e\) et \(e^{\prime}\) haud amplius ab invicem independentes forent, neque adeo producti \(ee^{\prime}\) valor medius \(=0\). Si vero in tali casu nexus quantitatum \(V,V^{\prime}\) cum observationibus simplicibus, e quibus deductae sunt, rite perpenditur, valor \SourceLeaf{026}medius producti \(ee^{\prime}\) adiumento annotationis III. assignari, atque sic formula pro \(M\) completa reddi poterit.

\Article{19}
Sint \(V,V^{\prime},V^{\prime\prime}\) etc. functiones incognitarum \(x,y,z\) etc., multitudo illarum \(=\pi\), multitudo incognitarum \(=\rho\), supponamusque, per observationes vel immediate vel mediate valores functionum inventos esse \(V=L,V^{\prime}=L^{\prime},V^{\prime\prime}=L^{\prime\prime}\) etc., ita tamen ut hae determinationes ab invicem fuerint independentes. Si \(\rho\) maior est quam \(\pi\), incognitarum evolutio manifesto fit problema indeterminatum; si \(\rho\) ipsi \(\pi\) aequalis est. singulae \(x,y,z\) etc. in formam functionum ipsarum \(V,V^{\prime},V^{\prime\prime}\) etc. redigi vel redactae concipi possunt, ita ut ex harum valoribus observatis valores istarum inveniri possint, simulque adiumento art. praec. praecisionem relativam singulis his determinationibus tribuendam assignare liceat; denique si \(\rho\) minor est quam \(\pi\), singulae \(x,y,z\) etc. infinitis modis diversis in formam functionum ipsarum \(V,V^{\prime},V^{\prime\prime}\) etc. redigi, adeoque illarum valores infinitis modis diversis erui poterunt. Quae determinationes exacte quidem quadrare deberent, si observationes praecisione absoluta gauderent; quod quum secus se habeat, alii modi alios valores suppeditabunt, nec minus determinationes e combinationibus diversis petitae inaequali praecisione instructae erunt.

Ceterum si in casu secundo vel tertio functiones \(V,V^{\prime},V^{\prime\prime}\) etc. ita comparatae essent, ut \(\pi-\rho+1\) ex ipsis, vel plures, tamquam functiones reliquarum spectare liceret, problema respectu posteriorum functionum etiamnum plus quam determinatum esset, respectu incognitarum \(x,y,z\) etc. autem indeterminatum; harum scilicet valores ne tunc quidem determinare liceret, quando valores functionum \(V,V^{\prime},V^{\prime\prime}\) etc. absolute exacti dati essent: sed hunc casum a disquisitione nostra excludemus.

Quoties \(V,V^{\prime},V^{\prime\prime}\) etc. per se non sunt functiones \textit{lineares} indeterminatarum suarum, hoc efficietur, si loco incognitarum primitivarum introducuntur ipsarum differentiae a valoribus approximatis. quos aliunde cognitos esse supponere licet. Errores medios in determinationibus \(V=L,V^{\prime}=L^{\prime},V^{\prime\prime}=L^{\prime\prime}\) etc. metuendos resp. denotabimus per \(m,m^{\prime},m^{\prime\prime}\) etc., determinationumque pondera per \(p,p^{\prime},p^{\prime\prime}\) etc., ita ut sit \(pmm=p^{\prime}m^{\prime}m^{\prime}=p^{\prime\prime}m^{\prime\prime}m^{\prime\prime}\) etc. Rationem, quam inter se tenent errores medii, cognitam supponemus, ita ut pondera, quorum unum ad lubitum accipi potest, sint nota. Denique statuemus

\SourceLeaf{027}
\[
\begin{aligned}
(V-L)\BareRoot{p}&=v,\quad(V^{\prime}-L^{\prime})\BareRoot{p^{\prime}}=v^{\prime},\\
(V^{\prime\prime}-L^{\prime\prime})\BareRoot{p^{\prime\prime}}&=v^{\prime\prime}\text{ etc.}
\end{aligned}
\]
Manifesto itaque res perinde se habebit, ac si observationes immediatae, aequali praecisione gaudentes, puta quarum error medius \(=m\BareRoot{p}=m^{\prime}\BareRoot{p^{\prime}}=m^{\prime\prime}\BareRoot{p^{\prime\prime}}\) etc., sive quibus pondus \(=1\) tribuitur, suppeditavissent
\[
v=0,\quad v^{\prime}=0,\quad v^{\prime\prime}=0\text{ etc.}
\]

\Article{20}
\textsc{Problema.} \textit{Designantibus \(v,v^{\prime},v^{\prime\prime}\) etc. functiones lineares indeterminatarum \(x,y,z\) etc. sequentes}
\[
\left.\begin{aligned}
v&=ax+by+cz+\text{etc.}+l\\
v^{\prime}&=a^{\prime}x+b^{\prime}y+c^{\prime}z+\text{etc.}+l^{\prime}\\
v^{\prime\prime}&=a^{\prime\prime}x+b^{\prime\prime}y+c^{\prime\prime}z+\text{etc.}+l^{\prime\prime}\text{ etc.}
\end{aligned}\right\}\quad\text{(I)}
\]
\textit{ex omnibus systematibus coëfficientium \(\kappa,\kappa^{\prime},\kappa^{\prime\prime}\) etc., qui indefinite dant}
\[
\kappa v+\kappa^{\prime}v^{\prime}+\kappa^{\prime\prime}v^{\prime\prime}+\text{etc.}=x-k
\]
\textit{ita ut \(k\) sit quantitas determinata i. e. ab \(x,y,z\) etc. independens, eruere id, pro quo \(\kappa\kappa+\kappa^{\prime}\kappa^{\prime}+\kappa^{\prime\prime}\kappa^{\prime\prime}+\text{etc.}\) nanciscatur valorem minimum.}

\textit{Solutio.} Statuamus
\[
\left.\begin{aligned}
av+a^{\prime}v^{\prime}+a^{\prime\prime}v^{\prime\prime}+\text{etc.}&=\xi\\
bv+b^{\prime}v^{\prime}+b^{\prime\prime}v^{\prime\prime}+\text{etc.}&=\eta\\
cv+c^{\prime}v^{\prime}+c^{\prime\prime}v^{\prime\prime}+\text{etc.}&=\zeta
\end{aligned}\right\}\quad\text{(II)}
\]
etc.: eruntque etiam \(\xi,\eta,\zeta\) etc. functiones lineares ipsarum \(x,y,z\) etc., puta
\[
\left.\begin{aligned}
\xi&=x\Sigma aa+y\Sigma ab+z\Sigma ac+\text{etc.}+\Sigma al\\
\eta&=x\Sigma ab+y\Sigma bb+z\Sigma bc+\text{etc.}+\Sigma bl\\
\zeta&=x\Sigma ac+y\Sigma bc+z\Sigma cc+\text{etc.}+\Sigma cl\text{ etc.}
\end{aligned}\right\}\quad\text{(III)}
\]
(ubi \(\Sigma aa\) denotat aggregatum \(aa+a^{\prime}a^{\prime}+a^{\prime\prime}a^{\prime\prime}+\text{etc.}\), ac perinde de reliquis) multitudoque ipsarum \(\xi,\eta,\zeta\) etc. multitudini indeterminatarum \(x,y,z\) etc. aequalis, puta \(=\rho\). Per eliminationem itaque elici poterit aequatio talis\footnote{Ratio, cur ad denotandos coëfficientes e tali eliminatione prodeuntes, hos potissimum characteres elegerimus, infra elucebit.}
\SourceLeaf{028}
\[
x=A+[\alpha\alpha]\xi+[\alpha\beta]\eta+[\alpha\gamma]\zeta+\text{etc.}
\]
in qua substituendo pro \(\xi,\eta,\zeta\) etc. valores earum ex III, aequatio identica prodire debet. Quare statuendo
\[
\left.\begin{aligned}
a[\alpha\alpha]+b[\alpha\beta]+c[\alpha\gamma]+\text{etc.}&=\alpha\\
a^{\prime}[\alpha\alpha]+b^{\prime}[\alpha\beta]+c^{\prime}[\alpha\gamma]+\text{etc.}&=\alpha^{\prime}\\
a^{\prime\prime}[\alpha\alpha]+b^{\prime\prime}[\alpha\beta]+c^{\prime\prime}[\alpha\gamma]+\text{etc.}&=\alpha^{\prime\prime}\text{ etc.}
\end{aligned}\right\}\quad\text{(IV)}
\]
necessario erit, indefinite
\[
\alpha v+\alpha^{\prime}v^{\prime}+\alpha^{\prime\prime}v^{\prime\prime}+\text{etc.}=x-A\quad\text{(V)}
\]
Haec aequatio docet, inter systemata valorum coëfficientium \(\kappa,\kappa^{\prime},\kappa^{\prime\prime}\) etc. certo etiam referendos esse hos \(\kappa=\alpha,\kappa^{\prime}=\alpha^{\prime},\kappa^{\prime\prime}=\alpha^{\prime\prime}\) etc., nec non, pro systemate quocunque, fieri debere indefinite
\[
(\kappa-\alpha)v+(\kappa^{\prime}-\alpha^{\prime})v^{\prime}+(\kappa^{\prime\prime}-\alpha^{\prime\prime})v^{\prime\prime}+\text{etc.}=A-k
\]
quae aequatio implicat sequentes
\[
\begin{aligned}
(\kappa-\alpha)a+(\kappa^{\prime}-\alpha^{\prime})a^{\prime}+(\kappa^{\prime\prime}-\alpha^{\prime\prime})a^{\prime\prime}+\text{etc.}&=0\\
(\kappa-\alpha)b+(\kappa^{\prime}-\alpha^{\prime})b^{\prime}+(\kappa^{\prime\prime}-\alpha^{\prime\prime})b^{\prime\prime}+\text{etc.}&=0\\
(\kappa-\alpha)c+(\kappa^{\prime}-\alpha^{\prime})c^{\prime}+(\kappa^{\prime\prime}-\alpha^{\prime\prime})c^{\prime\prime}+\text{etc.}&=0\text{ etc.}
\end{aligned}
\]
Multiplicando has aequationes resp. per \([\alpha\alpha],[\alpha\beta],[\alpha\gamma]\) etc., et addendo, obtinemus propter (IV)
\[
(\kappa-\alpha)\alpha+(\kappa^{\prime}-\alpha^{\prime})\alpha^{\prime}+(\kappa^{\prime\prime}-\alpha^{\prime\prime})\alpha^{\prime\prime}+\text{etc.}=0
\]
sive quod idem est
\[
\begin{aligned}
&\kappa\kappa+\kappa^{\prime}\kappa^{\prime}+\kappa^{\prime\prime}\kappa^{\prime\prime}+\text{etc.}\\
&=\alpha\alpha+\alpha^{\prime}\alpha^{\prime}+\alpha^{\prime\prime}\alpha^{\prime\prime}+\text{etc.}{}\\
&\quad+(\kappa-\alpha)^2+(\kappa^{\prime}-\alpha^{\prime})^2+(\kappa^{\prime\prime}-\alpha^{\prime\prime})^2+\text{etc.}
\end{aligned}
\]
unde patet, aggregatum \(\kappa\kappa+\kappa^{\prime}\kappa^{\prime}+\kappa^{\prime\prime}\kappa^{\prime\prime}+\text{etc.}\) valorem minimum obtinere, si statuatur \(\kappa=\alpha,\kappa^{\prime}=\alpha^{\prime},\kappa^{\prime\prime}=\alpha^{\prime\prime}\) etc. Q.~E.~I.

Ceterum hic valor minimus ipse sequenti modo eruitur. Aequatio (V) docet, esse
\SourceLeaf{029}
\[
\begin{aligned}
\alpha a+\alpha^{\prime}a^{\prime}+\alpha^{\prime\prime}a^{\prime\prime}+\text{etc.}&=1\\
\alpha b+\alpha^{\prime}b^{\prime}+\alpha^{\prime\prime}b^{\prime\prime}+\text{etc.}&=0\\
\alpha c+\alpha^{\prime}c^{\prime}+\alpha^{\prime\prime}c^{\prime\prime}+\text{etc.}&=0\text{ etc.}
\end{aligned}
\]
Multiplicando has aequationes resp. per \([\alpha\alpha],[\alpha\beta],[\alpha\gamma]\) etc. et addendo, protinus habemus adiumento aequationum (IV)
\[
\alpha\alpha+\alpha^{\prime}\alpha^{\prime}+\alpha^{\prime\prime}\alpha^{\prime\prime}+\text{etc.}=[\alpha\alpha]
\]

\Article{21}
Quum observationes suppeditaverint aequationes (proxime veras) \(v=0,v^{\prime}=0,v^{\prime\prime}=0\) etc., ad valorem incognitae \(x\) inde eliciendum combinatio illarum aequationum talis
\[
\kappa v+\kappa^{\prime}v^{\prime}+\kappa^{\prime\prime}v^{\prime\prime}+\text{etc.}=0
\]
adhibenda est, quae ipsi \(x\) coëfficientem \(1\) conciliet, incognitasque reliquas \(y,z\) etc. eliminet; cui determinationi per art. 18 pondus
\[
=\frac1{\kappa\kappa+\kappa^{\prime}\kappa^{\prime}+\kappa^{\prime\prime}\kappa^{\prime\prime}+\text{etc.}}
\]
tribuendum erit. Ex art. praec. itaque sequitur, determinationem maxime idoneam eam fore, ubi statuatur \(\kappa=\alpha,\kappa^{\prime}=\alpha^{\prime},\kappa^{\prime\prime}=\alpha^{\prime\prime}\) etc. Hoc pacto \(x\) obtinet valorem \(A\), manifestoque idem valor etiam (absque cognitione multiplicatorum \(\alpha,\alpha^{\prime},\alpha^{\prime\prime}\) etc.) protinus per eliminationem ex aequationibus \(\xi=0,\eta=0,\zeta=0\) etc. elici potest. Pondus huic determinationi tribuendum erit \(=\frac1{[\alpha\alpha]}\), sive error medius in ipsa metuendus
\[
=m\BareRoot{p[\alpha\alpha]}=m^{\prime}\BareRoot{p^{\prime}[\alpha\alpha]}=m^{\prime\prime}\BareRoot{p^{\prime\prime}[\alpha\alpha]}\text{ etc.}
\]

Prorsus simili modo determinatio maxime idonea incognitarum reliquarum \(y,z\) etc. eosdem valores ipsis conciliabit, qui per eliminationem ex iisdem aequationibus \(\xi=0,\eta=0,\zeta=0\) etc. prodeunt.

Denotando aggregatum indefinitum \(vv+v^{\prime}v^{\prime}+v^{\prime\prime}v^{\prime\prime}\text{ etc.}\), sive quod idem est hoc
\[
p(V-L)^2+p^{\prime}(V^{\prime}-L^{\prime})^2+p^{\prime\prime}(V^{\prime\prime}-L^{\prime\prime})^2+\text{etc.}
\]

\SourceLeaf{030}per \(\Omega\), patet, \(2\xi,2\eta,2\zeta\) etc. esse quotientes differentiales partiales functionis \(\Omega\), puta
\[
2\xi=\frac{\mathrm{d}\Omega}{\mathrm{d}x},\quad2\eta=\frac{\mathrm{d}\Omega}{\mathrm{d}y},\quad2\zeta=\frac{\mathrm{d}\Omega}{\mathrm{d}z}\text{ etc.}
\]
Quapropter valores incognitarum ex observationum combinatione maxime idonea prodeuntes, quos \textit{valores maxime plausibiles} commode vocare possumus, identici erunt cum iis, per quos \(\Omega\) valorem minimum obtinet. Iam \(V-L\) indefinite exprimit differentiam inter valorem computatum et observatum. Valores itaque incognitarum maxime plausibiles iidem erunt, qui summam quadratorum differentiarum inter quantitatum \(V,V^{\prime},V^{\prime\prime}\) etc. valores observatos et computatos, per observationum pondera multiplicatorum, minimam efficiunt, quod principium in \textit{Theoria Motus Corporum Coelestium} longe alia via stabiliveramus. Et si insuper praecisio relativa singularum determinationum assignanda est, per eliminationem indefinitam ex aequationibus (III) ipsas \(x,y,z\) etc. in tali forma exhibere oportet:
\[
\left.\begin{aligned}
x&=A+[\alpha\alpha]\xi+[\alpha\beta]\eta+[\alpha\gamma]\zeta+\text{etc.}\\
y&=B+[\beta\alpha]\xi+[\beta\beta]\eta+[\beta\gamma]\zeta+\text{etc.}\\
z&=C+[\gamma\alpha]\xi+[\gamma\beta]\eta+[\gamma\gamma]\zeta+\text{etc.}
\end{aligned}\right\}\quad\text{(VII)}
\]
\begin{center}etc.\end{center}
quo pacto valores maxime plausibiles incognitarum \(x,y,z\) etc. erunt resp. \(A,B,C\) etc., atque pondera his determinationibus tribuenda \(\frac1{[\alpha\alpha]},\frac1{[\beta\beta]},\frac1{[\gamma\gamma]}\) etc., sive errores medii in ipsis metuendi
\[
\begin{aligned}
\text{pro }x\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,&m\BareRoot{p[\alpha\alpha]}=m^{\prime}\BareRoot{p^{\prime}[\alpha\alpha]}=m^{\prime\prime}\BareRoot{p^{\prime\prime}[\alpha\alpha]}\text{ etc.}\\
\text{pro }y\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,&m\BareRoot{p[\beta\beta]}=m^{\prime}\BareRoot{p^{\prime}[\beta\beta]}=m^{\prime\prime}\BareRoot{p^{\prime\prime}[\beta\beta]}\text{ etc.}\\
\text{pro }z\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,&m\BareRoot{p[\gamma\gamma]}=m^{\prime}\BareRoot{p^{\prime}[\gamma\gamma]}=m^{\prime\prime}\BareRoot{p^{\prime\prime}[\gamma\gamma]}\text{ etc.}
\end{aligned}
\]
\begin{center}etc.\end{center}
quod convenit cum iis, quae in \textit{Theoria Motus Corporum Coelestium} docuimus.

\Article{22}
De casu omnium simplicissimo, simul vero frequentissimo, ubi unica incognita adest, atque \(V=x,V^{\prime}=x,V^{\prime\prime}=x\) etc., paucis seorsim agere conveniet. Erit scilicet \(a=\BareRoot{p},a^{\prime}=\BareRoot{p^{\prime}},a^{\prime\prime}=\BareRoot{p^{\prime\prime}}\) etc., \(l=-L\BareRoot{p},l^{\prime}=-L^{\prime}\BareRoot{p^{\prime}},l^{\prime\prime}=-L^{\prime\prime}\BareRoot{p^{\prime\prime}}\) etc., et proin
\SourceLeaf{031}
\[
\xi=(p+p^{\prime}+p^{\prime\prime}+\text{etc.})x-(pL+p^{\prime}L^{\prime}+p^{\prime\prime}L^{\prime\prime}+\text{etc.})
\]
Hinc porro
\[
\begin{aligned}
\relax[\alpha\alpha]&=\frac1{p+p^{\prime}+p^{\prime\prime}+\text{etc.}}\\[6pt]
A&=\frac{pL+p^{\prime}L^{\prime}+p^{\prime\prime}L^{\prime\prime}+\text{etc.}}{p+p^{\prime}+p^{\prime\prime}+\text{etc.}}
\end{aligned}
\]
Si itaque e pluribus observationibus inaequali praecisione gaudentibus, et quarum pondera resp. sunt \(p,p^{\prime},p^{\prime\prime}\) etc., valor eiusdem quantitatis inventus est e prima \(=L\), e secunda \(=L^{\prime}\), e tertia \(=L^{\prime\prime}\) etc., huius valor maxime plausibilis erit
\[
=\frac{pL+p^{\prime}L^{\prime}+p^{\prime\prime}L^{\prime\prime}+\text{etc.}}{p+p^{\prime}+p^{\prime\prime}+\text{etc.}}
\]
pondusque huius determinationis \(=p+p^{\prime}+p^{\prime\prime}\text{ etc.}\) Si omnes observationes aequali praecisione gaudent, valor maxime plausibilis erit
\[
=\frac{L+L^{\prime}+L^{\prime\prime}+\text{etc.}}{\pi}
\]
i. e. aequalis medio arithmetico valorum observatorum, huiusque determinationis pondus \(=\pi\), accepto pondere observationum pro unitate.
\par\nobreak\medskip\centerline{\rule{.25\linewidth}{.3pt}}

\clearpage
\pdfbookmark[0]{Theoria combinationis observationum. Pars posterior}{orig-theoria-posterior}\hypertarget{orig-theoria-posterior}{}\zlabel{orig-theoria-posterior}
\thispagestyle{empty}
\SourceLeaf{032}
\begin{center}
\vspace*{2em}
{\Large THEORIA\par}
\bigskip
{\Large\bfseries COMBINATIONIS OBSERVATIONUM\par}
\bigskip
{\large ERRORIBUS MINIMIS OBNOXIAE\par}
\bigskip
{\large\textsc{Pars Posterior}\par}
\bigskip
AUCTORE\par
\bigskip
{\large CAROLO FRIDERICO GAUSS\par}
\bigskip
{\small SOCIETATI REGIAE SCIENTIARUM EXHIBITA 1823. FEBR. 2.\par}
\bigskip
\rule{.22\linewidth}{.3pt}\par
\bigskip
Commentationes societatis regiae scientiarum Gottingensis recentiores.
\mbox{Vol.~\textsc{v}.}
\par\medskip
Gottingae MDCCCXXIII.
\par\bigskip
\rule{.22\linewidth}{.3pt}
\end{center}
\clearpage
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{orig-theoria-posterior-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}

\SourceLeaf{034}
\begin{center}
{\large THEORIA\par}
\medskip
{\Large\bfseries COMBINATIONIS OBSERVATIONUM\par}
\medskip
{\large ERRORIBUS MINIMIS OBNOXIAE.\par}
\medskip
{\large\textsc{Pars Posterior.}\par}
\medskip
\rule{.22\linewidth}{.3pt}
\end{center}
\Article{23}
Plures adhuc supersunt disquisitiones, per quas theoria praecedens tum illustrabitur tum ampliabitur.

Ante omnia investigare oportet, num negotium eliminationis, cuius adiumento indeterminatae \(x,y,z\) etc. per \(\xi,\eta,\zeta\) etc. exprimendae sunt, semper sit possibile. Quum multitudo illarum multitudini harum aequalis sit, e theoria eliminationis in aequationibus linearibus constat, illam eliminationem. si \(\xi,\eta,\zeta\) etc. ab invicem independentes sint, certo possibilem fore; sin minus, impossibilem. Supponamus aliquantisper, \(\xi,\eta,\zeta\) etc. non esse ab invicem independentes. sed exstare inter ipsas aequationem identicam
\[
0=F\xi+G\eta+H\zeta+\text{etc.}+K
\]
Habebimus itaque
\[
\begin{aligned}
F\Sigma aa+G\Sigma ab+H\Sigma ac+\text{etc.}&=0\\
F\Sigma ab+G\Sigma bb+H\Sigma bc+\text{etc.}&=0\\
F\Sigma ac+G\Sigma bc+H\Sigma cc+\text{etc.}&=0
\end{aligned}
\]
etc., nec non
\[
F\Sigma al+G\Sigma bl+H\Sigma cl+\text{etc.}=-K
\]
\par\SourceLeaf{035}
Statuendo porro
\[
\left.\begin{aligned}
aF+bG+cH+\text{etc.}&=\theta\\
a^{\prime}F+b^{\prime}G+c^{\prime}H+\text{etc.}&=\theta^{\prime}\\
a^{\prime\prime}F+b^{\prime\prime}G+c^{\prime\prime}H+\text{etc.}&=\theta^{\prime\prime}
\end{aligned}\right\}\quad\text{(I)}
\]
etc., eruitur
\[
\begin{aligned}
a\theta+a^{\prime}\theta^{\prime}+a^{\prime\prime}\theta^{\prime\prime}+\text{etc.}&=0\\
b\theta+b^{\prime}\theta^{\prime}+b^{\prime\prime}\theta^{\prime\prime}+\text{etc.}&=0\\
c\theta+c^{\prime}\theta^{\prime}+c^{\prime\prime}\theta^{\prime\prime}+\text{etc.}&=0
\end{aligned}
\]
etc., nec non
\[
l\theta+l^{\prime}\theta^{\prime}+l^{\prime\prime}\theta^{\prime\prime}+\text{etc.}=-K
\]
Multiplicando itaque aequationes (I) resp. per \(\theta,\theta^{\prime},\theta^{\prime\prime}\) etc., et addendo, obtinemus:
\[
0=\theta\theta+\theta^{\prime}\theta^{\prime}+\theta^{\prime\prime}\theta^{\prime\prime}+\text{etc.}
\]
quae aequatio manifesto consistere nequit, nisi simul fuerit \(\theta=0,\allowbreak\theta^{\prime}=0,\allowbreak\theta^{\prime\prime}=0\) etc. Hinc primo colligimus, necessario esse debere \(K=0\). Dein aequationes (I) docent, functiones \(v,v^{\prime},v^{\prime\prime}\) etc. ita comparatas esse, ut ipsarum valores non mutentur, si valores quantitatum \(x,y,z\) etc. capiant incrementa vel decrementa ipsis \(F,G,H\) etc. resp. proportionalia, idemque manifesto de functionibus \(V,V^{\prime},V^{\prime\prime}\) etc. valebit. Suppositio itaque consistere nequit, nisi in casu tali, ubi vel e valoribus exactis quantitatum \(V,V^{\prime},V^{\prime\prime}\) etc. valores incognitarum \(x,y,z\) etc. determinare impossibile fuisset, i. e. ubi problema natura sua fuisset indeterminatum, quem casum a disquisitione nostra exclusimus.
\Article{24}
Denotemus per \(\beta,\beta^{\prime},\beta^{\prime\prime}\) etc. multiplicatores, qui eandem relationem habent ad indeterminatam \(y\), quam habent \(\alpha,\alpha^{\prime},\alpha^{\prime\prime}\) etc. ad \(x\), puta sit
\[
\begin{aligned}
a[\beta\alpha]+b[\beta\beta]+c[\beta\gamma]+\text{etc.}&=\beta\\
a^{\prime}[\beta\alpha]+b^{\prime}[\beta\beta]+c^{\prime}[\beta\gamma]+\text{etc.}&=\beta^{\prime}\\
a^{\prime\prime}[\beta\alpha]+b^{\prime\prime}[\beta\beta]+c^{\prime\prime}[\beta\gamma]+\text{etc.}&=\beta^{\prime\prime}
\end{aligned}
\]
etc., ita ut fiat indefinite
\[
\beta v+\beta^{\prime}v^{\prime}+\beta^{\prime\prime}v^{\prime\prime}+\text{etc.}=y-B
\]
\par\SourceLeaf{036}
Perinde sint \(\gamma,\gamma^{\prime},\gamma^{\prime\prime}\) etc. multiplicatores similes respectu indeterminatae \(z\), puta
\[
\begin{aligned}
a[\gamma\alpha]+b[\gamma\beta]+c[\gamma\gamma]+\text{etc.}&=\gamma\\
a^{\prime}[\gamma\alpha]+b^{\prime}[\gamma\beta]+c^{\prime}[\gamma\gamma]+\text{etc.}&=\gamma^{\prime}\\
a^{\prime\prime}[\gamma\alpha]+b^{\prime\prime}[\gamma\beta]+c^{\prime\prime}[\gamma\gamma]+\text{etc.}&=\gamma^{\prime\prime}
\end{aligned}
\]
etc., ita ut fiat indefinite
\[
\gamma v+\gamma^{\prime}v^{\prime}+\gamma^{\prime\prime}v^{\prime\prime}+\text{etc.}=z-C
\]
et sic porro. Hoc pacto, perinde ut iam in art. 20 inveneramus
\[
\Sigma\alpha a=1,\quad\Sigma\alpha b=0,\quad\Sigma\alpha c=0,\quad\text{etc., nec non}\quad\Sigma\alpha l=-A
\]
etiam habebimus
\[
\begin{aligned}
\Sigma\beta a&=0,\quad\Sigma\beta b=1,\quad\Sigma\beta c=0,\quad\text{etc., atque}\quad\Sigma\beta l=-B\\
\Sigma\gamma a&=0,\quad\Sigma\gamma b=0,\quad\Sigma\gamma c=1,\quad\text{etc., atque}\quad\Sigma\gamma l=-C
\end{aligned}
\]
et sic porro. Nec minus, quemadmodum in art. 20 prodiit \(\Sigma\alpha\alpha=[\alpha\alpha]\), etiam erit
\[
\Sigma\beta\beta=[\beta\beta],\quad\Sigma\gamma\gamma=[\gamma\gamma]\quad\text{etc.}
\]
Multiplicando porro valores ipsorum \(\alpha,\alpha^{\prime},\alpha^{\prime\prime}\) etc. (art. 20. IV) resp. per \(\beta,\beta^{\prime},\beta^{\prime\prime}\) etc., et addendo, obtinemus
\[
\alpha\beta+\alpha^{\prime}\beta^{\prime}+\alpha^{\prime\prime}\beta^{\prime\prime}\quad\text{etc.}=[\alpha\beta],\quad\text{sive}\quad\Sigma\alpha\beta=[\alpha\beta]
\]
Multiplicando autem valores ipsorum \(\beta,\beta^{\prime},\beta^{\prime\prime}\) etc. resp. per \(\alpha,\alpha^{\prime},\alpha^{\prime\prime}\) etc., et addendo, perinde prodit
\[
\alpha\beta+\alpha^{\prime}\beta^{\prime}+\alpha^{\prime\prime}\beta^{\prime\prime}+\text{etc.}=[\beta\alpha],\quad\text{adeoque}\quad[\alpha\beta]=[\beta\alpha]
\]
Prorsus simili modo eruitur
\[
[\alpha\gamma]=[\gamma\alpha]=\Sigma\alpha\gamma,\quad[\beta\gamma]=[\gamma\beta]=\Sigma\beta\gamma\quad\text{etc.}
\]
\Article{25}
Denotemus porro per \(\lambda,\lambda^{\prime},\lambda^{\prime\prime}\) etc. valores functionum \(v,v^{\prime},v^{\prime\prime}\) etc., qui prodeunt, dum pro \(x,y,z\) etc. ipsarum valores maxime plausibiles \(A,B,C\) etc. substituuntur, puta

\SourceLeaf{037}
\[
\begin{aligned}
aA+bB+cC+\text{etc.}+l&=\lambda\\
a^{\prime}A+b^{\prime}B+c^{\prime}C+\text{etc.}+l^{\prime}&=\lambda^{\prime}\\
a^{\prime\prime}A+b^{\prime\prime}B+c^{\prime\prime}C+\text{etc.}+l^{\prime\prime}&=\lambda^{\prime\prime}
\end{aligned}
\]
etc.; statuamus praeterea
\[
\lambda\lambda+\lambda^{\prime}\lambda^{\prime}+\lambda^{\prime\prime}\lambda^{\prime\prime}+\text{etc.}=M
\]
ita ut sit \(M\) valor functionis \(\Omega\) valoribus maxime plausibilibus indeterminatarum respondens, adeoque per ea, quae in art. 20 demonstravimus, valor minimus huius functionis. Hinc erit \(a\lambda+a^{\prime}\lambda^{\prime}+a^{\prime\prime}\lambda^{\prime\prime}+\text{etc.}\) valor ipsius \(\xi\), valoribus \(x=A,\allowbreak y=B,\allowbreak z=C\) etc. respondens, adeoque \(=0\), i. e. habebimus
\[
\Sigma a\lambda=0
\]
et perinde fiet
\[
\begin{aligned}
&\Sigma b\lambda=0,\quad\Sigma c\lambda=0\quad\text{etc.;}\\
&\text{nec non}\quad\Sigma\alpha\lambda=0,\quad\Sigma\beta\lambda=0,\quad\Sigma\gamma\lambda=0\quad\text{etc.}
\end{aligned}
\]
Denique multiplicando expressiones ipsarum \(\lambda,\lambda^{\prime},\lambda^{\prime\prime}\) etc. per \(\lambda,\lambda^{\prime},\lambda^{\prime\prime}\) etc. resp., et addendo, obtinemus \(l\lambda+l^{\prime}\lambda^{\prime}+l^{\prime\prime}\lambda^{\prime\prime}+\text{etc.}=\lambda\lambda+\lambda^{\prime}\lambda^{\prime}+\lambda^{\prime\prime}\lambda^{\prime\prime}+\text{etc.}\), sive
\[
\Sigma l\lambda=M
\]
\Article{26}
Substituendo in aequatione \(v=ax+by+cz+\text{etc.}+l\), pro \(x,y,z\) etc. expressiones VII. art. 21, prodibit, adhibitis reductionibus ex praecedentibus obviis,
\[
v=\alpha\xi+\beta\eta+\gamma\zeta+\text{etc.}+\lambda
\]
et perinde erit indefinite
\[
\begin{aligned}
v^{\prime}&=\alpha^{\prime}\xi+\beta^{\prime}\eta+\gamma^{\prime}\zeta+\text{etc.}+\lambda^{\prime}\\
v^{\prime\prime}&=\alpha^{\prime\prime}\xi+\beta^{\prime\prime}\eta+\gamma^{\prime\prime}\zeta+\text{etc.}+\lambda^{\prime\prime}
\end{aligned}
\]
etc. Multiplicando vel has aequationes, vel aequationes I art. 20 resp. per \(\lambda,\lambda^{\prime},\lambda^{\prime\prime}\) etc., et addendo, discimus esse indefinite
\[
\lambda v+\lambda^{\prime}v^{\prime}+\lambda^{\prime\prime}v^{\prime\prime}+\text{etc.}=M
\]
\SourceLeaf{038}
\Article{27}
Functio \(\Omega\) indefinite in pluribus formis exhiberi potest, quas evolvere operae pretium erit. Ac primo quidem quadrando aequationes I art. 20 et addendo, statim fit
\[
\begin{aligned}
\Omega={}&xx\Sigma aa+yy\Sigma bb+zz\Sigma cc+\text{etc.}\\
&+2xy\Sigma ab+2xz\Sigma ac+2yz\Sigma bc+\text{etc.}\\
&+2x\Sigma al+2y\Sigma bl+2z\Sigma cl+\text{etc.}+\Sigma ll
\end{aligned}
\]
quae est forma \textit{prima}.

Multiplicando easdem aequationes resp. per \(v,v^{\prime},v^{\prime\prime}\) etc., et addendo, obtinemus:
\[
\Omega=\xi x+\eta y+\zeta z+\text{etc.}+lv+l^{\prime}v^{\prime}+l^{\prime\prime}v^{\prime\prime}+\text{etc.}
\]
atque hinc, substituendo pro \(v,v^{\prime},v^{\prime\prime}\) etc. expressiones in art. praec. traditas,
\[
\Omega=\xi x+\eta y+\zeta z+\text{etc.}-A\xi-B\eta-C\zeta-\text{etc.}+M
\]
sive
\[
\Omega=\xi(x-A)+\eta(y-B)+\zeta(z-C)+\text{etc.}+M
\]
quae est forma \textit{secunda}.

Substituendo in forma secunda pro \(x-A,y-B,z-C\) etc. expressiones VII. art. 21, obtinemus formam \textit{tertiam}:
\[
\begin{aligned}
\Omega={}&[\alpha\alpha]\xi\xi+[\beta\beta]\eta\eta+[\gamma\gamma]\zeta\zeta+\text{etc.}\\
&+2[\alpha\beta]\xi\eta+2[\alpha\gamma]\xi\zeta+2[\beta\gamma]\eta\zeta+\text{etc.}+M
\end{aligned}
\]
His adiungi potest forma \textit{quarta}, ex forma tertia atque formulis art. praec. sponte demanans:
\[
\Omega=(v-\lambda)^2+(v^{\prime}-\lambda^{\prime})^2+(v^{\prime\prime}-\lambda^{\prime\prime})^2+\text{etc.}+M,\quad\text{sive}
\]
\[
\Omega=M+\Sigma(v-\lambda)^2
\]
quae forma conditionem minimi directe ob oculos sistit.
\Article{28}
Sint \(e,e^{\prime},e^{\prime\prime}\) etc. errores in observationibus, quae dederunt \(V=L,\allowbreak V^{\prime}=L^{\prime}\quad V^{\prime\prime}=L^{\prime\prime}\) etc., commissi, i. e. sint valores veri functionum \(V,V^{\prime},V^{\prime\prime}\) etc. resp. \(L-e,L^{\prime}-e^{\prime},L^{\prime\prime}-e^{\prime\prime}\) etc. adeoque valores veri ipsarum \(v,v^{\prime},v^{\prime\prime}\) etc. resp. \(-e\BareRoot{p},\allowbreak-e^{\prime}\BareRoot{p^{\prime}},\allowbreak-e^{\prime\prime}\BareRoot{p^{\prime\prime}}\) etc. Hinc valor verus ipsius \(x\) erit
\SourceLeaf{039}
\[
=A-\alpha e\BareRoot{p}-\alpha^{\prime}e^{\prime}\BareRoot{p^{\prime}}-\alpha^{\prime\prime}e^{\prime\prime}\BareRoot{p^{\prime\prime}}-\text{etc.}
\]
sive error valoris ipsius \(x\), in determinatione maxime idonea commissus, quem per \(Ex\) denotare convenit,
\[
=\alpha e\BareRoot{p}+\alpha^{\prime}e^{\prime}\BareRoot{p^{\prime}}+\alpha^{\prime\prime}e^{\prime\prime}\BareRoot{p^{\prime\prime}}+\text{etc.}
\]
Perinde error valoris ipsius \(y\) in determinatione maxime idonea commissus, quem per \(Ey\) denotabimus, erit
\[
=\beta e\BareRoot{p}+\beta^{\prime}e^{\prime}\BareRoot{p^{\prime}}+\beta^{\prime\prime}e^{\prime\prime}\BareRoot{p^{\prime\prime}}+\text{etc.}
\]
Valor medius quadrati \((Ex)^2\) invenitur
\[
=mmp(\alpha\alpha+\alpha^{\prime}\alpha^{\prime}+\alpha^{\prime\prime}\alpha^{\prime\prime}+\text{etc.})=mmp[\alpha\alpha]
\]
valor medius quadrati \((Ey)^2\) perinde \(=mmp[\beta\beta]\) etc., ut iam supra docuimus. Iam vero etiam valorem medium \textit{producti} \(Ex.Ey\) assignare licet, quippe qui invenitur
\[
=mmp(\alpha\beta+\alpha^{\prime}\beta^{\prime}+\alpha^{\prime\prime}\beta^{\prime\prime}+\text{etc.})=mmp[\alpha\beta]
\]
Concinne haec ita quoque exprimi possunt. Valores medii quadratorum \((Ex)^2,(Ey)^2\) etc. resp. aequales sunt productis ex \(\frac12mmp\) in quotientes differentialium partialium secundi ordinis
\[
\frac{dd\Omega}{d\xi^2},\quad\frac{dd\Omega}{d\eta^2}\quad\text{etc.}
\]
valorque medius producti talis, ut \(Ex.Ey\), aequalis est producto ex \(\frac12mmp\) in quotientem differentialem \(\frac{dd\Omega}{d\xi.d\eta}\): quatenus quidem \(\Omega\) tamquam functio indeterminatarum \(\xi,\eta,\zeta\) etc. consideratur.
\Article{29}
Designet \(t\) functionem datam linearem quantitatum \(x,y,z\) etc. puta sit
\[
t=fx+gy+hz+\text{etc.}+k
\]
Valor ipsius \(t\), e valoribus maxime plausibilibus ipsarum \(x,y,z\) etc. prodiens hinc erit \(=fA+gB+hC+\text{etc.}+k\), quem per \(K\) denotabimus. Qui si tamquam valor verus ipsius \(t\) adoptatur, error committitur, qui erit

\SourceLeaf{040}
\[
=fEx+gEy+hEz+\text{etc.}
\]
atque per \(Et\) denotabitur. Manifesto valor medius huius erroris fit \(=0\), sive error a parte constante liber erit. At valor medius quadrati \((Et)^2\), sive valor medius aggregati
\[
\begin{array}{llll}
ff(Ex)^2&+2fg\,Ex.Ey&+2fh\,Ex.Ez&+\text{etc.}\\
&+gg(Ey)^2&+2gh\,Ey.Ez&+\text{etc.}\\
&&+hh(Ez)^2&+\text{etc. etc.}
\end{array}
\]
per ea, quae in art. praec. exposuimus, aequalis fit producto ex \(mmp\) in aggregatum
\[
\begin{array}{llll}
ff[\alpha\alpha]&+2fg[\alpha\beta]&+2fh[\alpha\gamma]&+\text{etc.}\\
&+gg[\beta\beta]&+2gh[\beta\gamma]&+\text{etc.}\\
&&+hh[\gamma\gamma]&+\text{etc. etc.}
\end{array}
\]
sive producto ex \(mmp\) in valorem functionis \(\Omega-M\), qui prodit per substitutiones
\[
\xi=f,\quad\eta=g,\quad\zeta=h\quad\text{etc.}
\]
Denotando igitur hunc valorem determinatum functionis \(\Omega-M\) per \(\omega\), error medius metuendus, dum determinationi \(t=K\) adhaeremus, erit \(=m\BareRoot{p\omega}\), sive pondus huius determinationis \(=\frac1\omega\).

Quum indefinite habeatur
\[
\Omega-M=(x-A)\xi+(y-B)\eta+(z-C)\zeta+\text{etc.}
\]
patet, \(\omega\) quoque aequalem esse valori determinato expressionis
\[
(x-A)f+(y-B)g+(z-C)h+\text{etc.}
\]
sive valori determinato ipsius \(t-K\), qui prodit, si indeterminatis \(x,y,z\) etc. tribuuntur valores ii, qui respondent valoribus ipsarum \(\xi,\eta,\zeta\) etc. his \(f,g,h\) etc.

Denique observamus, si \(t\) indefinite in formam functionis ipsarum \(\xi,\eta,\zeta\) etc. redigatur, ipsius partem constantem necessario fieri \(=K\). Quodsi igitur indefinite fit
\[
t=F\xi+G\eta+H\zeta+\text{etc.}+K,\quad\text{erit}\quad\omega=fF+gG+hH+\text{etc.}
\]
\SourceLeaf{041}
\Article{30}
Functio \(\Omega\) valorem suum \textit{absolute minimum} \(M\), ut supra vidimus, nanciscitur, faciendo \(x=A,\allowbreak y=B,\allowbreak z=C\) etc., sive \(\xi=0,\allowbreak\eta=0,\allowbreak\zeta=0\) etc. Si vero alicui illarum quantitatum valor \textit{alius} iam tributus est, e. g. \(x=A+\Delta\), variantibus reliquis \(\Omega\) assequi potest valorem \textit{relative minimum}, qui manifesto obtinetur adiumento aequationum
\[
x=A+\Delta,\quad\frac{d\Omega}{dy}=0,\quad\frac{d\Omega}{dz}=0\quad\text{etc.}
\]
Fieri debet itaque \(\eta=0,\zeta=0\) etc., adeoque, quoniam
\[
x=A+[\alpha\alpha]\xi+[\alpha\beta]\eta+[\alpha\gamma]\zeta+\text{etc.},\quad\xi=\frac{\Delta}{[\alpha\alpha]}
\]
Simul habebitur
\[
y=B+\frac{[\alpha\beta]\Delta}{[\alpha\alpha]},\quad z=C+\frac{[\alpha\gamma]\Delta}{[\alpha\alpha]}\quad\text{etc.}
\]
Valor relative minimus ipsius \(\Omega\) autem fit \(=[\alpha\alpha]\xi\xi+M=M+\frac{\Delta\Delta}{[\alpha\alpha]}\). Vice versa hinc colligimus, si valor ipsius \(\Omega\) limitem praescriptum \(M+\mu\mu\) non superare debet, valorem ipsius \(x\) necessario inter limites \(A-\mu\BareRoot{[\alpha\alpha]}\) et \(A+\mu\BareRoot{[\alpha\alpha]}\) contentum esse debere. Notari meretur, \(\mu\BareRoot{[\alpha\alpha]}\) aequalem fieri errori medio in valore maxime plausibili ipsius \(x\) metuendo, si statuatur \(\mu=m\BareRoot{p}\), i. e. si \(\mu\) aequalis sit errori medio observationum talium, quibus pondus \(=1\) tribuitur.

Generalius investigemus valorem minimum ipsius \(\Omega\), qui pro valore dato ipsius \(t\) locum habere potest, denotante \(t\) ut in art. praec. functionem linearem \(fx+gy+hz+\text{etc.}+k\), et cuius valor maxime plausibilis \(=K\): valor praescriptus ipsius \(t\) denotetur per \(K+\kappa\). E theoria maximorum et minimorum constat, problematis solutionem petendam esse ex aequationibus
\[
\begin{aligned}
\frac{d\Omega}{dx}&=\theta\frac{dt}{dx}\\[3pt]
\frac{d\Omega}{dy}&=\theta\frac{dt}{dy}\\[3pt]
\frac{d\Omega}{dz}&=\theta\frac{dt}{dz}\quad\text{etc.}
\end{aligned}
\]
sive \(\xi=\theta f,\allowbreak\eta=\theta g,\allowbreak\zeta=\theta h\) etc., designante \(\theta\) multiplicatorem adhuc indeterminatum. Quare si, ut in art. praec., statuimus, esse \textit{indefinite}
\[
t=F\xi+G\eta+H\zeta+\text{etc.}+K
\]
habebimus

\SourceLeaf{042}
\[
\begin{aligned}
K+\kappa&=\theta(fF+gG+hH+\text{etc.})+K,\quad\text{sive}\\[3pt]
\theta&=\frac{\kappa}{\omega}
\end{aligned}
\]
accipiendo \(\omega\) in eadem significatione ut in art. praec. Et quum \(\Omega-M\), indefinite, sit functio homogenea secundi ordinis indeterminatarum \(\xi,\eta,\zeta\) etc., sponte patet, eius valorem pro \(\xi=\theta f,\allowbreak\eta=\theta g,\allowbreak\zeta=\theta h\) etc. fieri \(=\theta\theta\omega\), et proin valorem minimum, quem \(\Omega\) pro \(t=K+\kappa\) obtinere potest, fieri \(=M+\theta\theta\omega=M+\frac{\kappa\kappa}{\omega}\). Vice versa, si \(\Omega\) debet valorem aliquem praescriptum \(M+\mu\mu\) non superare, valor ipsius \(t\) necessario inter limites \(K-\mu\BareRoot{\omega}\) et \(K+\mu\BareRoot{\omega}\) contentus esse debet, ubi \(\mu\BareRoot{\omega}\) aequalis fit errori medio in determinatione maxime plausibili ipsius \(t\) metuendo, si pro \(\mu\) accipitur error medius observationum, quibus pondus\(=1\) tribuitur.

\Article{31}
Quoties multitudo quantitatum \(x,y,z\) etc. paullo maior est, determinatio numerica valorum \(A,B,C\) etc. ex aequationibus \(\xi=0,\allowbreak\eta=0.\quad\zeta=0\) etc. per eliminationem vulgarem satis molesta evadit. Propterea in Theoria Motus Corporum Coelestium art.\ 182 algorithmum peculiarem addigitavimus, atque in \textit{Disquisitione de elementis ellipticis Palladis} (Comm. recent. Soc. Gotting Vol.\ I) copiose explicavimus, per quem labor ille ad tantam quantam quidem res fert simplicitatem evehitur. Reducenda scilicet est functio \(\Omega\) sub formam talem:
\[
\frac{u^{0}u^{0}}{\mathfrak{A}^{0}}+\frac{u^{\prime}u^{\prime}}{\mathfrak{B}^{\prime}}+\frac{u^{\prime\prime}u^{\prime\prime}}{\mathfrak{C}^{\prime\prime}}+\frac{u^{\prime\prime\prime}u^{\prime\prime\prime}}{\mathfrak{D}^{\prime\prime\prime}}+\text{etc.}+M
\]
ubi divisores \(\mathfrak{A}^{0},\mathfrak{B}^{\prime},\mathfrak{C}^{\prime\prime},\mathfrak{D}^{\prime\prime\prime}\) etc. sunt quantitates determinatae; \(u^{0},u^{\prime},u^{\prime\prime},u^{\prime\prime\prime}\) etc. autem functiones lineares ipsarum \(x,y,z\) etc., quarum tamen secunda \(u^{\prime}\) libera est ab \(x\), tertia \(u^{\prime\prime}\) libera ab \(x\) et \(y\), quarta \(u^{\prime\prime\prime}\) libera ab \(x,y\) et \(z\), et sic porro, ita ut ultima \(u^{(\pi-1)}\) solam ultimam indeterminatam \(x,y,z\) etc. implicet; denique coëfficientes, per quos \(x,y,z\) etc. resp. multiplicatae sunt in \(u^{0},u^{\prime},u^{\prime\prime}\) etc., resp. aequales sunt ipsis \(\mathfrak{A}^{0},\mathfrak{B}^{\prime},\mathfrak{C}^{\prime\prime}\) etc. Quibus ita factis statuendum est \(u^{0}=0,\allowbreak u^{\prime}=0,\allowbreak u^{\prime\prime}=0,\allowbreak u^{\prime\prime\prime}=0\) etc., unde valores incognitarum \(x,y,z\) etc. inverso ordine commodissime elicientur. Haud opus videtur, algorithmum ipsum, per quem haec transformatio functionis \(\Omega\) absolvitur, hic denuo repetere.

Sed multo adhuc magis prolixum calculum requirit eliminatio indefinita, cuius adiumento illarum determinationum pondera invenire oportet. Pondus qui\SourceLeaf{043}%
dem determinationis incognitae ultimae (quae sola ultimam \(u^{(\pi-1)}\) ingreditur) per ea, quae in Theoria Motus Corporum Coelestium demonstrata sunt, facile invenitur aequale termino ultimo in serie divisorum \(\mathfrak{A}^{0},\mathfrak{B}^{\prime},\mathfrak{C}^{\prime\prime}\) etc.; quapropter plures calculatores, ut eliminationem illam molestam evitarent, deficientibus aliis subsidiis, ita sibi consuluerunt, ut algorithmum, de quo diximus pluries, mutato quantitatum \(x,y,z\) etc., ordine, repeterent, singulis deinceps ultimum locum occupantibus. Gratum itaque geometris fore speramus, si modum novum pondera determinationum calculandi, e penitiori argumenti perscrutatione haustum hic exponamus, qui nihil amplius desiderandum relinquere videtur.

\Article{32}
Statuamus itaque esse (I)
\[
\begin{array}{rclllll}
u^{0}&=&\mathfrak{A}^{0}x&+\mathfrak{B}^{0}y&+\mathfrak{C}^{0}z&+\text{etc.}&+\mathfrak{L}^{0}\\
u^{\prime}&=&&\mathfrak{B}^{\prime}y&+\mathfrak{C}^{\prime}z&+\text{etc.}&+\mathfrak{L}^{\prime}\\
u^{\prime\prime}&=&&&\mathfrak{C}^{\prime\prime}z&+\text{etc.}&+\mathfrak{L}^{\prime\prime}\\
\text{etc.}
\end{array}
\]
Hinc erit indefinite
\[
\begin{aligned}
\tfrac12d\Omega&=\xi\,dx+\eta\,dy+\zeta\,dz+\text{etc.}\\[3pt]
&=\frac{u^{0}du^{0}}{\mathfrak{A}^{0}}+\frac{u^{\prime}du^{\prime}}{\mathfrak{B}^{\prime}}+\frac{u^{\prime\prime}du^{\prime\prime}}{\mathfrak{C}^{\prime\prime}}+\text{etc.}\\[3pt]
&=u^{0}\left(dx+\frac{\mathfrak{B}^{0}}{\mathfrak{A}^{0}}dy+\frac{\mathfrak{C}^{0}}{\mathfrak{A}^{0}}dz+\text{etc.}\right)\\
&\qquad+u^{\prime}\left(dy+\frac{\mathfrak{C}^{\prime}}{\mathfrak{B}^{\prime}}dz+\text{etc.}\right)+u^{\prime\prime}(dz+\text{etc.})+\text{etc.}
\end{aligned}
\]
unde colligimus (II)
\[
\begin{aligned}
\xi&=u^{0}\\
\eta&=\frac{\mathfrak{B}^{0}}{\mathfrak{A}^{0}}u^{0}+u^{\prime}\\
\zeta&=\frac{\mathfrak{C}^{0}}{\mathfrak{A}^{0}}u^{0}+\frac{\mathfrak{C}^{\prime}}{\mathfrak{B}^{\prime}}u^{\prime}+u^{\prime\prime}\\
&\text{etc.}
\end{aligned}
\]
Supponamus, hinc derivari formulas sequentes (III)
\SourceLeaf{044}
\[
\begin{aligned}
u^{0}&=\xi\\
u^{\prime}&=A^{\prime}\xi+\eta\\
u^{\prime\prime}&=A^{\prime\prime}\xi+B^{\prime\prime}\eta+\zeta\\
&\text{etc.}
\end{aligned}
\]
Iam e differentiali completo aequationis
\[
\Omega=\xi(x-A)+\eta(y-B)+\zeta(z-C)+\text{etc.}+M
\]
subtracta aequatione
\[
\tfrac12d\Omega=\xi\,dx+\eta\,dy+\zeta\,dz+\text{etc.}
\]
sequitur
\[
\tfrac12d\Omega=(x-A)d\xi+(y-B)d\eta+(z-C)d\zeta+\text{etc.}
\]
quae expressio identica esse debet cum hac ex III demanante:
\[
\begin{aligned}
&\frac{u^{0}}{\mathfrak{A}^{0}}.d\xi+\frac{u^{\prime}}{\mathfrak{B}^{\prime}}(A^{\prime}d\xi+d\eta)\\
&\qquad+\frac{u^{\prime\prime}}{\mathfrak{C}^{\prime\prime}}(A^{\prime\prime}d\xi+B^{\prime\prime}d\eta+d\zeta)+\text{etc.}
\end{aligned}
\]
Hinc colligimus (IV)
\[
\begin{array}{rcllll}
x&=&\dfrac{u^{0}}{\mathfrak{A}^{0}}&+A^{\prime}.\dfrac{u^{\prime}}{\mathfrak{B}^{\prime}}&+A^{\prime\prime}.\dfrac{u^{\prime\prime}}{\mathfrak{C}^{\prime\prime}}&+\text{etc.}+A\\[7pt]
y&=&&\dfrac{u^{\prime}}{\mathfrak{B}^{\prime}}&+B^{\prime\prime}.\dfrac{u^{\prime\prime}}{\mathfrak{C}^{\prime\prime}}&+\text{etc.}+B\\[7pt]
z&=&&&\dfrac{u^{\prime\prime}}{\mathfrak{C}^{\prime\prime}}&+\text{etc.}+C\\[4pt]
\text{etc.}
\end{array}
\]
Substituendo in his expressionibus pro \(u^{0},u^{\prime},u^{\prime\prime}\) etc. valores earum ex III depromtos eliminatio indefinita absoluta erit. Et quidem ad pondera determinanda habebimus (V)
\[
\begin{aligned}
\relax[\alpha\alpha]&=\frac1{\mathfrak{A}^{0}}+\frac{A^{\prime}A^{\prime}}{\mathfrak{B}^{\prime}}+\frac{A^{\prime\prime}A^{\prime\prime}}{\mathfrak{C}^{\prime\prime}}+\frac{A^{\prime\prime\prime}A^{\prime\prime\prime}}{\mathfrak{D}^{\prime\prime\prime}}+\text{etc.}\\[4pt]
[\varbeta\varbeta]&=\phantom{\frac1{\mathfrak{A}^{0}}+{}}\frac1{\mathfrak{B}^{\prime}}+\frac{B^{\prime\prime}B^{\prime\prime}}{\mathfrak{C}^{\prime\prime}}+\frac{B^{\prime\prime\prime}B^{\prime\prime\prime}}{\mathfrak{D}^{\prime\prime\prime}}+\text{etc.}\\[4pt]
[\gamma\gamma]&=\phantom{\frac1{\mathfrak{A}^{0}}+\frac1{\mathfrak{B}^{\prime}}+{}}\frac1{\mathfrak{C}^{\prime\prime}}+\frac{C^{\prime\prime\prime}C^{\prime\prime\prime}}{\mathfrak{D}^{\prime\prime\prime}}+\text{etc.}\\
&\text{etc.}
\end{aligned}
\]
quarum formularum simplicitas nihil desiderandum relinquit. Ceterum etiam pro
\SourceLeaf{045}%
coëfficientibus reliquis \([\alpha\varbeta],[\alpha\gamma],[\varbeta\gamma]\) etc. formulae aeque simplices prodeunt, quas tamen, quum illorum usus sit rarior, hic apponere supersedemus.

\Article{33}
Propter rei gravitatem, et ut omnia ad calculum parata sint, etiam formulas explicitas ad determinationem coëfficientium \(A^{\prime},A^{\prime\prime},A^{\prime\prime\prime}\) etc., \(B^{\prime\prime},B^{\prime\prime\prime}\) etc. etc. hic adscribere visum est. Duplici modo hic calculus adornari potest, quum aequationes identicae prodire debeant, tum si valores ipsarum \(u^{0},u^{\prime},u^{\prime\prime}\) etc. ex III depromti in II substituuntur, tum ex substitutione valorum ipsarum \(\xi,\eta,\zeta\) etc. ex II in III. Prior modus haec formularum systemata subministrat:
\[
\begin{aligned}
\frac{\mathfrak{B}^{0}}{\mathfrak{A}^{0}}+A^{\prime}&=0\\[4pt]
\frac{\mathfrak{C}^{0}}{\mathfrak{A}^{0}}+\frac{\mathfrak{C}^{\prime}}{\mathfrak{B}^{\prime}}.A^{\prime}+A^{\prime\prime}&=0\\[4pt]
\frac{\mathfrak{D}^{0}}{\mathfrak{A}^{0}}+\frac{\mathfrak{D}^{\prime}}{\mathfrak{B}^{\prime}}.A^{\prime}+\frac{\mathfrak{D}^{\prime\prime}}{\mathfrak{C}^{\prime\prime}}.A^{\prime\prime}+A^{\prime\prime\prime}&=0
\end{aligned}
\]
etc. unde inveniuntur \(A^{\prime},A^{\prime\prime},A^{\prime\prime\prime}\) etc.
\[
\begin{aligned}
\frac{\mathfrak{C}^{\prime}}{\mathfrak{B}^{\prime}}+B^{\prime\prime}&=0\\[4pt]
\frac{\mathfrak{D}^{\prime}}{\mathfrak{B}^{\prime}}+\frac{\mathfrak{D}^{\prime\prime}}{\mathfrak{C}^{\prime\prime}}.B^{\prime\prime}+B^{\prime\prime\prime}&=0
\end{aligned}
\]
etc. unde inveniuntur \(B^{\prime\prime},B^{\prime\prime\prime}\) etc.
\[
\frac{\mathfrak{D}^{\prime\prime}}{\mathfrak{C}^{\prime\prime}}+C^{\prime\prime\prime}=0
\]
etc. unde inveniuntur \(C^{\prime\prime\prime}\) etc. Et sic porro.

Alter modus has formulas suggerit:
\[
\mathfrak{A}^{0}A^{\prime}+\mathfrak{B}^{0}=0
\]
unde habetur \(A^{\prime}\).
\[
\begin{array}{rllll}
\mathfrak{A}^{0}A^{\prime\prime}&+\mathfrak{B}^{0}B^{\prime\prime}&+\mathfrak{C}^{0}&=0\\
&\mathfrak{B}^{\prime}B^{\prime\prime}&+\mathfrak{C}^{\prime}&=0
\end{array}
\]
unde inveniuntur \(B^{\prime\prime}\) et \(A^{\prime\prime}\).

\SourceLeaf{046}
\[
\begin{array}{rlllll}
\mathfrak{A}^{0}A^{\prime\prime\prime}&+\mathfrak{B}^{0}B^{\prime\prime\prime}&+\mathfrak{C}^{0}C^{\prime\prime\prime}&+\mathfrak{D}^{0}&=0\\
&\mathfrak{B}^{\prime}B^{\prime\prime\prime}&+\mathfrak{C}^{\prime}C^{\prime\prime\prime}&+\mathfrak{D}^{\prime}&=0\\
&&\mathfrak{C}^{\prime\prime}C^{\prime\prime\prime}&+\mathfrak{D}^{\prime\prime}&=0
\end{array}
\]
unde inveniuntur \(C^{\prime\prime\prime},B^{\prime\prime\prime},A^{\prime\prime\prime}\). Et sic porro.

Uterque modus aeque fere commodus est, si pondera determinationum cunctarum \(x,y,z\) etc. desiderantur; quoties vero e quantitatibus \([\alpha\alpha],\allowbreak[\varbeta\varbeta],\allowbreak[\gamma\gamma]\) etc. una tantum vel altera requiritur, manifesto systema prius longe praeferendum erit.

Ceterum combinatio aequationum I cum IV ad easdem formulas perducit, insuperque calculum duplicem ad eruendos valores maxime plausibiles \(A,B,C\) etc. ipsos suppeditat, puta \textit{primo}
\[
\begin{aligned}
A&=-\frac{\mathfrak{L}^{0}}{\mathfrak{A}^{0}}-A^{\prime}\frac{\mathfrak{L}^{\prime}}{\mathfrak{B}^{\prime}}-A^{\prime\prime}\frac{\mathfrak{L}^{\prime\prime}}{\mathfrak{C}^{\prime\prime}}-A^{\prime\prime\prime}\frac{\mathfrak{L}^{\prime\prime\prime}}{\mathfrak{D}^{\prime\prime\prime}}-\text{etc.}\\[4pt]
B&=-\frac{\mathfrak{L}^{\prime}}{\mathfrak{B}^{\prime}}-B^{\prime\prime}\frac{\mathfrak{L}^{\prime\prime}}{\mathfrak{C}^{\prime\prime}}-B^{\prime\prime\prime}\frac{\mathfrak{L}^{\prime\prime\prime}}{\mathfrak{D}^{\prime\prime\prime}}-\text{etc.}\\[4pt]
C&=-\frac{\mathfrak{L}^{\prime\prime}}{\mathfrak{C}^{\prime\prime}}-C^{\prime\prime\prime}\frac{\mathfrak{L}^{\prime\prime\prime}}{\mathfrak{D}^{\prime\prime\prime}}-\text{etc.}\\
&\text{etc.}
\end{aligned}
\]
Calculus alter identicus est cum vulgari, ubi statuitur \(u^{0}=0,\allowbreak u^{\prime}=0,\allowbreak u^{\prime\prime}=0\) etc.

\Article{34}
Quae in art.\ 32 exposuimus, sunt tantummodo casus speciales theorematis generalioris, quod ita se habet:

\textsc{Theorema.} \textit{Designet \(t\) functionem linearem indeterminatarum \(x,y,z\) etc. hanc}
\[
t=fx+gy+hz+\text{etc.}+k
\]
\textit{quae transmutata in functionem indeterminatarum \(u^{0},u^{\prime},u^{\prime\prime}\) etc. fiat}
\[
t=k^{0}u^{0}+k^{\prime}u^{\prime}+k^{\prime\prime}u^{\prime\prime}+\text{etc.}+K
\]
\textit{Quibus ita se habentibus erit \(K\) valor maxime plausibilis ipsius \(t\), atque pondus huius determinationis}
\[
=\frac1{\mathfrak{A}^{0}k^{0}k^{0}+\mathfrak{B}^{\prime}k^{\prime}k^{\prime}+\mathfrak{C}^{\prime\prime}k^{\prime\prime}k^{\prime\prime}+\text{etc.}}
\]
\textit{Dem.} Pars prior theorematis inde patet, quod valor maxime plausibilis ipsius \(t\) valoribus \(u^{0}=0,\allowbreak u^{\prime}=0,\allowbreak u^{\prime\prime}=0\) etc. respondere debet. Ad posterio\SourceLeaf{047}%
rem demonstrandam observamus, quoniam \(\tfrac12d\Omega=\xi\,dx+\eta\,dy+\zeta\,dz+\text{etc.}\), atque \(dt=f\,dx+g\,dy+h\,dz+\text{etc.}\), esse, pro \(\xi=f.\quad\eta=g,\allowbreak\zeta=h\) etc., independenter a valoribus differentialium \(dx,dy,dz\) etc.
\[
d\Omega=2dt
\]
Hinc vero sequitur, pro iisdem valoribus \(\xi=f,\allowbreak\eta=g,\allowbreak\zeta=h\) etc., fieri
\[
\begin{aligned}
&\frac{u^{0}}{\mathfrak{A}^{0}}du^{0}+\frac{u^{\prime}}{\mathfrak{B}^{\prime}}du^{\prime}+\frac{u^{\prime\prime}}{\mathfrak{C}^{\prime\prime}}.du^{\prime\prime}+\text{etc.}\\
&\qquad=k^{0}du^{0}+k^{\prime}du^{\prime}+k^{\prime\prime}du^{\prime\prime}+\text{etc.}
\end{aligned}
\]
Iam facile perspicitur, si \(dx,dy,dz\) etc. sint ab invicem independentes, etiam \(du^{0},du^{\prime},du^{\prime\prime}\) etc., ab invicem independentes esse; unde colligimus, pro \(\xi=f,\allowbreak\eta=g,\allowbreak\zeta=h\) etc. esse
\[
u^{0}=\mathfrak{A}^{0}k^{0},\quad u^{\prime}=\mathfrak{B}^{\prime}k^{\prime},\quad u^{\prime\prime}=\mathfrak{C}^{\prime\prime}k^{\prime\prime}\quad\text{etc.}
\]
Quamobrem valor ipsius \(\Omega\), iisdem valoribus respondens erit
\[
=\mathfrak{A}^{0}k^{0}k^{0}+\mathfrak{B}^{\prime}k^{\prime}k^{\prime}+\mathfrak{C}^{\prime\prime}k^{\prime\prime}k^{\prime\prime}+\text{etc.}+M
\]
unde per art.\ 29 theorematis nostri veritas protinus demanat.

Ceterum si transformationem functionis \(t\) immediate, i.\ e. absque cognitione substitutionum IV. art.\ 32, perficere cupimus, praesto sunt formulae:
\[
\begin{aligned}
f&=\mathfrak{A}^{0}k^{0}\\
g&=\mathfrak{B}^{0}k^{0}+\mathfrak{B}^{\prime}k^{\prime}\\
h&=\mathfrak{C}^{0}k^{0}+\mathfrak{C}^{\prime}k^{\prime}+\mathfrak{C}^{\prime\prime}k^{\prime\prime}\quad\text{etc.,}
\end{aligned}
\]
unde coëfficientes \(k^{0},k^{\prime},k^{\prime\prime}\) etc. deinceps determinabuntur, tandemque habebitur
\[
K=k-\mathfrak{L}^{0}k^{0}-\mathfrak{L}^{\prime}k^{\prime}-\mathfrak{L}^{\prime\prime}k^{\prime\prime}-\text{etc.}
\]

\Article{35}
Tractatione peculiari dignum est problema sequens, tum propter utilitatem practicam, tum propter solutionis concinnitatem.

\textit{Invenire mutationes valorum maxime plausibilium incognitarum ab accessione aequationis novae productas, nec non pondera novarum determinationum.}

Retinebimus designationes in praecedentibus adhibitas, ita ut aequationes primitivae, ad pondus \(=1\) reductae, sint hae \(v=0,\allowbreak v^{\prime}=0,\allowbreak v^{\prime\prime}=0\) etc.; ag\SourceLeaf{048}%
gregatum indefinitum \(vv+v^{\prime}v^{\prime}+v^{\prime\prime}v^{\prime\prime}\quad\text{etc.}=\Omega\); porro ut \(\xi,\eta,\zeta\) etc. sint quotientes differentiales partiales
\[
\frac{d\Omega}{2dx},\quad\frac{d\Omega}{2dy},\quad\frac{d\Omega}{2dz}\quad\text{etc.}
\]
denique ut ex eliminatione indefinita sequatur
\[
\left.\begin{aligned}
x&=A+[\alpha\alpha]\xi+[\alpha\beta]\eta+[\alpha\gamma]\zeta+\text{etc.}\\
y&=B+[\alpha\beta]\xi+[\beta\beta]\eta+[\beta\gamma]\zeta+\text{etc.}\\
z&=C+[\alpha\gamma]\xi+[\beta\gamma]\eta+[\gamma\gamma]\zeta+\text{etc.}
\end{aligned}\right\}\ (\mathrm{I})
\]
Iam supponamus, accedere aequationem novam \(v^*=0\) (proxime veram, et cuius pondus \(=1\)), et inquiramus, quantas mutationes hinc nacturi sint tum valores incognitarum maxime plausibiles \(A,B,C\) etc., tum coëfficientes \([\alpha\alpha],[\alpha\beta]\) etc.

Statuamus \(\Omega+v^*v^*=\Omega^*,\allowbreak\frac{d\Omega^*}{2dx}=\xi^*,\allowbreak\frac{d\Omega^*}{2dy}=\eta^*,\allowbreak\frac{d\Omega^*}{2dz}=\zeta^*\) etc. supponamusque, hinc per eliminationem sequi
\[
x=A^*+[\alpha\alpha^*]\xi^*+[\alpha\beta^*]\eta^*+[\alpha\gamma^*]\zeta^*\quad\text{etc.}
\]
Denique sit
\[
v^*=fx+gy+hz+\text{etc.}+k
\]
prodeat inde, substitutis pro \(x,y,z\) etc. valoribus ex (I),
\[
v^*=F\xi+G\eta+H\zeta+\text{etc.}+K
\]
statuaturque
\[
Ff+Gg+Hh+\text{etc.}=\omega
\]
Manifesto \(K\) erit valor maxime plausibilis functionis \(v^*\), quatenus ex aequationibus primitivis sequitur, sine respectu valoris \(0\), quem observatio accessoria praebuit, atque \(\frac1\omega\) pondus istius determinationis.

Iam habemus
\[
\xi^*=\xi+fv^*,\quad\eta^*=\eta+gv^*,\quad\zeta^*=\zeta+hv^*\quad\text{etc.}
\]
adeoque
\[
\begin{aligned}
&F\xi^*+G\eta^*+H\zeta^*+\text{etc.}+K\\
&\qquad=v^*(1+Ff+Gg+Hh+\text{etc.})
\end{aligned}
\]
sive
\[
v^*=\frac{F\xi^*+G\eta^*+H\zeta^*+\text{etc.}+K}{1+\omega}
\]

\SourceLeaf{049}
\noindent Perinde fit
\[
\begin{aligned}
x&=A+[\alpha\alpha]\xi^*+[\alpha\beta]\eta^*+[\alpha\gamma]\zeta^*+\text{etc.}\\
&\qquad-v^*(f[\alpha\alpha]+g[\alpha\beta]+h[\alpha\gamma]+\text{etc.})\\
&=A+[\alpha\alpha]\xi^*+[\alpha\beta]\eta^*+[\alpha\gamma]\zeta^*+\text{etc.}-Fv^*\\
&=A+[\alpha\alpha]\xi^*+[\alpha\beta]\eta^*+[\alpha\gamma]\zeta^*+\text{etc.}\\
&\qquad-\frac{F}{1+\omega}(F\xi^*+G\eta^*+H\zeta^*+\text{etc.}+K)
\end{aligned}
\]
Hinc itaque colligimus
\[
A^*=A-\frac{FK}{1+\omega}
\]
qui erit valor maxime plausibilis ipsius \(x\) ex \textit{omnibus} observationibus;
\[
[\alpha\alpha^*]=[\alpha\alpha]-\frac{FF}{1+\omega}
\]
adeoque pondus istius determinationis
\[
=\frac1{[\alpha\alpha]-\dfrac{FF}{1+\omega}}
\]
Prorsus eodem modo invenitur valor maxime plausibilis ipsius \(y\), \textit{omnibus} observationibus superstructus
\[
B^*=B-\frac{GK}{1+\omega}
\]
atque pondus huius determinationis
\[
=\frac1{[\beta\beta]-\dfrac{GG}{1+\omega}}
\]
et sic porro. Q.\ E.\ I.

Liceat huic solutioni quasdam annotationes adiicere.

I. Substitutis his novis valoribus \(A^*,B^*,C^*\) etc., functio \(v^*\) obtinet valorem maxime plausibilem
\[
K-\frac{K}{1+\omega}(Ff+Gg+Hh+\text{etc.})=\frac{K}{1+\omega}
\]
Et quum indefinite sit
\[
v^*=\frac{F}{1+\omega}.\xi^*+\frac{G}{1+\omega}.\eta^*+\frac{H}{1+\omega}.\zeta^*+\text{etc.}+\frac{K}{1+\omega}
\]
\SourceLeaf{050}%
pondus istius determinationis per principia art.\ 29 eruitur
\[
=\frac{1+\omega}{Ff+Gg+Hh+\text{etc.}}=\frac1\omega+1
\]
Eadem immediate resultant ex applicatione regulae in fine art.\ 21 traditae; scilicet complexus aequationum primitivarum praebuerat determinationem \(v^*=K\) cum pondere \(=\frac1\omega\), dein observatio nova dedit determinationem aliam, ab illa independentem, \(v^*=0\), cum pondere \(=1\), quibus combinatis prodit determinatio \(v^*=\frac{K}{1+\omega}\) cum pondere \(=\frac1\omega+1\).

II. Hinc porro sequitur, quum pro \(x=A^*,\allowbreak y=B^*,\allowbreak z=C^*\) etc. esse debeat \(\xi^*=0,\allowbreak\eta^*=0,\allowbreak\zeta^*=0\) etc., pro iisdem valoribus fieri
\[
\xi=-\frac{fK}{1+\omega},\quad\eta=-\frac{gK}{1+\omega},\quad\zeta=-\frac{hK}{1+\omega}\quad\text{etc.}
\]
nec non, quoniam indefinite \(\Omega=\xi(x-A)+\eta(y-B)+\zeta(z-C)+\text{etc.}+M\),
\[
\begin{aligned}
\Omega&=\frac{KK}{(1+\omega)^2}(Ff+Gg+Hh+\text{etc.})+M\\
&=M+\frac{\omega KK}{(1+\omega)^2}
\end{aligned}
\]
denique, quoniam indefinite \(\Omega^*=\Omega+v^*v^*\),
\[
\Omega^*=M+\frac{\omega KK}{(1+\omega)^2}+\frac{KK}{(1+\omega)^2}=M+\frac{KK}{1+\omega}
\]
III. Comparando haec cum iis, quae in art.\ 30 docuimus, animadvertimus, functionem \(\Omega\) hic valorem minimum obtinere, quem pro valore determinato functionis \(v^*=\frac{K}{1+\omega}\) accipere potest.

\Article{36}
Problematis alius, praecedenti affinis, puta

\textit{Investigare mutationes valorum maxime plausibilium incognitarum, a mutato pondere unius ex observationibus primitivis oriundas, nec non pondera novarum determinationum}

\noindent solutionem tantummodo hic adscribemus, demonstrationem, quae ad instar art. praec. facile absolvitur, brevitatis caussa supprimentes.

Supponamus, peracto demum calculo animadverti, alicui observationum pondus seu nimis parvum, seu nimis magnum tributum esse, e.\ g. observationi primae, quae dedit \(V=L\), loco ponderis \(p\) in calculo adhibiti rectius tribui pondus \(=p^*\). Tunc haud opus erit calculum integrum repetere, sed commodius correctiones per formulas sequentes computare licebit.

\SourceLeaf{051}%
Valores incognitarum maxime plausibiles correcti erunt hi:
\[
\begin{aligned}
x&=A-\frac{(p^*-p)\alpha\lambda}{p+(p^*-p)(a\alpha+b\beta+c\gamma+\text{etc.})}\\[7pt]
y&=B-\frac{(p^*-p)\beta\lambda}{p+(p^*-p)(a\alpha+b\beta+c\gamma+\text{etc.})}\\[7pt]
z&=C-\frac{(p^*-p)\gamma\lambda}{p+(p^*-p)(a\alpha+b\beta+c\gamma+\text{etc.})}
\end{aligned}
\]
etc. ponderaque harum determinationum invenientur, dividendo unitatem resp. per
\[
\begin{aligned}
&[\alpha\alpha]-\frac{(p^*-p)\alpha\alpha}{p+(p^*-p)(a\alpha+b\beta+c\gamma+\text{etc.})}\\[7pt]
&[\beta\beta]-\frac{(p^*-p)\beta\beta}{p+(p^*-p)(a\alpha+b\beta+c\gamma+\text{etc.})}\\[7pt]
&[\gamma\gamma]-\frac{(p^*-p)\gamma\gamma}{p+(p^*-p)(a\alpha+b\beta+c\gamma+\text{etc.})}\quad\text{etc.}
\end{aligned}
\]
Haec solutio simul complectitur casum, ubi peracto calculo percipitur, unam ex observationibus omnino reiici debuisse, quum hoc idem sit ac si facias \(p^*=0\); et perinde valor \(p^*=\infty\) refertur ad casum eum, ubi aequatio \(V=L\), quae in calculo tamquam approximata tractata erat, revera praecisione absoluta gaudet.

Ceterum quoties vel aequationibus, quibus calculus superstructus erat, \textit{plures} novae accedant, vel \textit{pluribus} ex illis pondera erronea tributa esse percipitur, computus correctionum nimis complicatus evaderet; quocirca in tali casu calculum ab integro reficere praestabit.

\Article{37}
In artt.\ 15.\ 16 methodum explicavimus, observationum praecisionem proxime determinandi\footnote{Disquisitio de eodem argumento, quam in commentatione anteriore (\textit{Bestimmung der Genauigkeit der Beobachtungen. Zeitschrift für Astronomie und verwandte Wissenschaften} Vol.\ I, p.\ 185) tradideramus, eidem hypothesi circa indolem functionis probabilitatem errorum exprimentis innixa erat, cui in Theoria motus corporum coelestium methodum quadratorum minimorum superstruxeramus (vid. art.\ 9, III).}. Sed haec methodus supponit, errores, qui revera occurrerint, satis multos exacte cognitos esse, quae conditio, stricte loquendo, rarissime, ne dicam numquam, locum habebit. Quodsi quidem quantitates, quarum valores approximati per observationes innotuerunt, secundum legem cognitam, ab una pluribusve quantitatibus incognitis pendent, harum valores maxime plausibiles per methodum quadratorum minimorum eruere licebit, ac dein valores quantitatum, quae observationum obiecta fuerant, illinc computati perparum a valoribus

\SourceLeaf{052}%
veris discrepare censebuntur, ita ut ipsorum differentias a valoribus observatis eo maiore iure tamquam observationum errores veros adoptare liceat, quo maior fuerit harum multitudo. Hanc praxin sequuti sunt omnes calculatores, qui observationum praecisionem in casibus concretis a posteriori aestimare susceperunt: sed manifesto illa theoretice erronea est, et quamquam in casibus multis ad usus practicos sufficere possit, tamen in aliis enormiter peccare potest. Summopere itaque hoc argumentum dignum est, quod accuratius enodetur.

Retinebimus in hac disquisitione designationes inde ab art.\ 19 adhibitas. Praxis ea, de qua diximus, quantitates \(A,B,C\) etc. tamquam valores veros ipsarum \(x,y,z\) considerat, et proin ipsas \(\lambda,\lambda^{\prime},\lambda^{\prime\prime}\) etc. tamquam valores veros functionum \(v,v^{\prime},v^{\prime\prime}\) etc. Si omnes observationes aequali praecisione gaudent, ipsarumque pondus \(p=p^{\prime}=p^{\prime\prime}\) etc. pro unitate acceptum est, eaedem quantitates, signis mutatis, in illa suppositione observationum errores exhibent, unde praecepta art.\ 15 praebent observationum errorem medium \(m\)
\[
=\BareRoot{\frac{\lambda\lambda+\lambda^{\prime}\lambda^{\prime}+\lambda^{\prime\prime}\lambda^{\prime\prime}+\text{etc.}}{\pi}}=\BareRoot{\frac{M}{\pi}}
\]
Si observationum praecisio non est eadem, quantitates \(-\lambda,-\lambda^{\prime},-\lambda^{\prime\prime}\) etc. exhibent observationum errores per radices quadratas e ponderibus multiplicatos, praeceptaque art.\ 16 ad eandem formulam \(\BareRoot{\frac{M}{\pi}}\) perducerent, iam errorem medium talium observationum, quibus pondus \(=1\) tribuitur, denotantem. Sed manifesto calculus exactus requireret, ut loco quantitatum \(\lambda,\lambda^{\prime},\lambda^{\prime\prime}\) etc. valores functionum \(v,v^{\prime},v^{\prime\prime}\) etc. e valoribus veris ipsarum \(x,y,z\) etc. prodeuntes adhiberentur, i.\ e. loco ipsius \(M\), valor functionis \(\Omega\) valoribus veris ipsarum \(x,y,z\) etc. respondens. Qui quamquam assignari nequeat, tamen certi sumus, eum esse maiorem quam \(M\) (quippe qui est minimus possibilis), excipiendo casum infinite parum probabilem, ubi incognitarum valores maxime plausibiles exacte cum veris quadrant. In genere itaque affirmare possumus, praxin vulgarem errorem medium iusto minorem producere, sive observationibus praecisionem nimis magnam tribuere. Videamus iam, quid doceat theoria rigorosa.

\Article{38}
Ante omnia investigare oportet, quonam modo \(M\) ab observationum erroribus veris pendeat. Denotemus hos, ut in art.\ 28, per \(e,e^{\prime},e^{\prime\prime}\) etc., statuamusque ad maiorem simplicitatem
\SourceLeaf{053}
\[
\begin{gathered}
e\BareRoot{p}=\varepsilon,\quad e^{\prime}\BareRoot{p^{\prime}}=\varepsilon^{\prime},\quad e^{\prime\prime}\BareRoot{p^{\prime\prime}}=\varepsilon^{\prime\prime}\quad\text{etc., nec non}\\
m\BareRoot{p}=m^{\prime}\BareRoot{p^{\prime}}=m^{\prime\prime}\BareRoot{p^{\prime\prime}}\quad\text{etc.}=\mu
\end{gathered}
\]
Porro sint valores veri ipsarum \(x,y,z\) etc., resp. \(A-x^{0},\allowbreak B-y^{0},\allowbreak C-z^{0}\) etc., quibus respondeant valores ipsarum \(\xi,\eta,\zeta\) etc. hi \(-\xi^{0},-\eta^{0},-\zeta^{0}\) etc. Manifesto iisdem respondebunt valores ipsarum \(v,v^{\prime},v^{\prime\prime}\) etc. hi \(-\varepsilon,-\varepsilon^{\prime},-\varepsilon^{\prime\prime}\) etc., ita ut habeatur
\[
\begin{aligned}
\xi^{0}&=a\varepsilon+a^{\prime}\varepsilon^{\prime}+a^{\prime\prime}\varepsilon^{\prime\prime}+\text{etc.}\\
\eta^{0}&=b\varepsilon+b^{\prime}\varepsilon^{\prime}+b^{\prime\prime}\varepsilon^{\prime\prime}+\text{etc.}\\
\zeta^{0}&=c\varepsilon+c^{\prime}\varepsilon^{\prime}+c^{\prime\prime}\varepsilon^{\prime\prime}+\text{etc.}
\end{aligned}
\]
etc. nec non
\[
\begin{aligned}
x^{0}&=\alpha\varepsilon+\alpha^{\prime}\varepsilon^{\prime}+\alpha^{\prime\prime}\varepsilon^{\prime\prime}+\text{etc.}\\
y^{0}&=\varbeta\varepsilon+\varbeta^{\prime}\varepsilon^{\prime}+\varbeta^{\prime\prime}\varepsilon^{\prime\prime}+\text{etc.}\\
z^{0}&=\gamma\varepsilon+\gamma^{\prime}\varepsilon^{\prime}+\gamma^{\prime\prime}\varepsilon^{\prime\prime}+\text{etc.}
\end{aligned}
\]
Denique statuamus
\[
\Omega^{0}=\varepsilon\varepsilon+\varepsilon^{\prime}\varepsilon^{\prime}+\varepsilon^{\prime\prime}\varepsilon^{\prime\prime}+\text{etc.}
\]
ita ut sit \(\Omega^{0}\) aequalis valori functionis \(\Omega\), valoribus veris ipsarum \(x,y,z\) etc. respondenti. Hinc quum habeatur indefinite
\[
\Omega=M+(x-A)\xi+(y-B)\eta+(z-C)\zeta+\text{etc.}
\]
erit etiam
\[
M=\Omega^{0}-x^{0}\xi^{0}-y^{0}\eta^{0}-z^{0}\zeta^{0}-\text{etc.}
\]
Hinc manifestum est, \(M\), evolutione facta esse functionem homogeneam secundi ordinis errorum \(e,e^{\prime},e^{\prime\prime}\) etc., quae, pro diversis errorum valoribus maior minorve evadere poterit. Sed quatenus errorum magnitudo nobis incognita manet, functionem hanc indefinite considerare, imprimisque secundum principia calculi probabilitatis eius valorem medium assignare conveniet. Quem inveniemus, si loco quadratorum \(ee,e^{\prime}e^{\prime},e^{\prime\prime}e^{\prime\prime}\) etc. resp. scribimus \(mm,m^{\prime}m^{\prime},m^{\prime\prime}m^{\prime\prime}\) etc., producta vero \(ee^{\prime},ee^{\prime\prime},e^{\prime}e^{\prime\prime}\) etc omnino omittimus, vel quod idem est, si loco cuiusvis quadrati \(\varepsilon\varepsilon,\varepsilon^{\prime}\varepsilon^{\prime},\varepsilon^{\prime\prime}\varepsilon^{\prime\prime}\) etc. scribimus \(\mu\mu\), productis \(\varepsilon\varepsilon^{\prime},\varepsilon\varepsilon^{\prime\prime},\varepsilon^{\prime}\varepsilon^{\prime\prime}\) etc. prorsus neglectis. Hoc modo e termino \(\Omega^{0}\) manifesto provenit \(\pi\mu\mu\); terminus \(-x^{0}\xi^{0}\) producet
\[
-(a\alpha+a^{\prime}\alpha^{\prime}+a^{\prime\prime}\alpha^{\prime\prime}+\text{etc.})\mu\mu=-\mu\mu
\]
\SourceLeaf{054}%
et similiter singulae partes reliquae praebebunt \(-\mu\mu\), ita ut valor medius totalis fiat \(=(\pi-\rho)\mu\mu\), denotante \(\pi\) multitudinem observationum, \(\rho\) multitudinem incognitarum. Valor verus quidem ipsius \(M\), prout fors errores obtulit, maior minorve medio fieri potest, sed discrepantia eo minoris momenti erit, quo maior fuerit observationum multitudo, ita ut pro valore approximato ipsius \(\mu\) accipere liceat
\[
\BareRoot{\frac{M}{\pi-\rho}}
\]
Valor itaque ipsius \(\mu\), ex praxi erronea, de qua in art. praec. loquuti sumus, prodiens, augeri debet in ratione quantitatis \(\BareRoot{(\pi-\rho)}\) ad \(\BareRoot{\pi}\).

\Article{39}
Quo clarius eluceat, quanto iure valorem fortuitum ipsius \(M\) medio aequiparare liceat, adhuc investigare oportet errorem medium metuendum, dum statuimus \(\frac{M}{\pi-\rho}=\mu\mu\). Iste error medius aequalis est radici quadratae e valore medio quantitatis
\[
\left(\frac{\Omega^{0}-x^{0}\xi^{0}-y^{0}\eta^{0}-z^{0}\zeta^{0}-\text{etc.}-(\pi-\rho)\mu\mu}{\pi-\rho}\right)^2
\]
quam ita exhibebimus
\[
\begin{aligned}
&\left(\frac{\Omega^{0}-x^{0}\xi^{0}-y^{0}\eta^{0}-z^{0}\zeta^{0}-\text{etc.}}{\pi-\rho}\right)^2\\[4pt]
&\quad-\frac{2\mu\mu}{\pi-\rho}(\Omega^{0}-x^{0}\xi^{0}-y^{0}\eta^{0}-z^{0}\zeta^{0}-\text{etc.}-(\pi-\rho)\mu\mu)-\mu^4
\end{aligned}
\]
et quum manifesto valor medius termini secundi fiat \(=0\), res in eo vertitur, ut indagemus valorem medium functionis
\[
\Psi=(\Omega^{0}-x^{0}\xi^{0}-y^{0}\eta^{0}-z^{0}\zeta^{0}-\text{etc.})^2
\]
quo invento et per \(N\) designato, error medius quaesitus erit
\[
=\BareRoot{\left(\frac{N}{(\pi-\rho)^2}-\mu^4\right)}
\]
Expressio \(\Psi\) evoluta manifesto est functio homogenea sive errorum \(e,e^{\prime},e^{\prime\prime}\) etc., sive quantitatum \(\varepsilon,\varepsilon^{\prime},\varepsilon^{\prime\prime}\) etc., eiusque valor medius invenietur, si

\(1^\mathrm{o}\) pro biquadratis \(e^4,e^{\prime4},e^{\prime\prime4}\) etc. substituuntur eorum valores medii

\(2^\mathrm{o}\) pro singulis productis e binis quadratis ut \(eee^{\prime}e^{\prime},\allowbreak eee^{\prime\prime}e^{\prime\prime},\allowbreak e^{\prime}e^{\prime}e^{\prime\prime}e^{\prime\prime}\) etc. producta ex ipsorum valoribus mediis, puta \(mmm^{\prime}m^{\prime},\allowbreak mmm^{\prime\prime}m^{\prime\prime},\allowbreak m^{\prime}m^{\prime}m^{\prime\prime}m^{\prime\prime}\) etc.

\par\SourceLeaf{055}%
\(3^\mathrm{o}\) partes vero reliquae, quae implicabunt vel factorem talem \(e^3e^{\prime}\), vel talem \(eee^{\prime}e^{\prime\prime}\), omnino omittuntur.

Valores medios biquadratorum \(e^4,\allowbreak e^{\prime4},\allowbreak e^{\prime\prime4}\) etc. ipsis biquadratis \(m^4,\allowbreak m^{\prime4},\allowbreak m^{\prime\prime4}\) etc. proportionales supponemus (vid. art.\ 16), ita ut illi sint ad haec ut \(\nu^4\) ad \(\mu^4\), adeoque \(\nu^4\) denotet valorem medium biquadratorum observationum talium quarum pondus\(=1\). Hinc praecepta praecedentia ita quoque exprimi poterunt: Loco singulorum biquadratorum \(\varepsilon^4,\varepsilon^{\prime4},\varepsilon^{\prime\prime4}\) etc. scribendum erit \(\nu^4\), loco singulorum productorum e binis quadratis ut \(\varepsilon\varepsilon\varepsilon^{\prime}\varepsilon^{\prime},\allowbreak\varepsilon\varepsilon\varepsilon^{\prime\prime}\varepsilon^{\prime\prime},\allowbreak\varepsilon^{\prime}\varepsilon^{\prime}\varepsilon^{\prime\prime}\varepsilon^{\prime\prime}\) etc., scribendum erit \(\mu^4\), omnesque reliqui termini, qui implicabunt factores tales ut \(\varepsilon^3\varepsilon^{\prime}\), vel \(\varepsilon\varepsilon\varepsilon^{\prime}\varepsilon^{\prime\prime}\), vel \(\varepsilon\varepsilon^{\prime}\varepsilon^{\prime\prime}\varepsilon^{\prime\prime\prime}\) erunt supprimendi.

His probe intellectis facile patebit

I. Valorem medium quadrati \(\Omega^{0}\Omega^{0}\) esse \(\pi\nu^4+(\pi\pi-\pi)\mu^4\)

II. Valor medius producti \(\varepsilon\varepsilon x^{0}\xi^{0}\) fit \(=a\alpha\nu^4+(a^{\prime}\alpha^{\prime}+a^{\prime\prime}\alpha^{\prime\prime}+\text{etc.})\mu^4\), sive quoniam \(a\alpha+a^{\prime}\alpha^{\prime}+a^{\prime\prime}\alpha^{\prime\prime}+\text{etc.}=1\),
\[
=a\alpha(\nu^4-\mu^4)+\mu^4
\]
Et quum perinde valor medius producti \(\varepsilon^{\prime}\varepsilon^{\prime}x^{0}\xi^{0}\) fiat \(=a^{\prime}\alpha^{\prime}(\nu^4-\mu^4)+\mu^4\), valor medius producti \(\varepsilon^{\prime\prime}\varepsilon^{\prime\prime}x^{0}\xi^{0}\) autem \(=a^{\prime\prime}\alpha^{\prime\prime}(\nu^4-\mu^4)+\mu^4\) et sic porro, patet, valorem medium producti \((\varepsilon\varepsilon+\varepsilon^{\prime}\varepsilon^{\prime}+\varepsilon^{\prime\prime}\varepsilon^{\prime\prime}+\text{etc.})x^{0}\xi^{0}\) sive \(\Omega^{0}x^{0}\xi^{0}\) esse
\[
=\nu^4-\mu^4+\pi\mu^4
\]
\begingroup\setlength{\rightskip}{0pt plus 2em}\noindent Eundem valorem medium habebunt producta \(\Omega^{0}y^{0}\eta^{0},\allowbreak\Omega^{0}z^{0}\zeta^{0}\) etc. Quapropter valor medius producti \(\Omega^{0}(x^{0}\xi^{0}+y^{0}\eta^{0}+z^{0}\zeta^{0}+\text{etc.})\) fit\par\endgroup
\[
=\rho\nu^4+\rho(\pi-1)\mu^4
\]

III. Ne evolutiones reliquae nimis prolixae evadant, idonea denotatio introducenda erit. Utemur itaque characteristica \(\Sigma\) sensu aliquantum latiore quam supra passim factum est, ita ut denotet aggregatum termini, cui praefixa est, cum omnibus similibus sed non identicis inde per omnes observationum permutationes oriundis. Hoc pacto e.\ g. habemus \(x^{0}=\Sigma\alpha\varepsilon\), \(x^{0}x^{0}=\Sigma\alpha\alpha\varepsilon\varepsilon+2\Sigma\alpha\alpha^{\prime}\varepsilon\varepsilon^{\prime}\). Colligendo itaque valorem medium producti \(x^{0}x^{0}\xi^{0}\xi^{0}\) per partes, habemus primo valorem medium producti \(\alpha\alpha\varepsilon\varepsilon\xi^{0}\xi^{0}\)
\[
\begin{aligned}
&=aa\alpha\alpha\nu^4+\alpha\alpha(a^{\prime}a^{\prime}+a^{\prime\prime}a^{\prime\prime}+\text{etc.})\mu^4\\
&=aa\alpha\alpha(\nu^4-\mu^4)+\alpha\alpha\mu^4\Sigma aa
\end{aligned}
\]
\SourceLeaf{056}
Perinde valor medius producti \(\alpha^{\prime}\alpha^{\prime}\varepsilon^{\prime}\varepsilon^{\prime}\xi^{0}\xi^{0}\) fit \(=a^{\prime}a^{\prime}\alpha^{\prime}\alpha^{\prime}(\nu^4-\mu^4)+\alpha^{\prime}\alpha^{\prime}\mu^4\Sigma aa\) et sic porro, adeoque valor medius producti \(\xi^{0}\xi^{0}\Sigma\alpha\alpha\varepsilon\varepsilon\)
\[
=(\nu^4-\mu^4)\Sigma aa\alpha\alpha+\mu^4\Sigma aa.\Sigma\alpha\alpha
\]
Porro valor medius producti \(\alpha\alpha^{\prime}\varepsilon\varepsilon^{\prime}\xi^{0}\xi^{0}\) fit \(=2aa^{\prime}\alpha\alpha^{\prime}\mu^4\), valor medius producti \(\alpha\alpha^{\prime\prime}\varepsilon\varepsilon^{\prime\prime}\xi^{0}\xi^{0}\) perinde \(=2aa^{\prime\prime}\alpha\alpha^{\prime\prime}\mu^4\) etc., unde facile concluditur, valorem medium producti \(\xi^{0}\xi^{0}\Sigma\alpha\alpha^{\prime}\varepsilon\varepsilon^{\prime}\) fieri
\[
\begin{aligned}
&=2\mu^4\Sigma a\alpha a^{\prime}\alpha^{\prime}=\mu^4((\Sigma a\alpha)^2-\Sigma aa\alpha\alpha)\\
&=\mu^4(1-\Sigma aa\alpha\alpha)
\end{aligned}
\]
His collectis habemus valorem medium producti \(x^{0}x^{0}\xi^{0}\xi^{0}\)
\[
=(\nu^4-3\mu^4)\Sigma aa\alpha\alpha+2\mu^4+\mu^4\Sigma aa.\Sigma\alpha\alpha
\]

IV. Haud absimili modo invenitur valor medius producti \(x^{0}y^{0}\xi^{0}\eta^{0}\)
\[
\begin{aligned}
&=\nu^4\Sigma ab\alpha\varbeta+\mu^4\Sigma a\alpha b^{\prime}\varbeta^{\prime}\\
&\quad+\mu^4\Sigma ab\alpha^{\prime}\varbeta^{\prime}+\mu^4\Sigma a\varbeta b^{\prime}\alpha^{\prime}
\end{aligned}
\]
Sed habetur
\[
\begin{aligned}
\Sigma a\alpha b^{\prime}\varbeta^{\prime}&=\Sigma a\alpha.\Sigma b\varbeta-\Sigma a\alpha b\varbeta\\
\Sigma ab\alpha^{\prime}\varbeta^{\prime}&=\Sigma ab.\Sigma\alpha\varbeta-\Sigma ab\alpha\varbeta\\
\Sigma a\varbeta b^{\prime}\alpha^{\prime}&=\Sigma a\varbeta.\Sigma b\alpha-\Sigma a\varbeta b\alpha
\end{aligned}
\]
unde valor ille medius fit, propter \(\Sigma a\alpha=1,\allowbreak\Sigma b\varbeta=1,\allowbreak\Sigma a\varbeta=0,\allowbreak\Sigma b\alpha=0\),
\[
=(\nu^4-3\mu^4)\Sigma ab\alpha\varbeta+\mu^4(1+\Sigma ab.\Sigma\alpha\varbeta)
\]

V. Quum prorsus eodem modo valor medius producti \(x^{0}z^{0}\xi^{0}\zeta^{0}\) fiat
\[
=(\nu^4-3\mu^4)\Sigma ac\alpha\gamma+\mu^4(1+\Sigma ac.\Sigma\alpha\gamma)
\]
et sic porro, additio valorem medium producti \(x^{0}\xi^{0}(x^{0}\xi^{0}+y^{0}\eta^{0}+z^{0}\zeta^{0}+\text{etc.})\) suppeditat
\[
\begin{aligned}
&=(\nu^4-3\mu^4)\Sigma(a\alpha(a\alpha+b\varbeta+c\gamma+\text{etc.}))+(\rho+1)\mu^4\\
&\quad+\mu^4(\Sigma aa.\Sigma\alpha\alpha+\Sigma ab.\Sigma\alpha\varbeta+\Sigma ac.\Sigma\alpha\gamma+\text{etc.})\\
&=(\nu^4-3\mu^4)\Sigma(a\alpha(a\alpha+b\varbeta+c\gamma+\text{etc.}))+(\rho+2)\mu^4
\end{aligned}
\]

VI. Prorsus eodem modo valor medius producti \(y^{0}\eta^{0}(x^{0}\xi^{0}+y^{0}\eta^{0}+z^{0}\zeta^{0}+\text{etc.})\) eruitur
\SourceLeaf{057}
\[
=(\nu^4-3\mu^4)\Sigma(b\varbeta(a\alpha+b\varbeta+c\gamma+\text{etc.}))+(\rho+2)\mu^4
\]
dein valor medius producti \(z^{0}\zeta^{0}(x^{0}\xi^{0}+y^{0}\eta^{0}+z^{0}\zeta^{0}+\text{etc.})\)
\[
=(\nu^4-3\mu^4)\Sigma(c\gamma(a\alpha+b\varbeta+c\gamma+\text{etc.}))+(\rho+2)\mu^4
\]
et sic porro. Hinc per additionem prodit valor medius quadrati \((x^{0}\xi^{0}+y^{0}\eta^{0}+z^{0}\zeta^{0}+\text{etc.})^2\)
\[
=(\nu^4-3\mu^4)\Sigma((a\alpha+b\varbeta+c\gamma+\text{etc.})^2)+(\rho\rho+2\rho)\mu^4
\]

VII. Omnibus tandem rite collectis eruitur
\[
\begin{aligned}
N&=(\pi-2\rho)\nu^4+(\pi\pi-\pi-2\pi\rho+4\rho+\rho\rho)\mu^4\\
&\quad+(\nu^4-3\mu^4)\Sigma((a\alpha+b\varbeta+c\gamma+\text{etc.})^2)\\
&=(\pi-\rho)(\nu^4-\mu^4)+(\pi-\rho)^2\mu^4\\
&\quad-(\nu^4-3\mu^4)[\rho-\Sigma((a\alpha+b\varbeta+c\gamma+\text{etc.})^2)]
\end{aligned}
\]
Error itaque medius in determinatione ipsius \(\mu\mu\) per formulam
\[
\mu\mu=\frac{M}{\pi-\rho}
\]
metuendus erit
\[
=\BareRoot{\left\{\frac{\nu^4-\mu^4}{\pi-\rho}-\frac{\nu^4-3\mu^4}{(\pi-\rho)^2}.[\rho-\Sigma((a\alpha+b\varbeta+c\gamma+\text{etc.})^2)]\right\}}
\]

\Article{40}
Quantitas \(\Sigma((a\alpha+b\varbeta+c\gamma+\text{etc.})^2)\), quae in expressionem modo inventam ingreditur, generaliter quidem ad formam simpliciorem reduci nequit: nihilominus duo limites assignari possunt, inter quos ipsius valor necessario iacere debet. \textit{Primo} scilicet e relationibus supra evolutis facile demonstratur, esse
\[
\begin{aligned}
&(a\alpha+b\beta+c\gamma+\text{etc.})^2+(a\alpha^{\prime}+b\beta^{\prime}+c\gamma^{\prime}+\text{etc.})^2\\
&\quad+(a\alpha^{\prime\prime}+b\beta^{\prime\prime}+c\gamma^{\prime\prime}+\text{etc.})^2+\text{etc.}\\
&=a\alpha+b\beta+c\gamma+\text{etc.}
\end{aligned}
\]
unde concludimus, \(a\alpha+b\beta+c\gamma+\text{etc.}\) esse quantitatem positivam unitate minorem (saltem non maiorem). Idem valet de quantitate \(a^{\prime}\alpha^{\prime}+b^{\prime}\beta^{\prime}+c^{\prime}\gamma^{\prime}+\text{etc.}\), quippe cui aggregatum
\[
\begin{aligned}
&(a^{\prime}\alpha+b^{\prime}\beta+c^{\prime}\gamma+\text{etc.})^2+(a^{\prime}\alpha^{\prime}+b^{\prime}\beta^{\prime}+c^{\prime}\gamma^{\prime}+\text{etc.})^2\\
&\quad+(a^{\prime}\alpha^{\prime\prime}+b^{\prime}\beta^{\prime\prime}+c^{\prime}\gamma^{\prime\prime}\text{ etc.})^2+\text{etc.}
\end{aligned}
\]
aequale invenitur; ac perinde \(a^{\prime\prime}\alpha^{\prime\prime}+b^{\prime\prime}\beta^{\prime\prime}+c^{\prime\prime}\gamma^{\prime\prime}+\text{etc.}\) unitate minor erit, et sic

\SourceLeaf{058}%
porro. Hinc \(\Sigma((a\alpha+b\beta+c\gamma+\text{etc.})^2)\) necessario est minor quam \(\pi\). \textit{Secundo} habetur \(\Sigma(a\alpha+b\beta+c\gamma+\text{etc.})=\rho\), quoniam fit \(\Sigma a\alpha=1,\allowbreak\Sigma b\beta=1,\allowbreak\Sigma c\gamma=1\) etc.; unde facile deducitur, summam quadratorum \(\Sigma((a\alpha+b\beta+c\gamma+\text{etc.})^2)\) esse maiorem quam \(\frac{\rho\rho}{\pi}\), vel saltem non minorem. Hinc terminus
\[
\frac{\nu^4-3\mu^4}{(\pi-\rho)^2}.[\rho-\Sigma((a\alpha+b\beta+c\gamma+\text{etc.})^2)]
\]
necessario iacet inter limites \(-\frac{\nu^4-3\mu^4}{\pi-\rho}\) et \(\frac{\nu^4-3\mu^4}{\pi-\rho}.\frac{\rho}{\pi}\) vel, si latiores praeferimus, inter hos \(-\frac{\nu^4-3\mu^4}{\pi-\rho}\) et \(+\frac{\nu^4-3\mu^4}{\pi-\rho}\), et proin erroris medii in valore ipsius \(\mu\mu=\frac{M}{\pi-\rho}\) metuendi quadratum inter limites \(\frac{2\nu^4-4\mu^4}{\pi-\rho}\) et \(\frac{2\mu^4}{\pi-\rho}\), ita ut praecisionem quantamvis assequi liceat, si modo observationum multitudo fuerit satis magna.

Valde memorabile est, in hypothesi ea (art.\ 9, III), cui theoria quadratorum minimorum olim superstructa fuerat, illum terminum omnino excidere, et sicuti, ad eruendum valorem approximatum erroris medii observationum \(\mu\), in omnibus casibus aggregatum \(\lambda\lambda+\lambda^{\prime}\lambda^{\prime}+\lambda^{\prime\prime}\lambda^{\prime\prime}+\text{etc.}=M\) ita tractare oportet, ac si esset aggregatum \(\pi-\rho\) errorum fortuitorum, ita in illa hypothesi etiam praecisionem ipsam huius determinationis aequalem fieri ei, quam determinationi ex \(\pi-\rho\) erroribus veris tribuendam esse in art.\ 15 invenimus.
\par\nobreak\medskip\centerline{\rule{.25\linewidth}{.3pt}}

\clearpage
\pdfbookmark[0]{Supplementum theoriae combinationis observationum}{orig-supplementum}\hypertarget{orig-supplementum}{}\zlabel{orig-supplementum}
\thispagestyle{empty}
\SourceLeaf{060}
\begin{center}
\vspace*{2em}
{\Large SUPPLEMENTUM\par}
\bigskip
{\Large THEORIAE\par}
\bigskip
{\Large\bfseries COMBINATIONIS OBSERVATIONUM\par}
\bigskip
{\large ERRORIBUS MINIMIS OBNOXIAE\par}
\bigskip
AUCTORE\par
\bigskip
{\large CAROLO FRIDERICO GAUSS\par}
\bigskip
{\small SOCIETATI REGIAE SCIENTIARUM EXHIBITUM 1826. SEPT. 16.\par}
\bigskip
\rule{.7\linewidth}{.3pt}\par
\bigskip
Commentationes societatis regiae scientiarum Gottingensis recentiores.
\mbox{Vol.~\textsc{vi}.}
\par\medskip
Gottingae MDCCCXXVIII.
\par\bigskip
\rule{.7\linewidth}{.3pt}
\end{center}
\clearpage
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{orig-supplementum-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}

\SourceLeaf{062}
\begin{center}
{\large SUPPLEMENTUM\par}
\medskip THEORIAE\par
\medskip {\large COMBINATIONIS OBSERVATIONUM\par}
\medskip ERRORIBUS MINIMIS OBNOXIAE.\par
\medskip\rule{.25\linewidth}{.3pt}
\end{center}
\Article{1}
In tractatione theoriae combinationis observationum Volumini V Commentationum Recentiorum inserta supposuimus, quantitates eas, quarum valores per observationes praecisione absoluta non gaudentes propositi sunt, a certis elementis incognitis ita pendere, ut in forma functionum datarum horum elementorum exhibitae sint, reique cardinem in eo verti, ut haec elementa quam exactissime ex observationibus deriventur.

In plerisque quidem casibus suppositio ista immediate locum habet. In aliis vero casibus problematis conditio paullo aliter se offert, ita ut primo aspectu dubium videatur, quonam pacto ad formam requisitam reduci possit. Haud raro scilicet accidit, ut quantitates eae, ad quas referuntur observationes, nondum exhibitae sint in forma functionum certorum elementorum, neque etiam ad talem formam reducibiles videantur, saltem non commode vel sine ambagibus: dum, ex altera parte, rei indoles quasdam conditiones suppeditat, quibus valores veri quantitatum observatarum exacte et necessario satisfacere debent.

Attamen, re propius considerata, facile perspicitur, hunc casum ab altero revera essentialiter haud differre, sed ad eundem reduci posse. Designando scilicet multitudinem quantitatum observatarum per \(\pi\), multitudinem aequationum conditionalium autem per \(\sigma\), eligendoque e prioribus \(\pi-\sigma\) ad lubitum, nihil impedit, quominus has ipsas pro elementis accipiamus, reliquasque, quarum mul\SourceLeaf{063}%
titudo erit \(\sigma\), adiumento aequationum conditionalium tamquam functiones illarum consideremus, quo pacto res ad suppositionem nostram reducta erit.

Verum enim vero etiamsi haec via in permultis casibus satis commode ad finem propositum perducat, tamen negari non potest, eam minus genuinam, operaeque adeo pretium esse, problema in ista altera forma seorsim tractare, tantoque magis. quod solutionem perelegantem admittit. Quin adeo, quum haec solutio nova ad calculos expeditiores perducat, quam solutio problematis in statu priore, quoties \(\sigma\) est minor quam \(\frac12\pi\), sive quod idem est, quoties multitudo elementorum in commentatione priore per \(\rho\) denotata maior est quam \(\frac12\pi\), solutionem novam, quam in commentatione praesenti explicabimus, in tali casu praeferre conveniet priori, siquidem aequationes conditionales e problematis indole absque ambagibus depromere licet.

\Article{2}
Designemus per \(v,v^{\prime},v^{\prime\prime}\) etc. quantitates, multitudine \(\pi\), quarum valores per observationem innotescunt, pendeatque quantitas incognita ab illis tali modo, ut per functionem datam illarum, puta \(u\), exhibeatur: sint porro \(l,l^{\prime},l^{\prime\prime}\) etc. valores quotientium differentialium
\[
\frac{\mathrm du}{\mathrm dv},\quad \frac{\mathrm du}{\mathrm dv^{\prime}},\quad \frac{\mathrm du}{\mathrm dv^{\prime\prime}}\ \text{etc.}
\]
valoribus veris quantitatum \(v,v^{\prime},v^{\prime\prime}\) etc. respondentes. Quemadmodum igitur per substitutionem horum valorum verorum in functione \(u\) huius valor verus prodit, ita, si pro \(v.\ v^{\prime},v^{\prime\prime}\) etc. valores erroribus \(e,e^{\prime},e^{\prime\prime}\) etc resp. a veris discrepantes substituuntur, obtinebitur valor erroneus incognitae, cuius error statui potest
\[
=le+l^{\prime}e^{\prime}+l^{\prime\prime}e^{\prime\prime}+\text{etc.}
\]
siquidem, quod semper supponemus, errores \(e,e^{\prime},e^{\prime\prime}\) etc. tam exigui sunt, ut (pro functione \(u\) non lineari) quadrata et producta negligere liceat. Et quamquam magnitudo errorum \(e,e^{\prime},e^{\prime\prime}\) etc. incerta maneat, tamen incertitudinem tali incognitae determinationi inhaerentem generaliter aestimare licet, et quidem per errorem medium in tali determinatione metuendum, qui per principia commentationis prioris fit
\[
=\BareRoot{(llmm+l^{\prime}l^{\prime}m^{\prime}m^{\prime}+l^{\prime\prime}l^{\prime\prime}m^{\prime\prime}m^{\prime\prime}+\text{etc.})}
\]
\SourceLeaf{064}%
denotantibus \(m,m^{\prime},m^{\prime\prime}\) etc. errores medios observationum, aut si singulae observationes aequali incertitudini obnoxiae sunt,
\[
=m\BareRoot{(ll+l^{\prime}l^{\prime}+l^{\prime\prime}l^{\prime\prime}+\text{etc.})}
\]
Manifesto in hoc calculo pro \(l,l^{\prime},l^{\prime\prime}\) etc. aequali iure etiam eos valores quotientium differentialium adoptare licebit, qui valoribus observatis quantitatum \(v,v^{\prime},v^{\prime\prime}\) etc. respondent.

\Article{3}
Quoties quantitates \(v,v^{\prime},v^{\prime\prime}\) etc. penitus inter se sunt independentes, incognita unico tantum modo per illas determinari poterit: quamobrem tunc illam incertitudinem nullo modo nec evitare neque diminuere licet, et circa valorem incognitae ex observationibus deducendum nihil arbitrio relinquitur.

At longe secus se habet res, quoties inter quantitates \(v,v^{\prime},v^{\prime\prime}\) etc. mutua dependentia intercedit, quam per \(\sigma\) aequationes conditionales
\[
X=0,\quad Y=0,\quad Z=0\ \text{etc.}
\]
exprimi supponemus, denotantibus \(X,Y,Z\) etc. functiones datas indeterminatarum \(v,v^{\prime},v^{\prime\prime}\) etc. In hoc casu incognitam nostram infinitis modis diversis per combinationes quantitatum \(v,v^{\prime},v^{\prime\prime}\) etc. determinare licet, quum manifesto loco functionis \(u\) adoptari possit quaecunque alia \(U\) ita comparata, ut \(U-u\) indefinite evanescat, statuendo \(X=0,\ Y=0,\ Z=0\) etc.

In applicatione ad casum determinatum nulla quidem hinc prodiret differentia respectu valoris incognitae, si observationes absoluta praecisione gauderent: sed quatenus hae erroribus obnoxiae manent, manifesto in genere alia combinatio alium valorem incognitae afferet. Puta, loco erroris
\[
le+l^{\prime}e^{\prime}+l^{\prime\prime}e^{\prime\prime}+\text{etc.}
\]
quem functio \(u\) commiserat, iam habebimus
\[
Le+L^{\prime}e^{\prime}+L^{\prime\prime}e^{\prime\prime}+\text{etc.}
\]
si functionem \(U\) adoptamus, atque valores quotientium differentialium \(\frac{\mathrm dU}{\mathrm dv},\frac{\mathrm dU}{\mathrm dv^{\prime}},\frac{\mathrm dU}{\mathrm dv^{\prime\prime}}\) etc. resp. per \(L,L^{\prime},L^{\prime\prime}\) etc. denotamus. Et quamquam errores ipsos assignare nequeamus, tamen errores medios in diversis observationum combinationibus me%
%
\SourceLeaf{065}%
tuendos inter se comparare licebit: optimaque combinatio ea erit, in qua hic error medius quam minimus evadit. Qui quum fiat
\[
=\BareRoot{(LLmm+L^{\prime}L^{\prime}m^{\prime}m^{\prime}+L^{\prime\prime}L^{\prime\prime}m^{\prime\prime}m^{\prime\prime}+\text{etc.})}
\]
in id erit incumbendum, ut aggregatum \(LLmm+L^{\prime}L^{\prime}m^{\prime}m^{\prime}+L^{\prime\prime}L^{\prime\prime}m^{\prime\prime}m^{\prime\prime}+\text{etc.}\) nanciscatur valorem minimum.

\Article{4}
Quum varietas infinita functionum \(U\), quae secundum conditionem in art. praec. enunciatam ipsius \(u\) vice fungi possunt, eatenus tantum hic consideranda veniat, quatenus diversa systemata valorum coëfficientium \(L,L^{\prime},L^{\prime\prime}\) etc. inde sequuntur, indagare oportebit ante omnia nexum, qui inter cuncta systemata admissibilia locum habere debet. Designemus valores determinatos quotientium differentialium partialium
\[
\begin{array}{ccc l}
\dfrac{\mathrm dX}{\mathrm dv},&\dfrac{\mathrm dX}{\mathrm dv^{\prime}},&\dfrac{\mathrm dX}{\mathrm dv^{\prime\prime}}&\text{etc.}\\[5pt]
\dfrac{\mathrm dY}{\mathrm dv},&\dfrac{\mathrm dY}{\mathrm dv^{\prime}},&\dfrac{\mathrm dY}{\mathrm dv^{\prime\prime}}&\text{etc.}\\[5pt]
\dfrac{\mathrm dZ}{\mathrm dv},&\dfrac{\mathrm dZ}{\mathrm dv^{\prime}},&\dfrac{\mathrm dZ}{\mathrm dv^{\prime\prime}}&\text{etc. etc.}
\end{array}
\]
quos obtinent, si ipsis \(v,v^{\prime},v^{\prime\prime}\) etc. valores veri tribuuntur, resp. per
\[
\begin{array}{ccc l}
a,&a^{\prime},&a^{\prime\prime}&\text{etc.}\\
b,&b^{\prime},&b^{\prime\prime}&\text{etc.}\\
c,&c^{\prime},&c^{\prime\prime}&\text{etc. etc.}
\end{array}
\]
patetque, si ipsis \(v,v^{\prime},v^{\prime\prime}\) etc. accedere concipiantur talia incrementa \(\mathrm dv,\mathrm dv^{\prime},\mathrm dv^{\prime\prime}\) etc., per quae \(X,Y,Z\) etc. non mutentur, adeoque singulae maneant \(=0\), i. e. satisfacientia aequationibus
\[
\begin{aligned}
0&=a\mathrm dv+a^{\prime}\mathrm dv^{\prime}+a^{\prime\prime}\mathrm dv^{\prime\prime}+\text{etc.}\\
0&=b\mathrm dv+b^{\prime}\mathrm dv^{\prime}+b^{\prime\prime}\mathrm dv^{\prime\prime}+\text{etc.}\\
0&=c\mathrm dv+c^{\prime}\mathrm dv^{\prime}+c^{\prime\prime}\mathrm dv^{\prime\prime}+\text{etc. etc.}
\end{aligned}
\]
etiam \(u-U\) non mutari debere, adeoque fieri
\[
0=(l-L)\mathrm dv+(l^{\prime}-L^{\prime})\mathrm dv^{\prime}+(l^{\prime\prime}-L^{\prime\prime})\mathrm dv^{\prime\prime}+\text{etc.}
\]
\SourceLeaf{066}%
Hinc facile concluditur, coëfficientes \(L,L^{\prime},L^{\prime\prime}\) etc. contentos esse debere sub formulis talibus
\[
\begin{aligned}
L&=l+ax+by+cz+\text{etc.}\\
L^{\prime}&=l^{\prime}+a^{\prime}x+b^{\prime}y+c^{\prime}z+\text{etc.}\\
L^{\prime\prime}&=l^{\prime\prime}+a^{\prime\prime}x+b^{\prime\prime}y+c^{\prime\prime}z+\text{etc.}
\end{aligned}
\]
etc., denotantibus \(x,y,z\) etc. multiplicatores determinatos. Vice versa patet, si systema multiplicatorum determinatorum \(x,y,z\) etc. ad lubitum assumatur, semper assignari posse functionem \(U\) talem, cui valores ipsorum \(L,L^{\prime},L^{\prime\prime}\) etc. his aequationibus conformes respondeant, et quae pro conditione in art. praec. enunciata ipsius \(u\) vice fungi possit: quin adeo hoc infinitis modis diversis effici posse. Modus simplicissimus erit statuere \(U=u+xX+yY+zZ+\text{etc.}\); generalius statuere licet \(U=u+xX+yY+zZ+\text{etc.}+u^{\prime}\), denotante \(u^{\prime}\) talem functionem indeterminatarum \(v,v^{\prime},v^{\prime\prime}\) etc., quae semper evanescit pro \(X=0,\ Y=0,\ Z=0\) etc., et cuius valor in casu determinato de quo agitur fit maximus vel minimus. Sed ad institutum nostrum nulla hinc oritur differentia.

\Article{5}
Facile iam erit, multiplicatoribus \(x,y,z\) etc. valores tales tribuere, ut aggregatum
\[
LLmm+L^{\prime}L^{\prime}m^{\prime}m^{\prime}+L^{\prime\prime}L^{\prime\prime}m^{\prime\prime}m^{\prime\prime}+\text{etc.}
\]
assequatur valorem minimum. Manifesto ad hunc finem haud opus est cognitione errorum mediorum \(m,m^{\prime},m^{\prime\prime}\) etc. absoluta, sed sufficit ratio, quam inter se tenent. Introducemus itaque ipsorum loco pondera observationum \(p,p^{\prime},p^{\prime\prime}\) etc., i. e. numeros quadratis \(mm,m^{\prime}m^{\prime},m^{\prime\prime}m^{\prime\prime}\) etc. reciproce proportionales, pondere alicuius observationis ad lubitum pro unitate accepto. Quantitates \(x,y,z\) etc. itaque sic determinari debebunt, ut polynomium indefinitum
\[
\begin{gathered}
\frac{(ax+by+cz+\text{etc.}+l)^2}{p}+\frac{(a^{\prime}x+b^{\prime}y+c^{\prime}z+\text{etc.}+l^{\prime})^2}{p^{\prime}}\\[4pt]
{}+\frac{(a^{\prime\prime}x+b^{\prime\prime}y+c^{\prime\prime}z+\text{etc.}+l^{\prime\prime})^2}{p^{\prime\prime}}+\text{etc.}
\end{gathered}
\]
nanciscatur valorem minimum, quod fieri supponemus per valores \textit{determinatos} \(x^{0},y^{0},z^{0}\) etc.

Introducendo denotationes sequentes
\SourceLeaf{067}
\[
\begin{aligned}
\frac{aa}{p}+\frac{a^{\prime}a^{\prime}}{p^{\prime}}+\frac{a^{\prime\prime}a^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}&=[aa]\\[4pt]
\frac{ab}{p}+\frac{a^{\prime}b^{\prime}}{p^{\prime}}+\frac{a^{\prime\prime}b^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}&=[ab]\\[4pt]
\frac{ac}{p}+\frac{a^{\prime}c^{\prime}}{p^{\prime}}+\frac{a^{\prime\prime}c^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}&=[ac]\\[4pt]
\frac{bb}{p}+\frac{b^{\prime}b^{\prime}}{p^{\prime}}+\frac{b^{\prime\prime}b^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}&=[bb]\\[4pt]
\frac{bc}{p}+\frac{b^{\prime}c^{\prime}}{p^{\prime}}+\frac{b^{\prime\prime}c^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}&=[bc]\\[4pt]
\frac{cc}{p}+\frac{c^{\prime}c^{\prime}}{p^{\prime}}+\frac{c^{\prime\prime}c^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}&=[cc]
\end{aligned}
\]
\begin{center}etc. nec non\end{center}
\[
\begin{aligned}
\frac{al}{p}+\frac{a^{\prime}l^{\prime}}{p^{\prime}}+\frac{a^{\prime\prime}l^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}&=[al]\\[4pt]
\frac{bl}{p}+\frac{b^{\prime}l^{\prime}}{p^{\prime}}+\frac{b^{\prime\prime}l^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}&=[bl]\\[4pt]
\frac{cl}{p}+\frac{c^{\prime}l^{\prime}}{p^{\prime}}+\frac{c^{\prime\prime}l^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}&=[cl]
\end{aligned}
\]
\begin{center}etc.\end{center}
manifesto conditio minimi requirit, ut fiat
\[
\left.\begin{aligned}
0&=[aa]x^{0}+[ab]y^{0}+[ac]z^{0}+\text{etc.}+[al]\\
0&=[ab]x^{0}+[bb]y^{0}+[bc]z^{0}+\text{etc.}+[bl]\\
0&=[ac]x^{0}+[bc]y^{0}+[cc]z^{0}+\text{etc.}+[cl]\\
&\text{etc.}
\end{aligned}\right\}\ (1)
\]
Postquam quantitates \(x^{0},y^{0},z^{0}\) etc. per eliminationem hinc derivatae sunt, statuetur
\[
\left.\begin{aligned}
ax^{0}+by^{0}+cz^{0}+\text{etc.}+l&=L\\
a^{\prime}x^{0}+b^{\prime}y^{0}+c^{\prime}z^{0}+\text{etc.}+l^{\prime}&=L^{\prime}\\
a^{\prime\prime}x^{0}+b^{\prime\prime}y^{0}+c^{\prime\prime}z^{0}+\text{etc.}+l^{\prime\prime}&=L^{\prime\prime}\\
\text{etc.}\quad&
\end{aligned}\right\}\ (2)
\]
His ita factis, functio quantitatum \(v,v^{\prime},v^{\prime\prime}\) etc. ea ad determinationem incognitae nostrae maxime idonea minimaeque incertitudini obnoxia erit, cuius quotientes differentiales partiales in casu determinato de quo agitur habent valores \(L,L^{\prime},L^{\prime\prime}\) etc. resp., pondusque huius determinationis, quod per \(P\) denotabimus, erit
%
\SourceLeaf{068}
\[
=\frac{1}{\dfrac{LL}{p}+\dfrac{L^{\prime}L^{\prime}}{p^{\prime}}+\dfrac{L^{\prime\prime}L^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}}\quad(3)
\]
sive \(\frac1P\) erit valor polynomii supra allati pro eo systemate valorum quantitatum \(x,y,z\) etc., per quod aequationibus (1) satisfit.

\Article{6}
In art. praec. eam functionem \(U\) dignoscere docuimus, quae determinationi maxime idoneae incognitae nostrae inservit: videamus iam, quemnam \textit{valorem} incognita hoc modo assequatur. Designetur hic valor per \(K\), qui itaque oritur, si in \(U\) valores observati quantitatum \(v,v^{\prime},v^{\prime\prime}\) etc. substituuntur; per eandem substitutionem obtineat functio \(u\) valorem \(k\); denique sit \(\kappa\) valor verus incognitae, qui proin e valoribus veris quantitatum \(v,v^{\prime},v^{\prime\prime}\) etc. proditurus esset, si hos vel in \(U\) vel in \(u\) substituere possemus. Hinc itaque erit
\[
\begin{aligned}
k&=\kappa+le+l^{\prime}e^{\prime}+l^{\prime\prime}e^{\prime\prime}+\text{etc.}\\
K&=\kappa+Le+L^{\prime}e^{\prime}+L^{\prime\prime}l^{\prime\prime}+\text{etc.}
\end{aligned}
\]
adeoque
\[
K=k(L-l)e+(L^{\prime}-l^{\prime})e^{\prime}+(L^{\prime\prime}-l^{\prime\prime})e^{\prime\prime}+\text{etc.}
\]
Substituendo in hac aequatione pro \(L-l,\ L^{\prime}-l^{\prime},\ L^{\prime\prime}-l^{\prime\prime}\) etc. valores ex (2), statuendoque
\[
\left.\begin{aligned}
ae+a^{\prime}e^{\prime}+a^{\prime\prime}e^{\prime\prime}+\text{etc.}&=\mathfrak A\\
be+b^{\prime}e^{\prime}+b^{\prime\prime}e^{\prime\prime}+\text{etc.}&=\mathfrak B\\
ce+c^{\prime}e^{\prime}+c^{\prime\prime}e^{\prime\prime}+\text{etc.}&=\mathfrak C
\end{aligned}\right\}\ (4)
\]
etc., habebimus
\[
K=k+\mathfrak A x^{0}+\mathfrak B y^{0}+\mathfrak C z^{0}\ \text{etc.}\qquad(5)
\]
Valores quantitatum \(\mathfrak A,\mathfrak B,\mathfrak C\) etc. per formulas (4) quidem calculare non possumus, quum errores \(e,e^{\prime},e^{\prime\prime}\) etc. maneant incogniti; at sponte manifestum est, illos nihil aliud esse, nisi valores functionum \(X,Y,Z\) etc., qui prodeunt, si pro \(v,v^{\prime},v^{\prime\prime}\) etc. valores observati substituuntur. Hoc modo systema aequationum (1), (3), (5) completam problematis nostri solutionem exhibet, quum ea, quae in fine art. 2. de computo quantitatum \(l,l^{\prime},l^{\prime\prime}\) etc, valoribus observatis quantita\SourceLeaf{069}%
tum \(v,v^{\prime},v^{\prime\prime}\) etc. superstruendo monuimus, manifesto aequali iure ad computum quantitatum \(a,a^{\prime},a^{\prime\prime}\) etc. \(b,b^{\prime},b^{\prime\prime}\) etc. etc. extendere liceat.

\Article{7}
Loco formulae (3), pondus determinationis maxime plausibilis exprimentis, plures aliae exhiberi possunt, quas evolvere operae pretium erit.

Primo observamus, si aequationes (2) resp. per \(\frac ap,\ \frac{a^{\prime}}{p^{\prime}},\ \frac{a^{\prime\prime}}{p^{\prime\prime}}\) etc. multiplicentur et addantur. prodire
\[\relax
[aa]x^{0}+[ab]y^{0}+[ac]z^{0}+\text{etc.}=\frac{aL}{p}+\frac{a^{\prime}L^{\prime}}{p^{\prime}}+\frac{a^{\prime\prime}L^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}
\]
Pars ad laevam fit \(=0\), partem ad dextram iuxta analogiam per \([aL]\) denotamus; habemus itaque
\[\relax
[aL]=0,\quad\text{et prorsus simili modo}\quad[bL]=0,\ [cL]=0\ \text{etc.}
\]
Multiplicando porro aequationes (2) deinceps per \(\frac Lp,\ \frac{L^{\prime}}{p^{\prime}},\ \frac{L^{\prime\prime}}{p^{\prime\prime}}\) etc., et addendo, invenimus
\[
\frac{lL}{p}+\frac{l^{\prime}L^{\prime}}{p^{\prime}}+\frac{l^{\prime\prime}L^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}=\frac{LL}{p}+\frac{L^{\prime}L^{\prime}}{p^{\prime}}+\frac{L^{\prime\prime}L^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}
\]
unde obtinemus expressionem \textit{secundam} pro pondere,
\[
P=\frac{1}{\dfrac{lL}{p}+\dfrac{l^{\prime}L^{\prime}}{p^{\prime}}+\dfrac{l^{\prime\prime}L^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}}
\]
Denique multiplicando aequationes (2) deinceps per \(\frac lp,\ \frac{l^{\prime}}{p^{\prime}},\ \frac{l^{\prime\prime}}{p^{\prime\prime}}\) etc., et addendo, pervenimus ad expressionem \textit{tertiam} ponderis
\[
P=\frac{1}{[al]x^{0}+[bl]y^{0}+[cl]z^{0}+\text{etc.}+[ll]}
\]
si ad instar reliquarum denotationum statuimus
\[
\frac{ll}{p}+\frac{l^{\prime}l^{\prime}}{p^{\prime}}+\frac{l^{\prime\prime}l^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}=[ll]
\]
Hinc adiumento aequationum (1) facile fit transitus ad \textit{expressionem quartam}, quam ita exhibemus:
\[
\begin{aligned}
\frac1P=[ll]&-[aa]x^{0}x^{0}-[bb]y^{0}y^{0}-[cc]z^{0}z^{0}-\text{etc.}\\
&-2[ab]x^{0}y^{0}-2[ac]x^{0}z^{0}-2[bc]y^{0}z^{0}-\text{etc.}
\end{aligned}
\]
%
\SourceLeaf{070}
\Article{8}
Solutio generalis, quam hactenus explicavimus, ei potissimum casui adaptata est, ubi \textit{una} incognita a quantitatibus observatis pendens determinanda est. Quoties vero plures incognitae ab iisdem observationibus pendentes valores maxime plausibiles exspectant, vel quoties adhuc incertum est, quasnam potissimum incognitas ex observationibus derivare oporteat, has alia ratione praeparare conveniet, cuius evolutionem iam aggredimur.

Considerabimus quantitates \(x,y,z\) etc. tamquam indeterminatas, statuemus
\[
\left.\begin{aligned}\relax
[aa]x+[ab]y+[ac]z+\text{etc.}&=\xi\\
[ab]x+[bb]y+[bc]z+\text{etc.}&=\eta\\
[ac]x+[bc]y+[cc]z+\text{etc.}&=\zeta
\end{aligned}\right\}\ (6)
\]
etc., supponemusque, per eliminationem hinc sequi
\[
\left.\begin{aligned}\relax
[\alpha\alpha]\xi+[\alpha\beta]\eta+[\alpha\gamma]\zeta+\text{etc.}&=x\\
[\beta\alpha]\xi+[\beta\beta]\eta+[\beta\gamma]\zeta+\text{etc.}&=y\\
[\gamma\alpha]\xi+[\gamma\beta]\eta+[\gamma\gamma]\zeta+\text{etc.}&=z
\end{aligned}\right\}\ (7)
\]
etc.

Ante omnia hic observare oportet, coëfficientes symmetrice positos necessario aequales fieri, puta
\[
\begin{aligned}\relax
[\beta\alpha]&=[\alpha\beta]\\
[\gamma\alpha]&=[\alpha\gamma]\\
[\gamma\beta]&=[\beta\gamma]\\
\text{etc.}&
\end{aligned}
\]
quod quidem e theoria generali eliminationis in aequationibus linearibus sponte sequitur, sed etiam infra, absque illa, directe demonstrabitur.

Habebimus itaque
\[
\left.\begin{aligned}
x^{0}&=-[\alpha\alpha].[al]-[\alpha\varbeta].[bl]-[\alpha\gamma].[cl]-\text{etc.}\\
y^{0}&=-[\alpha\varbeta].[al]-[\varbeta\varbeta].[bl]-[\varbeta\gamma].[cl]-\text{etc.}\\
z^{0}&=-[\alpha\gamma].[al]-[\varbeta\gamma].[bl]-[\gamma\gamma].[cl]-\text{etc.}
\end{aligned}\right\}\ (8)
\]
\begin{center}etc.\end{center}
unde, si statuimus
\SourceLeaf{071}
\[
\left.\begin{aligned}\relax
[\alpha\alpha]\mathfrak A+[\alpha\beta]\mathfrak B+[\alpha\gamma]\mathfrak C+\text{etc.}&=A\\
[\alpha\beta]\mathfrak A+[\beta\beta]\mathfrak B+[\beta\gamma]\mathfrak C+\text{etc.}&=B\\
[\alpha\gamma]\mathfrak A+[\beta\gamma]\mathfrak B+[\gamma\gamma]\mathfrak C+\text{etc.}&=C
\end{aligned}\right\}\ (9)
\]
etc., obtinemus
\[
K=k-A[al]-B[bl]-C[cl]-\text{etc.}
\]
vel si insuper statuimus
\[
\left.\begin{aligned}
aA+bB+cC+\text{etc.}&=p\varepsilon\\
a^{\prime}A+b^{\prime}B+c^{\prime}C+\text{etc.}&=p^{\prime}\varepsilon^{\prime}\\
a^{\prime\prime}A+b^{\prime\prime}B+c^{\prime\prime}C+\text{etc.}&=p^{\prime\prime}\varepsilon^{\prime\prime}
\end{aligned}\right\}\ (10)
\]
etc., erit
\[
K=k-l\varepsilon-l^{\prime}\varepsilon^{\prime}-l^{\prime\prime}\varepsilon^{\prime\prime}-\text{etc.}\qquad(11)
\]
\Article{9}
Comparatio aequationum (7), (9) docet, quantitates auxiliares \(A,B,C\) etc. esse valores indeterminatarum \(x,y,z\) etc. respondentes valoribus indeterminatarum \(\xi,\eta,\zeta\) etc. his \(\xi=\mathfrak A,\ \eta=\mathfrak B,\ \zeta=\mathfrak C\) etc., unde patet haberi
\[
\left.\begin{aligned}\relax
[aa]A+[ab]B+[ac]C+\text{etc.}&=\mathfrak A\\
[ab]A+[bb]B+[bc]C+\text{etc.}&=\mathfrak B\\
[ac]A+[bc]B+[cc]C+\text{etc.}&=\mathfrak C
\end{aligned}\right\}\ (12)
\]
etc. Multiplicando itaque aequationes (10) resp. per \(\frac ap,\ \frac{a^{\prime}}{p^{\prime}},\ \frac{a^{\prime\prime}}{p^{\prime\prime}}\) etc.\(\cdot\) et addendo, obtinemus
\[
\left.\begin{aligned}
\mathfrak A&=a\varepsilon+a^{\prime}\varepsilon^{\prime}+a^{\prime\prime}\varepsilon^{\prime\prime}+\text{etc.}\\
\text{et prorsus simili modo}\quad&\\
\mathfrak B&=b\varepsilon+b^{\prime}\varepsilon^{\prime}+b^{\prime\prime}\varepsilon^{\prime\prime}+\text{etc.}\\
\mathfrak C&=c\varepsilon+c^{\prime}\varepsilon^{\prime}+c^{\prime\prime}\varepsilon^{\prime\prime}+\text{etc.}
\end{aligned}\right\}\ (13)
\]
etc. Iam quum \(\mathfrak A\) sit valor functionis \(X\), si pro \(v,v^{\prime},v^{\prime\prime}\) etc. valores observati substituuntur, facile perspicietur, si his applicentur correctiones \(-\varepsilon,\ -\varepsilon^{\prime},\ -\varepsilon^{\prime\prime}\) etc. resp., functionem \(X\) hinc adepturam esse valorem \(0\), et perinde functiones
%
\SourceLeaf{072}
\(Y,Z\) etc. hinc ad valorem evanescentem reductum iri. Simili ratione ex aequatione (11) colligitur, \(K\) esse valorem functionis \(u\) ex eadem substitutione emergentem.

Applicationem correctionum \(-\varepsilon,-\varepsilon^{\prime},-\varepsilon^{\prime\prime}\) etc. ad observationes, vocabimus \textit{observationum compensationem}, manifestoque deducti sumus ad conclusionem gravissimam, puta, observationes eo quem docuimus modo compensatas omnibus aequationibus conditionalibus exacte satisfacere, atque cuilibet quantitati ab observationibus quomodocunque pendenti eum ipsum valorem conciliare, qui ex observationum non mutatarum combinatione maxime idonea emergeret. Quum itaque impossibile sit, errores ipsos \(e,e^{\prime},e^{\prime\prime}\) etc. ex aequationibus conditionalibus eruere, quippe quarum multitudo haud sufficit, saltem \textit{errores maxime plausibiles} nacti sumus, qua denominatione quantitates \(\varepsilon,\varepsilon^{\prime},\varepsilon^{\prime\prime}\) etc. designare licebit.

\Article{10}
Quum multitudo observationum maior esse supponatur multitudine aequationum conditionalium, praeter systema correctionum maxime plausibilium \(-\varepsilon,-\varepsilon^{\prime},-\varepsilon^{\prime\prime}\) etc. infinite multa alia inveniri possunt, quae aequationibus conditionalibus satisfaciant, operaeque pretium est indagare, quomodo haec ad illud se habeant. Constituant itaque \(-E,-E^{\prime},-E^{\prime\prime}\) etc. tale systema a maxime plausibili diversum, habebimusque
\[
\begin{aligned}
aE+a^{\prime}E^{\prime}+a^{\prime\prime}E^{\prime\prime}+\text{etc.}&=\mathfrak A\\
bE+b^{\prime}E^{\prime}+b^{\prime\prime}E^{\prime\prime}+\text{etc.}&=\mathfrak B\\
cE+c^{\prime}E^{\prime}+c^{\prime\prime}E^{\prime\prime}+\text{etc.}&=\mathfrak C
\end{aligned}
\]
etc. Multiplicando has aequationes resp. per \(A,B,C\) etc. et addendo, obtinemus adiumento aequationum (10)
\[
p\varepsilon E+p^{\prime}\varepsilon^{\prime}E^{\prime}+p^{\prime\prime}\varepsilon^{\prime\prime}E^{\prime\prime}+\text{etc.}=A\mathfrak A+B\mathfrak B+C\mathfrak C+\text{etc.}
\]
Prorsus vero simili modo aequationes (13) suppeditant
\[
p\varepsilon\varepsilon+p^{\prime}\varepsilon^{\prime}\varepsilon^{\prime}+p^{\prime\prime}\varepsilon^{\prime\prime}\varepsilon^{\prime\prime}+\text{etc.}=A\mathfrak A+B\mathfrak B+C\mathfrak C+\text{etc.}\quad(14)
\]
E combinatione harum duarum aequationum facile deducitur
\[
\begin{aligned}
&pEE+p^{\prime}E^{\prime}E^{\prime}+p^{\prime\prime}E^{\prime\prime}E^{\prime\prime}+\text{etc.}\\
&=p\varepsilon\varepsilon+p^{\prime}\varepsilon^{\prime}\varepsilon^{\prime}+p^{\prime\prime}\varepsilon^{\prime\prime}\varepsilon^{\prime\prime}+\text{etc.}
\\&\qquad+p(E-\varepsilon)^2+p^{\prime}(E^{\prime}-\varepsilon^{\prime})^2+p^{\prime\prime}(E^{\prime\prime}-\varepsilon^{\prime\prime})^2+\text{etc.}
\end{aligned}
\]
\SourceLeaf{073}
Aggregatum \(pEE+p^{\prime}E^{\prime}E^{\prime}+p^{\prime\prime}E^{\prime\prime}E^{\prime\prime}+\text{etc.}\) itaque necessario \textit{maius} erit aggregato \(p\varepsilon\varepsilon+p^{\prime}\varepsilon^{\prime}\varepsilon^{\prime}+p^{\prime\prime}\varepsilon^{\prime\prime}\varepsilon^{\prime\prime}+\text{etc.}\), quod enuntiari potest tamquam

\textsc{Theorema.} \textit{Aggregatum quadratorum correctionum, per quas observationes cum aequationibus conditionalibus conciliare licet, per pondera observationum resp. multiplicatorum, fit minimum, si correctiones maxime plausibiles adoptantur.}

Hoc est ipsum principium quadratorum minimorum, ex quo etiam aequationes (12), (10) facile immediate derivari possunt. Ceterum pro hoc aggregato minimo, quod in sequentibus per \(S\) denotabimus, aequatio (14) nobis suppeditat expressionem \(\mathfrak A A+B\mathfrak B+C\mathfrak C+\text{etc.}\)

\Article{11}
Determinatio errorum maxime plausibilium, quum a coëfficientibus \(l,l^{\prime},l^{\prime\prime}\) etc. independens sit, manifesto praeparationem commodissimam sistit, ad quemvis usum, in quem observationes vertere placuerit. Praeterea perspicuum est, ad illud negotium haud opus esse eliminatione \textit{indefinita} seu cognitione coëfficientium \([\alpha\alpha],[\alpha\beta]\) etc., nihilque aliud requiri, nisi ut quantitates auxiliares \(A,B,C\) etc., quas in sequentibus \textit{correlata} aequationum conditionalium \(X=0,\ Y=0,\ Z=0\) etc. vocabimus, ex aequationibus (12) per eliminationem definitam eliciantur atque in formulis (10) substituantur.

Quamquam vero haec methodus nihil desiderandum linquat, quoties quantitatum ab observationibus pendentium valores maxime plausibiles tantummodo requiruntur, tamen res secus se habere videtur, quoties insuper pondus alicuius determinationis in votis est, quum ad hunc finem, prout hac vel illa quatuor expressionum supra traditarum uti placuerit, cognitio quantitatum \(L,L^{\prime},L^{\prime\prime}\) etc., vel saltem cognitio harum \(x^{0},y^{0},z^{0}\) etc. necessaria videatur. Hac ratione utile erit, negotium eliminationis accuratius perscrutari, unde via facilior ad pondera quoque invenienda se nobis aperiet.

\Article{12}
Nexus quantitatum in hac disquisitione occurrentium haud parum illustratur per introductionem functionis indefinitae secundi ordinis
\[
\begin{aligned}&[aa]xx+2[ab]xy+2[ac]xz+\text{etc.}\\&\qquad+[bb]yy+2[bc]yz+\text{etc.}+[cc]zz+\text{etc.}\end{aligned}
\]
quam per \(T\) denotabimus. Primo statim obvium est, hanc functionem fieri
%
\SourceLeaf{074}
\[
\begin{aligned}&\frac{(ax+by+cz+\text{etc.})^2}{p}+\frac{(a^{\prime}x+b^{\prime}y+c^{\prime}z+\text{etc.})^2}{p^{\prime}}\\&\qquad+\frac{(a^{\prime\prime}x+b^{\prime\prime}y+c^{\prime\prime}z+\text{etc.})^2}{p^{\prime\prime}}+\text{etc.}\quad(15)\end{aligned}
\]

Porro patet. esse
\[
T=x\xi+y\eta+z\zeta+\text{etc.}\qquad(16)
\]
et si hic denuo \(x,y,z\) etc. adiumento aequationum (7) per \(\xi,\eta,\zeta\) etc. exprimuntur,
\[
\begin{aligned}
T={}&[\alpha\alpha]\xi\xi+2[\alpha\beta]\xi\eta+2[\alpha\gamma]\xi\zeta+\text{etc.}\\&+[\beta\beta]\eta\eta+2[\beta\gamma]\eta\zeta+\text{etc.}\\
&+[\gamma\gamma]\zeta\zeta+\text{etc.}
\end{aligned}
\]

Theoria supra evoluta bina systemata valorum determinatorum quantitatum \(x,y,z\) etc., atque \(\xi,\eta,\zeta\) etc. continet; priori, in quo \(x=x^{0},y=y^{0},z=z^{0}\) etc. \(\xi=-[al],\ \eta=-[bl],\ \zeta=-[cl]\) etc., respondebit valor ipsius \(T\) hic
\[
T=[ll]-\frac1P
\]
quod vel per expressionem tertiam ponderis \(P\) cum aequatione (16) comparatam, vel per quartam sponte elucet; posteriori, in quo \(x=A,y=B,z=C\) etc., atque \(\xi=\mathfrak A,\ \eta=\mathfrak B,\ \zeta=\mathfrak C\) etc., respondet valor \(T=S\), uti vel e formulis (10) et (15), vel ex his (14) et (16) manifestum est.

\Article{13}
Iam negotium principale consistit in transformatione functionis \(T\) ei simili, quam in Theoria Motus Corporum Coelestium art. 182 atque fusius in Disquisitione de elementis ellipticis Palladis exposuimus. Scilicet statuemus~(17)
\[
\begin{aligned}\relax
[bb,1]&=[bb]-\frac{[ab]^2}{[aa]}\\[4pt]
[bc,1]&=[bc]-\frac{[ab][ac]}{[aa]}\\[4pt]
[bd,1]&=[bd]-\frac{[ab][ad]}{[aa]}\\
\text{etc.}&\\
[cc,2]&=[cc]-\frac{[ac]^2}{[aa]}-\frac{[bc,1]^2}{[bb,1]}\\[4pt]
[cd,2]&=[cd]-\frac{[ac][ad]}{[aa]}-\frac{[bc,1][bd,1]}{[bb,1]}\\
\text{etc.}&\\
[dd,3]&=[dd]-\frac{[ad]^2}{[aa]}-\frac{[bd,1]^2}{[bb,1]}-\frac{[cd,2]^2}{[cc,2]}
\end{aligned}
\]
\SourceLeaf{075}
etc. etc. Dein statuendo\footnote{In praecedentibus sufficere poterant ternae literae pro variis systematibus quantitatum ad tres primas aequationes conditionales referendae: hoc vero loco, ut algorithmi lex clarius eluceat, quartam adiungere visum est; et quum in serie naturali literas \(a,b,c;\ A,B,C;\ \mathfrak A,\mathfrak B,\mathfrak C\) sponte sequantur \(d,D,\mathfrak D\) in serie \(x,y,z\), deficiente alphabeto, apposuimus \(w\), nec non in hac \(\xi,\eta,\zeta\) hanc \(\varphi\).}
\[
\begin{aligned}\relax
[bb,1]y+[bc,1]z+[bd,1]w+\text{etc.}&=\eta^{\prime}\\
[cc,2]z.+[cd,2]w+\text{etc.}&=\zeta^{\prime\prime}\\
[dd,3]w+\text{etc.}&=\varphi^{\prime\prime\prime}
\end{aligned}
\]
\begin{center}etc., erit\end{center}
\[
T=\frac{\xi\xi}{[aa]}+\frac{\eta^{\prime}\eta^{\prime}}{[bb,1]}+\frac{\zeta^{\prime\prime}\zeta^{\prime\prime}}{[cc,2]}+\frac{\varphi^{\prime\prime\prime}\varphi^{\prime\prime\prime}}{[dd,3]}+\text{etc.}
\]
quantitatesque \(\eta^{\prime},\zeta^{\prime\prime},\varphi^{\prime\prime\prime}\) etc. a \(\xi,\eta,\zeta,\varphi\) etc. pendent per aequationes sequentes:
\[
\begin{aligned}
\eta^{\prime}&=\eta-\frac{[ab]}{[aa]}\xi\\[5pt]
\zeta^{\prime\prime}&=\zeta-\frac{[ac]}{[aa]}\xi-\frac{[bc,1]}{[bb,1]}\eta^{\prime}\\[5pt]
\varphi^{\prime\prime\prime}&=\varphi-\frac{[ad]}{[aa]}\xi-\frac{[bd,1]}{[bb,1]}\eta^{\prime}-\frac{[cd,2]}{[cc,2]}\zeta^{\prime\prime}\\
\text{etc.}&
\end{aligned}
\]

Facile iam omnes formulae ad propositum nostrum necessariae hinc desumuntur. Scilicet ad determinationem correlatorum \(A,B,C\) etc. statuemus (18)
\[
\begin{aligned}
\mathfrak B^{\prime}&=\mathfrak B-\frac{[ab]}{[aa]}\mathfrak A\\[5pt]
\mathfrak C^{\prime\prime}&=\mathfrak C-\frac{[ac]}{[aa]}\mathfrak A-\frac{[bc,1]}{[bb,1]}\mathfrak B^{\prime}\\[5pt]
\mathfrak D^{\prime\prime\prime}&=\mathfrak D-\frac{[ad]}{[aa]}\mathfrak A-\frac{[bd,1]}{[bb,1]}\mathfrak B^{\prime}-\frac{[cd,2]}{[cc,2]}\mathfrak C^{\prime\prime}
\end{aligned}
\]
etc., ac dein \(A,B,C,D\) etc. eruentur per formulas sequentes, et quidem ordine inverso, incipiendo ab ultima,
\[
\left.\begin{aligned}\relax
[aa]A+[ab]B+[ac]C+[ad]D+\text{etc.}&=\mathfrak A\\
[bb,1]B+[bc,1]C+[bd,1]D+\text{etc.}&=\mathfrak B^{\prime}\\
[cc,2]C+[cd,2]D+\text{etc.}&=\mathfrak C^{\prime\prime}\\
[dd,3]D+\text{etc.}&=\mathfrak D^{\prime\prime\prime}
\end{aligned}\right\}\ (19)
\]
\begin{center}etc.\end{center}
%
\SourceLeaf{076}
Pro aggregato \(S\) autem habemus formulam novam (20)
\[
S=\frac{\mathfrak A\mathfrak A}{[aa]}+\frac{\mathfrak B^{\prime}\mathfrak B^{\prime}}{[bb,1]}+\frac{\mathfrak C^{\prime\prime}\mathfrak C^{\prime\prime}}{[cc,2]}+\frac{\mathfrak D^{\prime\prime\prime}\mathfrak D^{\prime\prime\prime}}{[dd,3]}\quad\text{etc.}
\]
Denique si pondus \(P\), quod determinationi maxime plausibili quantitatis per functionem \(u\) expressae tribuendum est, desideratur, faciemus (21)
\[
\begin{aligned}\relax
[bl,1]&=[bl]-\frac{[ab][al]}{[aa]}\\[5pt]
[cl,2]&=[cl]-\frac{[ac][al]}{[aa]}-\frac{[bc,1][bl,1]}{[bb,1]}\\[5pt]
[dl,3]&=[dl]-\frac{[ad][al]}{[aa]}-\frac{[bd,1][bl,1]}{[bb,1]}-\frac{[cd,2][cl,2]}{[cc,2]}
\end{aligned}
\]
etc., quo facto erit (22)
\[
\frac1P=[ll]-\frac{[al]^2}{[aa]}-\frac{[bl,1]^2}{[bb,1]}-\frac{[cl,2]^2}{[cc,2]}-\frac{[dl,3]^2}{[dd,3]}-\text{etc.}
\]

Formulae (17)\(.\ .\ .\ .\)(22), quarum simplicitas nihil desiderandum relinquere videtur, solutionem problematis nostri ab omni parte completam exhibent.

\Article{14}
Postquam problemata primaria absolvimus, adhuc quasdam quaestiones secundarias attingemus, quae huic argumento maiorem lucem affundent.

Primo inquirendum est, num eliminatio. per quam \(x,y,z\) etc. ex \(\xi,\eta,\zeta\) etc. derivare oportet, umquam impossibilis fieri possit. Manifesto hoc eveniet, si functiones \(\xi,\eta,\zeta\) etc. inter se haud independentes essent. Supponamus itaque aliquantisper, unam earum per reliquas iam determinari, ita ut habeatur aequatio identica
\[
\alpha\xi+\beta\eta+\gamma\zeta+\text{etc.}=0
\]
denotantibus \(\alpha,\beta,\gamma\) etc. numeros determinatos. Erit itaque
\[
\begin{aligned}
\alpha[aa]+\beta[ab]+\gamma[ac]+\text{etc.}&=0\\
\alpha[ab]+\beta[bb]+\gamma[bc]+\text{etc.}&=0\\
\alpha[ac]+\beta[bc]+\gamma[cc]+\text{etc.}&=0
\end{aligned}
\]
etc., unde, si statuimus
\SourceLeaf{077}
\[
\begin{aligned}
\alpha a+\beta b+\gamma c+\text{etc.}&=p\theta\\
\alpha a^{\prime}+\beta b^{\prime}+\gamma c^{\prime}+\text{etc.}&=p^{\prime}\theta^{\prime}\\
\alpha a^{\prime\prime}+\beta b^{\prime\prime}+\gamma c^{\prime\prime}+\text{etc.}&=p^{\prime\prime}\theta^{\prime\prime}
\end{aligned}
\]
etc., sponte sequitur
\[
\begin{aligned}
a\theta+a^{\prime}\theta^{\prime}+a^{\prime\prime}\theta^{\prime\prime}+\text{etc.}&=0\\
b\theta+b^{\prime}\theta^{\prime}+b^{\prime\prime}\theta^{\prime\prime}+\text{etc.}&=0\\
c\theta+c^{\prime}\theta^{\prime}+c^{\prime\prime}\theta^{\prime\prime}+\text{etc.}&=0
\end{aligned}
\]
etc., nec non
\[
p\theta\theta+p^{\prime}\theta^{\prime}\theta^{\prime}+p^{\prime\prime}\theta^{\prime\prime}\theta^{\prime\prime}+\text{etc.}=0
\]
quae aequatio, quum omnes \(p,p^{\prime},p^{\prime\prime}\) etc. natura sua sint quantitates positivae, manifesto consistere nequit, nisi fuerit \(\theta=0,\ \theta^{\prime}=0,\ \theta^{\prime\prime}=0\) etc.

Iam consideremus valores differentialium completorum \(\mathrm dX,\mathrm dY,\mathrm dZ\) etc., respondentes valoribus iis quantitatum \(v,v^{\prime},v^{\prime\prime}\) etc., ad quos referuntur observationes. Haec differentialia, puta
\[
\begin{aligned}
&a\mathrm dv+a^{\prime}\mathrm dv^{\prime}+a^{\prime\prime}\mathrm dv^{\prime\prime}+\text{etc.}\\
&b\mathrm dv+b^{\prime}\mathrm dv^{\prime}+b^{\prime\prime}\mathrm dv^{\prime\prime}+\text{etc.}\\
&c\mathrm dv+c^{\prime}\mathrm dv^{\prime}+c^{\prime\prime}\mathrm dv^{\prime\prime}+\text{etc.}
\end{aligned}
\]
etc., per conclusionem, ad quam modo delati sumus, inter se ita dependentia erunt, ut per \(\alpha,\beta,\gamma\) etc. resp. multiplicata aggregatum identice evanescens producant, sive quod idem est, quodvis ex ipsis (cui quidem respondet multiplicator \(\alpha,\beta,\gamma\) etc. non evanescens) sponte evanescet, simulac omnia reliqua evanescere supponuntur. Quamobrem ex aequationibus conditionalibus \(X=0,\ Y=0,\ Z=0\) etc., una (ad minimum) pro \textit{superflua} habenda est, quippe cui sponte satisfit, simulac reliquis satisfactum est.

Ceterum si res profundius inspicitur, apparet, hanc conclusionem per se tantum pro ambitu infinite parvo variabilitatis indeterminatarum valere. Scilicet proprie duo casus distinguendi erunt, alter, ubi una aequationum conditionalium \(X=0,\ Y=0,\ Z=0\) etc. absolute et generaliter iamiam in reliquis contenta est, quod facile in quovis casu averti poterit; alter, ubi, quasi fortuito, pro iis valoribus concretis quantitatum \(v,v^{\prime},v^{\prime\prime}\) etc., ad quos observationes referrun\SourceLeaf{078}%
tur, una functionum \(X,Y,Z\) etc. e. g. prima \(X\), valorem maximum vel minimum (vel generalius, stationarium) nanciscitur respectu mutationum omnium, quas quantitatibus \(v,v^{\prime},v^{\prime\prime}\) etc., salvis aequationibus \(Y=0,\ Z=0\) etc., applicare possemus. Attamen quum in disquisitione nostra variabilitas quantitatum tantummodo intra limites tam arctos consideretur, ut ad instar infinite parvae tractari possit, hic casus secundus (qui in praxi vix umquam occurret) eundem effectum habebit, quem primus, puta una aequationum conditionalium tamquam superflua reiicienda erit, certique esse possumus, si omnes aequationes conditionales retentae eo sensu, quem hic intelligimus, ab invicem independentes sint, eliminationem necessario fore possibilem. Ceterum disquisitionem uberiorem, qua hoc argumentum, propter theoreticam subtilitatem potius quam practicam utilitatem haud indignum est, ad aliam occasionem nobis reservare debemus.

\Article{15}
In commentatione priore art. 37 sqq. methodum docuimus, observationum praecisionem a posteriori quam proxime eruendi. Scilicet si valores approximati \(\pi\) quantitatum per observationes aequali praecisione gaudentes innotuerunt, et cum valoribus iis comparantur, qui e valoribus maxime plausibilibus \(\rho\) elementorum, a quibus illae pendent, per calculum prodeunt: differentiarum quadrata addere, aggregatumque per \(\pi-\rho\) dividere oportet, quo facto quotiens considerari poterit tamquam valor approximatus quadrati erroris medii tali observationum generi inhaerentis. Quoties observationes inaequali praecisione gaudent, haec praecepta eatenus tantum mutanda sunt, ut quadrata ante additionem per observationum pondera multiplicari debeant, errorque medius hoc modo prodiens ad observationes referatur, quarum pondus pro unitate acceptum est.

Iam in tractatione praesenti illud aggregatum manifesto quadrat cum aggregato \(S\), differentiaque \(\pi-\rho\) cum multitudine aequationum conditionalium \(\sigma\), quamobrem pro errore medio observationum, quarum pondus \(=1\), habebimus expressionem \(\BareRoot{\frac S\sigma}\), quae determinatio eo maiore fide digna erit, quo maior fuerit numerus \(\sigma\).

Sed operae pretium erit, hoc etiam independenter a disquisitione priore stabilire. Ad hunc finem quasdam novas denotationes introducere conveniet. Scilicet respondeant valoribus indeterminatarum \(\xi,\eta,\zeta\) etc. his
%
\SourceLeaf{079}
\[
\xi=a,\quad\eta=b,\quad\zeta=c\quad\text{etc.}
\]
valores ipsarum \(x,y,z\) etc. hi
\[
x=\alpha,\quad y=\beta,\quad z=\gamma\quad\text{etc.}
\]
ita ut habeatur
\[
\begin{aligned}
\alpha&=a[\alpha\alpha]+b[\alpha\beta]+c[\alpha\gamma]+\text{etc.}\\
\beta&=a[\alpha\beta]+b[\beta\beta]+c[\beta\gamma]+\text{etc.}\\
\gamma&=a[\alpha\gamma]+b[\beta\gamma]+c[\gamma\gamma]+\text{etc.}
\end{aligned}
\]
etc. Perinde valoribus
\[
\xi=a^{\prime},\quad\eta=b^{\prime},\quad\zeta=c^{\prime}\quad\text{etc.}
\]
respondere supponemus hos
\[
x=\alpha^{\prime},\quad y=\beta^{\prime},\quad z=\gamma^{\prime}\quad\text{etc.}
\]
nec non his
\[
\xi=a^{\prime\prime},\quad\eta=b^{\prime\prime},\quad\zeta=c^{\prime\prime}\quad\text{etc.}
\]
sequentes
\[
x=\alpha^{\prime\prime},\quad y=\beta^{\prime\prime},\quad z=\gamma^{\prime\prime}\quad\text{etc.}
\]
et sic porro.

His positis combinatio aequationum (4), (9) suppeditat
\[
\begin{aligned}
A&=\alpha e+\alpha^{\prime}e^{\prime}+\alpha^{\prime\prime}e^{\prime\prime}+\text{etc.}\\
B&=\beta e+\beta^{\prime}e^{\prime}+\beta^{\prime\prime}e^{\prime\prime}+\text{etc.}\\
C&=\gamma e+\gamma^{\prime}e^{\prime}+\gamma^{\prime\prime}e^{\prime\prime}+\text{etc.}
\end{aligned}
\]
etc. Quare quum habeatur \(S=\mathfrak A A+\mathfrak B B+\mathfrak C C+\text{etc.}\), patet fieri
\[
\begin{aligned}
S={}&(ae+a^{\prime}e^{\prime}+a^{\prime\prime}e^{\prime\prime}+\text{etc.})(\alpha e+\alpha^{\prime}e^{\prime}+\alpha^{\prime\prime}e^{\prime\prime}+\text{etc.})\\
&+(be+b^{\prime}e^{\prime}+b^{\prime\prime}e^{\prime\prime}+\text{etc.})(\beta e+\beta^{\prime}e^{\prime}+\beta^{\prime\prime}e^{\prime\prime}+\text{etc.})\\
&+(ce+c^{\prime}e^{\prime}+c^{\prime\prime}e^{\prime\prime}+\text{etc.})(\gamma e+\gamma^{\prime}e^{\prime}+\gamma^{\prime\prime}e^{\prime\prime}+\text{etc.})+\text{etc.}
\end{aligned}
\]
\Article{16}
Institutionem observationum, per quas valores quantitatum \(v,v^{\prime},v^{\prime\prime}\) etc. erroribus fortuitis \(e,e^{\prime},e^{\prime\prime}\) etc. affectos obtinemus, considerare possumus tamquam
\SourceLeaf{080}
experimentum, quod quidem singulorum errorum commissorum magnitudinem docere non valet, attamen, praeceptis quae supra explicavimus adhibitis, valorem quantitatis \(S\) subministrat, qui per formulam modo inventam est functio data illorum errorum. In tali experimento errores fortuiti utique alii maiores alii minores prodire possunt; sed quo plures errores concurrunt, eo maior spes aderit, valorem quantitatis \(S\) in experimento singulari a valore suo medio parum deviaturum esse. Rei cardo itaque in eo vertitur, ut valorem medium quantitatis \(S\) stabiliamus. Per principia in commentatione priore exposita, quae hic repetere superfluum esset, invenimus hunc valorem medium
\[
\begin{aligned}
&=(a\alpha+b\beta+c\gamma+\text{etc.})mm\\&\qquad+(a^{\prime}\alpha^{\prime}+b^{\prime}\beta^{\prime}+c^{\prime}\gamma^{\prime}+\text{etc.})m^{\prime}m^{\prime}\\
&\qquad+(a^{\prime\prime}\alpha^{\prime\prime}+b^{\prime\prime}\beta^{\prime\prime}+c^{\prime\prime}\gamma^{\prime\prime}+\text{etc.})m^{\prime\prime}m^{\prime\prime}+\text{etc.}
\end{aligned}
\]
Denotando errorem medium observationum talium, quarum pondus \(=1\), per \(\mu\), ita ut sit \(\mu\mu=pmm=p^{\prime}m^{\prime}m^{\prime}=p^{\prime\prime}m^{\prime\prime}m^{\prime\prime}\) etc., expressio modo inventa ita exhiberi potest:
\[
\begin{aligned}
&\left(\frac{a\alpha}{p}+\frac{a^{\prime}\alpha^{\prime}}{p^{\prime}}+\frac{a^{\prime\prime}\alpha^{\prime\prime}}{p^{\prime\prime}}\ \text{etc.}\right)\mu\mu
\\&\qquad+\left(\frac{b\beta}{p}+\frac{b^{\prime}\beta^{\prime}}{p^{\prime}}+\frac{b^{\prime\prime}\beta^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}\right)\mu\mu\\
&\qquad+\left(\frac{c\gamma}{p}+\frac{c^{\prime}\gamma^{\prime}}{p^{\prime}}+\frac{c^{\prime\prime}\gamma^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}\right)\mu\mu+\text{etc.}
\end{aligned}
\]
Sed aggregatum \(\frac{a\alpha}{p}+\frac{a^{\prime}\alpha^{\prime}}{p^{\prime}}+\frac{a^{\prime\prime}\alpha^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}\) invenitur
\[
=[aa].[\alpha\alpha]+[ab].[\alpha\beta]+[ac].[\alpha\gamma]+\text{etc.}
\]
adeoque \(=1\), uti e nexu aequationum (6), (7) facile intelligitur. Perinde fit
\[
\begin{aligned}
\frac{b\beta}{p}+\frac{b^{\prime}\beta^{\prime}}{p^{\prime}}+\frac{b^{\prime\prime}\beta^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}&=1\\[5pt]
\frac{c\gamma}{p}+\frac{c^{\prime}\gamma^{\prime}}{p^{\prime}}+\frac{c^{\prime\prime}\gamma^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}&=1
\end{aligned}
\]
et sic porro.

Hinc tandem valor medius ipsius \(S\) fit \(=\sigma\mu\mu\), quatenusque igitur valorem fortuitum ipsius \(S\) pro medio adoptare licet, erit \(\mu=\BareRoot{\frac S\sigma}\).

\Article{17}
Quanta fides huic determinationi habenda sit, diiudicare oportet per errorem medium vel in ipsa vel in ipsius quadrato metuendum: posterior erit radix
\SourceLeaf{081}
quadrata valoris medii expressionis
\[
\left(\frac S\sigma-\mu\mu\right)^2
\]
cuius evolutio absolvetur per ratiocinia similia iis, quae in commentatione priore artt. 39 sqq. exposita sunt. Quibus brevitatis caussa hic suppressis, formulam ipsam tantum hic apponimus. Scilicet error medius in determinatione quadrati \(\mu\mu\) metuendus exprimitur per
\[
\BareRoot{\left(\frac{2\mu^4}{\sigma}+\frac{\nu^4-3\mu^4}{\sigma\sigma}\cdot N\right)}
\]
denotante \(\nu^4\) valorem medium biquadratorum errorum. quorum pondus \(=1.\) atque \(N\) aggregatum
\[
\begin{aligned}
&(a\alpha+b\beta+c\gamma+\text{etc.})^2+(a^{\prime}\alpha^{\prime}+b^{\prime}\beta^{\prime}+c^{\prime}\gamma^{\prime}+\text{etc.})^2\\
&\qquad+(a^{\prime\prime}\alpha^{\prime\prime}+b^{\prime\prime}\beta^{\prime\prime}+c^{\prime\prime}\gamma^{\prime\prime}+\text{etc.})^2\text{etc.}
\end{aligned}
\]
Hoc aggregatum in genere ad formam simpliciorem reduci nequit, sed simili modo ut in art. 40 prioris commentationis ostendi potest, eius valorem semper contineri intra limites \(\pi\) et \(\frac{\sigma\sigma}{\pi}\). In hypothesi ea, cui theoria quadratorum minimorum ab initio superstructa erat, terminus hoc aggregatum continens, propter \(\nu^4=3\mu^4\), omnino excidit, praecisioque, quae errori medio, per formulam \(\BareRoot{\frac S\sigma}\) determinato, tribuenda est, eadem erit, ac si ex \(\sigma\) erroribus exacte cognitis secundum artt. 15,16 prioris commentationis erutus fuisset.

\Article{18}
Ad compensationem observationum duo, ut supra vidimus, requiruntur: primum, ut aequationum conditionalium correlata, i. e. numeri \(A,B,C\) etc. aequationibus (12) satisfacientes eruantur, secundum, ut hi numeri in aequationibus (10) substituantur. Compensatio hoc modo prodiens dici poterit \textit{perfecta} seu \textit{completa}, ut distinguatur a compensatione \textit{imperfecta} seu \textit{manca}: hac scilicet denominatione designabimus, quae resultant ex iisdem quidem aequationibus (10), sed substratis valoribus quantitatum \(A,B,C\) etc., qui non satisfaciunt aequationibus (12), i. e. qui vel parti tantum satisfaciunt vel nullis. Quod vero attinet ad tales observationum mutationes, quae sub formulis (10) comprehendi nequeunt, a disquisitione praesenti, nec non a denominatione compensationum exclusae sunto. Quum, quatenus aequationes (10) locum habent, aequationes (13) ipsis (12) omnino sint aequivalentes, illud discrimen ita quoque enunciari potest: Ob%
%
\SourceLeaf{082}%
servationes complete compensatae omnibus aequationibus conditionalibus \(X=0,\allowbreak Y=0,\allowbreak Z=0\) etc. satisfaciunt, incomplete compensatae vero vel nullis vel saltem non omnibus: compensatio itaque, per quam omnibus aequationibus conditionalibus satisfit, necessario est ipsa completa.

\Article{19}
Iam quum ex ipsa notione compensationis sponte sequatur, aggregata duarum compensationum iterum constituere compensationem, facile perspicitur, nihil interesse, utrum praecepta, per quae compensatio perfecta eruenda est, immediate ad observationes primitivas applicentur, an ad observationes incomplete iam compensatas.

Revera constituant \(-\theta,-\theta^{\prime},-\theta^{\prime\prime}\) etc. systema compensationis incompletae, quod prodierit e formulis (I)
\[
\begin{aligned}
\theta p&=A^{0}a+B^{0}b+C^{0}c+\text{etc.}\\
\theta^{\prime}p^{\prime}&=A^{0}a^{\prime}+B^{0}b^{\prime}+C^{0}c^{\prime}+\text{etc.}\\
\theta^{\prime\prime}p^{\prime\prime}&=A^{0}a^{\prime\prime}+B^{0}b^{\prime\prime}+C^{0}c^{\prime\prime}+\text{etc.}\\
&\text{etc.}
\end{aligned}
\]

Quum observationes his compensationibus mutatae omnibus aequationibus conditionalibus non satisfacere supponantur, sint \(\mathfrak A^*,\mathfrak B^*,\mathfrak C^*\) etc. valores, quos \(X,Y,Z\) etc. ex illarum substitutione nanciscuntur. Quaerendi sunt numeri \(A^*,B^*,C^*\) etc. aequationibus (II) satisfacientes
\[
\begin{aligned}
\mathfrak A^*&=A^*[aa]+B^*[ab]+C^*[ac]+\text{etc.}\\
\mathfrak B^*&=A^*[ab]+B^*[bb]+C^*[bc]+\text{etc.}\\
\mathfrak C^*&=A^*[ac]+B^*[bc]+C^*[cc]+\text{etc.}
\end{aligned}
\]
etc., quo facto compensatio completa\textperiodcentered\ observationum isto modo mutatarum efficitur per mutationes novas \(-\kappa,-\kappa^{\prime},-\kappa^{\prime\prime}\) etc., ubi \(\kappa,\kappa^{\prime},\kappa^{\prime\prime}\) etc. computandae sunt per formulas (III)
\[
\begin{aligned}
\kappa p&=A^*a+B^*b+C^*c+\text{etc.}\\
\kappa^{\prime}p^{\prime}&=A^*a^{\prime}+B^*b^{\prime}+C^*c^{\prime}+\text{etc.}\\
\kappa^{\prime\prime}p^{\prime\prime}&=A^*a^{\prime\prime}+B^*b^{\prime\prime}+C^*c^{\prime\prime}+\text{etc.}
\end{aligned}
\]
etc. Iam inquiramus, quomodo hae correctiones cum compensatione completa
\SourceLeaf{083}
observationum primitivarum cohaereant. Primo manifestum est, haberi
\[
\begin{aligned}
\mathfrak A^*&=\mathfrak A-a\theta-a^{\prime}\theta^{\prime}-a^{\prime\prime}\theta^{\prime\prime}-\text{etc.}\\
\mathfrak B^*&=\mathfrak B-b\theta-b^{\prime}\theta^{\prime}-b^{\prime\prime}\theta^{\prime\prime}-\text{etc.}\\
\mathfrak C^*&=\mathfrak C-c\theta-c^{\prime}\theta^{\prime}-c^{\prime\prime}\theta^{\prime\prime}-\text{etc.}
\end{aligned}
\]
etc. Substituendo in his aequationibus pro \(\theta,\theta^{\prime},\theta^{\prime\prime}\) etc. valores ex (I), nec non pro \(\mathfrak A^*,\mathfrak B^*,\mathfrak C^*\) etc. valores ex II, invenimus
\[
\begin{aligned}
\mathfrak A&=(A^{0}+A^*)[aa]+(B^{0}+B^*)[ab]+(C^{0}+C^*)[ac]+\text{etc.}\\
\mathfrak B&=(A^{0}+A^*)[ab]+(B^{0}+B^*)[bb]+(C^{0}+C^*)[bc]+\text{etc.}\\
\mathfrak C&=(A^{0}+A^*)[ac]+(B^{0}+B^*)[bc]+(C^{0}+C^*)[cc]+\text{etc.}
\end{aligned}
\]
etc., unde patet, correlata aequationum conditionalium aequationibus (12) satisfacientia esse
\[
A=A^{0}+A^*,\quad B=B^{0}+B^*,\quad C=C^{0}+C^*\ \text{etc.}
\]
Hinc vero aequationes (10), I et III docent, esse
\[
\varepsilon=\theta+\kappa,\quad\varepsilon^{\prime}=\theta^{\prime}+\kappa^{\prime}\quad\varepsilon^{\prime\prime}=\theta^{\prime\prime}+\kappa^{\prime\prime}\ \text{etc.}
\]
i. e. compensatio observationum perfecta eadem prodit, sive immediate computetur, sive mediate proficiscendo a compensatione manca.

\Article{20}
Quoties multitudo aequationum conditionalium permagna est, determinatio correlatorum \(A,B,C\) etc. per eliminationem directam tam prolixa evadere potest, ut calculatoris patientia ei impar sit: tunc saepenumero commodum esse poterit, compensationem completam per approximationes successivas adiumento theorematis art. praec. eruere. Distribuantur aequationes conditionales in duas pluresve classes, investigeturque primo compensatio, per quam aequationibus primae classis satisfit, neglectis reliquis. Dein tractentur observationes per hanc compensationem mutatae ita, ut solarum aequationum secundae classis ratio habeatur. Generaliter loquendo applicatio secundi compensationum systematis consensum cum aequationibus primae classis turbabit; quare, si duae tantummodo classes factae sunt, ad aequationes primae classis revertemur, tertiumque systema, quod huic satisfaciat, eruemus; dein observationes ter correctas compensationi quartae
%
\SourceLeaf{084}
subiiciemus, ubi solae aequationes secundae classis respiciuntur. Ita alternis vicibus, modo priorem classem modo posteriorem respicientes, compensationes continuo decrescentes obtinebimus, et si distributio scite adornata fuerat, post paucas iterationes ad numeros stabiles perveniemus. Si plures quam duae classes factae sunt, res simili modo se habebit: classes singulae deinceps in computum venient, post ultimam iterum prima et sic porro. Sed sufficiat hoc loco, hunc modum addigitavisse, cuius efficacia multum utique a scita applicatione pendebit.

\Article{21}
Restat, ut suppleamus demonstrationem lemmatis in art. 8 suppositi, ubi tamen perspicuitatis caussa alias denotationes huic negotio magis adaptatas adhibebimus.

Sint itaque \(x^{0},x^{\prime},x^{\prime\prime},x^{\prime\prime\prime}\) etc. indeterminatae, supponamusque, ex aequationibus
\[
\begin{aligned}
n^{00}x^{0}+n^{01}x^{\prime}+n^{02}x^{\prime\prime}+n^{03}x^{\prime\prime\prime}+\text{etc.}&=X^{0}\\
n^{10}x^{0}+n^{11}x^{\prime}+n^{12}x^{\prime\prime}+n^{13}x^{\prime\prime\prime}+\text{etc.}&=X^{\prime}\\
n^{20}x^{0}+n^{21}x^{\prime}+n^{22}x^{\prime\prime}+n^{23}x^{\prime\prime\prime}+\text{etc.}&=X^{\prime\prime}\\
n^{30}x^{0}+n^{31}x^{\prime}+n^{32}x^{\prime\prime}+n^{33}x^{\prime\prime\prime}+\text{etc.}&=X^{\prime\prime\prime}\\
\text{etc.}&
\end{aligned}
\]
sequi per eliminationem has
\[
\begin{aligned}
N^{00}X^{0}+N^{01}X^{\prime}+N^{02}X^{\prime\prime}+N^{03}X^{\prime\prime\prime}+\text{etc.}&=x^{0}\\
N^{10}X^{0}+N^{11}X^{\prime}+N^{12}X^{\prime\prime}+N^{13}X^{\prime\prime\prime}+\text{etc.}&=x^{\prime}\\
N^{20}X^{0}+N^{21}X^{\prime}+N^{22}X^{\prime\prime}+N^{23}X^{\prime\prime\prime}+\text{etc.}&=x^{\prime\prime}\\
N^{30}X^{0}+N^{31}X^{\prime}+N^{32}X^{\prime\prime}+N^{33}X^{\prime\prime\prime}+\text{etc.}&=x^{\prime\prime\prime}\\
\text{etc.}&
\end{aligned}
\]

Substitutis itaque in aequatione prima et secunda secundi systematis valoribus quantitatum \(X,X^{\prime},X^{\prime\prime},X^{\prime\prime\prime}\) etc. e primo systemate, obtinemus
\[
\begin{aligned}
x^{0}={}&N^{00}(n^{00}x^{0}+n^{01}x^{\prime}+n^{02}x^{\prime\prime}+n^{03}x^{\prime\prime\prime}+\text{etc.})\\
&+N^{01}(n^{10}x^{0}+n^{11}x^{\prime}+n^{12}x^{\prime\prime}+n^{13}x^{\prime\prime\prime}+\text{etc.})\\
&+N^{02}(n^{20}x^{0}+n^{21}x^{\prime}+n^{22}x^{\prime\prime}+n^{23}x^{\prime\prime\prime}+\text{etc.})\\
&+N^{03}(n^{30}x^{0}+n^{31}x^{\prime}+n^{32}x^{\prime\prime}+n^{33}x^{\prime\prime\prime}+\text{etc.})\quad\text{etc.}
\end{aligned}
\]
\SourceLeaf{085}
nec non
\[
\begin{aligned}
x^{\prime}={}&N^{10}(n^{00}x^{0}+n^{01}x^{\prime}+n^{02}x^{\prime\prime}+n^{03}x^{\prime\prime\prime}+\text{etc.})\\
&+N^{11}(n^{10}x^{0}+n^{11}x^{\prime}+n^{12}x^{\prime\prime}+n^{13}x^{\prime\prime\prime}+\text{etc.})\\
&+N^{12}(n^{20}x^{0}+n^{21}x^{\prime}+n^{22}x^{\prime\prime}+n^{23}x^{\prime\prime\prime}+\text{etc.})\\
&+N^{13}(n^{30}x^{0}+n^{31}x^{\prime}+n^{32}x^{\prime\prime}+n^{33}x^{\prime\prime\prime}+\text{etc.})\quad\text{etc.}
\end{aligned}
\]

Quum utraque aequatio manifesto esse debeat aequatio identica, tum in priore tum in posteriore pro \(x^{0},x^{\prime},x^{\prime\prime},x^{\prime\prime\prime}\) etc. valores quoslibet determinatos substituere licebit. Substituamus in priore
\[
x^{0}=N^{10},\quad x^{\prime}=N^{11},\quad x^{\prime\prime}=N^{12},\quad x^{\prime\prime\prime}=N^{13}\quad\text{etc.}
\]
in posteriore vero
\[
x^{0}=N^{00},\quad x^{\prime}=N^{01},\quad x^{\prime\prime}=N^{02},\quad x^{\prime\prime\prime}=N^{03}\quad\text{etc.}
\]
His ita factis subtractio producit
\[
\begin{aligned}
N^{10}-N^{01}={}&(N^{00}N^{11}-N^{10}N^{01})(n^{01}-n^{10})\\
&+(N^{00}N^{12}-N^{10}N^{02})(n^{02}-n^{20})\\
&+(N^{00}N^{13}-N^{10}N^{03})(n^{03}-n^{30})\\
&+\text{etc.}\\
&+(N^{01}N^{12}-N^{11}N^{02})(n^{12}-n^{21})\\
&+(N^{01}N^{13}-N^{11}N^{03})(n^{13}-n^{31})\\
&+\text{etc.}\\
&+(N^{02}N^{13}-N^{12}N^{03})(n^{23}-n^{32})\\
&+\text{etc. etc.}
\end{aligned}
\]
quae aequatio ita quoque exhiberi potest
\[
N^{10}-N^{01}=\Sigma(N^{0\alpha}N^{1\beta}-N^{1\alpha}N^{0\beta})(n^{\alpha\beta}-n^{\beta\alpha})
\]
denotantibus \(\alpha\beta\) omnes combinationes indicum inaequalium.

Hinc colligitur, si fuerit
\[
\begin{aligned}
&n^{01}=n^{10},\quad n^{02}=n^{20},\quad n^{03}=n^{30}\\
&n^{12}=n^{21},\quad n^{13}=n^{31},\quad n^{23}=n^{32},\quad\text{etc.}
\end{aligned}
\]
sive generaliter \(n^{\alpha\beta}=n^{\beta\alpha}\), fore etiam
\[
N^{10}=N^{01}
\]
\SourceLeaf{086}
Et quum ordo indeterminatarum in aequationibus propositis sit arbitrarius, manifesto in illa suppositione erit generaliter
\[
N^{\alpha\beta}=N^{\beta\alpha}
\]

\Article{22}
Quum methodus in hac commentatione exposita applicationem imprimis frequentem et commodam inveniat in calculis ad geodaesiam sublimiorem pertinentibus, lectoribus gratam fore speramus illustrationem praeceptorum per nonnulla exempla hinc desumta.

Aequationes conditionales inter angulos systematis triangulorum e triplici potissimum fonte sunt petendae.

I. Aggregatum angulorum horizontalium, qui circa eundem verticem gyrum integrum horizontis complent, aequare debet quatuor rectos.

II. Summa trium angulorum in quovis triangulo quantitati datae aequalis est, quum, quoties triangulum est in superficie curva, excessum illius summae supra duos rectos tam accurate computare liceat, ut pro absolute exacto haberi possit.

III. Fons tertius est ratio laterum in triangulis catenam clausam formantibus. Scilicet si series triangulorum ita nexa est, ut secundum triangulum habeat latus unum \(a\) commune cum triangulo primo, aliud \(b\) cum tertio; perinde quartum triangulum cum tertio habeat latus commune \(c\), cum quinto latus commune \(d\), et sic porro usque ad ultimum triangulum, cui cum praecedenti latus commune sit \(k\), et cum triangulo primo rursus latus \(l\), valores quotientium \(\frac al,\allowbreak\frac ba,\allowbreak\frac cb,\allowbreak\frac dc\ .\ .\ .\ .\ \frac lk\), innotescent resp. e binis angulis triangulorum successivorum, lateribus communibus oppositis, per methodos notas, unde quum productum illarum fractionum fieri debeat \(=1\), prodibit aequatio conditionalis inter sinus illorum angulorum, (parte tertia excessus sphaerici vel sphaeroidici, si triangula sunt in superficie curva, resp. diminutorum).

Ceterum in systematibus triangulorum complicatioribus saepissime accidit, ut aequationes conditionales tum secundi tum tertii generis plures se offerant, quam retinere fas est, quoniam pars earum in reliquis iam contenta est. Contra rarior erit casus, ubi aequationibus conditionalibus secundi generis adiungere oportet aequationes similes ad figuras plurium laterum spectantes, puta tunc tantum; ubi
%
\SourceLeaf{087}
polygona formantur, in triangula per mensurationes non divisa. Sed de his rebus, ab instituto praesenti nimis alienis, alia occasione fusius agemus. Silentio tamen praeterire non possumus monitum, quod theoria nostra, si applicatio pura atque rigorosa in votis est, supponit, quantitates per \(v,v^{\prime},v^{\prime\prime}\) etc. designatas revera vel immediate observatas esse, vel ex observationibus ita derivatas, ut inter se independentes maneant, vel saltem tales censeri possint. In praxi vulgari observantur anguli triangulorum ipsi, qui proin pro \(v,v^{\prime},v^{\prime\prime}\) etc. accipi possunt; sed memores esse debemus, si forte systema insuper contineat triangula talia, quorum anguli non sint immediate observati, sed prodeant tamquam summae vel differentiae angulorum revera observatorum, illos non inter observatorum numerum referendos, sed in forma compositionis suae in calculis retinendos esse. Aliter vero res se habebit in modo observandi ei simili, quem sequutus est clar. \textsc{Struve} (Astronomische Nachrichten II, p. 431), ubi directiones singulorum laterum ab eodem vertice proficiscentium obtinentur per comparationem cum una eademque directione arbitraria. Tunc scilicet hi ipsi anguli pro \(v,v^{\prime},v^{\prime\prime}\) etc. accipiendi sunt, quo pacto omnes anguli triangulorum in forma differentiarum se offerent, aequationesque conditionales primi generis, quibus per rei naturam sponte satisfit, tamquam superfluae cessabunt. Modus observationis, quem ipse sequutus sum in dimensione triangulorum annis praecedentibus perfecta, differt quidem tum a priore tum a posteriore modo, attamen respectu effectus posteriori aequiparari potest, ita ut in singulis stationibus directiones laterum inde proficiscentium ab initio quasi arbitrario numeratas pro quantitatibus \(v,v^{\prime},v^{\prime\prime}\) etc. accipere oporteat. Duo iam exempla elaborabimus, alterum ad modum priorem, alterum ad posteriorem pertinens.

\Article{23}
Exemplum primum nobis suppeditabit opus clar. \textsc{de Krayenhof}, \textit{Précis historique des opérations trigonométriques faites en Hollande}, et quidem compensationi subiiciemus partem eam systematis triangulorum, quae inter novem puncta Harlingen, Sneek, Oldeholtpade, Ballum, Leeuwarden, Dockum, Drachten, Oosterwolde, Gröningen continetur. Formantur inter haec puncta novem triangula in opere illo per numeros 121, 122, 123, 124, 125, 127, 128, 131, 132 denotata, quorum anguli (a nobis indicibus praescriptis distincti) secundum tabulam p. 77---81 ita sunt observati:
\SourceLeaf{088}
\begin{center}
\begin{tabular}{r l l r r r}
\multicolumn{6}{c}{Triangulum 121.}\\[5pt]
0.&Harlingen&. . . . .&\(50^{0}\)&\(58^{\prime}\)&\(15^{\prime\prime}238\)\\
1.&Leeuwarden&. . .&82&47&15,351\\
2.&Ballum&. . . . . . .&46&14&27,202
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{r l l r r r}
\multicolumn{6}{c}{Triangulum 122.}\\[5pt]
3.&Harlingen&. . . . .&51&5&39,717\\
4.&Sneek&. . . . . . . .&70&48&33,445\\
5.&Leeuwarden&. . .&58&5&48,707
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{r l l r r r}
\multicolumn{6}{c}{Triangulum 123.}\\[5pt]
6.&Sneek&. . . . . . . .&49&30&40,051\\
7.&Drachten&. . . . . .&42&52&59,382\\
8.&Leeuwarden&. . .&87&36&21,057
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{r l l r r r}
\multicolumn{6}{c}{Triangulum 124.}\\[5pt]
9.&Sneek&. . . . . . . .&45&36&7,492\\
10.&Oldeholtpade&. . .&67&52&0,048\\
11.&Drachten&. . . . .&66&31&56,513
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{r l l r r r}
\multicolumn{6}{c}{Triangulum 125.}\\[5pt]
12.&Drachten&. . . . . .&53&55&24,745\\
13.&Oldeholtpade&. . .&47&48&52,580\\
14.&Oosterwolde&. . .&78&15&42,347
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{r l l r r r}
\multicolumn{6}{c}{Triangulum 127.}\\[5pt]
15.&Leeuwarden&. . .&59&24&0,645\\
16.&Dockum&. . . . . .&76&34&9,021\\
17.&Ballum&. . . . . . .&44&1&51,040
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{r l l r r r}
\multicolumn{6}{c}{Triangulum 128.}\\[5pt]
18.&Leeuwarden&. . .&72&6&32,043\\
19.&Drachten&. . . . . .&46&53&27,163\\
20.&Dockum&. . . . . .&61&0&4,494
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{r l l r r r}
\multicolumn{6}{c}{Triangulum 131.}\\[5pt]
21.&Dockum&. . . . . .&57&1&55,292\\
22.&Drachten&. . . . . .&83&33&14,515\\
23.&Gröningen&. . . . .&39&24&52,397
\end{tabular}
\end{center}
\SourceLeaf{089}
\begin{center}
\begin{tabular}{r l l r r r}
\multicolumn{6}{c}{Triangulum 132.}\\[5pt]
24.&Oosterwolde&. . .&\(81^{0}\)&\(54^{\prime}\)&\(17^{\prime\prime}447\)\\
25.&Gröningen&. . . . .&31&52&46,094\\
26.&Drachten&. . . . .&66&12&57.246
\end{tabular}
\end{center}

Consideratio nexus inter haec triangula monstrat, inter 27 angulos, quorum valores approximati per observationem innotuerunt, 13 aequationes conditionales haberi, puta duas primi generis, novem secundi, duas tertii. Sed haud opus erit, has aequationes omnes in forma sua finita hic adscribere, quum ad calculos tantummodo requirantur quantitates in theoria generali per \(\mathfrak A,a,a^{\prime},a^{\prime\prime}\) etc., \(\mathfrak B,b,b^{\prime},b^{\prime\prime}\) etc. etc. denotatae: quare illarum loco statim adscribimus aequationes supra per (13) denotatas, quae illas quantitates ob oculos ponunt: loco signorum \(\varepsilon,\varepsilon^{\prime},\varepsilon^{\prime\prime}\) etc. simpliciter hic scribemus \((0),(1).\ (2)\) etc.

Hoc modo duabus aequationibus conditionalibus primi generis respondent sequentes:
\[
\begin{aligned}
(1)+(5)+(8)+(15)+(18)&=-2^{\prime\prime}197\\
(7)+(11)+(12)+(19)+(22)+(26)&=-0^{\prime\prime}436
\end{aligned}
\]

Excessus sphaeroidicos novem triangulorum invenimus deinceps: \(1^{\prime\prime}749;\allowbreak1^{\prime\prime}147;\allowbreak1^{\prime\prime}243;\allowbreak1^{\prime\prime}698;\allowbreak0^{\prime\prime}873;\allowbreak1^{\prime\prime}167;\allowbreak1^{\prime\prime}104;\allowbreak2^{\prime\prime}161;\allowbreak1^{\prime\prime}403\). Oritur itaque aequatio conditionalis secundi generis prima haec\footnote{. Indices in hoc exemplo per figuras arabicas exprimere praeferimus.}: \(v^{(0)}+v^{(1)}+v^{(2)}-180^{0}\,0^{\prime}\,1^{\prime\prime}749=0\), et perinde reliquae: hinc habemus novem aequationes sequentes:
\[
\begin{aligned}
(0)+(1)+(2)&=-3^{\prime\prime}958\\
(3)+(4)+(5)&=+0{,}722\\
(6)+(7)+(8)&=-0{,}753\\
(9)+(10)+(11)&=+2{,}355\\
(12)+(13)+(14)&=-1{,}201\\
(15)+(16)+(17)&=-0{,}461\\
(18)+(19)+(20)&=+2{,}596\\
(21)+(22)+(23)&=+0{,}043\\
(24)+(25)+(26)&=-0{,}616
\end{aligned}
\]
Aequationes conditionales tertii generis commodius in forma logarithmica exhibentur: ita prior est
%
\SourceLeaf{090}
\[
\begin{aligned}
&\log\sin(v^{(0)}-0^{\prime\prime}583)-\log\sin(v^{(2)}-0^{\prime\prime}583)\\
&\quad-\log\sin(v^{(3)}-0^{\prime\prime}382)+\log\sin(v^{(4)}-0^{\prime\prime}382)\\
&\quad-\log\sin(v^{(6)}-0^{\prime\prime}414)+\log\sin(v^{(7)}-0^{\prime\prime}414)\\
&\quad-\log\sin(v^{(16)}-0^{\prime\prime}389)+\log\sin(v^{(17)}-0^{\prime\prime}389)\\
&\quad-\log\sin(v^{(19)}-0^{\prime\prime}368)+\log\sin(v^{(20)}-0^{\prime\prime}368)=0
\end{aligned}
\]
Superfluum videtur, alteram in forma finita adscribere. His duabus aequationibus respondent sequentes, ubi singuli coëfficientes referuntur ad figuram septimam logarithmorum briggicorum:
\[
\begin{aligned}
&17{,}068(0)-20{,}174(2)-16{,}993(3)+7{,}328(4)\\
&\quad-17{,}976(6)+22{,}672(7)-5{,}028(16)+21{,}780(17)\\
&\quad-19{,}710(19)+11{,}671(20)=-371\\[5pt]
&17{,}976(6)-0{,}880(8)-20{,}617(9)+8{,}564(10)\\
&\quad-19{,}082(13)+4{,}375(14)+6{,}798(18)-11{,}671(20)\\
&\quad+13{,}657(21)-25{,}620(23)-2{,}995(24)+33{,}854(25)=+370
\end{aligned}
\]

Quum nulla ratio indicata sit, cur observationibus pondera inaequalia tribuamus, statuemus \(p^{(0)}=p^{(1)}=p^{(2)}\text{etc.}=1\). Denotatis itaque correlatis aequationum conditionalium eo ordine, quo aequationes ipsis respondentes exhibuimus, per \(A,\allowbreak B,\allowbreak C,\allowbreak D,\allowbreak E,\allowbreak F,\allowbreak G,\allowbreak H,\allowbreak I,\allowbreak K,\allowbreak L,\allowbreak M,\allowbreak N\), prodeunt ad illorum determinationem aequationes sequentes:
\[
\begin{aligned}
-2^{\prime\prime}197&=5A+C+D+E+H+I+5{,}917N\\
-0{,}436&=6B+E+F+G+I+K+L+2{,}962M\\
-3{,}958&=A+3C-3{,}106M\\
+0{,}722&=A+3D-9{,}665M\\
-0{,}753&=A+B+3E+4{,}696M+17{,}096N\\
+2{,}355&=B+3F-12{,}053N\\
-1{,}201&=B+3G-14{,}707N\\
-0{,}461&=A+3H+16{,}752M\\
+2{,}596&=A+B+3I-8{,}039M-4{,}874N\\
+0{,}043&=B+3K-11{,}963N\\
-0{,}616&=B+3L+30{,}859N\\
-371&=+2{,}962B-3{,}106C-9{,}665D+4{,}696E\\
&\quad+16{,}752H-8{,}039I+2902{,}27M-459{,}33N\\
+370&=+5{,}917A+17{,}096E-12{,}053F-14{,}707G\\
&\quad-4{,}874I-11{,}963K+30{,}859L-459{,}33M+3385{,}96N
\end{aligned}
\]
\SourceLeaf{091}

Hinc eruimus per eliminationem:
\[
\begin{array}{r@{\;}c@{\;}l|r@{\;}c@{\;}l}
A&=&-0{,}598&H&=&+0{,}659\\
B&=&-0{,}255&I&=&+1{,}050\\
C&=&-1{,}234&K&=&+0{,}577\\
D&=&+0{,}086&L&=&-1{,}351\\
E&=&-0{,}477&M&=&-0{,}109792\\
F&=&+1{,}351&N&=&+0{,}119681\\
G&=&+0{,}271&&&
\end{array}
\]
Denique errores maxime plausibiles prodeunt per formulas
\[
\begin{aligned}
(0)&=C+17{,}068M\\
(1)&=A+C\\
(2)&=C-20{,}174M\\
(3)&=D-16{,}993M
\end{aligned}
\]
etc., unde obtinemus valores numericos sequentes; in gratiam comparationis apponimus (mutatis signis) correctiones a clar. \textsc{de Krayenhof} observationibus applicatas:
\[
\begin{array}{r@{\;}c@{\;}r|r||r@{\;}c@{\;}r|r}
&&&\text{\textsc{de Kr.}}&&&&\text{\textsc{de Kr.}}\\[4pt]
(0)&=&-3^{\prime\prime}108&-2^{\prime\prime}090&(14)&=&+0^{\prime\prime}795&+2^{\prime\prime}400\\
(1)&=&-1{,}832&+0{,}116&(15)&=&+0{,}061&+1{,}273\\
(2)&=&+0{,}981&-1{,}982&(16)&=&+1{,}211&+5{,}945\\
(3)&=&+1{,}952&+1{,}722&(17)&=&-1{,}732&-7{,}674\\
(4)&=&-0.719&+2{,}848&(18)&=&+1{,}265&+1{,}876\\
(5)&=&-0{,}512&-3{,}848&(19)&=&+2{,}959&+6{,}251\\
(6)&=&+3{,}648&-0{,}137&(20)&=&-1{,}628&-5{,}530\\
(7)&=&-3{,}221&+1{,}000&(21)&=&+2{,}211&+3{,}486\\
(8)&=&-1{,}180&-1{,}614&(22)&=&+0{,}322&-3{,}454\\
(9)&=&-1{,}116&0&(23)&=&-2{,}489&0\\
(10)&=&+2{,}376&+5.928&(24)&=&-1{,}709&+0{,}400\\
(11)&=&+1{,}096&-3{,}570&(25)&=&+2{,}701&+2.054\\
(12)&=&+0{,}016&+2{,}414&(26)&=&-1{,}606&-3{,}077\\
(13)&=&-2{,}013&-6{,}014&&&&
\end{array}
\]
%
\SourceLeaf{092}

{\rightskip=0pt plus 1em Aggregatum quadratorum nostrarum compensationum invenitur \(=97{,}8845\). Hinc error medius, quatenus ex 27 angulis observatis colligi potest,\par}
\[
=\BareRoot{\frac{97{,}8845}{13}}=2^{\prime\prime}7440
\]

Aggregatum quadratorum mutationum, quas clar. \textsc{de Krayenhof} ipse angulis observatis applicavit, invenitur \(=341{,}4201\).

\Article{24}
Exemplum alterum suppeditabunt triangula inter quinque puncta triangulationis Hannoveranae, Falkenberg, Breithorn, Hauselberg, Wulfsode, Wilsede. Observatae sunt directiones\footnote{Initia, ad quae singulae directiones referuntur, hic tamquam arbitraria considerantur, quamquam revera cum lineis meridianis stationum coincidunt. Observationes in posterum complete publici iuris fient; interim figura invenitur in \textit{Astronomische Nachrichten} Vol. I. p. 441.}:
\begin{center}
\begin{tabular}{r l l r r r}
\multicolumn{6}{c}{In statione \textit{Falkenberg}}\\[5pt]
0.&Wilsede&. . . . .&\(187^{0}\)&\(47^{\prime}\)&\(30^{\prime\prime}311\)\\
1.&Wulfsode&. . . .&225&9&39,676\\
2.&Hauselberg&. . .&266&13&56,239\\
3.&Breithorn&. . . .&274&14&43,634
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{r l l r r r}
\multicolumn{6}{c}{In statione \textit{Breithorn}}\\[5pt]
4.&Falkenberg&. . .&94&33&40,755\\
5.&Hauselberg&. . .&122&51&23,054\\
6.&Wilsede&. . . . .&150&18&35,100
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{r l l r r r}
\multicolumn{6}{c}{In statione \textit{Hauselberg}}\\[5pt]
7.&Falkenberg&. . .&86&29&6,872\\
8.&Wilsede&. . . . .&154&37&9,624\\
9.&Wulfsode&. . . .&189&2&56,376\\
10.&Breithorn&. . . .&302&47&37,732
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{r l l r r r}
\multicolumn{6}{c}{In statione \textit{Wulfsode}}\\[5pt]
11.&Hauselberg&. . .&9&5&36,593\\
12.&Falkenberg&. . .&45&27&33,556\\
13.&Wilsede&. . . . .&118&44&13,159
\end{tabular}
\end{center}
\SourceLeaf{093}
\begin{center}
\begin{tabular}{r l l r r r}
\multicolumn{6}{c}{In statione \textit{Wilsede}}\\[5pt]
14.&Falkenberg&. . .&\(7^{0}\)&\(51^{\prime}\)&\(1^{\prime\prime}027\)\\
15.&Wulfsode&. . . .&298&29&49,519\\
16.&Breithorn&. . . .&330&3&7,392\\
17.&Hauselberg&. . .&334&25&26,746
\end{tabular}
\end{center}

Ex his observationibus septem triangula formare licet.
\begin{center}
\begin{tabular}{l l r r r}
\multicolumn{5}{c}{Triangulum I.}\\[5pt]
Falkenberg&. . . . . .&\(8^{0}\)&\(0^{\prime}\)&\(47^{\prime\prime}395\)\\
Breithorn&. . . . . . .&28&17&42,299\\
Hauselberg&. . . . . .&143&41&29,140
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{l l r r r}
\multicolumn{5}{c}{Triangulum II.}\\[5pt]
Falkenberg&. . . . . .&86&27&13,323\\
Breithorn&. . . . . . .&55&44&54,345\\
Wilsede&. . . . . . . .&37&47&53.635
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{l l r r r}
\multicolumn{5}{c}{Triangulum III.}\\[5pt]
Falkenberg&. . . . . .&41&4&16,563\\
Hauselberg&. . . . . .&102&33&49,504\\
Wulfsode&. . . . . . .&36&21&56,963
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{l l r r r}
\multicolumn{5}{c}{Triangulum IV.}\\[5pt]
Falkenberg&. . . . . .&78&26&25,928\\
Hauselberg&. . . . . .&68&8&2,752\\
Wilsede&. . . . . . . .&35&25&34,281
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{l l r r r}
\multicolumn{5}{c}{Triangulum V.}\\[5pt]
Falkenberg&. . . . . .&37&22&9,365\\
Wulfsode&. . . . . . .&73&16&39,603\\
Wilsede&. . . . . . . .&69&21&11,508
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{l l r r r}
\multicolumn{5}{c}{Triangulum VI.}\\[5pt]
Breithorn&. . . . . . .&27&27&12,046\\
Hauselberg&. . . . \hspace{.5em} .&148&10&28,108\\
Wilsede&. . . . . . . .&4&22&19,354
\end{tabular}
\end{center}
\SourceLeaf{094}
\begin{center}
\begin{tabular}{l l r r r}
\multicolumn{5}{c}{Triangulum VII.}\\[5pt]
Hauselberg&. . . . . .&\(34^{0}\)&\(25^{\prime}\)&\(46^{\prime\prime}752\)\\
Wulfsode&. . . . . . .&109&38&36,566\\
Wilsede&. . . . . . . .&35&55&37,227
\end{tabular}
\end{center}

Aderunt itaque septem aequationes conditionales secundi generis (aequationes primi generis manifesto cessant), quas ut eruamus, computandi sunt ante omnia excessus sphaeroidici septem triangulorum. Ad hunc finem requiritur cognitio magnitudinis absolutae saltem unius lateris: latus inter puncta Wilsede et Wulfsode est 22377,94 metrorum. Hinc prodeunt excessus sphaeroidici triangulorum I\(.\,.\,.\;0^{\prime\prime}202\); II\(.\,.\,.\;2^{\prime\prime}442\); III\(.\,.\,.\;1^{\prime\prime}257\); IV\(.\,.\,.\;1^{\prime\prime}919\); V\(.\,.\,.\;1^{\prime\prime}957\); VI\(.\,.\,.\;0^{\prime\prime}321\); VII\(.\,.\,.\;1^{\prime\prime}295\).

Iam si directiones eo ordine, quo supra allatae indicibusque distinctae sunt, per \(v^{(0)},v^{(1)},v^{(2)},v^{(3)}\) etc. designantur, trianguli I anguli fiunt
\[
v^{(3)}-v^{(2)},\quad v^{(5)}-v^{(4)},\quad 360^{0}+v^{(7)}-v^{(10)}
\]
adeoque aequatio conditionalis prima
\[
-v^{(2)}+v^{(3)}-v^{(4)}+v^{(5)}+v^{(7)}-v^{(10)}+179^{0}\,59^{\prime}\,59^{\prime\prime}798=0
\]
Perinde triangula reliqua sex alias suppeditant; sed levis attentio docebit, has septem aequationes non esse independentes, sed secundam identicam cum summa primae, quartae et sextae; nec non summam tertiae et quintae identicam cum summa quartae et septimae: quapropter secundam et quintam negligemus. Loco remanentium aequationum conditionalium in forma finita, adscribimus aequationes correspondentes e complexu (13), dum pro characteribus \(\varepsilon,\varepsilon^{\prime}\) etc. his (0), (1), (2) etc. utimur:
\[
\begin{aligned}
-1^{\prime\prime}368&=-(2)+(3)-(4)+(5)+(7)-(10)\\
+1{,}773&=-(1)+(2)-(7)+(9)-(11)+(12)\\
+1{,}042&=-(0)+(2)-(7)+(8)+(14)-(17)\\
-0{,}813&=-(5)+(6)-(8)+(10)-(16)+(17)\\
-0{,}750&=-(8)+(9)-(11)+(13)-(15)+(17)
\end{aligned}
\]

Aequationes conditionales tertii generis \textit{octo} e triangulorum systemate peti possent, quum tum terna quatuor triangulorum I, II, IV, VI, tum terna ex his
%
\SourceLeaf{095}
III, IV, V, VII ad hunc finem combinare liceat; attamen levis attentio docet, \textit{duas} sufficere, alteram ex illis, alteram ex his, quum reliquae in his atque prioribus aequationibus conditionalibus iam contentae esse debeant. Aequatio itaque conditionalis sexta nobis erit
\[
\begin{aligned}
&\log\sin(v^{(3)}-v^{(2)}-0^{\prime\prime}067)-\log\sin(v^{(5)}-v^{(4)}-0^{\prime\prime}067)\\
&+\log\sin(v^{(14)}-v^{(17)}-0^{\prime\prime}640)-\log\sin(v^{(2)}-v^{(0)}-0^{\prime\prime}640)\\
&+\log\sin(v^{(6)}-v^{(5)}-0^{\prime\prime}107)-\log\sin(v^{(17)}-v^{(16)}-0^{\prime\prime}107)=0
\end{aligned}
\]
atque septima
\[
\begin{aligned}
&\log\sin(v^{(2)}-v^{(1)}-0^{\prime\prime}419)-\log\sin(v^{(12)}-v^{(11)}-0^{\prime\prime}419)\\
&+\log\sin(v^{(14)}-v^{(17)}-0^{\prime\prime}640)-\log\sin(v^{(2)}-v^{(0)}-0^{\prime\prime}640)\\
&+\log\sin(v^{(13)}-v^{(11)}-0^{\prime\prime}432)-\log\sin(v^{(17)}-v^{(15)}-0^{\prime\prime}432)=0
\end{aligned}
\]
quibus respondent aequationes complexus (13)
\[
\begin{aligned}
+25={}&+4{,}31(0)-153{,}88(2)+149{,}57(3)+39{,}11(4)-79{,}64(5)\\
&+40{,}53(6)+31{,}90(14)+275{,}39(16)-307{,}29(17)\\
-3={}&+4{,}31(0)-24{,}16(1)+19{,}85(2)+36{,}11(11)-28{,}59(12)\\
&-7{,}52(13)+31{,}90(14)+29{,}06(15)-60{,}96(17)
\end{aligned}
\]

Quodsi iam singulis directionibus eandem certitudinem tribuimus, statuendo \(p^{(0)}=p^{(1)}=p^{(2)}\ \text{etc.}=1\), correlataque septem aequationum conditionalium, eo ordine, quem hic sequuti sumus, per \(A,B,C,D,E,F,G\) denotamus, horum determinatio petenda erit ex aequationibus sequentibus:
\[
\begin{aligned}
-1{,}368={}&+6A-2B-2C-2D+184{,}72F-19{,}85G\\
+1{,}773={}&-2A+6B+2C+2E-153{,}88F-20{,}69G\\
+1{,}042={}&-2A+2B+6C-2D-2E+181{,}00F+108{,}40G\\
-0{,}813={}&-2A-2C+6D+2E-462{,}51F-60{,}96G\\
-0{,}750={}&+2B-2C+2D+6E-307{,}29F-133{,}65G\\
+25={}&+184{,}72A-153{,}88B+181{,}00C-462{,}51D-307{,}29E\\
&+224868F+16694{,}1G\\
-3={}&-19{,}85A-20{,}69B+108{,}40C-60{,}96D-133{,}65E\\
&+16694{,}1F+8752{,}39G
\end{aligned}
\]

Hinc deducimus per eliminationem
\SourceLeaf{096}
\[
\begin{aligned}
A&=-0{,}225\\
B&=+0{,}344\\
C&=-0{,}088\\
D&=-0{,}171\\
E&=-0{,}323\\
F&=+0{,}000215915\\
G&=-0{,}00547462
\end{aligned}
\]

Iam errores maxime plausibiles habentur per formulas:
\[
\begin{aligned}
(0)&=-C+4{,}31F+4{,}31G\\
(1)&=-B-24{,}16G\\
(2)&=-A+B+C-153{,}88F+19{,}85G
\end{aligned}
\]
etc., unde prodeunt valores numerici
\[
\begin{array}{r@{\;}l@{\qquad}|@{\qquad}r@{\;}l}
(0)=&+0^{\prime\prime}065&(9)=&+0^{\prime\prime}021\\
(1)=&-0{,}212&(10)=&+0{,}054\\
(2)=&+0{,}339&(11)=&-0{,}219\\
(3)=&-0{,}193&(12)=&+0{,}501\\
(4)=&+0{,}233&(13)=&-0{,}282\\
(5)=&-0{,}071&(14)=&-0{,}256\\
(6)=&-0{,}162&(15)=&+0{,}164\\
(7)=&-0{,}481&(16)=&+0{,}230\\
(8)=&+0{,}406&(17)=&-0{,}139
\end{array}
\]

Summa quadratorum horum errorum invenitur \(=1{,}2288\); hinc error medius unius directionis, quatenus e 18 directionibus observatis erui potest,
\[
=\BareRoot{\frac{1{,}2288}{7}}=0^{\prime\prime}4190
\]

\Article{25}
Ut etiam pars altera theoriae nostrae exemplo illustretur, indagamus praecisionem, qua latus Falkenberg-Breithorn e latere Wilsede-Wulfsode adiumento observationum compensatarum determinatur. Functio \(u\), per quam illud in hoc casu exprimitur, est
%
\SourceLeaf{097}
\[
u=22877^{\mathrm m}94\times\frac{\sin(v^{(13)}-v^{(12)}-0^{\prime\prime}652).\sin(v^{(14)}-v^{(16)}-0^{\prime\prime}814)}{\sin(v^{(1)}-v^{(0)}-0^{\prime\prime}652).\sin(v^{(6)}-v^{(4)}-0^{\prime\prime}814)}
\]

Huius valor e valoribus correctis directionum \(v^{(0)},v^{(1)}\) etc. invenitur
\[
=26766^{\mathrm m}68
\]

Differentiatio autem illius expressionis suppeditat, si differentialia \(\mathrm dv^{(0)},\allowbreak\mathrm dv^{(1)}\) etc. minutis secundis expressa concipiuntur,
\[
\begin{aligned}
\mathrm du={}&0^{\mathrm m}16991(\mathrm dv^{(0)}-\mathrm dv^{(1)})+0^{\mathrm m}08836(\mathrm dv^{(4)}-\mathrm dv^{(6)})\\
&-0^{\mathrm m}03899(\mathrm dv^{(12)}-\mathrm dv^{(13)})+0^{\mathrm m}16731(\mathrm dv^{(14)}-\mathrm dv^{(16)})
\end{aligned}
\]

Hinc porro invenitur
\[
\begin{aligned}\relax
[al]&=-0{,}08836\\
[bl]&=+0{,}13092\\
[cl]&=-0{,}00260\\
[dl]&=+0{,}07895\\
[el]&=+0{,}03899\\
[fl]&=-40{,}1315\\
[gl]&=+10{,}9957\\
[ll]&=+0{,}13238
\end{aligned}
\]

Hinc denique per methodos supra traditas invenitur, quatenus metrum pro unitate dimensionum linearium accipimus,
\[
\frac1P=0{,}08329,\quad\text{sive}\quad P=12{,}006
\]
unde error medius in valore lateris Falkenberg-Breithorn metuendus \(=0{,}2886m\) metris, (ubi \(m\) error medius in directionibus observatis metuendus, et quidem in minutis secundis expressus), adeoque, si valorem ipsius \(m\) supra erutum adoptamus,
\[
=0^{\mathrm m}1209
\]

Ceterum inspectio systematis triangulorum sponte docet, punctum Hauselberg omnino ex illo elidi potuisse, incolumi manente nexu inter latera Wilsede-Wulfsode atque Falkenberg-Breithorn. Sed a bona methodo abhorret, \textit{supprimere} idcirco observationes, quae ad punctum Hauselberg referun\SourceLeaf{098}tur\footnote{Maior pars harum observationum iam facta erat, antequam punctum Breithorn repertum, atque in systema receptum esset.}, quum certe ad praecisionem augendam conferre valeant. Ut clarius appareret, quantum praecisionis augmentum inde redundet, calculum denuo fecimus excludendo omnia, quae ad punctum Hauselberg referuntur, quo pacto e 18 directionibus supra traditis octo excidunt, atque reliquarum errores maxime plausibiles ita inveniuntur:
\[
\begin{array}{r@{\;}l@{\qquad}|@{\qquad}r@{\;}l}
(0)=&+0^{\prime\prime}327&(12)=&+0^{\prime\prime}206\\
(1)=&-0{,}206&(13)=&-0{,}206\\
(3)=&-0{,}121&(14)=&+0{,}327\\
(4)=&+0{,}121&(15)=&+0{,}206\\
(6)=&-0{,}121&(16)=&+0{,}121
\end{array}
\]
Valor lateris Falkenberg-Breithorn tunc prodit \(=26766^{\mathrm m}63\), parum quidem a valore supra eruto discrepans, sed calculus ponderis producit
\[
\frac1P=0{,}13082\quad\text{sive}\quad P=7{,}644
\]
adeoque error medius metuendus \(=0{,}36169m\) metris \(=0^{\mathrm m}1515\). Patet itaque, per accessionem observationum; quae ad punctum Hauselberg referuntur, pondus determinationis lateris Falkenberg-Breithorn auctum esse in ratione numeri 7,644 ad 12,006, sive unitatis ad 1.571.
\par\medskip\begin{center}\rule{.28\textwidth}{.3pt}\end{center}
%
\clearpage
\fancyhead[L]{\small ANZEIGEN.}
\SourceLeaf{100}
\pdfbookmark[0]{Anzeigen}{orig-anzeigen}\hypertarget{orig-anzeigen}{}\zlabel{orig-anzeigen}
\begin{center}
{\Large\bfseries ANZEIGEN.}\par
\vspace{1.8em}
\rule{.88\textwidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad 1821 Februar 26.\par
\rule{.88\textwidth}{.3pt}
\end{center}
\pdfbookmark[1]{1821 Februar 26}{orig-anzeige-1821-02-26}

Am 15. Februar wurde der Königl. Societät vom Hrn Hofr. \textsc{Gauss} eine Vorlesung übergeben, überschrieben
\begin{center}
\textit{Theoria Combinationis observationum erroribus minimis obnoxiae, pars prior,}
\end{center}
\noindent die eine der wichtigsten Anwendungen der Wahrscheinlichkeitsrechnung zum Gegenstande hat. Alle Beobachtungen, die sich auf Grössenbestimmungen aus der Sinnenwelt beziehen, können, mit welcher Genauigkeit und mit wie vortrefflichen Werkzeugen sie auch angestellt werden, nie \textit{absolute} Genauigkeit haben; sie bleiben immer nur Näherungen, grössern oder kleinern Fehlern ausgesetzt. Nicht von solchen Fehlern ist hier die Rede, deren Quellen genau bekannt sind, und deren Grösse bei bestimmten Beobachtungen jedesmal berechnet werden kann; denn da dergleichen Fehler bei den beobachteten Grössen in Abzug gebracht werden können und sollen, so ist es dasselbe, als ob sie gar nicht da wären. Ganz anders verhält es sich dagegen mit den als zufällig zu betrachtenden Fehlern, die aus der beschränkten Schärfe der Sinne, aus mancherlei unvermeidlichen und keiner Regel folgenden Unvollkommenheiten der Instrumente, und aus mancherlei regellos (wenigstens für uns) wirkenden Störungen durch äussere Umstände (z. B. das Wallen der Atmosphäre beim Sehen, Mangel absoluter Festigkeit beim Aufstellen der Instrumente) herrühren. Diese zufälligen Fehler, die
\SourceLeaf{101}
dem Calcül nicht unterworfen werden können, lassen sich nicht \textit{wegschaffen}, und der Beobachter kann sie durch sorgfältige Aufmerksamkeit und durch Vervielfältigung der Beobachtungen nur \textit{vermindern}: allein nachdem der Beobachter das seinige gethan hat, ist es an dem Geometer, die Unsicherheit der Beobachtungen und der durch Rechnung daraus abgeleiteten Grössen nach streng mathematischen Principien zu würdigen, und was das wichtigste ist, da, wo die mit den Beobachtungen zusammenhängenden Grössen aus denselben durch verschiedene Combinationen abgeleitet werden können, diejenige Art vorzuschreiben, wobei so wenig Unsicherheit als möglich zu befürchten bleibt.

Obgleich die zufälligen Fehler als solche keinem Gesetze folgen, sondern ohne Ordnung in einer Beobachtung grösser, in einer andern kleiner ausfallen, so ist doch gewiss, dass bei einer bestimmten Beobachtungsart, auch die Individualität des Beobachters und seiner Werkzeuge als bestimmt betrachtet, die aus jeder einfachen Fehlerquelle fliessenden Fehler nicht bloss in gewissen Grenzen eingeschlossen sind, sondern dass auch alle möglichen Fehler zwischen diesen Grenzen ihre bestimmte relative Wahrscheinlichkeit haben, der zu Folge sie nach Maassgabe ihrer Grösse häufiger oder seltener zu erwarten sind, und derjenige, der eine genaue und vollständige Einsicht in die Beschaffenheit einer solchen Fehlerquelle hätte, würde diese Grenzen und den Zusammenhang zwischen der Wahrscheinlichkeit der einzelnen Fehler und ihrer Grösse, zu bestimmen im Stande sein, auf eine ähnliche Weise, wie sich bei Glücksspielen, so bald man ihre Regeln kennt, die Grenzen der möglichen Gewinne und Verluste, und deren relative Wahrscheinlichkeiten berechnen lassen. Dasselbe gilt auch von dem aus dem Zusammenwirken der einfachen Fehlerquellen entspringenden Totalfehler. Auch sind diese Begriffe nicht auf unmittelbare Beobachtungen beschränkt, sondern auch auf mittelbare aus Beobachtungen abgeleitete Grössenbestimmungen anwendbar. In der Wirklichkeit werden uns freilich fast allemal die Mittel fehlen, das Gesetz der Wahrscheinlichkeiten der Fehler \textit{a priori} anzugeben.

Wie wir die Unzulässigkeit einer bestimmten Art von Beobachtungen im Allgemeinen abschätzen wollen, hängt zum Theil von unserer Willkür ab. Man kann dabei. entweder bloss die Grösse der äussersten möglichen Fehler zum Maassstabe wählen, oder zugleich auf die grössere oder geringere Wahrscheinlichkeit der einzelnen möglichen Fehler mit Rücksicht nehmen. Das letztere scheint angemessener zu sein. Allein diese Berücksichtigung kann auf vielfache Weise ge%
%
\SourceLeaf{102}%
schehen. Man kann, wie es die Berechner bisher gemacht haben, den sogenannten wahrscheinlichen (nicht wahrschein\textit{lichsten}) Fehler zum Maassstabe wählen, welches derjenige ist, über welchen hinaus alle möglichen Fehler zusammen noch eben so viele Wahrscheinlichkeit haben, wie alle diesseits liegenden zusammen; allein es wird \textit{weit vortheilhafter} sein, zu diesem Zweck statt des wahrscheinlichen Fehlers den \textit{mittlern} zu gebrauchen, vorausgesetzt, dass man diesen an sich noch schwankenden Begriff auf die rechte Art bestimmt. Man lege jedem Fehler ein von seiner Grösse abhängendes Moment bei, multiplicire das Moment jedes möglichen Fehlers in dessen Wahrscheinlichkeit und addire die Producte: der Fehler, dessen Moment diesem Aggregat gleich ist, wird als mittlerer betrachtet werden müssen. Allein welche Function der Grösse des Fehlers wir für dessen Moment wählen wollen, bleibt wieder unsrer \textit{Willkür} überlassen, wenn nur der Werth derselben immer positiv ist, und für grössere Fehler grösser als für kleinere. Der Verf. hat die einfachste Function dieser Art gewählt, nemlich das Quadrat; diese Wahl ist aber noch mit manchen andern höchst wesentlichen Vortheilen verknüpft, die bei keiner andern statt finden. Denn sonst könnte auch jede andere Potenz mit geraden Exponenten gebraucht werden, und je grösser dieser Exponent gewählt würde, desto näher würde man dem Princip kommen, wo bloss die äussersten Fehler zum Maassstabe der Genauigkeit dienen. Gegen die Art, wie ein grosser Geometer den Begriff des mittlern Fehlers genommen hat, indem er die Momente der Fehler diesen gleich setzt, wenn sie positiv sind, und die ihnen entgegengesetzten Grössen dafür gebraucht, wenn sie negativ sind, lässt sich bemerken, dass dabei gegen die mathematische Continuität angestossen wird, dass sie so gut wie jede andere auch willkürlich gewählt ist, dass die Resultate viel weniger einfach und genugthuend ausfallen, und dass es auch an sich schon natürlicher scheint, das Moment der Fehler in einem stärkern Verhältniss, wie diese selbst, wachsen zu lassen, indem man sich gewiss lieber den einfachen Fehler zweimal, als den doppelten einmal gefallen lässt.

Diese Erläuterungen mussten vorangeschickt werden, wenn auch nur etwas von dem Inhalt der Untersuchung hier angeführt werden sollte, wovon die gegenwärtige Abhandlung die erste Abtheilung ausmacht.

Wenn die Grössen, deren Werthe durch Beobachtungen gefunden sind, mit einer gleichen Anzahl unbekannter Grössen auf eine bekannte Art zusammenhangen, so lassen sich, allgemein zu reden, die Werthe der unbekannten Grössen
\SourceLeaf{103}
aus den Beobachtungen durch Rechnung ableiten. Freilich werden jene Werthe auch nur näherungsweise richtig sein, in so fern die Beobachtungen es waren: allein die Wahrscheinlichkeitsrechnung hat nichts dabei zu thun, als die Unsicherheit jener Bestimmungen zu würdigen, indem sie die der Beobachtungen voraussetzt. Ist die Anzahl der unbekannten Grössen grösser als die der Beobachtungen, so lassen sich jene aus diesen noch gar nicht bestimmen. Allein wenn die Anzahl der unbekannten Grössen kleiner ist, als die der Beobachtungen, so ist die Aufgabe mehr als bestimmt: es sind dann unendlich viele Combinationen möglich, um aus den Beobachtungen die unbekannten Grössen abzuleiten, die freilich alle zu einerlei Resultaten führen müssten, wenn die Beobachtungen absolute Genauigkeit hätten, aber unter den obwaltenden Umständen mehr oder weniger von einander abweichende Resultate hervorbringen. Aus dieser ins Unendliche gehenden Mannichfaltigkeit von Combinationen die zweckmässigste auszuwählen, d. i. diejenige, wobei die Unsicherheit der Resultate die möglich kleinste wird, ist unstreitig eine der wichtigsten Aufgaben bei der Anwendung der Mathematik auf die Naturwissenschaften.

Der Verfasser gegenwärtiger Abhandlung, welcher im Jahr 1797 diese Aufgabe nach den Grundsätzen der Wahrscheinlichkeitsrechnung zuerst untersuchte, fand bald, dass die Ausmittelung der \textit{wahrscheinlichsten} Werthe der unbekannten Grösse unmöglich sei, wenn nicht die Function, die die Wahrscheinlichkeit der Fehler darstellt, bekannt ist. In so fern sie dies aber nicht ist, bleibt nichts übrig, als hypothetisch eine solche Function anzunehmen. Es schien ihm das natürlichste, zuerst den umgekehrten Weg einzuschlagen und die Function zu suchen, die zum Grunde gelegt werden muss, wenn eine allgemein als gut anerkannte Regel für den einfachsten aller Fälle daraus hervorgehen soll, die nemlich, dass das arithmetische Mittel aus mehreren für eine und dieselbe unbekannte Grösse durch Beobachtungen von gleicher Zuverlässigkeit gefundenen Werthen als der wahrscheinlichste betrachtet werden müsse. Es ergab sich daraus, dass die Wahrscheinlichkeit eines Fehlers \(x\), einer Exponentialgrösse von der Form \(e^{-hhxx}\) proportional angenommen werden müsse, und dass dann gerade diejenige Methode, auf die er schon einige Jahre zuvor durch andere Betrachtungen gekommen war, allgemein nothwendig werde. Diese Methode, welche er nachher besonders seit 1801 bei allerlei astronomischen Rechnungen fast täglich anzuwenden Gelegenheit hatte, und auf welche auch \textsc{Legendre} inzwischen gekommen war,
%
\SourceLeaf{104}
ist jetzt unter dem Namen Methode der kleinsten Quadrate im allgemeinen Gebrauch, und ihre Begründung durch die Wahrscheinlichkeitsrechnung, so wie die Bestimmung der Genauigkeit der Resultate selbst, nebst andern damit zusammenhängenden Untersuchungen sind in der \textit{Theoria Motus Corporum Coelestium} ausführlich entwickelt.

Der Marquis \textsc{Delaplace}, welcher nachher diesen Gegenstand aus einem neuen Gesichtspunkte betrachtete, indem er nicht die wahrscheinlichsten Werthe der unbekannten Grössen suchte, sondern die zweckmässigste Combination der Beobachtungen, fand das merkwürdige Resultat, dass, wenn die Anzahl der Beobachtungen als unendlich gross betrachtet wird, die Methode der kleinsten Quadrate allemal und unabhängig von der Function, die die Wahrscheinlichkeit der Fehler ausdrückt, die zweckmässigste Combination sei.

Man sieht hieraus, dass beide Begründungsarten noch etwas zu wünschen übrig lassen. Die erstere ist ganz von der hypothetischen Form für die Wahrscheinlichkeit der Fehler abhängig, und sobald man diese verwirft, sind wirklich die durch die Methode der kleinsten Quadrate gefundenen Werthe der unbekannten Grössen nicht mehr die wahrscheinlichsten, eben so wenig wie die arithmetischen Mittel in dem vorhin angeführten einfachsten aller Fälle. Die zweite Begründungsart lässt uns ganz im Dunkeln, was bei einer mässigen Anzahl von Beobachtungen zu thun sei. Die Methode der kleinsten Quadrate hat dann nicht mehr den Rang eines von der Wahrscheinlichkeitsrechnung gebotenen Gesetzes, sondern empfiehlt sich nur durch die Einfachheit der damit verknüpften Operationen.

Der Verfasser, welcher in gegenwärtiger Abhandlung diese Untersuchung aufs neue vorgenommen hat, indem er von einem ähnlichen Gesichtspunkt ausging, wie \textsc{Delaplace}, aber den Begriff des mittlern zu befürchtenden Fehlers auf eine andere, und wie ihm scheint, schon an und für sich natürlichere Art, feststellt, hofft, dass die Freunde der Mathematik mit Vergnügen sehen werden, wie die Methode der kleinsten Quadrate in ihrer neuen hier gegebenen Begründung allgemein als die zweckmässigste Combination der Beobachtungen erscheint, nicht näherungsweise, sondern nach mathematischer Schärfe, die Function für die Wahrscheinlichkeit der Fehler sei, welche sie wolle, und die Anzahl der Beobachtungen möge gross oder klein sein.

Mit dem Hauptgegenstande ist eine Menge anderer merkwürdiger Unter\-\SourceLeaf{105}suchungen enge verbunden, deren Umfang aber den Verfasser nöthigte, die Entwickelung des grössten Theils derselben einer künftigen zweiten Vorlesung vorzubehalten. Von denjenigen, die schon in der gegenwärtigen ersten Abtheilung vorkommen, sei es uns erlaubt, hier nur ein Resultat anzuführen. Wenn die Function, welche die relative Wahrscheinlichkeit jedes einzelnen Fehlers ausdrückt, unbekannt ist, so bleibt natürlich auch die Bestimmung der Wahrscheinlichkeit, dass der Fehler zwischen gegebene Grenzen falle, unmöglich: dessenungeachtet muss, wenn nur allemal grössere Fehler geringere (wenigstens nicht grössere) Wahrscheinlichkeit haben als kleinere, die Wahrscheinlichkeit, dass der Fehler zwischen die Grenzen \(-x\) und \(+x\) falle, nothwendig grösser (wenigstens nicht kleiner) sein, als \(\frac{x}{m}\surd\frac13\), wenn \(x\) kleiner ist als \(m\surd\frac34\), und nicht kleiner als \(1-\frac{4mm}{9xx}\), wenn \(x\) grösser ist als \(m\surd\frac34\), wobei \(m\) den bei den Beobachtungen zu befürchtenden mittlern Fehler bedeutet. Für \(x=m\surd\frac34\) fallen wie man sieht beide Ausdrücke zusammen.

\par\bigskip
\begin{center}
\rule{.88\textwidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad 1823 Februar 24.\par
\rule{.88\textwidth}{.3pt}
\end{center}
\pdfbookmark[1]{1823 Februar 24}{orig-anzeige-1823-02-24}

Eine am 2. Febr. der Königl. Societät vom Hrn. Hofr. \textsc{Gauss} überreichte Vorlesung, überschrieben
\begin{center}
\textit{Theoria combinationis observationum erroribus minimis obnoxiae, pars posterior,}
\end{center}
\noindent steht im unmittelbaren Zusammenhange mit einer frühern, wovon in diesen Blättern [1821 Februar 26] eine Anzeige gegeben ist. Wir bringen darüber nur kurz in Erinnerung, dass ihr Zweck war, die sogenannte Methode der kleinsten Quadrate auf eine neue Art zu begründen, wobei diese Methode nicht näherungsweise, sondern in mathematischer Schärfe, nicht mit der Beschränkung auf den Fall einer sehr grossen Anzahl von Beobachtungen, und nicht abhängig von einem hypothetischen Gesetze für die Wahrscheinlichkeit der Beobachtungsfehler, sondern in vollkommener Allgemeinheit, als die zweckmässigste Combinationsart der Beobachtungen erscheint. Der gegenwärtige zweite Theil der Untersuchung enthält nun eine weitere Ausführung dieser Lehre in einer Reihe von Lehrsätzen und Problemen, die damit in genauester Verbindung stehen. Es würde der Einrich%
%
\SourceLeaf{106}%
tung dieser Blätter nicht angemessen sein, diesen Untersuchungen hier Schritt vor Schritt zu folgen, auch unnöthig, da die Abhandlung selbst bereits unter der Presse ist. Wir begnügen uns daher, nur die Gegenstände von einigen dieser Untersuchungen, die sich leichter isolirt herausheben lassen, hier anzuführen.

Die Werthe der unbekannten Grössen, welche der Methode der kleinsten Quadrate gemäss sind. und die man die \textit{sichersten Werthe} nennen kann, werden vermittelst einer bestimmten Elimination gefunden, und die diesen Bestimmungen beizulegenden Gewichte vermittelst einer unbestimmten Elimination, wie dies schon aus der \textit{Theoria motus Corporum Coelestium} bekannt ist: auf eine neue Art wird hier \textit{a priori} bewiesen, dass unter den obwaltenden Voraussetzungen diese Elimination allemal möglich ist. Zugleich wird eine merkwürdige Symmetrie unter den bei der unbestimmten Elimination hervorgehenden Coëfficienten nachgewiesen.

So leicht und klar sich diese Eliminationsgeschäfte im Allgemeinen übersehen lassen, so ist doch nicht zu läugnen, dass die wirkliche numerische Ausführung, bei einer beträchtlichen Anzahl von unbekannten Grössen, beschwerlich wird. Was die \textit{bestimmte} Elimination, die zur Ausmittelung der sichersten Werthe für die unbekannten Grössen zureicht, betrifft, so hat der Verfasser ein Verfahren, wodurch die wirkliche Rechnung, so viel es nur die Natur der Sache verträgt, abgekürzt wird, bereits in der \textit{Theoria Motus Corporum Coelestium} angedeutet, und in einer im ersten Bande der \textit{Commentt. Rec. Soc. R. Gott.} befindlichen Abhandlung, \textit{Disquisitio de elementis ellipticis Palladis}, ausführlich entwickelt. Dieses Verfahren gewährt zugleich den Vortheil, dass das Gewicht der Bestimmung der einen unbekannten Grösse, welche man bei dem Geschäft als die letzte betrachtet hat, sich von selbst mit ergibt. Da nun die Ordnung unter den unbekannten Grössen gänzlich willkürlich ist, und man also welche man will, als die letzte behandeln kann, so ist dies Verfahren in allen Fällen zureichend, wo nur für Eine der unbekannten Grössen das Gewicht mit verlangt wird, und die beschwerliche unbestimmte Elimination wird dann umgangen.

Die seitdem bei den rechnenden Astronomen so allgemein gewordene Gewohnheit, die Methode der kleinsten Quadrate auf schwierige astronomische Rechnungen anzuwenden, wie auf die vollständige Bestimmung von Cometenbahnen, wobei die Anzahl der unbekannten Grössen bis auf sechs steigt, hat indess das Bedürfniss, das Gewicht der sichersten Werthe \textit{aller} unbekannten Grössen auf
\SourceLeaf{107}
eine bequemere Art als durch die unbestimmte Elimination, zu finden, fühlbar gemacht, und da die Bemühungen einiger Geometer\footnote{z. B. \textsc{Plana}'s. Siehe Zeitschrift für Astronomie und verwandte Wissenschaften Band 6, S. 258.} keinen Erfolg gehabt hatten, so hat man sich nur so geholfen, dass man den oben erwähnten Algorithmus so viele male mit veränderter Ordnung der unbekannten Grössen durchführte, als unbekannte Grössen waren, indem man jeder einmal den letzten Platz anwies. Es scheint uns jedoch, dass durch dieses kunstlose Verfahren in Vergleichung mit der unbestimmten Elimination in Rücksicht auf Kürze der Rechnung nichts gewonnen wird. Der Verfasser hat daher diesen wichtigen Gegenstand einer besondern Untersuchung unterworfen, und einen neuen Algorithmus zur Bestimmung der Gewichte der Werthe \textit{sämmtlicher} unbekannten Grössen mitgetheilt. der alle Geschmeidigkeit und Kürze zu haben scheint, welcher die Sache ihrer Natur nach fähig ist.

Der sicherste Werth einer Grösse, welche eine gegebene Function der unbekannten Grössen der Aufgabe ist, wird gefunden, indem man für letztere ihre durch die Methode der kleinsten Quadrate erhaltenen sichersten Werthe substituirt. Allein eine bisher noch nicht behandelte Aufgabe ist es, wie das jener Bestimmung beizulegende Gewicht zu finden sei. Die hier gegebene Auflösung dieser Aufgabe verdient um so mehr von den rechnenden Astronomen beherzigt zu werden, da sich findet, dass mehrere derselben dabei früher auf eine nicht richtige Art zu Werke gegangen sind.

Die Summe der Quadrate der Unterschiede zwischen den unmittelbar beobachteten Grössen, und denjenigen Werthen, welchen ihre Ausdrücke, als Functionen der unbekannten Grössen, durch Substitution der sichersten Werthe für letztere erhalten (welche Quadrate, im Fall die Beobachtungen ungleiche Zuverlässigkeit haben, vor der Addition erst noch durch die respectiven Gewichte multiplicirt werden müssen) bildet bekanntlich ein absolutes Minimum. Sobald man daher einer der unbekannten Grössen einen Werth beilegt, der von dem sichersten verschieden ist, wird ein ähnliches Aggregat, wie man auch die übrigen unbekannten Grössen bestimmen mag, allezeit grösser ausfallen, als das erwähnte Minimum. Allein die übrigen unbekannten Grössen werden sich nur auf Eine Art so bestimmen lassen, dass die Vergrösserung des Aggregats so klein wie möglich, oder dass das Aggregat selbst ein relatives Minimum werde. Diese von dem Ver\SourceLeaf{108}fasser hier ausgeführte Untersuchung führt. zu einigen interessanten Wahrheiten, die über die ganze Lehre noch ein vielseitigeres Licht verbreiten.

Es fügt sich zuweilen, dass man erst, nachdem man schon eine ausgedehnte Rechnung über eine Reihe von Beobachtungen in allen Theilen durchgeführt hat, Kenntniss von einer neuen Beobachtung erhält, die man gern noch mit zugezogen hätte. Es kann in vielen Fällen erwünscht sein, wenn man nicht nöthig hat, deshalb die ganze Eliminationsarbeit von vorne wieder anzufangen, sondern im Stande ist, die durch das Hinzukommen der neuen Beobachtung entstehende Modification in den sichersten Werthen und deren Gewichten zu finden. Der Verfasser hat daher diese Aufgabe hier besonders abgehandelt, eben so wie die verwandte, wo man einer schon angewandten Beobachtung hintennach ein anderes Gewicht, als ihr beigelegt war, zu ertheilen sich veranlasst sieht, und, ohne die Rechnung von vorne zu wiederholen, die Veränderungen der Endresultate zu erhalten wünscht.

Wie der \textit{wahrscheinliche} Fehler einer Beobachtungsgattung (als bisher üblicher Maassstab ihrer Unsicherheit) aus einer hinlänglichen Anzahl wirklicher Beobachtungsfehler näherungsweise zu finden sei, hatte der Verfasser in einer besondern Abhandlung in der Zeitschrift für Astronomie und verwandte Wissenschaften [1816. März u. April] gezeigt: dieses Verfahren, so wie der Gebrauch des wahrscheinlichen Fehlers überhaupt, ist aber von der hypothetischen Form der Grösse der Wahrscheinlichkeit der einzelnen Fehler abhängig, und musste es sein. Im ersten Theile der gegenwärtigen Abhandlung ist nun zwar gezeigt, wie aus denselben Datis der mittlere Fehler der Beobachtungen (als zweckmässiger Maassstab ihrer Ungenauigkeit) näherungsweise gefunden wird. Allein immer bleibt hiebei die Bedenklichkeit übrig, dass man nach aller Schärfe selten oder fast nie im Besitz der Kenntniss der wahren Grösse von einer Anzahl wirklicher Beobachtungsfehler sein kann. Bei der Ausübung hat man dafür bisher immer die Unterschiede zwischen dem, was die Beobachtungen ergeben haben und dem Resultaten der Rechnung nach den durch die Methode der kleinsten Quadrate gefundenen sichersten Werthen der unbekannten Grössen, wovon die Beobachtungen abhangen, zum Grunde gelegt. Allein da man nicht berechtigt ist, die sichersten Werthe für die wahren Werthe selbst zu halten, so überzeugt man sich leicht, dass man durch dieses Verfahren allemal den wahrscheinlichen und mittlern Fehler \textit{zu klein} finden muss, und daher den Beobachtungen und den daraus gezoge%
%
\SourceLeaf{109}%
nen Resultaten eine grössere Genauigkeit beilegt, als sie wirklich besitzen. Freilich hat in dem Falle, wo die Anzahl der Beobachtungen vielemale grösser ist als die der unbekannten Grössen, diese Unrichtigkeit wenig zu bedeuten; allein theils erfordert die Würde der Wissenschaft, dass man vollständig und bestimmt übersehe, wieviel man hierdurch zu fehlen Gefahr läuft, theils sind auch wirklich öfters nach jenem fehlerhaften Verfahren Rechnungsresultate in wichtigen Fällen aufgestellt, wo jene Voraussetzung nicht Statt fand. Der Verfasser hat daher diesen Gegenstand einer besondern Untersuchung unterworfen, die zu einem sehr merkwürdigen höchst einfachen Resultate geführt hat. Man braucht nemlich den nach dem angezeigten fehlerhaften Verfahren gefundenen mittlern Fehler, um ihn in den richtigen zu verwandeln, nur mit
\[
\surd\frac{\pi-\rho}{\pi}
\]
zu multipliciren, wo \(\pi\) die Anzahl der Beobachtungen und \(\rho\) die Anzahl der unbekannten Grössen bedeutet.

Die letzte Untersuchung betrifft noch die Ausmittelung des Grades von Genauigkeit, welcher dieser Bestimmung des mittlern Fehlers selbst beigelegt werden muss: die Resultate derselben müssen aber in der Abhandlung selbst nachgelesen werden.

\par\bigskip
\begin{center}
\rule{.88\textwidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad 1826 September 25.\par
\rule{.88\textwidth}{.3pt}
\end{center}
\pdfbookmark[1]{1826 September 25}{orig-anzeige-1826-09-25}

Am 16. September überreichte der Herr Hofr. \textsc{Gauss} der königl. Societät eine Vorlesung:
\begin{center}
\textit{Supplementum Theoriae combinationis observationum erroribus minimis obnoxiae.}
\end{center}
\noindent Bei allen frühern Arbeiten über die Anwendung der Wahrscheinlichkeitsrechnung auf die zweckmässigste Benutzung der Beobachtungen, und namentlich auch in der Behandlung dieses Gegenstandes im fünften Bande der \textit{Commentationes recentiores}, liegt in Beziehung auf die Form der Hauptaufgabe eine bestimmte Voraussetzung zum Grunde, die allerdings den meisten in der Ausübung vorkommenden Fällen angemessen ist. Diese Voraussetzung besteht darin, dass die be\SourceLeaf{110}obachteten Grössen auf eine bekannte Art von gewissen unbekannten Grössen (Elementen) abhängen, d. i. bekannte Functionen dieser Elemente sind. Die Anzahl dieser Elemente muss, damit die Aufgabe überhaupt hierher gehöre, kleiner sein, als die Anzahl der beobachteten Grössen, also diese selbst abhängig von einander.

Inzwischen sind doch auch die Fälle nicht selten, wo die gedachte Voraussetzung nicht unmittelbar Statt findet, d. i. wo die beobachteten Grössen noch nicht in der Form von bekannten Functionen gewisser unbekannter Elemente gegeben sind, und wo man auch nicht sogleich sieht, wie jene sich in eine solche Form bringen lassen; wo hingegen zum Ersatz die gegenseitige Abhängigkeit der beobachteten Grössen (die natürlich auf irgend eine Weise gegeben sein muss) durch gewisse Bedingungsgleichungen gegeben ist, welchen die wahren Werthe von jenen, der Natur der Sache nach, nothwendig genau Genüge leisten müssen. Zwar sieht man bei näherer Betrachtung bald ein, dass dieser Fall von dem andern nicht wesentlich, sondern bloss in der Form verschieden ist, und sich wirklich, der Theorie nach leicht, auf denselben zurückführen lässt: allein häufig bleibt dies doch ein unnatürlicher Umweg, der in der Anwendung viel beschwerlichere Rechnungen herbeiführt, als eine eigne der ursprünglichen Gestalt der Aufgabe besonders angemessene Auflösung. Diese ist daher der Gegenstand der gegenwärtigen Abhandlung, und die Auflösung der Aufgabe, welche sie als ein selbstständiges von der frühern Abhandlung unabhängiges Ganze gibt, hat ihrerseits eine solche Geschmeidigkeit, dass es sogar in manchen Fällen vortheilhaft sein kann, sie selbst da anzuwenden, wo die bei der ältern Methode zum Grunde liegende Voraussetzung schon von selbst erfüllt war.

Die Hauptaufgabe stellt sich hier nun unter folgender Gestalt dar. Wenn von den Grössen \(v,\,v^{\prime},\,v^{\prime\prime}\) u. s. w., zwischen welchen ein durch eine oder mehrere Bedingungsgleichungen gegebener Zusammenhang Statt findet, eine andere auf irgend eine Art abhängig ist, z. B. durch die Function \(u\) ausgedrückt werden kann, so wird eben dieselbe auch auf unendlich viele andere Arten aus jener bestimmt, oder durch unendlich viele andere Functionen, statt \(u\), ausgedrückt werden können, die aber natürlich alle einerlei Resultate geben, in so fern die wahren Werthe von \(v,\,v^{\prime},\,v^{\prime\prime}\) u. s. w., welche allen Bedingungsgleichungen Genüge leisten, substituirt werden. Hat man aber nur genäherte Werthe von \(v,\,v^{\prime},\,v^{\prime\prime}\) u. s. w., wie sie Beobachtungen von beschränkter Genauigkeit immer nur liefern können, so
\SourceLeaf{111}
können auch die daraus abgeleiteten Grössen auf keine absolute Richtigkeit Anspruch machen: die verschiedenen für \(u\) angewandten Functionen werden, allgemein zu reden, ungleiche, aber was die Hauptsache ist, ungleich zuverlässige Resultate geben. Die Aufgabe ist nun, aus der unendlichen Mannigfaltigkeit von Functionen, durch welche die unbekannte Grösse ausgedrückt werden kann, diejenige auszuwählen, bei deren Resultat die möglich kleinste Unzuverlässigkeit zu befürchten bleibt.

Die Abhandlung gibt eigentlich \textit{zwei} Auflösungen dieser Aufgabe. Die erste Auflösung erreicht das Ziel auf dem kürzesten Wege, wenn wirklich nur Eine unbekannte von den Beobachtungen auf eine vorgeschriebene Art abhängige Grösse abzuleiten ist. Allein die nähere Betrachtung dieser Auflösung führt zugleich auf das merkwürdige Theorem, dass man für die unbekannte Grösse genau denselben Werth, welcher aus der zweckmässigsten Combination der Beobachtungen folgt, erhält, wenn man an die Beobachtungen gewisse nach bestimmten Regeln berechnete Veränderungen anbringt, und sie dann in irgend einer beliebigen Function, welche die unbekannte Grösse ausdrückt. substituirt. Diese Veränderungen haben neben der Eigenschaft, dass sie allen Bedingungsgleichungen Genüge leisten, noch die, dass unter allen denkbaren Systemen, welche dasselbe thun, die Summe ihrer Quadrate (in so fern die Beobachtungen als gleich zuverlässig vorausgesetzt wurden) die möglich kleinste ist. Man sieht also, dass hierdurch zugleich eine neue Begründung der Methode der kleinsten Quadrate gewonnen wird, und dass diese von der Function \(u\) ganz unabhängige \textit{Ausgleichung} der Beobachtungen eine zweite Auflösungsart abgibt, die vor der ersten einen grossen Vorzug hat, wenn mehr als Eine unbekannte Grösse aus den Beobachtungen auf die zweckmässigste Art abzuleiten ist: in der That werden die Beobachtungen dadurch zu \textit{jeder} von ihnen zu machenden Anwendung fertig vorbereitet. Nur musste bei dieser zweiten Auflösung noch eine besondere Anleitung hinzukommen, den Grad der Genauigkeit, der bei jeder einzelnen Anwendung erreicht wird, zu bestimmen. Für dies alles enthält die Abhandlung vollständige und nach Möglichkeit einfache Vorschriften. die natürlich hier. keines Auszuges fähig sind. Eben so wenig können wir hier in Beziehung auf die, nach der Entwickelung der Hauptaufgaben, noch ausgeführten anderweitigen Untersuchungen, welche mit dem Gegenstande in innigem Zusammenhange stehen, uns in das Einzelne einlassen. Nur das Eine merkwürdige Theorem führen wir hier an, dass
%
\SourceLeaf{112}
die Vorschriften zur vollständigen Ausgleichung der Beobachtungen immer einerlei Resultat geben, sie mögen auf die ursprünglichen Beobachtungen selbst, oder auf die bereits einstweilen \textit{unvollständig} ausgeglichenen Beobachtungen angewandt werden, in so fern dieser Begriff in der in der Abhandlung näher bestimmten Bedeutung genommen wird, unter welcher, als specieller Fall, derjenige begriffen ist, wo mit den Beobachtungen schon eine zwar vorschriftsmässig ausgeführte, aber nur einen Theil der Bedingungsgleichungen berücksichtigende Ausgleichung vorgenommen war.

Den letzten Theil der Abhandlung machen ein paar mit Sorgfalt ausgearbeitete Beispiele der Anwendung der Methode aus, die theils von den geodätischen Messungen des Generals von \textsc{Krayenhoff}, theils von der vom Verfasser selbst im Königreich Hannover ausgeführten Triangulirung entlehnt sind, und die dazu dienen können, sowohl die Anwendung dieser Theorie mehr zu erläutern, als auch manche, dergleichen Messungen betreffende, Umstände überhaupt in ein helleres Licht zu stellen.

Die trigonometrischen Messungen gehören ganz besonders in das Feld, wo die Wahrscheinlichkeitsrechnung Anwendung findet, und namentlich in derjenigen Form Anwendung findet, die in der gegenwärtigen Abhandlung entwickelt ist. Gerade hier ist es Regel, dass mehr beobachtet wird, als unumgänglich nöthig ist, und dass so die Messungen einander vielfältig controlliren. Nur durch die Benutzung der strengen Grundsätze der Wahrscheinlichkeitsrechnung kann man von diesem Umstande den Vortheil ganz ziehen, der sich davon ziehen lässt, und den Resultaten die grösste Genauigkeit geben, deren sie fähig sind. Ausserdem aber geben jene Grundsätze zugleich das Mittel, die Genauigkeit der Messungen selbst, und die Zulässigkeit der darauf gegründeten Resultate zu bestimmen. Endlich dienen sie dazu, bei der Anordnung des Dreieckssystems, aus mehreren, unter denen man vielleicht die Wahl hat, das zweckmässigste auszuwählen. Und alles dieses nach festen sichern Regeln, mit Ausschliessung aller Willkürlichkeiten. Allein sowohl die sichere Würdigung, als die vollkommenste Benutzung der Messungen ist nur dann möglich, wenn sie in reiner Authenticität und Vollständigkeit vorliegen, und es wäre daher sehr zu wünschen, dass alle grösseren auf besondere Genauigkeit Anspruch machenden Messungen dieser Art immer mit aller nöthigen Ausführlichkeit bekannt gemacht werden möchten. Nur zu gewöhnlich ist das Gegentheil, wo nur Endresultate für die einzelnen gemes\SourceLeaf{113}senen Winkel mitgetheilt werden. Wenn solche Endresultate nach richtigen Grundsätzen gebildet werden, indem man durchaus alle einzelnen Beobachtungsreihen, die nicht einen durchaus unstatthaften Fehler gewiss enthalten, dazu concurriren lässt, so ist der Nachtheil freilich lange nicht so gross, als wenn man etwa nur diejenigen Reihen beibehält, die am besten zu den nahe liegenden Prüfungsmitteln passen, welche die Summen der Winkel jedes Dreiecks und die Summen der Horizontalwinkel um jeden Punkt herum darbieten. Wo dies durchaus verwerfliche Verfahren angewandt ist, sei es aus Unbekanntschaft mit den wahren Grundsätzen einer richtigen Theorie. oder aus dem geheimen Wunsche, den Messungen das Ansehen grösserer Genauigkeit zu geben, geht der Maasstab zu einer gerechten Würdigung der Beobachtungen und der aus ihnen abzuleitenden Resultate verloren; die gewöhnliche Prüfung nach den Winkelsummen in den einzelnen Dreiecken, und bei den Punkten. wo die gemessenen Winkel den ganzen Horizont umfassen. scheint dann eine Genauigkeit der Messungen zu beweisen, von der sie vielleicht sehr weit entfernt sind, und wenn andere Prüfungsmittel, durch die Seitenverhältnisse in geschlossenen Polygonen oder durch Diagonalrichtungen, vorhanden sind, werden diese die Gewissheit des Daseins von viel grössern Fehlern verrathen. Umgekehrt aber. wenn die zuletzt erwähnte Voraussetzung Statt findet, und das Ausgleichen der Beobachtungen in Beziehung auf die Prüfungsmittel ohne die sichern Vorschriften der Wahrscheinlichkeitsrechnung versucht ist, wo es immer ein Herumtappen im Dunkeln bleiben muss, und grössere, oft viel grössere, Correctionen herbeiführt, als nöthig sind, kann leicht dadurch ein \textit{zu} ungünstiges Urtheil über die Messungen veranlasst werden. Diese Bemerkungen zeigen die Wichtigkeit sowohl einer hinlänglich ausführlichen Bekanntmachung, als einer auf strenge Principien gegründeten mathematischen Combination der geodätischen Messungen: sie gelten aber offenbar mehr oder weniger bei Beobachtungen jeder Art, astronomischen, physikalischen u.\,s.\,w., die sich auf das Quantitative beziehen, insofern die Mannigfaltigkeit der dabei Statt findenden Umstände zu wechselseitigen Controllen Mittel darbietet.
\par\medskip\centerline{\rule{.3\linewidth}{.3pt}}
%
\clearpage
\fancyhead[L]{\small BESTIMMUNG DER GENAUIGKEIT DER BEOBACHTUNGEN}
\pdfbookmark[0]{Bestimmung der Genauigkeit der Beobachtungen}{orig-genauigkeit}\hypertarget{orig-genauigkeit}{}\zlabel{orig-genauigkeit}
\SourceLeaf{114}
\begin{center}
\rule{.8\linewidth}{.3pt}\par\smallskip
{\small Zeitschrift für Astronomie herausgegeben von B. von \textsc{Lindenau} und J. G. F. \textsc{Bohnenberger}.\par
Erster Band. Heft für März und April 1816.\par}
\smallskip\rule{.8\linewidth}{.3pt}\par\bigskip
{\large\itshape Bestimmung der Genauigkeit der Beobachtungen.\par}
\end{center}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{orig-genauigkeit-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\Article{1}
Bei der Begründung der sogenannten Methode der kleinsten Quadrate wird angenommen, dass die Wahrscheinlichkeit eines Beobachtungsfehlers \(\Delta\) durch die Formel
\[
\frac{h}{\surd\pi}.e^{-hh\Delta\Delta}
\]
ausgedrückt wird, wo \(\pi\) den halben Kreisumfang, \(e\) die Basis der hyperbolischen Logarithmen, auch \(h\) eine Constante bedeutet, die man nach Art. 178 der \textit{Theoria Motus Corporum Coelestium} als das Maass der Genauigkeit der Beobachtungen ansehen kann. Bei Anwendung der Methode der kleinsten Quadrate auf die Ausmittelung der wahrscheinlichsten Werthe derjenigen Grössen. von welchen die Beobachtungen abhängen, braucht man den Werth der Grösse \(h\) gar nicht zu kennen; auch das \textit{Verhältniss} der Genauigkeit der Resultate zu der Genauigkeit der Beobachtungen ist von \(h\) unabhängig. Inzwischen ist immer eine Kenntniss dieser Grösse selbst interessant und lehrreich, und ich will daher zeigen, wie man durch die Beobachtungen selbst zu einer solchen Kenntniss gelangen mag.

\Article{2}
Ich lasse zuerst einige den Gegenstand erläuternde Bemerkungen vorausgehen. Der Kürze wegen bezeichne ich den Werth des Integrals
\SourceLeaf{115}
\[
\int\frac{2e^{-tt}\,\mathrm{d}t}{\surd\pi}
\]
von \(t=0\) an gerechnet, durch \(\theta t\). Einige einzelne Werthe werden von dem Gange dieser Function eine Vorstellung geben. Man hat
\[
\begin{array}{r@{\;=\;}l@{\;=\;}l}
0{,}5000000&\theta\,0{,}4769363&\theta\rho\\
0{,}6000000&\theta\,0{,}5951161&\theta\,1{,}247790\rho\\
0{,}7000000&\theta\,0{,}7328691&\theta\,1{,}536618\rho\\
0{,}8000000&\theta\,0{,}9061939&\theta\,1{,}900032\rho\\
0{,}8427008&\theta\,1&\theta\,2{,}096716\rho\\
0{,}9000000&\theta\,1{,}1630872&\theta\,2{,}438664\rho\\
0{,}9900000&\theta\,1{,}8213864&\theta\,3{,}818930\rho\\
0{,}9990000&\theta\,2{,}3276754&\theta\,4{,}880475\rho\\
0{,}9999000&\theta\,2{,}7510654&\theta\,5{,}768204\rho\\
1&\multicolumn{2}{l}{\theta\infty}
\end{array}
\]

Die Wahrscheinlichkeit, dass der Fehler einer Beobachtung zwischen den Grenzen \(-\Delta\) und \(+\Delta\) liege, oder, ohne Rücksicht auf das Zeichen, nicht grösser als \(\Delta\) sei, ist
\[
=\int\frac{he^{-hhxx}\,\mathrm{d}x}{\surd\pi}
\]
wenn man das Integral von \(x=-\Delta\) bis \(x=+\Delta\) ausdehnt, oder doppelt so gross, wie dasselbe Integral von \(x=0\) bis \(x=\Delta\) genommen, mithin
\[
=\theta h\Delta
\]

Die Wahrscheinlichkeit, dass der Fehler nicht unter \(\frac\rho h\) sei, ist also \(=\frac12\), oder der Wahrscheinlichkeit des Gegentheils gleich: wir wollen diese Grösse \(\frac\rho h\) den \textit{wahrscheinlichen Fehler} nennen, und mit \(r\) bezeichnen. Hingegen ist die Wahrscheinlichkeit, dass der Fehler über \(2{,}438664r\) hinausgehe, nur \(\frac1{10}\); die Wahrscheinlichkeit, dass der Fehler über \(3{,}818930r\) steige, nur \(\frac1{100}\) u.\,s.\,w.

\Article{3}
Wir wollen nun annehmen, dass bei \(m\) wirklich angestellten Beobachtungen die Fehler \(\alpha,\,\beta,\,\gamma,\,\delta\) u.\,s.\,w. begangen sind, und untersuchen, was sich daraus in Beziehung auf den Werth von \(h\) und \(r\) schliessen lasse. Macht man zwei
%
\SourceLeaf{116}
Voraussetzungen, indem man den wahren Werth von \(h\) entweder \(=H\) oder \(=H^{\prime}\) setzt, so verhalten sich die Wahrscheinlichkeiten, mit welchen sich in denselben die Fehler \(\alpha,\,\beta,\,\gamma,\,\delta\) u.\,s.\,w. erwarten liessen, resp. wie
\[
\begin{gathered}
He^{-HH\alpha\alpha}.He^{-HH\beta\beta}.He^{-HH\gamma\gamma}.\text{ u.\,s.\,w.}\\
\text{zu}\quad H^{\prime}e^{-H^{\prime}H^{\prime}\alpha\alpha}.H^{\prime}e^{-H^{\prime}H^{\prime}\beta\beta}.H^{\prime}e^{-H^{\prime}H^{\prime}\gamma\gamma}.\text{ u.\,s.\,w.}
\end{gathered}
\]
d.\,i. wie
\[
H^m e^{-HH(\alpha\alpha+\beta\beta+\gamma\gamma+\text{ u.\,s.\,w.})}\quad\text{zu}\quad
H^{\prime}{}^m e^{-H^{\prime}H^{\prime}(\alpha\alpha+\beta\beta+\gamma\gamma+\text{ u.\,s.\,w.})}
\]
In demselben Verhältnisse stehen folglich die Wahrscheinlichkeiten, dass \(H\) oder \(H^{\prime}\) der wahre Werth von \(h\) war, \textit{nach} dem Erfolge jener Fehler (\textit{T. M. C. C.} Art. 176): oder die Wahrscheinlichkeit jedes Werthes von \(h\) ist der Grösse
\[
h^m e^{-hh(\alpha\alpha+\beta\beta+\gamma\gamma+\text{ u.\,s.\,w.})}
\]
proportional. Der \textit{wahrscheinlichste} Werth von \(h\) ist folglich derjenige, für welchen diese Grösse ein Maximum wird, welchen man nach bekannten Regeln
\[
=\surd\frac{m}{2(\alpha\alpha+\beta\beta+\gamma\gamma+\text{ u.\,s.\,w.})}
\]
findet. Der wahrscheinlichste Werth von \(r\) wird folglich
\[
\begin{aligned}
&=\rho\surd\frac{2(\alpha\alpha+\beta\beta+\gamma\gamma+\text{ u.\,s.\,w.})}{m}\\[4pt]
&=0{,}6744897\surd\frac{\alpha\alpha+\beta\beta+\gamma\gamma+\text{ u.\,s.\,w.}}{m}
\end{aligned}
\]
Dies Resultat ist allgemein, \(m\) mag gross oder klein sein.

\Article{4}
Man begreift leicht, dass man von dieser Bestimmung von \(h\) und \(r\) desto weniger berechtigt ist, viele Genauigkeit zu erwarten, je kleiner \(m\) ist. Entwickeln wir daher den Grad von Genauigkeit, welchen man dieser Bestimmung beizulegen hat, für den Fall, wo \(m\) eine grosse Zahl ist. Wir bezeichnen den gefundenen wahrscheinlichen Werth von \(h\)
\[
\surd\frac{m}{2(\alpha\alpha+\beta\beta+\gamma\gamma+\text{ u.\,s.\,w.})}
\]
Kürze halber mit \(H\), und bemerken, dass die Wahrscheinlichkeit, \(H\) sei der
\SourceLeaf{117}
wahre Werth von \(h\), zu der Wahrscheinlichkeit, dass der wahre Werth \(=H+\lambda\) sei, sich verhält, wie
\[
H^m e^{-\frac m2}:(H+\lambda)^m e^{-\frac{m(H+\lambda)^2}{2HH}}
\]
oder wie
\[
1:e^{-\frac{\lambda\lambda m}{HH}(1-\frac13.\frac\lambda H+\frac{1\,\lambda\lambda}{4HH}-\frac15.\frac{\lambda^3}{H^3}\, .\,.\,.\,.)}
\]

Das zweite Glied wird gegen das erste nur dann noch merklich sein, wenn \(\frac\lambda H\) ein kleiner Bruch ist, daher wir uns erlauben dürfen, anstatt des angegebenen Verhältnisses dieses zu gebrauchen
\[
1:e^{-\frac{\lambda\lambda m}{HH}}
\]
Dies heisst nun eigentlich so viel: die Wahrscheinlichkeit, dass der wahre Werth von \(h\) zwischen \(H+\lambda\) und \(H+\lambda+\mathrm{d}\lambda\) liege, ist sehr nahe
\[
=Ke^{-\frac{\lambda\lambda m}{HH}}\mathrm{d}\lambda
\]
wo \(K\) eine Constante ist, die so bestimmt werden muss, dass das Integral
\[
\int Ke^{-\frac{\lambda\lambda m}{HH}}\mathrm{d}\lambda
\]
zwischen den zulässigen Grenzen von \(\lambda\) genommen, \(=1\) werde. Statt solcher Grenzen ist es hier, wo wegen der Grösse von \(m\) offenbar
\[
e^{-\frac{\lambda\lambda m}{HH}}
\]
unmerklich wird, sobald \(\frac\lambda H\) aufhört ein kleiner Bruch zu sein, erlaubt, die Grenzen \(-\infty\) und \(+\infty\) zu nehmen, wodurch
\[
K=\frac1H\surd\frac m\pi
\]
wird. Mithin ist die Wahrscheinlichkeit, dass der wahre Werth von \(h\) zwischen \(H-\lambda\) und \(H+\lambda\) liege,
\[
=\theta\bigl(\tfrac\lambda H\surd m\bigr)
\]
also jene Wahrscheinlichkeit \(=\frac12\), wenn
\[
\frac\lambda H\surd m=\rho\quad\text{ist.}
\]
%
\SourceLeaf{118}
\par
Es ist also eins gegen eins zu wetten, dass der wahre Werth von \(h\)
\[
\text{zwischen}\quad H\bigl(1-\tfrac\rho{\surd m}\bigr)\quad\text{und}\quad H\bigl(1+\tfrac\rho{\surd m}\bigr)
\]
liegt, oder dass der wahre Werth von \(r\)
\[
\text{zwischen}\quad\frac{R}{1-\frac\rho{\surd m}}\quad\text{und}\quad\frac{R}{1+\frac\rho{\surd m}}
\]
falle, wenn wir durch \(R\) den im vorhergehenden Art. gefundenen wahrscheinlichsten Werth von \(r\) bezeichnen. Man kann diese Grenzen die \textit{wahrscheinlichen Grenzen der wahren Werthe von \(h\) und \(r\)} nennen; offenbar dürfen wir für die wahrscheinlichen Grenzen des wahren Werthes von \(r\) hier auch setzen
\[
R\bigl(1-\tfrac\rho{\surd m}\bigr)\quad\text{und}\quad R\bigl(1+\tfrac\rho{\surd m}\bigr)
\]

\Article{5}
Wir sind bei der vorhergehenden Untersuchung von dem Gesichtspunkte ausgegangen, dass wir \(\alpha,\,\beta,\,\gamma,\,\delta\) u.\,s.\,w. als bestimmte und gegebene Grössen betrachteten. und die Grösse der Wahrscheinlichkeit suchten, dass der wahre Werth von \(h\) oder \(r\) zwischen gewissen Grenzen liege. Man kann die Sache auch von einer andern Seite betrachten, und unter der Voraussetzung, dass die Beobachtungsfehler irgend einem bestimmten Wahrscheinlichkeitsgesetze unterworfen sind, die Wahrscheinlichkeit bestimmen, mit welcher erwartet werden kann, dass die Summe der Quadrate von \(m\) Beobachtungsfehlern zwischen gewisse Grenzen falle. Diese Aufgabe, unter der Bedingung, dass \(m\) eine grosse Zahl sei, ist bereits von \textsc{Laplace} aufgelöset, eben so wie diejenige, wo die Wahrscheinlichkeit gesucht wird, dass die Summe von \(m\) Beobachtungsfehlern selbst zwischen gewisse Grenzen falle. Man kann leicht diese Untersuchung noch mehr generalisiren; ich begnüge mich, hier das Resultat anzuzeigen.

Es bezeichne \(\varphi x\) die Wahrscheinlichkeit des Beobachtungsfehlers \(x\), so dass \(\int\varphi x.\mathrm{d}x=1\) wird, wenn man das Integral von \(x=-\infty\) bis \(x=+\infty\) ausdehnt. Zwischen denselben Grenzen wollen wir allgemein den Werth des Integrals
\[
\int\varphi x.x^n\mathrm{d}x
\]
\SourceLeaf{119}
durch \(K^{\mathrm n}\) bezeichnen\footnote{Oder vielmehr, das Integral \(\int\varphi x.x^n\mathrm{d}x\) zwischen den Grenzen \(x=0\) bis \(x=\infty\) soll durch
\[\tfrac12K^{\mathrm n}\]
bezeichnet werden. [Handschriftliche Bemerkung]}. Es sei ferner \(S^{\mathrm n}\) die Summe
\[
\alpha^n+\beta^n+\gamma^n+\delta^n+\text{ u.\,s.\,w.}
\]
wo \(\alpha,\,\beta,\,\gamma,\,\delta\) u.\,s.\,w. unbestimmt \(m\) Beobachtungsfehler bedeuten; die Theile jener Summe sollen, auch für ein ungerades \(n\), alle positiv genommen werden.

Sodann ist \(mK^{\mathrm n}\) der wahrscheinlichste Werth von \(S^{\mathrm n}\) und die Wahrscheinlichkeit, dass der wahre Werth von \(S^{\mathrm n}\) zwischen die Grenzen \(mK^{\mathrm n}-\lambda\) und \(mK^{\mathrm n}+\lambda\) falle,
\[
=\theta\frac{\lambda}{\surd[2m(K^{2\mathrm n}-K^{\mathrm n}K^{\mathrm n})]}
\]
Folglich sind die wahrscheinlichen Grenzen von \(S^{\mathrm n}\)
\[
mK^{\mathrm n}-\rho\surd[2m(K^{2\mathrm n}-K^{\mathrm n}K^{\mathrm n})]\quad\text{und}\quad
mK^{\mathrm n}+\rho\surd[2m(K^{2\mathrm n}-K^{\mathrm n}K^{\mathrm n})]
\]
Dieses Resultat gilt allgemein für jedes Gesetz der Beobachtungsfehler. Wenden wir es auf den Fall an, wo
\[
\varphi x=\frac h{\surd\pi}e^{-hhxx}
\]
gesetzt wird, so finden wir
\[
K^{\mathrm n}=\frac{\Pi\,\frac12(n-1)}{h^n\surd\pi}
\]
die Charakteristik \(\Pi\) in der Bedeutung der \textit{Disquisitiones generales circa seriem infinitam} (Comm. nov. soc. Gotting. T. II.) genommen (M. 5. Art. 28. der angef. Abh.) Also
\[
\begin{aligned}
K&=1,&K^{\prime}&=\frac1{h\surd\pi},&K^{\prime\prime}&=\frac1{2hh},&K^{\prime\prime\prime}&=\frac1{h^3\surd\pi}\\[5pt]
K^{\mathrm{IV}}&=\frac{1.3}{4h^4},&K^{\mathrm{V}}&=\frac{1.2}{h^5\surd\pi},&K^{\mathrm{VI}}&=\frac{1.3.5}{8h^6},&K^{\mathrm{VII}}&=\frac{1.2.3}{h^7\surd\pi}\text{ u.\,s.\,w.}
\end{aligned}
\]
Es ist folglich der wahrscheinlichste Werth von \(S^{\mathrm n}\)
\[
\frac{m\Pi\,\frac12(n-1)}{h^n\surd\pi}
\]
und die wahrscheinlichen Grenzen des wahren Werthes von \(S^{\mathrm n}\)
%
\SourceLeaf{120}
\[
\frac{m\Pi\,\frac12(n-1)}{h^n\surd\pi}\Bigl\{1-\rho\surd\Bigl(\frac2m.\Bigl(\frac{\Pi(n-\frac12).\surd\pi}{(\Pi\,\frac12(n-1))^2}-1\Bigr)\Bigr)\Bigr\}
\]
und
\[
\frac{m\Pi\,\frac12(n-1)}{h^n\surd\pi}\Bigl\{1+\rho\surd\Bigl(\frac2m.\Bigl(\frac{\Pi(n-\frac12).\surd\pi}{(\Pi\,\frac12(n-1))^2}-1\Bigr)\Bigr)\Bigr\}
\]
Setzt man also, wie oben,
\[
\frac\rho h=r
\]
so dass \(r\) den wahrscheinlichen Beobachtungsfehler vorstellt, so ist der wahrscheinlichste Werth von
\[
\rho\BareRoot[n]{\frac{S^{\mathrm n}\surd\pi}{m\Pi\,\frac12(n-1)}}
\]
offenbar \(=r\); und die wahrscheinlichen Grenzen des Werthes jener Grösse
\[
r\Bigl\{1-\frac\rho n\surd\Bigl(\frac2m.\Bigl(\frac{\Pi(n-\frac12).\surd\pi}{(\Pi\,\frac12(n-1))^2}-1\Bigr)\Bigr)\Bigr\}
\]
und
\[
r\Bigl\{1+\frac\rho n\surd\Bigl(\frac2m.\Bigl(\frac{\Pi(n-\frac12).\surd\pi}{(\Pi\,\frac12(n-1))^2}-1\Bigr)\Bigr)\Bigr\}
\]

Es ist also auch eins gegen eins zu wetten, dass \(r\) zwischen den Grenzen
\[
\begin{aligned}
&\rho\BareRoot[n]{\frac{S^{\mathrm n}\surd\pi}{m\Pi\,\frac12(n-1)}}\\[3pt]
&\quad\Bigl\{1-\frac\rho n\surd\Bigl(\frac2m.\Bigl(\frac{\Pi(n-\frac12).\surd\pi}{(\Pi\,\frac12(n-1))^2}-1\Bigr)\Bigr)\Bigr\}
\end{aligned}
\]
und
\[
\begin{aligned}
&\rho\BareRoot[n]{\frac{S^{\mathrm n}\surd\pi}{m\Pi\,\frac12(n-1)}}\\[3pt]
&\quad\Bigl\{1+\frac\rho n\surd\Bigl(\frac2m.\Bigl(\frac{\Pi(n-\frac12).\surd\pi}{(\Pi\,\frac12(n-1))^2}-1\Bigr)\Bigr)\Bigr\}
\end{aligned}
\]
liege. Für \(n=2\) sind diese Grenzen
\[
\rho\surd\frac{2S^{\prime\prime}}{m}\bigl\{1-\tfrac\rho{\surd m}\bigr\}\quad\text{und}\quad
\rho\surd\frac{2S^{\prime\prime}}{m}\bigl\{1+\tfrac\rho{\surd m}\bigr\}
\]
ganz mit den oben (Art. 4) gefundenen übereinstimmend. Allgemein hat man für ein gerades \(n\) die Grenzen
\[
\begin{aligned}
&\rho\surd2.\BareRoot[n]{\frac{S^{\mathrm n}}{m.1.3.5.7\, .\,.\,.\,.\,(n-1)}}\\[4pt]
&\quad\Bigl\{1-\frac\rho n\surd\Bigl(\frac2m.\Bigl(\frac{(n+1).(n+3)\, .\,.\,.\,(2n-1)}{1.3.5\, .\,.\,.\,(n-1)}-1\Bigr)\Bigr)\Bigr\}
\end{aligned}
\]
und
\[
\begin{aligned}
&\rho\surd2.\BareRoot[n]{\frac{S^{\mathrm n}}{m.1.3.5.7\, .\,.\,.\,.\,(n-1)}}\\[4pt]
&\quad\Bigl\{1+\frac\rho n\surd\Bigl(\frac2m.\Bigl(\frac{(n+1).(n+3)\, .\,.\,.\,(2n-1)}{1.3.5\, .\,.\,.\,(n-1)}-1\Bigr)\Bigr)\Bigr\}
\end{aligned}
\]
und für ein ungerades \(n\) folgende
\[
\begin{aligned}
&\rho\BareRoot[n]{\frac{S^{\mathrm n}\surd\pi}{m.1.2.3\, .\,.\,.\,\frac12(n-1)}}\\[4pt]
&\quad\Bigl\{1-\frac\rho n\surd\Bigl(\frac1m.\Bigl(\frac{1.3.5.7\, .\,.\,.\,(2n-1)\pi}{(2.4.6\, .\,.\,.\,(n-1))^2}-2\Bigr)\Bigr)\Bigr\}
\end{aligned}
\]
und
\[
\begin{aligned}
&\rho\BareRoot[n]{\frac{S^{\mathrm n}\surd\pi}{m.1.2.3\, .\,.\,.\,\frac12(n-1)}}\\[4pt]
&\quad\Bigl\{1+\frac\rho n\surd\Bigl(\frac1m.\Bigl(\frac{1.3.5.7\, .\,.\,.\,(2n-1)\pi}{(2.4.6\, .\,.\,.\,(n-1))^2}-2\Bigr)\Bigr)\Bigr\}
\end{aligned}
\]
\SourceLeaf{121}
\Article{6}
Ich füge noch die numerischen Werthe für die einfachsten Fälle bei:
\begin{center}Wahrscheinliche Grenzen von \(r\)\end{center}
\[
\begin{array}{r@{\quad}l}
\mathrm{I}.&0{,}8453473\quad\dfrac{S^{\prime}}m.\bigl(1\mp\dfrac{0{,}5095841}{\surd m}\bigr)\\[10pt]
\mathrm{II}.&0{,}6744897\BareRoot[2]{\dfrac{S^{\prime\prime}}m}.\bigl(1\mp\dfrac{0{,}4769363}{\surd m}\bigr)\\[10pt]
\mathrm{III}.&0{,}5771897\BareRoot[3]{\dfrac{S^{\prime\prime\prime}}m}.\bigl(1\mp\dfrac{0{,}4971987}{\surd m}\bigr)\\[10pt]
\mathrm{IV}.&0{,}5125017\BareRoot[4]{\dfrac{S^{\prime\prime\prime\prime}}m}.\bigl(1\mp\dfrac{0{,}5507186}{\surd m}\bigr)\\[10pt]
\mathrm{V}.&0{,}4655532\BareRoot[5]{\dfrac{S^{\mathrm V}}m}.\bigl(1\mp\dfrac{0{,}6355080}{\surd m}\bigr)\\[10pt]
\mathrm{VI}.&0{,}4294972\BareRoot[6]{\dfrac{S^{\mathrm{VI}}}m}.\bigl(1\mp\dfrac{0{,}7557764}{\surd m}\bigr)
\end{array}
\]

Man sieht also auch hieraus, dass die Bestimmungsart II von allen die vortheilhafteste ist. Hundert Beobachtungsfehler, nach dieser Formel behandelt, geben nemlich ein eben so zuverlässiges Resultat, wie
\begin{center}
114 nach I,\quad109 nach III,\quad133 nach IV,\quad178 nach V,\quad251 nach VI.
\end{center}

Inzwischen hat die Formel I den Vorzug der allerbequemsten Rechnung. und man mag sich daher derselben, da sie doch nicht viel weniger genau ist als II, immerhin bedienen, wenn man nicht die Summe der Quadrate der Fehler sonst schon kennt, oder zu kennen wünscht.

\Article{7}
Noch bequemer, obwohl beträchtlich weniger genau ist folgendes Verfahren: Man ordne die sämmtlichen \(m\) Beobachtungsfehler (absolut genommen) nach ihrer Grösse, und nenne den mittelsten, wenn ihre Zahl ungerade ist, oder das arithmetische Mittel der zwei mittelsten bei gerader Anzahl, \(M\). Es lässt sich zeigen, was aber an diesem Orte nicht weiter ausgeführt werden kann, dass bei einer grossen Anzahl von Beobachtungen \(r\) der wahrscheinlichste Werth von \(M\) ist, und dass die wahrscheinlichen Grenzen von \(M\)
\[
r\bigl(1-e^{\rho\rho}\surd\tfrac\pi{8m}\bigr)\quad\text{und}\quad r\bigl(1+e^{\rho\rho}\surd\tfrac\pi{8m}\bigr)
\]
sind, oder die wahrscheinlichen Grenzen des Werthes von \(r\)
%
\SourceLeaf{122}
\[
\begin{gathered}
M\bigl(1-e^{\rho\rho}\surd\tfrac\pi{8m}\bigr)\quad\text{und}\quad M\bigl(1+e^{\rho\rho}\surd\tfrac\pi{8m}\bigr),\\[4pt]
\text{oder in Zahlen}\quad M\bigl(1\mp\tfrac{0{,}7520974}{\surd m}\bigr)
\end{gathered}
\]
Dies Verfahren ist also nur wenig genauer, als die Anwendung der Formel VI, und man müsste 249 Beobachtungsfehler zu Rathe ziehen, um eben so weit zu reichen, wie mit 100 Beobachtungsfehlern nach Formel II.

\Article{8}
Die Anwendung einiger von diesen Methoden auf die in \textsc{Bode}'s astronomischem Jahrbuche für 1818 S. 234 vorkommenden Fehler bei 48 Beobachtungen der geraden Aufsteigungen des Polarsterns von \textsc{Bessel} gab
\[
S^{\prime}=60^{\prime\prime}46,\quad S^{\prime\prime}=110^{\prime\prime}600,\quad S^{\prime\prime\prime}=250^{\prime\prime}341118
\]
Hieraus folgten die wahrscheinlichsten Werthe von \(r\)
\begin{center}
\begin{tabular}{r@{\;}c@{\;}l@{\quad}l@{\;}l}
nach Formel I&.\,.\,.\,.&\(1^{\prime\prime}065,\)&wahrscheinl. Unsicherheit \(=\)&\(\pm0^{\prime\prime}078\)\\
II&.\,.\,.\,.&\(1{,}024\)&&\(\pm0{,}070\)\\
III&.\,.\,.\,.&\(1{,}001\)&&\(\pm0{,}072\)\\
nach Art. 7&.\,.\,.\,.\,.&\(1{,}045\)&&\(\pm0{,}113\)
\end{tabular}
\end{center}
eine Uebereinstimmung, wie sie kaum zu erwarten war. \textsc{Bessel} giebt selbst \(1^{\prime\prime}067\), und scheint daher der Formel I gemäss gerechnet zu haben.
\begin{center}\rule{.24\linewidth}{.3pt}\end{center}
%
\clearpage
\fancyhead[L]{\small ANWENDUNG DER WAHRSCHEINLICHKEITSRECHNUNG}
\pdfbookmark[0]{Nachlass. Anwendung der Wahrscheinlichkeitsrechnung auf die Bestimmung der Bilanz für Witwenkassen}{orig-witwen}\hypertarget{orig-witwen}{}\zlabel{orig-witwen}
\SourceLeaf{124}
\begin{center}
{\Large NACHLASS.\par}\bigskip
{\large [ANWENDUNG DER WAHRSCHEINLICHKEITSRECHNUNG\par}
\medskip{\Large AUF DIE BESTIMMUNG DER BILANZ\par}\medskip
{\large FÜR WITWENKASSEN ]\par}
\medskip\rule{.15\linewidth}{.3pt}\par\bigskip
{\large [I.]\par}
\pdfbookmark[1]{I. Allgemeine Uebersicht der Methode}{orig-witwen-I}
\textit{[Allgemeine Uebersicht der Methode.]}\par
\textit{[Auszug aus einem Votum bei der schriftlichen Abstimmung im Universitäts-Senat.]}\par
\end{center}
Das vorstehende [hier eingeklammerte] Votum des Herrn Prof. D.: [Das Königl. Univ. Curatorium scheint zu befürchten, dass bei der grossen Anzahl der jetzt vorhandenen Witwen die Kasse über lang oder kurz nicht im Stande sein werde, die jetzt auf 250 Thl. angewachsenen Pensionen zu bestreiten. Es verlangt daher einen Bericht darüber, ob gegründete Ursache zu einer solchen Besorgniss vorhanden sei, und durch welche Mittel die etwa drohende Gefahr abgewendet werden könne. .\,.\,.\,] spricht den eigentlichen \textit{Fragepunkt} so treffend aus, dass ich der ersten Hälfte dieses Votum nur wörtlich beitreten kann. Wenn in Zweifel gezogen ist, ob die Kasse im Stande sein werde, der ihr obliegenden Verpflichtung nachhaltig zu genügen, so ist dies doch wahrlich der ungeeignetste Zeitpunkt, \textit{grössere} Anforderungen an die Kasse zu stellen.

\indent Ich kann mich der öffentlichen Meinung über diese Anstalt noch bis 40 Jahr rückwärts erinnern. Damals schon galt sie für ein herrliches Kleinod der Universität, einzig in seiner Art, und zwar gerade wegen ihrer Eigenthümlichkeiten. \textit{Vollkommene} Freiheit, ob man beitreten wolle oder nicht, ja, mit einer vergleichungsweise geringen Aufopferung, wieder einzutreten, wenn man ausgetreten war; ein sehr geringer Beitrag. Und damals betrug die Pension nur 150 oder 160 Thl. Nicht die Grösse der Pension war das Anziehende, sondern die \textit{liberale Art, wie} dem, der Göttingischer Professor werden konnte, eine sichere Unterstützung einer nachbleibenden Witwe, mit der Aussicht, unter der weisen Verwaltung sie nach und nach noch erhöhet zu erhalten, dargeboten wurde. Wer mehr wünschte, betheiligte sich noch nebenbei in einer andern Witwenkasse. Jetzt ist nun die Pension auf 250 Thl. gestiegen, und die liberale Art ist bis heute dieselbe geblieben. Gebe Gott, dass niemals nöthig werde, an dieser Art \textit{irgend etwas} zu ändern! Zwangsprocente auf das Gehalt, um durch Drehung am Stundenzeiger das zu erhalten, was nur der allmählige Fortschritt des Minutenzeigers gewähren kann, würde nicht blos viel zu unwirksam sein um den Zweck zu erreichen, sondern den noblen Charakter der Anstalt ganz zerstören.
%
\par\SourceLeaf{125}
Ich bin demnach der Meinung, die sämmtlichen Veränderungsvorschläge des Herrn Universitätsraths O. für den Augenblick ganz auf sich beruhen zu lassen; es ist in dem uns zu lebhaften Danke verpflichtenden P. M. gezeigt, dass eine nahe Gefahr nicht vorhanden ist. Ja selbst wenn in den nächsten Jahren durch noch neu hinzukommende Witwen anstatt des letzten noch immer erfreulichen Ueberschusses einiges Deficit eintreten sollte, so darf man nicht vergessen, dass ja die gesammelten Ueberschüsse zum Theil die Bestimmung haben, solche durch vorübergehende Conjuncturen entstandenen Fluctuationen zu decken.

Aber eine \textit{gründliche} Untersuchung halte ich, in Uebereinstimmung mit dem Rescript und mit den von Sr. Magnificenz geäusserten Ansichten, allerdings für nothwendig. Selbst bei der heitersten Ansicht, die man von dem Zustande der Gesellschaft haben mag, wird eine solche jedenfalls wenigstens späterhin nothwendig werden müssen, schon aus folgendem Grunde.

Wenn ich, \textit{ehe} eine gründliche auf strengen Calcül gegründete Untersuchung statt gefunden hat, meine \textit{Meinung} aussprechen darf, so glaube ich, dass die jetzige grosse Anzahl der Witwen als anomal betrachtet werden muss. Es ist wahr, dass die Anzahl der theilnehmenden Professoren mit der Anzahl der Witwen in einem gewissen Verhältnisse stehen muss; und dass jetzt die erstere Zahl viel grösser ist als ehedem. Allein der \textit{jetzige} hohe Bestand der Witwen steht damit in gar keinem Zusammenhange. Bleibt die Anzahl der theilnehmenden Professoren fortan immer so gross, so ist dies \textit{ein sehr ernsthaft zu erwägender Punkt}, aber nicht für jetzt, sondern wegen der fernen Zukunft; erst nach 20 oder 30 und mehreren Jahren können die Folgen \textit{davon} sehr sichtbar werden.

Dies vorausgesetzt, ist mit Wahrscheinlichkeit anzunehmen, dass, vielleicht schon nach wenigen Jahren, die Anzahl der Witwen wieder abnehmen, vielleicht bedeutend abnehmen, und also der Bestand der Ueberschüsse von 8149 Thl. wieder anwachsen, vielleicht bedeutend anwachsen wird. \textit{Ob aber die Anzahl der Witwen z. B. binnen \textup{10} Jahren bis auf oder unter \textup{15} abnehmen wird, ist viel ungewisser.} Gesetzt nun die Ueberschüsse wären auf 15000 Thl. oder höher angewachsen, die Anzahl der Witwen aber bliebe hartnäckig auf 16 stehen, was soll dann geschehen? Von der einen Seite will man die Ueberschüsse nicht ins Unendliche anwachsen lassen, von der andern steht das \textit{Statut} einer Vergrösserung der Pension entgegen. Dann \textit{muss} ja eine gründliche Prüfung angestellt werden, ob und \textit{in welchem Maasse} man das \textit{Statut verändern} darf, ohne die Gesellschaft zu gefährden.

Dem Vertrauen womit Se. Magnificenz und einige der Herren Collegen mich beehren, indem sie wünschen, dass ich eine solche Prüfung auf mich nehme, durch welche nemlich eine auf Mortalitätsgesetze und die Wahrscheinlichkeitsrechnung basirte Bilanz zwischen dem Vermögen der Anstalt und ihren Obliegenheiten gezogen werden soll, will ich mich nicht entziehen, muss jedoch folgendes bevorworten.

Erstlich haben von der Langwierigkeit solcher Rechnungen diejenigen Herren eine sehr falsche Vorstellung, welche glauben, dass sie binnen vier Wochen vollendet werden können. Zu einer bestimmten Frist kann ich mich also um so weniger anheischig machen, je kleiner der Theil meiner Zeit sein wird, den ich darauf werde verwenden können.

Zweitens lassen sich die Rechnungen mit Gründlichkeit gar nicht führen, ohne die nöthigen \textit{Data}, wovon zur Zeit \textit{gar Nichts} vorliegt. Worin die erforderlichen Data bestehen, werde ich weiterhin angeben; ohne sie kann ich mich auf gar nichts einlassen; ob, auf welche Weise und wie bald sie aber zusammen zu bringen sind, muss ich ganz der Kirchen-Deputation überlassen.

Drittens, die eigenthümliche Einrichtung unsrer Witwenkasse enthält mehrere Elemente die von dem Mortalitätsgesetze unabhängig sind, und sich einem Calcül nicht unterwerfen lassen. Wegen dieses Umstandes wird das Endresultat nothwendig mit einiger Unvollkommenheit behaftet bleiben; ich hoffe jedoch, dass sich Surrogate finden lassen, durch deren Benutzung diese Unvollkommenheit unerheblich sein wird.

Ich will nun suchen, in der Kürze anzudeuten, worauf es bei dieser Arbeit ankommt.
%
\par\SourceLeaf{126}
Die Verpflichtungen der W. K. zerfallen in drei Hauptrubriken.

I. Verpflichtungen gegen die jetzt vorhandenen Witwen, eventuell deren Kinder,

II. Verpflichtungen gegen diejenigen Professoren, welche jetzt Theilnehmer der W. K. Gesellschaft sind.

III. Verpflichtungen gegen die künftig beitretenden Professoren.

Ad I. Die Verpflichtung gegen jede einzelne Witwe, ohne minorenne Kinder, hat genau den Werth einer Leibrente für dieselbe und lässt sich daher, wenn man ihr jetziges Alter kennt, (und für Mortalitätstabelle und Zinsfuss eine bestimmte Wahl trifft) genau berechnen. Dass in jedem einzelnen Fall ein Entrepreneur, der für diesen Preis die Verpflichtung auf sich nähme, eine Art Glücksspiel spielt, versteht sich von selbst (und werde ich daher im Folgenden, wo immer wieder dieselbe Erinnerung gemacht werden müsste, dies unterlassen, da dies jedem von einiger mathematischer Bildung bekannt ist), aber der Entrepreneur, der mit einer \textit{sehr grossen Zahl} von Personen denselben Contract schlösse, würde, wenn richtig gerechnet ist, mit moralischer Gewissheit nur ein in Proportion zum Ganzen unerhebliches Schwanken zu erwarten haben.

Wo Kinder vorhanden sind, erleidet die Rechnung eine Modification, behält aber dieselbe Gültigkeit wie im vorigen Falle. Natürlich muss aber das Alter der Kinder auch bekannt sein.

Endlich würde streng genommen bei unsrer Witwenkasse, welche sich wiederverheirathende Witwen ausschliesst, noch eine Modification nöthig sein, die scheinbar\footnote{Es gehört nicht hierher, zu rechtfertigen, warum ich diese Einrichtung nur für \textit{scheinbar} vortheilhaft halte, ich bin aber gern bereit, jedem der sich dafür interessirt, die Gründe anzuzeigen.} zum Vortheil der Witwenkasse ist, aber sich natürlich nicht im Voraus berechnen lässt, jedenfalls praktisch \(=0\) zu setzen ist.

Es lässt sich demnach auch der Gesammtbetrag von I. zu Gelde anschlagen, und einen dem Betrage gleichen Theil des Capital-Vermögens der Kasse muss man als dadurch absorbirt betrachten.

Ad II. Auf ähnliche Weise würde sich auch die Verpflichtung gegen jeden einzelnen Professor, der jetzt verheirathetes Mitglied der Gesellschaft ist, nach Gelde anschlagen, wenn es in unserer Gesellschaft ganz ebenso wäre, wie in denjenigen freiwilligen Gesellschaften, wo der jährliche Beitrag oder das Eintrittsgeld nach dem Alter des eintretenden Ehepaars regulirt wird. Das Unterscheidende einer solchen Gesellschaft von der Unsrigen besteht aber in folgendem.

A. In jener erlischt der Contract, wenn die Frau vor dem Manne stirbt; soll er bei einer Wiederverheirathung erneuert werden, so ist es ein ganz neuer nach dem Alter der zweiten Frau zu regulirender Contract. Bei uns sind auch unverheirathete Mitglieder, die eine Braut in beliebigem Alter wählen können, ebenso Witwer, die möglicher Weise sich wieder verheirathen können. Dies alles kann aber jetzt einer Vorausberechnung gar nicht unterworfen werden. Ich würde aber glauben, dass wenn man diejenigen Mitglieder, die jetzt verheirathet sind, nach ihrem und nach dem Alter ihrer jetzigen Frauen einem Calcül unterzöge, und dann für die übrigen jetzt nicht verheiratheten den Mittelwerth jener ersteren Resultate zum Grunde legte, es sich so ziemlich compensiren würde. Möglicherweise werden von einigen jetzt verheiratheten Mitgliedern nicht ihre jetzigen Frauen sondern zweite oder dritte dereinst die Witwenpension geniessen, dagegen wird aber ohne Zweifel ein Theil der jetzt nicht verheiratheten in diesem Stande bleiben. Ich sehe wenigstens nicht ab, was man hier mehr thun könne, als die zweierlei Eventualitäten, die einen zum Nachtheil, die andern zum Vortheil der Kasse gereichend, sich gegenseitig aufheben zu lassen.

B. Ausserdem findet aber auch noch der Unterschied statt, dass Kinder, vielleicht jetzt noch gar nicht geboren, demnächst möglicherweise, an den Vortheilen Theil nehmen. Auch das lässt sich daher so nicht veranschlagen; ich glaube jedoch, dass für diese Unvollkommenheit sich ein völlig ausreichendes Surrogat finden lässt, welches ich aber um nicht gar zu weitläufig zu werden, hier nicht näher entwickeln will.
%
\par\SourceLeaf{127}
Es erhellet hieraus, dass auch die Verbindlichkeit II. sich mit ziemlicher Zuverlässigkeit wird zu Gelde anschlagen. lassen, und dass um diese Rechnungen für I. und II. zu führen, herbeigeschafft werden müssen die Bestimmungen von Geburtsjahr und Tag, für
\begin{quote}
die einzelnen jetzt lebenden Witwen,\par
für deren Kinder unter 20 Jahren, wo solche vorhanden sind, wie bei der Frau Hofr. M., der Frau G. J. R. M. und der Frau Prof. H.\par
für die jetzt verheiratheten Mitglieder,\par
für deren Ehefrauen.
\end{quote}
\noindent\hspace*{\parindent}Ad III. Am bedenklichsten muss aber das Unterfangen erscheinen, den jetzigen Geldwerth der Verbindlichkeit der Kasse gegen die künftigen Theilnehmer \textit{in saecula saeculorum} in Zahlen auszudrucken, versteht sich, nach den jetzigen Statuten, und nach der jetzigen Grösse der Pensionen und Beiträge. Und doch ist es \textit{nothwendig}, dass man in den Stand gesetzt werde, sich hiervon einen wenigstens angenäherten Begriff zu machen, denn es handelt sich ja gerade davon, \textit{dass die Stabilität}, nicht von einer demnächst nach Umständen in ihren Einrichtungen abzuändernden Witwenkasse, sondern \textit{von unsrer Witwenkasse nach ihren jetzigen Einrichtungen begutachtet werden soll.} Man wird hierbei natürlich nicht vergessen, dass die Rechnung von gewissen Elementen abhängig bleibt, die theils schon jetzt nur näherungsweise abzuschätzen sind, theils im Laufe der Zeit sehr bedeutende Abänderungen erleiden können. Von solchen Elementen nenne ich zwei, die Höhe des Zinsfusses und die Anzahl der durchschnittlich jährlich hinzutretenden neuen Mitglieder.

Die Höhe des Zinsfusses steht bei einer Anstalt, die nur zu einem sehr kleinen Theile auf fortgehende Beiträge, der Hauptsache nach auf Capitalrente basirt ist und bleiben soll, offenbar mit der Grösse des erforderlichen Capitals in genauem (verkehrtem) Verhältnisse dergestalt, dass wenn z. B. in einem Zeitpunkte die Schenkung eines Capitals von 70000 Thl. gerade zureichten, eine durchschnittlich immer jährlich gleich viel neue Mitglieder annehmende Gesellschaft zu sustentiren bei einem Zinsfuss von 4 p.c., das Herabsinken des Zinsfusses auf \(3\frac12\) p.c. die Erhöhung des Capitals auf 80000 Thl. erfordern würde. Ich halte diesen Umstand in Beziehung \textit{auf die Schwierigkeit der Begutachtung}, gerade für den unerheblichsten. Die Begutachtung kann mehr nicht thun, als die Grösse des Einflusses in ein klares Licht zu stellen, woraus sich die Folge von selbst ergibt, dass nothwendig schon dafür gesorgt werden muss, dass das Capital durchschnittlich jährlich eine angemessene Erhöhung erhalte, um dem im Laufe der Zeit allmählig aber unfehlbar eintretenden Sinken des Zinsfusses zu begegnen.

Ebenso einleuchtend ist es, dass die Grösse des erforderlichen Capitals genau der Anzahl der durchschnittlich jährlich beitretenden neuen Mitglieder (\textit{ceteris paribus}) proportional sein wird. Wir können zunächst nur unsre eignen Erfahrungen zum Grunde legen, die seit 100 Jahren vorliegen, und wo natürlich die neuern und neuesten Zeiten unser Urtheil vorzugsweise leiten müssen. Se. Magnificenz bemerkt mit Recht, dass die aus den gesteigerten wissenschaftlichen Bedürfnissen und Anforderungen hervorgegangene Vergrösserung der Zahl der Professoren einen wesentlichen Einfluss auf das Bestehen solcher Professorenwitwenkassen haben muss, die hauptsächlich auf Capital fundirt sind. Es ist also sehr wohl möglich, dass die Göttingischen Ergebnisse z. B. seit den letzten 30 oder 40 Jahren keinen ganz richtigen Maassstab für die Zukunft, zumal für die Zukunft späterer Jahrhunderte bilden können; aber diese Ungewissheit liegt in der Natur der Veränderlichkeit aller menschlichen Dinge, die Folgen davon treten \textit{allmählig} hervor, und man begegnet ihnen nur durch eine niemals einschlummernde Vigilanz. In unserm Falle also macht man seine Rechnung für das zur nachhaltigen Erfüllung der Verbindlichkeit III. erforderliche Capital nach unsern besten jetzigen Kenntnissen, vergisst nicht, dass eben wegen jener Ungewissheit ein etwas grösseres Capital vorhanden sein müsse, \textit{wiederholt} die Rechnung fortwährend in bestimmten nicht gar zu grossen
%
\SourceLeaf{128}
Fristen z. B. aller 5 oder 10 Jahre, indem man immer die neu hinzugekommenen Erfahrungen mit benutzt, und sieht nur dann den Ueberschuss als theilweis disponibel an, wenn er sich wirklich \textit{vergrössert} hat.

Aber auch abgesehen von diesen beiden Umständen, oder mit andern Worten, auch wenn man einen bestimmten Zinsfuss und eine bestimmte Zahl alljährlich im Durchschnitt beitretender neuer Mitglieder zum Grunde legt, scheint doch die Schwierigkeit der Abschätzung fast unüberwindlich, da die verschiedensten Verhältnisse vom Alter der Ehegatten eintreten, der Wiederverheirathung verwitwet gewordener nicht einmal zu gedenken. In jener Beziehung scheint also der Begutachter nur ungefähr auf Einer Linie zu stehen mit demjenigen, der den Plan von einer der vielen Witwenkassen hätte im Voraus prüfen sollen, die ohne strenge Berücksichtigung des Lebensalters der eintretenden Ehepaare errichtet, fast alle zu Grunde gegangen sind. (Wenn Herr Universitätsrath K. glaubt, dass es auch bei allen diesen Kassen an \textit{Calcül} nicht gefehlt haben werde, so hat er ohne Zweifel Recht; wenn er aber daraus auf die Bodenlosigkeit der \textit{Wahrscheinlichkeitsrechnung} schliessen will, so hat er Unrecht. Allerdings gibt es viele Wörter, mit denen verschiedene Personen verschiedene Bedeutungen verbinden, imgleichen solche, die wissenschaftlich eine sehr bestimmte Bedeutung haben, unter denen man aber im gemeinen Leben oft sehr disparate Dinge zusammenwirft. So ist es mit dem Ausdruck Wahrscheinlichkeitsrechnung bewandt. Im, strengen Sinne verstanden kann von Anwendung derselben in allen den Fällen gar nicht die Rede sein, wo die nöthigen Grundlagen fehlen. Bei allen den gescheiterten Witwenkassen ist bei der Anordnung der Einrichtung von der strengen Wahrscheinlichkeitsrechnung \textit{gar kein} Gebrauch gemacht, sondern nur von vagen Aperçüs. Dies spreche ich hier nur als Thatsache aus, aber nicht als Vorwurf, da in der That eine Basirung auf Wahrscheinlichkeitsrechnung schon darum unmöglich war, weil alle nothwendigen Bedingungen dazu fehlten). Allein in dem vorliegenden Fall ist es zwar unmöglich, ein Endresultat nach der Wahrscheinlichkeitsrechnung aus den einzelnen Elementen zu ermitteln, eben weil diese Elemente fehlen, wohl aber bietet die hundertjährige Erfahrung bei der Kasse selbst, wenn sie auf die rechte Art ausgebeutet wird, einen reichen Schatz zur Grundlage dar. Diese Erfahrungen werden daher erst gesammelt und geordnet werden müssen. Ich setze die Anlegung eines Buches voraus, in welchem von der ersten Stiftung der Gesellschaft an die sämmtlichen Mitglieder, ohne Ausnahme, nach der chronologischen Ordnung des Eintritts verzeichnet werden, nebst allen den Angaben, die für den in Rede stehenden Zweck relevant sind. Allerdings würden diese Erfahrungen ein noch viel fruchtbareres Material darbieten, wenn von sämmtlichen betheiligten Personen auch Geburtsjahr und Tag aufgezeichnet wäre, nemlich von dem eintretenden Professor, von seiner Frau, wenn er schon verheirathet ist, oder, wenn und so oft er sich nach dem Eintritt verehelicht, endlich von den minorennen Kindern, die beim Absterben des Mitgliedes vorhanden sind. Alle diese Dinge aber fehlen, und würden nur eben in Beziehung auf das Mitglied selbst sich noch jetzt in den meisten Fällen ergänzen lassen, aus welchen einzelnen Bestimmungen sich aber wenig oder gar kein Nutzen ziehen liesse. Gleichwohl bleibt das, was sich noch jetzt ohne Zweifel wird zusammenbringen lassen, höchst schätzbar, ich meine nemlich für jedes einzelne Mitglied

1. \textit{Terminus a quo} und \textit{ad quem} der geleisteten Beiträge.

2. \textit{Terminus a quo} und \textit{ad quem} der genossenen Witwenpension in den Fällen wo ein solcher eintrat.

3. \textit{Terminus a quo} und \textit{ad quem} der genossenen Waisenpension, wo nach dem Tode des Vaters oder der Mutter noch minorenne Kinder vorhanden waren.

Die \textit{Grösse} der Geldsumme, die von den Mitgliedern beigetragen, von den Witwen und Waisen erhoben sind, braucht aber gar nicht mit extrahirt werden.

Dies wäre denn das \textit{dritte Requisit} dessen Herbeischaffung, vor Anfang aller Berechnungen, unerlässlich ist. Ich bin mit der Einrichtung des Archivs der Witwenkasse ganz unbekannt, weiss also nicht, ob vielleicht nicht besonders angelegte Bücher, aus denen dieses Material mit Sicherheit, Vollständigkeit
%
\SourceLeaf{129}
und Leichtigkeit entnommen werden könne, schon vorhanden sind. Jedenfalls aber würden doch die ohne Zweifel aufbewahrten 105 Jahresrechnungen dazu dienen können. Erst nach eigner näherer Einsicht in die vorhandenen Papiere würde ich aber mich erklären können, ob und in welchem Maasse ich meine eigne Beihülfe zu dieser Extraction zusagen kann.

Für jeden einzelnen in diesem Buche aufzuführenden Theilnehmer lässt sich aus den rubricirten Daten berechnen, wie viel er der Gesellschaft und wie viel seinen Relicten diese bei den gegenwärtigen Sätzen geleistet haben; und was bei bestimmtem Zinsfusse der Geldwerth davon auf die Zeit seines Eintritts reducirt gewesen sein würde. Natürlich ist dies bei den einzelnen sehr verschieden, bei einigen positiv, bei andern negativ; aber nach den ewigen Gesetzen ist der \textit{Mittelwerth} aus einer grossen Menge ein Element das als Mittelwerth wieder für die Zukunft zum Grunde gelegt werden kann, wo keine Ursache ist, wesentliche Aenderungen der allgemeinen Verhältnisse vorauszusetzen. Diese Tabelle selbst wird hierüber schon eine lehrreiche Indication geben können, wenn man das Ganze gruppirt, und z. B. den Mittelwerth der ersten Hälfte mit dem für die zweite, oder das erste, zweite und dritte Drittel mit einander vergleicht. Es wird sich so herausstellen, wie gross der Geldwerth der Verbindlichkeit der Gesellschaft ist, der ihr durch den Eintritt eines neuen Mitgliedes \textit{durchschnittlich} zuwächst, und wenn man, nach dem was schon oben bemerkt ist, zugleich eine plausible Annahme für die Durchschnittszahl der jährlich zutretenden genommen hat, so lässt sich, für bestimmten Zinsfuss, berechnen, wie gross das Capital sein muss, dessen Zinserträgniss, diese auf immer fortlaufende Verbindlichkeit III. decken kann. Alle drei Capitale für I. II. und III. zusammengerechnet und mit dem wirklichen Vermögen der Gesellschaft verglichen, werden dann so genau wie es nach der Natur des Gegenstandes möglich ist zeigen, ob bei der jetzigen Einrichtung ihre Stabilität \textit{mehr} als gesichert ist, oder nur eben zureichend, oder aber ob ihre Instabilität daraus hervorgeht, und also mit Entschiedenheit früh oder spät ihr Untergang erwartet werden müsse, und demgemäss würden dann die geeigneten Maassregeln in den verschiedenen Fällen zu erwägen und einzuleiten sein.

Dies sind die Hauptzüge des Planes, nach welchem meiner Meinung nach eine gründliche Prüfung und Aufstellung einer Bilanz ausgeführt werden könnte und müsste. Es ist eine bedeutende Arbeit, der ich mich aber, wenn es gewünscht wird, gern unterziehen werde. Dass diese Skizze nur ungefeilt und flüchtig niedergeschrieben hier vorgelegt ist, wird man mit der Kürze der Zeit entschuldigen. Wird eine solche Arbeit jetzt ausgeführt, so bleibt es jedenfalls wie schon oben bemerkt ist, dringend wünschenswerth, dass in Zukunft nach gewissen Zeitfristen immer wieder eine neue Bilanz gezogen werde, und dies würde dann viel leichter als das erstemal werden, wenn ein solches Buch wie ich oben erwähnt habe mit allen \textit{Zeitpunktsrubriken} wenigstens von jetzt an angelegt und regelmässig vervollständigt und fortgesetzt würde.

Ich will nun auch noch mein Votum über ein paar andere Punkte, die in den andern Abstimmungen berührt sind, beifügen.

Ich bin nicht dafür, dass die Bestimmung der Statuten, welche die nicht besoldeten Professoren ausschliesst, aufgehoben werde. Die Universität als Corporation müsste in Beziehung auf die Witwenkasse immer dringend wünschen, dass solche Fälle, wo einem bei Schule oder Kirche Angestellten der Professortitel beigelegt wird, sehr selten blieben. Von einem solchen Fall aber abgesehen, wird einer, der gar keine Besoldung und kein Vermögen hat, nicht leicht so unbesonnen sein, eine Verheirathung einzugehen, und also überhaupt die ganze Bestimmung selten vielleicht nie von Wirkung sein. Möglicherweise könnte aber ein unbesoldeter Professor, der sich selbst dem Tode nahe fühlend eine Braut hätte, welche er sonst vor Erlangung einer Besoldung gewiss noch nicht geheirathet hätte, falls ihm der Eintritt in die Witwenkasse offen stände, dadurch versucht werden, durch eine schnelle Copulation der Witwenkasse eine Last aufzubürden.

So lange \textit{bona fide} gehandelt wird, müssen vielmehr die unbesoldeten Professoren jene Clausel als
%
\SourceLeaf{130}
eine billige zu ihrem Vortheil gereichende Bestimmung betrachten, die ihnen die Alternative erspart, entweder schon während der Zeit, wo sie nichts von der Universität empfangen, zur Witwenkasse beitragen, oder später, wenn sie Besoldung erhalten, noch für die ganze Zeit ihres unbesoldeten Professorstandes doppelt nachzahlen zu müssen.

Meine zweite Bemerkung betrifft den Zinsfuss, in Beziehung auf welchen ich dem, was in dem P. M. des U. R. O. gesagt ist, nicht ganz beitreten kann. Mir erscheint vielmehr die Rechnung, nach welcher der jetzige Zinsfuss zu \(4\tfrac1{10}\) proc. ermittelt ist, zum Theil als illusorisch. Ich erkläre mich durch ein Beispiel. Die Oesterreichischen \(4\tfrac12\) proc. Papiere stehen nach dem heutigen Courszettel auf \(103\tfrac58\). Beim Ankauf von einem Banquier wird man, alles eingerechnet, gewiss \textit{über} 104 wirklich zahlen müssen, ich will aber nur bei 104 stehen bleiben. Man erhält also für sein eingezahltes Geld in der Wirklichkeit nur \(4\tfrac{17}{32}\), oder nicht ganz \(4\tfrac13\) proc. Zinsen. Es dauert also wenigstens 12 Jahre, bis man nur sagen kann, dass man wirklich 4 proc. Zinsen genossen hat. Nun werden aber von diesen Papieren alle Jahre \textit{sehr grosse} Summen ausgeloost und zu pari zurückgezahlt. Geschieht die Ausloosung schon nach 2 Jahren, so hat man in der Wirklichkeit nur zusammen \(4\tfrac23\) proc. oder für ein Jahr \(2\tfrac13\) proc. Zinsen genossen, ungerechnet die Kosten, mit welchen jede Einziehung verbunden ist. Für den Besitzer eines solchen Papiers ist es auch immer ein gefährlicher Umstand, dass er, wenn die ihn treffende Ausloosung nicht zu seiner Kenntniss gelangt, er also das Einziehen zu rechter Zeit versäumt, einen sehr bedeutenden Verlust erleiden kann. Für die Witwenkasse wird wohl der Banquier, von dem die Papiere erkauft sind, immer die nöthige Vigilanz ausüben, weil ihm selbst durch jede vorfallende Versur ein Gewinn zuwächst, aber eigentliche Verantwortlichkeit für jeden durch mögliches Uebersehen entstandenen Verlust wird er doch schwerlich auf sich nehmen. In dieser Rücksicht will ich also nicht unterlassen, hiermit die Anzeige zu machen, dass in der heute vor acht Tagen in Wien geschehenen Verloosung von \textit{anderthalb Millionen Gulden} der in Rede stehenden Papiere auch eine der Obligationen der Witwenkasse getroffen ist, nemlich die pag. IX. der Rechnung unter Nr. 52 aufgeführte Litr. P Nr. 15472. Dass ich im Stande bin, diese Anzeige zu machen, verdanke ich nur dem zufälligen Umstande, dass ich heute, wo eben diese Rechnung in meinen Händen ist, die Notiz von der geschehenen Verloosung in einem Zeitungsblatt fand, und mir daher die Designation der ausgeloosten Nummer notirte, um sie zu Hause mit der Capitalliste der Witwenkasse vergleichen zu können, und mit dieser Anzeige will ich denn diese lange Exposition beschliessen.

\noindent 9. Januar 1845.\hfill\textsc{Gauss.}

\pdfbookmark[1]{II. Untersuchung des gegenwärtigen Zustandes der Professorenwitwenkasse zu Göttingen}{orig-witwen-II}
\begin{center}
{\large [II.]\par}\medskip
\textit{Untersuchung des gegenwärtigen Zustandes der Professorenwitwenkasse zu Göttingen.}\par\medskip
\textit{Vorwort.}\par
\end{center}
\noindent\hspace*{\parindent}In dem von mir in der Witwenkassen-Angelegenheit am 8. Januar d. J. abgegebenen Votum habe ich die Methode nach ihren wesentlichen Elementen angedeutet, welche ich für die allein geeignete halte, um zu einem so gründlichen Urtheile, wie die Natur des Gegenstands verstattet, zu gelangen. Ich habe die dort bezeichneten allerdings sehr langwierigen Rechnungen jetzt beendigt, und ihre Resultate sind in der zweiten Abtheilung dieser Denkschrift enthalten.

Da ich jedoch eine nähere Bekanntschaft mit den Grundsätzen derartiger Rechnungen bei den meisten Mitgliedern des Collegiums, welchem diese Schrift vorgelegt wird, nicht voraussetzen darf, so habe ich geglaubt, dass es denselben lieb sein würde, den Gegenstand auch noch von andern Seiten und aus mehr populären Gesichtspunkten erwogen zu sehen. Ist es auch nicht möglich, auf diese Art eigentlich \textit{präcise}
%
\SourceLeaf{131}
Resultate zu gewinnen, sondern nur allgemeine Ueberschläge und Anhaltspunkte, so ist es doch wichtig, diese mit den Resultaten einer strengern Methode in Einklang zu finden, und jedenfalls wird dadurch alles in ein helleres Licht gesetzt. Zudem sind diese Auseinandersetzungen enge verknüpft mit der prüfenden Revision eines Cardinalpunkts des jetzt bestehenden Regulativs, welche Prüfung ich für unumgänglich nothwendig halte, und in Beziehung auf welche keine Dunkelheiten zurückbleiben dürfen. Ich habe daher diese Entwicklungen in dem ersten Theile dieses Aufsatzes so ausführlich und, wie ich hoffe, so klar dargestellt, dass man denselben leicht wird folgen können.

\Needspace{5\baselineskip}\pdfbookmark[2]{Erste Abtheilung}{orig-witwen-II-1}
\begin{center}\textit{Erste Abtheilung.}\end{center}
\noindent\hspace*{\parindent}Dass der Zustand der Witwenkasse bei dem Senate zur Sprache gebracht ist, und Verhandlungen darüber Statt gefunden haben, in deren Folge eine gründliche Untersuchung jenes Zustandes von dem Universitäts-Curatorium verfügt ist, war zunächst durch die im Herbst des vorigen Jahrs hervorgetretenen Besorgnisse veranlasst, welche besonders durch das rasche und alle frühern Erfahrungen weit überschreitende Steigen der Witwenzahl (seit dem Tode des Geheimen Justizraths M. auf zwei und zwanzig) erregt, und durch eine augenblickliche Insufficienz des baaren Kassenvorraths zur vollständigen Zahlung der Pensionen am gewohnten Tage noch vergrössert waren.

Dass diese und andere Umstände eine gewisse Beunruhigung hervorbrachten, ist um so weniger zu verwundern, da man sich gewöhnt hatte, den Zustand wie einen höchst blühenden zu betrachten. Bis Ostern 1829 war der Betrag der jährlichen Pension 210 Thl. gewesen, und durch viermalige Erhöhung von je 10 Thl. während des kurzen Zeitraums von \(6\tfrac12\) Jahren war sie Michaelis 1835 auf 250 Thl. gestiegen. Man glaubte daher damals den Zeitpunkt, wo die Pensionen auf 300 Thl. angewachsen sein würden, so nahe, dass man sich schon mit Planen beschäftigte, wie nachher der Ueberfluss am besten zu verwenden sein würde\footnote{Zwei wohlmeinende, seitdem bereits verstorbene Mitglieder der Kirchen-Deputation brachten in Anregung, der eine die Abschaffung der jährlichen Beiträge, der andere die Erweiterung der Waisenpensionen, bis zur Stiftung lebenslänglicher Pensionen für die unverheiratheten Professorentöchter.}. Allein gerade von jener Zeit an begannen die Verhältnisse sich ungünstiger zu gestalten; zu den bis Ende 1835 vorhandenen zwölf Pensionirten kamen binnen 9 Jahren zwölf neue Witwen hinzu, während nur zwei Pensionen erloschen.

Die vorhin erwähnte augenblickliche Unzulänglichkeit des baaren Kassenbestandes ist übrigens ein Umstand von geringer Bedeutung, selbst wenn dadurch eine kurzfristige verzinsliche Anleihe nöthig geworden wäre, was jedoch, der Jahresrechnung 1844—1845 zufolge, dasmal nicht der Fall gewesen zu sein scheint. Dergleichen Eventualitäten können bei der solidesten Kasse, wie bei dem solidesten in vielfachem Geldverkehr begriffenen Particulier vorkommen, und desto öfter, je mehr dahin gestrebt wird, grössere Geldsummen nicht lange ungenutzt liegen zu lassen.

Auch die 1844 so sehr vergrösserte Anzahl der Witwen war, an sich betrachtet, noch kein Beweis einer nahen Gefahr. Man durfte mit Wahrscheinlichkeit erwarten, dass diese Zahl bald wieder eine Verminderung erleiden würde, wie denn auch wirklich von März bis Juni d. J. drei Witwen mit Tode abgegangen sind. Auch ist nicht unwahrscheinlich, dass in nicht langer Zeit noch einige weitere Abnahme eintreten könne: indessen gewährt eine Rechnung von heute auf morgen nur eine sehr ungenügende Beruhigung, und ein beträchtliches dauerndes Sinken der Witwenzahl hat man allerdings keinen Grund zu erwarten.

Nicht die zeitweilige Grösse der Witwenzahl ist es, was dem Institute Gefahr drohet, sondern etwas ganz anderes, nemlich
%
\SourceLeaf{132}
\begin{quote}\textit{die unklare Fassung desjenigen Theils des Regulativs, wodurch die Progression der Pensionssätze bestimmt werden soll}\end{quote}
in Verbindung mit
\begin{quote}\raggedright\textit{der gegenwärtig so sehr vergrösserten Anzahl der an der Witwenkasse Theil nehmen en Professoren.}\end{quote}
\noindent\hspace*{\parindent}Die grosse Wichtigkeit des letztern Umstandes ist schon in meinem oben erwähnten Votum angedeutet. Die Bedeutsamkeit einer grossen Anzahl von Interessenten ist nach der Beschaffenheit einer Witwenkasse eine sehr verschiedene. Für eine Witwenkasse, welche sich durch die Beiträge der Mitglieder (oder durch die Antrittsgelder, oder durch beides verbunden) ganz selbst erhält, wird eine recht grosse Anzahl der Theilnehmer nur vortheilhaft sein, vorausgesetzt, dass die Kasse auf eine richtige Rechnung basirt ist. Eine doppelt starke Gesellschaft \textit{dieser} Art, hat unter übrigens gleichen Umständen eine doppelt so grosse Anzahl von Witwen zu erwarten, wie eine einfache: sie hat aber auch gerade doppelt so viele Einnahme, und kann daher den einzelnen Witwen gerade eben so viel gewähren, aber mit mehr Sicherheit gegen die wechselnden Fluctuationen, welche bei der grössern Gesellschaft im Verhältniss zum Ganzen geringer sind, als bei der kleinern.

Ganz anders aber verhält es sich mit einer Witwenverpflegungsanstalt, die ein reines Beneficium ist, und deren Mittel einmal eine gegebene Grösse haben (durch bestimmten Kapital- oder Grundbesitz). Auch hier wird jede Erweiterung des Umfanges eine in gleichem Verhältnisse vermehrte Anzahl der Witwen zur Folge haben, deren jede einzelne demnach auch nicht mehr so viel aus den gegebenen Mitteln wird erhalten können, wie vorher bei beschränktem Umfange. Allerdings wird die der vergrösserten Interessentenzahl entsprechende Vergrösserung der Witwenzahl in ihrer \textit{vollen} Stärke erst nach mehrern Decennien eintreten, und dem natürlichen Gange der Dinge gemäss bis dahin sich nach und nach entwickeln. Setzen wir, um die Vorstellung zu fixiren, der Umfang einer solchen Gesellschaft (die ein reines Beneficium ist) habe sich binnen einer gewissen Zeit verdoppelt. Man wird dann bald auf eine vergrösserte Witwenzahl, also, wenn das Vermögen nicht selbst angegriffen werden soll, auf eine Verminderung der jeder einzelnen Witwe zu gewährenden Pension gefasst sein müssen, und diese Herabsetzung wird nach und nach bis auf die Hälfte fortschreiten. Hätte aber eine solche Gesellschaft ein Statut, wonach den Witwen, trotz ihrer steigenden Zahl, fortwährend gleichbleibende Pensionen gezahlt werden \textit{müssen}, so würde sie nothwendig zu Grunde gehen. Zwei Fälle gibt es jedoch, wo dieser Hergang eine Modification erleiden wird oder erleiden kann. \textit{Erstlich} wenn die Mittel der Kasse, vor der Erweiterung des Umfanges der Theilnahme, mehr als hinreichend waren, um die bestehenden Pensionen zu bestreiten, so dass eine fortwährende Vermögensvergrösserung, und etwa auch bis dahin von Zeit zu Zeit eine Erhöhung des Pensionssatzes hatte Statt finden können. Hier wird offenbar der Erfolg des erweiterten Umfanges von dem \textit{Wieviel?} abhängen. Hatte die Kasse vorher einen grossen jährlichen Ueberschuss, und ist die Vergrösserung der Interessentenzahl nicht sehr bedeutend, so kann jene die Gefahr vielleicht überstehen; die Vermögenszunahme wird nur immer langsamer und langsamer werden, und möglicherweise kann, wenn die Folge jener Ursache sich erst ganz entwickelt hat, die Kraft der Kasse noch hinreichend sein, auch der grössern Witwenzahl die volle Pension zu gewähren. Umgekehrt aber, war anfänglich der jährliche Ueberschuss nicht gross, die Vermehrung der Interessentenzahl aber sehr erheblich, so wird der jährliche Ueberschuss bald in ein Deficit übergehen, und der Ruin der Kasse zwar etwas später, als wenn ursprünglich Mittel und Ansprüche im Gleichgewicht waren, aber doch eben so unfehlbar eintreten. \textit{Zweitens} bei einer Kasse von überhaupt geringem Umfange in Beziehung auf die Zahl der Theilnehmer, und wo diese Zahl also auch nach der Vergrösserung noch wie eine kleine zu betrachten ist, wird man keinen so regelmässigen Hergang erwarten dürfen wie bei grössern; die in der Natur der Sache liegenden, aber, bei kleinen Zahlen \textit{verhältnissmässig} viel grössern Schwankungen werden die Regelmässigkeit in der Folge der Erscheinungen
%
\SourceLeaf{133}
schwächen, ja ganz verdunkeln können, ohne darum der Richtigkeit des Satzes den geringsten Eintrag zu thun, dass nach Mittelzahlen aus hinreichend langen Perioden der doppelten Interessentenzahl auch die doppelte Witwenzahl folgen muss. Aber, aus jener Ursache, kann es geschehen, dass bei einer kleinen Gesellschaft die verhältnissmässig vergrösserte Witwenzahl länger ausbleibt, als bei einer grossen; sie kann aber eben so gut auch viel früher eintreten. Es kann, bei einer kleinen Gesellschaft, sich treffen, dass während einer beträchtlichen Zahl von Jahren nach der Vergrösserung der Interessentenzahl die Witwenzahl nur eine ganz unbedeutende Zunahme. zeigt, fast stationär bleibt, ja selbst einmal wieder etwas zurückgeht, was aber im Grunde nichts weniger als wünschenswerth sein würde, falls sich dadurch die Administration in eine trügerische Sicherheit einwiegen liesse, und im Vertrauen auf den augenblicklich noch im Steigen begriffenen Vermögenszustand noch \textit{Erhöhung} der Pension verfügte, zu einer Zeit, wo eine gründliche weiter als auf den nächsten Tag sehende Erwägung vielleicht schon die Nothwendigkeit einer \textit{Beschränkung} erkannt haben würde. Denn das bedarf keines Beweises, dass nothwendig werdende Beschränkungen desto grösser ausfallen müssen, je länger man sie verschoben hatte.

Von dem, was über reine Benefickassen gesagt ist, lässt sich nun leicht die Anwendung auf solche machen, die zwischen jenen und den sich durch die Beiträge ganz selbst erhaltenden stehen. Eine solche gemischte Kasse ist die Professorenwitwenkasse, obwohl sie wegen der Geringfügigkeit der Beiträge jenen viel näher steht als diesen. Auf den Grund jährlicher Beiträge von 10 Thl. würde, wie aus den in der zweiten Abtheilung zu erörternden Rechnungen folgt, den Hinterbliebenen der Interessenten höchstens eine Pension von 44 Thl. oder von 48 Thl. gewährt werden können, je nachdem der Zinsfuss von \(3\tfrac12\) oder von 4 Procent vorausgesetzt wird, und hiebei ist noch nichts wegen möglicher Verluste, und wegen Administrations- und anderer Kosten in Abzug gebracht. Was darüber gewährt wird, also nach dem seit 1835 bestehenden Pensionssatze jährlich 202 bis 206 Thl., ist wie der Ausfluss eines reinen Beneficiums zu betrachten, und es gilt davon, rücksichtlich der Wirkungen der steigenden Interessentenzahl ganz dasselbe, was oben in Betreff solcher Kassen entwickelt ist.

Hiedurch erscheint nun allerdings der Umstand, dass die Anzahl der Theilnehmer an unsrer Witwenkasse jetzt um die Hälfte grösser ist, als sie durchschnittlich vor 20 bis 30 Jahren war, in schwerer Wichtigkeit. Um jedoch diese gehörig würdigen zu können, muss zugleich wohl erwogen werden, dass die in der letzten Zeit so gross gewordene Witwenzahl oder richtiger Pensionenzahl (nach dem \textit{Durchschnitt} der letzten \textit{acht} Jahre \(=20\)) ganz und gar nicht Folge der jetzigen grossen Zahl der Theilnehmer ist, sondern eben so gross sein würde, wenn auch die Zahl der Theilnehmer nicht so sehr vermehrt wäre: es erhellet dies aus dem Umstande, dass die Ehemänner derjenigen Witwen, welche in den letzten acht Jahren den Bestand gebildet haben (resp. Väter der Pension genossen habenden Waisen) fast sämmtlich schon vor dem Steigen der Interessentenzahl, ja meistens schon sehr lange vor diesem Steigen der Gesellschaft angehört haben. Es muss vielmehr die jedesmalige Witwenzahl, in einer Gesellschaft, deren Umfang im Steigen ist, nicht mit der gleichzeitigen Zahl der Theilnehmer, sondern mit derjenigen zusammengestellt werden, welche mehrere Decennien früher Statt gefunden hat. Hiernach liegt nun aber folgende Schlussfolge sehr nahe: Eben so gut, wie aus dem frühern Zustande der Gesellschaft, deren Interessentenzahl vor 20 bis 30 Jahren zwischen 31 und 38 auf und ab schwankte, jetzt eine durchschnittliche Witwenzahl von 20 hervorgegangen ist, wird ganz füglich, wiederum nach einigen Decennien, aus dem jetzigen Umfang der Gesellschaft — von 51 Interessenten — eine Witwenzahl von 30 erwachsen können, und zwar ohne alle Gewähr, dass diese Zahl ein unübersteigliches Maximum sei. Es wird damit nicht gesagt, dass dies gewiss wirklich geschehen \textit{werde}, sondern nur, dass nach den bisherigen Präcedentien es geschehen könne, ohne dass man es gerade wie etwas Ausserordentliches betrachten dürfte; jedenfalls zeigt schon ein solcher roher Ueberschlag, dass die Witwenkasse in den möglichen Wechselfällen ein viel höheres Spiel spielt, als bisher geglaubt sein mag.
%
\par\SourceLeaf{134}
Gerade hiedurch erhält nun aber die Unklarheit\footnote{Wer an dieser Bezeichnung einer seit einem halben Jahrhundert in Kraft gewesenen Anordnung Anstoss nimmt, wolle sein Urtheil suspendiren, bis er die erste Abtheilung ganz gelesen hat.} des Regulativs bei derjenigen Stipulation, wodurch die Grösse und das Fortschreiten des Pensionssatzes normirt werden soll, einen sehr bedenklichen Charakter. Die eignen Worte des Rescripts des Universitätscuratoriums vom 20. November 1794, durch welche diese Normirung sanctionirt ist, sind folgende:
\begin{quote}
— — — — Zweitens genehmigen wir, dass so oft sich der Fundus um 5000 Thl. vermehrt haben wird, und die andern Revenüen des Witwenfonds keine Verminderung gelitten haben, auch die Anzahl der Pensionen nicht über 15 gestiegen ist, eine jede Pension mit 10 Thl. erhöhet werden solle.
\end{quote}
\noindent\hspace*{\parindent}Mangelhaft ist diese Bestimmung darin, dass sich nicht auf eine ganz unzweideutige Art erkennen lässt, \textit{was} denn eigentlich an einer Pensionserhöhung von den vorangehenden Bedingungen abhängig sein soll, ob das Bestehen, oder ob bloss der Anfang; mit andern Worten (indem ich bloss die letzte Bedingung in Betracht ziehe)
\begin{quote}
ob eine Erhöhung, die dem Statut gemäss zu einer Zeit eingetreten ist, wo die Zahl der Witwen höchstens 15 betragen hatte, wieder aufhören oder wenigstens zweckmässig modificirt werden soll, sobald später die Anzahl der Pensionen jene Normalzahl überschreitet,
\end{quote}
oder aber
\begin{quote}
ob eine einmal eingetretene Erhöhung unabhängig von der späterhin erfolgenden Ueberschreitung der Normalzahl dennoch unabänderlich fortdauern solle.
\end{quote}
\noindent\hspace*{\parindent}Dass die obige Formulirung der Vorschrift, wenn man ohne alle Rücksicht auf die bei der Erwägung des Inhalts sich ergebenden Folgerungen, bloss den Wortlaut in Betracht zieht, natürlicher auf die zweite Auslegung hinführt als auf die erste, will ich um so weniger bestreiten, da bei meiner gegenwärtigen hauptsächlich auf den innern Gehalt der Anordnung selbst gerichteten Untersuchung der sprachliche Standpunkt nur ein ganz untergeordneter ist. Ich kann jedoch nicht umhin, zur Vergleichung auch die Einkleidung hieher zu setzen, in welcher \textsc{Brandes}, in seinem bekannten Werke über die Universität Göttingen, die Verfügung anführt; da \textsc{Brandes} 1794 als Referent im Ministerium für die Universitätssachen fungirte, so ist seine Auffassung jedenfalls zur Sache gehörig, wenn sie auch vom juristischen (meiner Untersuchung gleichfalls fremden) Standpunkt aus, der einmal im officiellen Rescript gebrauchten Wortfassung nicht derogiren kann. Es heisst a. a. O. S. 254:
\begin{quote}
Ferner wurde zu der Zeit beliebt, dass jedesmal, wenn der Capital-Fonds der Kasse mit 5000 Thl. angewachsen sei, eine jede Pension mit 10 Thl. vermehrt werden solle, \textit{so lange} die Zahl der Pensionirten nicht über 15 hinausgeht, was noch nie der Fall war.
\end{quote}
\noindent\hspace*{\parindent}Hiernach scheint \textsc{Brandes} den Vorbehalt wegen der 15 Pensionen eher in dem Sinn der \textit{ersten} Interpretation verstanden, aber, wegen des zuletzt von ihm angeführten Umstands für praktisch ganz unerheblich gehalten zu haben, wodurch sich denn vielleicht auch erklären lässt, dass in der Wortfassung des Rescripts nicht für die vollkommenste Schärfe Sorge getragen ist.

\textsc{Brandes} würde jedoch wahrscheinlich ganz anders geurtheilt haben, wenn er vorher das Factische genau geprüft hätte. \textsc{Brandes} kann bei der Angabe ‘was noch nie der Fall war’ nicht den siebenjährigen Zeitraum von Einführung der Bestimmung bis zur Abfassung seines Buchs verstanden haben, da der Erfahrung aus einem so kurzen Zeitraume gar kein Gewicht beigelegt werden könnte, sondern muss die ganze seit Stiftung der Kasse verflossene Zeit gemeint haben. Dann ist aber seine Behauptung factisch unrichtig. Die Zahl der aus der Kasse bezahlten Pensionen war wirklich schon einmal über 15 gestiegen, nemlich während der ersten sechs Monate des Jahrs 1778, wo 16 Pensionen bestanden; ja derselbe Fall würde
%
\SourceLeaf{135}
auch bereits zwei Jahre früher eingetreten sein, wenn die erst 1794 eingeführte Verlängerung der Dauer der Waisenpensionen bis zu dem Alter von 20 Jahren schon damals gegolten hätte. Dieser Umstand erscheint aber in so schwerer Bedeutung, wenn man (gemäss der schon oben gemachten Bemerkung) erwägt, dass 20—30 Jahre rückwärts von jener Epoche, nemlich von 1747—1757, der Durchschnittswerth der Interessentenzahl nur 21—22 betrug, 1794—1802 hingegen 35—36.

Ueber 15 ist nun, nachher, die Zahl der Pensionen nicht eher wieder gestiegen, als Ostern 1837, und hat sich seitdem immer darüber gehalten. Die Kasse hat den vollen, alle. seit 1794 eingetretenen successiven Erhöhungen mit einschliessenden Pensionsbetrag fortgezahlt, und so wenigstens \textit{implicite} — denn ob darüber vorher Verhandlungen der Kirchendeputation Statt gefunden haben, ist mir nicht bekannt — die zweite Interpretation des zweifelhaften Punkts angenommen.

Wollen wir nun aber, mit Beiseitesetzung sprachlicher und formell juristischer Rücksichten, zwischen den beiden Interpretationen nur nach innern Gründen entscheiden, so drängt sich zuvörderst sogleich die Frage auf: Wenn es wirklich unbedenklich ist, eine erhöhte Pension auch für 16 Percipienten ungeschmälert \textit{fortbestehen} zu lassen, warum soll es denn verboten sein, sie auch bei 16 Percipienten \textit{anfangen} zu lassen? Die Gefahr, wenn eine da ist, ist ja doch in dem einen Fall gerade eben so gross wie in dem andern. Dies Argument wird noch schlagender, wenn man zu grössern Zahlen fortschreitet. Denn eine erhöhete Pension bei 17 (und wie viel mehr bei 18, 19 u. s. f.) Percipienten fortbestehen zu lassen, ist doch ganz offenbar der Kasse gefährlicher, als die Erhöhung bei 16 anfangen zu lassen, und jenes ist, wenn man die zweite Interpretation annimmt, erlaubt, dieses verboten.

Zu welchen Folgerungen eine streng consequente Durchführung der zweiten Interpretation führt, ist leicht zu übersehen.

In dem gedruckten Regulativ von 1838 wird die in Rede stehende Anordnung im §. 10 mit den Worten eingeleitet: Die Witwenpension \textit{wird} theils nach dem Bestande des Fonds der Kasse, theils nach der Zahl der Witwen \textit{bestimmt}. Zufolge der der ersten Publication des Regulativs (1833) vorgesetzten Einleitung soll dasselbe die Verpflichtungen und die Rechte der Theilnehmer feststellen, und der Beitritt eines neuen Mitgliedes geschieht durch Unterschreiben eines ihm zur Kenntnissnahme von den Pflichten und Rechten vorgelegten Exemplars. Man muss also annehmen, dass das Regulativ dieselben \textit{vollständig} enthält, und dass die Kasse, gegenüber den Mitgliedern oder deren Hinterbliebenen, keine Rechte geltend machen kann, die nicht in diesem Regulativ enthalten sind.

Nun findet sich aber in demselben auch nicht ein einziges Wort als Vorbehalt, den Pensionssatz eventuell wieder zurückgehen lassen zu dürfen, es sei denn, dass man die erste Interpretation von jener Normirung des Pensionssatzes nach der Witwenzahl, annimmt. Im entgegengesetzten Fall muss man, bei strenger Consequenz, einräumen, dass die Kasse verpflichtet sei, sämmtliche, während Stattfindens von Pensionszahlen unter 16, eingetretenen Pensionserhöhungen ungeschmälert fortzuzahlen, die Zahl der Witwen (und Waisen) möge in späterer Zeit (z. B. in Folge der überhaupt erweiterten Theilnehmerzahl) \textit{so hoch anwachsen, wie sie wolle.}

Dies ist aber geradezu ungereimt, insofern man nicht annimmt, dass das Gouvernement die Gewähr zu leisten habe, was zu beurtheilen ausser meiner Competenz liegt.

Bei jedem bestimmten Zinsfusse kann der Kapitalanwachs von 5000 Thl. die Pensionserhöhung um 10 Thl. nur für eine bestimmte Anzahl von Pensionirten decken; bei dem Zinsfuss von 3 p. C\footnote{Bei Einbringung des Vorschlages zu der in Rede stehenden Regulirung, im Julius 1794, wurde mit unzweideutigen Worten, nur auf diese Verzinsung und nicht auf 4 p. C. Rechnung gemacht. Hienach ist also die Stelle in dem Aufsatz des Herrn Universitätsraths O. vom 15. December 1844, S. 5:
\begin{quote}\raggedright
‘Bei der im J. 1794 getroffenen Bestimmung .\,.\,.\,.\,. ist wahrscheinlich eine Berechnung dahin zum\par
‘Grunde gelegt, dass die Zinsen des auf 5000 Thl. erhöhten Fonds zu 4 proc. 200 Thl. betra-\par
‘gen, dass davon \(\tfrac14\) wieder zum Capital zu schlagen, \(\tfrac34\) aber unter die Witwen zu vertheilen\par
‘seien, was dann bei 15 Witwen für jede 10 Thl. betragen würde’
\end{quote}
zu berichtigen. Von einer solchen Berechnung, von 4 proc. Zinsen und von der Zurücklegung eines Viertels derselben kommt in den bald näher zu betrachtenden Verhandlungen von 1794 \textit{gar nichts} vor.} für höchstens
%
\SourceLeaf{136}
15, bei dem Zinsfuss von \(3\tfrac12\) proc. für höchstens 17, bei dem Zinsfuss von 4 proc. für höchstens 20 Pensionirte, und der Zinsertrag jener Kapitalvermehrung wird, wenn diese Zahlen erreicht sind, dadurch gänzlich absorbirt. Steigt also die Anzahl der zu pensionirenden resp. über diese Grenzzahlen, so wird zur Bestreitung aller übrigen Pensionen nichts vorhanden sein, als 1) der Ueberschuss, den die jährlichen Einnahmen der Kasse, vor den Erhöhungen von Kapitalien und Pensionssätzen gewährt hatten, oder vielmehr gewährt haben würden, wenn die resp. Normalzahl der Pensionen (15; 17; 20) damals Statt gefunden hätte\footnote{In der Wirklichkeit hatten die Einnahmen damals (1794) schon für 18 Pensionirungen nicht ganz ausgereicht, obgleich zu jener Zeit noch ein jährlicher Zuschuss von 150 Thl. aus der Kirchenkasse geleistet wurde, der später aufgehört hat. Der obige Ueberschlag erleidet aber eine Modification, weil, vorzüglich in Folge von Irregularitäten während der westphälischen Regierung, die Progressionsnorm nicht genau befolgt ist. Hätte man sich ganz strenge daran gehalten, so würden die Pensionssätze seit 1815 immer schon bei geringerer Kapitalhöhe, als geschehen ist, haben erhöhet werden müssen, — und das jetzige Kapitalvermögen würde um vielleicht 5000 Thl. ärmer sein.}. 2) Die etwaige seit jener Zeit bewirkte Steigerung der Apothekenpacht. 3) Der vergrösserte Ertrag der Beiträge der Mitglieder, wegen ihrer gewachsenen Anzahl. Diese precären und schwachen Hülfsquellen würden aber bei weiterm Ueberschreiten jener Normalzahlen bald erschöpft sein, und desto schneller, je höher der Pensionssatz selbst schon angewachsen ist. Diese letztere Bemerkung ist insofern von grosser Wichtigkeit, weil daraus auf das klarste hervorgeht, dass die aus consequenter Befolgung der zweiten Interpretation entspringende Gefahr desto grösser wird, je mehr Pensionserhöhungen bis zum Ueberschreiten der Normalzahl schon Statt gefunden haben.

Wenn übrigens oben bemerkt ist, dass in dem gedruckten Regulativ gar kein Vorbehalt zu finden ist, wodurch einem früh oder spät aus dieser Quelle entspringenden Verbluten der Kasse Einhalt gethan werden könnte, so darf ich nicht verschweigen, dass in die Quittungsformulare, auf welche die Witwen ihre Pensionen erheben, die Bevorwortung aufgenommen ist, dass die Pension auf .\,.\,.\,.\,. Rthl. für jetzt, und \textit{so lange der Kasse Umstände solches gestatten werden}, festgesetzt sei. Wahrscheinlich werden wenige Mitglieder der Witwenkasse diese Clausel kennen: mir selbst wenigstens ist sie, obgleich ich 38 Jahre Theilnehmer gewesen bin, erst ganz vor kurzem bekannt geworden. Sie ist jedoch nicht bestimmt, wie ich anfangs vermuthete, möglichen aus der Progressionsnormirung zu besorgenden Gefahren vorzubeugen; denn sie steht, und zwar genau mit denselben Worten, auch schon in den gedruckten Quittungsformularen vor 1794. Solche in ganz allgemeinen Ausdrücken abgefasste Vorbehalte mögen in einigen Beziehungen ihr Gutes haben: im gewöhnlichen Laufe der Dinge aber bleiben sie, wenn nicht ausserordentliche Veranlassungen eintreten, so lange ohne Anwendung, bis die höchste Noth zwingt. Es ist kein Entscheidungsmerkmal, kein Maassstab angegeben, woran man erkennen kann, ob der Kasse Umstände Zahlung gestatten oder nicht gestatten. Wartet man so lange, bis man schon wiederholt genöthigt ist, zur Bezahlung der Pensionen die Kapitale mit zu verwenden, so hat man sehr wahrscheinlich schon viel zu lange gewartet, und es wird sich dann bewähren, was [S. 128, Z. 12] bemerkt ist. Jedenfalls ist, rücksichtlich der Behauptung des Rufs der Solidität der Kasse, ein grosser Unterschied zwischen einem Zurückgehen des Pensionssatzes in Folge einer ganz bestimmten feststehenden Regel (wie bei der ersten Interpretation); und einer Reduction der Pensionen, wozu die Kasse sich endlich gezwungen sieht, weil sie eben ihre nach dem
%
\SourceLeaf{137}
Statut (in der zweiten Interpretation) eigentlich \textit{unbedingt} übernommenen Verpflichtungen nicht mehr erfüllen kann.

Die vorstehenden Entwickelungen sollten die vitale Wichtigkeit der Progressionsnormirung bei einer Gesellschaft, deren Theilnehmerzahl sich bedeutend vergrössert, und damit die Wahrheit der S. [127] von mir aufgestellten Behauptung darthun. Um aber diesen Gegenstand von allen Seiten zu beleuchten, wird es nothwendig sein, dem Hergange der Entstehung jenes Statutsartikels Schritt vor Schritt zu folgen. Ich habe zu dem Zweck die betreffenden Acten sorgfältig gelesen, und wiederholt gelesen, und gebe daraus, soweit sie jenen Statutsartikel betreffen, einen Auszug. Ich werde dabei hin und wieder auch einige an sich untergeordnete Nebenumstände hervorzuheben haben, wenn sie etwas beitragen können, den Hergang bei diesen Verhandlungen begreiflicher zu machen. Im voraus will ich bemerken, dass 1794 der jährliche Beitrag 5 Thl. Gold betrug, die Witwenpension 110 Thl. Kassenmünze, und dass die vater- und mutterlosen Waisen die Pension bis zum vollendeten \(12^{\text{ten}}\) Jahre zu geniessen hatten.

In einem vom 30. Junius 1794 datirten an die Universität gerichteten Ministerial-Rescript, wurde unter Bezugnahme auf ein schon vor einiger Zeit von dem Könige der Witwenkasse gemachtes Geschenk von 1000 Thl.\footnote{Kassenmünze. Es war nach Ausweis der Rechnung für 1793 unter dem 18. April 1793 eingezahlt.}, die Anzeige von der Bewilligung eines zweiten Geschenks von 500 Thl. Gold gemacht, mit dem Beifügen, dass, wie bei diesen Geschenken die Absicht dahin gehe, zu einer baldigen Erhöhung der Pensionen hinzuwirken, gewärtigt werde, dass die Theilnehmer auch ihrerseits zur Erreichung dieses Zwecks beizutragen, und zu einer Erhöhung der jährlichen Beiträge von 5 Thl. Gold auf 10 Thl. Kassenmünze bereit sein würden. Nach den Berechnungen in einem anliegenden P. M. sei es nicht zweifelhaft, dass es füglich thunlich sei, schon jetzt eine Erhöhung der Pensionen in dem Maasse eintreten zu lassen, dass die sechs ältesten, anstatt der bisherigen 110 Thl., künftig 150 Thl. und alle übrigen jede 130 Thl. erhielten. Am Schlusse erbot man sich, falls die Kapitalien der Witwenkasse nicht alle vollkommen sicher placirt seien, die sichere Unterbringung zu 3 Procent bei öffentlichen oder städtischen Kassen zu veranlassen. Ein ähnliches Anerbieten war schon einmal, bei den Monitis zu der Jahresrechnung für 1792 gemacht worden.

Die beigefügte Anlage, deren Verfasser nicht genannt ist, im Detail durchzugehen, ist für meinen Zweck nicht nöthig. Aber ein paar Nebenumstände will ich herausheben.

I. Die Kapitalien der Witwenkssse, heisst es, seien zu ungleichem Zinsfuss ausgeliehen, einige\footnote{zu damaliger Zeit beinahe der dritte Theil des Kapitalvermögens.} zu 3 proc., andere höher. Weil aber der Zinsfuss leicht von allen Kapitalien auf 3 proc. heruntergehen könnte, und man bei zu machenden Ueberschlägen auf möglichst sichere Summen rechnen müsse, so wolle man bei den Rechnungen auch nicht mehr als 3 proc. voraussetzen.

Hieraus und aus dem eben angeführten Schlusse des Rescripts erklärt es sich, warum auch in den Verhandlungen bei der Universität für allen künftigen Kapitalzuwachs (ohne weitere Bemerkung) nur auf 3 proc. gerechnet ist; bloss für die schon vorhandenen und schon belegten Kapitale sind die Zinsen zu \(3\tfrac12\) proc. ausgeworfen. Vergl. hiemit die Anmerkung zu S. [131.]

II. Um einen Ueberschlag zu machen, auf welche Zahl von Witwen die Rechnung gestellt werden müsse, fährt der Verf. fort:

‘Will man nun nach den gemachten Erfahrungen annehmen, dass 3 stehende Ehen eine Witwe zu er-\par
\noindent ‘nähren haben, so würden die 26 verehelichten Professoren (unter der Gesammtzahl von 36) etwan 9 Witwen\par
\noindent ‘zu erhalten haben. Da es aber mehrere Gewissheit gewährt, wenn man den äussersten Fall zur Basis nimmt,\par
\noindent ‘so setze man lieber, dass gegen \(2\tfrac12\) Ehen \textit{eine} Witwe in Anschlag zu bringen, so dass also die bestehenden\par
\noindent ‘26 Professor-Ehen zu erhalten haben würden — 10 Witwen.’
%
\par\SourceLeaf{138}
Bei den Universitätsseitig gemachten Ueberschlägen hat man jene 3 oder \(2\tfrac12\) Ehen gegen Eine Witwe für zu viel gehalten, und das Verhältniss von 2 Ehen gegen Eine Witwe zum Grunde gelegt.

Ich habe die Stelle des P. M. hier bloss deswegen angeführt, weil dadurch erklärlich wird, dass man sich bei dem Verhältniss von Zwei Ehen gegen Eine Witwe so leicht beruhigt hat, obgleich, sehr wahrscheinlich, auch dieses den Verhältnissen der Professoren-Witwenkasse noch nicht angemessen ist, sondern noch weniger Ehen gegen Eine Witwe gerechnet werden sollten. Ueber die Sache selbst wird das Nähere weiter unten vorkommen; aber der Geschäftsverlauf erinnert (wenn es erlaubt ist, ein Gleichniss aus einer niedern Sphäre hieher zu ziehen) unwillkürlich an Käufer, die bei unvollkommener eigner Waarenkenntniss einen guten Handel gemacht zu haben glauben, wenn sie weit unter dem zuerst geforderten Preise eingekauft haben, obgleich sie, bei Lichte besehen, noch immer zu theuer bezahlten. Ich brauche nicht zu erinnern, dass ich diess Gleichniss nicht über die Gebühr ausgedehnt wissen will, denn der unbekannte Proponent hat die Verhältnisse \(3:1\) und \(2\tfrac12:1\) ohne Zweifel in gutem Glauben an ihre Zulässigkeit vorgebracht.

Indem der damalige Prorector F., unter dem 6. Julius, das Rescript bei dem Senate in Umlauf setzt, fügt er den beiden darin enthaltenen Deliberationsgegenständen (Erhöhung der Beiträge und Erhöhung der Pensionen) noch einen dritten bei, durch den Vorschlag, die Dauer der Waisenpensionen bis zum vollendeten \(20^{\text{sten}}\) Lebensjahre zu erweitern. Er überlässt den Senatsmitgliedern, sich über diese Gegenstände gleich schriftlich, oder in der auf den 12. Julius angesetzten Senatsversammlung zu äussern.

Diese Missive ist von 17 Senatsmitgliedern unterzeichnet; von den dabei gefallenen Aeusserungen sind hier nur ein paar zu erwähnen.

Der damalige Curator der Witwenkasse, P., stellt vor allem den Grundsatz auf: die Kasse sei den gegenwärtigen Witwen eben so viel schuldig als den künftigen, sie sei aber auch den künftigen Witwen genau so viel schuldig wie den gegenwärtigen. Diese (an sich in der That sehr vage) Phrase erläutert er dahin, dass jede künftige Witwe, welche weniger erhalte, als eine andere früher erhalten habe, (seiner Meinung nach) wahrhaft lädirt werde, und das erste Princip müsse demnach sein, die Pensionshöhe so zu bestimmen, dass, nach höchster Wahrscheinlichkeit, sie niemals wieder vermindert zu werden brauche. In dieser Beziehung hält aber P. den Calcül in der Beilage des Rescripts nicht für sicher genug; man dürfe nicht \(2\tfrac12\) Ehen auf 1 Witwe, sondern nur 2 rechnen, und müsse also das Maximum der Witwen nicht auf 10—12 sondern auf 14—15 setzen, mithin auch geringere Pensionshöhen annehmen.

\textsc{Kaestner} hält die Frage für zu verwickelt und schwierig, als dass sich ohne eine \textit{umständliche} und \textit{genaue} Untersuchung etwas festsetzen lasse; auch er sei der Meinung, dass mehr nicht als \textit{höchstens} 2 Ehen auf 1 Witwe, gerechnet werden dürfen. Da er längst aus der Witwenkasse ausgeschieden sei (er war Theilnehmer gewesen von 1755—1773), so habe er in der Sache keine Stimme (als Senior der philosophischen Facultät war er doch Mitglied der Kirchendeputation), rathe aber, keinen Beschluss zu fassen, ohne vorher einen Sachverständigen, etwa den p. \textsc{Kritter} zu befragen.

G. wünscht auch, dass durch genaue Rechnungen die Kräfte der Kasse ermittelt werden möchten, und weiset auf die \textit{schrecklichen} Folgen übereilter Beschliessung zu grosser Pensionen, an den Beispielen der Hannoverschen, Bremischen u. a. Witwengesellschaften hin.

Die übrigen Vota stimmen theils den vorigen bei, theils entwickeln sie Bedenklichkeiten, wegen Erhöhung der Beiträge oder Verlängerung der Waisenpensionen, was hier nicht extrahirt zu werden braucht.

In der Senatssitzung vom 12. Julius, in welcher, den Prorector mitgezählt, 12 Professoren anwesend waren, erklärten sich \textit{für} die Erhöhung der Beiträge 9 unbedingt, 2 mit dem Zusatz, dass sie die Erhöhung für zu gross hielten; einer (der bei der schriftlichen Votirung sich nachdrücklich dagegen erklärt hatte) wollte den mehrsten Stimmen beitreten. — Der F.’sche Vorschlag, wegen Verlängerung der Waisenpensionen wurde bis zu genauerer Erwägung der Umstände der Kasse noch beanstandet. — Wegen
%
\SourceLeaf{139}
Erhöhung der Witwenpensionen wurde beschlossen, ein Gutachten von \textsc{Kritter} einzuholen\footnote{Es scheint nicht, dass etwas darüber festgesetzt wäre, \textit{in welchem Maasse} \textsc{Kritter}’s Rath in Anspruch genommen werden solle. \textsc{Kaestner} war in der Versammlung nicht gegenwärtig.}. Doch erklärte man sich schon \textit{gegen} die im Rescripte beantragte grössere Pension für die sechs ältesten Witwen, als welche schon durch das V.’sche Legat bevorzugt seien.

Die Consultation des p. \textsc{Kritter}, welche durch ein im Concept bei den Acten befindliches Schreiben P.’s geschah, war in der That nur eine sehr beschränkte. Nach einer bloss in ganz allgemeinen Umrissen gehaltenen Uebersicht der Haupteinrichtungen der Witwenkasse werden \textsc{Kritter} nur zwei Fragen vorgelegt: I) Nach welchem Grundsatz und Verhältniss in einer derartigen Gesellschaft das Maximum der Witwen bestimmt werden müsse und II) um wieviel dies Maximum der zu verabreichenden Witwenpensionen noch vergrössert werden müsse, wenn im Falle des Nichtvorhandenseins einer Witwe, oder nach dem frühern Ableben derselben die Pensionsberechtigung auf etwa vorhandene Waisen übergehe, und fortdaure, bis das jüngste Kind das Alter von 20 Jahren erreicht habe. Die dermalige Anzahl aller Interessenten der Kasse, und der darunter befindlichen Verehelichten, wird gerade eben so wie in der oben angeführten Anlage des Rescripts, zu 36 und 26 angegeben, und zugleich bemerkt, dass diese Zahlen und ihr Verhältniss veränderlich und schwerlich einer Wahrscheinlichkeitsregel zu unterwerfen seien; zum Schluss folgt das Anerbieten, dass wenn der Befragte noch einige weitere Data aus den bisherigen Erfahrungen über das Verhältniss der Participanten und der Witwen nöthig haben sollte, solche sogleich mitgetheilt werden würden.

\textsc{Kritter}’s Antwort, oder sein ‘Gutachten’, vom 19. Julius, lege ich in einer vollständigen Abschrift bei\footnote{Gutachten über einige mir vorgelegte Fragen, die Göttingische Universitäts-Witwenkasse betreffend.

Ad I. Das Collegium der Herrn Professoren in Göttingen hat schon seit der Errichtung der Universität über 50 Jahre lang existirt, so dass man schon vor 10 Jahren die höchste Zahl der Witwen haben konnte, welche nach den Gesetzen der Sterblichkeit auf etwa 22 oder 24 verehelichte Professoren vorhanden sein mussten, nemlich 12 Witwen. Dieses hat sich auch laut der mir mitgetheilten Liste von dem Anwachs der jährlich vermehrten Zahl der Witwen gezeigt und würde sich noch besser gezeigt haben, wenn das Collegium der Herrn Professoren aus 100 Personen hätte bestehen können. Da aber nach der Natur der Sache diese Anzahl nur um den \(4^{\text{ten}}\) Theil von 100 stark gewesen, so war es auch natürlich, dass die Zahl der Witwen vom Jahre 1775 bis 1780 mehr als 12 und vom Jahre 1781 bis 1792 weniger als 12 betragen, weil bei kleinen Zahlen die Ordnung der Sterblichkeit nicht so wie bei grossen Zahlen eintreten kann. Indessen muss man dennoch annehmen, dass die höchste Zahl der Witwen in einem Durchschnitt von etwa 10 Jahren beständig etwa halb so gross sein werde, als die Zahl der verehelichten Herrn Professoren.

Ad II. Da es nunmehr gewünscht wird, dass die hinterlassenen Waisen-Familien einer gestorbenen Witwe oder auch eines gestorbenen Witwers bis zum vollendeten \(20^{\text{sten}}\) Jahre eine gleiche Pension wie eine Witwe bekommen möchten, so kann ich nur aus der Erfahrung bei der Bremischen Witwenkasse etwas davon bestimmen. Die Bremische Gesellschaft hatte etwa den \(6^{\text{ten}}\) Theil der Witwenpensionen mehr zu erwarten, da sie die Waisen-Familien gleich einer Witwe zu pensioniren und bis zum vollendeten \(18^{\text{ten}}\) Jahre des jüngsten Kindes damit fortzufahren beschloss. Da aber die Waisen-Familien der Herrn Professoren bis zum vollendeten \(20^{\text{sten}}\) Jahre des jüngsten Kindes dieses geniessen sollen, so müssen doch wohl gegen 12 Witwenpensionen über 2 Waisenpensionen gerechnet werden.

Ich halte es also für rathsam, dass man zu 12 als dem Maximo der Witwenzahl noch wenigstens 2 addire, so dass der Divisor, worin die jährlichen Einkünfte von den Fonds der Casse und sonst dividirt werden, auf 14 gesetzt werde. Da nun jetzt nur 10 Witwen vorhanden sind, so darf man die sämtlichen jährlichen Revenüen der Casse nicht unter diese 10 vertheilen, weil sonst die in der Folge hinzukommenden Witwen würden verkürzt werden, sondern man muss in 14 dividiren, so wird innerhalb 10 Jahren der Fonds auf etwa 25 Witwenportionen verstärkt sein, wovon die Zinsen noch auf eine Pension mehr als vorhin zureichen werden, so dass man alsdann, wenn das wahre Maximum der Witwen- und Waisenpensionen eintreten wird, 15 Pensionen wird bezahlen können; und sollte auch etwas übrig bleiben, so könnte vorzüglich armen Witwen etwas zugelegt werden.

Auf mögliche Unglücksfälle bei den belegten Capitalien, Verlust an Zinsen und andern Ausgaben musste doch auch wohl etwas gerechnet werden.

Göttingen den 19. Juli 1794.\hfill J. A. \textsc{Kritter}.}.
%
\par\SourceLeaf{140}
Da dieses Gutachten und die ihm gegebene Auslegung die eigentliche Grundlage von derjenigen Einrichtung bilden, die den Hauptgegenstand der 1. Abtheilung meiner Denkschrift ausmacht, nemlich von der Progressionsnormirung, so werde ich solches, weiter unten, einer ausführlichen und genauen Prüfung unterwerfen, und beschränke mich daher hier, einstweilen, auf folgende Bemerkungen.

Aus den Acten ist nicht zu ersehen, weshalb \textsc{Kritter} im Anfange seines Gutachtens von 22—24 verehelichten Professoren spricht, da P. in seinem Schreiben ausdrücklich 26, und nur diese Zahl, genannt hatte. Ich vermuthe aber, dass \textsc{Kritter} jene Zahlen 22—24 wie die für eine \textit{frühere} Zeit gültigen angenommen hat. Meines Wissens sind aber keine vollständige Register über die personlichen Verhältnisse der Witwenkassen-Mitglieder in der Art geführt, dass für jeden beliebigen Zeitpunkt die Anzahl der \textit{Verehelichten} daraus entnommen werden könnte. Entweder also hat \textsc{Kritter} jene Zahlen nur aus der Zahl aller Participanten in früherer Zeit nach einer ungefähren Schätzung \textit{geschlossen}, oder sie beruhen auf besondern Mittheilungen, welche dann, der Natur der Sache nach, sich nur auf Zeitpunkte beziehen können, die nicht viele Jahre rückwärts lagen, und im Gedächtnisse noch fortlebten.

\textsc{Kritter}’s Antwort auf die erste Frage besteht dann kurz darin, dass man für die \textit{Zeit}, wo das Maximum eingetreten sei, Eine Witwe gegen etwa zwei stehende Ehen rechnen könne, also für jene 22—24 Ehen 12 Witwen, was sich wie er angibt nach dem Durchschnitt der letzten 17 Jahre in so fern bestätigt habe, als bald mehr bald weniger als 12 Witwen vorhanden gewesen seien. Dass dann die der dermaligen Zahl von 26 Ehen entsprechende Witwenzahl um Eine grösser sein würde, ist nicht ausdrücklich gesagt, aber implicite darin enthalten. Auf die zweite Frage gibt er an, dass nach den Erfahrungen der Bremischen Witwenkasse, wo die Waisenpensionirung nur bis zum \(18^{\text{ten}}\) Jahre daure, man auf eine Vergrösserung der Pensionenzahl um den sechsten Theil rechne; bei der hiesigen also, wo die Dauer 2 Jahre länger sein solle, doch wohl etwas mehr annehmen müsse. — Bei den 24 Ehen kommen wir demnach auf etwas mehr als 14, bei den 26 Ehen, nachdem ihre Wirkung ganz eingetreten, auf 15 nach \textsc{Kritter}’s Worten, oder auf etwas mehr als \(15\tfrac12\), d. i. auf nahe 16 nach den von ihm ausgesprochenen Grundsätzen.

Ob, \textit{ganz abgesehen von der nähern Prüfung des Inhalts des Gutachtens}, eine derartige Behandlung des Gegenstandes eine \textit{umständliche} und \textit{genaue} Untersuchung, wie \textsc{Kaestner} für nothwendig gehalten hatte, genannt werden könne, lasse ich hier auf sich beruhen. P. entwarf nun aber, auf den Grund dieses Gutachtens, ein P. M., worin er zeigt, dass wenn die von dem Curatorium vorgeschlagene Erhöhung der Pensionen, ohne weitere besondere Vergrösserung für die sechs ältesten Witwen, für alle gleichmässig auf 130 Rth. festgesetzt werde, dies ohne alle Gefahr für die Kasse auch dann geschehen könne, wenn die jährlichen Beiträge nicht erhöhet würden; dass aber, im Fall die Erhöhung der Beiträge auf die vom Curatorium angegebene Art, angenommen werde, auch die Verlängerung der Waisenpensionen um so sicherer eingeführt werden könne, weil nach den obwaltenden Umständen ein baldiges Wirksamwerden dieser Abänderung nicht zu erwarten sei. P. schliesst endlich seinen Vortrag, dem ich, \textit{bis hieher}, meinen vollen Beifall zu geben keinen Anstand nehme, mit folgendem kurzen Zusatz, den ich, da hier \textit{zum erstenmale} der Gegenstand meiner eignen Untersuchung, nemlich die Progressionsnormirung, auf den Schauplatz tritt, vollständig und treu mit P.’s eignen Worten hier abschreibe:

\begin{quote}
‘Bei der allgemeinen Erhöhung der Pensionen auf 130 Rth. scheint mir nicht die mindeste Gefahr zu sein:
\end{quote}
%
\SourceLeaf{141}
\begin{quote}
Vielmehr scheint mir noch
\begin{list}{}{\setlength{\leftmargin}{1.8em}\setlength{\labelwidth}{1.4em}\setlength{\labelsep}{.4em}}
\item[3)] möglich und dienlich, dass es jetzt zur beständigen Norm gemacht werden dürfe, die Witwenpensionen jedesmal um 10 Thl. zu erhöhen, so oft sich der Fundus um 5000 Thl. vermehrt hat und die Zahl der Witwen noch nicht über das maximum von 15 gestiegen ist. Es ist klar, dass man dies thun kann, denn eine Erhöhung von 10 Thl. für 15 Witwen beträgt 150 Thl. und 5000 Thl. zu 3 proc. geben eben so viel Interesse. Dass aber der nächste Erhöhungs-Termin bald eintreten kann, wenn auch unsere Kasse keine ausserordentliche Zuflüsse erhält, dies lässt sich wenigstens sehr wahrscheinlich berechnen. Da wir gegenwärtig nur 10 Witwen zu pensioniren haben, so müssen, wenn der neue Zuschuss zu den Beiträgen bewilligt wird, alle Jahr über 1000 Thl. der Kasse bleiben, folglich 5000 Thl. schon in 5 Jahren zum fundus hinzugekommen sein, wenn sich die Zahl der Witwen indessen nicht vermehrt; setzt man aber auch den höchst unwahrscheinlichen Fall, dass die Zahl jedes Jahr um Eine Witwe vermehrt würde, bis sie das maximum von 15 erreicht hätte, so würde es doch kaum 10 Jahre anstehen können.
\end{list}
Gut möchte es wenigstens sein, wenn in dem Bericht an Kön. Regierung dieser Umstand erwähnt würde.’
\end{quote}

\noindent\hspace*{\parindent}Da über den wesentlichen Inhalt dieses Artikels weiter unten bei der Prüfung des \textsc{Kritter}’schen Gutachtens und der daran geknüpften Folgerungen, und an andern Stellen das Nöthige vorkommen wird, so sollen hier nur ein paar Nebenumstände berührt werden.

I. Auffallend ist, aus der Feder des Curators der Witwenkasse, die \textit{unrichtige} Angabe der Witwen-, oder vielmehr Pensionenzahl. Es waren damals nicht 10 Witwen, und auch nicht 10 Pensionen, sondern 8 Witwen, und, unter Hinzuzählung der Kinder des am 8. Junius 1794 verstorbenen Professors B., zusammen 9 Pensionen. Auch lässt sich diese Unrichtigkeit nicht etwa dadurch erklären, dass der Abgang der zuletzt an fremdem Orte (Halle) verstorbenen Witwe (M.) dem Curator damals noch unbekannt gewesen sei; denn es findet sich, dass der Betrag der Pension für das letzte halbe Jahr (Michaelis 1793 bis Ostern 1794) auf eine von P. mitunterzeichnete und vom 3. Mai 1794 datirte Quittung der Erbin erhoben ist.

II. Die Schlusszeile (‘Gut möchte es wenigstens u. s. w.’) lässt uns etwas im Dunkeln rücksichtlich der Frage, für was der abgeschriebene Artikel eigentlich genommen werden soll, ob für einen formlichen zur Beschlussnahme verstellten Antrag, oder nur für eine hingeworfene Idee. Von einer für alle künftigen Zeiten geltenden bestimmten Normirung der veränderlichen Pensionshöhe war weder in dem Rescript, noch in den vorhergehenden Verhandlungen die Rede gewesen. Es war dies also ein \textit{vierter} zu den bereits in Deliberation begriffenen neu hinzukommender Gegenstand, und zwar ein solcher, der den drei andern an Wichtigkeit keinesweges nachstehend die sorgfältigste allseitige Prüfung erforderte. Wer einen auf ein solches Ziel eigens gerichteten Antrag einbringt, ist sich doch der Wichtigkeit der Sache bewusst, welche durch die Bezeichnung einer solchen Lebensfrage mit ‘dieser Umstand’ schwerlich genug hervortritt. Bei einer Äusserung hingegen, die nur den Charakter eines gelegentlich hingeworfenen Gedankens hat, ist man schon nachsichtiger gegen eine durch Unachtsamkeit entschlüpfte Unrichtigkeit, und gegen eine noch mangelhafte Wortfassung. Durch die Numerirung mit (3) lasse man sich hiebei nicht irre machen. P. \textit{zählt} in seinem Aufsatze nicht die Vorschläge, sondern die aus den vorausgeschickten Rechnungsüberschlägen von ihm abgeleiteten Folgerungen. Sein Nr. 1 enthält \textit{die} Folgerung, dass alle gegen die Verlängerung der Waisenpensionen vorgebrachten oder vorzubringenden Einwürfe sich erledigen, wenn man die proponirte Erhöhung der Beiträge annehme; und sein Nr. 2 die, dass zwar die allgemeine Erhöhung der Pensionen auf 130 Rth. füglich sofort geschehen könne, die exceptionelle Erhöhung auf 150 Rth. für die sechs ältesten Witwen hingegen weder gerecht noch rathsam sei.
%
\par\SourceLeaf{142}
Unter solchen Umständen tritt die Wichtigkeit der Function des Vorsitzenden einer berathenden Körperschaft hervor, der die einzelnen Fragepunkte scharf zu sondern, jeden an seinen rechten Platz zu stellen, und in lichtvoller alle Zweideutigkeit ausschliessender Wortfassung zur Berathung und Abstimmung zu bringen hat.

Im vorliegenden Falle war es F., dem als zeitigem Prorector dieses Geschäft oblag. Er setzte unter dem 22. Julius das Rescript, das \textsc{Kritter}’sche Gutachten und das P.’sche P. M. bei sämmtlichen Professoren in Umlauf, mit einer Aufforderung, welche ich in F.’s eignen Worten vollständig hieher setze:
\begin{quote}
Sie möchten sich schriftlich darüber erklären, ob Sie dem ganzen Vorschlage P.’s beitreten, oder über die einzelnen Fragepunkte, nemlich 1) in welchem Maasse die Erhöhung der Pensionen gerecht und rathsam scheine? 2) Ob die Verlängerung der Dauer der Pension nach der Eltern Tode bis zum \(20^{\text{sten}}\) Jahre des jüngsten Kindes gewünscht werde? 3) Die von Königlicher Regierung in Vorschlag gebrachte Erhöhung der jährlichen Beiträge auf 10 Thl. C. M. genehmigt werde, ohne Bedingung; oder unter der Bedingung von Nr. 2.
\end{quote}
\noindent\hspace*{\parindent}Man sieht, dass der letzte Artikel von P.’s P. M. (oben S. [136]) mit keinem Worte erwähnt ist. Ich selbst habe nun zwar keinen Zweifel, dass F. denselben (vielleicht die schwere Wichtigkeit ‘dieses Umstandes’ nicht genug würdigend) als ein schon in seinem Nr. 1 mitenthaltenes Anhängsel betrachtet haben mag: aber eben so wenig zweifle ich, dass diese Nichterwähnung, zumal im Contraste zu der präcis logischen Form, in welcher F. seinen dritten Fragepunkt auftreten lässt, sehr dazu beigetragen hat, jene Hauptfrage für viele, vielleicht für die meisten Votanten in den Hintergrund zu rücken. Ich habe daher geglaubt, diese an sich geringfügigen Nebenumstände hier mitberühren zu müssen, weil dadurch die sonst so auffallende Erscheinung erklärlicher wird, dass von 41 Votanten auch nicht ein einziger sich in eine Discussion über jenen Hauptfragepunkt eingelassen hat (wenn man nicht E.’s Votum S. [139] dafür gelten lassen will); ja dass er von den meisten Votanten gar nicht, und eigentlich nur von zwei Votanten auf ganz unzweideutige Art überhaupt erwähnt ist.

Diese schriftlichen Verhandlungen (vom 22. Julius bis 6. August) sind sehr voluminös, und manche einzelne Abstimmungen sehr ausführlich; allein sie drehen sich fast ausschliesslich um die F.’schen Fragepunkte 2 und 3, welche, besonders der letzte, vielfachen Widerspruch fanden; imgleichen um einige neue im Laufe der Verhandlung eingebrachte Vorschläge, namentlich den einer Aufhebung der bisherigen Freiheit, erst später unter doppelter Nachzahlung der Beiträge in die Witwenkasse eintreten zu können, welcher Vorschlag von einigen Votanten unterstützt, von andern nachdrücklich zurückgewiesen wurde. Ich werde von diesen Abstimmungen nur einige wenige anführen, die mit meinem Gegenstande in näherer Verbindung stehen.

R. erklärt sich überhaupt allen Veränderungen abgeneigt, will aber den Beschlüssen der Mehrheit beitreten. Den P.’schen Art. 3 erwähnt er zwar gar nicht, wohl aber die Principfrage, welche demselben zum Grunde liegt, und in Beziehung auf welche er der von P. bei der frühern Abstimmung aufgestellten Behauptung (oben S. [133] Z. [21]) sehr entschieden entgegentritt.

Er könne, sagt er, sich nicht von der Richtigkeit des Grundsatzes überzeugen, dass bei Erhöhung der jetzigen Witwenpension darauf gesehen werden müsse, dass in der Folge nicht etwa die Nothwendigkeit entstehe, sie zu vermindern, und den künftigen Witwen weniger zu geben, als die jetzigen erhalten. Dieser Grundsatz würde allerdings richtig sein, wenn (wie bei andern Witwenkassen) die Existenz der Kasse bloss auf die Beiträge basirt wäre. Allein, da die Professoren-Witwenkasse ein Beneficium sei, die Beiträge fast für Nichts zu rechnen, und die Theilnahme an dem Beneficium für jeden Professor eine Bedingung seiner Vocation: so gelte, weit natürlicher, der Grundsatz
\begin{quote}
Jede Witwe erhält die möglichst hohe Pension, die der Fonds bei ihrem Lebzeiten verstattet.
\end{quote}
%
\par\SourceLeaf{143}
Bei diesem Grundsatze habe niemand Ursache sich zu beklagen, der Fonds steige, oder falle. Sage man, es könne sein, dass die künftigen Witwen weniger erhalten, wenn der Fonds sinkt, so antworte er (R.), es könne sein, dass die jetzigen Witwen weniger erhalten, als die künftigen, wenn der Fonds steige, welcher letztere Fall wahrscheinlicher sei als der erstere.

R. stellt demnach, wie man sieht, der P.’schen Behauptung, die künftige Witwe werde lädirt, wenn sie weniger erhalte als eine frühere erhalten hat, implicite die Erwiderung entgegen, dass man dann, genau mit demselben Recht, behaupten könne, die jetzige Witwe werde lädirt, wenn sie weniger erhalte als eine künftige.

\textsc{Sch.} wiederholt den eben angeführten Grundsatz (‘Jede Witwe erhält die möglichst u. s. w.’) mit dem Zusatz: ‘H. H. R., deucht mich, hat diesen Satz zur Evidenz gebracht, darauf ich mich beziehe. \textit{Auch liegt derselbe in Nr. 3 des P.’schen Vorschlags zum Grunde}’. Nachdem \textsc{Sch.} auch noch den Umstand hervorgehoben hat, dass die Kasse ein Beneficium, eine pars salarii, und die Theilnahme daran mit einer Art von, wiewohl gelindem und gerechtem, Zwange verbunden sei, fährt er fort:
\begin{quote}
Aus diesem Unterschied ergibt sich unter andern, dass der Satz ‘wir sind den gegenwärtigen Witwen \textit{so viel} schuldig, wie den künftigen und umgekehrt’ wenn das \textit{so viel} das numeräre ausdrücken soll, hier nicht anwendbar sei. Die Kasse hat etwas actienmässiges, das, unter der Gewalt der Conjuncturen stehend, steigt und fällt.

Erhöhung der Witwenpensionen: die Maasse derselben (\textit{so wie auch der Verminderung}) hat Hr. C. R. P. durch eine unwandelbare Regel bestimmt.
\end{quote}
\noindent Ich habe diese zwei Stellen wörtlich abgeschrieben, weil daraus, und namentlich aus den beiden von mir doppelt unterstrichenen, ganz unwidersprechlich hervorgeht, dass \textsc{Sch.} den P.’schen Art. Nro. 3 in dem Sinn der ersten Interpretation (oben S. [129]) aufgefasst hat. Mehrere andere Nachvotirende, wie B., H., O., R., T., haben, obwohl ohne Specification der Fragepunkte, dem \textsc{Sch.}’schen Votum beigestimmt. Andererseits erkennt man hingegen in dem [auf folgender S.] anzuführenden F.’schen Votum die zweite Interpretation, welche auch seit 1837 in der Praxis befolgt ist, und ich meine daher, dass die Wortfassung der Progressionsnormirung, die wie die Vergleichung zeigt ohne Veränderung in das Rescript vom 20. November 1794 übergegangen ist, sehr füglich eine \textit{unklare} genannt werden kann.

Ausser \textsc{Sch.} hat nur noch M. unsers Fragepunkts (P.’s 3) ausdrücklich und unzweideutig erwähnt: er sagt aber nichts weiter darüber, als dass das von P. angerathene \textit{Festsetzen} einer Norm für das künftige Steigen der Pension vorzüglich wichtig scheine. Man könnte sagen, dass genau genommen hierin nur eine Billigung des Zwecks aber noch nicht bestimmt die Billigung des von P. proponirten Mittels liege. eben so wenig wie eine Erklärung, in welchem Sinn M. letzteres aufgefasst habe. Ohne indess darauf ein Gewicht zu legen, will ich nicht unbemerkt lassen, dass \textsc{Meiners} in seinem bekannten Werke über die Verfassung und Verwaltung deutscher Universitäten S. 95 die bestehende Progressionsnormirung auch eben so wie \textsc{Brandes} (S. oben S. [129]) mit den Worten anführt: \textit{so lange} die Zahl der Witwen nicht über 15 hinausgehe.

Von P. selbst liegt über unsern Fragepunkt nichts weiter vor, als der oben S. [136] mitgetheilte Art. 3. Darf ich noch einen Augenblick bei der Frage verweilen, in welchem Sinn denn P. selbst ihn verstanden hat, so mache ich darauf aufmerksam, dass die Worte ‘Es ist klar dass man diess thun kann’ nur auf zwei Arten ausgelegt werden können; nemlich entweder ist P.’s Meinung gewesen, eine solche Erhöhung
\begin{quote}
solle nur so lange gültig sein, als die Zahl 15 noch nicht überschritten sei, nach dem Ueberschreiten aber entweder wieder cessiren oder auf angemessene Weise modificirt werden
\end{quote}
\noindent oder P. hat die Ueberschreitung der Zahl 15 für unmöglich, wenigstens für so sehr unwahrscheinlich gehalten, dass die Berücksichtigung eines solchen Falles ganz unnöthig sei.
%
\par\SourceLeaf{144}
Eine subtile Wortkritik könnte vielleicht Gründe auffinden, die für die erste Hypothese sprechen würden, wobei ich mich aber um so weniger aufhalten will, da ich selbst diese Hypothese für zulässig nicht halten, kann, und zwar hauptsächlich aus dem Grunde, weil sonst P. mit seinen eignen Grundsätzen (oben S. [133]) in Widerspruch stehen würde. Ich glaube vielmehr, dass er, verleitet durch das \textsc{Kritter}’sche Gutachten, — oder, wie man auch sagen kann, und wie ich bald umständlich zeigen werde, durch seine unrichtige Auffassung dieses Gutachtens — die Zahl von 15 Pensionen wie eine unübersteigliche oder fast unübersteigliche Schranke betrachtet habe, unter deren Schutz er seinen Plan mit voller Sicherheit machen könne.

Einen Abglanz ähnlichen Vertrauens finde ich in dem Votum E.’s wieder, welches sich dadurch auszeichnet, dass es das einzige ist, welches der fatalistischen Zahl 15 erwähnt, und dessen wesentlicher Inhalt, so weit er hieher gehört, in folgendem besteht.

Die beiden F.’schen Fragepunkte 1 und 2. sagt E., müssten ihre Entscheidung allein durch den wirklichen Fonds und dessen Ertrag verglichen mit \textit{den erprobten} von H. P. sehr einleuchtend vorgelegten Grundsätzen erhalten. Es könne sein, dass die verlängerte Dauer der Waisenpensionen verursache, dass die höchste Zahl der Witwen von 15 überstiegen werden müsse, was doch als mit der Sicherheit der Kasse unverträglich schlechterdings nie geschehen dürfe. Er halte daher für rathsam, die Verlängerung der Waisenpensionen nur mit der ausdrücklichen Beschränkung zu bewilligen, \textit{so lange die Anzahl der Pensionen dadurch nicht über 15 gesteigert werde}. Diese Einschränkung scheine desto nothwendiger, weil die Berechnung der Verhältnisse der Kinder keine \textit{so gewisse} Erfahrung für sich habe, wie die beobachtete Proportion der Witwen. Ich verstehe dies so: E., dessen Auffassung des P.’schen Plans offenbar der \textsc{Sch.}’schen gerade entgegengesetzt ist, halte zwar nach der \textsc{Kritter}-P.’schen Theorie für gewiss, dass die Anzahl der Witwen nie über die berechnete Zahl (also 13) gehen könne; es sei aber nicht eben so gewiss, dass nicht mehr als 2 Waisenpensionen dazu kommen könnten, und für den Fall, dass diess doch geschehe, und die Gesammtzahl der Pensionen dadurch über 15 getrieben werden würde, müsste die Beschränkung der Waisenpensionen vorbehalten werden.

Aehnliche Besorgnisse, dass die Anzahl der Waisenpensionen zu geringe angeschlagen sein möchte, waren auch von einigen andern Votanten geäussert; indessen ist weder denselben in dem Finalbeschlusse Folge gegeben, noch haben sie sich durch die Erfahrung bisher bestätigt. In der That haben von Errichtung der Witwenkasse bis jetzt noch niemals mehr als zwei Waisenpensionen gleichzeitig bestanden, wobei ich jedoch nicht unbemerkt lassen will, dass während eines kurzen Theils des Jahrs 1776 die Anzahl auf 3 gestiegen sein würde, wenn die Erstreckung der Waisenpensionen bis zum vollendeten \(20^{\text{sten}}\) Jahre schon damals Statt gefunden hätte.

Ganz anders aber verhält es sich mit der \textit{Witwenzahl}. Die vermeinte Gewissheit, dass diese nicht über 13 steigen könne, ist durch die neuern Erfahrungen zerstört, indem sie schon einmal auf 22 gestiegen ist, und sogar der Durchschnittswerth während der letzten 8 Jahre etwas über 19 betragen hat. Schon lange vor 1794 war die Anzahl der Witwen (nemlich gleichfalls, ohne die Waisenpensionen mitzuzählen), einmal auf 14 gestiegen, und hatte während eines fünfjährigen Zeitraums (1774—1779) den Durchschnittswerth 13 behauptet. Diese Thatsache, die wohl dem Curator aber freilich nicht den votirenden Professoren bekannt sein konnte, hätte, aus dem allein zulässigen oben S. [130] Z. [4] angedeuteten Gesichtspunkte betrachtet, schon damals zum Beweise der Unrichtigkeit der P.-E.’schen Voraussetzung dienen können.

Da nun aber die Annahme der Zahl 13 für die höchste Witwenzahl auf dem \textsc{Kritter}’schen Gutachten beruhet, in welchem die Hälfte der Zahl der stehenden Ehen als maassgebend für das Maximum der Witwenzahl aufgestellt ist, so scheint der Schluss natürlich, dass Fehler in demselben sein möchten, und ich bin demnach an dem Punkt angelangt, wo ich dieses Gutachten selbst der Kritik unterwerfen muss.
%
\par\SourceLeaf{145}\noindent
Um diese vollkommen verständlich zu machen, bin ich genöthigt, einige Entwicklungen vorauszuschicken, in welchen mir zu folgen mancher vielleicht beschwerlich finden könnte, wenn von vorneherein noch nicht abzusehen ist, auf was sie hinauslaufen werden. Es wird deshalb, deucht mir, angemessen sein, wenn ich die vornehmsten Ausstellungen, welche das \textsc{Kritter}’sche Gutachten und die daraus gezogenen Folgerungen treffen, gleich hier an die Spitze stelle.
\begin{list}{}{\setlength{\leftmargin}{2em}\setlength{\labelwidth}{1.5em}\setlength{\labelsep}{.5em}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}}
\item[1)] Die Anwendbarkeit des Verhältnisses von 1 Witwe gegen 2 stehende Ehen, auf die hiesige Professoren-Witwenkasse, ist nicht sicher; es ist vielmehr, wie schon oben S. [133] Z. [5] bemerkt ist, wahrscheinlich, dass nach den Verhältnissen dieser Kasse etwas mehr an Witwen gerechnet werden müsse.
\item[2)] \textsc{Kritter}’s Behauptung [Z. 10 des Abdrucks] ist, auch wenn sie unabhängig von diesem vorgesetzten Verhältnisse \(2:1\) vorgetragen wird, nemlich man könne annehmen, dass ein Durchschnitt von 10 Jahren immer schon hinreiche, das wahre für die Umstände der Kasse gültige Verhältniss sehr nahe anzugeben, ist durchaus falsch, und die Unrichtigkeit dieses Satzes ist auch ohne Berufung auf Erfahrungen, schon aus theoretischen Gründen nachzuweisen.
\item[3)] Weit wichtiger als diese beiden Ausstellungen ist der Umstand, dass P. das \textsc{Kritter}’sche Gutachten falsch ausgelegt hat, indem das, was P. unter Maximum der Witwenzahl verstand, und das, was man mit diesem Worte bezeichnet, wenn ein bestimmtes Normalverhältniss zwischen stehenden Ehen und Witwen aufgestellt wird, und was auch in \textsc{Kritter}’s Gutachten eigentlich gemeint ist,
\begin{center}\textit{zwei sehr verschiedene Dinge sind.}\end{center}
Hierzu kommt noch der eben so wichtige Umstand
\item[4)] dass die numerischen Resultate, die für eine Gesellschaft von einem gewissen sich immer nahe gleich bleibenden Umfang zulässig waren, wesentlich abgeändert werden müssen, wenn dieser Umfang sich bedeutend erweitert, wie diess schon oben ausführlich abgehandelt ist.
\end{list}
\par\medskip\centerline{\rule{.25\linewidth}{.3pt}}\medskip
\noindent\hspace*{\parindent}Ich fange an mit der (fingirten) Annahme, dass durch das Zusammentreten einer sehr grossen Anzahl von Ehepaaren aus den verschiedensten Alterstufen eine Gesellschaft gebildet worden sei. Alljährlich wird eine Anzahl von Ehen durch den Tod des einen oder des andern Theils getrennt werden: dieser Abgang werde dadurch ersetzt, dass jährlich eine bestimmte Zahl neuer Ehepaare hinzutritt, so viele, dass im Ganzen der Bestand der Gesellschaft ungeändert bleibe. Von den im Laufe eines Jahres durch den Tod des Ehemannes entstehenden Witwen wird, da die Gesellschaft als sehr gross vorausgesetzt wird, ein verhältnissmässiger sehr kleiner Theil schon während desselben Jahres wieder absterben, wodurch mithin die Anzahl der am Ende des Jahres wirklich vorhandenen Witwen etwas modificirt wird. Ungefähr eben so viele neue Witwen werden am Ende des zweiten Jahres hinzugekommen, dagegen aber von den aus dem ersten Jahre herrührenden Witwen ein Theil schon wieder verstorben sein, so dass am Ende des zweiten Jahres die Anzahl der Witwen nicht ganz doppelt so gross sein wird, als am Ende des ersten. Am Ende des dritten Jahres sind wieder ungefähr eben so viele neue Witwen hinzugekommen, dagegen wird der Bestand, welcher zu Anfang des dritten Jahres vorhanden war, einen fast doppelt so grossen Abgang erlitten haben, als die Bilanz des zweiten Jahres ergeben hatte. Man sieht, dass auf diese Weise die Zahl der Witwen zwar fortwährend wächst, aber immer langsamer, bis sie zuletzt so gross geworden ist, dass der einjährige Abgang durch den Tod der Witwen, dem Zugang durch Absterben von Ehemännern aus der Gesellschaft, das Gleichgewicht hält: dann wird also der Beharrungszustand eintreten, indem die Witwenzahl ihr Maximum erreicht hat, und von da an ungeändert bleibt.

Fügen wir den obigen Voraussetzungen noch die bei, dass sowohl die Anzahl der in jedem Jahre
%
\SourceLeaf{146}
neuhinzukommenden Ehepaare, als das Verhältniss, nach welchem in einer solchen Gruppe die verschiedenen Altersstufen gemischt sind, Jahr für Jahr sich gleich bleibt, imgleichen, dass das Absterben genau mit den Mortalitätstafeln gleichen Schritt hält, so wird jener Beharrungszustand seinen Namen nach aller Strenge verdienen; sowohl die Anzahl der Ehepaare in der Gesellschaft wird ganz ungeändert bleiben, als die Anzahl der Witwen, nachdem diese ihren höchsten Werth einmal erreicht hat. Es ist ferner klar, dass, wenn man sich eine zweite ähnliche Gesellschaft vorstellt, in welcher die neubeitretenden genau in demselben Verhältnisse gemischt sind, wie in der ersten, welche aber doppelt so viele Ehepaare umfasst, die höchste Witwenzahl auch doppelt so gross sein werde; oder, um es allgemein auszudrücken, das Verhältniss der stehenden Ehen zu der Zahl der Witwen, nach eingetretenem Beharrungszustande, wird nicht von dem Umfange der Association (insofern er nur als constant bleibend betrachtet wird), sondern bloss von dem Verhältnisse abhängen, nach welchem die verschiedenen Altersstufen der neu beitretenden gemischt sind, und, wenn letzteres Verhältniss vollkommen bekannt wäre, würde ersteres sich a priori durch Rechnung bestimmen lassen. Eintreten wird übrigens der Beharrungszustand, wo nicht früher, doch jedenfalls dann, wenn die Stammtheilnehmer alle ausgestorben sind, was, wenn die extremsten Fälle berücksichtigt werden sollen, möglicherweise sich bis 80 Jahre nach dem ersten Zusammentreten verzögern könnte. Indessen kann man annehmen, dass schon nach 45—50 Jahren der wirkliche Zustand dem Beharrungszustande sehr nahe gekommen sein wird\footnote{\textsc{Kritter} begnügt sich, in seinem Gutachten, schon mit 40 Jahren.}. Um die Vorstellungen mehr zu fixiren, will ich beispielshalber bestimmte Zahlen nennen, welche jedoch, da sie nur zur Erläuterung des sonst abstracten Vortrags dienen sollen, auf vollkommen scharfe Angemessenheit keinen Anspruch machen. Die Gesellschaft bestehe aus 2600 Ehepaaren, zu denen jährlich 130 neue hinzutreten, während durchschnittlich eben so viele abgehen, und zwar 70 durch den Tod des Mannes, 60 durch den Tod der Frau. Von den während eines Jahres entstehenden 70 Witwen stirbt eine schon in demselben Jahre, so dass am Schluss des ersten Jahres 69 Witwen vorhanden sind. Von diesen sind am Ende des zweiten Jahres weitere 2 verstorben, dagegen wieder 69 neue Witwen hinzugekommen, folglich zusammen 136 vorhanden. Von diesen sterben während des dritten Jahrs 4, und indem die neu hinzugekommenen wieder 69 betragen, ist die Gesammtzahl am Schluss des dritten Jahres 201. Auf diese Weise immer langsamer fortschreitend mag die Zahl der Witwen nach 10 Jahren 600, nach 20 Jahren 1000, nach 30 Jahren 1200, nach 40 Jahren 1280, nach 45 Jahren 1294, nach 50 Jahren 1298 betragen, zu welchen später noch ein paar hinzukommen, und das wirkliche Maximum 1300 hervorbringen. Hier hätten wir demnach das Verhältniss der stehenden Ehen zu der höchsten Witwenzahl wie zwei zu eins.

In einer wirklichen Gesellschaft, wo die geforderten Bedingungen nicht in ihrer scharfen Strenge, sondern nur durchschnittlich gelten, wird es natürlich nicht so regelmässig hergehen können, wie in der fingirten. In jener werden jährlich nicht genau 130 neue Ehepaare beitreten, sondern in einem Jahre etwas mehr, in einem andern etwas weniger. Eben so werden die verschiedenen Altersstufen der neu beitretenden in einem Jahre etwas anders gemischt sein, als in einem andern, oder als in der idealen Gesellschaft angenommen war, zum Beispiel, das Durchschnittsalter der Männer, oder das der Frauen, oder der durchschnittliche Unterschied beider wird einmal etwas grösser, ein andermal etwas kleiner sein. Endlich wird auch von einer gegebenen Personenmenge das Absterben nicht \textit{genau} nach den Mortalitätstafeln erfolgen, sondern in einem Jahre werden diese etwas zu wenig, in einem andern etwas zu viel angeben. Der Erfolg von allem dem wird sein, dass in der wirklichen Gesellschaft zu einer Zeit die Zahl der Witwen etwas grösser sein wird, als in der idealen, zu einer andern etwas kleiner. Ein eigentlicher Beharrungszustand \textit{im strengsten Sinn} wird in jener niemals eintreten, sondern ein Fluctuiren um einen Mittel%
%
\SourceLeaf{147}%
zustand her. Zu der Zeit also, wo die Witwenzahl in der idealen Gesellschaft das Maximum 1300 ganz oder fast ganz erreicht haben würde, wird in der wirklichen ein Auf- und Abschwanken über und unter diese Zahl hinaus, Statt finden. Es werden zu einer Zeit 1350, auch wohl 1360, da sein können, zu einer andern 1250, auch wohl nur 1240. Allein ganz unmöglich ist es, hier scharfe Grenzen zu setzen, und von irgend einer Zahl, man wähle welche man wolle, mit Bestimmtheit zu behaupten, dass diese zwar noch erreicht, die nächst höhere aber nicht mehr erreicht werden könne. Die Wahrscheinlichkeitsrechnung, in ihrem heutigen Zustande, lehrt solche Schwankungen auf ein bestimmtes Maass zurückzuführen, welches aber nicht von dem Extrem hergenommen wird, sondern von der Berücksichtigung aller Zwischenstufen und ihrer relativen Wahrscheinlichkeit. Natürlich ist hier durchaus nicht der Ort, diese Theorie weiter zu verfolgen; auch hängt ihre Anwendbarkeit auf concrete Fälle davon ab, dass man entweder eine mathematisch präcise Kenntniss von den bedingenden Elementen habe (wie bei Glücksspielen z. B. gewöhnlich der Fall ist), oder dass ein zureichender Reichthum von Erfahrungen zu Gebote stehe. Beides trifft aber in Beziehung auf solche Gegenstände, wie Witwenkassen sind, nicht zu, so dass a priori für eine solche Bemessung nichts geschehen kann. Aber das lehrt doch die Theorie: aus den Schwankungen, die in einem Falle vorgekommen sind, auf diejenigen zu schliessen, die mit gleichem Recht in einem andern qualitativ gleichen aber quantitativ verschiedenen Falle erwartet werden müssen. Nach ihrer absoluten Grösse werden in einer grossen Gesellschaft die Schwankungen grösser sein, als in einer kleinen; nach der relativen aber wird es sich umgekehrt verhalten. Wenn also z. B. eine Gesellschaft von obigem Zuschnitt zu einer Zeit bis 60 Witwen mehr, zu einer andern bis 60 weniger Witwen gezählt hätte, als die Durchschnittsgrösse 1300, so jedoch, dass die Zahl 1360, oder eine ihr nahe kommende, mit einiger Andauer vorgekommen wäre, und eben so die Zahl 1240 oder eine ihr nahe liegende, so würde man schliessen dürfen, dass in einer andern Gesellschaft, die bei sonst ähnlichen Verhältnissen durchschnittlich nur 26 Ehepaare zählt, die Normalwitwenzahl eben so leicht um 6 vermehrt oder vermindert erscheinen könne. Oder, etwas anders ausgedrückt: Eben so gut, wie in der grossen Gesellschaft zwischen 1360 unn 1240, wird die Witwenzahl in der kleinen zwischen 7 und 19 auf und abschwanken können; das \textit{absolute} Schwanken ist, wenn der Umfang der grossen Gesellschaft 100 mal grösser ist wie der Umfang der kleinen, in der grossen zehnmal so gross wie in der kleinen; mit dem \textit{relativen} Schwanken, welches in der grossen Gesellschaft (nach obigen Zahlen) \(4\tfrac8{13}\) Procent betragen würde und bei der kleinen \(46\tfrac2{13}\) Procent, verhält es sich gerade umgekehrt.

So viel von der Sache. Was den Namen betrifft, so habe ich, eben, für die Zahlen der Beispiele 1300 und 13, anstatt der weitschweifigen Umschreibung ‘Durchschnittszahl der Witwen nach eingetretenem Beharrungszustande’ die Benennung ‘Normalwitwenzahl’ gebraucht, welche man leicht als nicht unpassend gelten lassen wird: aber \textit{üblich} ist sie meines Wissens nicht. Es ist vielmehr ganz gewöhnlich, jenen Begriff kurzweg mit \textit{höchster Witwenzahl} zu bezeichnen, wobei von den regellosen Fluctuationen ganz abstrahirt, und nur der Beharrungszustand im Allgemeinen im Gegensatz zu der vorhergegangenen Zeit berücksichtigt wird. Für einen einigermassen Sachverständigen wird hiebei ein Missverständniss nicht leicht möglich sein; jedenfalls aber ist so viel gewiss, und aus dem Gutachten, wenn man es nur mit einiger Aufmerksamkeit liest, sogleich zu erkennen, dass \textsc{Kritter} in demselben die höchste Witwenzahl in \textit{diesem} Sinn und nur in diesem Sinn verstanden hat. P. hingegen dachte sich dabei etwas ganz anderes, nemlich die Zahl, über welche die Anzahl der Witwen nach höchster Wahrscheinlichkeit niemals sollte hinausgehen können. Beide Zahlen vermengen, ist ungefähr dasselbe, als wenn man den Durchschnittspreis eines Handelsartikels mit dem höchsten Preise verwechselte. Es ist hiedurch die oben S. [140] unter 3 gemachte Ausstellung hinreichend bewiesen. Was aber eine Frage nach der höchsten Witwenzahl im P.’schen Sinne des Worts betrifft, so ist sie eine solche, auf welche eine bestimmte Antwort sich gar nicht geben lässt.
%
\par\SourceLeaf{148}\noindent
Aus den frühern Erfahrungen jedoch [S. 139 unten] hätte man, unter Berücksichtigung des Umstandes, dass in den ersten Decennien die Gesellschaft einen viel kleinern Umfang hatte als 1794, und dass jene Erfahrungen einer Zeit angehörten, wo der entsprechende Beharrungszustand als noch nicht ganz erreicht angesehen werden muss, schliessen können, dass man fortan eine die Durchschnittszahl 13 weit überschreitende Witwenzahl für sehr wohl möglich halten müsse. (Dass bei allem, was ich hier gesagt habe, die nach \textsc{Kritter}’s Gutachten noch erforderliche Vergrösserung um \(\tfrac16\), wegen der Waisenpensionen, noch nicht mit einbegriffen ist, wird man nicht übersehen dürfen).

Die \textsc{Kritter}’sche S. [140] Nr. 2 gerügte Behauptung ist zwar durch die Erfahrung genugsam widerlegt: es ist jedoch nicht überflüssig, zu der eigentlichen etwas versteckt liegenden Quelle des Irrthums hinaufzusteigen. Bei aller Anwendung des Calculs sowohl auf Gegenstände der Natur als auf sociale Verhältnisse, pflegen die Erfahrungsdata selten in der reinen Gestalt, wie man sie eigentlich braucht, aufzutreten, sondern fast immer mehr oder weniger behaftet mit Störungen oder Schwankungen, die in ihrem Wechsel keiner Regel gehorchen, und man sucht dann, wie jedermann weiss, den daraus entstehenden Nachtheil wenn auch nicht aufzuheben, doch so viel thunlich zu vermindern, dass man aus vielen einzelnen Resultaten das Mittel nimmt. Man rechnet darauf, dass bei einer solchen Benutzung einer grossen Zahl von Fällen die zufälligen Schwankungen einander grösstentheils compensiren, und legt dann dem Mittelwerthe eine desto grössere Zuverlässigkeit bei, je mehr partielle Resultate zugezogen sind. Dieses ist auch im allgemeinen vollkommen richtig, und durch consequente weitere Entwicklung und umsichtige Ausbeutung dieses Princips sind besonders in den Naturwissenschaften nicht selten die belohnendsten Früchte, selbst glanzende Resultate, gewonnen. Allein die Sicherheit des Grundprincips beruhet auf einer wesentlichen Bedingung, die, häufig genug, auch von Gelehrten vom Fach ausser Acht gelassen wird, und die darin besteht, dass die an den einzelnen Beobachtungen oder Erfahrungen haftenden regellosen Störungen oder Schwankungen von einander ganz unabhängig sein müssen. Das Urtheil, ob eine solche Unabhängigkeit vorhanden sei oder nicht, kann zuweilen sehr schwierig und ohne tiefes Eindringen in das Sachverhältniss unmöglich sein, und wenn darüber Zweifel zurückbleiben, so wird auch das den Endresultaten beizulegende Gewicht ein precäres sein.

Wäre z. B. die Rede von einem meteorologischen Elemente etwa von der Menge des an einem bestimmten Orte jährlich fallenden Regens, so ist diese bekanntlich in verschiedenen Jahren sehr ungleich; der durch die allgemeinen örtlichen Verhältnisse des Platzes bedingte Normalwerthwird aber an einem Durchschnitt von zehn Jahren mit viel grösserer Sicherheit erkannt, als wenn man sich bloss an ein einzelnes Jahr halten wollte. Der Grund ist aber der, weil zwischen den in den einzelnen Jahren vorkommenden Abweichungen von dem Normalwerthe kein besonderer Zusammenhang ist, vielmehr, wie auch die Erfahrung bestätigt, eine grosse Minus-Abweichung eben so leicht in einem Jahre vorkommen kann, welches unmittelbar auf ein Jahr mit grosser Plus-Abweichung folgt, wie in jedem andern.

Allein jene wesentliche Bedingung fehlt bei den gezählten Witwen aus auf einander folgenden Jahren, eben weil der Uebergang von einer Zahl zu einer bedeutend verschiedenen nur allmählich geschehen kann. Wenn z. B. in der oben zur Erläuterung angeführten grössern Gesellschaft, wo der \textit{durchschnittliche} jährliche Zugang zu 69 angenommen ist, und eben so gross, nach erreichtem Beharrungszustande, der jährliche Abgang, der Bestand einmal auf 1240 heruntergekommen ist, oder dermalen die negative Abweichung \(-60\) Statt findet, so ist die grösste an Unmöglichkeit grenzende Unwahrscheinlichkeit da, dass im Jahre darauf eine positive Abweichung vom Normalwerthe Statt haben werde. Bei einer kleinen Gesellschaft wie die unsrige sind sehr oft die gezählten Witwen des folgenden Jahres noch ganz die nämlichen wie im vorangegangenen, und selbst nach 10 Jahren wird in der Regel nur der kleinere Theil erneuert sein. Eine Durchschnittszahl aus 10 auf einander folgenden Jahren ist daher noch kein Mittel aus 10 von einander ganz unab%
%
\SourceLeaf{149}%
hängigen Erfahrungen, und kann über die eigentliche Normalzahl noch keinen viel sicherern Aufschluss geben, als die Erfahrung von einem einzelnen Jahre. Um das vergrösserte einem Durchschnittswerthe beizulegende Gewicht schätzen zu können, kommt es wesentlich darauf an, von wie vielen von einander ganz unabhängigen Gruppen die Erfahrungen hergenommen sind. Da nun die durchschnittliche Dauer eines Witwenthums gegen 20 Jahre beträgt, so würde bei empirischer Bestimmung der Normalzahl selbst ein vierzigjähriger Durchschnitt noch gar keine sehr sichere Bürgschaft für Elimination der Schwankungen gewähren. Dass vierzig Jahre nach einander die Witwenzahl beständig unter dem den allgemeinen Verhältnissen der Gesellschaft entsprechenden Normalwerthe bleibe, ist im Grunde eben so wenig für eine ganz ausserordentliche Erscheinung anzusehen, als wenn ein Pharaospieler zweimal nach einander gewinnt, und die Lehre, welche man hieraus ziehen muss, ist, dass von der andern Seite in jener Beziehung auch 40 ununterbrochen magere Jahre eben so leicht möglich sind, wie 40 ununterbrochen fette.

Das Zahlenverhältniss zwischen stehenden Ehen und Witwen, welches für die Professoren-Witwenkasse in \textsc{Kritter}’s Gutachten wie \(2:1\) vorausgesetzt ist, wird für Gesellschaften, welche verschiedenen Lebenskreisen angehören, ein sehr verschiedenes sein können. Vergleichen wir z. B. eine Witwenkassengesellschaft wie die unsrige mit der Gesammtheit aller stehenden Ehen und Witwen in einem ganzen Lande zunächst nur in Beziehung auf den allgemeinen [S. 140 oben] angegebenen Bestimmungsgrund, so sieht man leicht, dass in jener verhältnissmässig mehr Witwen gegen eine bestimmte Zahl von Ehen gerechnet werden müssen als in dieser. Bei der grossen Masse der Landeseinwohner fallen durchschnittlich die Verheirathungen in ein früheres Alter, und der Unterschied des Alters von Mann und Frau ist nach dem Durchschnittswerthe geringer, als bei Universitätsprofessoren\footnote{Aus unsrer Witwenkasse liegen mir die Data für das Alter nur von 62 Ehepaaren vor, wonach der durchschnittliche Unterschied 9 Jahre beträgt. Bei der Gesammtheit der Einwohner eines ganzen Landes wird man schwerlich auch nur einen halbsogrossen durchschnittlichen Unterschied annehmen können.}. Dazu kommt, dass in unsere Witwenkasse manche Mitglieder schon verheirathet eintreten, während in die Listen von einem ganzen Staate die sämmtlichen Ehepaare gleich von ihrer Verheirathung an eingerechnet werden. Allein die Wirkung dieser beiden Ursachen ist nur eine geringe im Vergleich zu den Einfluss eines andern Umstandes, welcher oben S. [140 ff.] bei der abstracten Behandlung der Sache noch bei Seite gesetzt wurde, nemlich, dass Abgang der Witwen nicht allein durch den Tod, sondern auch durch eine Wiederverheirathung erfolgen kann. In einer Witwenkasse, wo eine sich wieder verheirathende Witwe allen weitern Anspruch auf die Pension verliert, pflegen Wiederverheirathungen der Witwen selten vorzukommen, und namentlich zählt unsre Witwenkasse in dem ganzen Zeitraume ihres Bestehens nur einen einzigen Fall der Art; für ein ganzes Land hingegen nimmt man der Erfahrung zufolge an, dass aus dem ganzen Bestand der Witwen etwa der dreissigste Theil alljährlich durch Wiederverheirathung ausscheidet, und hiedurch wird das Verhältniss der stehenden Ehen zu den Witwen wesentlich abgeändert. Endlich hat auch in einem Lande, dessen Bevölkerung schon seit längerer Zeit im Zunehmen begriffen gewesen ist, diese Zunahme einen wesentlichen Einfluss auf das Verhältniss der \textit{coexistirenden} Ehen und Witwen, indem sich dann mehr stehende Ehen gegen Eine Witwe vorhanden werden, als ohne jenen Umstand da sein würden.

Als Erfahrungssatz wird gewöhnlich aufgestellt, dass für ein ganzes Land vier stehende Ehen gegen eine Witwe zu rechnen seien. Die von \textsc{Quetelet} für Belgien angegebenen Zahlen stimmen mit diesem Verhältniss fast genau überein. Für das ganze Königreich Hannover ergeben die Zählungen von 1833—1842 eine etwas kleinere Zahl, nemlich 3,74 stehende Ehen gegen eine Witwe; unterscheidet man aber die einzelnen Landestheile, so zeigen sich sehr grosse Ungleichheiten, es sind z. B.
%
\SourceLeaf{150}
\begin{center}
\begin{tabular}{l@{\;}r}
in der Landdrostei Stade .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & 4,21\\
in der Landdrostei Aurich .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & 3,28\\
in der Berghauptmannschaft Clausthal .\,.\,.\,. & 2,56
\end{tabular}
\end{center}
\noindent stehende Ehen gegen eine Witwe.

{\rightskip=0pt plus 1em
In der zweiten Hälfte des vorigen Jahrhunderts hat man manche Witwenkassen zu Grunde gehen sehen, weil sie auf die (obigen Bemerkungen zufolge ganz falsche) Voraussetzungen gegründet waren\footnote{Manche allerdings auch in Folge von \textit{noch} gröbern Fehlern.}, dass das Verhältniss der stehenden Ehen zu den Witwen, welches sich aus Zählungen für ein ganzes Land ergibt, auch für Witwenkassen als maassgebend betrachtet werden dürfe. \textsc{Kritter} war einer von denen, welche nicht ermüdeten, solche falsche Grundsätze zu bekämpfen. So oft er aber in seinen Schriften mit positiven eignen Angaben auftritt, heisst es \textit{entweder} nur, dass man \textit{zum allerwenigsten} Eine Witwe auf zwei Ehen rechnen müsse (z. B. \textsc{Kritter}’s Vorstellung des bisherigen Erfolgs u. s. w. S. 22); \textit{oder} er verwahrt sich ausdrücklich (Prufung eines Aufsatzes in der Berliner Monatsschrift S. 28), dass das Verhältniss \(2:1\) nur alsdann angenommen werden dürfe, wenn der sechste Theil aller Witwen sich wieder verheirathe, und ihre Pensionen damit erlöschen; \textit{oder} er gibt Zahlen an, die eben bedeutend \textit{mehr} Witwen als die halbe Zahl der stehenden Ehen erbringen; z. B.\par}

\begin{quote}
in der eben angeführten Schrift S. 27 ist eine Rechnung geführt, wonach gegen 3293 Ehepaare 1831 Witwen kommen,

Prüfung einer kleinen Schrift u. s. w. S. 17, wo auf 100 Ehemänner 60 Witwen gerechnet werden.
\end{quote}
\noindent Eben dieses Verhältniss ist aufgestellt in
\begin{quote}
Sammlung dreier Aufsätze über die Calenbergische, Preussische und Dänische Witwenversorgungsanstalten S. 30—35.

Sammlung wichtiger Erfahrungen u. s. w. S. 35, wo \textsc{Kritter} auf 450 Ehemänner 280 Witwen rechnet.
\end{quote}
\noindent\hspace*{\parindent}Uebrigens hat \textsc{Kritter} seine Angaben nirgends auf wirkliche directe Erfahrungen gestützt (dergleichen von genügender Art auch schwerlich aus Deutschland damals zu beschaffen waren), sondern auf die Mortalitätstafeln und auf gewisse Voraussetzungen rücksichtlich der durchschnittlichen Altersverhältnisse der in die Gesellschaft eintretenden, Voraussetzungen, die jedenfalls nicht ungünstiger gewählt sind, als sie sich bei unserer Professoren-Witwenkasse wirklich finden.

{\rightskip=0pt plus 1em
Wirkliche Erfahrungen aus einem ausgedehnten und mit unsrer Witwenkasse wohl ungefähr auf gleiche Linie zu stellenden Kreise finde ich in \textsc{Price} Observations on reversionary payments, S. 79. 269. 276 (nach der dritten Ausgabe dieses Werks von 1773), wo für die Gesammtheit der Pfarrer und Professoren in Schottland nach 17jährigem Durchschnitt die Zahl der stehenden Ehen zu 667, und die der Witwen zu 380 angegeben wird, also sehr nahe in dem Verhältniss von 7 zu 4. Es wird zugleich bemerkt, dass jene Standesklassen dort durchschnittlich mit dem Alter von 27 Jahren in den Genuss des Einkommens von ihren Stellen kamen, also gewiss früher, als durchschnittlich bei den Professoren deutscher Universitäten angenommen werden darf; auch waren bei jenen Witwen die Wiederverheirathungen nicht so selten, wie bei den Witwen Göttingischer Professoren.\par}

Aus den eignen directen Erfahrungen bei unsrer Gesellschaft lässt sich, auch abgesehen von der Kleinheit ihres Umfanges, schon deswegen das für sie gültige Normalverhältniss nicht ableiten, weil die Bewegung der Anzahl der stehenden Ehen in derselben eine unbekannte Grösse ist; diese Anzahl ist nemlich nur für zwei Zeitpunkte, aus der ganzen hundertjährigen Dauer der Anstalt, bekannt, für den gegenwärtigen Augenblick, und nach der P.’schen Angabe (oben S. 132) für den Zeitpunkt der Verhandlungen
%
\SourceLeaf{151}
von 1794. Hätte man, in Beziehung auf sämmtliche 204 der Witwenkasse bis jetzt beigetretene Professoren regelmässig aufgezeichnet, ob und während welches Theils ihrer Genossenschaft sie verehelicht gewesen sind, zugleich mit der genauen Altersangabe für sie selbst und ihre Frauen, so würde dieses vermittelst der Mortalitätstafeln zu einer sehr genauen indirecten Bestimmung des fraglichen Verhältnisses benutzt werden können. Von allem dem ist aber, meines Wissens, Nichts geschehen. Je mehr diess jetzt beklagt werden muss, desto zuversichtlicher darf wohl gehofft werden, dass durch zweckmässige wenigstens von jetzt an zu treffende Maassregeln, demjenigen, welcher, wieder nach 100 Jahren, begutachten wird, eine gleiche Klage erspart sein wird.

Soviel über das \textsc{Kritter}’sahe Gutachten, oder vielmehr über denjenigen Theil desselben, der mit dem Gegenstande meiner gegenwärtigen Kritik in unmittelbarer Verbindung steht; auf den zweiten Theil des Gutachtens, der die aus den Waisenpensionen entspringende Vergrösserung der Ausgaben betrifft, werde ich in der zweiten Abtheilung dieser Denkschrift zurückkommen. Dass in jenem ersten Theile des \textsc{Kritter}’schen Gutachtens eben nur die Oberfläche des Gegenstandes berührt ist, wird, meine ich, durch die vorstehenden Entwicklungen zur Genüge dargethan sein. Betrachtungen oder Vermuthungen darüber, wie es zugegangen, dass \textsc{Kritter} nur ein so oberflächliches, nicht einmal mit seinen sonstigen öffentlichen Äusserungen übereinstimmendes Gutachten ausgestellt hat, würden mich hier zu weit führen. Indess möchte ich glauben, dass, wenn man, anstatt sich auf die Verlegung von zwei Specialfragen zu beschränken,
\begin{quote}
wovon zudem die eine, in dem Sinn wie der Fragesteller meinte, eine bestimmte Antwort gar nicht zuliess, den p. \textsc{Kritter}, gleichviel in welcher Form, an den weitern Deliberationen hätte Theil nehmen lassen, oder ihn wenigstens über die Angemessenheit des Plans, den man auf sein Gutachten gründen zu können vermeinte, unter vollständiger Mittheilung aller Sachverhältnisse zu Rathe gezogen hätte,
\end{quote}
\noindent die Frage über die Normirung aller künftigen Pensionserhöhungen nicht so, wie geschehen, über das Knie gebrochen sein würde\footnote{Die Zahl der im Laufe meines obigen Berichts angeführten oder angedeuteten Züge von laxer Geschäftsbehandlung hätte leicht noch vergrössert werden können, was ich jedoch für so unnöthig wie unerfreulich gehalten habe.}. Das ist aber unterblieben. \textsc{Kritter} erhielt aus der Witwenkasse ein Honorarium von 4 Thl. 24 mgr. für sein Gutachten, so wie P., in dem Ministerialrescript vom 20. November 1794, eine Belobung seiner wohlausgearbeiteten Denkschrift.

In diesem Rescript wurden die gemachten Vorschläge genehmigt, wegen der Erhöhung der Pensionen jedoch bevorwortet, dass, wenn wider Verhoffen \textit{unglückliche Umstände} demnächst eine Verminderung der Pensionen nothwendig machen sollten, die alsdann vorhandenen Witwen sich solches gefallen lassen müssen; auch wurde für die künftig der Progressionsnormirung gemäss vorzunehmenden Pensionserhöhungen die jedesmalige Ratification vorbehalten. \textsuperscript{.} Es scheint bemerkenswerth, dass hier nur einer solchen Nothwendigkeit gedacht ist, die aus unglücklichen Umständen, nicht aber derjenigen, die möglicherweise aus einer zu grossen Witwenzahl hervorgehen könnte. Hat man einen solchen Fall für unmöglich gehalten, oder hat man das Regulativ in demselben Sinn wie \textsc{Sch.} aufgefasst, und, dass in einem solchen Fall die Pension wieder herabgehen müsse, als sich von selbst verstehend betrachtet? Übrigens wurde bei Ratification der ersten Erhöhung (1799 Mai 23) derselbe Vorbehalt wiederholt, aber nur im Allgemeinen von Umständen, die die Wiederverminderung nothwendig machen könnten, gesprochen, ohne die Qualification von unglücklichen. In den spätern Ratificationsfällen ist, so viel ich habe finden können, die Reservation nicht wiederholt.
%
\par\SourceLeaf{152}
Es bleibt mir jetzt noch übrig, einige zum Theil schon oben berührte Punkte noch etwas näher zu betrachten.

Man hat oben gesehen, wie über ein Grundprincip P. und R. ganz entgegengesetzte Ansichten gehabt haben (S. [133] und [137]. Wenn der letztere S. [138, oben] von einem Steigen und \textit{Sinken} des \textit{Fonds} spricht, so vermuthe ich, dass er eigentlich nur den \textit{Ertrag} des Fonds gemeint hat. Denn das scheint mir, insofern die Anstalt ein Beneficium ist, die strenge Pflicht der Verwaltung zu sein, dafür zu sorgen, dass die Substanz, aus welcher das Beneficium fliesst, in ihrer Integrität erhalten werde. Dies kann aber schon wegen der bei Kapitalausleihungen von Zeit zu Zeit bei aller Vorsicht nicht abzuwendenden Verluste mit Sicherheit anders nicht geschehen, als wenn man neben der Erhaltung auch einige allmählige Vermehrung sich zum Ziele setzt, wobei man denn immer lieber etwas zu viel als zu wenig thun möge. Auf diese Weise wird die \textit{Gesammtheit} der Percipienten in der spätern Zeit gegen die Gesammtheit der frühern nicht zu kurz kommen, sondern vielmehr eher besser daran sein, was aber die dermaligen Percipienten jenen um so eher gönnen können, da sie selbst die Früchte einer ähnlichen Enthaltsamkeit \textit{ihrer} Vorgänger geniessen. Ausserdem erfordert die Billigkeit, dass man sich bestrebe, das unvermeidliche und bei einer kleinen Gesellschaft verhältnissmässig sehr grosse Schwanken der Zahl der Percipienten durch zweckmässige Maassregeln vo viel thunlich auszugleichen. Dagegen aber scheint mir P.’s Forderung, dass niemals ein künftiger \textit{einzelner} Percipient weniger erhalten solle, als irgend ein früherer erhalten hat, bei einer Gesellschaft, die wie \textsc{Sch.} sehr richtig bemerkt hat, immer etwas Actienmässiges behalten wird, im Rechte nicht begründet; jedenfalls aber, und diess ist der Hauptpunkt auf den es ankommt, lässt sich einer solchen Forderung, wenn sie wie eine unbedingte gelten soll, gar nicht genügen ohne die offenbarste Unbilligkeit gegen die dermaligen Percipienten. Es liegt auf der Hand: je grössere Sicherheit man verlangt, dass jener Fall niemals eintreten müsse, desto weniger darf man den jetzigen Percipienten verabreichen. Man müsste die extremsten Fälle für die mögliche Zahl der Percipienten berücksichtigen, wovon, wie oben gezeigt ist, P.’s Ansätze weit entfernt waren. Noch viel schlagender tritt dies hervor durch die weiter unten S. [150] aufgestellten Überschläge auf den Grund der erweiterten Interessentenzahl, einer Eventualität, die doch auch schon 1794 unter die Zahl der künftig nicht bloss möglichen, sondern sogar wahrscheinlichen Fälle hätte aufgenommen werden können. Denn damals war die Zahl aller Universitätsprofessoren 45\footnote{Einer davon, K., starb noch vor Beendigung der Verhandlungen 1794 August 21. Jetzt (im Herbst 1845) sind 57. Aber die Anzahl der verheiratheten Mitglieder der Witwenkasse ist in viel stärkerm Verhältniss gestiegen von 26 im Jahr 1794 auf 42 im Jahr 1845.}, funfzig Jahre früher nur 25, und welche Grenzen die fortwährend gesteigerten Zeitbedürfnisse finden werden, ist unmöglich im Voraus festzusetzen.

Der zweite Punkt betrifft die Auslegung der Progressionsnormirung in \textsc{Sch.}’s Sinn. Wenn \textsc{Sch.} sagt, [S. 138. Z. 19] P. habe das Maass der Erhöhung und eben so der Verminderung durch eine unwandelbare Regel bestimmt, so setzt diess zwar nothwendig die erste Interpretation S. [129] voraus, aber doch räumt \textsc{Sch.} damit zu viel ein. Eine unwandelbare Regel für die Verminderung fand sich darin nur in so weit, als bestimmt wurde, \textit{wann} Verminderung eintreten müsse (nemlich, nach jener Auslegung, sofort nachdem die Zahl von 15 Pensionen überschritten), aber noch nicht für die \textit{Grösse} der Verminderung. Diese Unvollständigkeit hätte, deucht mir, nach damaliger Lage der Sache, am füglichsten durch eine Bestimmung in folgender Fassung ergänzt werden können:
\begin{quote}
So oft das Kapitalvermögen um 5000 Rthl. gestiegen ist, tritt eine Erhöhung der Pensionen ein, welche für jede einzelne Pension 10 Rthl. beträgt, wenn und so lange nicht mehr als 15 Pen%
%
\SourceLeaf{153}sionen bestehen, sonst aber die auf die einzelnen Pensionen gleichmässig zu vertheilende Gesamtsumme von 150 Rthl. Dasselbe gilt von jeder folgenden Erhöhung.
\end{quote}
\noindent Auf diese Weise hätte man gar nicht einmal nöthig gehabt, den \textit{Anfang} einer Erhöhung von der Bedingung einer nicht über 15 hinausgehenden Pensionenzahl abhängig zu machen. Und in dieser Beziehung hätte diese Bestimmungsart sich sogar als vortheilhafter für die Witwen gezeigt, weil bei einer andauernd bestehenden kleinen Überzahl der Verlust, welcher aus der Verpflichtung entsteht, die bisherige Erhöhungssumme mit mehrern theilen zu müssen, bald durch eine neue Erhöhung compensirt oder mehr als compensirt würde, während in einem solchen Fall eine neue Erhöhung nach der P.’schen Normirung und in der zweiten Interpretation gar nicht zulässig ist.

Ich möchte übrigens glauben, dass die obige abgeänderte Fassung, wenn damals jemand daran gedacht hätte, sie in Vorschlag zu bringen, auch P. hätte zufrieden stellen müssen. Denn entweder war seine Voraussetzung, 15 sei die höchste Pensionenzahl, die vorkommen könne, richtig, oder sie war unrichtig: im ersten Fall war die Abänderung ganz wirkungslos, mithin gleichgültig, im zweiten aber nothwendig.

Die Folge einer solchen Normirung wäre gewesen, dass man sich gewöhnt haben würde, die Pension wie aus zwei Theilen zusammengesetzt zu betrachten, einem unveränderlichen Theile und einer Zulage, die von Zeit zu Zeit mit dem Kapitalvermögen wachsen, möglicherweise aber auch dabei wieder etwas zurückgehen könne, letzteres aber dann nach einer wirklich unwandelbaren einfachen Regel, wonach jede Witwe leicht selbst die Controle führen könnte. Auf den Unterschied zwischen einem solchen gesetzlichen Zurückgehen, und dem, nach der Quittungs-Clausel in Folge des Unvermögens der Kasse eintretenden habe ich schon oben S. [131] aufmerksam gemacht.

Drittens scheint es wohl der Mühe werth zu sein, die Ursachen anzugeben, welchen man das rasche und ununterbrochene Steigen der Prosperität der Witwenkasse während eines Zeitraums von mehr als vierzig Jahren zuzuschreiben hat. Ich finde, dass diess Steigen ganz vorzüglich begünstigt ist durch das Zusammenwirken von zwei Umständen, auf deren einen 1794 gar nicht gerechnet war, auf den andern aber wenigstens nicht gerechnet werden durfte.

Die erste Ursache ist das Steigen des Zinsfusses, welches schon wenige Jahre nach jener Epoche anhob. Man hatte, wie ich nachgewiesen habe, damals mit Sicherheit nur auf 3 Proc. rechnen zu dürfen geglaubt. Aber schon 1799 bemerkte das Curatorium in dem schon oben angeführten Rescript vom 23. Mai, dass Gelegenheit zu sicherer Unterbringung zu 4 Proc. gar nicht selten sei, und bot sogar die eigne Mitwirkung dazu an. Etwas später aber erhob sich der Zinsfuss allgemein auf 5 Proc., und beharrte für den grössten Theil der Kapitalien der Witwenkasse während einer langen Reihe von Jahren auf dieser Höhe.

Die zweite Ursache ist der Umstand, dass die Zahl der Pensionen während jenes langen Zeitraums \textit{unter} dem zu erwartenden Mittelwerthe (15) geblieben ist, ja man muss sagen \textit{beträchtlich} unter dem zu erwartenden Mittelwerthe, wenn man dafür nach dem plausiblern Anschlage S. [145] die Zahl 17 annimmt (nemlich \(\tfrac{4}{7}\times26\) Witwen mit Zusatz von \(\tfrac{1}{6}\) wegen der Waisen). Dass man diese Erscheinung gar nicht wie etwas sehr ausserordentliches zu betrachten habe, ist schon oben S. [144 Z. 7] erwähnt: allein eben so wenig wäre es etwas ausserordentliches gewesen, wenn gerade das Gegentheil eingetreten, und z. B. schon 20—25 Jahre nach jener Epoche von 1794 die Mittelzahl auf der andern Seite bedeutend und andauernd überschritten wäre. In einem solchen Falle würde an die Stelle des raschen Steigens des Vermögens der Kasse ein sehr langsames getreten sein, ja vielleicht ein Stillstand oder sogar die Nothwendigkeit zu der Quittungsklausel die Zuflucht zu nehmen, falls sich zugleich ein tiefes Herabgehen des Zinsfusses dazu gesellt hätte.

Höhere Witwenzahl ist nun bereits seit einer Anzahl von Jahren eingetreten S. [126 Z. 23] und
%
\SourceLeaf{154}
S. [128 Z. 29]; der Zinsfuss aber, obwohl von seiner frühern Höhe sehr herabgegangen, noch immer hoch genug, dass die Kasse jener höhern Pensionenzahl noch gewachsen bleibt. Überhaupt ist diese hohe Zahl, selbst wenn sie noch um eine oder ein paar Pensionen mehr gestiegen wäre, an sich, und in so weit man darin nur das Vorkommen eines ungewöhnlich hohen Schwankens über den Mittelwerth 15 oder 17 zu erkennen hat, lange nicht von einer so schweren Bedeutung, wie \textit{der} Umstand, zu welchem ich jetzt übergehe
\begin{quote}
dass der Mittelwerth der Pensionenzahl, möge man 15 oder 17 wie den plausibelsten betrachten, nur so lange gültig ist, als die Genossenschaft keine grössere Ausdehnung erhält, als sie 1794 hatte, und dass diese Gültigkeit jetzt, wo die Ausdehnung, mit dem Maassstabe der Zahl der verheiratheten Mitglieder gemessen, um mehr als 60 Procent grösser ist, als zur Zeit jener Epoche, ganz aufgehört hat.
\end{quote}
\noindent\hspace*{\parindent}Für die Zwischenzeit zwischen 1794 und 1845 lässt sich dieser Maassstab nicht anwenden, weil die Kenntniss der Zahl der verheiratheten Mitglieder fehlt. So viel sich aber aus der Bewegung der Gesammtzahl aller Mitglieder schliessen lässt, ist die Ausdehnung der Genossenschaft im Ganzen und abgesehen von einigem hin und her Schwanken bis etwa 1831 nicht grösser, sondern eher etwas geringer gewesen als 1794, und \textit{sehr bedeutend} ist die Vergrösserung erst seit wenigen Jahren geworden. Mit der hohen Witwenzahl in der letzten Zeit steht daher die erweiterte Ausdehnung der Genossenschaft durchaus nicht in ursächlichem Zusammenhange, wie bereits oben [S. 128] bemerkt ist.

Der vierte hier noch zu betrachtende Punkt und gleichsam der Schlussstein der ersten Abtheilung, ist, einen Überschlag der künftigen Bewegung der Witwenzahl im Allgemeinen zu machen, so weit nemlich ein solcher auf dem bisher eingeschlagenen Wege erreicht werden kann. Die Anzahl aller Professoren ist jetzt 57; davon nehmen an der Witwenkasse Theil 51, und unter diesen sind 42 verehelicht. Macht man, zuerst, den Überschlag nach der Hypothese, die den Verhältnissen der hiesigen Professorenwitwenkasse am meisten angemessen scheint, dass auf 7 stehende Ehen 4 Witwen zu rechnen sind, so gibt die Rechnung 24 Witwen, und die Bedeutung davon ist, dass nachdem die Gesellschaft von jenem Umfange den Beharrungszustand erreicht hat, die durchschnittliche Witwenzahl 24 sein wird. Wegen der Waisenpensionen müsste nach \textsc{Kritter}’s Gutachten noch ein Sechstel zugesetzt werden; ich will jedoch nur ein Achtel in Rechnung bringen, also die durchschnittliche Pensionenzahl im Beharrungszustande \(=27\) setzen. Allerdings soll man den Beharrungszustand erst nach 45—50 Jahren erwarten: man würde sich aber sehr täuschen, wenn man diese weite Entfernung für einen starken Beruhigungsgrund hielte. Denn schon lange vorher ist man dem Grenzzustande so nahe gekommen, dass der Unterschied nicht viel mehr bedeutet. Man vergleiche die oben S. [141] für allmähliges Steigen der Witwenzahl mitgetheilten Ansätze, die ohne Anspruch auf strenge Genauigkeit zu machen, doch einigermassen eine Idee von dem Hergange geben können. Wenn man dann dabei überlegt, dass der frühere Umfang der Gesellschaft schon 17 Pensionen als Normalzahl (bei dem Verhältniss \(7:4\)) für die Pensionen gegeben hatte, und es also hier sich nur um die allmählige Entwicklung der auf 10 angeschlagenen Vergrösserung handelt, so wird man mich leicht verstehen, wenn ich behaupten muss, dass schon nach etwa 25 Jahren man auf 25 Pensionen als \textit{Mittelzahl} gefasst sein müsse. Hierzu kommt nun noch die Erweiterung des Spielraumes wegen der Schwankungen, denen scharfe Grenzen zu setzen unmöglich ist. Soviel ist aber gewiss, dass ein Schwanken von 7 Pensionen, auf und ab vom Mittelwerthe, wie etwas gar nicht ausserordentliches in den Überschlag mit aufgenommen werden muss, da ein verhältnissmässig wenigstens eben so grosses Schwanken nach frühern Präcedentien factisch ist. Das Resultat dieser Erwägungen ist also, dass man erwarten muss, um das Jahr 1870 die Pensionenzahl zwischen 18 und 32 zu finden, ohne dass man im Stande ist, im voraus zu bestimmen, \textit{wo} innerhalb dieses weiten Spielraumes; dass das Erreichen des einen oder des andern Extrems nicht wie etwas sehr ausserordentliches betrachtet werden darf; endlich, dass späterhin diese Zahlen noch ein
%
\SourceLeaf{155}
wenig vergrössert werden müssen, so dass nach längerer Zeit der Spielraum durch 20—34 bezeichnet werden muss. Das ist alles, was die Wahrscheinlichkeitsrechnung lehren kann, \textit{so lange man die Gesellschaft gleichsam nur massenweise betrachtet.} Vielleicht meint mancher, das sei wenig! Ich dächte doch nicht. Es ist sehr wichtig, dass man das Maass der Erwartungen, die man zu haben befugt ist, kennt, und sich nicht einer unbegründeten Sicherheit überlässt. Erwägen wir die beiden Extreme. Es ist \textit{möglich}, dass nach 25 Jahren die Pensionenzahl noch nicht die Zahl 18 überschritten hat, und sich auch noch eine geraume Zeit länger auf dieser oder einer sehr wenig grössern Höhe erhält. Die Pensionenzahl kann auch vorher von ihrer jetzigen Höhe (19) erst noch herabsteigen, und so von jetzt bis 1870 durchschnittlich nicht unbeträchtlich unter 18 sein. Auf diese Weise kann die Kasse Kräfte sammeln, mit denen sie, wenn erst nach langer Zeit das Blatt sich wendet, auch den extremen Fällen der andern Seite die Spitze bieten kann. Das schlimmste wäre eigentlich, wenn diese günstigen Voraussetzungen gar sich noch weiter realisirten; ich meine, wenn in dieser Zwischenzeit die Pensionenzahl erst noch einmal unter 16 herabginge, und so die Kasse in Folge der bestehenden Satzung noch mit neuer Pensionserhöhung von 10, 20, vielleicht gar von 30 Rthl. belastet würde. — Würde, umgekehrt, was aber eben so wohl möglich ist, die Pensionenzahl schon nach 25 Jahren auf oder nahe auf die Höhe von 32 gestiegen sein, so bedarf es nur eines rohen Überschlages, um sich zu überzeugen, dass abgesehen von ganz ausserordentlichen Zuflüssen, die Kasse solchen Anforderungen nicht gewachsen sein, sondern, vermuthlich schon früher, zur Erklärung ihres Unvermögens genöthigt sein wird.

Dass die Überschläge sich etwas günstiger gestalten, wenn man anstatt des Verhältnisses \(7:4\) das von \(2:1\) annimmt, versteht sich von selbst. Man würde dann nach 25 Jahren den Spielraum von 16—28 Pensionen und nach noch längerer Zeit den von 18—30 zu erwarten haben.

Endlich muss ich noch bemerken, dass hiebei stillschweigend vorausgesetzt ist, dass der Umfang der Genossenschaft auf seiner gegenwärtigen Höhe fortan bleibt. Nimmt er noch weiter zu, so muss man sich auf verhältnissmässig noch grössere Zahlen gefasst machen; vermindert er sich hingegen wieder, so wird auch von obigen Resultaten einiger Abzug gemacht werden dürfen. Nach der Natur der Sache aber ist es wohl wenig wahrscheinlich, dass eine \textit{bedeutende} Verminderung anders als nach Verlauf längerer Zeit eintreten könne.

\Needspace{5\baselineskip}\pdfbookmark[2]{Zweite Abtheilung}{orig-witwen-II-2}
\begin{center}\textit{Zweite Abtheilung.}\end{center}
\noindent\hspace*{\parindent}
Da ich die zu der Aufstellung der Bilanz der Witwenkasse einzuschlagenden Wege bereits in meinem Votum vom 8. Januar d. J. umständlich beschrieben, und bei der Ausführung der Arbeit zu Abänderungen keine Veranlassung gefunden habe, so kann ich mich nur auf jenes beziehen, und will hier nur bemerken, dass das Wesen der Methode in der Ermittelung des gegenwärtigen Geldwerths der Obliegenheiten der Kasse besteht, nach den drei Rubriken
\begin{quote}
Obliegenheiten gegen die jetzigen 19 Witwen,\par
Obliegenheiten gegen die Witwen (und Waisen) der jetzigen 51 Theilnehmer,\par
Obliegenheiten gegen die Witwen und Waisen der künftig beitretenden,
\end{quote}
\noindent wobei für die zweite und dritte Rubrik der gegenwärtige Geldwerth der Gegenleistungen durch die Beiträge, in Abzug zu bringen ist. Ich schicke hier zuvörderst einige allgemeine Erläuterungen voraus.

Als Epoche, auf welche alle künftigen Leistungen durch Discontirung bezogen werden, ist der 1. October 1845 gewählt, und vorausgesetzt, dass die Witwen und Interessenten ihre bis dahin fällig gewordenen Pensionen und Beiträge schon resp. empfangen und geleistet haben.
%
\par\SourceLeaf{156}
Zu der Rechnung habe ich die höchst schätzbaren Mortalitätstafeln angewandt, welche \textsc{Brune} aus den bei der preussischen Witwenkasse an 31500 Ehepaaren gemachten Erfahrungen abgeleitet hat. Nur für das Absterben der Männer im höchsten Lebensalter sind diese Tafeln mangelhaft, da die Registratur der Witwenkasse dazu keine hinreichende Daten enthielt, und ich habe daher vorgezogen, das Absterben der Männer über 80 Jahr nach denselben Verhältnissen zu rechnen, welche die Tafeln für das weibliche Geschlecht angeben. Zur Berechnung der Modificationen, welche der Werth der Witwenpensionen durch Berücksichtigung der minderjährigen Kinder, wo solche vorhanden sind, erleidet, habe ich für letztere die Mortalitätstafeln von \textsc{Deparcieux} angewandt. Übrigens hat die Wahl der Tafeln, sowohl für die Mortalität der Kinder, als für die der Männer im höchsten Lebensalter auf die Rechnungsresultate nur sehr geringen Einfluss.

Alle Resultate sind wesentlich abhängig von dem dabei zum Grunde gelegten Zinsfuss; und ich habe daher, um hier nichts zu wünschen übrig zu lassen, sämmtliche Rechnungen sowohl nach dem Zinsfuss von 4 Procent, als nach dem von \(3\tfrac{1}{2}\) Procent durchgeführt, obgleich dadurch die Arbeit gerade verdoppelt wurde. Die Münzen sind immer als Gold zu verstehen. Die Rechnung ist durchgehends auf Brüche des Thalers genau geführt, diese Brüche aber sind in gegenwärtiger Abschrift weggelassen. Daraus wird hin und wieder ein Unterschied von einer oder ein paar Einheiten in den Summationen erscheinen können, welchen geringfügigen Umstand ich hier bloss deswegen bemerke, damit nicht jemand, der etwa die eine oder die andere der Summationen nachrechnet, solche Unterschiede für Zeichen von ungenauer Rechnung halte, da sie vielmehr gerade umgekehrt die Folge der in der Rechnung beobachteten grössern Schärfe sind.

\Needspace{6\baselineskip}\pdfbookmark[3]{I. Berechnung des Geldwerths der Witwenpensionen}{orig-witwen-II-2-I}
\par\medskip\noindent I.\quad Berechnung des auf den 1. October 1845 reducirten Geldwerths der Witwenpensionen.\par\smallskip
Die Zahl aller seit Errichtung der Witwenkasse bis jetzt eingetretenen Pensionirungen ist 68, und ich habe dieselben, um in meiner Arbeit die leichteste Übersichtlichkeit zu gewinnen, mit fortlaufender Numerirung bezeichnet. Die Ansätze in dem folgenden tabellarischen Abrisse drücken die Summen aus, welche den einzelnen Witwen ausgezahlt werden müssten, wenn sie für ihre Ansprüche abgefunden werden sollten, oder umgekehrt, die Summen, welche die Witwen einzahlen müssten, wenn sie eine solche Berechtigung, wie ihnen jetzt zusteht, sich erst erkaufen wollten. Der Rechnung liegt der jetzige Pensionssatz von 250 Rthl. zum Grunde, mit Ausnahme der Nr. 58, wo er 200 Rthl. beträgt. Die Witwen 50. 53. 58. 64. 68 haben Kinder unter 20 Jahren, die bei der Rechnung genau berücksichtigt sind, eben so wie der Umstand, dass die Pensionen immer noch für den vollen Monat, in welchem ein Abgang statt findet, ausgezahlt werden.

\begin{center}
\footnotesize\setlength{\tabcolsep}{3pt}
\begin{tabular}{r|c|r|r||r|c|r|r}
\multicolumn{2}{c|}{}&\multicolumn{2}{c||}{\shortstack{Jetziger Werth\\der Pension.}}&\multicolumn{2}{c|}{}&\multicolumn{2}{c}{\shortstack{Jetziger Werth\\der Pensionen.}}\\\cline{3-4}\cline{7-8}
Nro.& &\(3\tfrac{1}{2}\) Proc.&4 Proc.&Nro.& &\(3\tfrac{1}{2}\) Proc.&4 Proc.\\\hline
29&L.&957 Thl.&941 Thl.&58&G.&3172 Thl.&3000 Thl.\\
31&S.&1756 ,, &1708 ,, &59&W.&2850 ,, &2732 ,, \\
41&W.&1122 ,, &1101 ,, &60&S.&2606 ,, &2507 ,, \\
44&F.&2543 ,, &2448 ,, &62&B.&1648 ,, &1605 ,, \\
50&H.&3987 ,, &3759 ,, &63&G.&2113 ,, &2045 ,, \\
51&S.&735 ,, &725 ,, &64&M.&4170 ,, &3932 ,, \\
52&P.&2352 ,, &2270 ,, &65&H.&3026 ,, &2894 ,, \\
53&M.&2789 ,, &2676 ,, &66&H.&1916 ,, &1859 ,, \\
55&H.&2813 ,, &2698 ,, &68&M.&4175 ,, &3936 ,, \\\cline{5-8}
57&S.&1798 ,, &1748 ,, &\multicolumn{2}{c}{Summa}&46529 Thl.&44582 Thl.
\end{tabular}
\end{center}
%
\SourceLeaf{157}
\Needspace{6\baselineskip}\pdfbookmark[3]{II. Evaluirung der Verbindlichkeiten gegen gegenwärtige Theilnehmer}{orig-witwen-II-2-II}
\par\medskip{\raggedright\noindent II.\quad Evaluirung des jetzigen Geldwerths der Verbindlichkeiten der Witwenkasse gegen ihre gegenwärtigen Theilnehmer.\par}\smallskip
Wie die Witwen, so habe ich auch alle Interessenten der Witwenkasse nach der Reihenfolge ihres Beitritts mit fortlaufender Numerirung bezeichnet. Indem ich ganz den a. a. O. vorgezeichneten Weg verfolge, habe ich zuvörderst die 42 verheiratheten Theilnehmer in Betracht zu ziehen, und zunächst (was gleichsam den Kern der Untersuchung bildet) den gegenwärtigen Geldwerth theils von den Beiträgen, zu welchen sie verpflichtet sind, theils der Pensionen welche ihre dermaligen Ehefrauen im Fall des Überlebens zu geniessen haben werden, nach den Principien der Wahrscheinlichkeitsrechnung und den Mortalitätstafeln zu ermitteln. Ich concentrire hier auf Einer Seite die Resultate einer langen Arbeit in einem tabellarischen Abrisse.

\begin{center}
\scriptsize\setlength{\tabcolsep}{1pt}
\begin{tabular}{r|c|r|r|r|r||r|c|r|r|r|r}
&\shortstack{Jetzige\\verhei-\\rathete\\Theil-\\nehm.}&\multicolumn{2}{c|}{Zinsfuss \(3\tfrac{1}{2}\) Proc.}&\multicolumn{2}{c||}{Zinsfuss 4 Proc.}&&\shortstack{Jetzige\\verhei-\\rathete\\Theil-\\nehm.}&\multicolumn{2}{c|}{Zinsfuss \(3\tfrac{1}{2}\) Proc.}&\multicolumn{2}{c}{Zinsfuss 4 Proc.}\\\cline{3-6}\cline{9-12}
Nro.&&\multicolumn{2}{c|}{\shortstack{Jetziger Geldwerth\\der}}&\multicolumn{2}{c||}{\shortstack{Jetziger Geldwerth\\der}}&Nro.&&\multicolumn{2}{c|}{\shortstack{Jetziger Geldwerth\\der}}&\multicolumn{2}{c}{\shortstack{Jetziger Geldwerth\\der}}\\
&&Pensionen&Beiträge&Pensionen&Beiträge&&&Pensionen&Beiträge&Pensionen&Beiträge\\\hline
&&Thl.&Thl.&Thl.&Thl.&&&Thl.&Thl.&Thl.&Thl.\\
109&L.&1752&59&1634&58&174&H.&1175&120&1053&114\\
135&O.&1509&85&1386&83&175&R.&1154&142&1007&134\\
138&C.&1846&70&1706&68&177&W.&1117&131&991&124\\
139&U.&937&109&854&104&180&T.&1064&132&944&125\\
140&H.&1451&106&1310&101&183&V.&943&148&824&139\\
141&L.&1091&93&1004&90&184&B.&1023&146&893&137\\
147&R.&1441&105&1301&101&187&W.&917&134&817&127\\
149&G.&1717&101&1545&97&188&S.&867&134&774&127\\
151&O.&1051&130&933&123&189&H.&1138&129&1011&122\\
153&B.&865&109&790&104&190&H.&936&142&825&134\\
155&K.&925&114&840&109&191&D.&892&123&804&117\\
156&S.&853&114&776&109&192&R.&943&139&848&131\\
160&H.&1376&123&1221&117&193&G.&1047&148&907&140\\
161&B.&876&120&795&114&195&D.&981&140&866&132\\
164&W.&1359&122&1209&117&197&R.&916&154&791&145\\
167&S.&995&140&878&132&198&W.&1072&144&936&136\\
168&K.&1345&135&1173&128&199&F.&1127&127&1005&120\\
169&Z.&1118&134&988&127&200&L.&861&153&749&144\\
170&R.&1541&99&1397&96&201&W.&1073&145&935&137\\
171&C.&1193&105&1084&101&203&B.&932&127&835&121\\
173&F.&1120&127&998&121&204&E.&787&146&729&138\\\cline{6-12}
\multicolumn{6}{r}{Summa}&\multicolumn{2}{c|}{Thaler}&47324&5203&42366&4945
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}Den Totalwerth der Witwenpensionen vergrössere ich um seinen sechsten Theil wegen der Waisenpensionen, nicht sowohl deswegen, weil \textsc{Kritter} in seinem Gutachten dieses Verhältniss angenommen hat, als weil dasselbe sehr nahe aus meiner eignen Discussion der Erfahrungen bei unsrer Witwenkasse hervorgeht [S. 154]. Sodann wird der Totalwerth der Beiträge abgezogen, wodurch sich der reine Werth der Verbindlichkeit der Kasse gegen die 42 verheiratheten Mitglieder ergibt. Für die 9 jetzt unverheiratheten wird endlich schlechthin pro rata zugesetzt. Diese Rechnungen stehen dann folgendermaassen:
\begin{center}
\footnotesize\setlength{\tabcolsep}{3pt}
\begin{tabular}{l r|r}
&Zinsfuss \(3\tfrac{1}{2}\) Proc.&Zinsfuss 4 Proc.\\
\shortstack[l]{Witwenpensionen der 42\\verheiratheten Mitglieder}&47324 Thl.&42366 Thl.\\
Waisenpensionen . . . . . . . . . . . . . . . . . . . . . .&7887 ,, &7061 ,, \\[5pt]
Pensionen . . . . . . . . . . . . . . . . . . . . . . . . . . .&55211 ,, &49427 ,, \\
Beiträge . . . . . . . . . . . . . . . . . . . . . . . . . . . .&5203 ,, &4945
\end{tabular}
\end{center}
%
\SourceLeaf{158}
\begin{center}
\footnotesize\setlength{\tabcolsep}{3pt}
\begin{tabular}{l r|r}
&Zinsfuss \(3\tfrac{1}{2}\) Proc.&Zinsfuss 4 Proc.\\
\shortstack[l]{Reine Verbindlichkeit der Kasse gegen\\42 verheirathete Mitglieder}&50008 Thl.&44482 Thl.\\
\shortstack[l]{Danach verhältnissmässig gegen\\9 unverheirathete Mitglieder . . . .}&10716 ,, &9532 ,, \\[5pt]
\shortstack[l]{Totalwerth der zweiten Rubrik\\ . . . . . . . . . . . . . . . . . . . . . . . .}&60724 ,, &54014 ,,
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}Dass einer solchen Evaluirung nicht ganz dieselbe Zuverlässigkeit beigelegt werden kann, wie der Berechnung der Verbindlichkeiten der ersten Rubrik, habe ich schon in meinem mehrerwähnten Gutachten bevorwortet. Es finden nemlich bei unsrer Witwenkasse mehrere Umstände Statt, deren Wirkung einer Vorausberechnung gar nicht fähig ist, von welcher aber auch, in Ermangelung einer solchen Buchführung für die frühere Zeit, wie S. [145 unten] erwähnt ist, nicht einmal eine Schätzung gemacht werden kann. Als den einflussreichsten dieser Umstände bezeichne ich die Wiederverheirathung von Mitgliedern nach dem Tode ihrer Ehefrauen. Das Ableben der Frauen vor den Männern ist nemlich schon ein Theil der in der Rechnung berücksichtigten Chancen, und so ist jede Wiederverheirathung eine ausserhalb der Rechnung liegende neu hinzukommende Belastung des Kassen-Conto. Von der andern Seite kommt diesem Kassen-Conto wie eine nicht veranschlagte Entlastung zu Gute jeder anderweitige Abgang eines verheiratheten Mitgliedes, z. B. durch eine auswärtige Vocation. Auch der Umstand, dass solche verwitwete Mitglieder, die sich nicht wieder verheirathen, doch nach dem Tode der Frauen wenigstens eine Zeitlang die Beiträge fortzuzahlen pflegen, gehört in dieselbe Kategorie, obwohl er von geringer Erheblichkeit ist. Endlich ist vielleicht die Rechnung für die dermalen unverheiratheten Theilnehmer nach dem Durchschnittsresultate für die Verheiratheten, etwas zu hoch. Der jedesmalige Bestand der unverheiratheten Mitglieder wird gewöhnlich so zusammengesetzt sein, dass mit Wahrscheinlichkeit angenommen werden kann, ein oder der andere davon werde sich überall nicht verheirathen: diess wird jedoch, wenigstens zum Theil, wieder dadurch aufgewogen, dass, je später Verheirathung erfolgt, desto mehr mit Wahrscheinlichkeit das künftige Überleben der Frau und ein langer Witwenstand präsumirt werden muss.

Bei der Unmöglichkeit, die Wirkung dieser verschiedenen Umstände im Voraus in Zahlen zu veranschlagen, darf man doch für wahrscheinlich halten, dass sie einander grossentheils compensiren.

\Needspace{6\baselineskip}\pdfbookmark[3]{III. Evaluirung der Verbindlichkeiten gegen künftige Mitglieder}{orig-witwen-II-2-III}
\par\medskip\noindent III.\quad Evaluirung des jetzigen Geldwerths der Verbindlichkeiten der Kasse gegen alle künftig beitretenden Mitglieder.\par\smallskip
Für diese dritte Rubrik bieten die bisherigen Erfahrungen der Kasse ein sehr schätzbares Hülfsmittel dar; ja ohne diese Erfahrungen würde eine Veranschlagung ganz unmöglich sein. Mein Verfahren ist folgendes.

Ich habe für jeden der bis Michaelis 1804 beigetretenen Theilnehmer, bis einschliesslich Nro. 108\footnote{Dass ich gerade soweit und nicht weiter gegangen bin, ist mit Vorbedacht geschehen, es würde mich aber zu weit führen, wenn ich die Gründe hier ausführlich entwickeln wollte.}, sowohl den Werth der Beiträge, als den Werth der von ihren Hinterbliebenen bezogenen Pensionen auf den Zeitpunkt ihres Beitritts reducirt, und nach zweierlei Zinsfuss discontirt, jedoch mit folgenden, für den Gebrauch, der von diesen Rechnungen gemacht werden sollte, nothwendigen Modificationen:

1) Die jährlichen Beiträge und die Pensionen sind in Rechnung gebracht, nicht wie sie wirklich gezahlt sind, sondern nach ihrer jetzigen Höhe, nemlich 10 Rthl. für jene, 250 Rthl. für diese.

2) Die Waisenpensionen, welche bis 1794 nur bis zum vollendeten 12\textsuperscript{ten} Jahre des jüngsten Kindes verabreicht wurden, sind so gerechnet, als ob sie noch 8 Jahre länger gedauert hätten. Durch Nachfor%
%
\SourceLeaf{159}schung im Gerichtsarchiv ist ermittelt, dass die betreffenden jüngsten Kinder das Alter von 20 Jahren alle wirklich erreicht haben. Es kann indess sein, dass auf diese Weise immer noch etwas zu wenig gerechnet ist, da möglicherweise bei dem Tode eines oder des andern verwitweten Professors oder einer Professorwitwe noch Kinder zwischen 12 und 20 Jahren vorhanden gewesen sein können, die mithin nach jetziger Einrichtung pensionsberechtigt und also in meine Rechnung mit aufzunehmen gewesen sein würden: wenigstens haben die Gerichtsakten nicht in allen Fällen das Gegentheil zur Gewissheit gebracht. Indessen würde doch jedenfalls keine erhebliche Vergrösserung der Totalsumme dadurch hervorgebracht werden können.

3) Unter jenen 108 Theilnehmern befinden sich 7, deren Witwen noch jetzt am Leben sind. Für diese habe ich zu den Pensionszahlungen, welche sie bisher genossen haben, auch noch den schon oben nach der Wahrscheinlichkeitsrechnung evaluirten künftigen Betrag beigefügt, nachdem derselbe von der Epoche 1845 October 1 auf das Moment des Beitritts der resp. Ehemänner zurückdiscontirt war. Ohne dieses Verfahren hätte ich nicht bloss diese Interessenten ausschliessen, sondern consequenterweise anstatt der Theilnehmer 1—108 mich auf die 1—60 beschränken müssen, was ich jedoch hier nicht weiter entwickeln kann.

Zur Ersparung des Raumes setze ich die Resultate der 108 Rechnungen nicht einzeln hieher, sondern nur den Totalbetrag von allen. Es findet sich
\begin{center}
\footnotesize\setlength{\tabcolsep}{3pt}
\begin{tabular}{l r|r}
&\multicolumn{2}{c}{nach dem Zinsfuss}\\
&\(3\tfrac{1}{2}\) Proc.&4 Proc.\\\cline{2-3}
Summe der discontirten Beiträge . . . . .&13909,00 Thl.&13115,94 Thl.\\
—\quad —\quad —\quad Witwenpensionen&67915,80 ,, &59019,67 ,, \\
—\quad —\quad —\quad Waisenpensionen&10945,04 ,, &9878,34 ,, \\
Summe aller discontirten Pensionen . . .&78860,84 ,, &68898,01 ,,
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}Es folgt hieraus zuvörderst, dass der (reducirte) Betrag der Waisenpensionen sehr nahe dem sechsten Theile des (reducirten) Betrages der Witwenpensionen gleich zu setzen ist: in der That ist jener bei dem Zinsfuss \(3\tfrac{1}{2}\) Proc. etwas kleiner, bei dem Zinsfuss 4 Proc. hingegen etwas grösser als dieses \(\tfrac{1}{6}\). Es liesse sich leicht nachweisen, dass diese kleine Verschiedenheit des Resultats nach Maassgabe des Zinsfusses vollkommen in der Natur der Sache begründet ist; da jedoch der Umfang der Erfahrungen zu klein ist, als dass dem Resultate überhaupt eine minutiöse Schärfe beigelegt werden könnte, so habe ich in der obigen Rechnung S. [152] mich schlechthin an das einfache Verhältniss \(1:6\) gehalten.

Man kann ferner sagen, dass die Gesammtrechte aller jener 108 Interessenten, nach jetziger Höhe der Pensionen und Beiträge taxirt und auf die Zeiten ihrer respectiven Eintritte reducirt, den Geldwerth hatten
\begin{center}
\begin{tabular}{l}
von 64951,84 Thalern bei dem Zinsfuss von \(3\tfrac{1}{2}\) Proc.\\
\phantom{von }55782,07 Thalern bei dem Zinsfuss von 4 Proc.
\end{tabular}
\end{center}
\noindent oder, so weit eine so ausgedehnte Erfahrung maassgebend sein kann, dass nach dem Durchschnittswerth, der Eintritt in die Kasse für jeden einzelnen den Geldwerth von 601,40 Thalern, oder von 516,50 Thalern hat, jenachdem man \(3\tfrac{1}{2}\) oder 4 Proc. Zinsen rechnet.

Mancher, der mit Gegenständen dieser Art wenig bekannt ist, wird sich vielleicht über die Kleinheit dieses Resultats wundern. Allein das Auffallende verschwindet grösstentheils, wenn man erwägt, dass dabei die Reduction auf den Zeitpunkt des Eintritts jedes einzelnen zum Grunde liegt, und dass jede Geldsumme, durch Discontirung für eine beträchtliche Anzahl von Jahren, enorm vermindert erscheint. Ich will diess durch das Beispiel von \textsc{Heyne} erläutern, welcher 48 Jahr Beitrag geleistet, und dessen Witwe 21 Jahr 11 Monat Pension genossen hat. Nach meinen Rechnungsgrundlagen stellt sich also die Summe der Beiträge zu 480 Rthl. und die Summe der Pensionsbezüge zu 5479 Rthl. 4 Ggr. heraus, mithin der
%
\SourceLeaf{160}
\textit{reine} Gewinn der Familie durch die Aufnahme in die Kasse (nicht wie er wirklich gewesen ist, sondern wie er bei jetziger Höhe der Beiträge und Pensionen gewesen sein würde) zu 4999 Rthl. 4 Ggr. Werden aber jene Summen durch Discontirung à 4 Proc. auf den Zeitpunkt des Beitritts, Michaelis 1763, zurückgeführt, so reduciren sich
\begin{center}
\begin{tabular}{l l r l r l}
die Beiträge&auf&211&Rthl.&23&Ggr.\\
die Pensionsbezüge&auf&527&,,&10&,,
\end{tabular}
\end{center}
\noindent und mithin jener grosse Gewinn, nach seinem Geldwerth für diese Epoche, auf die geringe Summe von 315 Rthl. 11 Ggr. Eine Rechnungsprobe würde haarscharf ergeben, dass dieses kleine Kapital, jährlich durch die Zulegung von 10 Rthl. und durch die Zinsen zu 4 Proc. vermehrt, und so fortwährend sich vergrössernd, am Schluss des Jahres 1812 eine solche Grösse erlangt haben würde, dass von da an durch die fernern Zinsen und theilweise durch Einziehen des Kapitals die Pension genau bis Ende November 1834 gedeckt war.

Aus diesem Grunde, so wie noch aus andern, deren Entwicklung mich hier zu weit führen würde, ist der mittlere Geldwerth der Aufnahme in die Gesellschaft, in dem Sinn wie er hier verstanden wird, gar nicht vergleichbar mit dem durchschnittlichen Geldwerth der Ansprüche aller in einem bestimmten Zeitpunkte coexistirenden Mitglieder, von denen immer ein grosser Theil schon sehr lange in der Gesellschaft gewesen ist.

Träte nun jedes Jahr \textit{Ein} neues Mitglied ein, dessen Berechtigung durchschnittlich zu obigem Geldwerth angeschlagen werden müsste, so ist klar, dass zur Deckung dieser sich immer neu gebärenden Ansprüche die Zinsen eines eisernen Kapitals erforderlich und zureichend sein würden, dessen Höhe
\begin{center}
\begin{tabular}{l}
bei dem Zinsfusse von \(3\tfrac{1}{2}\) Proc. zu 17182,86Thalern\\
bei dem Zinsfusse von 4 Proc. zu 12912,50 Thalern
\end{tabular}
\end{center}
\noindent angenommen werden müsste.

Bis hieher ruhet die Rechnung auf einer sichern Grundlage. Es fehlt nun aber zur Vollendung derselben noch ein wesentliches Element, für welches jede im Voraus gewagte Schätzung nach der Natur der Sache nur eine sehr precäre Geltung haben kann, ich meine die Durchschnittszahl der künftig jährlich neu beitretenden Theilnehmer. Befragt man die Erfahrung, so zeigt sich in der neuern Zeit eine sehr starke Vergrösserung dieses Elements. Für die ersten achtzig Jahre des Bestehens der Anstalt kann man die Durchschnittszahl der jährlich beitretenden nahe zu \(1\tfrac{1}{2}\) annehmen; allein seit den letzten 20 Jahren sind überhaupt 64 Beitritte\footnote{Unter denselben ist G. mitgezählt, dessen Witwe Pension geniesst, der aber selbst eigentlich nicht recipirt gewesen war. Wenn man aber voraussetzen muss, dass in einem ähnlichen künftigen Falle auch wieder abseiten der Verwaltung ein ähnlicher Beschluss gefasst werden wird, so dürfen solche, wenn auch seltene, Fälle nicht unberücksichtigt bleiben, sondern müssen in einer längern Reihe von Erfahrungen als \textit{auch} mögliche Chancen mitgezählt werden.} erfolgt, wovon 23 auf das Decennium 1825—1835, und 41 auf das Decennium 1835—1845 kommen. Das Mittel aus den letzten 20 Jahren wäre demnach \(3\tfrac{1}{5}\), oder, wenn man G. nicht mitzählen will, \(3\tfrac{3}{20}\). Für die letzten 10 Jahre allein ist dies Mittel \(4\tfrac{1}{10}\), und für die letzten 5 Jahre allein, während welcher 27 neue Mitglieder eingetreten sind, sogar \(5\tfrac{2}{5}\). Man erkennt hieraus, ein wie missliches Unternehmen es ist, hienach ein Prognosticon für die Zukunft zu stellen. Aber geringer als \(2\tfrac{1}{2}\) würde ich doch nicht wagen, die künftige jährliche Durchschnittszahl anzunehmen, und dieses Verhältniss würde auch wie ganz harmonisch zu der jetzigen Interessentenzahl 51 betrachtet werden können, insofern die bisherigen Erfahrungen 20 Jahre oder etwas weniges mehr als durchschnittliche Dauer der Theilnahme herausgestellt haben. In dieser Hypothese stellt sich also der gegenwärtige Geldwerth
%
\SourceLeaf{161}
der Verpflichtungen der Kasse gegen alle künftigen Interessenten, oder der Verpflichtungen der dritten Rubrik dar:
\begin{center}
\begin{tabular}{l}
zu 42957 Thalern bei \(3\tfrac{1}{2}\) Proc. Zinsfuss\\
zu 32281 Thalern bei 4 Proc. Zinsfuss.
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}Wollte man aber die jährlichen Beitritte durchschnittlich zu 3 veranschlagen, so würde man für diese Rubrik, je nach dem Zinsfuss, 8591 oder 6456 Thaler \textit{mehr} ansetzen müssen.

Fassen wir endlich die Resultate der bisherigen Anschläge zusammen, so ergibt sich aus den drei Rubriken
\begin{center}
\footnotesize\setlength{\tabcolsep}{3pt}
\begin{tabular}{l r|r}
&\(3\tfrac{1}{2}\) Proc.&4 Proc.\\
\shortstack[l]{Verpflichtungen gegen die jetzigen\\Witwen . . . . . . . . . . . . . . . . .}&46529 Thl.&44582 Thl.\\
\shortstack[l]{Verpflichtungen gegen die Hinterbliebenen\\der jetzigen Interessenten}&60724 ,, &54014 ,, \\
\shortstack[l]{Verpflichtungen gegen die künftigen\\Interessenten . . . . . . . . . . . . .}&42957 ,, &32281 ,, \\\cline{2-3}
\shortstack[l]{Totalsumme aller Verpflichtungen\\ . . . . . . . . . . . . . . . . . . . . . . . .}&150210 Thl.&130877 Thl.
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}Von Nebenkosten will ich hier nur folgende Rubriken nach dem Durchschnitt der letzten 15 Jahre in Rechnung bringen (alles auf Gold reducirt):
\begin{center}
\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{l r}
Bau- und Reparaturkosten, jährlich . . . . .&43 Rthl.\\
Processkosten nach Abzug der Erstattungen&39 ,, \\
Kosten der Rechnungsführung . . . . . . . . .&124 ,, \\\cline{2-2}
\multicolumn{1}{r}{Zusammen . . . . . .}&206 Rthl.
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}Die Bau- und Reparaturkosten sind vielleicht nach diesem Durchschnitt zu niedrig angeschlagen. In dem oben S. [132] angeführten P. M. werden sie für einen Zeitraum von 24 Jahren (1768—1792) zu 1844 Thaler Cassenmünze (1975 Thl. 17 Ggr. Gold) angesetzt, was also einen jährlichen Durchschnittsbetrag von 82 Thalern ergeben würde: ich will jedoch bei obigem Mittel stehen bleiben. Diese 206 Thaler jährlicher Ausgabe repräsentiren ein Kapitalbedürfniss von 5886 oder von 5150 Thalern je nach dem Zinsfuss.

Es darf nicht übersehen werden, dass das bei allen Rechnungen zum Grunde liegende Interusurienprincip nur insoweit gültig ist, als alle Zinsen zu rechter Zeit eingehen und sofort wieder benutzt werden. In der Praxis ist diess aber nicht auszuführen, sondern es ist immer ein gewisser bald kleinerer bald grösserer Theil des Vermögens müssig. Man könnte den mittlern Betrag dieser Geldsumme zur Abkürzung Betriebsfonds nennen, obwohl diese Benennung genau zu reden nur auf denjenigen Theil des baaren Geldwerths passt, der bereit gehalten werden muss, damit die Kasse ihren eignen Zahlungsverpflichtungen pünktlich genügen könne. Es muss aber dazu auch eingerechnet werden das zeitweilig mussig liegende Geld, wenn sich nicht gleich Gelegenheit zu sicherer und vortheilhafter Belegung darbietet, und die ausstehenden Rückstände. Wie viel nun diess zusammen nach wirklichem mittlern Durchschnitte beträgt, lässt sich aus den Jahresrechnungen nur unvollkommen entnehmen, da dieselben nur angeben, \textit{was} im Laufe des Jahres eingenommen und verausgabt ist, nicht aber, an welchem Datum (dass diess \textit{zum Theil} aus den \textit{Belegen}, und auch aus diesen nicht ohne Ungewissheit, ergänzt werden \textit{könnte}, kommt hier nicht in Betracht). Ich habe indessen diesen Betrag aus den Rechnungsabschlüssen der letzten 11 Jahre\footnote{Früher stellten die Rechnungen den Vermögensstatus gar nicht auf.} so gut es geschehen kann abzuleiten gesucht, und danach gefunden: 2636 Thaler als mittlern Betrag des nicht zinstragenden Vermögenstheils.

Ich lasse nun die Vereinigung dieser verschiedenen Artikel hier folgen:
%
\SourceLeaf{162}
\begin{center}
\fontsize{8}{9.6}\selectfont\setlength{\tabcolsep}{3pt}
\begin{tabular}{l r|r}
&\(3\tfrac{1}{2}\) Proc.&4 Proc.\\
\shortstack[l]{Verpflichtungen gegen Witwen, jetzige\\und künftige Interessenten}&150210 Thl.&130877 Thl.\\
\shortstack[l]{Fonds zur Bestreitung der Bau-, Process-\\und Rechnungskosten . .}&5886 ,, &5150 ,, \\
Unverzinslicher Fonds . . . . . . . . . . . . . . . . . . . . . . . . . . . . . .&2636 ,, &2636 ,, \\\cline{2-3}
\multicolumn{1}{r}{Totalsumme . . . . .}&158732 Thl.&138663 Thl.
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}Gegenüber zu stellen ist nun der Kapitalbetrag der Einnahmequellen der Witwenkasse. Da der Betrag der Beiträge der Mitglieder bei obigem ersten Ansatze bereits in Abzug gebracht war, so bleibt hier nur das Geldvermögen und die Apothekenpacht zu veranschlagen.

Das Vermögen ist in dem letzten Rechnungsabschlusse, also für 1845 Juli 1, zu 116369 Thl. 17 Ggr. 4 Pf. ausgeworfen. Um es aber auf den 1. Oct. der oben S. [149] angeführten Rechnungsgrundlage gemäss zu reduciren, muss abgezogen werden der halbjährige auf Michaelis 1845 fällig gewordene Betrag der Witwenpensionen mit 2350 Thl.; hinzugefügt hingegen die Beiträge der Mitglieder für das Jahr 1844—1845, nemlich an vollen Beiträgen 480 Thl. und an Stückzahlungen 18 Thl. 17 Ggr. 4 Pf., ferner die halbjährige Michaelis 1845 fällig gewordene Apothekenpacht mit 500 Thl. Um nichts zu übergehen, müssten auch noch die während der drei Monate 1. Juli bis 1. Oct. eingegangenen Zinsen hinzugerechnet werden, deren Betrag mir unbekannt ist; es wird aber wohl nicht viel gefehlt sein, wenn ich dafür den vierten Theil der Zinseinnahme des letzten Jahres unter Abzug der Einziehungskosten, mit 1163 Thalern in Rechnung bringe. Hienach setze ich mit Weglassung der Bruchtheile das Vermögen der Kasse am 1. Oct. 1845 zu 116171 Thalern an.

Die Apothekenpacht bei ihrer jetzigen Höhe von 1000 Thl. repräsentirt ein Kapitalvermögen von 28571 Thl. oder von 25000 Thl. je nach der Höhe des vorausgesetzten Zinsfusses. Es ist folglich das effective Vermögen der Kasse:
\begin{center}
144742 Thl. oder 141171 Thl., jenachdem man \(3\tfrac{1}{2}\) oder 4 Proc. annimmt.
\end{center}
\noindent\hspace*{\parindent}Es ergibt sich hieraus schliesslich die \textit{Bilanz} der Kasse
\begin{center}
\begin{tabular}{l}
als ein \textit{Deficit} von 13990 Thl. für Zinsfuss \(3\tfrac{1}{2}\) Proc.\\
als ein \textit{Überschuss} von 2508 Thl. für Zinsfuss 4 Proc.
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}Dass der in der zweiten Voraussetzung sich ergebende Überschuss bei weitem kleiner ist, als die bei den einzelnen Bestandtheilen der Rechnung übrig bleibenden Unsicherheiten, braucht wohl kaum bemerkt zu werden: ein einziger Todesfall kann leicht auf einmal die ganze Bilanz um 3000—3500 Rthl. zum Nachtheil der Kasse abändern. Ausserdem darf man aber auch nicht übersehen, dass ich gar nichts für mögliche Verluste, durch Insolvenz der Schuldner, angesetzt habe: ich habe dieses unterlassen, weil jede präsumtive Veranschlagung höchst precär bleiben muss. Es würde interessant, aber bei der Form der Rechnungsführung der Jahresrechnungen, zumal in den frühern Zeiten, nicht ohne einen sehr grossen Zeitaufwand ausführbar sein, alle seit der Stiftung eingetretenen Verluste zusammenzustellen: ich selbst habe, um doch einigermassen eine Idee davon zu erhalten, mich mit einer Zusammenstellung der letzten 14 Jahre begnügen müssen, die (falls ich nichts übersehen habe) den Totalverlust 1729 Thl. 14 Ggr. 1 Pf., also den durchschnittlichen jährlichen Verlust \(=123\) Thl. 13 Ggr. ergeben hat. Kapitalisirt beträgt diess je nach dem Zinsfuss 3530 Thl. oder 3088 Thl., und dürfte man diesen Durchschnitt als maassgebend betrachten, so würde die \textit{Bilanz} sich für \textit{beide} Zinsfusse wie ein \textit{Deficit} herausstellen, nemlich
\begin{center}
\begin{tabular}{l}
von 17520 Thl. bei dem Zinsfuss von \(3\tfrac{1}{2}\) Procent\\
von\phantom{ 17} 580 Thl. bei dem Zinsfuss von 4 Procent.
\end{tabular}
\end{center}
\noindent Göttingen 1845 November 2.\hfill C. F. \textsc{Gauss}.
%
\par\bigskip\SourceLeaf{163}
\Needspace{8\baselineskip}\pdfbookmark[1]{III. Commissionsbericht}{orig-witwen-III}
\begin{center}
[III.]\par\medskip
[\textit{Commissionsbericht.}]
\end{center}
\noindent\hspace*{\parindent}Die für die Witwenkassen-Angelegenheit ernannte Commission beehrt sich, das Resultat ihrer Berathung hiemit vorzulegen.

Es kam zuerst in Frage, welcher Zinsfuss als Grundlage für die zu treffenden Maassregeln anzunehmen sei.

Die Capitale der Witwenkasse sind zwar gegenwärtig dem grössten Theile nach noch zu höherm Zinsfuss als \(3\tfrac{1}{2}\) Procent belegt, jedoch so, dass bei richtiger Würdigung der Verhältnisse der mittlere Zinsfuss jedenfalls wie niedriger als 4 Procent stehend betrachtet werden muss. In Erwägung aber von folgenden Gründen:

1) dass ganz unverkennbar der Zinsfuss in allen Ländern Europas, einzelner Fluctuationen ungeachtet, die Tendenz zu weiterm Herabsinken zeigt\footnote{Einer der erleuchtetsten Staatsmänner, namentlich im Fache der Finanzverhältnisse, der Grossherz. Badensche Minister \textsc{Nebenius} sagt in seinem bekannten Werke Über die Herabsetzung der Zinsen der öffentlichen Schulden, S. 129: ‘Das allmählige weitere Sinken des Zinsfusses, welches bei längerer Fortdauer des Friedens nicht ausbleiben kann, wird zuletzt überall, hier etwas früher, dort etwas später, die Reduction auf drei Procent herbeiführen, oder sie wenigstens als eine nur von dem Entschlusse der Regierung abhängige Maassregel erscheinen lassen’; und an einer andern Stelle S. 21: ‘Einer Periode grösserer Regsamkeit in productiven Unternehmungen, die das Sinken des Zinsfusses eine Zeitlang aufhält, folgt um so gewisser ein rasches Sinken des Zinsfusses nach.’};

2) dass jede vom Zinsfusse wesentlich abhängige Anstalt, wenn sie nicht für eine durchaus unsichere gelten soll, nicht auf dem augenblicklich bestehenden, sondern auf einem etwas niedrigern Zinsfuss basirt werden muss;

3) dass auch die Regulirungen von 1794 uns in so fern mit einem guten Beispiele vorangegangen sind, als man damals wenigstens die Intention hatte, die Casse für den Zinsfuss von 3 Procent sicher zu stellen;

\noindent hält die Commission die Zugrundelegung eines höhern Zinsfusses als \(3\tfrac{1}{2}\) Proc. nicht für zulässig, und daher für unumgänglich nothwendig, dass man sich die Deckung des bei diesem Zinsfusse resultirenden Deficits von 17520 Thalern zum Ziele setze.

Wenn man vermeinte, dass die auch bei den bisherigen Einrichtungen zur Zeit noch Statt findenden jährlichen Überschüsse {\GaussNewcommand{\thefootnote}{**)}\footnote{Die Jahresrechnung 1844—1845 ergibt keinen Überschuss; denn
\par\noindent für 1844 Juli 1 war das Geldvermögen ausgeworfen zu 116375 Thl. 14 Ggr. 6 Pf.
\par\noindent für 1845 Juli 1 aber, nur zu . . . . . . . . . . . . . . . . . 116369 ,, 17 ,, 4 ,,
\par\noindent Da jedoch im laufenden Jahre drei Witwen weniger sind, so wird in demselben wieder auf Überschuss zu rechnen sein, der auch wahrscheinlich noch eine Zeitlang fortdauern wird.}} schon an sich Schritte zur Deckung des Deficits seien, und dass dieses getilgt sein werde, sobald nur das jetzige Vermögen sich um 17520 Thaler vergrössert haben würde, so würde eine solche Meinung nur auf einer Begriffsverwirrung und auf einer gänzlichen Verkennung der Bedeutung des Deficits beruhen. Im Geiste des Calcüls, durch welchen die Grösse des Deficits eruirt ist, liegt in dem Resultate implicite schon die volle Berücksichtigung der jetzt noch Statt findenden jährlichen Ersparnisse mit, und diese wie Schritte zur Deckung betrachten, würde dasselbe sein, als wenn man sie zweimal in Rechnung brächte {\GaussNewcommand{\thefootnote}{***)}\footnote{Da ähnliche Ansichten dem Vernehmen nach hie und da geäussert sind, in diesem Bericht aber zur Beseitigung derselben nicht der Ort sein würde, so ist der Anlage noch eine nähere Beleuchtung des Gegenstandes beigefügt, obwohl dieselbe für alle, welche die Denkschrift schon mit der nöthigen Aufmerksamkeit gelesen und erwogen haben, ganz überflüssig sein wird.}}. Die Genossenschaft möge sich also keine Illusion über die Wahrheit
%
\SourceLeaf{164}
machen: Deckung des Deficits kann und muss ganz allein durch zweckmässige Abänderungen in den bisherigen Einrichtungen bewirkt werden.

Es ist von selbst klar, dass schwache Mittel auch nur schwache Wirkungen hervorbringen können. Zu solchen wäre zu rechnen: die Verwandlung der bisher freiwilligen Theilnahme in eine gezwungene fur alle künftig ernannte Professoren, und die Aufhebung der Freiheit, zu jeder Zeit wieder auszutreten. Dass die Wirksamkeit einer solchen Maassregel nur eine sehr geringe sein könne, erhellet aus dem Umstande, dass, nach einem 50jährigen Durchschnitt, die mittlere Anzahl der nicht beitragenden obwohl zur Theilnahme berechtigten Professoren nur \(=4{,}4\) gewesen ist, also der Betrag der dadurch der Kasse jährlich entgehenden Einnahme, nach bisheriger Beitragshöhe \(=44\) Thaler, was mithin nach Verschiedenheit des Zinsfusses einem eisernen Kapital von 1100 oder von 1257 Rthl. gleichkommt. Allein diess wird, wenn auch nicht ganz, doch grossentheils durch die Strafgelder aufgewogen, welche nach der bestehenden sehr zweckmässigen Einrichtung bei verspäteten Beitritten zu erlegen und zum Theil sehr beträchtlich gewesen sind, wie aus folgenden Proben zu ersehen ist: Es haben doppelt nachgetragen
\begin{center}
L. für 12 Jahre,\quad R. für 13 Jahre,\quad L. für 19 Jahre,\quad S. für 25 Jahre,\quad \mbox{C. für 30 Jahre.}
\end{center}
\noindent\hspace*{\parindent}Die Commission ist daher der Meinung, dass ein so geringer und zweifelhafter Vortheil, wie aus der Verwandlung des Instituts in eine Zwangsanstalt für die Kasse hervorgehen könnte, gegen die Zerstörung des bisherigen liberalen Charakters dieser Stiftung nicht in Betracht kommen dürfe.

Ein paar andere Mittel von gleichfalls nur schwacher oder unsicherer Wirksamkeit werden am Schluss dieses Berichts erwähnt werden.

Als wirklich kräftige Mittel können demnach nur betrachtet werden:

1) Erhöhung der Beiträge.

2) Herabsetzung der Pensionen.

3) Verbindung beider Mittel.

Die in der Denkschrift aufgestellte Bilanzrechnung gewährt die Möglichkeit, genau anzugeben, in welchem Maasse diese Mittel in Anwendung gebracht werden müssen, wenn der Zweck erreicht werden, d. i. die Bilanz um 17520 Rthl. gebessert erscheinen soll. Details darüber würden hier nicht an ihrem Platze sein; das Endresultat aber ist:

1) Wenn das Deficit bloss durch Erhöhung der Beiträge gedeckt werden soll, so müssen diese allgemein, d. i. für \textit{alle} jetzigen und künftigen Mitglieder, auf \(4\tfrac{1}{4}\) Louisd’or erhöhet werden.

2) Soll die Herabsetzung der Pensionen allein die Deckung bewirken, so müssen dieselben auf 223 Rthl. reducirt werden (wobei der der Professorin G. auf 200 Rthl. bestehen bliebe).

3) Bei einer Vertheilung der Last auf Beitragende und Pensionirte käme es darauf an, welches Verhältniss der Theilung man wählte: sollten z. B. erstere \(\tfrac{2}{3}\), letztere \(\tfrac{1}{3}\) übernehmen, so würden die Beiträge \(3\tfrac{1}{2}\) Louisd’or, die Pensionen 241 Rthl. betragen müssen. Sollen die Beiträge nur auf 3 Louisd’or erhöhet werden, so können, wenn das Deficit wirklich gedeckt sein soll, nur 235 Rthl. Pension verabreicht werden.

Bei allen diesen Rechnungen ist vorausgesetzt, dass die gewählten Änderungen von Michaelis 1845 an in Wirksamkeit treten, und dass im zweiten oder dritten Falle die Pensionsherabsetzungen sämmtliche Witwen, die gegenwärtigen wie die künftigen treffen. Sollten, ohne alle Beitragserhöhung und ohne Herabsetzung der Pension für die gegenwärtigen Witwen, die künftigen Witwen die Last allein tragen, so könnte für diese nur die Pension zu \(213\tfrac{1}{4}\) Rthl. gewährt werden.
%
\par\SourceLeaf{165}
Sollen nun aber die Abänderungen für jetzt auf das äusserste Minimum des Zulässigen gestellt werden, so ist die Commission der Meinung, dass diess auf die möglich schonendste Weise durch folgenden Plan geschehen kann, welchen sie daher, bedingungsweise, zur Annahme empfiehlt.

I.\quad Die jährlichen Beiträge werden auf 3 Louisd’or erhöhet.

II.\quad Die Pensionen bleiben für jetzt auf der Höhe von 250 Rthl. bestehen, so lange die Zahl der Witwen\footnote{Es werden hier der Kürze wegen immer nur Witwen genannt, es versteht sich aber von selbst, dass immer eine Waisenpension wie eine Witwenpension gezählt werden muss.}, ohne die Professorin G. mitzuzählen, nicht über 18 hinausgeht, welches die gegenwärtige Anzahl ist. Im entgegengesetzten Falle wird die Pension so bestimmt, dass zu 200 Rthl., als festem Theile, noch die Dividende hinzukommt, welche auf jede einzelne Witwe fällt, indem man 900 Rthl. (als 18 mal 50 Rthl.) unter die vorhandenen gleichmässig vertheilt. Bei der höchsten Witwenzahl, welche bisher vorgekommen ist, nemlich 21 (ohne die Prof. G.) würde also die Pension noch 242 Rthl. 20 Ggr. 7 Pf. Gold betragen.

Man erachtet leicht, dass bei dieser Einrichtung das Deficit noch nicht völlig gedeckt ist: in der That ergibt die Rechnung, dass, den Anfang der Wirksamkeit vom 1. Oct. 1845 an vorausgesetzt, noch 2963 Rthl. ungedeckt bleiben, bei späterm Anfang des erhoheten Beitrags also nach Verhältniss mehr. Wenn jedoch der zur Zeit noch bestehende höhere Zinsgenuss vorerst noch ohne erhebliche Schmälerung fortdauern wird, und sonst keine bedeutenden Verluste eintreten, so könnte man hoffen, dass jener Deficitsrest nach einer mässigen Anzahl von Jahren von selbst zur Deckung gelangen werde. Die Gesellschaft darf jedoch, wenn sie jenen Plan annimmt, sich nicht verhehlen, dass die Witwenkasse unter so sehr knapper Anmessung der Mittel zu den Obliegenheiten einem Schiffe gleicht, welches schwerbelastet in seichtem Fahrwasser geht, und seine Sicherheit nur in fortwährendem wachsamen Sondiren findet.

Die Commission hält daher für unumgänglich nothwendig, dass mit obiger Regulirung noch verbunden werde

III.\quad eine in angemessenen Zeitintervallen (etwa aller 10 oder 5 Jahr) zu wiederholende sorgfältige neue Bilanzrechnung, und dass je nach deren Ergebnissen eventuell weitere Nachhülfe vorbehalten bleibe. Als eine nothwendige vorbereitende Maassregel dazu würde von jetzt an eine solche pünktliche Buchführung über die für die Witwenkasse relevanten personlichen Verhältnisse aller Interessenten, wie bereits an mehrern Stellen der Denkschrift angedeutet ist, einzuführen sein.

Die Commission hält es nicht für nöthig, die Vortheile, welche diese Regulirung darbietet, hier weitläuftig zu entwickeln. und macht nur auf Folgendes aufmerksam. Findet sich nach der ersten oder zweiten Revision, dass die Bilanz sich nicht nur gebessert, sondern viel mehr gebessert habe, als man hatte hoffen können, so wird man die Pensionen weiter erhöhen dürfen von 250 Rthl. auf 260 Rthl. für den Fall einer Witwenzahl unter 18, oder für den Fall der hohen Witwenzahl die ganze Zusatzdividende von 900 Rthl. auf 1080 Rthl. (d. i. 18 mal 60 Rthl.). Findet sich hingegen bei der Revision eine Verschlechterung der Bilanz, so wird man sich einige weitere Anstrengung gefallen lassen aber zugleich um so mehr Glück wünschen müssen, 1846 nicht die Hände in den Schooss gelegt zu haben. In beiden Fällen aber wird man die weitern Maassregeln mit Bewusstsein der Sicherheit oder der Nothwendigkeit treffen können.

Dass mit Annahme dieser Regulirung der Anfang des §. 10 des Regulativs, der in seiner unklaren Fassung als eine Hauptquelle des jetzigen Übels betrachtet werden muss, von selbst wegfällt, braucht nicht erinnert zu werden.

Bei der Anwendung der in diesem Plane enthaltenen Normirung darf abseiten der Witwenkasse kein
%
\SourceLeaf{166}
Unterschied zwischen den jetzigen Witwen und den künftig hinzukommenden gemacht werden, denn nur unter Voraussetzung einer ganz gleichen Behandlung ist es möglich geworden, das Deficit auf den mässigen Rest von 2963 Rthl. herabzubringen. Zudem würden die neuen Witwen, wenn den frühern eine exceptionelle Bevorzugung \textit{aus der Kasse} gewährt würde, sich für lädirt halten, da die Möglichkeit, bei so sehr gelinden Modificationen der Pensionen stehen zu bleiben, bloss durch die Erhöhung der Beiträge bewirkt wird, an welcher die Ehemänner der neuen Witwen Theil genommen haben werden, die der frühern aber nicht. Da jedoch, von der andern Seite, als wunschenswerth erscheint, dass jeder wenn auch im Rechte nicht begründeten Unzufriedenheit der gegenwärtigen Witwen vorgebeugt werde. so schlägt die Commission vor
\begin{quote}
dass von Seiten der Universität an das h. Curatorium die Bitte gerichtet werde, für die Zeit, wo in Folge obiger Regulirung der Pensionsbetrag unter 250 Rthl. herabgehen wird, den gegenwärtigen Witwen, so viele dann noch am Leben sein werden, das an 250 Rthl. fehlende aus der Universitätskasse ergänzen zu lassen.
\end{quote}
\noindent\hspace*{\parindent}Eine solche Bitte wurde sich mit nahe liegenden Gründen unterstutzen lassen. Auch ist leicht zu übersehen, dass eine solche Beihülfe der Universitätskasse keine grosse Last auflegen konne. Unmöglich wäre es sogar nicht, dass der Fall der Beihülfe \textit{niemals} einträte. Aber sollte sie auch, wenn früher eine neue Witwe hinzukommt, ehe eine der bisherigen abgegangen ist, bald schon erforderlich werden, so wird doch voraussichtlich für geraume Zeit der Zuschuss fur jede einzelne Witwe nur wenige Thaler betragen konnen. In späterer Zukunft, z. B. nach 30 Jahren, konnte wenn wir Beispielshalber einen der extremsten Fälle annehmen, dass nemlich bis dahin gar keine Erhöhung der Pension zulässig geworden und die Zahl der Witwen auf 30 gestiegen wäre, die Grösse des Zuschusses fur eine Witwe 20 Rthl. betragen: allein dann werden wahrscheinlich von den jetzigen Witwen nur noch wenige am Leben sein.

Die Commission glaubt hier noch ein paar andere Einrichtungen, die als Mittel zur Verbesserung der Bilanz zur Sprache gebracht sind, erwähnen zu müssen, ohne jedoch einen Antrag darauf richten zu wollen.

Es ist zuvörderst in Frage gekommen, ob nicht einige Verbesserung der Bilanz dadurch erreicht werden konne, dass den künftig eintretenden ausserordentlichen Professoren nur der Anspruch auf eine geringere Witwenpension beigelegt wurde. Diese würden sonach eine zweite Klasse von Interessenten bilden, aus der sie bei ihrer Beförderung zur ordentlichen Professur von selbst in die erste hinaufrücken: die Beiträge der Mitglieder zweiter Klasse sollten dagegen ihre bisherige Grösse von 2 Louisd’or behalten. Den jetzigen ausserordentlichen Professoren sollte die Wahl gelassen werden, ob sie in der ersten Klasse bleiben oder in die zweite übertreten wollten, so jedoch, dass im letztern Fall ein Rücktritt in die erste Klasse nicht zulässig wäre, so lange sie ausserordentliche Professoren blieben.

Zu richtiger Würdigung dieses Gedankens ist zuvörderst wohl zu bedenken, dass in dem oben S. [160] aufgestellten Hauptplan die Reduction des Deficits von 17520 Rthl. auf 2963 Rthl. wesentlich von der Voraussetzung abhängt, dass die Beiträge \textit{aller} Mitglieder, der jetzigen wie der künftigen von 2 auf 3 Louisd’or erhöhet werden, und dass mithin jener Hauptplan gar nicht bestehen kann, wenn diese Voraussetzung einen wesentlichen Abgang erleidet, ohne dass dafür anderweit ein vollständiger und sicherer Ersatz eintritt. Durch diese Betrachtung wird eine sonst durch ihre Einfachheit sich empfehlende Art, die Pension der zweiten Klasse niedriger zu normiren, von selbst als unzulässig ausgeschlossen, die nemlich, dass man den Witwen zweiter Klasse nur den fixen Theil der Pension, nemlich 200 Rthl. einraume, oder sie völlig der Professorin G. gleichstellen sollte. Denn in der That ist leicht zu übersehen, dass dadurch sehr wahrscheinlich \textit{die Kasse} gar keinen Ersatz für jene Einbusse an Beiträgen erhalten, und nur die Witwen erster Klasse etwas besser gestellt werden, indem die Zusatzdividende unter eine geringere Zahl von Participanten vertheilt wurde.
%
\SourceLeaf{167}

Eher könnte als zulässig erscheinen die Einrichtung, dass für die Witwen zweiter Klasse, neben gleichmässiger Theilnahme an der Zusatzdividende, der fixe Theil der Pension niedriger als 200 Rthl. z. B. zu 150 Rthl. festgesetzt würde. Erwägt man jedoch,

dass die Einbusse an Beiträgen sogleich anfängt, sobald die zweite Klasse constituirt ist, und dann fortwährend zunimmt, je mehr neue ausserordentliche Professoren ernannt werden;

dass jetzt unter den 51 Mitgliedern der Witwenkasse 20 ausserordentliche Professoren sich befinden, und folglich, wenn auch in Zukunft ein ähnliches Verhältniss bleibt, von der im Hauptplane vorausgesetzten Beitragserhöhung ein nach und nach bis zu \(\tfrac{2}{5}\) anwachsender Theil ausbleibt; indess dagegen

der Ersatz aus eintretenden geringern Pensionirungen aller Wahrscheinlichkeit nach erst nach langer Zeit anfangen, und bei der sehr geringen Mortalität, die demjenigen Alter zukommt, in dem die Mehrzahl der ausserordentlichen Professoren zu stehen pflegt, auch, durchschnittlich, selten sein wird

so bleibt es sehr problematisch, ob die Bestimmung des festen Theils der Pension zu 150 Rthl. für die zweite Klasse zureichen würde, der Kasse auch nur den vollen Ersatz für den Verlust durch die geringern Beiträge zu gewähren. Noch viel weniger aber dürfte man eine solche Maassregel als entschieden zum \textit{Vortheil} der Kasse gereichend annehmen. [Dazu wäre man nur berechtigt, wenn man entweder die Beiträge in der zweiten Klasse eben so hoch wie in der ersten beibehielte, oder die Pension noch erheblich unter 150 Rthl. herabsetzte; allein das eine wie das andre würde so sehr wie eine Härte erscheinen, dass die Commission sich nicht dafür erklären kann.]

Eine andere Maassregel, durch welche zuweilen der Kasse einiger Vortheil zuwachsen könnte, wäre die Aufhebung der im 10. Artikel des Regulativs enthaltenen Bestimmung, nach welcher die Witwenpension durch eine Wiederverheirathung der Witwe ganz erlischt. Der Zweck dieser Verordnung kann nur gewesen sein, dass man in der Voraussetzung, solche Fälle würden öfters vorkommen, der Kasse einen Gewinn hat zuwenden wollen. Allein dieser Zweck wird so gut wie ganz verfehlt, da der Erfahrung zufolge Wiederverheirathungen der Witwen unter diesen Umständen etwas fast Unerhörtes sind. (Es ist schon in der Denkschrift bemerkt, dass in mehr als 100 Jahren nur Ein solcher Fall vorgekommen ist.) Zweckmässiger ist ohne Zweifel die bei andern Witwenkassen bestehende Einrichtung, dass die Witwenpension während eines zweiten Ehestandes nur ruhet, aber wieder auflebt, wenn die Wiederverheirathete zum zweiten Male Witwe wird. Man vergleiche die Statuten der Hof- und Civil-Diener Witwenkasse §. 25, der Prediger-Witwenkasse §. 24, der Schullehrer-Witwenkasse §. 22. Der Fall, wo der zweite Ehemann wieder ein hiesiger Professor ist, würde wohl ausgenommen werden müssen, da es unzulässig scheint, aus unsrer Witwenkasse Einer Witwe (oder Einer Familie) zwei Pensionen zu gewähren. Dagegen aber dürfte es rathsam sein, von weitern Beschränkungen der Reviviscenz Umgang zu nehmen, und namentlich die volle Professorenwitwenpension auch für den Fall wieder zuzuführen, wo die Witwe durch ihre zweite Verheirathung z. B. mit einem Prediger oder andern Staatsdiener eine Pension aus einer \textit{andern} öffentlichen Kasse erhielte. Man muss nemlich erwägen, dass von einer Abänderung des bisherigen Status nur in so weit eine Wirkung erwartet werden kann, als die Abänderung nicht wieder durch Ausnahme-Verfügungen aufgehoben ist. Dass übrigens in dem Falle, wo aus der ersten Ehe Kinder unter 20 Jahren vorhanden sind, die Waisenpension auch während der zweiten Ehe in demselben Maasse wie bisher fortdauern musste, versteht sich von selbst.

\Needspace{5\baselineskip}
\pdfbookmark[2]{Note zum Commissionsberichte.}{orig-witwen-iii-note}
\begin{center}\textit{Note zum Commissionsberichte.}\end{center}
\noindent\hspace*{\parindent}Wenn die Ausdrücke Bilanz und Deficit in Beziehung auf das Finanzbudget eines Staats gebraucht werden, so versteht man unter ersterer die Vergleichung der Ausgaben und Einnahmen, wie sie für Ein Jahr, oder für eine kleine Anzahl von Jahren, die eine Finanzperiode bilden, nach präsumtiver Veran%
%
\SourceLeaf{168}schlagung erwartet werden, und unter Deficit den Unterschied, wenn für die Ausgabe eine grössere Summe sich ergibt, als für die Einnahme. In einem solchen Zusammenhange sind Überschüsse und Deficit einander gerade entgegengesetzt, und das eine schliesst das andre von selbst aus.

Von einer solchen Rechnung unterscheidet sich diejenige, welche in der zweiten Abtheilung der Denkschrift fur die Witwenkasse geführt ist, in zwei wesentlichen Stücken.

1) Die letztere vergleicht nicht die Ausgaben und Einnahmen für Ein Jahr, oder für einige Jahre, sondern umfasst beide für die ganze unbegrenzte Zukunft, so weit und so genau, als es möglich ist, dieselbe im Voraus zu veranschlagen.

2) Sie summirt nicht die Gelder selbst, in der Grösse wie sie werden verausgabt oder vereinnahmt werden (was auch wegen der Unbegrenztheit ohne Sinn sein würde), sondern deren nach bestimmtem Zinsfuss auf den Anfangszeitpunkt discontirte oder reducirte Werthe. In diesem Sinne lässt sich auch eine ohne Begrenzung fortlaufende Reihe von Ausgaben oder Einnahmen doch zu einem bestimmten endlichen Resultate summiren, und diese Möglichkeit leuchtet leicht ein, wenn man bedenkt, dass eine Geldsumme durch Discontirung für einen sehr langen Zeitraum ganz enorm zusammenschmilzt, wie z. B. eine nach 422 Jahren zu leistende Zahlung von 7000 Rthl. nach dem Zinsfusse von \(3\tfrac{1}{2}\) Procent jetzt nur den Werth von \textit{einem Pfennig} hat. Noch leichter kommt man zu demselben Resultate durch die Erwägung, dass der jetzige Geldwerth einer ohne Aufhören jährlich in gleicher Grösse zu leistenden Zahlung nichts anderes ist, als die Kapitalsumme, welche nach dem gewählten Zinsfusse jährlich einen eben so grossen Zins abwirft.

Es ist nun zwar schon von selbst klar, dass wenn nach den factischen Grundlagen einer solchen Rechnung die Ausgaben in späterer Zeit grösser sein werden als jetzt. die ausser den Kapitalzinsen aber noch Statt findenden Einnahmen hingegen in der Rechnung nicht als steigend angenommen werden dürfen, das Resultat der Rechnung ein Deficit sein wird, falls jetzt Einnahme gegen Ausgabe keinen Überschuss gibt. Allein es lässt sich nicht ohne Weiteres umgekehrt behaupten, dass wenn jetzt Überschüsse von der Einnahme gegen die Ausgabe Statt finden, \textit{kein} Deficit in der Totalrechnung sein werde, denn dazu wird nicht nur das Dasein von Überschüssen sondern eine hinlängliche Grösse derselben erfordert. Hat eine richtige Total-Bilanz-Rechnung als Endresultat ein Deficit ergeben, so steht dadurch fest, dass die jetzigen jährlichen Überschüsse zu klein sind, um die in späterer Zeit bevorstehenden Ausfälle zu decken. Die richtige Rechnung hat die gegenwärtigen zeitweiligen Überschüsse schon als Bestandtheile der Bilanz mit berücksichtigt, und dieselben dürfen der Anstalt nicht \textit{zweimal} in Einnahme gestellt werden.

Eben so falsch, wie die Einbildung, dass jetzige zeitweilige Überschüsse ein jetzt vorhandenes Deficit vermindern werden, ist die Vorstellung, dass dies Deficit dann getilgt sein werde, sobald das Vermögen eine dem Betrage des Deficits gleichkommende Vergrösserung erhalten habe. Ein solcher Schluss ist nur in dem einzigen Falle zulässig, wenn die Vergrösserung des Vermögens \textit{sogleich} und zwar durch \textit{fremde} in der Bilanz nicht schon enthaltene Zuflüsse bewirkt wird. Gesetzt z. B. das Vermögen der Witwenkasse habe sich nach 20 Jahren (etwa theilweise unter Mitwirkung von neuen Zuflüssen die aber nicht fortdauernder Art wären) um 17520 Rthl. vergrössert, so wird dann alsdann doch das Deficit nicht gehoben sein, sondern es kann dann möglicherweise grösser sein als jetzt. Die Bilanz am 1. Oct. 1865 wird nemlich hervorgehen aus Vergleichung des dann vorhandenen Kassenvermögens mit dem auf \textit{diesen} Zeitpunkt discontirten Betrage aller von da an bevorstehenden Ausgaben, welcher Betrag viel grösser sein wird, als der ähnliche Betrag für den 1. Oct. 1845, und zwar aus dem einfachen Grunde, weil 1865 der Zeitpunkt der viel grössern jährlichen Ausgaben so viel näher gerückt sein wird, ja höchst wahrscheinlich diese alsdann schon in bedeutendem Maasse eingetreten sein werden.
%
\SourceLeaf{169}
\Needspace{9\baselineskip}
\pdfbookmark[1]{[IV.] Bilanz zwischen den Verpflichtungen und den Mitteln der Professoren-Witwenkasse zu Göttingen.}{orig-witwen-iv}
\begin{center}
[IV.]\par\medskip
\textit{Bilanz zwischen den Verpflichtungen und den Mitteln der Professoren-Witwenkasse zu Göttingen.}
\end{center}
\noindent\hspace*{\parindent}In Folge des von der Universitäts-Kirchendeputation vor einigen Monaten mir eröffneten Wunsches habe ich mich der neuen Berechnung der Bilanz der Professoren-Witwenkasse unterzogen und diese Arbeit jetzt vollendet. Ich werde meinen Bericht darüber so anordnen, dass ich zuerst die nöthigen allgemeinen Erläuterungen vorausschicke; hiernächst die Bilanzrechnung selbst in einer concisen leicht übersichtlichen Form aufstelle; sodann die einzelnen Posten der Rechnung näher erortere, und endlich die Vorschläge fur die nächst bevorstehende Periode daran knupfe.
\begin{center}\rule{.26\textwidth}{.3pt}\end{center}
\noindent\hspace*{\parindent}Die Bilanzaufstellung für ein solches Institut wie unsre Witwenkasse muss sich offenbar auf einen bestimmten \textit{Zeitpunkt} beziehen. Dass ich dafür diesmal den 1. October 1851 gewählt habe, wird keiner weitläuftigen Rechtfertigung bedürfen. Die erste Bilanzrechnung war für den 1. October 1845 gestellt gewesen: aus nahe liegenden Gründen muss die Zwischenzeit zwischen zwei auf einander folgenden Prufungen eine volle Anzahl von Jahren umfassen, um das Resultat reiner hervortreten zu lassen: endlich, wenn in Folge der neuen Prüfung eine Modification der bisherigen Punktationen als angemessen erscheinen sollte, so wird man bei dem Beschluss offenbar viel lieber sich auf den neuesten Zustand stutzen wollen, als auf denjenigen, welcher vor einem Jahre Statt gefunden hat. Die jetzigen Statuten schreiben zwar aller funf Jahre eine neue Revision vor: allein der Zeitpunkt, wo die Aufforderung an mich gelangte, liess eine andere Wahl nicht mehr zu; auch ist durch diese Erstreckung des funfjährigen Zeitraumes auf einen sechsjährigen nicht nur nichts verloren, sondern vielmehr eine noch etwas entschiedenere Auspragung der Zustandsänderung gewonnen.

Das Wesen der ganzen Bilanzrechnung der jetzigen wie der von 1845, besteht darin, dass nicht fur das nächste Jahr und nicht fur einige Jahre, sondern fur alle Zukunft, einerseits die Obliegenheiten des Instituts, andererseits seine Hülfsmittel auf den äquivalirenden Capitalwerth zurückgeführt werden. Nur auf diesem Wege ist es möglich, einer Anstalt, die nur zum kleinsten Theile auf Beiträge, und dem grössten Theile nach auf ihren Vermogensbesitz basirt, und in den letzten Decennien an Theilnehmerzahl so sehr vergrössert ist, die Haltbarkeit für alle Zukunft zu sichern.

Obgleich diesmal eben so wie 1845 alle Rechnungen doppelt geführt sind, nemlich nach dem Zinsfuss von \(3\tfrac{1}{2}\) und nach dem von 4 Procent, so habe ich es doch fur hinreichend gehalten, hier nur die Resultate nach ersterem aufzuführen. Ein Theil des Vermögens trägt wirklich nur \(3\tfrac{1}{2}\) Procent; von einem andern jetzt hoher verzinsbaren Theile ist eine Zinsherabsetzung in nicht zu grosser Ferne nicht unwahrscheinlich: jedenfalls aber ist eine Forderung der Vorsicht, bei derartigen Rechnungen immer einen etwas niedrigern Zinsfuss zum Grunde zu legen, als dermalen gangbar ist.

Als Mortalitätstafeln, so weit die Rechnungen davon abhängig sind, habe ich auch diesmal die von \textsc{Brune} benutzt, die zuverlässigsten, die überhaupt vorhanden sind.

Diejenigen Rechnungselemente, welche nur aus den bei der Witwenkasse selbst gemachten Erfahrungen abgeleitet werden können, und also an Zuverlässigkeit gewinnen, wenn diese Erfahrungen einen grössern Zeitraum umfassen, habe ich fur die jetzige Bilanzrechnung sämmtlich neu bestimmt, indem ich die fruhern Erfahrungen mit den neu hinzugekommenen verknüpfte. Bei den einzelnen Positionen wird dies näher angegeben werden.

Endlich bemerke ich noch, dass bei allen Geldangaben Goldwährung zu verstehen ist, und dass die Originalrechnungen zwar durchgehends auf Bruchtheile des Thalers genau gefuhrt, diese Bruchtheile aber in gegenwärtigem Auszuge weggelassen sind. Aus diesem Umstande hat man einige scheinbare kleine Dis%
%
\SourceLeaf{170}cordanzen bei den angesetzten Summationen zu erklären, die hin und wieder eine oder ein Paar Einheiten betragen können.

\Needspace{210pt}
\begin{center}
\textit{Bilanzrechnung der Witwenkasse für 1. October 1851.}\par\smallskip
\footnotesize\setlength{\tabcolsep}{1pt}
\begin{minipage}[t]{.48\linewidth}
\centering
Schuld.\par
\begin{tabular}{l r}
&Thaler\\
\shortstack[l]{Capitalwerth des festen\\Theils der Pensionen}&\\
\shortstack[l]{1. für die jetzt vorhandenen\\Witwen . .}&28786\\
\shortstack[l]{2. fur Witwen und Waisen\\der jetzigen Genossen\\. . . . . . . . . . . . . . . . . . .}&58463\\
\shortstack[l]{3. für Witwen und Waisen\\der künftig beitretenden\\Genossen . . . . . . . . . . . .}&40712\\
\shortstack[l]{4. Capitalwerth des beweglichen\\Theils der Pensionen nach\\jetziger Normirung . .}&25715\\
\shortstack[l]{5. Capitalwerth der sonstigen\\Ausgaben . . .}&12907\\\cline{1-2}
\multicolumn{1}{r}{Summa Thaler}&166581
\end{tabular}
\end{minipage}\hfill\vrule\hfill
\begin{minipage}[t]{.48\linewidth}
\centering
Gut.\par
\begin{tabular}{l r}
&Thaler\\
Capitalwerth&\\
\shortstack[l]{6. des Ertrags der Apotheke\\. . . . . . . . .}&28571\\
\shortstack[l]{7. der Beiträge der jetzigen\\Genossen . . .}&8961\\
\shortstack[l]{8. der Beiträge aller künftig\\eintretenden Genossen\\. . . . . . . . . . . . . . . . . . .}&13596\\
\shortstack[l]{9. Geldvermögen der\\Witwenkasse . . . . . .}&122290\\\cline{1-2}
\multicolumn{1}{r}{Summa Thaler}&173419
\end{tabular}\par\medskip
Das Resultat der Bilanzrechnung ist also ein \textit{Überschuss} von 6837 Thalern.
\end{minipage}
\end{center}
\noindent\hspace*{\parindent}Die einzelnen Positionen der vorstehenden Bilanzrechnung begleite ich mit folgenden nähern Erörterungen.

Zu (1). Der Capitalwerth der Witwenpensionen für sämmtliche 15 jetzt vorhandene Witwen nach dem festen Bestandtheile (zu 200 Thaler fur jede) ist die Summe der jetzigen Capitalwerthe dieser Pensionen für jede einzelne Witwe nach ihrem Lebensalter berechnet, mit Berücksichtigung eventueller Waisenpensionen, wo minorenne Kinder jetzt vorhanden sind. Ich setze diese Werthe einzeln hieher: die Witwen sind numerirt nach der vollständigen Reihenfolge seit Stiftung der Anstalt.
\begin{center}
\footnotesize\setlength{\tabcolsep}{3pt}
\begin{tabular}{r|l|r l||r|l|r l||r|l|r l}
31&\textsc{Sch.}&1066&Thaler&55&H.&1834&Thaler&65&H.&2003&Thaler\\
44&F.&1622&&58&G.&2730&&66&H.&1172&\\
50&H.&2849&&59&W.&1862&&68&M.&2923&\\
52&P.&1479&&62&B.&1003&&69&D.&2897&\\
53&M.&1812&&63&G.&1309&&70&L.&2224&
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}Die Zahlen (2) und (7) sind durch folgendes Verfahren ermittelt, dessen Rechtfertigung in der Denkschrift von 1845 zu finden ist. Unter den 53 Mitgliedern, welche gegenwärtig die Genossenschaft ausmachen, sind zur Zeit 47 verheirathet. Für jedes derselben ist, nach Massgabe des Alters des Mannes und der Frau, der jetzige Capitalwerth sowohl der vom erstern zu leistenden Beiträge (zu 15 Thaler jährlich), als der der letztern im Fall des Überlebens zu Theil werdenden Witwenpension nach ihrem festen Theile (zu 200 Thaler) berechnet. So verstanden, ergibt sich die Summe der Beiträge zu 7947 Thaler, die Summe der Pensionen zu 45364 Thaler. Um die 6 jetzt unverheiratheten Mitglieder mit zu berücksichtigen, werden diese Zahlen mit \(\tfrac{53}{47}\) multiplicirt, woraus die Beiträge \(=8961\) Thaler, und die Pensionen \(=51155\) Thaler hervorgehen: erstere Zahl ist obige Position (7). Letztere, der Waisenpension wegen um \(\tfrac{1}{7}\) vergrössert, ergibt 58463 Thaler, die Position (2).

Die Rechtfertigung der Annahme des Bruches \(\tfrac{1}{7}\) für die Waisenpensionen, anstatt des 1845 angewandten Bruches \(\tfrac{1}{6}\), wird bei der Nachweisung der Positionen (3) und (8) gegeben werden.

Ich setze noch die Resultate obiger Rechnung für die einzelnen 47 verheiratheten Mitglieder hieher. Die Numerirung ist die Reihenfolge des Eintritts in die Anstalt; die Zahlen der dritten Columne sind die Beiträge, die der vierten die Pensionen.
%
\SourceLeaf{171}
\begin{center}
\footnotesize\setlength{\tabcolsep}{2pt}
\begin{tabular}{r|l|r|r||r|l|r|r||r|l|r|r}
135&O.&102 Thl.&1179 Thl.&170&R.&124 Thl.&1261 Thl.&199&F.&167 Thl.&937 Thl.\\
138&C.&82&1402&171&C.&132&955&200&L.&211&748\\
139&U.&137&730&173&F.&168&931&201&W.&194&749\\
140&H.&134&1199&174&H.&163&1354&202&M.&201&991\\
141&L.&113&833&175&R.&195&996&203&B.&167&751\\
147&R.&133&1188&176&L.&190&1122&204&E.&201&697\\
149&G.&127&1439&177&W.&176&936&205&H.&195&790\\
151&O.&173&870&180&T.&177&887&206&H.&188&854\\
153&B.&154&1271&185&W.&198&919&207&W.&200&783\\
155&K.&145&727&186&H.&169&1134&208&E.&175&1278\\
156&v. S.&146&662&187&W.&180&748&209&B.&154&1051\\
160&H.&161&1173&189&H.&172&953&211&S.&195&1164\\
161&B.&156&682&192&R.&188&782&212&T.&181&895\\
164&W.&159&1155&193&G.&206&896&213&W.&200&811\\
167&S.&190&835&195&D.&191&822&214&B.&188&915\\
169&Z.&180&943&196&B.&207&968&&&&
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}Zum Verständniss der Positionen (3) und (8) dient Folgendes. Das älteste der jetzigen Mitglieder hat die Numerirung 135: die ersten 134 sind sämmtlich verstorben oder auf andere Weise ausgeschieden. Für jedes dieser 134 ausgeschiedenen Mitglieder ist berechnet: der Betrag der von demselben geleisteten Beiträge, und, wo Hinterbliebene Pensionen erhalten haben, der Betrag der Witwenpensionen und der Waisenpensionen. Alle diese Zahlungen sind aber nicht nach ihrer wirklichen Grösse in Ansatz gebracht, sondern nach den gegenwärtig bestehenden Sätzen, nemlich 15 Thaler für jährlichen Beitrag, und 200 Thaler als jetziger Betrag der festen Pension: ausserdem aber sind sämmtliche gezahlten oder empfangenen Gelder durch Discontirung auf das Zeitmoment des Eintritts des betreffenden Mitgliedes reducirt. Rücksichtlich der Modificationen, welche an diese Rechnungen noch angebracht werden mussten bei denjenigen, aus diesen 134 Mitgliedern, von welchen die Witwen noch am Leben sind, beziehe ich mich auf meine Denkschrift von 1845.

So verstanden, beträgt für alle diese 134 Mitglieder
\begin{center}
\begin{tabular}{l r l}
die Summe aller Beiträge . . . . . .&25506&Thaler\\
die Summe aller Witwenpensionen&66771&,,\\
die Summe aller Waisenpensionen&9604&,,
\end{tabular}
\end{center}
\noindent woraus sich die Durchschnittswerthe ergeben: für die Beiträge 190,35 Thaler, für die Witwenpensionen 498,29 Thaler, für die Waisenpensionen 71,67 Thaler. Im Jahr 1845, wo die bis dahin ausgeschiedenen Mitglieder sich in ununterbrochener Folge nur bis zu Nr. 108 erstreckten, hatte ich für diese eine ganz ähnliche Rechnung ausgeführt, welche für die Durchschnittswerthe, wenn sie in dieselbe Form gebracht werden, ergeben hatte: 193,18 Thaler; 503,08 Thaler; 81,07 Thaler. Man erkennt hieraus mit Befriedigung, dass die bisherigen Erfahrungen sich schon sehr wohl zur Feststellung von Durchschnittswerthen eignen, und darin der Abschätzung der künftigen Bedürfnisse eine werthvolle Grundlage geben. Nach dem neuen Resultate ist das Verhältniss der Waisenpension zur Witwenpension durchschnittlich sehr nahe \(\tfrac{1}{7}\), welches zur Feststellung der Position (2) benutzt ist (man vergl. S. [165] am Schluss).

Da nun ferner den allmähligen Leistungen jedes neu eintretenden Mitgliedes einerseits, und den Pensionsbezügen durch seine Relicten andererseits, die Summen 190,35 und 569,96 Thaler, im Zeitpunkte des Eintritts einmal in die Kasse eingezahlt und resp. aus derselben ausgezahlt, nach den Durchschnittswerthen äquivaliren: so brauchte man, wenn jedes Jahr Ein neues Mitglied einträte, nur diese beiden Zahlungen jedes Jahr wiederholt zu denken, und sie nun zu capitalisiren, d. i. ein für allemal der Kasse theils die Capitalsumme 5439 Thaler als Einnahme zuzuweisen, theils die andern 16285 Thaler als Ausgabe anzurechnen, um den Verpflichtungen und Berechtigungen aller künftig beitretenden Mitglieder Rechnung zu tragen. Diese Summen müssen nun aber noch mit derjenigen Ziffer multiplicirt werden, welche die Durch%
%
\SourceLeaf{172}schnittszahl der jährlich neu beitretenden Mitglieder ausdrückt. In der Denkschrift von 1845 habe ich dafür \(2\tfrac{1}{2}\) angenommen, ohne zu verschweigen, dass dieses Element ein sehr ungewisses ist: alles wohl erwogen, habe ich dieselbe Ziffer auch diesmal beibehalten zu müssen geglaubt, und so haben sich die in der Bilanzrechnung angesetzten Positionen (8) und (3) ergeben.

Die Position (4) ist die capitalisirte jährliche Ausgabe von 900 Thalern, wovon der bewegliche Theil der Witwenpension zu bestreiten ist. Diese Summe wird unter alle berechtigten Witwen zu gleichen Theilen vertheilt, wenn deren Anzahl 18 oder mehr beträgt; ist die Anzahl kleiner, so erhält jede 50 Thaler. Es erhellet hieraus, dass im letztern Falle (der auch in diesem Augenblick Statt findet) die Kasse eine Ersparniss macht, welche in der Bilanz nicht mit berechnet ist, und für etwas längere Zeit auch gar nicht im Voraus berechnet werden kann: jedenfalls aber ist diess nur ein vorübergehender Vortheil, welcher in späterer Zeit, wenn die Folgen der jetzigen grossen Ausdehnung der Genossenschaft sich erst entwickelt haben werden, selten oder vielleicht niemals wieder vorkommen wird.

Als Durchschnittswerthe der Nebenausgaben habe ich angenommen
\begin{center}
\small\setlength{\tabcolsep}{2pt}
\begin{tabular}{r r l r l r l p{196pt}}
&28&Thl.&4&Ggr&—&Pf.&für Processkosten, soweit sie nicht erstattet,\\
&61&,,&8&,,&9&,,&für Baukosten\\
&133&,,&9&,,&5&,,&für Rechnungsführung und Copialien\\
&136&,,&6&,,&3&,,&für Verluste\\
Zusammen&359&Thl.&4&Ggr.&5&Pf.&
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}Diese Ansätze gründen sich auf die Erfahrungen der letzten 21 oder 20 Jahre. Bei der Rechnung von 1845 hatten nur Erfahrungen von 15 oder 14 Jahren zum Grunde gelegt werden können, welche die Totalsumme 323 Thl. 13 Ggr. ergeben hatten. Die erstere Zahl, capitalisirt, erbringt 10262 Thl. 10 Ggr. Dieser Betrag unter Zufügung von 2644 Thl. 4 Ggr. (als mittlern Werthe des unproductiven Vermögenstheils nach 17jährigem Durchschnitt) bildet die Position (5). Für die letztere Zahl war übrigens in der Rechnung von 1845 nach 11jährigem Durchschnitt der nahe gleiche Werth 2635 Thl. 18 Ggr. 4 Pf. angenommen worden.

Die Position (6) entsteht aus der Capitalisirung der jährlichen Einnahme aus dem Pachtzins der Universitäts-Apotheke (1000 Thaler).

Die Position (9) bedarf auch noch einiger Erläuterungen. In der Jahresrechnung für 1850—1851 ist das Geldvermögen der Kasse für den 1. Julius 1851 zu 125076 Thl. 1 Ggr. 11 Pf. angesetzt, wovon die verzinslichen Capitale 123372 Thl. 2 Ggr. 7 Pf. ausmachen; das übrige besteht in dem baaren Geldvorrath, den Rückständen, und einem dem Universitätsapotheker bewilligten unverzinslichen Vorschuss. Die Capitale sind etwa zur Hälfte bei Privatschuldnern hypothekarisch, die übrigen in unkündbaren Staatspapieren angelegt, und diese letztern sind in der neuesten Jahresrechnung (eben so wie schon in mehrern vorhergehenden) schlechthin nach dem Nominalwerthe in Ansatz gebracht. Im Jahre 1845 waren hingegen diese Ansätze nach den Ankaufpreisen gemacht, und ich habe in meiner damaligen Rechnung dieselben ungeändert beibehalten, weil damals die Schwankungen in dem Werthe der Staatspapiere viel geringer waren, als seit den letzten 3 bis 4 Jahren. Jetzt, wo ein beträchtlicher Theil der zum Vermögen der Witwenkasse gehörenden Staatspapiere so sehr tief unter dem Nennwerthe steht, halte ich für nothwendig, in der Bilanzrechnung die Papiere nach dem zeitigen wirklichen Werthe, wie sie sich realisiren lassen, zu evaluiren. Ich habe dazu die Börsencourse in Frankfurt und Hannover vom 1. October angewandt, weil doch ein bestimmtes Datum gewählt werden musste. Es sind die folgenden
\begin{center}
\footnotesize\setlength{\tabcolsep}{2pt}
\begin{tabular}{l r|l r}
Oesterreichische \(4\tfrac{1}{2}\) Metalliques . .&\(67\tfrac{1}{8}\)&Hannoversche 5 Proc. . . .&\(104\tfrac{1}{2}\)\\
— \(4\tfrac{1}{2}\) bei Goll . . . .&\(69\tfrac{3}{4}\)&— 4 Proc. . . .&102\\
— \(4\tfrac{1}{2}\) bei Bethmann&\(71\tfrac{3}{4}\)&— \(3\tfrac{1}{2}\) Courant&\(98\tfrac{1}{4}\)\\
Badensche \(3\tfrac{1}{2}\) . . . . . . . . . . . . . .&\(87\tfrac{3}{4}\)&— \(3\tfrac{1}{2}\) Gold . .&\(97\tfrac{3}{4}\)
\end{tabular}
\end{center}
%
\SourceLeaf{173}\noindent\hspace*{\parindent}Den Goldcours habe ich angenommen 1 Louisd’or \(=\) 9 fl. 38 kr. und \(=5\tfrac{1}{2}\) Thaler Courant. Theilweise sind übrigens die Course seitdem noch etwas, obwohl nur wenig, gewichen.

Das Resultat dieser Reductionen ist, dass dieselben verzinslichen Capitale, welche nach dem Nennwerthe zu 123372 Thaler angesetzt sind, nach dem zeitigen Börsencourswerthe nur 119044 Thl. 23 Ggr. erbringen, welcher Summe ich noch diejenigen 800 Thaler zusetze, für welche das vormals Müllersche Haus verkauft ist. So stellt sich unter Beifügung der andern Posten (baarer Geldvorrath u. s. w.) das Geldvermögen der Witwenkasse für den 1. Julius 1851 auf
\begin{center}121548 Thaler 22 Ggr.\end{center}
\noindent\hspace*{\parindent}Um, so weit ich dazu im Stande bin, die Reduction auf den 1. October 1851 abzuschätzen, ziehe ich von dieser Summe ab die auf Michaelis fällig gewordenen Witwenpensionen mit . 1787 Thl. 12 Ggr. und setze hinzu
\begin{center}
\small\setlength{\tabcolsep}{2pt}
\begin{tabular}{l r l r l}
\shortstack[l]{den Betrag der Beiträge für das Jahr 1850 bis 1851\\. . . . . . . . . . . . . . . . . . . . . .}&780&,,&&\\
\shortstack[l]{den halbjährigen Pachtzins für die Apotheke\\. . . . . . . . . . . . . . . . . . . . . . . . . . .}&500&,,&&\\
\shortstack[l]{und einen vierteljährigen Betrag der Zinseinnahme,\\unter Zugrundelegung der letztjährigen mit Abzug\\der Einziehungskosten . . . . . . . . . . . . . . . . . . . . . .}&1248&,,&10&,,
\end{tabular}
\end{center}
\noindent woraus dann obige Position (9) hervorgeht.

\begin{center}\rule{.28\linewidth}{.3pt}\end{center}

In Erwägung des bedeutenden Plus, mit welchem die Bilanzrechnung abschliesst, erscheint eine Erhöhung der Pension für die nächst bevorstehende Periode als zulässig, und über die Grösse der Erhöhung habe ich Folgendes zu bemerken.

Wenn die Frage aufgestellt wird, um wie viel unter Beibehaltung aller übrigen Einrichtungen der bewegliche Theil der Witwenpension erhöhet werden muss, damit in der Bilanz Debet und Credit zur vollkommenen Gleichheit gebracht werden, so findet sich durch eine leichte Rechnung diese Erhöhung \(=\) 13 Thl. 7 Ggr. Wählt man eine kleinere Erhöhung, so schliesst die veränderte Bilanz noch immer mit einem Plus ab, mit einem Minus hingegen, wenn eine grössere Erhöhung angenommen wird. Wurde also der bewegliche Theil der Pension von jetzt an auf 60 Thaler normirt, so dass jede der daran berechtigten Witwen zusammen 260 Thaler erhielte, so lange deren Anzahl nicht 18 überschreitet, im entgegengesetzten Falle hingegen neben dem festen Theil zu 200 Thaler noch den betreffenden Antheil an der Totalsumme 1080 Thaler, so würde die auf gleiche Art wie oben geführte Bilanzrechnung noch mit einem Plus von 1695 Thalern abschliessen. Man hat also zu dieser Maassregel nicht nur vollkommene Berechtigung, sondern auch die Aussicht, dass nach wenigen Jahren eine abermalige Erhöhung wird Statt finden können, insofern keine \textit{grosse} Verluste eintreten, der Genuss höhern Zinsfusses noch fortdauert, und bei der jetzt nicht erreichten Anzahl der Witwen 18 von der in Rechnung gebrachten jährlichen Summe vorerst jährlich etwas erübrigt wird.

Mit einem Minus von 877 Thalern hingegen würde die Bilanz abschliessen, wenn die Erhöhung auf 15 Thaler, und mit einem Minus von 3448 Thalern, wenn dieselbe auf 20 Thaler festgesetzt würde. Ein so geringes Minus, wie das im erstern Falle sich ergebende, würde aus den eben angeführten Gründen schon nach kurzer Zeit sich ausgleichen, und daher die Normirung des beweglichen Theils der Pension auf 65 Thaler (folglich bei mehr als 18 Witwen Vertheilung der Summe von 1170 Thalern) an sich gar kein Bedenken haben: vielleicht aber würde man nicht gern von dem bisher immer beobachteten Gebrauch abweichen wollen, wonach die halbjährige Pensionssumme stets eine ganze Anzahl Pistolen betragen hat (welche kleine Bequemlichkeit allerdings von selbst wegfallen wird, sobald die Anzahl der Witwen über 18 gestiegen ist). Schon jetzt aber den beweglichen Theil auf 70 Thaler zu setzen, würde ich schon des
%
\SourceLeaf{174}Princips wegen nicht für gerathen halten, wenn ich auch unter den jetzigen günstigen Umständen gern die Hoffnung theile, dass das Minus von 3448 Thalern schon in den nächsten Jahren sich bedeutend vermindern würde.

\medskip
Ich glaube im Vorstehenden der Universitäts-Kirchendeputation das hinlängliche Material zusammengebracht zu haben, wonach mit bewusster Sicherheit ein Beschluss gefasst werden kann, bin aber gern zu weitern Erläuterungen bereit, wenn solche für nöthig gehalten werden sollten.

Göttingen den 19. October 1851.\hfill C. F. \textsc{Gauss}.
\begin{center}\rule{.28\linewidth}{.3pt}\end{center}

\Needspace{75pt}
\pdfbookmark[1]{Berechnung der Mittelwerthe der Beiträge und Pensionen}{orig-witwen-mittelwerthe}
\begin{center}[\textit{Berechnung der Mittelwerthe der Beiträge und Pensionen.}\end{center}
\noindent\hspace*{\parindent}Die Anzahl der in ununterbrochener Reihenfolge nach der Numerirung ihrer Beitrittszeit bis zum 1. October 1851 verstorbenen oder auf andere Weise aus der Professoren-Witwenkasse ausgeschiedenen Mitglieder beträgt 134. Für jedes dieser 134 ausgeschiedenen Mitglieder ist in folgender Tabelle zusammengestellt: das Jahr an dessen 1. Oct. (und nur ausnahmsweise an dessen 1. Apr. bei Nr. 134) der Beitritt erfolgte, die Anzahl der Jahre und Monate, während welcher die Beiträge oder die Witwen und Waisenpensionen ein- oder ausgezahlt wurden, ebenso diejenigen welche vergingen bis zu dem Zeitpunkte von wo an die Pension gerechnet wird. Aus diesen Daten sind die in den daneben stehenden Spalten enthaltenen Werthe bestimmt, welche im Zeitpunkte des Eintritts für den Zinsfuss von \(3\tfrac{1}{2}\) Proc. und 4 Proc. den jährlich mit 10 Thl. eingezahlten Beiträgen und den mit 250 Thl. ausgezahlten Witwen- und Waisenpensionen gleichkommen. Die Ansätze zu 10 Thl. und 250 Thl. sind von \textsc{Gauss} wohl deshalb gewählt, weil hierfür schon der grösste Theil der Tafel im Jahre 1845 berechnet war. Für die am 1. Oct. 1851 noch lebenden Witwen der Mitglieder Nr. 86. 103. 104. 109. 112. 114. 122 und 134 ist der Capitalwerth derjenigen Pensionsbezüge die nach jenem Zeitpunkte noch erfolgen mussten, mit Zuhülfenahme der \textsc{Brune}’schen Sterblichkeitstafeln bestimmt und unter der Voraussetzung dass die Zahlung am Ende jedes Jahres aber nur bis zum Schluss des Sterbemonats erfolgt. Die aus dieser Zusammenstellung sich unmittelbar ergebenden mittleren Capitalwerthe der Beiträge und Pensionen sind in der Bilanzrechnung von 1851 benutzt und zwar nachdem durch Multiplication mit einem Correctionsfactor der Umstand berücksichtigt ist, dass die Pensionen nicht jährlich sondern halbjährlich gezahlt werden. Für die Waisenpensionen ist hier angenommen, dass sie bis zum Schlusse des Monats galten, in welchem das 20\textsuperscript{ste} Lebensjahr des Kindes vollendet wurde.

Die handschriftliche Tafel enthält keine Überschrift der einzelnen Spalten wie hier der Abdruck.]
%
\clearpage
\SourceLeaf{175}
\begin{center}
\fontsize{7.2}{9.3}\selectfont\setlength{\tabcolsep}{1pt}
\begin{adjustbox}{max width=\linewidth}\begin{tabular}{|r|r|l|r|r|r|r|r|r|r|r|r|r|r|}
\hline
\shortstack{Nr.\\des\\Mitgl.}&\shortstack{Nr.\\der\\Witwe}&Name&\shortstack{Jahr\\des\\Eintr.}&\shortstack{Beitrag\\gez.}&Witwe&Waise&\shortstack{Anf.\\der\\Pens.\\nach\\Eintr.}&\multicolumn{6}{c|}{\shortstack{Auf die Zeit des Eintritts nach dem\\Zinsfuss von \(3\tfrac{1}{2}\) Proc.\qquad von 4 Proc. discontirte}}\\
&&&&J. M.&J. M.&J. M.&J. M.&Beiträge&Witw.P&Wais.P&Beiträge&Witw.P&Wais.P\\\hline
1&16&Gebauer&1742&30&5. 9&&30. 9&183.92&391.82&&172.92&333.20&\\
2&1&Treuer&1742&0&18. 7&&0. 5&0&3325.27&&0&3181.63&\\
3&&Gesner&1742&18&&&&131.90&&&126.59&&\\
4&&Hollmann&1742&39&&&&211.02&&&195.84&&\\
5&&Heumann&1742&18&&&&131.90&&&126.59&&\\
6&&Crusius&1742&4&&&&36.73&&&36.30&&\\
7&&Oporin&1742&10&&&&83.17&&&81.11&&\\
8&2&Reinharth&1742&0&1. 6&&1&0&346.14&&0&342.26&\\
9&5&Kohler&1742&12&23. 8&&12. 9&96.63&2565.58&&93.85&2292.07&\\
10&18&Richter&1742&30&7&&31&183.92&526.20&&172.92&444.85&\\[3pt]
11&&v. Haller&1742&2&&&&19.00&&&18.86&&\\
12&&v. Segner&1742&12&&&&96.63&&&93.85&&\\
13&11&Feuerlein&1742&23&6. 8&&24&156.20&640.78&&148.57&560.68&\\
14&20&Ayrer&1742&31&24&&32&187.36&1335.21&&175.88&1086.57&\\
15&3&Penther&1742&7&52&&7. 3&61.14&4631.51&&60.02&4091.28&\\
16&&Kahle&1742&5&&&&45.15&&&44.52&&\\
17&8&Brendel&1742&15&24. 7&&15. 9&115.17&2371.13&&111.18&2084.67&\\
18&&Wähner&1742&17&&&&126.51&&&121.66&&\\
19&&Ribov&1742&16&&&&120.94&&&116.52&&\\
20&&Böhmer&1742&54&&&&241.13&&&219.93&&\\[3pt]
21&&Claproth&1742&5&&&&45.15&&&44.52&&\\
22&4&Kortholt&1742&9&&15. 3&9&76.08&&2139.12&74.35&&1976.36\\
23&6&Wahl&1743&11&14. 2&&12. 3&90.02&1807.60&&87.60&1647.63&\\
24&7&v. Mosheim&1747&7&25.11&&8. 9&61.14&3118.70&&60.02&2829.65&\\
25&&Pütter&1747&60&&&&249.45&&&226.23&&\\
26&27&Michaelis&1751&39&16. 2&&40. 3&211.02&762.94&&195.84&605.26&\\
27&14&Achenwall&1751&20&&18. 5&21. 0&142.12&&1627.44&135.90&&1410.52\\
28&&Weber, A.&1751&11&&&&90.02&&&87.60&&\\
29&&Förtsch&1751&21&&&&146.98&&&140.29&&\\
30&9&Mayer, Tob.&1751&10&18. 2&&10. 9&83.17&2293.04&&81.11&2089.04&\\[3pt]
31&10&Röderer&1751&11&&13. 0&12&90.02&&1704.54&87.60&&1559.24\\
32&19&Vogel&1754&19&33.10&&20&137.10&2468.73&&131.34&2095.65&\\
33&24&Walch&1755&29&3. 9&&29. 9&180.36&310.41&&169.84&265.91&\\
34&&Busching&1754&6&&&&53.29&&&52.42&&\\
35&23&Meister&1755&26&24. 4&&27&168.90&1599.74&&159.83&1332.82&\\
36&17&Matthiae&1755&17&27. 8&&18&126.51&2360.69&&121.66&2042.62&\\
37&21&Murray&1755&20&&15.10&20. 9&142.12&&1469.05&135.90&&1281.09\\
38&&Kuhlenkamp&1755&20&&&&142.12&&&135.90&&\\
39&15&Hamberger&1755&17&8.10&&17. 9&126.51&1016.16&&121.66&912.02&\\
40&&Kästner&1755&18&&&&131.90&&&126.59&&\\[3pt]
41&&Heilmann&1758&5&&&&45.15&&&44.52&&\\
42&&Büttner&1759&10&&&&83.17&&&81.11&&\\
43&34&Claproth, J.&1759&45&16. 1&&45. 9&224.95&629.01&&207.20&486.04&\\
44&30&Gatterer&1759&39&7. 0&&40. 0&211.02&386.09&&195.84&312.54&\\
45&&Klotz&1762&2&&&&19.00&&&18.86&&\\\hline
\end{tabular}\end{adjustbox}
\end{center}
%
\clearpage
\SourceLeaf{176}
\begin{center}
\fontsize{7.2}{9.3}\selectfont\setlength{\tabcolsep}{1pt}
\begin{adjustbox}{max width=\linewidth}\begin{tabular}{|r|r|l|r|r|r|r|r|r|r|r|r|r|r|}
\hline
\shortstack{Nr.\\des\\Mitgl.}&\shortstack{Nr.\\der\\Witwe}&Name&\shortstack{Jahr\\des\\Eintr.}&\shortstack{Beitrag\\gez.}&Witwe&Waise&\shortstack{Anf.\\der\\Pens.\\nach\\Eintr.}&\multicolumn{6}{c|}{\shortstack{Auf die Zeit des Eintritts nach dem\\Zinsfuss von \(3\tfrac{1}{2}\) Proc.\qquad von 4 Proc. discontirte}}\\
&&&&J. M.&J. M.&J. M.&J. M.&Beiträge&Witw.P&Wais.P&Beiträge&Witw.P&Wais.P\\\hline
46&12&Köhler, J.T.&1763&5&19. 0&&5. 6&45.15&2835.95&&44.52&2646.37&\\
47&39&Heyne&1763&48&21.11&&49. 3&230.91&694.88&&211.95&522.26&\\
48&&Less&1763&27&&&&172.85&&&163.30&&\\
49&13&Schröder&1764&7&21. 0&&7. 9&61.14&2814.56&&60.02&2588.00&\\
50&26&Murray, J.A.&1764&26&14.11&&27. 0&168.90&1132.47&&159.83&960.00&\\[3pt]
51&&Dieze&1764&19&&&&137.10&&&131.34&&\\
52&&Gatzert&1764&1&&&&9.66&&&9.62&&\\
53&37&Wrisberg&1764&43&25.10&&43. 9&220.63&933.65&&203.71&715.73&\\
54&&Zachariae&1765&9&&&&76.08&&&74.35&&\\
55&25&Miller&1766&22&4. 6&&23. 0&151.67&463.95&&144.51&409.87&\\
56&&Beckmann, J.&1766&44&&&&222.83&&&205.49&&\\
57&40&Richter&1767&44&18. 7&&45. 3&222.83&711.21&&205.49&548.26&\\
58&&Feder&1768&28&&&&176.67&&&166.63&&\\
59&&Pepin&1769&5&&&&45.15&&&44.52&&\\
60&&Schlözer&1769&39&&&&211.02&&&195.84&&\\[3pt]
61&29&Lichtenberg&1770&28&49. 3&&28. 9&176.67&2168.49&&166.63&1730.50&\\
62&22&Erxleben&1770&6&37. 2&&7. 3&53.29&4016.23&&52.42&3608.27&\\
63&35&Spangenberg&1771&33&1. 9&11. 6&33. 9&193.90&130.46&688.23&181.48&110.12&563.90\\
64&&Baldinger&1772&9&&&&76.08&&&74.35&&\\
65&38&Meiners&1772&37&15. 6&&38&205.70&798.55&&191.43&641.24&\\
66&32&Eyring&1773&29&23. 0&&30&180.36&1391.30&&169.84&1145.15&\\
67&33&Gmelin&1775&29&23. 2&&29. 6&180.36&1422.06&&169.84&1172.95&\\
68&&Koppe&1776&7&&&&61.14&&&60.02&&\\
69&&Blumenbach&1776&63&&&&253.00&&&228.87&&\\
70&51&Stromeyer&1776&54&17. 4&&54. 0&241.13&500.51&&219.93&370.77&\\[3pt]
71&&Spittler&1779&17&&&&126.51&&&121.66&&\\
72&41&Waldeck&1782&32&32. 4&&33. 3&190.69&1527.32&&178.74&1219.01&\\
73&&Reuss&1783&54&&&&241.13&&&219.93&&\\
74&&Böhmer, J.F.&1784&35&&&&200.01&&&186.65&&\\
75&&Meister&1784&44&&&&222.83&&&205.49&&\\
76&&v. Martens&1784&23&&&&156.20&&&148.57&&\\
77&&Planck&1784&49&&&&232.77&&&213.41&&\\
78&&Möckert&1784&7&&&&61.14&&&60.02&&\\
79&36&Runde&1784&22&14. 8&&22. 9&151.67&1293.70&&144.51&1119.91&\\
80&56&Tychsen&1784&50&10. 2&&50. 6&234.56&370.95&&214.82&283.52&\\[3pt]
81&&Sextro&1784&2&&&&19.00&&&18.86&&\\
82&&Volborth&1784&7&&&&61.14&&&60.02&&\\
83&&Brandis&1787&2&&&&19.00&&&18.86&&\\
84&&Grellmann&1787&14&&&&109.20&&&105.63&&\\
85&&Buhle&1787&8&&&&68.74&&&67.33&&\\
86&66&Heeren&1787&54&?&&54. 9&241.13&456.65&&219.93&337.14&\\
87&&Hugo&1788&56&&&&244.10&&&222.20&&\\
88&47&Eichhorn&1788&39&7.10&&39. 0&211.02&440.96&&195.84&358.01&\\
89&&Arnemann&1789&12&&&&96.63&&&93.85&&\\
90&&Seyffer&1789&14&&&&109.20&&&105.63&&\\\hline
\end{tabular}\end{adjustbox}
\end{center}
%
\clearpage
\SourceLeaf{177}
\begin{center}
\fontsize{7.2}{9.3}\selectfont\setlength{\tabcolsep}{1pt}
\begin{adjustbox}{max width=\linewidth}\begin{tabular}{|r|r|l|r|r|r|r|r|r|r|r|r|r|r|}
\hline
\shortstack{Nr.\\des\\Mitgl.}&\shortstack{Nr.\\der\\Witwe}&Name&\shortstack{Jahr\\des\\Eintr.}&\shortstack{Beitrag\\gez.}&Witwe&Waise&\shortstack{Anf.\\der\\Pens.\\nach\\Eintr.}&\multicolumn{6}{c|}{\shortstack{Auf die Zeit des Eintritts nach dem\\Zinsfuss von \(3\tfrac{1}{2}\) Proc.\qquad von 4 Proc. discontirte}}\\
&&&&J. M.&J. M.&J. M.&J. M.&Beiträge&Witw.P&Wais.P&Beiträge&Witw.P&Wais.P\\\hline
91&28&Bürger&1789&4&&17. 1&4. 9&36.73&&2695.53&36.30&&2532.99\\
92&&Schrage&1790&1&&&&9.66&&&9.62&&\\
93&46&Stäudlin&1790&36&4. 0&&36. 3&202.90&263.87&&189.08&218.97&\\
94&&Marezoll&1790&2&&&&19.00&&&18.86&&\\
95&45&Osiander&1792&29&5. 2&&29. 9&180.36&417.84&&169.84&356.78&\\
96&&Berg&1794&6&&&&53.29&&&52.42&&\\
97&&Althof&1794&3&&&&28.02&&&27.75&&\\
98&&v. Ammon&1794&10&&&&83.17&&&81.11&&\\
99&&Leist&1795&12&&&&96.63&&&93.85&&\\
100&49&Sartorius&1797&31&1.11&2. 7&31. 3&187.36&155.45&193.87&175.88&132.77&163.80\\[3pt]
101&&Mayer&1799&29&&&&180.36&&&169.84&&\\
102&48&Bouterweck&1799&29&&4. 1&29. 3&180.36&&342.13&169.84&&293.58\\
103&44&Fiorillo&1799&22&?&&22. 3&151.67&2465.51&&144.51&2051.41&\\
104&31&Schönemann&1799&2&?&&3. 0&19.00&5469.38&&18.86&4911.00&\\
105&&Martin&1803&1&&&&9.66&&&9.62&&\\
106&61&Himly&1803&33&8. 0&&33. 9&193.90&538.16&&181.48&447.97&\\
107&&Thibaut&1804&1&&&&9.66&&&9.62&&\\
108&60&Schrader&1804&32&13. 5&&32. 6&190.69&867.28&&178.74&717.98&\\
109&70&Langenbeck&1804&46&?&&46. 9&227.01&559.31&&208.85&427.74&\\
110&&Pätz&1805&1&&&&9.66&&&9.62&&\\[3pt]
111&&Herbart&1805&3&&&&28.02&&&27.75&&\\
112&55&Harding&1805&29&?&&29. 3&180.36&1610.43&&169.84&1316.31&\\
113&&Benecke&1805&16&&&&120.94&&&116.52&&\\
114&62&Bunsen&1805&31&?&&31. 9&187.36&1183.66&&175.88&969.77&\\
115&57&Stromeyer&1806&29&14. 9&&29. 3&180.36&1039.03&&169.84&871.57&\\
116&&Artaud&1806&28&&&&176.67&&&166.63&&\\
117&&Gauss&1807&38&&&&208.41&&&193.68&&\\
118&54&Hempel&1807&26&&8. 8&26. 9&168.90&&733.41&159.83&&630.52\\
119&&Lüder&1809&3&&&&28.02&&&27.75&&\\
120&&Bergmann&1810&34&&&&197.01&&&184.11&&\\[3pt]
121&42&Wunderlich&1810&5&25. 2&&5. 9&45.15&3394.86&&44.52&3129.00&\\
122&52&Planck&1810&21&?&&21. 6&146.98&2113.17&&140.29&1793.60&\\
123&&Salfeld&1810&3&&&&28.02&&&27.75&&\\
124&&Hausmann&1811&37&&&&205.70&&&191.43&&\\
125&&Pott&1814&15&&&&115.17&&&111.18&&\\
126&67&Bauer&1814&29&1. 6&&29. 0&180.36&132.10&&169.84&114.14&\\
127&&Heise&1814&3&&&&28.02&&&27.75&&\\
128&43&v. Crell&1814&2&14. 5&&2. 0&19.00&2606.64&&18.86&2495.03&\\
129&&Schulze&1814&18&&&&131.90&&&126.59&&\\
130&&Dissen&1814&15&&&&115.17&&&111.18&&\\[3pt]
131&&Eichhorn&1817&11&&&&90.02&&&87.60&&\\
132&&Schweppe&1818&3&&&&28.02&&&27.75&&\\
133&64&Müller&1819&21&6. 2&3. 3&21. 3&146.98&657.08&294.08&140.29&583.26&255.08\\
134&63&Göschen&1822&15. 6&?&&15. 9&118.66&2153.55&&113.85&1859.85&\\\hline
\end{tabular}\end{adjustbox}
\end{center}
%
\clearpage
\SourceLeaf{178}
\thispagestyle{empty}
\pdfbookmark[0]{Tafeln zur Bestimmung des Zeitwerthes von einfachen Leibrenten und von Verbindungsrenten}{orig-tafeln-leibrenten}\hypertarget{orig-tafeln-leibrenten}{}\zlabel{orig-tafeln-leibrenten}
\vspace*{.9in}
\begin{center}
{\Large TAFELN}\par\vspace{30pt}
{\large ZUR BESTIMMUNG DES ZEITWERTHES}\par\vspace{30pt}
{\Large VON EINFACHEN LEIBRENTEN}\par\vspace{25pt}
UND\par\vspace{25pt}
{\Large VON VERBINDUNGSRENTEN.}
\end{center}
\clearpage
%
\clearpage
\SourceLeaf{179}
\fancyhead[L]{\small NACHLASS.}
\begin{center}
\fontsize{7.2}{10}\selectfont\setlength{\tabcolsep}{1pt}
\begin{tabular}{|r r|r r|r r|c|r r|r r|r r|}
\hline
\multicolumn{6}{|c|}{Frauen}& &\multicolumn{6}{c|}{Männer}\\
\multicolumn{2}{|c|}{\shortstack{Anzahl\\der Lebenden}}&\multicolumn{4}{c|}{\shortstack{Leibrentenwerth\\beim Zinsfuss}}&Alter&\multicolumn{2}{c|}{\shortstack{Anzahl\\der Lebenden}}&\multicolumn{4}{c|}{\shortstack{Leibrentenwerth\\beim Zinsfuss}}\\
\multicolumn{2}{|c|}{}&\multicolumn{2}{c|}{von \(3\tfrac{1}{2}\) proc.}&\multicolumn{2}{c|}{von 4 proc.}&&\multicolumn{2}{c|}{}&\multicolumn{2}{c|}{von \(3\tfrac{1}{2}\) proc.}&\multicolumn{2}{c|}{von 4 proc.}\\
log.&decr.&log.&num.&log.&num.&&log.&decr.&log.&num.&log.&num.\\\hline
4,00620 92&\raisebox{-5pt}{620 92}&&&&&19&&&&&&\\
4,00000 00&\raisebox{-5pt}{599 10}&1,27772&18,9548&1,24326&17,5088&20&4,00000 00&\raisebox{-5pt}{270 10}&1,29473&19,7118&1,26069&18,2258\\
3,99400 90&\raisebox{-5pt}{580 69}&1,27625&18,8909&1,24210&17,4624&21&3,99729 90&\raisebox{-5pt}{271 79}&1,29068&19,5291&1,25704&18,0733\\
3,98820 21&\raisebox{-5pt}{561 43}&1,27451&18,8152&1,24068&17,4052&22&3,99458 11&\raisebox{-5pt}{277 93}&1,28644&19,3391&1,25319&17,9137\\
\hline\end{tabular}
\end{center}
%
\clearpage
\SourceLeaf{180}
\fancyhead[L]{\small NACHLASS.}
\begin{center}
\fontsize{7.2}{10}\selectfont\setlength{\tabcolsep}{1pt}
\begin{tabular}{|r r|r r|r r|c|r r|r r|r r|}
\hline
\multicolumn{6}{|c|}{Frauen}& &\multicolumn{6}{c|}{Männer}\\
\multicolumn{2}{|c|}{\shortstack{Anzahl\\der Lebenden}}&\multicolumn{4}{c|}{\shortstack{Leibrentenwerth\\beim Zinsfuss}}&Alter&\multicolumn{2}{c|}{\shortstack{Anzahl\\der Lebenden}}&\multicolumn{4}{c|}{\shortstack{Leibrentenwerth\\beim Zinsfuss}}\\
\multicolumn{2}{|c|}{}&\multicolumn{2}{c|}{von \(3\tfrac{1}{2}\) proc.}&\multicolumn{2}{c|}{von 4 proc.}&&\multicolumn{2}{c|}{}&\multicolumn{2}{c|}{von \(3\tfrac{1}{2}\) proc.}&\multicolumn{2}{c|}{von 4 proc.}\\
log.&decr.&log.&num.&log.&num.&&log.&decr.&log.&num.&log.&num.\\\hline
3,75648 40&\raisebox{-5pt}{1273 91}&0,99373&9,8567&0,97677&9,4792&59&3,75534 12&\raisebox{-5pt}{1584 80}&0,96547&9,2357&0,94909&8,8938\\
3,74374 49&\raisebox{-5pt}{1377 06}&0,97797&9,5052&0,96150&9,1516&60&3,73949 32&\raisebox{-5pt}{1694 15}&0,95009&8,9144&0,93417&8,5935\\
3,72997 43&\raisebox{-5pt}{1489 06}&0,96166&9,1550&0,94568&8,8242&61&3,72255 17&\raisebox{-5pt}{1814 48}&0,93416&8,5933&0,91869&8,2925\\
3,71508 37&\raisebox{-5pt}{1611 37}&0,94478&8,8060&0,92928&8,4972&62&3,70440 69&\raisebox{-5pt}{1947 18}&0,91770&8,2737&0,90267&7,9922\\
\hline\end{tabular}
\end{center}
%
\clearpage
\SourceLeaf{181}
\begin{center}
Verbindungsrenten.\par\smallskip
Alter des Mannes zur Seite. Altersunterschied der Frau oben.\par\smallskip
Zinsfuss \(3\tfrac{1}{2}\) Procent\par\medskip
\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{1.3pt}
\begin{tabular}{|r|rrrrrrrrrrr|}
\hline
&\(+1\)&0&\(-1\)&\(-2\)&\(-3\)&\(-4\)&\(-5\)&\(-6\)&\(-7\)&\(-8\)&\(-9\)\\[8pt]
20&1.20442&1.20460&&&&&&&&&\\
21&1.20138&1.20177&1.20191&&&&&&&&\\
22&1.19796&1.19858&1.19893&1.19910&&&&&&&\\
23&1.19417&1.19504&1.19563&1.19600&1.19605&&&&&&\\
24&1.18999&1.19109&1.19193&1.19252&1.19278&1.19280&&&&&\\[5pt]
25&1.18541&1.18672&1.18780&1.18864&1.18912&1.18934&1.18935&&&&\\
26&1.18047&1.18201&1.18329&1.18435&1.18507&1.18552&1.18572&1.18569&&&\\
\hline\end{tabular}
\end{center}
%
\clearpage
\SourceLeaf{182}
\begin{center}
Verbindungsrenten.\par\smallskip
Alter des Mannes zur Seite. Altersunterschied der Frau oben.\par\smallskip
Zinsfuss \(3\tfrac{1}{2}\) Procent.\par\medskip
\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{1.3pt}
\begin{tabular}{|rrrrrrrrrrr|r|}
\hline
\(-10\)&\(-11\)&\(-12\)&\(-13\)&\(-14\)&\(-15\)&\(-16\)&\(-17\)&\(-18\)&\(-19\)&\(-20\)&\\[8pt]
&&&&&&&&&&&20\\
&&&&&&&&&&&21\\
&&&&&&&&&&&22\\
&&&&&&&&&&&23\\
&&&&&&&&&&&24\\[5pt]
&&&&&&&&&&&25\\
&&&&&&&&&&&26\\
\hline\end{tabular}
\end{center}
%
\clearpage
\SourceLeaf{183}
\begin{center}
Verbindungsrenten.\par\smallskip
Alter des Mannes zur Seite. Altersunterschied der Frau oben.\par\smallskip
Zinsfuss \(3\tfrac{1}{2}\) Procent.\par\medskip
\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{1.3pt}
\begin{tabular}{|r|rrrrrrrrrrr|}
\hline
&\(+1\)&0&\(-1\)&\(-2\)&\(-3\)&\(-4\)&\(-5\)&\(-6\)&\(-7\)&\(-8\)&\(-9\)\\[8pt]
59&0.81368&0.82347&0.83270&0.84133&0.84947&0.85709&0.86420&0.87082&0.87696&0.88266&0.88779\\
60&0.79344&0.80359&0.81315&0.82207&0.83047&0.83839&0.84576&0.85266&0.85905&0.86501&0.87050\\
61&0.77244&0.78298&0.79285&0.80214&0.81082&0.81900&0.82665&0.83380&0.84048&0.84668&0.85242\\
62&0.75065&0.76160&0.77186&0.78149&0.79049&0.79894&0.80684&0.81428&0.82120&0.82767&0.83364\\
63&0.72805&0.73943&0.75009&0.76009&0.76944&0.77820&0.78637&0.79405&0.80125&0.80796&0.81419\\
64&0.70464&0.71647&0.72755&0.73795&0.74766&0.75676&0.76524&0.77318&0.78062&0.78758&0.79405\\[5pt]
65&0.68047&0.69273&0.70426&0.71507&0.72518&0.73464&0.74345&0.75168&0.75937&0.76657&0.77331\\
\hline\end{tabular}
\end{center}
%
\clearpage
\SourceLeaf{184}
\begin{center}
Verbindungsrenten.\par\smallskip
Alter des Mannes zur Seite. Altersunterschied der Frau oben.\par\smallskip
Zinsfuss \(3\tfrac{1}{2}\) Procent.\par\medskip
\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{1.3pt}
\begin{tabular}{|rrrrrrrrrrr|r|}
\hline
\(-10\)&\(-11\)&\(-12\)&\(-13\)&\(-14\)&\(-15\)&\(-16\)&\(-17\)&\(-18\)&\(-19\)&\(-20\)&\\[8pt]
0.89237&0.89651&0.90022&0.90349&0.90640&0.90902&0.91129&0.91327&0.91507&0.91663&0.91805&59\\
0.87544&0.87987&0.88382&0.88736&0.89049&0.89328&0.89576&0.89791&0.89980&0.90148&0.90300&60\\
0.85770&0.86248&0.86673&0.87050&0.87389&0.87689&0.87953&0.88189&0.88394&0.88570&0.88734&61\\
0.83917&0.84429&0.84888&0.85293&0.85656&0.85980&0.86265&0.86518&0.86742&0.86935&0.87104&62\\
0.81994&0.82531&0.83023&0.83462&0.83852&0.84199&0.84508&0.84781&0.85020&0.85232&0.85417&63\\
0.80007&0.80566&0.81082&0.81553&0.81976&0.82349&0.82681&0.82977&0.83236&0.83463&0.83666&64\\[5pt]
0.77955&0.78539&0.79076&0.79572&0.80028&0.80433&0.80791&0.81108&0.81391&0.81636&0.81854&65\\
\hline\end{tabular}
\end{center}
%
\clearpage
\SourceLeaf{185}
\begin{center}
Verbindungsrenten.\par\smallskip
Alter des Mannes zur Seite. Altersunterschied der Frau oben.\par\smallskip
Zinsfuss \(4\) Procent.\par\medskip
\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{1.3pt}
\begin{tabular}{|r|rrrrrrrrrrr|}
\hline
&\(+1\)&0&\(-1\)&\(-2\)&\(-3\)&\(-4\)&\(-5\)&\(-6\)&\(-7\)&\(-8\)&\(-9\)\\[8pt]
20&1.17536&1.17543&&&&&&&&&\\
21&1.17265&1.17293&1.17297&&&&&&&&\\
22&1.16958&1.17009&1.17032&1.17033&&&&&&&\\
23&1.16615&1.16691&1.16736&1.16756&1.16755&&&&&&\\
24&1.16233&1.16331&1 16401&1.16446&1.16462&1.16455&&&&&\\[5pt]
25&1.15813&1.15931&1.16025&1.16093&1.16131&1.16143&1.16135&&&&\\
26&1.15357&1.15497&1.15611&1.15700&1.15763&1.15797&1.15807&1.15794&&&\\
\hline\end{tabular}
\end{center}
%
\clearpage
\SourceLeaf{186}
\begin{center}
Verbindungsrenten.\par\smallskip
Alter des Mannes zur Seite. Altersunterschied der Frau oben.\par\smallskip
Zinsfuss \(4\) Procent.\par\medskip
\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{1.3pt}
\begin{tabular}{|rrrrrrrrrrr|r|}
\hline
\(-10\)&\(-11\)&\(-12\)&\(-13\)&\(-14\)&\(-15\)&\(-16\)&\(-17\)&\(-18\)&\(-19\)&\(-20\)&\\[8pt]
&&&&&&&&&&&20\\
&&&&&&&&&&&21\\
&&&&&&&&&&&22\\
&&&&&&&&&&&23\\
&&&&&&&&&&&24\\[5pt]
&&&&&&&&&&&25\\
&&&&&&&&&&&26\\
\hline\end{tabular}
\end{center}
%
\clearpage
\SourceLeaf{187}
\begin{center}
Verbindungsrenten.\par\smallskip
Alter des Mannes zur Seite. Altersunterschied der Frau oben.\par\smallskip
Zinsfuss \(4\) Procent.\par\medskip
\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{1.3pt}
\begin{tabular}{|r|rrrrrrrrrrr|}
\hline
&\(+1\)&0&\(-1\)&\(-2\)&\(-3\)&\(-4\)&\(-5\)&\(-6\)&\(-7\)&\(-8\)&\(-9\)\\[8pt]
59&0.80141&0.81097&0.81995&0.82839&0.83637&0.84380&0.85072&0.85717&0.86316&0.86868&0.87367\\
60&0.78160&0.79153&0.80084&0.80958&0.81780&0.82554&0.83272&0.83947&0.84570&0.85148&0.85683\\
61&0.76103&0.77135&0.78101&0.79008&0.79858&0.80658&0.81406&0.82106&0.82756&0.83358&0.83919\\
62&0.73966&0.75040&0.76044&0.76986&0.77867&0.78695&0.79468&0.80196&0.80870&0.81500&0 82084\\
63&0.71746&0.72864&0.73910&0.74889&0.75804&0.76663&0.77463&0.78215&0.78918&0.79571&0.80181\\
64&0.69445&0.70607&0.71696&0.72716&0.73668&0.74560&0.75391&0.76169&0.76896&0.77576&0.78209\\[5pt]
65&0.67066&0.68273&0.69406&0.70468&0.71460&0.72388&0.73253&0.74060&0.74814&0.75516&0.76176\\
\hline\end{tabular}
\end{center}
%
\clearpage
\SourceLeaf{188}
\begin{center}
Verbindungsrenten.\par\smallskip
Alter des Mannes zur Seite. Altersunterschied der Frau oben.\par\smallskip
Zinsfuss \(4\) Procent.\par\medskip
\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{1.3pt}
\begin{tabular}{|rrrrrrrrrrr|r|}
\hline
\(-10\)&\(-11\)&\(-12\)&\(-13\)&\(-14\)&\(-15\)&\(-16\)&\(-17\)&\(-18\)&\(-19\)&\(-20\)&\\[8pt]
0.87812&0.88210&0.88569&0.88882&0.89169&0.89420&0.89637&0.89829&0.90003&0.90153&0.90289&59\\
0.86163&0.86591&0.86974&0.87318&0.87622&0.87890&0.88128&0.88337&0.88519&0.88683&0.88827&60\\
0.84434&0.84896&0.85308&0.85676&0.86005&0.86294&0.86550&0.86778&0.86976&0.87148&0.87303&61\\
0.82624&0.83121&0.83567&0.83963&0.84314&0.84629&0.84905&0.85149&0.85366&0.85554&0.85716&62\\
0.80743&0.81266&0.81744&0.82174&0.82552&0.82890&0.83190&0.83453&0.83687&0.83893&0.84070&63\\
0.78798&0.79342&0.79844&0.80307&0.80717&0.81082&0.81405&0.81690&0.81944&0.82165&0.82360&64\\[5pt]
0.76788&0.77358&0.77880&0.78367&0.78809&0.79206&0.79556&0.79862&0.80138&0.80378&0.80588&65\\
\hline\end{tabular}
\end{center}
%
\clearpage
\SourceLeaf{189}
\pdfbookmark[1]{Einrichtung und Gebrauch der Tafeln.}{orig-witwen-einrichtung}
\begin{center}EINRICHTUNG UND GEBRAUCH DER TAFELN.\end{center}
\noindent\hspace*{1.2em} [Den Zahlenangaben dieser Tafeln liegen die von \textsc{Brune} im 16. Bande des \textsc{Crelle}schen Journals für Mathematik zusammengestellten Erfahrungen über die in der k. Preussischen allgemeinen Witwen-Verpflegungs-Anstalt während der Zeit von 1776 bis 1834 successive aufgenommenen 31500 Ehepaare zu Grunde. Es sind hier angegeben die Logarithmen der Anzahl der Frauen (\(\log fm\)) und der Männer (\(\log FM\)), welche unter 10000, die das vollendete 20\textsuperscript{ste} Lebensjahr erreichten, bis zu dem Ende des in der Mitte bemerkten Altersjahres (\(m\) oder \(M\)) gelangten, jedoch mit der Abweichung von \textsc{Brune}, dass das Absterben der Männer über 80 Jahren nach demselben Verhältnisse gerechnet ist, welches jenen Erfahrungen gemäss bei dem weiblichen Geschlechte gilt; weil wie in der Bilanzrechnung von 1845 erwähnt wird, die Registratur der Preussischen Witwenkasse zur directen Bestimmung des Absterbens der Männer im hohen Alter keine hinreichenden Daten enthält. Neben den Logarithmen der Lebenden stehen unter der Überschrift decr. die absoluten Werthe der Unterschiede jener Logarithmen (\(\log gm=\log\frac{f(m-1)}{fm}\) und \(\log Gm=\log\frac{F(M-1)}{FM}\)) in Einheiten der siebenten Decimale ausgedrückt. Mit Hülfe der so erhaltenen Tafel für die Sterblichkeit hat \textsc{Gauss} die einfachen und die Verbindungsrenten bei dem Zinsfuss von \(3\tfrac{1}{2}\) Proc. und von 4 Proc. berechnet.

Die sowohl in Logarithmen als in Zahlen (\(\varphi m,\Phi M\)) dargestellten einfachen Leibrentenwerthe gelten für das Ende des in der Mitte angegebenen Lebensjahres der Frau (\(m\)) oder des Mannes (\(M\)) als jetzigen Zeitmoment und unter der Voraussetzung, dass für den Fall des Erlebens des Endes jedes der nachfolgenden Jahre dann die Münzeinheit gezahlt wird, so dass also
\[
\begin{aligned}
\varphi m\mathord{.}fm&=\rho f(m+1)+\rho\rho f(m+2)+\rho^3f(m+3)+.\ .\ .\\
\Phi M\mathord{.}FM&=\rho F(M+1)+\rho\rho F(M+2)+\rho^3F(M+3)+.\ .\ .
\end{aligned}
\]
ist, wenn \(\rho\) den Discontofactor (\(=\tfrac{200}{207}\) bei \(3\tfrac{1}{2}\) Proc. und \(=\tfrac{25}{26}\) bei 4 Proc.) bezeichnet.

Die Tafel der Verbindungsrenten enthält die Logarithmen der Werthe \(\psi(m,M)\), welche für den Zeitpunkt des zur Seite stehenden Alters (\(M\)) des Mannes solchen Renten, die am Schlusse jedes der folgenden Jahre im Falle des gleichzeitigen Lebens des Mannes (vom jetzigen Alter \(=M\)) und der Frau (vom Altersunterschiede \(=m-M\)) mit der Münzeinheit gezahlt werden, gleich kommen und also durch die Formel bestimmt sind:
\[
\begin{aligned}
\psi(m,M)\mathord{.}fm\mathord{.}Fm&=\rho f(m+1)\mathord{.}F(M+1)\\
&\quad+\rho\rho f(m+2)\mathord{.}F(M+2)\\
&\quad+\rho^3f(m+3)\mathord{.}F(M+3)+.\ .
\end{aligned}
\]
%
\SourceLeaf{190}
\Needspace{5\baselineskip}
\pdfbookmark[2]{Werthe von Leibrenten und Lebensversicherungen für Männer.}{orig-witwen-maenner}
\begin{center}\textit{Werthe von Leibrenten und Lebensversicherungen für Männer.}\end{center}
\noindent\hspace*{1.2em} Die Tafel für die Leibrenten der Männer hat \textsc{Gauss} zu einer genauen Berechnung des Einflusses benutzt, den diejenige Bestimmung der Statuten, dass ein Wiederaustritt des lebenden Mitgliedes nicht gestattet sein solle, haben würde. Er findet, dass für die 42 verheiratheten Mitglieder der Bilanzrechnung vom 1. Oct. 1845 der Zeitwerth der Beiträge sich dadurch um 898 Thl. bei \(3\tfrac{1}{2}\) Proc. und um 665 Thl. bei 4 Proc. vermehren würde. Ausserdem hat er mit Hülfe dieser Tafel einige Rechnungen über die Werthe von Lebensversicherungen ausgeführt und dabei für ein jetziges Mannesalter von \(M\) Jahren \(\rho-(1-\rho)\Phi M\) als Zeitwerth der am Ende des Todesjahres auszuzahlenden Münzeinheit genommen.]

\Needspace{6\baselineskip}
\pdfbookmark[2]{Werth der bestehenden Witwenpension Pm.}{orig-witwen-pension-pm}
\begin{center}\textit{Werth der bestehenden Witwenpension \(Pm\).}\end{center}
\noindent \(m\)\quad jetziges Alter der Witwe.\par
\noindent \(\varphi m\)\quad Werth der Pension wenn jährlich und nur an noch Lebende gezahlt wird.\par
\noindent \(\rho\)\quad Discontofactor (\(=\tfrac{25}{26}\) für 4 Proc., \(=\tfrac{200}{207}\) für \(3\tfrac{1}{2}\) Proc.) oder der Zinsfuss so verstanden, dass \(\rho\) nach einem Jahre auf 1 anwächst.\par
\noindent \(fx\)\quad Lebende des Alters \(x\) nach Angabe der Mortalitätstafel.

[Die Bilanz wird für den 1. October eines bestimmten Jahres berechnet und dieser Zeitpunkt hier überall nur kurz der jetzige genannt. Nach dem Regulative vom 11. October 1833 und den später ergangenen Verfügungen die Professoren Witwenkasse betreffend wird die Pension in halbjährigen am 1. April und am 1. October jeden Jahres fälligen Raten ausbezahlt und erlischt bei Witwen mit dem Sterbemonate, welcher zu voll bezahlt wird. Mit Rücksicht hierauf ist für den wahrscheinlichen Jetztwerth \(Pm\) einer mit der Münzeinheit jährlich auszuzahlenden Witwenpension:]
\[
\begin{aligned}
fm\mathord{.}Pm&=\tfrac{1}{12}\rho^{\frac{1}{2}}\{fm+f(m+\tfrac{1}{12})+f(m+\tfrac{2}{12})+.\ .+f(m+\tfrac{5}{12})\}\\
&\quad+\tfrac{1}{12}\rho\{f(m+\tfrac{6}{12})+f(m+\tfrac{7}{12})+.\ .\ .\ .+f(m+\tfrac{11}{12})\}\\
&\quad+\text{u.\,s.\,w.}
\end{aligned}
\]
\noindent oder
\[
fm\mathord{.}Pm=\tfrac{1}{2}\rho^{\frac{1}{2}}f(m+\tfrac{5}{24})+\tfrac{1}{2}\rho f(m+\tfrac{17}{24})+\tfrac{1}{2}\rho^{\frac{3}{2}}f(m+\tfrac{29}{24})+\text{u.\,s.\,w.}
\]
\noindent wofür genommen werden kann
\[
=\rho^{\frac{3}{4}}f(m+\tfrac{11}{24})+\rho^{\frac{7}{4}}f(m+\tfrac{35}{24})+\text{u.\,s.\,w.}
\]
\noindent Die Tafel gibt
\[
fm\mathord{.}\varphi m=\rho f(m+1)+\rho\rho f(m+2)+.\ .\ .
\]
\noindent also
\[
\begin{aligned}
Pm&=\rho^{-\frac{1}{4}}\mathord{.}\frac{f(m-\tfrac{13}{24})}{fm}\mathord{.}\varphi(m-\tfrac{13}{24})\\
&=\rho^{-\frac{1}{4}}\mathord{.}g(m+\tfrac{11}{48})^{\frac{13}{24}}\mathord{.}\varphi(m-\tfrac{13}{24})
\end{aligned}
\]
\relax
[wenn man die in obiger Tafel unter decr. in Einheiten der siebenten Decimale enthaltenen Werthe von \(\log f(m-1)-\log fm\) mit \(\log\mathord{.}gm\) bezeichnet. Eine zur Berechnung von Hülfstafeln etwas bequemere Formel entsteht, wenn man bei jeder ganzen Zahl \(n\) und jedem echten Bruche \(k\) für \(f(n+k)\) die Grösse \((k-1)fn+kf(n+1)\) setzt, nemlich:]
%
\SourceLeaf{191}
\[
Pm=A+B\mathord{.}\varphi m
\]
\noindent wo
\[
48A=19\rho^{\frac{1}{2}}+7\rho,\qquad48B=5\rho^{-\frac{1}{2}}+17+19\rho^{\frac{1}{2}}+7\rho
\]
\noindent und nahe genug
\[
A=\tfrac{13}{24}\rho^{\frac{33}{52}},\qquad B=\rho^{\frac{7}{24}}
\]
\noindent für \(3\tfrac{1}{2}\) Proc.\quad \(\log\tfrac{1}{\rho}=0.0149403\)\quad Genau
\[
A=0.52998474,\qquad\log B=9.9956901
\]
\noindent die Näherungsformel gibt
\[
A=0.5299694,\qquad\log B=9.9956424
\]
\noindent Gerechnet war nach \(\tfrac{13}{24}+\varphi m=P^{0}\)\par
\noindent man kann also setzen
\[
\begin{aligned}
P&=\rho^{\frac{7}{24}}P^{0}-\tfrac{13}{24}(\rho^{\frac{7}{24}}-\rho^{\frac{3}{4}})\\
&=P^{0}-\tfrac{7}{24}(1-\rho)P^{0}-\tfrac{143}{576}(1-\rho)
\end{aligned}
\]
\noindent also für \(3\tfrac{1}{2}\) Proc.\quad \(P=P^{0}-\tfrac{49}{4968}P^{0}-\tfrac{1091}{119232}\)\par
\noindent für 4 Proc.\quad \(P=P^{0}-\tfrac{7}{624}P^{0}-\tfrac{11}{1152}\)

\Needspace{14\baselineskip}
Beispiel: Nr. 65. H.\ . 4 Proc.\quad \(m=53.784\)
\begin{center}
\fontsize{8}{13}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{ll}
\(\log\varphi(m-\tfrac{13}{24})\ .\ .\ .\ .\ .\)&1.05488\\
\(\text{comp.}\log\rho^{\frac{1}{4}}\ .\ .\ .\ .\ .\ .\)&0.00426\\
\(\log g(m+\tfrac{11}{49})^{\frac{13}{28}}\ .\ .\ .\ .\)&0.00440\\\cline{2-2}
&1.06354\\
\(P=\)&11.5755
\end{tabular}\qquad
\begin{tabular}{ll}
\(\log\varphi m\ .\ .\ .\ .\)&1.04830\\
\(\log\rho^{\frac{7}{24}}\ .\ .\)&\(-0.00497\)\\
\(B\varphi m\ .\ .\ .\ .\)&11.0492\\
\(\tfrac{13}{24}\rho^{\frac{3}{4}}\ .\ .\ .\ .\ .\)&0.5260\\\cline{2-2}
&11.5752
\end{tabular}\par\medskip
Verbesserung des frühern Werthes \(P^{0}\)\par\smallskip
\(P^{0}-\tfrac{1}{99}\tfrac{105}{104}P^{0}-\tfrac{11}{1152}\)\par\smallskip
\begin{tabular}{r}
\(\tfrac{13}{24}+\varphi m=11.7179\)\\
\(-0.1314\ 5\)\\
\(-0.0095\ 5\)\\\hline
11.5769
\end{tabular}
\end{center}

\Needspace{5\baselineskip}
\pdfbookmark[2]{Stehende Ehe.}{orig-witwen-stehende-ehe}
\begin{center}\textit{Stehende Ehe.}\end{center}
\noindent\hspace*{1.2em} Alter des Mannes \(M\), der Frau \(m\) zur Zeit von Oct. 1. Sterblichkeitstafel lebende Männer vom Alter \(x=Fx\), Werth der Witwenpension \(=R-Q\).

[Nach den Statuten nimmt die Pension mit dem Ablaufe des Gnadenquartals ihren Anfang, wird in halbjährigen am 1. April und am 1. October jeden Jahres fälligen Raten ausgezahlt und erlischt mit dem Schlusse des Sterbemonats. Für den Zeitwerth \(R-Q\) einer etwa eintretenden Witwenpension welche jährlich die Münzeinheit beträgt ist demnach
\[
\begin{aligned}
(R-Q)\mathord{.}fm\mathord{.}Fm&=\tfrac{1}{12}\rho\{Fm-F(m+\tfrac{1}{4})\}\\
&\qquad\{f(m+\tfrac{6}{12})+f(m+\tfrac{7}{12})+f(m+\tfrac{8}{12})\}\\
&\quad+\tfrac{1}{12}\rho\{Fm-F(m+\tfrac{2}{4})\}\\
&\qquad\{f(m+\tfrac{9}{12})+f(m+\tfrac{10}{12})+f(m+\tfrac{11}{12})\}\\
&\quad+\tfrac{1}{12}\rho^{\frac{3}{2}}\{Fm-F(m+\tfrac{3}{4})\}\\
&\qquad\{f(m+\tfrac{12}{12})+f(m+\tfrac{13}{12})+f(m+\tfrac{14}{12})\}\\
&\quad+\tfrac{1}{12}\rho^{\frac{3}{2}}\{Fm-F(m+\tfrac{4}{4})\}\\
&\qquad\{f(m+\tfrac{15}{12})+f(m+\tfrac{16}{12})+f(m+\tfrac{17}{12})\}\\
&\quad+\text{u.\,s.\,w.}
\end{aligned}
\]
\noindent oder:]
\[
\begin{aligned}
R\mathord{.}fm&=\tfrac{1}{2}\rho f(m+\tfrac{17}{24})+\tfrac{1}{2}\rho^{\frac{3}{2}}f(m+\tfrac{29}{24})+\tfrac{1}{2}\rho\rho f(m+\tfrac{41}{24})+.\ .\\
&=\rho^{\frac{5}{4}}f(m+\tfrac{23}{24})+\rho^{\frac{9}{4}}f(m+\tfrac{47}{24})+.\ .
\end{aligned}
\]
\[
R=\tfrac{1}{24}\rho^{\frac{5}{4}}+\rho^{\frac{7}{24}}\varphi m
\]
\[
\begin{aligned}
Q\mathord{.}fm\mathord{.}Fm&=\rho^{\frac{5}{4}}f(m+\tfrac{23}{24})\mathord{.}F(M+\tfrac{5}{8})\\
&\quad+\rho^{\frac{9}{4}}f(m+\tfrac{47}{24})F(M+\tfrac{13}{8})+.\ .
\end{aligned}
\]
%
\SourceLeaf{192}
\Needspace{5\baselineskip}
\pdfbookmark[2]{Werth der noch zu zahlenden Beiträge S.}{orig-witwen-beitraege}
\begin{center}\textit{Werth der noch zu zahlenden Beiträge \(S\).}\end{center}
\noindent\hspace*{1.2em} [Regulativ vom 11. October 1833 und 24. November 1846. Jeder Theilnehmer an der Witwenkasse hat postnumerando jährlich am 17. September den Beitrag an den Rechnungsführer zu entrichten, und werden diese Beiträge von Michaelis zu Michaelis gerechnet. — Wenn ein Mitglied der Witwenkasse in der ersten Hälfte des Beitragsjahres, mithin in den Monaten vom October bis incl. März stirbt, so haben die Erben für das betreffende Jahr den Beitrag nicht mehr einzuzahlen; stirbt dagegen ein Mitglied in der zweiten Hälfte des Jahres, so muss von den Erben am 17. September des Sterbejahres noch der volle Beitrag entrichtet werden. — Die Aufkündigung von Seiten der Theilnehmer muss mittelst schriftlicher Erklärung vor dem 17. September des von Michaelis zu Michaelis laufenden Beitrittsjahres geschehen, der an diesem Tage fällig werdende jährliche Beitrag jedoch noch einmal zu voll bezahlt werden; wer diese Frist nicht einhält, muss für das ganze folgende Beitrittsjahr noch Zahlung leisten, bleibt dann aber bis dahin auch noch Mitglied.

Für den Zeitwerth \(S\) der jährlich als Beitrag zu zahlenden Münzeinheit erhält man daher:]
\[
S\mathord{.}fm\mathord{.}Fm=\rho\mathord{.}fm\mathord{.}F(M+\tfrac{1}{2})+\rho\rho\mathord{.}f(m+1)\mathord{.}F(M+\tfrac{3}{2})+.\ .
\]
\noindent Bezeichnet man also
\[
\psi(m,M)\mathord{.}fm\mathord{.}Fm=\rho f(m+1)F(m+1)+\rho\rho f(m+2)F(m+2)+.\ .\ .
\]
\noindent so ist
\[
\begin{aligned}
Q&=\frac{f(m-\tfrac{1}{24})}{fm}\mathord{.}\frac{F(M-\tfrac{3}{8})}{FM}\mathord{.}\rho^{\frac{1}{4}}\psi(m-\tfrac{1}{24},M-\tfrac{3}{8})\\[5pt]
S&=\frac{f(m-1)}{fm}\mathord{.}\frac{F(M-\tfrac{1}{2})}{FM}\mathord{.}\psi(m-1,M-\tfrac{1}{2})
\end{aligned}
\]
\noindent Schreibt man noch
\[
\begin{aligned}
\frac{f(m-1)}{fm}&=gm\\[5pt]
\frac{F(M-1)}{FM}&=GM
\end{aligned}
\]
\noindent so wird
\[
\begin{aligned}
R&=\tfrac{1}{24}\rho^{\frac{5}{4}}+\rho^{\frac{7}{24}}\varphi m\\
Q&=g(m+\tfrac{23}{48})^{\frac{1}{24}}\mathord{.}G(M+\tfrac{5}{16})^{\frac{3}{8}}\mathord{.}\rho^{\frac{1}{4}}\mathord{.}\psi(m-\tfrac{1}{24},M-\tfrac{3}{8})\\
S&=gm\mathord{.}G(M+\tfrac{1}{4})^{\frac{1}{2}}\mathord{.}\psi(m-1,M-\tfrac{1}{2})
\end{aligned}
\]
%
\SourceLeaf{193}
\Needspace{17\baselineskip}
Beispiel: Nr. 138 Conradi.\quad \(M=65.02,\quad m=46.08\)
\begin{center}
\fontsize{9}{14}\selectfont\setlength{\tabcolsep}{5pt}
\begin{tabular}{lrr}
&4 Proc.&\(3\tfrac{1}{2}\) Proc.\\
\(\log\varphi m\ .\ .\ .\ .\)&1.12875&1.15233\\
\(\tfrac{7}{24}\log\rho\ .\ .\ .\ .\)&\(-497\)&\(-436\)\\
&13.2979&14.0594\\
\(\tfrac{1}{24}\rho^{\frac{5}{4}}\ .\ .\ .\ .\)&0.0397&399\\\cline{2-3}
\(R=\)&13.3376&14.0993\\\cline{2-3}
für \(Q,\ \log\psi\ .\ .\ .\)&0.80912&0.82183\\
\(\log gG\ .\ .\)&\(+897\)&\(+897\)\\
\(\tfrac{1}{4}\log\rho\ .\ .\ .\)&\(-426\)&\(-374\)\\
\(Q=\)&6.5137&6.7150\\
\(R-Q=\)&6.8239&7.3843\\\hline
für \(S,\ \log\psi\ .\ .\ .\)&0.81325&0.82606\\
\(\log gG\ .\ .\)&\(+1744\)&\(+1744\)\\
\(S=\)&6.7716&6.9743\\\hline
\end{tabular}
\end{center}
\[
\begin{aligned}
\log\rho&=-0.0170333393\quad\text{für 4 Proc.}\\
\log\rho&=-0.0149403498\quad\text{für }3\tfrac{1}{2}\text{ Proc.}
\end{aligned}
\]
\begin{center}
\fontsize{9}{14}\selectfont\setlength{\tabcolsep}{4pt}
\begin{tabular}{c|c}
für \(Q\)&für \(S\)\\
\(\psi(46.04;64.65)\ .\ .\ 18.61\)&\(\psi(45.08;64.52)\ .\ .\ 19.44\)\\
18.61&19.44\\
\begin{tabular}{r||r|r}64&0.82079&0.83374\\65&0.80284&0.81540\end{tabular}&\begin{tabular}{r|r}0.82251&0.83552\\0.80470&0.81732\end{tabular}\\
\(g(46.56)\ .\ .\ .\ 25\)&\(g(46.08)\ .\ .\ .\ 588\)\\
\(G(65.33)\ .\ .\ .\ 872\)&\(G(65.27)\ .\ .\ .\ 1156\)
\end{tabular}
\end{center}

\noindent\hspace*{1.2em} Bei der Aufstellung dieser Tafeln hat \textsc{Gauss} sich seiner fünfstelligen Tafel zur Berechnung des Logarithmus der Summe von Grössen, die nicht selbst, sondern nur durch ihre Logarithmen gegeben sind, bedient und deshalb bei jedem Zinsfuss und jedem Altersunterschiede mit der Bestimmung der Rentenwerthe für die höchsten Lebensjahre den Anfang gemacht. Die einzelnen Zahlenangaben können aus diesem Grunde auch abgesehen von der Verbesserung, welche die Sterblichkeitstafel durch erweiterte Erfahrungen der Preussischen Witwenkasse schon seither erlitten hat, um einzelne Einheiten in der fünften Decimale der Logarithmen ungenau sein.

Einige Rechenfehler, auf die ich durch Bildung der Quotienten zwischen den \(3\tfrac{1}{2}\) und 4 procentigen Rentenwerthen und der Differenzen der auf einander folgenden Quotienten aufmerksam geworden bin, habe ich beim Abdruck berichtigt. In Einheiten der fünften Decimale des Logarithmus betragen diese Fehler an den Orten ihres Entstehens: \(+20\) für das 77. Jahr der Frau in deren Leibrentenwerthen bei 4 Proc. ferner für das 71. und 93. Jahr des Mannes und die resp. Altersunterschiede der Frau von \(+1\) und 0 Jahr bei \(3\tfrac{1}{2}\) Proc.; \(+10\) für das 76. Jahr des Mannes in dessen Leibrentenwerth bei \(3\tfrac{1}{2}\) Proc. und ebenso viel für das 79. Jahr des Mannes und den Altersunterschied der Frau von \(-9\) Jahr bei 4 Proc.; \(-10\) für das 28. 68. 91. 94. und 94. Jahr des Mannes und die resp. Altersunterschiede von \(-8\), \(-13\), \(-11\), \(-2\), und \(-14\) Jahr bei den resp. Procenten \(4.4.3\tfrac{1}{2}.4\) und \(3\tfrac{1}{2}\). Diese und einige andere Rechenfehler von geringerem Betrage haben auf die Bestimmung der Rentenwerthe für die zunächst jüngeren Altersjahre einigen Einfluss gehabt, der allmählig und im äussersten Falle erst für das Ende des zweiten Jahrzehnt verschwindet. Die Angaben der einfachen Leibrenten in Zahlen sind aus den Logarithmen abgeleitet und haben nach der angegebenen Berichtigung derselben hier auch eine entsprechende Abänderung erfahren müssen.

Die bei den Anwendungen der Tafeln zu gebrauchenden Formeln und die Rechnungsbeispiele zu denselben sind den zerstreuten Notizen auf einzelnen Handblättchen entlehnt und hier durch einige Einschaltungen erläutert
\begin{flushright}\textsc{Schering.}\end{flushright}
\begin{center}\rule{.3\linewidth}{.3pt}\end{center}
%
\clearpage
\SourceLeaf{194}
\thispagestyle{empty}
\pdfbookmark[0]{Allgemeine Auflösung der Aufgabe, die Theile einer gegebnen Fläche auf einer andern abzubilden}{orig-abbildung}\hypertarget{orig-abbildung}{}\zlabel{orig-abbildung}
\vspace*{.35in}
\begin{center}
{\large ALLGEMEINE AUFLÖSUNG DER AUFGABE}\par\bigskip
{\Large DIE THEILE EINER GEGEBNEN FLÄCHE}\par\bigskip
AUF EINER ANDERN GEGEBNEN FLÄCHE SO ABZUBILDEN\par\bigskip
DASS DIE ABBILDUNG DEM ABGEBILDETEN\par\bigskip
IN DEN KLEINSTEN THEILEN ÄHNLICH WIRD\par\vspace{28pt}
VON\par\vspace{28pt}
{\large CARL FRIEDRICH GAUSS}\par\vspace{30pt}
{\small ALS BEANTWORTUNG DER VON DER KÖNIGLICHEN SOCIETÄT DER WISSENSCHAFTEN\par
IN COPENHAGEN FÜR MDCCCXXII AUFGEGEBNEN PREISFRAGE.}\par\bigskip
\end{center}
\begin{flushright}‘Ab his via sternitur ad maiora.’\end{flushright}
\vfill
\begin{center}
\rule{.8\linewidth}{.3pt}\par\smallskip
Astronomische Abhandlungen herausgegeben von H. C. \textsc{Schumacher}.\par
Drittes Heft. Altona 1825.\par\smallskip
\rule{.8\linewidth}{.3pt}
\end{center}
\clearpage
%
\SourceLeaf{196}
\fancyhead[L]{\small ALLGEMEINE AUFLÖSUNG DER AUFGABE}
\pdfbookmark[1]{Vorrede, December 1822}{orig-abbildung-vorrede}
Der Verfasser dieser Abhandlung hat die zweimalige Wahl der Aufgabe, die ihren Gegenstand ausmacht, als einen Beweis von der Wichtigkeit betrachten zu müssen geglaubt, welche die königliche Societät derselben beilegt, und ist dadurch aufgemuntert worden, dieser seine schon vor längerer Zeit gefundene Auflösung vorzulegen, wovon ihn sonst die späte von der Preisfrage erhaltene Kenntniss abgehalten haben würde. Er bedauert, dass der letztere Umstand ihn genöthigt hat, sich fast nur auf das Wesentliche und auf die Andeutung einiger näher liegenden Benutzungen für Kartenprojectionen und für die höhere Geodäsie zu beschränken, da er ohne die Nähe des Schlusstermins gern die Entwicklung einiger Nebenumstände noch weiter verfolgt, und die vielseitigen Anwendungen in der höheren Geodäsie ausführlich bearbeitet haben würde, welches er sich nun für eine andere Zeit und für einen andern Ort vorbehalten muss.

Im December 1822.
\begin{center}\rule{.3\linewidth}{.3pt}\end{center}
\clearpage
%
\SourceLeaf{198}
\begin{center}
{\large ALLGEMEINE AUFLÖSUNG DER AUFGABE}\par\bigskip
DIE THEILE EINER GEGEBENEN FLÄCHE\par\medskip
AUF EINER ANDERN GEGEBENEN FLÄCHE SO ABZUBILDEN\par\medskip
DASS DIE ABBILDUNG DEM ABGEBILDETEN\par\medskip
IN DEN KLEINSTEN THEILEN ÄHNLICH WIRD.\par\bigskip
\rule{.25\linewidth}{.3pt}
\end{center}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{orig-abbildung-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\Article{1}
Die Natur einer krummen Fläche wird durch eine Gleichung zwischen den sich auf jeden Punkt derselben beziehenden Coordinaten \(x,y,z\) bestimmt. Vermöge dieser Gleichung kann jede dieser drei veränderlichen Grössen wie eine Function der beiden andern betrachtet werden. Noch allgemeiner ist es, noch zwei neue veränderliche Grössen \(t,u\) einzuführen, und jede der \(x,y,z\) als eine Function von \(t\) und \(u\) darzustellen, wodurch, wenigstens allgemein zu reden, bestimmte Werthe von \(t\) und \(u\) allemal einem bestimmten Punkte der Oberfläche angehören, und umgekehrt.

\Article{2}
In Beziehung auf eine zweite krumme Fläche sollen \(X,Y,Z,T,U\) ähnliche Bedeutungen haben, wie resp. \(x,y,z,t,u\) in Beziehung auf die erstere.

\Article{3}
Die erste Fläche auf der zweiten \textit{abbilden} heisst, ein Gesetz festsetzen, nach welchem einem jeden Punkte der ersten Fläche ein bestimmter Punkt der zweiten entsprechen soll. Dieses wird dadurch geschehen, dass \(T\) und \(U\) bestimmten Functionen der zwei veränderlichen Grössen \(t\) und \(u\) gleich gesetzt werden.
%
\SourceLeaf{199}
Insofern die Abbildung gewissen Bedingungen Genüge leisten soll, werden diese Functionen nicht mehr willkührlich sein dürfen. Indem dadurch auch \(X,Y,Z\) zu Functionen von \(t\) und \(u\) werden, müssen diese Functionen, neben der Bedingung, welche die Natur der zweiten Fläche vorschreibt, auch noch derjenigen Genüge leisten, welche in der Abbildung erfüllt werden soll.

\Article{4}
Die Aufgabe der königlichen Gesellschaft der Wissenschaften schreibt vor, dass die Abbildung dem Abgebildeten in den kleinsten Theilen ähnlich sein soll. Es kommt zuvörderst darauf an, diese Bedingung analytisch auszudrücken.

Aus der Differentiation der Functionen von \(t,u\), durch welche \(x,\allowbreak y,\allowbreak z,\allowbreak X,\allowbreak Y,\allowbreak Z\) ausgedrückt werden, mögen folgende Gleichungen hervorgehen:
\[
\begin{aligned}
\mathrm{d}x&=a\,\mathrm{d}t+a^{\prime}\,\mathrm{d}u\\
\mathrm{d}y&=b\,\mathrm{d}t+b^{\prime}\,\mathrm{d}u\\
\mathrm{d}z&=c\,\mathrm{d}t+c^{\prime}\,\mathrm{d}u\\
\mathrm{d}X&=A\,\mathrm{d}t+A^{\prime}\,\mathrm{d}u\\
\mathrm{d}Y&=B\,\mathrm{d}t+B^{\prime}\,\mathrm{d}u\\
\mathrm{d}Z&=C\,\mathrm{d}t+C^{\prime}\,\mathrm{d}u
\end{aligned}
\]
\noindent Die vorgeschriebene Bedingung erfordert, erstlich, dass alle von Einem Punkte der ersten Fläche ausgehende und in ihr liegende unendlich kleine Linien den ihnen entsprechenden Linien der zweiten Fläche proportional sind, und zweitens, dass jene unter sich dieselben Winkel machen, wie diese.

Ein solches Linear-Element auf der ersten Fläche wird
\[
\begin{aligned}
={}&\BareRoot{\bigl((aa+bb+cc)\mathrm{d}t^2+2(aa^{\prime}+bb^{\prime}+cc^{\prime})\mathrm{d}t\mathord{.}\mathrm{d}u}\\
&\qquad+(a^{\prime}a^{\prime}+b^{\prime}b^{\prime}+c^{\prime}c^{\prime})\mathrm{d}u^2\bigr)
\end{aligned}
\]
\noindent und das entsprechende auf der zweiten Fläche
\[
\begin{aligned}
={}&\BareRoot{\bigl((AA+BB+CC)\mathrm{d}t^2+2(AA^{\prime}+BB^{\prime}+CC^{\prime})\mathrm{d}t\mathord{.}\mathrm{d}u}\\
&\qquad+(A^{\prime}A^{\prime}+B^{\prime}B^{\prime}+C^{\prime}C^{\prime})\mathrm{d}u^2\bigr).
\end{aligned}
\]
\noindent Sollen beide, unabhängig von \(\mathrm{d}t\) und \(\mathrm{d}u\), in einem bestimmten Verhältniss zu einander stehen, so müssen offenbar die drei Grössen
\[
aa+bb+cc,\quad aa^{\prime}+bb^{\prime}+cc^{\prime},\quad a^{\prime}a^{\prime}+b^{\prime}b^{\prime}+c^{\prime}c^{\prime}
\]
\noindent respective den drei folgenden proportional sein:
%
\SourceLeaf{200}
\[
AA+BB+CC,\quad AA^{\prime}+BB^{\prime}+CC^{\prime},\quad A^{\prime}A^{\prime}+B^{\prime}B^{\prime}+C^{\prime}C^{\prime}
\]
\noindent Wenn den Endpunkten eines zweiten Elements auf der ersten Fläche die Werthe
\[
t,u\quad\text{und}\quad t+\delta t,u+\delta u
\]
\noindent entsprechen, so ist der Cosinus des Winkels, welchen dasselbe mit dem ersten Elemente macht,
\[
=\frac{\begin{gathered}(a\,\mathrm{d}t+a^{\prime}\,\mathrm{d}u)(a\delta t+a^{\prime}\delta u)+(b\,\mathrm{d}t+b^{\prime}\,\mathrm{d}u)(b\delta t+b^{\prime}\delta u)\\+(c\,\mathrm{d}t+c^{\prime}\,\mathrm{d}u)(c\delta t+c^{\prime}\delta u)\end{gathered}}{\begin{gathered}\BareRoot{((a\,\mathrm{d}t+a^{\prime}\,\mathrm{d}u)^2+(b\,\mathrm{d}t+b^{\prime}\,\mathrm{d}u)^2+(c\,\mathrm{d}t+c^{\prime}\,\mathrm{d}u)^2)}\\\mathord{.}((a\delta t+a^{\prime}\delta u)^2+(b\delta t+b^{\prime}\delta u)^2+(c\delta t+c^{\prime}\delta u)^2)\end{gathered}}
\]
\noindent und für den Cosinus des Winkels zwischen den correspondirenden Elementen auf der zweiten Fläche ergibt sich ein ganz ähnlicher Ausdruck, wenn nur \(a,b,c,a^{\prime},b^{\prime},c^{\prime}\) in \(A,B,C,A^{\prime},B^{\prime},C^{\prime}\) verwandelt werden. Offenbar werden beide Ausdrücke einander gleich, wenn die obige Proportionalität Statt findet, und die zweite Bedingung wird daher schon mit in der ersten begriffen, welches auch bei einigem Nachdenken von selbst klar ist.

Der analytische Ausdruck der Bedingung unserer Aufgabe ist demnach, dass
\[
\frac{AA+BB+CC}{aa+bb+cc}=\frac{AA^{\prime}+BB^{\prime}+CC^{\prime}}{aa^{\prime}+bb^{\prime}+cc^{\prime}}=\frac{A^{\prime}A^{\prime}+B^{\prime}B^{\prime}+C^{\prime}C^{\prime}}{a^{\prime}a^{\prime}+b^{\prime}b^{\prime}+c^{\prime}c^{\prime}}
\]
\noindent werden muss, welches eine endliche Function von \(t\) und \(u\) sein wird, die wir \(=mm\) setzen wollen. Es drückt dann \(m\) das Verhältniss aus, in welchem die Lineargrössen auf der ersten Fläche in ihrer Abbildung auf der zweiten vergrössert oder verkleinert werden (je nachdem \(m\) grösser oder kleiner ist als 1). Dieses Verhältniss wird, allgemein zu reden, nach den Stellen verschieden sein: in dem speciellen Falle, wo \(m\) constant ist, wird eine vollkommene Aehnlichkeit auch in den endlichen Theilen, und wenn überdiess \(m=1\) ist, wird eine vollkommene Gleichheit Statt finden, und die eine Fläche sich auf die andere abwickeln lassen.

\Article{5}
Indem wir Kürze halber
\[
\begin{aligned}
(aa+bb+cc)\mathrm{d}t^2+2(aa^{\prime}+bb^{\prime}+cc^{\prime})\mathrm{d}t\mathord{.}\mathrm{d}u&\\
+(a^{\prime}a^{\prime}+b^{\prime}b^{\prime}+c^{\prime}c^{\prime})\mathrm{d}u^2&=\omega
\end{aligned}
\]
\noindent setzen, bemerken wir, dass die Differentialgleichung \(\omega=0\) \textit{zwei} Integrationen zulassen wird. Indem man nemlich das Trinomium \(\omega\) in zwei, in Beziehung auf
%
\SourceLeaf{201}
\(\mathrm{d}t\) und \(\mathrm{d}u\) lineare, Factoren zerlegt, muss entweder der eine oder der andere Factor \(=0\) werden, welches zwei verschiedene Integrationen geben wird. Die eine Integration wird der Gleichung
\[
\begin{aligned}
0={}&(aa+bb+cc)\mathrm{d}t\\
&+\bigl\{aa^{\prime}+bb^{\prime}+cc^{\prime}+i\BareRoot{\bigl((aa+bb+cc)(a^{\prime}a^{\prime}+b^{\prime}b^{\prime}+c^{\prime}c^{\prime})}\\
&\qquad-(aa^{\prime}+bb^{\prime}+cc^{\prime})^2\bigr)\bigr\}\mathrm{d}u
\end{aligned}
\]
\noindent entsprechen (wo \(i\) Kürze halber für \(\BareRoot{-1}\) geschrieben ist, indem man sich leicht überzeugt, dass der irrationale Theil des Ausdrucks imaginär werden muss); die andere einer ganz ähnlichen Gleichung, wenn nur \(i\) mit \(-i\) vertauscht wird. Ist also das Integral der erstern Gleichung dieses:
\[
p+iq=\text{Const.}
\]
\noindent wo \(p\) und \(q\) reelle Functionen von \(t\) und \(u\) bedeuten, so wird das andere Integral
\[
p-iq=\text{Const.}
\]
\noindent und die Natur der Sache wird es mit sich bringen, dass
\[
(\mathrm{d}p+i\,\mathrm{d}q)\mathord{.}(\mathrm{d}p-i\,\mathrm{d}q)\quad\text{oder}\quad\mathrm{d}p^2+\mathrm{d}q^2
\]
\noindent ein Factor von \(\omega\), oder
\[
\omega=n(\mathrm{d}p^2+\mathrm{d}q^2)
\]
\noindent werden muss, wo \(n\) eine endliche Function von \(t\) und \(u\) sein wird.

Wir wollen nun das Trinomium, in welches
\[
\mathrm{d}X^2+\mathrm{d}Y^2+\mathrm{d}Z^2
\]
\noindent übergeht, wenn für \(\mathrm{d}X,\mathrm{d}Y,\mathrm{d}Z\) ihre Werthe durch \(T,U,\mathrm{d}T,\mathrm{d}U\) substituirt werden, durch \(\Omega\) bezeichnen, und annehmen, dass auf ähnliche Weise, wie vorher, die beiden Integrale der Gleichung \(\Omega=0\) diese seien:
\[
\begin{aligned}
P+iQ&=\text{Const.}\\
P-iQ&=\text{Const.}
\end{aligned}
\]
\noindent und
\[
\Omega=N(\mathrm{d}P^2+\mathrm{d}Q^2)
\]
\noindent wo \(P,Q,N\) reelle Functionen von \(T\) und \(U\) bedeuten werden.
%
\par\indent\SourceLeaf{202}%
Diese Integrationen lassen sich (die allgemeinen Schwierigkeiten des Integrirens bei Seite gesetzt) offenbar vor der Auflösung unserer Hauptaufgabe ausführen.

Wenn nun für \(T,U\) solche Functionen von \(t,u\) substituirt werden, wobei die Bedingung unsrer Hauptaufgabe erfüllt wird, so geht \(\Omega\) in \(mm\omega\) über, und es wird
\[
\frac{(\mathrm{d}P+i\,\mathrm{d}Q)\mathord{.}(\mathrm{d}P-i\,\mathrm{d}Q)}{(\mathrm{d}p+i\,\mathrm{d}q)\mathord{.}(\mathrm{d}p-i\,\mathrm{d}q)}=\frac{mmn}{N}
\]
\noindent Man sieht aber leicht, dass der Zähler im ersten Theile dieser Gleichung durch den Nenner nur dann theilbar sein kann, wenn
\[
\begin{aligned}
&\text{entweder }\mathrm{d}P+i\,\mathrm{d}Q\text{ durch }\mathrm{d}p+i\,\mathrm{d}q,\text{ und }\mathrm{d}P-i\,\mathrm{d}Q\text{ durch }\mathrm{d}p-i\,\mathrm{d}q,\\
&\text{oder }\mathrm{d}P+i\,\mathrm{d}Q\text{ durch }\mathrm{d}p-i\,\mathrm{d}q,\text{ und }\mathrm{d}P-i\,\mathrm{d}Q\text{ durch }\mathrm{d}p+i\,\mathrm{d}q
\end{aligned}
\]
\noindent theilbar ist. Im ersteren Falle wird demnach \(\mathrm{d}P+i\,\mathrm{d}Q\) verschwinden, wenn \(\mathrm{d}p+i\,\mathrm{d}q=0\), oder \(P+iQ\) wird constant werden, wenn \(p+iq\) constant angenommen wird, d. i. \(P+iQ\) wird bloss Function von \(p+iq\) sein, und eben so \(P-iQ\) Function von \(p-iq\). Im andern Falle wird \(P+iQ\) Function von \(p-iq\), und \(P-iQ\) Function von \(p+iq\) sein. Es ist leicht einzusehen, dass diese Folgerungen auch umgekehrt gelten, nemlich dass, wenn für \(P+iQ,P-iQ\) Functionen von \(p+iq,p-iq\) (entweder respective, oder verkehrt) angenommen werden. die endliche Theilbarkeit des \(\Omega\) durch \(\omega\), und sonach die oben erforderlich gefundene Proportionalität Statt haben wird.

Man überzeugt sich übrigens leicht, dass wenn z. B.
\[
\begin{aligned}
P+iQ&=f(p+iq)\\
P-iQ&=f^{\prime}(p-iq)
\end{aligned}
\]
\noindent gesetzt werden, die Beschaffenheit der Function \(f^{\prime}\) schon durch die von \(f\) bedingt wird. Wenn nemlich unter den constanten Grössen, welche letztere etwa involviren mag, keine andere als reelle befindlich sind, so wird die andere \(f^{\prime}\) mit der \(f\) ganz identisch sein müssen, damit jedesmal reellen Werthen von \(p,q\) reelle Werthe von \(P,Q\) entsprechen; im entgegengesetzten Falle wird sich \(f^{\prime}\) von \(f\) nur dadurch unterscheiden, dass in den imaginären Elementen von \(f\) statt \(i\) überall das entgegengesetzte \(-i\) gesetzt werden muss.

Man hat hiernächst
%
\SourceLeaf{203}
\[
\begin{aligned}
P&=\tfrac{1}{2}f(p+iq)+\tfrac{1}{2}f^{\prime}(p-iq)\\
iQ&=\tfrac{1}{2}f(p+iq)-\tfrac{1}{2}f^{\prime}(p-iq)
\end{aligned}
\]
\noindent oder, was dasselbe ist, indem die Function \(f\) ganz willkürlich angenommen wird (nach Gefallen mit Inbegriff constanter imaginärer Elemente), wird \(P\) dem reellen und \(iQ\) (bei der zweiten Auflösung \(-iQ\)) dem imaginären Theile von \(f(p+iq)\) gleich gesetzt, und hieraus sodann vermittelst der Elimination \(T\) und \(U\) in der Gestalt von Functionen von \(t\) und \(u\) dargestellt werden. Hiedurch ist die vorgegebene Aufgabe ganz allgemein und vollständig aufgelöst.

\Article{6}
Wenn \(p^{\prime}+iq^{\prime}\) eine beliebige bestimmte Function von \(p+iq\) vorstellt (indem \(p^{\prime},q^{\prime}\) reelle Functionen von \(p,q\) sind), so sieht man leicht, dass auch
\[
p^{\prime}+iq^{\prime}=\text{Const.}\quad\text{und}\quad p^{\prime}-iq^{\prime}=\text{Const.}
\]
\noindent die Integrale der Differentialgleichung \(\omega=0\) darstellen; in der That werden jene mit den obigen
\[
p+iq=\text{Const.}\quad\text{und}\quad p-iq=\text{Const.}
\]
\noindent resp. ganz gleichbedeutend sein. Eben so werden die Integrale der Differentialgleichung \(\Omega=0\)
\[
P^{\prime}+iQ^{\prime}=\text{Const.}\quad\text{und}\quad P^{\prime}-iQ^{\prime}=\text{Const.}
\]
\noindent mit den obigen
\[
P+iQ=\text{Const.}\quad\text{und}\quad P-iQ=\text{Const.}
\]
\noindent ganz gleichbedeutend sein, wenn \(P^{\prime}+iQ^{\prime}\) eine beliebige bestimmte Function von \(P+iQ\) vorstellt (indem \(P^{\prime},Q^{\prime}\) reelle Functionen von \(P,Q\) sind). Es erhellet hieraus, dass in der allgemeinen Auflösung unsrer Aufgabe, welche wir im vorhergehenden Artikel gegeben haben, auch \(p^{\prime},q^{\prime}\) die Stelle von \(p,q\); und \(P^{\prime},Q^{\prime}\) die Stelle von \(P,Q\) resp. vertreten können. Wenn gleich die Allgemeinheit der Auflösung durch eine solche Abänderung nichts gewinnt, so kann doch zuweilen für die Anwendung eine Form zu diesem, die andere zu jenem Zweck bequemer sein.
%
\SourceLeaf{204}
\Article{7}
Wenn die Functionen, welche aus der Differentiation der willkürlichen Functionen \(f,f^{\prime}\) entspringen, durch \(\varphi\) und \(\varphi^{\prime}\) resp. bezeichnet werden, so dass \(\mathrm{d}\mathord{.}f\upsilon=\varphi\upsilon\mathord{.}\mathrm{d}\upsilon\), \(\mathrm{d}\mathord{.}f^{\prime}\upsilon=\varphi^{\prime}\upsilon\mathord{.}\mathrm{d}\upsilon\), so wird in Folge unsrer allgemeinen Auflösung
\[
\frac{\mathrm{d}P+i\,\mathrm{d}Q}{\mathrm{d}p+i\,\mathrm{d}q}=\varphi(p+iq),\qquad
\frac{\mathrm{d}P-i\,\mathrm{d}Q}{\mathrm{d}p-i\,\mathrm{d}q}=\varphi^{\prime}(p-iq)
\]
\noindent also
\[
\frac{mmn}{N}=\varphi(p+iq)\mathord{.}\varphi^{\prime}(p-iq)
\]
\noindent Das Vergrösserungsverhältniss bestimmt sich daher durch die Formel
\[
m=\BareRoot{\Bigl\{\frac{\mathrm{d}p^2+\mathrm{d}q^2}{\omega}\mathord{.}\frac{\Omega}{\mathrm{d}P^2+\mathrm{d}Q^2}\mathord{.}\varphi(p+iq)\mathord{.}\varphi^{\prime}(p-iq)\Bigr\}}
\]

\Article{8}
Wir wollen nun noch unsre allgemeine Auflösung mit einigen Beispielen erläutern, wodurch sowohl die Art der Anwendung, als die Beschaffenheit einiger dabei noch in Betracht kommenden Umstände am besten ins Licht gesetzt werden wird.

Es seien zuvörderst beide Flächen Ebenen, wo wir
\[
\begin{aligned}
x&=t,&y&=u,&z&=0\\
X&=T,&Y&=U,&Z&=0
\end{aligned}
\]
\noindent werden setzen können. Die Differentialgleichung
\[
\omega=\mathrm{d}t^2+\mathrm{d}u^2=0
\]
\noindent gibt hier die beiden Integrale
\[
t+iu=\text{Const.},\quad t-iu=\text{Const.}
\]
\noindent und eben so sind die beiden Integrale der Gleichung \(\Omega=\mathrm{d}T^2+\mathrm{d}U^2=0\), folgende:
\[
T+iU=\text{Const.},\quad T-iU=\text{Const.}
\]
\noindent Die beiden allgemeinen Auflösungen der Aufgabe sind demnach:
\[
\begin{aligned}
\mathrm{I.}\quad&T+iU=f(t+iu),\quad T-iU=f^{\prime}(t-iu)\\
\mathrm{II.}\quad&T+iU=f(t-iu),\quad T-iU=f^{\prime}(t+iu).
\end{aligned}
\]
%
\par\indent\SourceLeaf{205}%
Dieses Resultat lässt sich auch so ausdrücken: Indem die Charakteristik \(f\) eine beliebige Function bedeutet, hat man den reellen Theil von \(f(x+iy)\) für \(X\), und den imaginären Theil, mit Weglassung des Factors \(i\), entweder für \(Y\) oder für \(-Y\) anzunehmen.

Gebraucht man die Charakteristiken \(\varphi,\varphi^{\prime}\) in der Bedeutung des Art. 7 und setzt
\[
\varphi(x+iy)=\xi+i\eta,\quad\varphi^{\prime}(x-iy)=\xi-i\eta
\]
\noindent wo offenbar \(\xi\) und \(\eta\) reelle Functionen von \(x\) und \(y\) sein werden, so hat man, in der \textit{ersten} Auflösung,
\[
\begin{aligned}
\mathrm{d}X+i\,\mathrm{d}Y&=(\xi+i\eta)(\mathrm{d}x+i\,\mathrm{d}y)\\
\mathrm{d}X-i\,\mathrm{d}Y&=(\xi-i\eta)(\mathrm{d}x-i\,\mathrm{d}y)
\end{aligned}
\]
\noindent und folglich
\[
\begin{aligned}
\mathrm{d}X&=\xi\,\mathrm{d}x-\eta\,\mathrm{d}y\\
\mathrm{d}Y&=\eta\,\mathrm{d}x+\xi\,\mathrm{d}y
\end{aligned}
\]
\noindent Macht man nun
\[
\begin{aligned}
\xi&=\sigma\mathord{.}\cos\gamma,&\eta&=\sigma\mathord{.}\sin\gamma\\
\mathrm{d}x&=\mathrm{d}s\mathord{.}\cos g,&\mathrm{d}y&=\mathrm{d}s\mathord{.}\sin g\\
\mathrm{d}X&=\mathrm{d}S\mathord{.}\cos G,&\mathrm{d}Y&=\mathrm{d}S\mathord{.}\sin G
\end{aligned}
\]
\noindent so dass \(\mathrm{d}s\) ein Linearelement in der ersten Ebne, \(g\) dessen Neigung gegen die Abscissenlinie, \(\mathrm{d}S\) das correspondirende Linearelement in der zweiten Ebne und \(G\) dessen Neigung gegen die Abscissenlinie bedeutet, so geben die obigen Gleichungen
\[
\begin{aligned}
\mathrm{d}S\mathord{.}\cos G&=\sigma\mathord{.}\mathrm{d}s\mathord{.}\cos(g+\gamma)\\
\mathrm{d}S\mathord{.}\sin G&=\sigma\mathord{.}\mathrm{d}s\mathord{.}\sin(g+\gamma)
\end{aligned}
\]
\noindent und folglich, wenn man. was erlaubt ist, \(\sigma\) als positiv betrachtet,
\[
\mathrm{d}S=\sigma\mathord{.}\mathrm{d}s,\quad G=g+\gamma
\]
\noindent Man sieht also (in Uebereinstimmung mit Art. 7), dass \(\sigma\) das Verhältniss der Vergrösserung des Elements \(\mathrm{d}s\) in der Darstellung \(\mathrm{d}S\) vorstellt, und. wie gehörig, von \(g\) unabhängig ist; und eben so zeigt die Unabhängigkeit des Winkels \(\gamma\) von \(g\), dass alle von einem Punkte ausgehende Linearelemente in der ersten Ebne
%
\SourceLeaf{206}
durch Elemente in der zweiten Ebne dargestellt werden, die unter sich und, wie wir hinzufügen können, \textit{in demselben Sinn}, dieselben Winkel bilden, wie jene.

Wählt man für \(f\) eine linearische Function, so dass \(f\upsilon=A+B\upsilon\), wo die constanten Coëfficienten von der Form sind
\[
A=a+bi,\quad B=c+ei
\]
\noindent so wird
\[
\varphi\upsilon=B=c+ei
\]
\noindent also
\[
\sigma=\BareRoot{(cc+ee)},\quad\gamma=\mathrm{Arc.}\,\mathrm{tang}\frac{e}{c}
\]
\noindent Das Vergrösserungsverhältniss ist folglich in allen Punkten constant, und die Darstellung dem Dargestellten durchaus ähnlich.

Für jede andere Function \(f\) wird (wie man leicht beweisen kann) das Vergrösserungsverhältniss nicht constant sein, und die Aehnlichkeit also nur in den kleinsten Theilen Statt finden können.

Sind die Plätze, welche einer bestimmten Anzahl von gegebenen Punkten der ersten Ebne in der Darstellung entsprechen sollen, vorgeschrieben, so kann man leicht nach der gemeinen Interpolationsmethode die einfachste algebraische Function \(f\) finden, wodurch diese Bedingung erfüllt wird. Bezeichnet man nemlich die Werthe von \(x+iy\) für die gegebenen Punkte durch \(a,b,c\) u. s. w., und die correspondirenden Werthe von \(X+iY\) durch \(A,B,C\) u. s. w., so wird man
\[
\begin{aligned}
f\upsilon={}&\frac{(\upsilon-b)(\upsilon-c).\ .\ .}{(a-b)(a-c).\ .\ .}\mathord{.}A
+\frac{(\upsilon-a)(\upsilon-c).\ .\ .}{(b-a)(b-c).\ .\ .}\mathord{.}B\\
&+\frac{(\upsilon-a)(\upsilon-b).\ .\ .}{(c-a)(c-b).\ .\ .}\mathord{.}C+\text{etc.}
\end{aligned}
\]
\noindent setzen müssen, welches eine algebraische Function von \(\upsilon\) ist, deren Ordnung um eine Einheit kleiner ist, als die Anzahl der vorgegebenen Punkte. Für zwei Punkte, wo die Function linearisch wird, findet folglich vollkommene Aehnlichkeit Statt.

Man kann von diesem Verfahren in der Geodäsie eine nützliche Anwendung machen, um eine auf mittelmässige Messungen gegründete Karte, die im kleinen Detail gut, aber im Ganzen etwas verzerrt ist, in eine bessere zu verwandeln, wenn man die richtige Lage einer Anzahl von Punkten kennt. Es versteht sich jedoch, dass man bei einer solchen Umformung nicht viel über die Gegend hinausgehen darf, welche letztere Punkte umfassen.

Wenn man die \textit{zweite} Auflösung auf dieselbe Art durchführt, so findet man, dass der ganze Unterschied nur darin besteht, dass die Aehnlichkeit eine verkehrte ist, indem alle Elemente in der Darstellung zwar eben so grosse Winkel mit einander machen, wie im Dargestellten, aber in verkehrtem Sinn, so dass
%
\SourceLeaf{207}
dort rechts liegt, was hier links ist. Dieser Unterschied ist aber kein wesentlicher, und verschwindet, wenn man in der einen Ebne diejenige Seite, welche man vorher als obere betrachtete, zur untern macht. Diese letztre Bemerkung lässt sich übrigens allemal in Anwendung bringen, wenn die eine der beiden Flächen eine Ebne ist, daher wir in den folgenden Beispielen dieser Art uns bloss auf die erste Auflösung beschränken können.

\Article{9}
Wir wollen nun (als zweites Beispiel) die Darstellung der Fläche eines geraden Kegels in der Ebne betrachten. Als Gleichung der erstern nehmen wir an
\[
xx+yy-kkzz=0
\]
\noindent wo wir ferner
\[
\begin{aligned}
x&=kt\cos u\\
y&=kt\sin u\\
z&=t
\end{aligned}
\]
\noindent und wie vorhin \(X=T,Y=U,Z=0\) setzen.

Die Differentialgleichung
\[
\omega=(kk+1)\mathrm{d}t^2+kktt\,\mathrm{d}u^2=0
\]
\noindent gibt hier die beiden Integrale
\[
\log t\pm i\BareRoot{\frac{kk}{kk+1}}\mathord{.}u=\text{Const.}
\]
\noindent Wir haben demnach die Auflösung
\[
\begin{aligned}
X+iY&=f(\log t+i\BareRoot{\frac{kk}{kk+1}}\mathord{.}u)\\
X-iY&=f^{\prime}(\log t-i\BareRoot{\frac{kk}{kk+1}}\mathord{.}u)
\end{aligned}
\]
\noindent d. i. es wird, indem \(f\) eine willkürliche Function bedeutet, für \(X\) der reelle Theil von
\[
f(\log t+i\BareRoot{\frac{kk}{kk+1}}\mathord{.}u)
\]
\noindent und für \(Y\) der imaginäre, nach Weglassung des Factors \(i\), angenommen.
%
\par\indent\SourceLeaf{208}%
Setzt man für \(f\) z. B. eine Exponentialgrösse, nemlich
\[
f\upsilon=he^{\upsilon}
\]
\noindent wo \(h\) constant ist und \(e\) die Basis der hyperbolischen Logarithmen bedeutet, so hat man die einfachste Darstellung
\[
X=ht\cos\BareRoot{\frac{kk}{kk+1}}\mathord{.}u,\quad
Y=ht\sin\BareRoot{\frac{kk}{kk+1}}\mathord{.}u
\]

Die Anwendung der Formeln des 7. Art. gibt hier
\[
n=(kk+1)tt,\quad N=1
\]
\noindent und, da \(\varphi\upsilon=\varphi^{\prime}\upsilon=he^{\upsilon}\),
\[
\varphi(\log t+i\BareRoot{\frac{kk}{kk+1}}\mathord{.}u)\mathord{.}\varphi^{\prime}(\log t-i\BareRoot{\frac{kk^{\prime}}{kk+1}}\mathord{.}u)=hhtt
\]
\noindent folglich
\[
m=\frac{h}{\BareRoot{(kk+1)}}
\]
\noindent also constant. Macht man also noch
\[
h=\BareRoot{(kk+1)}
\]
\noindent so wird die Darstellung eine vollkommne Abwicklung.

\Article{10}
Es sei drittens die Kugelfläche, deren Halbmesser \(=a\), in der Ebne darzustellen. Wir setzen hier
\[
\begin{aligned}
x&=a\cos t\mathord{.}\sin u\\
y&=a\sin t\mathord{.}\sin u\\
z&=a\cos u
\end{aligned}
\]
\noindent wodurch wir erhalten
\[
\omega=aa\sin u^2\,\mathrm{d}t^2+aa\,\mathrm{d}u^2
\]
\noindent Die Differentialformel \(\omega=0\) gibt folglich
\[
\mathrm{d}t\mp i\mathord{.}\frac{\mathrm{d}u}{\sin u}=0
\]
\noindent und deren Integration
\[
t\pm i\log\mathrm{cotang}\tfrac{1}{2}u=\text{Const.}
\]
%
\par\indent\SourceLeaf{209}%
Es wird daher, wenn wir wiederum durch die Charakteristik \(f\) eine willkürliche Funktion andeuten, \(X\) dem reellen und \(iY\) dem imaginären Theile von
\[
f(t+i\log\mathrm{cotang}\tfrac{1}{2}u)
\]
\noindent gleich gesetzt werden müssen. Wir wollen ein Paar specielle Fälle dieser allgemeinen Auflösung anführen.

Wählt man für \(f\) eine lineäre Function, indem man \(f\upsilon=k\upsilon\) setzt, so wird
\[
X=kt,\quad Y=k\log\mathrm{cotang}\tfrac{1}{2}u
\]
\noindent Auf die Erde angewandt, ist dies, wenn man \(t\) die geographische Länge, \(90^{0}-u\) die Breite bedeuten lässt, offenbar mit \textsc{Mercators} Projection einerlei. Für das Vergrösserungsverhältniss geben hier die Formeln des 7. Artikels
\[
m=\frac{k}{a\sin u}
\]

Nimmt man für \(f\) eine imaginäre Exponentialfunction, und zwar zuerst die einfachste \(f\upsilon=ke^{i\upsilon}\), so wird
\[
f(t+i\log\mathrm{cotang}\tfrac{1}{2}u)=ke^{\log\mathrm{tang}\frac{1}{2}u+it}=k\,\mathrm{tang}\tfrac{1}{2}u(\cos t+i\sin t)
\]
\noindent und
\[
X=k\,\mathrm{tang}\tfrac{1}{2}u\mathord{.}\cos t,\quad
Y=k\,\mathrm{tang}\tfrac{1}{2}u\mathord{.}\sin t
\]
\noindent welches, wie man leicht sieht, die stereographische Polarprojection ist.

Setzt man allgemeiner \(f\upsilon=ke^{i\lambda\upsilon}\), so wird
\[
X=k\,\mathrm{tang}\tfrac{1}{2}u^{\lambda}\mathord{.}\cos\lambda t,\quad
Y=k\,\mathrm{tang}\tfrac{1}{2}u^{\lambda}\mathord{.}\sin\lambda t
\]
\noindent Für das Vergrösserungsverhältniss erhalten wir hier
\[
n=aa\sin u^2,\quad N=1,\quad\varphi\upsilon=i\lambda ke^{i\lambda\upsilon}
\]
\noindent und hieraus
\[
m=\frac{\lambda k\,\mathrm{tang}\frac{1}{2}u^{\lambda}}{a\sin u}
\]

Man sieht, dass hier die Darstellung aller Punkte, für welche \(u\) constant ist, in Einen Kreis, und die Darstellung aller Punkte, für welche \(t\) constant ist, in Eine gerade Linie fällt, wie auch, dass die allen verschiedenen Werthen von \(u\) angehörigen Kreise concentrisch sind. Dies gibt eine sehr zweckmässige Kartenprojection, wenn nur ein Theil der Kugelfläche darzustellen ist, und man thut dann am besten, \(\lambda\) so zu wählen, dass das Vergrösserungsverhältniss für die
%
\SourceLeaf{210}
äussersten Werthe von \(u\) gleich gross wird, wodurch es gegen die Mitte zu seinen kleinsten Werth erhält. Sind diese äussersten Werthe von \(u\) diese \(u^{0}\) und \(u^{\prime}\), so wird man demnach setzen müssen:
\[
\lambda=\frac{\log\sin u^{\prime}-\log\sin u^{0}}{\log\mathrm{tang}\frac{1}{2}u^{\prime}-\log\mathrm{tang}\frac{1}{2}u^{0}}
\]
\noindent Die Blätter von Herrn Professor \textsc{Harding}'s Sternkarten Nr. 19---26 sind nach dieser Projection gezeichnet.

\Article{11}
Man kann die allgemeine Auflösung für das im vorhergehenden Artikel behandelte Beispiel noch in einer andern Form aufstellen, die wir ihrer Eleganz wegen hier noch beifügen zu müssen glauben.

In Folge des im 6. Art. Vorgetragenen wird, da
\[
\mathrm{tang}\tfrac{1}{2}u(\cos t+i\sin t)
\]
\noindent eine Function von
\[
t+i\log\mathrm{cotang}\tfrac{1}{2}u
\]
\noindent ist, und
\[
\mathrm{tang}\tfrac{1}{2}u(\cos t+i\sin t)=\frac{\sin u\cos t+i\sin u\sin t}{1+\cos u}=\frac{x+iy}{a+z}
\]
\noindent die allgemeine Auflösung auch durch
\[
X+iY=f\frac{x+iy}{a+z},\quad X-iY=f^{\prime}\frac{x-iy}{a+z}
\]
\noindent dargestellt werden können, d. i. \(X\) muss dem reellen und \(iY\) dem imaginären Theil von \(f\frac{x+iy}{a+z}\) gleich gesetzt werden, indem \(f\) eine willkürliche Function bezeichnet. Anstatt \(f\frac{x+iy}{a+z}\) kann man, wie man leicht sieht, auch eine willkürliche Function von \(\frac{y+iz}{a+x}\), oder von \(\frac{z+ix}{a+y}\) nehmen.

\Article{12}
Wir wollen viertens die Darstellung der Oberfläche des Revolutions-Ellipsoids in der Ebne betrachten. Es seien \(a\) und \(b\) die beiden halben Hauptaxen des Ellipsoids, so dass
\[
\begin{aligned}
x&=a\cos t\sin u\\
y&=a\sin t\sin u\\
z&=b\cos u
\end{aligned}
\]
%
\SourceLeaf{211}%
\noindent gesetzt werden kann. Hier wird also
\[
\omega=aa\sin u^2\,\mathrm{d}t^2+(aa\cos u^2+bb\sin u^2)\mathrm{d}u^2
\]
\noindent und die Differentialformel \(\omega=0\) gibt, wenn wir Kürze halber \(\BareRoot{(1-\frac{bb}{aa})}=\varepsilon\) setzen (insofern die Revolutionshalbaxe \(b<a\)),
\[
0=\mathrm{d}t\mp i\,\mathrm{d}u\mathord{.}\BareRoot{(\mathrm{cotang}\,u^2+1-\varepsilon\varepsilon)}
\]

Setzt man hier
\[
\BareRoot{(1-\varepsilon\varepsilon)}\mathord{.}\mathrm{tang}\,u=\mathrm{tang}\,w
\]
\noindent wo, bei der Anwendung auf das Erdsphäroid, \(90^{0}-w\) die geographische Breite und \(t\) die Länge vorstellen wird, so verwandelt sich diese Gleichung in
\[
0=\mathrm{d}t\mp i\,\mathrm{d}w\mathord{.}\frac{1-\varepsilon\varepsilon}{(1-\varepsilon\varepsilon\cos w^2)\sin w}
\]
\noindent deren Integration
\[
\text{Const.}=t\pm i\log\mathord{.}\Bigl\{\mathrm{cotang}\tfrac{1}{2}w\mathord{.}\Bigl(\frac{1-\varepsilon\cos w}{1+\varepsilon\cos w}\Bigr)^{\frac{1}{2}\varepsilon}\Bigr\}
\]
\noindent gibt. Man hat daher, indem \(f\) eine willkürliche Function bedeutet, für \(X\) den reellen und für \(iY\) den imaginären Theil von
\[
f\Bigl(t+i\log\Bigl\{\mathrm{cotang}\tfrac{1}{2}w\mathord{.}\Bigl(\frac{1-\varepsilon\cos w}{1+\varepsilon\cos w}\Bigr)^{\frac{1}{2}\varepsilon}\Bigr\}\Bigr)
\]
\noindent zu nehmen. --- Wählt man für \(f\) eine lineäre Function, d. i. \(f\upsilon=k\upsilon\), so wird
\[
X=kt,\quad Y=k\log\mathrm{cotang}\tfrac{1}{2}w-\tfrac{1}{2}k\varepsilon\log\frac{1+\varepsilon\cos w}{1-\varepsilon\cos w}
\]
\noindent welches eine der \textsc{Mercator}schen analoge Projection gibt.

Nimmt man hingegen für \(f\) eine imaginäre Exponentialfunction \(f\upsilon=ke^{i\lambda\upsilon}\), so wird
\[
\begin{aligned}
X&=k\mathord{.}\mathrm{tang}\tfrac{1}{2}w^{\lambda}\mathord{.}\Bigl(\frac{1+\varepsilon\cos w}{1-\varepsilon\cos w}\Bigr)^{\frac{1}{2}\varepsilon\lambda}\mathord{.}\cos\lambda t,\\
Y&=k\,\mathrm{tang}\tfrac{1}{2}w^{\lambda}\mathord{.}\Bigl(\frac{1+\varepsilon\cos w}{1-\varepsilon\cos w}\Bigr)^{\frac{1}{2}\varepsilon\lambda}\mathord{.}\sin\lambda t
\end{aligned}
\]
\noindent welches, wenn man \(\lambda=1\) setzt, eine der stereographischen Polarprojection analoge, und allgemein, eine zur Darstellung eines Theils der Erdoberfläche, insofern man auf die Abplattung Rücksicht nehmen soll, sehr zweckmässige Projection gibt.

Was über den andern Fall, wo \(b>a\) ist, zu sagen ist, lässt sich zwar leicht aus dem vorhergehenden unmittelbar ableiten, wo, wenn man dieselben
%
\SourceLeaf{212}
Bezeichnungen beibehält, \(\varepsilon\) imaginär, aber \((\frac{1+\varepsilon\cos w}{1-\varepsilon\cos w})^{\frac{1}{2}\varepsilon}\) doch wieder reell wird. Der Vollständigkeit wegen wollen wir jedoch die Formeln für diesen Fall noch besonders beifügen, und gleich Anfangs \(\BareRoot{(\frac{bb}{aa}-1)}=\eta\) setzen. Man hat dann \(w\) durch die Gleichung
\[
\BareRoot{(1+\eta\eta)}\mathord{.}\mathrm{tang}\,u=\mathrm{tang}\,w
\]
\noindent zu bestimmen, und die Differentialgleichung
\[
0=\mathrm{d}t\mp i\,\mathrm{d}w\mathord{.}\frac{1+\eta\eta}{(1+\eta\eta\cos w^2)\sin w}
\]
\noindent wird das Integral
\[
\text{Const.}=t\pm i(\log\mathrm{cotang}\tfrac{1}{2}w+\eta\,\mathrm{Arc}\,\mathrm{tang}.\,\eta\cos w)
\]
\noindent geben, so dass \(X\) für den reellen und \(iY\) für den imaginären Theil von
\[
f(t+i(\log\mathrm{cotang}\tfrac{1}{2}w+\eta\,\mathrm{Arc}\,\mathrm{tang}.\,\eta\cos w))
\]
\noindent wird genommen werden müssen. Die Gegenstücke der beiden obigen speciellen Anwendungen ergeben sich hieraus von selbst. Nach der erstern wird
\[
X=kt,\qquad Y=k\log\mathrm{cotang}\tfrac{1}{2}w+\eta k\,\mathrm{Arc}\,\mathrm{tang}.\,\eta\cos w
\]
\noindent nach der andern
\[
\begin{aligned}
X&=k\,\mathrm{tang}\tfrac{1}{2}w^{\lambda}\mathord{.}e^{-\eta\lambda\,\mathrm{Arc}\,\mathrm{tang}.\,\eta\cos w}\mathord{.}\cos\lambda t\\
Y&=k\,\mathrm{tang}\tfrac{1}{2}w^{\lambda}\mathord{.}e^{-\eta\lambda\,\mathrm{Arc}\,\mathrm{tang}.\,\eta\cos w}\mathord{.}\sin\lambda t
\end{aligned}
\]
\noindent gesetzt werden müssen.

\Article{13}
Als letztes Beispiel wollen wir die allgemeine Darstellung der Oberfläche des Umdrehungs-Ellipsoids auf der Kugelfläche betrachten. Für jenes wollen wir die Bezeichnungen des vorhergehenden Artikels beibehalten, den Halbmesser der Kugelfläche \(=A\), und
\[
\begin{aligned}
X&=A\cos T\sin U\\
Y&=A\sin T\sin U\\
Z&=A\cos U
\end{aligned}
\]
%
\SourceLeaf{213}%
\noindent setzen. Wenn man hier die allgemeine Auflösung des 5. Artikels zur Anwendung bringt, so findet man, dass, indem \(f\) eine willkürliche Function bedeutet, \(T\) dem reellen und \(i\log\mathrm{cotang}\tfrac{1}{2}U\) dem imaginären Theile von
\[
f(t+i\log\{\mathrm{cotang}\tfrac{1}{2}w\mathord{.}(\frac{1-\varepsilon\cos w}{1+\varepsilon\cos w})^{\frac{1}{2}\varepsilon}\})
\]
\noindent gleich gesetzt werden muss\footnote{Wir übergehen hier theils die zweite Auflösung des 5. Artikels, die sich von der obigen nur durch Vertauschung von \(-T\) gegen \(+T\) unterscheiden und einer verkehrten Darstellung entsprechen würde, theils den Fall eines länglichen Ellipsoids, dessen Behandlung nach dem, was im vorigen Art. vorgekommen, sich aus der des abgeplatteten von selbst ergibt.}.

Die einfachste Auflösung wird sein, \(f\upsilon=\upsilon\) zu setzen, wodurch
\[
T=t,\qquad \mathrm{tang}\tfrac{1}{2}U=\mathrm{tang}\tfrac{1}{2}w\mathord{.}(\frac{1+\varepsilon\cos w}{1-\varepsilon\cos w})^{\frac{1}{2}\varepsilon}
\]
\noindent wird. Dies bietet eine für die höhere Geodäsie überaus brauchbare Transformation dar, von welcher Benutzung wir jedoch hier nur einiges und nur kurz andeuten können. Wenn nemlich auf der Oberfläche des Ellipsoids und der Kugel diejenigen Punkte als einander correspondirend angesehen werden, die einerlei Länge haben, und deren Breiten resp. \(90^{0}-w\), \(90^{0}-U\), vermöge der angeführten Gleichung zusammenhangen, so entspricht einem System von, verhältnissmässig, kleinen Dreiecken (und das werden diejenigen immer sein, die zur wirklichen Messung dienen können), die auf der Oberfläche des Sphäroids durch kürzeste Linien gebildet werden, auf der Kugelfläche ein System von Dreiecken, deren Winkel den correspondirenden auf dem Sphäroid \textit{genau} gleich sind, und deren Seiten von grössten Kreisbogen so wenig abweichen, dass sie in den meisten Fällen, wo nicht die alleräusserste Schärfe verlangt wird, als damit zusammenfallend betrachtet werden können, so wie auch da, wo die grösste Genauigkeit gefordert wird, die Abweichung vom grössten Kreise leicht mit aller nöthigen Schärfe durch einfache Formeln sich berechnen lässt. Man kann daher das ganze System, nachdem man zuerst eine Dreiecksseite auf die Kugelfläche gehörig übertragen hat, ganz so, als wenn es auf dieser selbst läge, vermittelst der Winkel berechnen, nöthigenfalls mit der eben angedeuteten Modification, für alle Punkte des Systems die Werthe von \(T\) und \(U\) bestimmen, und von letztern auf die correspondirenden Werthe von \(w\) (am einfachsten vermittelst einer äusserst leicht zu construirenden Hülfstafel) zurückgehen.
%
\par\indent\SourceLeaf{214}%
Insofern ein Dreiecksnetz sich doch immer nur über einen sehr mässigen Theil der Erdoberfläche erstreckt, lässt sich der erwähnte Zweck noch vollkommner erreichen, wenn man die allgemeine Auflösung noch etwas generalisirt, und nicht \(f\upsilon=\upsilon\), sondern \(f\upsilon=\upsilon+\text{Const.}\) annimmt. Offenbar würde hiedurch gar nichts gewonnen, wenn man dieser Constante einen reellen Werth beilegte, weil dadurch lediglich \(T\) und \(t\) um diese Constante verschieden, also nur die Anfangspunkte der Längen ungleich werden würden. Allein ganz anders verhält es sich, wenn man der Constante einen imaginären Werth beilegt. Setzt man dieselbe \(=-i\log k\), so wird
\[
T=t,\qquad \mathrm{tang}\tfrac{1}{2}U=k\,\mathrm{tang}\tfrac{1}{2}w\mathord{.}(\frac{1+\varepsilon\cos w}{1-\varepsilon\cos w})^{\frac{1}{2}\varepsilon}
\]
\par\indent Um hier über den zweckmässigsten Werth von \(k\) entscheiden zu können, müssen wir vor allen Dingen das Vergrösserungsverhältniss bestimmen.

Es wird hier, in den Zeichen des 5. und 7. Artikels
\[
\begin{aligned}
n&=aa\sin u^2\\
N&=AA\sin U^2\\
\varphi\upsilon&=1
\end{aligned}
\]
\par\indent Also
\[
\begin{aligned}
m&=\frac{A\sin U}{a\sin u}=\frac{A\sin U}{a\sin w}\mathord{.}\BareRoot{(1-\varepsilon\varepsilon\cos w^2)}\\
&=\frac{A}{a}\mathord{.}\frac{k(1-\varepsilon\varepsilon\cos w^2)^{\frac{1}{2}+\frac{1}{2}\varepsilon}}{\cos\frac{1}{2}w^2(1-\varepsilon\cos w)^{\varepsilon}+kk\sin\frac{1}{2}w^2(1+\varepsilon\cos w)^{\varepsilon}}
\end{aligned}
\]
\noindent welches Verhältniss also bloss von der Breite abhängt. Die möglichst geringste Abweichung von vollkommner Aehnlichkeit erhält man, wenn man \(k\) so bestimmt, dass \(m\) für die äussersten Breiten gleich grosse Werthe erhält, wodurch von selbst \(m\) bei der mittlern Breite seinem grössten oder kleinsten Werthe sehr nahe sein wird. Bezeichnet man die äussersten Werthe von \(w\) durch \(w^{0}\) und \(w^{\prime}\), so erhält man auf diese Weise
\[
k=\BareRoot{\frac{\displaystyle\frac{\cos\frac{1}{2}{w^{0}}^{2}(1-\varepsilon\cos w^{0})^{\varepsilon}}{(1-\varepsilon\varepsilon\cos {w^{0}}^{2})^{\frac{1}{2}+\frac{1}{2}\varepsilon}}-\frac{\cos\frac{1}{2}{w^{\prime}}^{2}(1-\varepsilon\cos w^{\prime})^{\varepsilon}}{(1-\varepsilon\varepsilon\cos {w^{\prime}}^{2})^{\frac{1}{2}+\frac{1}{2}\varepsilon}}}{\displaystyle\frac{\sin\frac{1}{2}{w^{\prime}}^{2}(1+\varepsilon\cos w^{\prime})^{\varepsilon}}{(1-\varepsilon\varepsilon\cos {w^{\prime}}^{2})^{\frac{1}{2}+\frac{1}{2}\varepsilon}}-\frac{\sin\frac{1}{2}{w^{0}}^{2}(1+\varepsilon\cos w^{0})^{\varepsilon}}{(1-\varepsilon\varepsilon\cos {w^{0}}^{2})^{\frac{1}{2}+\frac{1}{2}\varepsilon}}}}
\]
\noindent Um zu erfahren, bei welcher Breite \(m\) seinen grössten oder kleinsten Werth erhält, haben wir
%
\SourceLeaf{215}%
\[
\begin{aligned}
\frac{\mathrm{d}m}{m}&=\mathrm{cotang}\,U\mathord{.}\mathrm{d}u-\mathrm{cotang}\,w\mathord{.}\mathrm{d}w+\frac{\varepsilon\varepsilon\cos w\mathord{.}\sin w\mathord{.}\mathrm{d}w}{1-\varepsilon\varepsilon\cos w^2}\\
\frac{\mathrm{d}U}{\sin U}&=\frac{\mathrm{d}w}{\sin w}-\frac{\varepsilon\varepsilon\sin w\mathord{.}\mathrm{d}w}{1-\varepsilon\varepsilon\cos w^2}=\frac{(1-\varepsilon\varepsilon)\mathrm{d}w}{(1-\varepsilon\varepsilon\cos w^2)\sin w}
\end{aligned}
\]
\noindent und hieraus
\[
\frac{\mathrm{d}m}{m}=\frac{(1-\varepsilon\varepsilon)\mathrm{d}w}{\sin w(1-\varepsilon\varepsilon\cos w^2)}\mathord{.}(\cos U-\cos w)
\]
\noindent Hieraus erhellt, dass \(m\) da seinen grössten oder kleinsten Werth erhält, wo \(U=w\) wird; bezeichnet man den Werth von \(w\) an dieser Stelle durch \(W\), so wird
\[
k=(\frac{1-\varepsilon\cos W}{1+\varepsilon\cos W})^{\frac{1}{2}\varepsilon}\quad\text{oder}\quad \cos W=\frac{1-k^{\frac{2}{\varepsilon}}}{\varepsilon(1+k^{\frac{2}{\varepsilon}})}
\]
\noindent woraus man \(W\) bestimmen kann, wenn \(k\) nach der obigen Formel berechnet ist. Für die Ausübung wird inzwischen auf die ganz genaue Gleichheit der Werthe von \(m\) an den äussersten Breiten wenig ankommen, und man kann sich begnügen, für \(90^{0}-W\) ungefähr die mittlere Breite zu wählen, und daraus \(k\) abzuleiten. Den allgemeinen Zusammenhang zwischen \(U\) und \(w\) gibt dann die Formel
\[
\mathrm{tang}\tfrac{1}{2}U=\mathrm{tang}\tfrac{1}{2}w\left\{\frac{(1-\varepsilon\cos W)(1+\varepsilon\cos w)}{(1+\varepsilon\cos W)(1-\varepsilon\cos w)}\right\}^{\frac{1}{2}\varepsilon}
\]
\noindent Zur wirklichen numerischen Berechnung ist es jedoch vortheilhafter, Reihen anzuwenden, denen man verschiedene Formen geben kann, bei deren Entwicklung wir uns aber hier nicht aufhalten.

Da man übrigens leicht sieht, dass für \(w<W\), \(U>w\), also \(\cos U-\cos w\) und mithin auch \(\frac{\mathrm{d}m}{\mathrm{d}w}\) negativ; und für \(w>W\), \(U<w\), mithin \(\frac{\mathrm{d}m}{\mathrm{d}w}\) positiv wird, so ist klar, dass für \(w=U=W\) der Werth von \(m\) allemal ein Minimum wird, und zwar
\[
=\frac{A}{a}\BareRoot{(1-\varepsilon\varepsilon\cos W^2)}
\]
\noindent Wählt man also den Halbmesser der Kugel \(A=\frac{a}{\BareRoot{(1-\varepsilon\varepsilon\cos W^2)}}\), so ist die Darstellung unendlich kleiner Theile des Ellipsoids bei der Breite \(90^{0}-W\) dem Urbilde nicht bloss ähnlich, sondern gleich, bei andern Breiten aber grösser.

Man kann den Logarithmen von \(m\) mit Vortheil in eine nach den Potenzen von \(\cos U-\cos W\) fortlaufende Reihe entwickeln, deren erste für die Ausübung zureichende Glieder diese sind
%
\SourceLeaf{216}%
\[
\begin{aligned}
\log\mathrm{hyp}.\,m&=\log\{\frac{A}{a}\BareRoot{(1-\varepsilon\varepsilon\cos W^2)}\}+\frac{\varepsilon\varepsilon}{2(1-\varepsilon\varepsilon)}\mathord{.}(\cos U-\cos W)^2\\
&\qquad-\frac{2\varepsilon^4\cos W}{3(1-\varepsilon\varepsilon)^2}\mathord{.}(\cos U-\cos W)^3\ .\ .\ .\ .
\end{aligned}
\]
\par\indent Wenn also z. B. die Dänische Monarchie innerhalb der Grenzen der Breite \(53^{0}\) und \(58^{0}\) auf diese Weise auf die Kugelfläche übertragen und \(W=34^{0}\,30^{\prime}\) gesetzt wird, so wird bei der Abplattung \(\frac{1}{303}\) die Darstellung an den Grenzen, linearisch gerechnet, nur um \(\frac{1}{530000}\) vergrössert.

Wir müssen uns hier damit begnügen, nur eine kurze Andeutung von \textit{einer} Benutzungsart des Uebertragens der Figuren in der höhern Geodäsie gegeben zu haben, und eine angemessene Ausführung für einen andern Ort versparen.

\Article{14}
Es bleibt uns noch übrig, einen in unsrer allgemeinen Auflösung vorkommenden Umstand hier etwas ausführlicher zu betrachten. Wir haben im 5. Artikel gezeigt, dass allemal zwei Auflösungen statt finden, indem entweder \(P+iQ\) einer Function von \(p+iq\), und \(P-iQ\) einer Function von \(p-iq\) gleich werden muss; oder \(P+iQ\) einer Function von \(p-iq\), und \(P-iQ\) einer Function von \(p+iq\). Wir wollen nun noch zeigen, dass allemal bei der einen Auflösung die Theile in der Darstellung zugleich eine ähnliche Lage haben, wie im Dargestellten; bei der andern Auflösung hingegen verkehrt liegen; zugleich wollen wir das Criterium angeben, nach welchem dieses a priori unterschieden werden kann.

Zuvörderst bemerken wir, dass von vollkommner oder verkehrter Aehnlichkeit nur insofern die Rede sein kann, als an jeder der beiden Flächen zwei Seiten unterschieden werden, wovon die eine als die obere, die andere als die untere betrachtet wird. Da dieses an sich etwas willkürliches ist, so sind beide Auflösungen gar nicht wesentlich verschieden, und eine verkehrte Aehnlichkeit wird zur vollkommnen, sobald man bei der einen Fläche die vorher als obere betrachtete Seite zur untern macht. Bei unsrer Auflösung konnte daher diese Unterscheidung gar nicht vorkommen, da die Flächen bloss durch die Coordinaten ihrer Punkte bestimmt wurden. Will man auf diesen Unterschied eingehen, so muss zuvor die Natur der Flächen auf eine andere Art festgelegt werden, welche ihn mit in sich fasst. Zu diesem Zweck wollen wir annehmen, dass die Natur der ersten Fläche durch die Gleichung \(\psi=0\) bestimmt werde, wo \(\psi\) eine gegebne einförmige Function von \(x,y,z\) ist. In allen Punkten der Fläche wird also der
%
\SourceLeaf{217}
Werth von \(\psi\) verschwinden, und in allen Punkten des Raumes, welche der Fläche nicht angehören, wird er nicht verschwinden. Bei einem Durchgange durch die Fläche wird also, wenigstens allgemein zu reden, der Werth von \(\psi\) aus dem Positiven ins Negative, bei dem entgegengesetzten aus dem Negativen ins Positive übergehen, oder auf der einen Seite der Fläche wird der Werth von \(\psi\) positiv, auf der andern negativ sein: die erstere wollen wir als die obere, die andere als die untere betrachten. Ganz eben so soll es bei der zweiten Fläche gehalten werden, indem ihre Natur durch die Gleichung \(\Psi=0\) bestimmt wird, wo \(\Psi\) eine gegebne einförmige Function der Coordinaten \(X,Y,Z\) ist. Es gebe ferner die Differentiation
\[
\begin{aligned}
\mathrm{d}\psi&=e\,\mathrm{d}x+g\,\mathrm{d}y+h\,\mathrm{d}z\\
\mathrm{d}\Psi&=E\,\mathrm{d}X+G\,\mathrm{d}Y+H\,\mathrm{d}Z
\end{aligned}
\]
\noindent wo \(e,g,h\) Functionen von \(x,y,z\) und \(E,G,H\) Functionen von \(X,Y,Z\) sein werden.

Da die Betrachtungen, durch welche wir zu dem vorgesetzten Ziele gelangen müssen, obwohl an sich nicht schwierig, doch etwas ungewöhnlicher Art sind, so wollen wir uns bemühen, ihnen die grösste Klarheit zu geben. Wir wollen zwischen den beiden einander entsprechenden Darstellungen auf dem Flächen, deren Gleichungen \(\psi=0\) und \(\Psi=0\) sind, sechs Zwischen-Darstellungen in der Ebene annehmen, so dass acht verschiedene Darstellungen in Betracht kommen, nemlich
\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{@{}lll@{}}
\multicolumn{3}{r}{\parbox{1.55in}{\raggedright indem als correspondirend betrachtet werden die Punkte, deren Coordinaten resp. \(=\)}}\\[2pt]
1\textsuperscript{s}&das Urbild in der Fläche, deren Gleichung \(\psi=0\) . .&\(x,\ y,\ z\)\\
2\textsuperscript{s}&Darstellung in der Ebene . . . . . . . . . . . . . . . . . . . . .&\(x,\ y,\ 0\)\\
3\textsuperscript{s}&\quad „\quad „\quad „\quad „\quad . . . . . . . . . . . . . . . . . . . . .&\(t,\ u,\ 0\)\\
4\textsuperscript{s}&\quad „\quad „\quad „\quad „\quad . . . . . . . . . . . . . . . . . . . . .&\(p,\ q,\ 0\)\\
5\textsuperscript{s}&\quad „\quad „\quad „\quad „\quad . . . . . . . . . . . . . . . . . . . . .&\(P,\ Q,\ 0\)\\
6\textsuperscript{s}&\quad „\quad „\quad „\quad „\quad . . . . . . . . . . . . . . . . . . . . .&\(T,\ U,\ 0\)\\
7\textsuperscript{s}&\quad „\quad „\quad „\quad „\quad . . . . . . . . . . . . . . . . . . . . .&\(X,\ Y,\ 0\)\\
8\textsuperscript{s}&Abbildung in der Fläche, deren Gleichung \(\Psi=0\) . .&\(X,\ Y,\ Z\)
\end{tabular}\endgroup
\end{center}
\par\indent Wir wollen nun diese verschiedenen Darstellungen unter einander lediglich in Beziehung auf die gegenseitige \textit{Lage} der unendlich kleinen Linearelemente ver%
%
\SourceLeaf{218}%
gleichen, indem wir das Grössenverhältniss ganz bei Seite setzen; als ähnlichliegend werden also zwei Darstellungen betrachtet, wenn von zwei aus Einem Punkte ausgehenden Linearelementen dem in der einen Darstellung rechts liegenden auch in der andern das rechts liegende entspricht: im entgegengesetzten Falle werden sie verkehrtliegende heissen. Bei der Ebne, von Nro. 2---7 wird immer die Seite, wo die positiven Werthe der dritten Coordinate liegen, als die obere betrachtet; bei der ersten und letzten Fläche hingegen ist die Unterscheidung der obern und untern Seite bloss von dem positiven oder negativen Werthe von \(\psi\) und \(\Psi\) abhängig, wie schon oben festgesetzt ist.

Hier ist nun zuvörderst klar, dass für jede Stelle der ersten Fläche, wo man bei ungeändertem \(x\) und \(y\) durch ein positives Increment von \(z\) auf deren obere Seite kommt, die Darstellung in 2 mit der in 1 ähnlichliegend sein wird; dies wird also offenbar überall zutreffen, wo \(h\) positiv ist; und das Gegentheil wird bei einem negativen \(h\) eintreten, wo die Darstellungen verkehrt liegend sein werden.

Auf dieselbe Weise werden die Darstellungen in 7 und 8 ähnlich liegend oder verkehrt liegend sein, jenachdem \(H\) positiv oder negativ ist.

Um die Darstellungen in 2 und 3 unter sich zu vergleichen, sei in der erstern \(\mathrm{d}s\) die Länge einer unendlich kleinen Linie von dem Punkte, dessen Coordinaten \(x,y\), zu einem andern, dessen Coordinaten \(x+\mathrm{d}x,y+\mathrm{d}y\) sind, und \(l\) dessen Neigung gegen die Abscissenlinie wachsend in dem Sinn, in welchem man von der Axe der \(x\) zu der Axe der \(y\) übergeht, also
\[
\mathrm{d}x=\mathrm{d}s\mathord{.}\cos l,\quad \mathrm{d}y=\mathrm{d}s\mathord{.}\sin l
\]
\noindent In der Darstellung 3 sei \(\mathrm{d}\sigma\) die Grösse der Linie, welche der \(\mathrm{d}s\) entspricht, und ihre Neigung zur Abscissenlinie, wie vorhin verstanden, \(\lambda\), so dass
\[
\mathrm{d}t=\mathrm{d}\sigma\mathord{.}\cos\lambda,\quad \mathrm{d}u=\mathrm{d}\sigma\mathord{.}\sin\lambda
\]
\noindent Man hat also, in den Bezeichnungen des 4. Artikels
\[
\begin{aligned}
\mathrm{d}s\mathord{.}\cos l&=\mathrm{d}\sigma(a\cos\lambda+a^{\prime}\sin\lambda)\\
\mathrm{d}s\mathord{.}\sin l&=\mathrm{d}\sigma(b\cos\lambda+b^{\prime}\sin\lambda)
\end{aligned}
\]
\noindent folglich
\[
\mathrm{tang}\,l=\frac{b\cos\lambda+b^{\prime}\sin\lambda}{a\cos\lambda+a^{\prime}\sin\lambda}
\]
%
\SourceLeaf{219}%
\noindent Betrachtet man nun \(x\) und \(y\) als constant, und \(l,\lambda\) als veränderlich, so gibt die Differentiation
\[
\begin{aligned}
\frac{\mathrm{d}l}{\mathrm{d}\lambda}&=\frac{ab^{\prime}-ba^{\prime}}{(a\cos\lambda+a^{\prime}\sin\lambda)^2+(b\cos\lambda+b^{\prime}\sin\lambda)^2}\\
&=(ab^{\prime}-ba^{\prime})\mathord{.}\frac{\mathrm{d}\sigma^2}{\mathrm{d}s^2}
\end{aligned}
\]
\noindent Man sieht also, dass jenachdem \(ab^{\prime}-ba^{\prime}\) positiv \textit{oder} negativ ist, \(l\) und \(\lambda\) immer zugleich wachsen, \textit{oder} sich entgegengesetzt ändern, und also im erstern Fall die Darstellungen 2 und 3 ähnlich liegend, im andern verkehrt liegend sind.

Aus der Verbindung dieses Resultats mit dem vorhingefundenen ergibt sich, dass die Darstellungen in 1 und 3 ähnlich liegend oder verkehrt liegend sind, je nachdem \(\frac{ab^{\prime}-ba^{\prime}}{h}\) positiv oder negativ ist.

Da auf der Fläche, deren Gleichung \(\psi=0\) ist,
\[
e\,\mathrm{d}x+g\,\mathrm{d}y+h\,\mathrm{d}z=0
\]
\noindent also auch
\[
(ea+gb+hc)\mathrm{d}t+(ea^{\prime}+gb^{\prime}+hc^{\prime})\mathrm{d}u=0
\]
\noindent wird, wie auch immer das Verhältniss von \(\mathrm{d}t\) und \(\mathrm{d}u\) gewählt wird, so muss offenbar identisch
\[
ea+gb+hc=0,\qquad ea^{\prime}+gb^{\prime}+hc^{\prime}=0
\]
\noindent werden, woraus folgt, dass \(e,g,h\) resp. den Grössen \(bc^{\prime}-cb^{\prime},ca^{\prime}-ac^{\prime},ab^{\prime}-ba^{\prime}\) proportional sind, also
\[
\frac{bc^{\prime}-cb^{\prime}}{e}=\frac{ca^{\prime}-ac^{\prime}}{g}=\frac{ab^{\prime}-ba^{\prime}}{h}
\]
\noindent Man kann also, welchen dieser drei Ausdrücke man will, oder wenn man mit der ihrer Natur nach positiven Grösse \(ee+gg+hh\) multiplicirt, die sich ergebende symmetrische Grösse
\[
ebc^{\prime}+gca^{\prime}+hab^{\prime}-ecb^{\prime}-gac^{\prime}-hba^{\prime}
\]
\noindent als Criterium der ähnlichen oder verkehrten Lage der Theile in den Darstellungen 1 und 3 anwenden.

Ganz eben so wird ähnliche oder verkehrte Lage der Theile in den Darstellungen 6 und 8 von dem positiven oder negativen Werthe der Grösse
\[
\frac{BC^{\prime}-CB^{\prime}}{E}=\frac{CA^{\prime}-AC^{\prime}}{G}=\frac{AB^{\prime}-BA^{\prime}}{H}
\]
%
\SourceLeaf{220}%
\noindent oder wenn man lieber will, der symmetrischen
\[
EBC^{\prime}+GCA^{\prime}+HAB^{\prime}-ECB^{\prime}-GAC^{\prime}-HBA^{\prime}
\]
\noindent abhangen.

Die Vergleichung der Darstellungen in 3 und 4 beruht auf ganz ähnlichen Gründen, wie die von 2 und 3, und die ähnliche oder verkehrte Lage der Theile hängt von dem positiven oder negativen Zeichen der Grösse
\[
(\frac{\mathrm{d}p}{\mathrm{d}t})\mathord{.}(\frac{\mathrm{d}q}{\mathrm{d}u})-(\frac{\mathrm{d}p}{\mathrm{d}u})\mathord{.}(\frac{\mathrm{d}q}{\mathrm{d}t})
\]
\noindent ab; und eben so bestimmt das positive oder negative Zeichen von
\[
(\frac{\mathrm{d}P}{\mathrm{d}T})\mathord{.}(\frac{\mathrm{d}Q}{\mathrm{d}U})-(\frac{\mathrm{d}P}{\mathrm{d}U})\mathord{.}(\frac{\mathrm{d}Q}{\mathrm{d}T})
\]
\noindent die ähnliche oder verkehrte Lage der Theile in den Darstellungen 5 und 6.

Was endlich die Vergleichung der Darstellungen 4 und 5 unter sich betrifft, so können wir uns auf die Analyse des 8. Artikels beziehen, aus welcher erhellet, dass jene in den kleinsten Theilen ähnlich, oder verkehrt liegend sind, je nachdem man die erste oder zweite Auflösung gewählt, d. i. entweder
\[
P+iQ=f(p+iq)\quad\text{und}\quad P-iQ=f^{\prime}(p-iq)
\]
\noindent oder
\[
P+iQ=f(p-iq)\quad\text{und}\quad P-iQ=f^{\prime}(p+iq)
\]
\noindent gesetzt hat.

Aus diesem allen ziehen wir nunmehro den Schluss, dass man, wenn die Darstellung auf der Fläche, deren Gleichung \(\Psi=0\) ist, dem Urbilde auf der Fläche, deren Gleichung \(\psi=0\) ist, in den kleinsten Theilen nicht bloss ähnlich, sondern auch ähnlich liegend sein soll, auf die Anzahl der negativen Grössen, welche unter diesen vier Grössen vorkommen,
\[
\begin{gathered}
\frac{ab^{\prime}-ba^{\prime}}{h},\quad (\frac{\mathrm{d}p}{\mathrm{d}t})\mathord{.}(\frac{\mathrm{d}q}{\mathrm{d}u})-(\frac{\mathrm{d}p}{\mathrm{d}u})\mathord{.}(\frac{\mathrm{d}q}{\mathrm{d}t}),\\
(\frac{\mathrm{d}P}{\mathrm{d}T})\mathord{.}(\frac{\mathrm{d}Q}{\mathrm{d}U})-(\frac{\mathrm{d}P}{\mathrm{d}U})\mathord{.}(\frac{\mathrm{d}Q}{\mathrm{d}T}),\quad \frac{AB^{\prime}-BA^{\prime}}{H}
\end{gathered}
\]
\noindent Rücksicht nehmen muss; ist gar keine oder eine gerade Anzahl darunter, so wird die erste; ist eine oder drei negative unter ihnen, so wird die zweite Auflösung gewählt werden müssen. Bei entgegengesetzter Wahl findet allemal eine verkehrte Aehnlichkeit Statt.
%
\par\indent\SourceLeaf{221}%
Uebrigens lässt sich noch zeigen, dass, wenn obige vier Grössen resp. mit \(r,s,S,R\) bezeichnet werden, allemal
\[
\frac{r\BareRoot{(ee+gg+hh)}}{s}=\pm n,\qquad\frac{R\BareRoot{(EE+GG+HH)}}{S}=\pm N
\]
\noindent wird, \(n\) und \(N\) in der Bedeutung des 5. Art. genommen; wir übergehen jedoch hier den nicht schwer zu findenden Beweis dieses Theorems, da dieses für unsern Zweck nicht weiter nöthig ist.

\par\bigskip\Needspace{7\baselineskip}
\pdfbookmark[1]{Randbemerkungen in Gauss Handexemplar}{orig-abbildung-randbemerkungen}
\begin{center}[\textit{Randbemerkungen in} \textsc{Gauss} \textit{Handexemplar}:]\end{center}
\begingroup\small
\par\indent[Art. 10 neben der letzten Gleichung zur Bestimmung von \(\lambda\)] oder \(\lambda=\cos u^*\), wenn für \(u=u^*\) der Minimalwerth [des Vergrösserungsverhältnisses] Statt finden soll.

[Art. 12 neben der Gleichung, durch welche hier im Abdruck die Grösse \(w\) eingeführt wird] Das Zeichen \(\omega\) ist gegen meine Absicht im Druck gebraucht: es sollte \(w\) sein.

[Art. 13 neben den Gleichungen, die sich auf die durch die Function \(f\upsilon=\upsilon-i\log k\) bestimmte Abbildung beziehen, sind die entsprechenden Gleichungen für die Function \(f\upsilon=a\upsilon-i\log k\) verzeichnet, welche später in der ersten Abhandlung der Untersuchungen über Gegenstände der höhern Geodäsie aufgenommen wurden.]
\par\endgroup
\begin{center}\rule{1.2in}{.3pt}\end{center}
%
\clearpage
\SourceLeaf{222}
\thispagestyle{empty}
\pdfbookmark[0]{Disquisitiones generales circa superficies curvas}{orig-superficies}\hypertarget{orig-superficies}{}\zlabel{orig-superficies}
\vspace*{.5in}
\begin{center}
{\large DISQUISITIONES GENERALES}\par\bigskip
{\Large CIRCA SUPERFICIES CURVAS}\par\vspace{50pt}
AUCTORE\par\vspace{55pt}
{\large CAROLO FRIDERICO GAUSS}\par\vspace{45pt}
{\small SOCIETATI REGIAE OBLATAE D. VIII. OCTOBR. MDCCCXXVII.}
\end{center}
\vfill
\begin{center}
\rule{.8\linewidth}{.3pt}\par\smallskip
Commentationes societatis regiae scientiarum Gottingensis recentiores. Vol. \textsc{vi}.\par
Gottingae \textsc{mdcccxxviii}.\par\smallskip
\rule{.8\linewidth}{.3pt}
\end{center}
\clearpage
%
\SourceLeaf{224}
\fancyhead[L]{\small DISQUISITIONES GENERALES CIRCA SUPERFICIES CURVAS}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{orig-superficies-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\begin{center}
DISQUISITIONES GENERALES\par\medskip
{\large CIRCA SUPERFICIES CURVAS.}\par\medskip
\rule{.65in}{.3pt}
\end{center}
\Article{1}
\indent Disquisitiones, in quibus de directionibus variarum rectarum in spatio agitur. plerumque ad maius perspicuitatis et simplicitatis fastigium evehuntur, in auxilium vocando superficiem sphaericam radio \(=1\) circa centrum arbitrarium descriptam, cuius singula puncta repraesentare censebuntur directiones rectarum radiis ad illa terminatis parallelarum. Dum situs omnium punctorum in spatio per tres coordinatas determinatur, puta per distantias a tribus planis fixis inter se normalibus, ante omnia considerandae veniunt directiones axium his planis normalium: puncta superficiei sphaericae, quae has directiones repraesentant, per \((1),(2),(3)\) denotabimus; mutua igitur horum distantia erit quadrans. Ceterum axium directiones versus eas partes acceptas supponemus, versus quas coordinatae respondentes crescunt.

\Article{2}
\indent Haud inutile erit, quasdam propositiones, quae in huiusmodi quaestionibus usum frequentem offerunt, hic in conspectum producere.

I. Angulus inter duas rectas se secantes mensuratur per arcum inter puncta, quae in superficie sphaerica illarum directionibus respondent.

II. Situs cuiuslibet plani repraesentari potest per circulum maximum in superficie sphaerica, cuius planum illi est parallelum.
%
\par\indent\SourceLeaf{225}%
III. Angulus inter duo plana aequalis est angulo sphaerico inter circulos maximos illa repraesentantes, et proin etiam per arcum inter horum circulorum maximorum polos interceptum mensuratur. Et perinde inclinatio rectae ad planum mensuratur per arcum, a puncto, quod respondet directioni rectae, ad circulum maximum, qui plani situm repraesentat, normaliter ductum.

IV. Denotantibus \(x,y,z;\ x^{\prime},y^{\prime},z^{\prime}\) coordinatas duorum punctorum, \(r\) eorundem distantiam, atque \(L\) punctum, quod in superficie sphaerica repraesentat directionem rectae a puncto priore ad posterius ductae, erit
\[
x^{\prime}=x+r\cos(1)L,\qquad y^{\prime}=y+r\cos(2)L,\qquad z^{\prime}=z+r\cos(3)L
\]
\par\indent V. Hinc facile sequitur, haberi generaliter
\[
\cos(1)L^2+\cos(2)L^2+\cos(3)L^2=1
\]
\noindent nec non, denotante \(L^{\prime}\) quodcunque aliud punctum superficiei sphaericae, esse
\[
\cos(1)L\mathord{.}\cos(1)L^{\prime}+\cos(2)L\mathord{.}\cos(2)L^{\prime}+\cos(3)L\mathord{.}\cos(3)L^{\prime}=\cos LL^{\prime}
\]
\par\indent VI. \textsc{Theorema.} \textit{Denotantibus \(L,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\) quatuor puncta in superficie sphaerae, atque \(A\) angulum, quem arcus \(LL^{\prime},L^{\prime\prime}L^{\prime\prime\prime}\) in puncto concursus sui formant, erit}
\[
\cos LL^{\prime\prime}\mathord{.}\cos L^{\prime}L^{\prime\prime\prime}-\cos LL^{\prime\prime\prime}\mathord{.}\cos L^{\prime}L^{\prime\prime}=\sin LL^{\prime}\mathord{.}\sin L^{\prime\prime}L^{\prime\prime\prime}\mathord{.}\cos A
\]
\par\indent\textit{Dem.} Denotet litera \(A\) insuper punctum concursus ipsum, statuaturque
\[
AL=t,\quad AL^{\prime}=t^{\prime},\quad AL^{\prime\prime}=t^{\prime\prime},\quad AL^{\prime\prime\prime}=t^{\prime\prime\prime}
\]
\noindent Habemus itaque:
\[
\begin{aligned}
\cos LL^{\prime\prime}&=\cos t\cos t^{\prime\prime}+\sin t\sin t^{\prime\prime}\cos A\\
\cos L^{\prime}L^{\prime\prime\prime}&=\cos t^{\prime}\cos t^{\prime\prime\prime}+\sin t^{\prime}\sin t^{\prime\prime\prime}\cos A\\
\cos LL^{\prime\prime\prime}&=\cos t\cos t^{\prime\prime\prime}+\sin t\sin t^{\prime\prime\prime}\cos A\\
\cos L^{\prime}L^{\prime\prime}&=\cos t^{\prime}\cos t^{\prime\prime}+\sin t^{\prime}\sin t^{\prime\prime}\cos A
\end{aligned}
\]
\noindent et proin
\[
\begin{aligned}
&\cos LL^{\prime\prime}\mathord{.}\cos L^{\prime}L^{\prime\prime\prime}-\cos LL^{\prime\prime\prime}\mathord{.}\cos L^{\prime}L^{\prime\prime}\\
&\quad=\cos A(\cos t\cos t^{\prime\prime}\sin t^{\prime}\sin t^{\prime\prime\prime}+\cos t^{\prime}\cos t^{\prime\prime\prime}\sin t\sin t^{\prime\prime}\\
&\qquad\qquad-\cos t\cos t^{\prime\prime\prime}\sin t^{\prime}\sin t^{\prime\prime}-\cos t^{\prime}\cos t^{\prime\prime}\sin t\sin t^{\prime\prime\prime})\\
&\quad=\cos A(\cos t\sin t^{\prime}-\sin t\cos t^{\prime})(\cos t^{\prime\prime}\sin t^{\prime\prime\prime}-\sin t^{\prime\prime}\cos t^{\prime\prime\prime})\\
&\quad=\cos A\mathord{.}\sin(t^{\prime}-t)\mathord{.}\sin(t^{\prime\prime\prime}-t^{\prime\prime})\\
&\quad=\cos A\mathord{.}\sin LL^{\prime}\mathord{.}\sin L^{\prime\prime}L^{\prime\prime\prime}
\end{aligned}
\]
%
\SourceLeaf{226}%
\noindent Ceterum quum inde a puncto \(A\) bini rami utriusque circuli maximi proficiscantur, duo quidem ibi anguli formantur, quorum alter alterius complementum ad \(180^{0}\): sed analysis nostra monstrat, eos ramos adoptandos esse, quorum directiones cum sensu progressionis a puncto \(L\) ad \(L^{\prime}\), et a puncto \(L^{\prime\prime}\) ad \(L^{\prime\prime\prime}\) consentiunt: quibus intellectis simul patet, quum circuli maximi duobus punctis concurrant, arbitrarium esse, utrum eligatur. Loco anguli \(A\) etiam arcus inter polos circulorum maximorum, quorum partes sunt arcus \(LL^{\prime},L^{\prime\prime}L^{\prime\prime\prime}\), adhiberi potest: manifesto autem polos tales accipere oportet, qui respectu horum arcuum similiter iacent, puta vel uterque polus ad dextram iacens, dum a \(L\) versus \(L^{\prime}\) atque ab \(L^{\prime\prime}\) versus \(L^{\prime\prime\prime}\) procedimus, vel uterque ad laevam.

VII. Sint \(L,L^{\prime},L^{\prime\prime}\) tria puncta in superficie sphaerica, statuamusque brevitatis caussa
\[
\begin{aligned}
\cos(1)L&=x,&\cos(2)L&=y,&\cos(3)L&=z\\
\cos(1)L^{\prime}&=x^{\prime},&\cos(2)L^{\prime}&=y^{\prime},&\cos(3)L^{\prime}&=z^{\prime}\\
\cos(1)L^{\prime\prime}&=x^{\prime\prime},&\cos(2)L^{\prime\prime}&=y^{\prime\prime},&\cos(3)L^{\prime\prime}&=z^{\prime\prime}
\end{aligned}
\]
\noindent nec non
\[
xy^{\prime}z^{\prime\prime}+x^{\prime}y^{\prime\prime}z+x^{\prime\prime}yz^{\prime}-xy^{\prime\prime}z^{\prime}-x^{\prime}yz^{\prime\prime}-x^{\prime\prime}y^{\prime}z=\Delta
\]
\noindent Designet \(\lambda\) polum circuli maximi, cuius pars est arcus \(LL^{\prime}\), et quidem eum, qui respectu huius arcus similiter iacet, ac punctum \((1)\) respectu arcus \((2)(3)\). Tunc erit, ex theoremate praecedente, \(yz^{\prime}-y^{\prime}z=\cos(1)\lambda\mathord{.}\sin(2)(3)\mathord{.}\sin LL^{\prime}\), sive, propter \((2)(3)=90^{0}\),
\[
\begin{aligned}
yz^{\prime}-y^{\prime}z&=\cos(1)\lambda\mathord{.}\sin LL^{\prime},\ \text{et perinde}\\
zx^{\prime}-z^{\prime}x&=\cos(2)\lambda\mathord{.}\sin LL^{\prime}\\
xy^{\prime}-x^{\prime}y&=\cos(3)\lambda\mathord{.}\sin LL^{\prime}
\end{aligned}
\]
\noindent Multiplicando has aequationes resp. per \(x^{\prime\prime},y^{\prime\prime},z^{\prime\prime}\) et addendo, obtinemus adiumento theorematis secundi in \(V\) prolati
\[
\Delta=\cos\lambda L^{\prime\prime}\mathord{.}\sin LL^{\prime}
\]
\noindent Iam tres casus sunt distinguendi. \textit{Primo}, quoties \(L^{\prime\prime}\) iacet in eodem circulo maximo, cuius pars est arcus \(LL^{\prime}\), erit \(\lambda L^{\prime\prime}=90^{0}\), adeoque \(\Delta=0\). Quoties vero \(L^{\prime\prime}\) iacet extra circulum illum maximum, aderit casus \textit{secundus}, si est ab eadem parte, a qua est \(\lambda\), \textit{tertius}, si ab opposita: in his casibus puncta \(L,L^{\prime},L^{\prime\prime}\)
%
\SourceLeaf{227}
formabunt triangulum sphaericum, et quidem iacebunt in casu secundo eodem ordine quo puncta \((1),(2),(3)\), in casu tertio vero ordine opposito. Denotando angulos illius trianguli simpliciter per \(L,L^{\prime},L^{\prime\prime}\), atque perpendiculum in superficie sphaerica a puncto \(L^{\prime\prime}\) ad latus \(LL^{\prime}\) ductum per \(p\), erit
\[
\sin p=\sin L\mathord{.}\sin LL^{\prime\prime}=\sin L^{\prime}\mathord{.}\sin L^{\prime}L^{\prime\prime},\quad\text{atque}\quad\lambda L^{\prime\prime}=90^{0}\mp p
\]
\noindent valente signo superiori pro casu secundo, inferiori pro tertio. Hinc itaque colligimus
\[
\begin{aligned}
\pm\Delta&=\sin L\mathord{.}\sin LL^{\prime}\mathord{.}\sin LL^{\prime\prime}=\sin L^{\prime}\mathord{.}\sin LL^{\prime}\mathord{.}\sin L^{\prime}L^{\prime\prime}\\
&=\sin L^{\prime\prime}\mathord{.}\sin LL^{\prime\prime}\mathord{.}\sin L^{\prime}L^{\prime\prime}
\end{aligned}
\]
\noindent Ceterum manifesto casus primus in secundo vel tertio comprehendi censeri potest, nulloque negotio perspicitur, \(\pm\Delta\) exhibere sextuplum soliditatis pyramidis inter puncta \(L,L^{\prime},L^{\prime\prime}\) atque centrum sphaerae formatae. Denique hinc facillime colligitur, eandem expressionem \(\pm\tfrac{1}{6}\Delta\) generaliter exprimere soliditatem cuiusvis pyramidis inter initium coordinatarum atque puncta quorum coordinatae sunt \(x,y,z;\ x^{\prime},y^{\prime},z^{\prime};\ x^{\prime\prime},y^{\prime\prime},z^{\prime\prime}\), contentae.

\Article{3}
\indent Superficies curva apud punctum \(A\) in ipsa situm curvatura continua gaudere dicitur, si directiones omnium rectarum ab \(A\) ad omnia puncta superficiei ab \(A\) infinite parum distantia ductarum infinite parum ab uno eodemque plano per \(A\) transeunte deflectuntur: hoc planum superficiem curvam in puncto \(A\) \textit{tangere} dicitur. Quodsi huic conditioni in aliquo puncto satisfieri nequit, continuitas curvaturae hic interrumpitur, uti e. g. evenit in cuspide coni. Disquisitiones praesentes ad tales superficies curvas, vel ad tales superficiei partes, restringentur, in quibus continuitas curvaturae nullibi interrumpitur. Hic tantummodo observamus, methodos, quae positioni plani tangentis determinandae inserviunt, pro punctis singularibus, in quibus continuitas curvaturae interrumpitur, vim suam perdere, et ad indeterminata perducere debere.

\Article{4}
\indent Situs plani tangentis commodissime e situ rectae ipsi in puncto \(A\) normalis cognoscitur, quae etiam ipsi superficiei curvae normalis dicitur. Directionem huius normalis per punctum \(L\) in superficie sphaerae auxiliaris repraesentabimus, atque statuemus
%
\SourceLeaf{228}%
\[
\cos(1)L=X,\qquad\cos(2)L=Y,\qquad\cos(3)L=Z
\]
\noindent coordinatas puncti \(A\) per \(x,y,z\) denotamus. Sint porro \(x+\mathrm{d}x,y+\mathrm{d}y,z+\mathrm{d}z\) coordinatae alius puncti in superficie curva \(A^{\prime}\); \(\mathrm{d}s\) ipsius distantia infinite parva ab \(A\); denique \(\lambda\) punctum superficiei sphaericae repraesentans directionem elementi \(AA^{\prime}\). Erit itaque
\[
\mathrm{d}x=\mathrm{d}s\mathord{.}\cos(1)\lambda,\quad\mathrm{d}y=\mathrm{d}s\mathord{.}\cos(2)\lambda,\quad\mathrm{d}z=\mathrm{d}s\mathord{.}\cos(3)\lambda
\]
\noindent et, quum esse debeat \(\lambda L=90^{0}\),
\[
X\cos(1)\lambda+Y\cos(2)\lambda+Z\cos(3)\lambda=0
\]
\noindent E combinatione harum aequationum derivamus
\[
X\mathrm{d}x+Y\mathrm{d}y+Z\mathrm{d}z=0
\]
\par\indent Duae habentur methodi generales ad exhibendam indolem superficiei curvae. Methodus \textit{prima} utitur aequatione inter coordinatas \(x,y,z\), quam reductam esse supponemus ad formam \(W=0\), ubi \(W\) erit functio indeterminatarum \(x,y,z\). Sit differentiale completum functionis \(W\)
\[
\mathrm{d}W=P\mathrm{d}x+Q\mathrm{d}y+R\mathrm{d}z
\]
\noindent eritque in superficie curva
\[
P\mathrm{d}x+Q\mathrm{d}y+R\mathrm{d}z=0
\]
\noindent et proin
\[
P\cos(1)\lambda+Q\cos(2)\lambda+R\cos(3)\lambda=0
\]
\noindent Quum haec aequatio, perinde ut ea quam supra stabilivimus, valere debeat pro directionibus omnium elementorum \(\mathrm{d}s\) in superficie curva, facile perspicimus, \(X,Y,Z\) proportionales esse debere ipsis \(P,Q,R\) et proin, quum fiat
\[
XX+YY+ZZ=1
\]
\noindent erit vel
\begingroup\small
\[
X=\frac{P}{\BareRoot{(PP+QQ+RR)}},\quad Y=\frac{Q}{\BareRoot{(PP+QQ+RR)}},\quad Z=\frac{R}{\BareRoot{(PP+QQ+RR)}}
\]\endgroup

\noindent vel
\begingroup\small
\[
X=\frac{-P}{\BareRoot{(PP+QQ+RR)}},\quad Y=\frac{-Q}{\BareRoot{(PP+QQ+RR)}},\quad Z=\frac{-R}{\BareRoot{(PP+QQ+RR)}}
\]\endgroup

%
\par\indent\SourceLeaf{229}%
Methodus \textit{secunda} sistit coordinatas in forma functionum duarum variabilium \(p,q\). Supponamus per differentiationem harum functionum prodire
\[
\begin{aligned}
\mathrm{d}x&=a\mathrm{d}p+a^{\prime}\mathrm{d}q\\
\mathrm{d}y&=b\mathrm{d}p+b^{\prime}\mathrm{d}q\\
\mathrm{d}z&=c\mathrm{d}p+c^{\prime}\mathrm{d}q
\end{aligned}
\]
\noindent quibus valoribus in formula supra data substitutis, obtinemus
\[
(aX+bY+cZ)\mathrm{d}p+(a^{\prime}X+b^{\prime}Y+c^{\prime}Z)\mathrm{d}q=0
\]
\noindent Quum haec aequatio locum habere debeat independenter a valoribus differentialium \(\mathrm{d}p,\mathrm{d}q\), manifesto esse debebit
\[
aX+bY+cZ=0,\qquad a^{\prime}X+b^{\prime}Y+c^{\prime}Z=0
\]
\noindent unde colligimus, \(X,Y,Z\) proportionales esse debere quantitatibus
\[
bc^{\prime}-cb^{\prime},\quad ca^{\prime}-ac^{\prime},\quad ab^{\prime}-ba^{\prime}
\]
\par\indent Statuendo itaque brevitatis caussa
\[
\BareRoot{((bc^{\prime}-cb^{\prime})^2+(ca^{\prime}-ac^{\prime})^2+(ab^{\prime}-ba^{\prime})^2)}=\Delta
\]
\noindent erit vel
\[
X=\frac{bc^{\prime}-cb^{\prime}}{\Delta},\quad Y=\frac{ca^{\prime}-ac^{\prime}}{\Delta},\quad Z=\frac{ab^{\prime}-ba^{\prime}}{\Delta}
\]
\noindent vel
\[
X=\frac{cb^{\prime}-bc^{\prime}}{\Delta},\quad Y=\frac{ac^{\prime}-ca^{\prime}}{\Delta},\quad Z=\frac{ba^{\prime}-ab^{\prime}}{\Delta}
\]
\par\indent His duabus methodis generalibus accedit \textit{tertia}, ubi una coordinatarum, e. g. \(z\) exhibetur in forma functionis reliquarum \(x,y\): haec methodus manifesto nihil aliud est, nisi casus specialis vel methodi primae, vel secundae. Quodsi hic statuitur
\[
\mathrm{d}z=t\mathrm{d}x+u\mathrm{d}y
\]
\noindent erit vel
\[
X=\frac{-t}{\BareRoot{(1+tt+uu)}},\quad Y=\frac{-u}{\BareRoot{(1+tt+uu)}},\quad Z=\frac{1}{\BareRoot{(1+tt+uu)}}
\]
\noindent vel
\[
X=\frac{t}{\BareRoot{(1+tt+uu)}},\quad Y=\frac{u}{\BareRoot{(1+tt+uu)}},\quad Z=\frac{-1}{\BareRoot{(1+tt+uu)}}
\]
%
\SourceLeaf{230}%
\Article{5}
\indent Duae solutiones in art. praec. inventae manifesto ad puncta superficiei sphaericae opposita, sive ad directiones oppositas referuntur, quod cum rei natura quadrat, quum normalem ad utramvis plagam superficiei curvae ducere liceat. Quodsi duas plagas, superficiei contiguas, inter se distinguere, alteramque exteriorem alteram interiorem vocare placet, etiam utrique normali suam solutionem rite tribuere licebit adiumento theorematis in art. 2 (VII) evoluti, simulatque criterium stabilitum est ad plagam alteram ab altera distinguendam.

In methodo prima tale criterium petendum erit a signo valoris quantitatis \(W\). Scilicet generaliter loquendo superficies curva eas spatii partes, in quibus \(W\) valorem positivum obtinet, ab iis dirimet, in quibus valor ipsius \(W\) fit negativus. E theoremate illo vero facile colligitur, si \(W\) valorem positivum obtineat versus plagam exteriorem, normalisque extrorsum ducta concipiatur, solutionem priorem adoptandam esse. Ceterum in quovis casu facile diiudicabitur, utrum per superficiem integram eadem regula respectu signi ipsius \(W\) valeat, an pro diversis partibus diversae: quamdiu coëfficientes \(P,Q,R\) valores finitos habent, nec simul omnes tres evanescunt, lex continuitatis vicissitudinem vetabit.

Si methodum secundam sequimur, in superficie curva duo systemata linearum curvarum concipere possumus, alterum, pro quo \(p\) est variabilis, \(q\) constans; alterum, pro quo \(q\) variabilis, \(p\) constans: situs mutuus harum linearum respectu plagae exterioris decidere debet, utram solutionem adoptare oporteat. Scilicet quoties tres lineae, puta ramus lineae prioris systematis a puncto \(A\) proficiscens crescente \(p\), ramus posterioris systematis a puncto \(A\) egrediens crescente \(q\), atque normalis versus plagam exteriorem ducta \textit{similiter} iacent, ut, inde ab origine abscissarum, axes ipsarum \(x,y,z\) resp. (e. g. si tum e tribus lineis illis, tum e tribus his, prima sinistrorsum, secunda dextrorsum, tertia sursum directa concipi potest), solutio prima adoptari debet; quoties autem situs mutuus trium linearum oppositus est situi mutuo axium ipsarum \(x,y,z\), solutio secunda valebit.

In methodo tertia dispiciendum est, utrum, dum \(z\) incrementum positivum accipit, manentibus \(x\) et \(y\) invariatis, transitus fiat versus plagam exteriorem an interiorem. In casu priore, pro normali extrorsum directa, solutio prima valet, in posteriore secunda.
%
\SourceLeaf{231}%
\Article{6}
\indent Sicuti, per translatam directionem normalis in superficiem curvam ad superficiem sphaerae, cuius puncto determinato prioris superficiei respondet punctum determinatum in posteriore, ita etiam quaevis linea, vel quaevis figura in illa repraesentabitur per lineam vel figuram correspondentem in hac. In comparatione duarum figurarum hoc modo sibi mutuo correspondentium, quarum altera quasi imago alterius erit, duo momenta sunt respicienda, alterum, quatenus sola quantitas consideratur, alterum, quatenus abstrahendo a relationibus quantitativis solum situm contemplamur.

Momentum primum basis erit quarundam notionum, quas in doctrinam de superficiebus curvis recipere utile videtur. Scilicet cuilibet parti superficiei curvae limitibus determinatis cinctae \textit{curvaturam totalem} seu \textit{integram} adscribemus, quae per aream figurae illi in superficie sphaerica respondentem exprimetur. Ab hac curvatura integra probe distinguenda est curvatura quasi specifica, quam nos \textit{mensuram curvaturae} vocabimus: haec posterior ad \textit{punctum} superficiei refertur, et denotabit quotientem qui oritur, dum curvatura integra elementi superficialis puncto adiacentis per aream ipsius elementi dividitur, et proin indicat rationem arearum infinite parvarum in superficie curva et in superficie sphaerica sibi mutuo respondentium. Utilitas harum innovationum per ea, quae in posterum a nobis explicabuntur, abunde, ut speramus, sancietur. Quod vero attinet ad terminologiam, imprimis prospiciendum esse duximus, ut omnis ambiguitas arceatur, quapropter haud congruum putavimus, analogiam terminologiae in doctrina de lineis curvis planis vulgo receptam (etsi non omnibus probatam) stricte sequi, secundum quam mensura curvaturae simpliciter audire debuisset curvatura, curvatura integra autem amplitudo. Sed quidni in verbis faciles esse liceret, dummodo res non sint inanes, neque dictio interpretationi erroneae obnoxia?

Situs figurae in superficie sphaerica vel similis esse potest situi figurae respondentis in superficie curva, vel oppositus (inversus); casus prior locum habet, ubi binae lineae in superficie curva ab eodem puncto directionibus inaequalibus sed non oppositis proficiscentes repraesentantur in superficie sphaerica per lineas similiter iacentes, puta ubi imago lineae ad dextram iacentis ipsa est ad dextram; casus posterior, ubi contrarium valet. Hos duos casus per \textit{signum} mensurae curvaturae vel positivum vel negativum distinguemus. Sed manifesto haec distinctio eatenus tantum locum habere potest, quatenus in utraque superficie pla%
%
\SourceLeaf{232}%
gam determinatam eligimus, in qua figura concipi debet. In sphaera auxiliari semper plagam exteriorem, a centro aversam, adhibebimus: in superficie curva etiam plaga exterior sive quae tamquam exterior consideratur, adoptari potest, vel potius plaga eadem, a qua normalis erecta concipitur; manifesto enim respectu similitudinis figurarum nihil mutatur, si in superficie curva tum figura ad plagam oppositam transfertur, tum normalis, dummodo ipsius imago semper in eadem plaga superficiei sphaericae depingatur.

Signum positivum vel negativum, quod pro situ figurae infinite parvae \textit{mensurae} curvaturae adscribimus, etiam ad curvaturam integram figurae finitae in superficie curva extendimus. Attamen si argumentum omni generalitate amplecti suscipimus, quaedam dilucidationes requiruntur, quas hic breviter tantum attingemus. Quamdiu figura in superficie curva ita comparata est, ut singulis punctis intra ipsam puncta \textit{diversa} in superficie sphaerica respondeant, definitio ulteriore explicatione non indiget. Quoties autem conditio ista locum non habet, necesse erit, quasdam partes figurae in superficie sphaerica bis vel pluries in computum ducere, unde, pro situ simili vel opposito, vel accumulatio vel destructio oriri poterit. Simplicissimum erit in tali casu, figuram in superficie curva in partes tales divisam concipere, quae singulae per se spectatae conditioni illi satisfaciant, singulis tribuere curvaturam suam integram, quantitate per aream figurae in superficie sphaerica respondentis, signo per situm determinatis, ac denique figurae toti adscribere curvaturam integram ortam per additionem curvaturarum integrarum, quae singulis partibus respondent. Generaliter itaque curvatura integra figurae est \(=\int k\,\mathrm{d}\sigma\), denotante \(\mathrm{d}\sigma\) elementum areae figurae, \(k\) mensuram curvaturae in quovis puncto. Quod vero attinet ad repraesentationem geometricam huius integralis, praecipua huius rei momenta ad sequentia redeunt. Peripheriae figurae in superficie curva (sub restrictione art. 3) semper respondebit in superficie sphaerica linea in se ipsam rediens. Quae si se ipsam nullibi intersecat, totam superficiem sphaericam in duas partes dirimet, quarum altera respondebit figurae in superficie curva, et cuius area, positive vel negative accipienda, prout respectu peripheriae suae similiter iacet ut figura in superficie curva respectu suae, vel inverse, exhibebit posterioris curvaturam integram. Quoties vero linea ista se ipsam semel vel pluries secat, exhibebit figuram complicatam, cui tamen area certa aeque legitime tribui potest, ac figuris absque nodis, haecque area, rite intellecta, semper valorem iustum curvaturae integrae exhibebit. Attamen uberio%
%
\SourceLeaf{233}%
rem huius argumenti de figuris generalissime conceptis expositionem ad aliam occasionem nobis reservare debemus.

\Article{7}
Investigemus iam formulam ad exprimendam mensuram curvaturae pro quovis puncto superficiei curvae. Denotante \(\mathrm{d}\sigma\) aream elementi huius superficiei, \(Z\mathrm{d}\sigma\) erit area projectionis huius elementi in planum coordinatarum \(x,y\); et perinde, si \(\mathrm{d}\Sigma\) est area elementi respondentis in superficie sphaerica, erit \(Z\mathrm{d}\Sigma\) area projectionis ad idem planum: signum positivum vel negativum ipsius \(Z\) vero indicabit situm projectionis similem vel oppositum situi elementi projecti: manifesto itaque illae projectiones eandem rationem quoad quantitatem, simulque eandem relationem quoad situm, inter se tenent, ut elementa ipsa. Consideremus iam elementum triangulare in superficie curva, supponamusque coordinatas trium punctorum, quae formant ipsius projectionem, esse
\[
\begin{array}{ll}
x,&y\\
x+\mathrm{d}x,&y+\mathrm{d}y\\
x+\delta x,&y+\delta y
\end{array}
\]
Duplex area huius trianguli exprimetur per formulam
\[
\mathrm{d}x\mathord{.}\delta y-\mathrm{d}y\mathord{.}\delta x
\]
et quidem in forma positiva vel negativa, prout situs lateris a puncto primo ad tertium respectu lateris a puncto primo ad secundum similis vel oppositus est situi axis coordinatarum \(y\) respectu axis coordinatarum \(x\).

Perinde si coordinatae trium punctorum, quae formant projectionem elementi respondentis in superficie sphaerica, a centro sphaerae inchoatae, sunt
\[
\begin{array}{ll}
X,&Y\\
X+\mathrm{d}X,&Y+\mathrm{d}Y\\
X+\delta X,&Y+\delta Y
\end{array}
\]
duplex area huius projectionis exprimetur per
\[
\mathrm{d}X\mathord{.}\delta Y-\mathrm{d}Y\mathord{.}\delta X
\]
de cuius expressionis signo eadem valent quae supra. Quocirca mensura curva%
%
\SourceLeaf{234}%
turae in hoc loco superficiei curvae erit
\[
k=\frac{\mathrm{d}X\mathord{.}\delta Y-\mathrm{d}Y\mathord{.}\delta X}{\mathrm{d}x\mathord{.}\delta y-\mathrm{d}y\mathord{.}\delta x}
\]
Quodsi iam supponimus, indolem superficiei curvae datam esse secundum modum tertium in art. 4 consideratum, habebuntur \(X\) et \(Y\) in forma functionum quantitatum \(x,y\), unde erit
\[
\begin{aligned}
\mathrm{d}X&=(\tfrac{\mathrm{d}X}{\mathrm{d}x})\mathrm{d}x+(\tfrac{\mathrm{d}X}{\mathrm{d}y})\mathrm{d}y\\
\delta X&=(\tfrac{\mathrm{d}X}{\mathrm{d}x})\delta x+(\tfrac{\mathrm{d}X}{\mathrm{d}y})\delta y\\
\mathrm{d}Y&=(\tfrac{\mathrm{d}Y}{\mathrm{d}x})\mathrm{d}x+(\tfrac{\mathrm{d}Y}{\mathrm{d}y})\mathrm{d}y\\
\delta Y&=(\tfrac{\mathrm{d}Y}{\mathrm{d}x})\delta x+(\tfrac{\mathrm{d}Y}{\mathrm{d}y})\delta y
\end{aligned}
\]
Substitutis his valoribus, expressio praecedens transit in hanc:
\[
k=(\tfrac{\mathrm{d}X}{\mathrm{d}x})(\tfrac{\mathrm{d}Y}{\mathrm{d}y})-(\tfrac{\mathrm{d}X}{\mathrm{d}y})(\tfrac{\mathrm{d}Y}{\mathrm{d}x})
\]
\par\indent Statuendo ut supra
\[
\frac{\mathrm{d}z}{\mathrm{d}x}=t,\qquad\frac{\mathrm{d}z}{\mathrm{d}y}=u
\]
atque insuper
\[
\frac{\mathrm{d}\mathrm{d}z}{\mathrm{d}x^2}=T,\qquad\frac{\mathrm{d}\mathrm{d}z}{\mathrm{d}x\mathord{.}\mathrm{d}y}=U,\qquad\frac{\mathrm{d}\mathrm{d}z}{\mathrm{d}y^2}=V
\]
sive
\[
\mathrm{d}t=T\mathrm{d}x+U\mathrm{d}y,\qquad\mathrm{d}u=U\mathrm{d}x+V\mathrm{d}y
\]
habemus ex formulis supra datis
\[
X=-tZ,\qquad Y=-uZ,\qquad(1+tt+uu)ZZ=1
\]
atque hinc
\[
\begin{aligned}
&\mathrm{d}X=-Z\mathrm{d}t-t\mathrm{d}Z\\
&\mathrm{d}Y=-Z\mathrm{d}u-u\mathrm{d}Z\\
&(1+tt+uu)\mathrm{d}Z+Z(t\mathrm{d}t+u\mathrm{d}u)=0
\end{aligned}
\]
sive
\[
\begin{aligned}
\mathrm{d}Z&=-Z^3(t\mathrm{d}t+u\mathrm{d}u)\\
\mathrm{d}X&=-Z^3(1+uu)\mathrm{d}t+Z^3tu\mathrm{d}u\\
\mathrm{d}Y&=+Z^3tu\mathrm{d}t-Z^3(1+tt)\mathrm{d}u\mathord{.}
\end{aligned}
\]
%
\SourceLeaf{235}%
adeoque
\[
\begin{aligned}
\frac{\mathrm{d}X}{\mathrm{d}x}&=Z^3(-(1+uu)T+tuU)\\
\frac{\mathrm{d}X}{\mathrm{d}y}&=Z^3(-(1+uu)U+tuV)\\
\frac{\mathrm{d}Y}{\mathrm{d}x}&=Z^3(tuT-(1+tt)U)\\
\frac{\mathrm{d}Y}{\mathrm{d}y}&=Z^3(tuU-(1+tt)V)
\end{aligned}
\]
quibus valoribus in expressione praecedente substitutis, prodit
\[
k=Z^6(TV-UU)(1+tt+uu)=Z^4(TV-UU)=\frac{TV-UU}{(1+tt+uu)^2}
\]
\Article{8}
Per idoneam electionem initii et axium coordinatarum facile effici potest, ut pro puncto determinato \(A\) valores quantitatum \(t,u,U\) evanescant. Scilicet duae priores conditiones iam adimplentur, si planum tangens in hoc puncto pro plano coordinatarum \(x,y\) adoptatur. Quarum initium si insuper in puncto \(A\) ipso collocatur, manifesto expressio coordinatarum \(z\) adipiscitur formam talem
\[
z=\tfrac{1}{2}T^{0}xx+U^{0}xy+\tfrac{1}{2}V^{0}yy+\Omega
\]
ubi \(\Omega\) erit ordinis altioris quam secundi. Mutando dein situm axium ipsarum \(x,y\) angulo \(M\) tali ut habeatur
\[
\mathrm{tang}\,2M=\frac{2U^{0}}{T^{0}-V^{0}}
\]
facile perspicitur, prodituram esse aequationem huius formae
\[
z=\tfrac{1}{2}Txx+\tfrac{1}{2}Vyy+\Omega
\]
quo pacto etiam tertiae conditioni satisfactum est. Quibus ita factis, patet

I. Si superficies curva secetur plano ipsi normali et per axem coordinatarum \(x\) transeunte, oriri curvam planam, cuius radius curvaturae in puncto \(A\) fiat \(=\frac{1}{T}\), signo positivo vel negativo indicante concavitatem vel convexitatem versus plagam eam, versus quam coordinatae \(z\) sunt positivae.

II. Simili modo \(\frac{1}{V}\) erit in puncto \(A\) radius curvaturae curvae planae, quae oritur per sectionem superficiei curvae cum plano per axes ipsarum \(y,z\) transeunte.
%
\par\indent\SourceLeaf{236}%
III. Statuendo \(x=r\cos\varphi,\ y=r\sin\varphi\), fit
\[
z=\tfrac{1}{2}(T\cos\varphi^2+V\sin\varphi^2)rr+\Omega
\]
unde colligitur, si sectio fiat per planum superficiei in \(A\) normale et cum axe ipsarum \(x\) angulum \(\varphi\) efficiens, oriri curvam planam, cuius radius curvaturae in puncto \(A\) sit
\[
=\frac{1}{T\cos\varphi^2+V\sin\varphi^2}
\]
\par\indent IV. Quoties itaque habetur \(T=V\), radii curvaturae in \textit{cunctis} planis normalibus aequales erunt. Si vero \(T\) et \(V\) sunt inaequales, manifestum est, quum \(T\cos\varphi^2+V\sin\varphi^2\) pro quovis valore anguli \(\varphi\) cadat intra \(T\) et \(V\), radios curvaturae in sectionibus principalibus, in I et II consideratis, referri ad curvaturas extremas, puta alterum ad curvaturam maximam, alterum ad minimam, si \(T\) et \(V\) eodem signo affectae sint, contra alterum ad maximam convexitatem, alterum ad maximam concavitatem, si \(T\) et \(V\) signis oppositis gaudeant. Hae conclusiones omnia fere continent, quae ill. \textsc{Euler} de curvatura superficierum curvarum primus docuit.

V. Mensura curvaturae superficiei curvae in puncto \(A\) autem nanciscitur expressionem simplicissimam \(k=TV\), unde habemus

\textsc{Theorema.} \textit{Mensura curvaturae in quovis superficiei puncto aequalis est fractioni, cuius numerator unitas, denominator autem productum duorum radiorum curvaturae extremorum in sectionibus per plana normalia.}

Simul patet, mensuram curvaturae fieri positivam pro superficiebus concavo-concavis vel convexo-convexis (quod discrimen non est essentiale), negativam vero pro concavo-convexis. Si superficies constat e partibus utriusque generis, in earum confiniis mensura curvaturae evanescens esse debebit. De indole superficierum curvarum talium, in quibus mensura curvaturae ubique evanescit, infra pluribus agetur.

\Article{9}
Formula generalis pro mensura curvaturae in fine art. 7 proposita, omnium simplicissima est, quippe quae quinque tantum elementa implicat; ad magis complicatam, scilicet novem elementa involventem, deferimur, si adhibere volumus
%
\SourceLeaf{237}%
modum primum indolem superficiei curvae exprimendi. Retinendo notationes art. 4 insuper statuemus:
\[
\begin{array}{lll}
\dfrac{\mathrm{d}\mathrm{d}W}{\mathrm{d}x^2}=P^{\prime},&\dfrac{\mathrm{d}\mathrm{d}W}{\mathrm{d}y^2}=Q^{\prime},&\dfrac{\mathrm{d}\mathrm{d}W}{\mathrm{d}z^2}=R^{\prime}\\[6pt]
\dfrac{\mathrm{d}\mathrm{d}W}{\mathrm{d}y\mathord{.}\mathrm{d}z}=P^{\prime\prime},&\dfrac{\mathrm{d}\mathrm{d}W}{\mathrm{d}x\mathord{.}\mathrm{d}z}=Q^{\prime\prime},&\dfrac{\mathrm{d}\mathrm{d}W}{\mathrm{d}x\mathord{.}\mathrm{d}y}=R^{\prime\prime}
\end{array}
\]
ita ut fiat
\[
\begin{aligned}
\mathrm{d}P&=P^{\prime}\mathrm{d}x+R^{\prime\prime}\mathrm{d}y+Q^{\prime\prime}\mathrm{d}z\\
\mathrm{d}Q&=R^{\prime\prime}\mathrm{d}x+Q^{\prime}\mathrm{d}y+P^{\prime\prime}\mathrm{d}z\\
\mathrm{d}R&=Q^{\prime\prime}\mathrm{d}x+P^{\prime\prime}\mathrm{d}y+R^{\prime}\mathrm{d}z
\end{aligned}
\]
Iam quum habeatur \(t=-\frac{P}{R}\), invenimus per differentiationem
\[
\begin{aligned}
RR\mathrm{d}t&=-R\mathrm{d}P+P\mathrm{d}R=(PQ^{\prime\prime}-RP^{\prime})\mathrm{d}x\\
&\quad +(PP^{\prime\prime}-RR^{\prime\prime})\mathrm{d}y+(PR^{\prime}-RQ^{\prime\prime})\mathrm{d}z
\end{aligned}
\]
sive, eliminata \(\mathrm{d}z\) adiumento aequationis \(P\mathrm{d}x+Q\mathrm{d}y+R\mathrm{d}z=0\),
\[
\begin{aligned}
R^3\mathrm{d}t&=(-RRP^{\prime}+2PRQ^{\prime\prime}-PPR^{\prime})\mathrm{d}x\\
&\quad +(PRP^{\prime\prime}+QRQ^{\prime\prime}-PQR^{\prime}-RRR^{\prime\prime})\mathrm{d}y
\end{aligned}
\]
Prorsus simili modo obtinemus
\[
\begin{aligned}
R^3\mathrm{d}u&=(PRP^{\prime\prime}+QRQ^{\prime\prime}-PQR^{\prime}-RRR^{\prime\prime})\mathrm{d}x\\
&\quad +(-RRQ^{\prime}+2QRP^{\prime\prime}-QQR^{\prime})\mathrm{d}y
\end{aligned}
\]
Hinc itaque colligimus
\[
\begin{aligned}
R^3T&=-RRP^{\prime}+2PRQ^{\prime\prime}-PPR^{\prime}\\
R^3U&=PRP^{\prime\prime}+QRQ^{\prime\prime}-PQR^{\prime}-RRR^{\prime\prime}\\
R^3V&=-RRQ^{\prime}+2QRP^{\prime\prime}-QQR^{\prime}
\end{aligned}
\]
Substituendo hos valores in formula art. 7, obtinemus pro mensura curvaturae \(k\) expressionem symmetricam sequentem:
\[
\begin{aligned}
&(PP+QQ+RR)^2k\\
&\quad=PP(Q^{\prime}R^{\prime}-P^{\prime\prime}P^{\prime\prime})+QQ(P^{\prime}R^{\prime}-Q^{\prime\prime}Q^{\prime\prime})+RR(P^{\prime}Q^{\prime}-R^{\prime\prime}R^{\prime\prime})\\
&\qquad+2QR(Q^{\prime\prime}R^{\prime\prime}-P^{\prime}P^{\prime\prime})+2PR(P^{\prime\prime}R^{\prime\prime}-Q^{\prime}Q^{\prime\prime})+2PQ(P^{\prime\prime}Q^{\prime\prime}-R^{\prime}R^{\prime\prime})
\end{aligned}
\]
\Article{10}
Formulam adhuc magis complicatam, puta e quindecim elementis conflatam, obtinemus, si methodum generalem secundam, indolem superficierum
%
\SourceLeaf{238}%
curvarum exprimendi, sequimur. Magni tamen momenti est, hanc quoque elaborare. Retinendo signa art. 4, insuper statuemus
\[
\begin{array}{lll}
\dfrac{\mathrm{d}\mathrm{d}x}{\mathrm{d}p^2}=\alpha,&\dfrac{\mathrm{d}\mathrm{d}x}{\mathrm{d}p\mathord{.}\mathrm{d}q}=\alpha^{\prime},&\dfrac{\mathrm{d}\mathrm{d}x}{\mathrm{d}q^2}=\alpha^{\prime\prime}\\[6pt]
\dfrac{\mathrm{d}\mathrm{d}y}{\mathrm{d}p^2}=\beta,&\dfrac{\mathrm{d}\mathrm{d}y}{\mathrm{d}p\mathord{.}\mathrm{d}q}=\beta^{\prime},&\dfrac{\mathrm{d}\mathrm{d}y}{\mathrm{d}q^2}=\beta^{\prime\prime}\\[6pt]
\dfrac{\mathrm{d}\mathrm{d}z}{\mathrm{d}p^2}=\gamma,&\dfrac{\mathrm{d}\mathrm{d}z}{\mathrm{d}p\mathord{.}\mathrm{d}q}=\gamma^{\prime},&\dfrac{\mathrm{d}\mathrm{d}z}{\mathrm{d}q^2}=\gamma^{\prime\prime}
\end{array}
\]
Praeterea brevitatis caussa faciemus
\[
\begin{aligned}
bc^{\prime}-cb^{\prime}&=A\\
ca^{\prime}-ac^{\prime}&=B\\
ab^{\prime}-ba^{\prime}&=C
\end{aligned}
\]
Primo observamus, haberi \(A\mathrm{d}x+B\mathrm{d}y+C\mathrm{d}z=0\), sive \(\mathrm{d}z=-\frac{A}{C}\mathrm{d}x-\frac{B}{C}\mathrm{d}y\); quatenus itaque \(z\) spectatur tamquam functio ipsarum \(x,y\), fit
\[
\begin{aligned}
\frac{\mathrm{d}z}{\mathrm{d}x}&=t=-\frac{A}{C}\\
\frac{\mathrm{d}z}{\mathrm{d}y}&=u=-\frac{B}{C}
\end{aligned}
\]
Porro deducimus, ex \(\mathrm{d}x=a\mathrm{d}p+a^{\prime}\mathrm{d}q,\ \mathrm{d}y=b\mathrm{d}p+b^{\prime}\mathrm{d}q\),
\[
\begin{aligned}
C\mathrm{d}p&=b^{\prime}\mathrm{d}x-a^{\prime}\mathrm{d}y\\
C\mathrm{d}q&=-b\mathrm{d}x+a\mathrm{d}y
\end{aligned}
\]
Hinc obtinemus differentialia completa ipsarum \(t,u\)
\[
\begin{aligned}
C^3\mathrm{d}t&=(A\tfrac{\mathrm{d}C}{\mathrm{d}p}-C\tfrac{\mathrm{d}A}{\mathrm{d}p})(b^{\prime}\mathrm{d}x-a^{\prime}\mathrm{d}y)\\
&\quad +(C\tfrac{\mathrm{d}A}{\mathrm{d}q}-A\tfrac{\mathrm{d}C}{\mathrm{d}q})(b\mathrm{d}x-a\mathrm{d}y)\\
C^3\mathrm{d}u&=(B\tfrac{\mathrm{d}C}{\mathrm{d}p}-C\tfrac{\mathrm{d}B}{\mathrm{d}p})(b^{\prime}\mathrm{d}x-a^{\prime}\mathrm{d}y)\\
&\quad +(C\tfrac{\mathrm{d}B}{\mathrm{d}q}-B\tfrac{\mathrm{d}C}{\mathrm{d}q})(b\mathrm{d}x-a\mathrm{d}y)
\end{aligned}
\]
Iam si in his formulis substituimus
\[
\begin{aligned}
\frac{\mathrm{d}A}{\mathrm{d}p}&=c^{\prime}\beta+b\gamma^{\prime}-c\beta^{\prime}-b^{\prime}\gamma\\
\frac{\mathrm{d}A}{\mathrm{d}q}&=c^{\prime}\beta^{\prime}+b\gamma^{\prime\prime}-c\beta^{\prime\prime}-b^{\prime}\gamma^{\prime}\\
\frac{\mathrm{d}B}{\mathrm{d}p}&=a^{\prime}\gamma+c\alpha^{\prime}-a\gamma^{\prime}-c^{\prime}\alpha\\
\frac{\mathrm{d}B}{\mathrm{d}q}&=a^{\prime}\gamma^{\prime}+c\alpha^{\prime\prime}-a\gamma^{\prime\prime}-c^{\prime}\alpha^{\prime}\\
\frac{\mathrm{d}C}{\mathrm{d}p}&=b^{\prime}\alpha+a\beta^{\prime}-b\alpha^{\prime}-a^{\prime}\beta\\
\frac{\mathrm{d}C}{\mathrm{d}q}&=b^{\prime}\alpha^{\prime}+a\beta^{\prime\prime}-b\alpha^{\prime\prime}-a^{\prime}\beta^{\prime}
\end{aligned}
\]
%
\SourceLeaf{239}%
atque perpendimus, valores differentialium \(\mathrm{d}t,\mathrm{d}u\) sic prodeuntium. aequales esse debere, independenter a differentialibus \(\mathrm{d}x,\mathrm{d}y\), quantitatibus \(T\mathrm{d}x+U\mathrm{d}y\), \(U\mathrm{d}x+V\mathrm{d}y\) resp. inveniemus, post quasdam transformationes satis obvias:
\[
\begin{aligned}
C^3T&=\alpha Ab^{\prime}b^{\prime}+\beta Bb^{\prime}b^{\prime}+\gamma Cb^{\prime}b^{\prime}\\
&\quad-2\alpha^{\prime}Abb^{\prime}-2\beta^{\prime}Bbb^{\prime}-2\gamma^{\prime}Cbb^{\prime}\\
&\quad+\alpha^{\prime\prime}Abb+\beta^{\prime\prime}Bbb+\gamma^{\prime\prime}Cbb\\
C^3U&=-\alpha Aa^{\prime}b^{\prime}-\beta Ba^{\prime}b^{\prime}-\gamma Ca^{\prime}b^{\prime}\\
&\quad+\alpha^{\prime}A(ab^{\prime}+ba^{\prime})+\beta^{\prime}B(ab^{\prime}+ba^{\prime})+\gamma^{\prime}C(ab^{\prime}+ba^{\prime})\\
&\quad-\alpha^{\prime\prime}Aab-\beta^{\prime\prime}Bab-\gamma^{\prime\prime}Cab\\
C^3V&=\alpha Aa^{\prime}a^{\prime}+\beta Ba^{\prime}a^{\prime}+\gamma Ca^{\prime}a^{\prime}\\
&\quad-2\alpha^{\prime}Aaa^{\prime}-2\beta^{\prime}Baa^{\prime}-2\gamma^{\prime}Caa^{\prime}\\
&\quad+\alpha^{\prime\prime}Aaa+\beta^{\prime\prime}Baa+\gamma^{\prime\prime}Caa
\end{aligned}
\]
Si itaque brevitatis caussa statuimus
\[
\begin{aligned}
A\alpha+B\beta+C\gamma&=D\qquad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(1)\\
A\alpha^{\prime}+B\beta^{\prime}+C\gamma^{\prime}&=D^{\prime}\qquad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(2)\\
A\alpha^{\prime\prime}+B\beta^{\prime\prime}+C\gamma^{\prime\prime}&=D^{\prime\prime}\qquad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(3)
\end{aligned}
\]
fit
\[
\begin{aligned}
C^3T&=Db^{\prime}b^{\prime}-2D^{\prime}bb^{\prime}+D^{\prime\prime}bb\\
C^3U&=-Da^{\prime}b^{\prime}+D^{\prime}(ab^{\prime}+ba^{\prime})-D^{\prime\prime}ab\\
C^3V&=Da^{\prime}a^{\prime}-2D^{\prime}aa^{\prime}+D^{\prime\prime}aa
\end{aligned}
\]
Hinc invenimus, evolutione facta,
\[
C^6(TV-UU)=(DD^{\prime\prime}-D^{\prime}D^{\prime})(ab^{\prime}-ba^{\prime})^2=(DD^{\prime\prime}-D^{\prime}D^{\prime})CC
\]
et proin formulam pro mensura curvaturae
\[
k=\frac{DD^{\prime\prime}-D^{\prime}D^{\prime}}{(AA+BB+CC)^2}
\]
\Article{11}
Formulae modo inventae iam aliam superstruemus, quae inter fertilissima theoremata in doctrina de superficiebus curvis referenda est. Introducamus sequentes notationes:
%
\SourceLeaf{240}%
\[
\begin{aligned}
aa+bb+cc&=E\\
aa^{\prime}+bb^{\prime}+cc^{\prime}&=F\\
a^{\prime}a^{\prime}+b^{\prime}b^{\prime}+c^{\prime}c^{\prime}&=G\\
a\alpha+b\beta+c\gamma&=m\qquad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(4)\\
a\alpha^{\prime}+b\beta^{\prime}+c\gamma^{\prime}&=m^{\prime}\qquad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(5)\\
a\alpha^{\prime\prime}+b\beta^{\prime\prime}+c\gamma^{\prime\prime}&=m^{\prime\prime}\qquad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(6)\\
a^{\prime}\alpha+b^{\prime}\beta+c^{\prime}\gamma&=n\qquad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(7)\\
a^{\prime}\alpha^{\prime}+b^{\prime}\beta^{\prime}+c^{\prime}\gamma^{\prime}&=n^{\prime}\qquad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(8)\\
a^{\prime}\alpha^{\prime\prime}+b^{\prime}\beta^{\prime\prime}+c^{\prime}\gamma^{\prime\prime}&=n^{\prime\prime}\qquad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(9)\\
AA+BB+CC&=EG-FF=\Delta
\end{aligned}
\]
\par\indent Eliminemus ex aequationibus 1, 4, 7, quantitates \(\beta,\gamma\), quod fit multiplicando illas per \(bc^{\prime}-cb^{\prime},\ b^{\prime}C-c^{\prime}B,\ cB-bC\), et addendo: ita oritur
\[
\begin{aligned}
&(A(bc^{\prime}-cb^{\prime})+a(b^{\prime}C-c^{\prime}B)+a^{\prime}(cB-bC))\alpha\\
&\quad=D(bc^{\prime}-cb^{\prime})+m(b^{\prime}C-c^{\prime}B)+n(cB-bC)
\end{aligned}
\]
quam aequationem facile transformamus in hanc:
\[
AD=\alpha\Delta+a(nF-mG)+a^{\prime}(mF-nE)
\]
Simili modo eliminatio quantitatum \(\alpha,\gamma\) vel \(\alpha,\beta\) ex iisdem aequationibus suppeditat
\[
\begin{aligned}
BD&=\beta\Delta+b(nF-mG)+b^{\prime}(mF-nE)\\
CD&=\gamma\Delta+c(nF-mG)+c^{\prime}(mF-nE)
\end{aligned}
\]
Multiplicando has tres aequationes per \(\alpha^{\prime\prime},\beta^{\prime\prime},\gamma^{\prime\prime}\) et addendo obtinemus
\[
\begin{aligned}
DD^{\prime\prime}&=(\alpha\alpha^{\prime\prime}+\beta\beta^{\prime\prime}+\gamma\gamma^{\prime\prime})\Delta\\
&\quad+m^{\prime\prime}(nF-mG)+n^{\prime\prime}(mF-nE)\quad .\ .\ .\ .\quad(10)
\end{aligned}
\]
\par\indent Si perinde tractamus aequationes 2, 5, 8, prodit
\[
\begin{aligned}
AD^{\prime}&=\alpha^{\prime}\Delta+a(n^{\prime}F-m^{\prime}G)+a^{\prime}(m^{\prime}F-n^{\prime}E)\\
BD^{\prime}&=\beta^{\prime}\Delta+b(n^{\prime}F-m^{\prime}G)+b^{\prime}(m^{\prime}F-n^{\prime}E)\\
CD^{\prime}&=\gamma^{\prime}\Delta+c(n^{\prime}F-m^{\prime}G)+c^{\prime}(m^{\prime}F-n^{\prime}E)
\end{aligned}
\]
quibus aequationibus per \(\alpha^{\prime},\beta^{\prime},\gamma^{\prime}\) multiplicatis, additio suppeditat:
\[
\begin{aligned}
D^{\prime}D^{\prime}&=(\alpha^{\prime}\alpha^{\prime}+\beta^{\prime}\beta^{\prime}+\gamma^{\prime}\gamma^{\prime})\Delta\\
&\quad+m^{\prime}(n^{\prime}F-m^{\prime}G)+n^{\prime}(m^{\prime}F-n^{\prime}E)
\end{aligned}
\]
%
\par\indent\SourceLeaf{241}%
Combinatio huius aequationis cum aequatione (10) producit
\begingroup\fontsize{10}{12}\selectfont
\[
\begin{aligned}
DD^{\prime\prime}-D^{\prime}D^{\prime}&=(\alpha\alpha^{\prime\prime}+\beta\beta^{\prime\prime}+\gamma\gamma^{\prime\prime}-\alpha^{\prime}\alpha^{\prime}-\beta^{\prime}\beta^{\prime}-\gamma^{\prime}\gamma^{\prime})\Delta\\
&\quad+E(n^{\prime}n^{\prime}-nn^{\prime\prime})+F(nm^{\prime\prime}-2m^{\prime}n^{\prime}+mn^{\prime\prime})+G(m^{\prime}m^{\prime}-mm^{\prime\prime})
\end{aligned}
\]
\endgroup
Iam patet esse
\[
\begin{gathered}
\frac{\mathrm{d}E}{\mathrm{d}p}=2m,\quad\frac{\mathrm{d}E}{\mathrm{d}q}=2m^{\prime},\quad\frac{\mathrm{d}F}{\mathrm{d}p}=m^{\prime}+n,\\
\frac{\mathrm{d}F}{\mathrm{d}q}=m^{\prime\prime}+n^{\prime},\quad\frac{\mathrm{d}G}{\mathrm{d}p}=2n^{\prime},\quad\frac{\mathrm{d}G}{\mathrm{d}q}=2n^{\prime\prime}
\end{gathered}
\]
sive
\[
\begin{array}{lll}
m=\tfrac{1}{2}\dfrac{\mathrm{d}E}{\mathrm{d}p},&m^{\prime}=\tfrac{1}{2}\dfrac{\mathrm{d}E}{\mathrm{d}q},&m^{\prime\prime}=\dfrac{\mathrm{d}F}{\mathrm{d}q}-\tfrac{1}{2}\dfrac{\mathrm{d}G}{\mathrm{d}p}\\[6pt]
n=\dfrac{\mathrm{d}F}{\mathrm{d}p}-\tfrac{1}{2}\dfrac{\mathrm{d}E}{\mathrm{d}q},&n^{\prime}=\tfrac{1}{2}\dfrac{\mathrm{d}G}{\mathrm{d}p},&n^{\prime\prime}=\tfrac{1}{2}\dfrac{\mathrm{d}G}{\mathrm{d}q}
\end{array}
\]
Porro facile confirmatur, haberi
\[
\begin{aligned}
&\alpha\alpha^{\prime\prime}+\beta\beta^{\prime\prime}+\gamma\gamma^{\prime\prime}-\alpha^{\prime}\alpha^{\prime}-\beta^{\prime}\beta^{\prime}-\gamma^{\prime}\gamma^{\prime}\\
&\quad=\frac{\mathrm{d}n}{\mathrm{d}q}-\frac{\mathrm{d}n^{\prime}}{\mathrm{d}p}=\frac{\mathrm{d}m^{\prime\prime}}{\mathrm{d}p}-\frac{\mathrm{d}m^{\prime}}{\mathrm{d}q}\\
&\quad=-\tfrac{1}{2}\mathord{.}\frac{\mathrm{d}\mathrm{d}E}{\mathrm{d}q^2}+\frac{\mathrm{d}\mathrm{d}F}{\mathrm{d}p\mathord{.}\mathrm{d}q}-\tfrac{1}{2}\mathord{.}\frac{\mathrm{d}\mathrm{d}G}{\mathrm{d}p^2}
\end{aligned}
\]
Quodsi iam has expressiones diversas in formula pro mensura curvaturae in fine art. praec. eruta substituimus, pervenimus ad formulam sequentem, e solis quantitatibus \(E,F,G\) atque earum quotientibus differentialibus primi et secundi ordinis concinnatam:
\[
\begin{aligned}
4(EG-FF)^2k&=E(\tfrac{\mathrm{d}E}{\mathrm{d}q}\mathord{.}\tfrac{\mathrm{d}G}{\mathrm{d}q}-2\tfrac{\mathrm{d}F}{\mathrm{d}p}\mathord{.}\tfrac{\mathrm{d}G}{\mathrm{d}q}+(\tfrac{\mathrm{d}G}{\mathrm{d}p})^2)\\
&\quad+F(\tfrac{\mathrm{d}E}{\mathrm{d}p}\mathord{.}\tfrac{\mathrm{d}G}{\mathrm{d}q}-\tfrac{\mathrm{d}E}{\mathrm{d}q}\mathord{.}\tfrac{\mathrm{d}G}{\mathrm{d}p}-2\tfrac{\mathrm{d}E}{\mathrm{d}q}\mathord{.}\tfrac{\mathrm{d}F}{\mathrm{d}q}\\
&\qquad+4\tfrac{\mathrm{d}F}{\mathrm{d}p}\mathord{.}\tfrac{\mathrm{d}F}{\mathrm{d}q}-2\tfrac{\mathrm{d}F}{\mathrm{d}p}\mathord{.}\tfrac{\mathrm{d}G}{\mathrm{d}p})\\
&\quad+G(\tfrac{\mathrm{d}E}{\mathrm{d}p}\mathord{.}\tfrac{\mathrm{d}G}{\mathrm{d}p}-2\mathord{.}\tfrac{\mathrm{d}E}{\mathrm{d}p}\mathord{.}\tfrac{\mathrm{d}F}{\mathrm{d}q}+(\tfrac{\mathrm{d}E}{\mathrm{d}q})^2)\\
&\quad-2(EG-FF)(\tfrac{\mathrm{d}\mathrm{d}E}{\mathrm{d}q^2}-2\tfrac{\mathrm{d}\mathrm{d}F}{\mathrm{d}p\mathord{.}\mathrm{d}q}+\tfrac{\mathrm{d}\mathrm{d}G}{\mathrm{d}p^2})
\end{aligned}
\]
\Article{12}
Quum indefinite habeatur
\[
\mathrm{d}x^2+\mathrm{d}y^2+\mathrm{d}z^2=E\mathrm{d}p^2+2F\mathrm{d}p\mathord{.}\mathrm{d}q+G\mathrm{d}q^2
\]
patet, \(\BareRoot{(E\mathrm{d}p^2+2F\mathrm{d}p\mathord{.}\mathrm{d}q+G\mathrm{d}q^2)}\) esse expressionem generalem elementi linearis in superficie curva. Docet itaque analysis in art. praec. explicata, ad inveniendam mensuram curvaturae haud opus esse formulis finitis, quae coordina%
%
\SourceLeaf{242}%
tas \(x,y,z\) tamquam functiones indeterminatarum \(p,q\) exhibeant, sed sufficere expressionem generalem pro magnitudine cuiusvis elementi linearis. Progrediamur ad aliquot applicationes huius gravissimi theorematis.

Supponamus, superficiem nostram curvam explicari posse in aliam superficiem, curvam seu planam, ita ut cuivis puncto prioris superficiei per coordinatas \(x,y,z\) determinato respondeat punctum determinatum superficiei posterioris, cuius coordinatae sint \(x^{\prime},y^{\prime},z^{\prime}\). Manifesto itaque \(x^{\prime},y^{\prime},z^{\prime}\) quoque considerari possunt tamquam functiones indeterminatarum \(p,q\), unde pro elemento \(\BareRoot{(\mathrm{d}x^{\prime2}+\mathrm{d}y^{\prime2}+\mathrm{d}z^{\prime2})}\) prodibit expressio talis
\[
\BareRoot{(E^{\prime}\mathrm{d}p^2+2F^{\prime}\mathrm{d}p\mathord{.}\mathrm{d}q+G^{\prime}\mathrm{d}q^2)}
\]
denotantibus etiam \(E^{\prime},F^{\prime},G^{\prime}\) functiones ipsarum \(p,q\). At per ipsam notionem \textit{explicationis} superficiei in superficiem patet, elementa in utraque superficie correspondentia necessario aequalia esse, adeoque identice fieri
\[
E=E^{\prime},\quad F=F^{\prime},\quad G=G^{\prime}
\]
Formula itaque art. praec. sponte perducit ad egregium

\textsc{Theorema.} \textit{Si superficies curva in quamcunque aliam superficiem explicatur. mensura curvaturae in singulis punctis invariata manet.}

Manifesto quoque \textit{quaevis pars finita superficiei curvae post explicationem in aliam superficiem eandem. curvaturam integram retinebit.}

Casum specialem, ad quem geometrae hactenus investigationes suas restrinxerunt, sistunt superficies in planum explicabiles. Theoria nostra sponte docet, talium superficierum mensuram curvaturae in quovis puncto fieri \(=0\), quocirca, si earum indoles secundum modum tertium exprimitur, ubique erit
\[
\frac{\mathrm{d}\mathrm{d}z}{\mathrm{d}x^2}\mathord{.}\frac{\mathrm{d}\mathrm{d}z}{\mathrm{d}y^2}-(\frac{\mathrm{d}\mathrm{d}z}{\mathrm{d}x\mathord{.}\mathrm{d}y})^2=0
\]
quod criterium, dudum quidem notum, plerumque nostro saltem iudicio haud eo rigore qui desiderari posset demonstratur.
\Article{13}
Quae in art. praec. exposuimus, cohaerent cum modo peculiari superficies considerandi, summopere digno, qui a geometris diligenter excolatur. Scilicet quatenus superficies consideratur non tamquam limes solidi, sed tamquam soli%
%
\SourceLeaf{243}%
dum, cuius dimensio una pro evanescente habetur, flexile quidem, sed non extensibile, qualitates superficiei partim a forma pendent, in quam illa reducta concipitur, partim absolutae sunt, atque invariatae manent, in quamcunque formam illa flectatur. Ad has posteriores, quarum investigatio campum geometriae novum fertilemque aperit, referendae sunt mensura curvaturae atque curvatura integra eo sensu, quo hae expressiones a nobis accipiuntur; porro huc pertinet doctrina de lineis brevissimis, pluraque alia, de quibus in posterum agere nobis reservamus. In hoc considerationis modo superficies plana atque superficies in planum explicabilis, e. g. cylindrica, conica etc. tamquam essentialiter identicae spectantur, modusque genuinus indolem superficiei ita consideratae generaliter exprimendi semper innititur formulae \(\BareRoot{(E\mathrm{d}p^2+2F\mathrm{d}p\mathord{.}\mathrm{d}q+G\mathrm{d}q^2)}\), quae nexum elementi cum duabus indeterminatis \(p,q\) sistit. Sed antequam hoc argumentum ulterius prosequamur, principia theoriae linearum brevissimarum in superficie curva data praemittere oportet.
\Article{14}
Indoles lineae curvae in spatio generaliter ita datur, ut coordinatae \(x,y,z\) singulis illius punctis respondentes exhibeantur in forma functionum unius variabilis, quam per \(w\) denotabimus. Longitudo talis lineae a puncto initiali arbitrario usque ad punctum, cuius coordinatae sunt \(x,y,z\), exprimitur per integrale
\[
\int\mathrm{d}w\mathord{.}\BareRoot{((\tfrac{\mathrm{d}x}{\mathrm{d}w})^2+(\tfrac{\mathrm{d}y}{\mathrm{d}w})^2+(\tfrac{\mathrm{d}z}{\mathrm{d}w})^2)}
\]
Si supponimus, situm lineae curvae variationem infinite parvam pati, ita ut coordinatae singulorum punctorum accipiant variationes \(\delta x,\delta y,\delta z\), variatio totius longitudinis invenitur
\[
=\int\frac{\mathrm{d}x\mathord{.}\mathrm{d}\delta x+\mathrm{d}y\mathord{.}\mathrm{d}\delta y+\mathrm{d}z\mathord{.}\mathrm{d}\delta z}{\BareRoot{(\mathrm{d}x^2+\mathrm{d}y^2+\mathrm{d}z^2)}}
\]
quam expressionem in hanc formam transmutamus:
\[
\begin{aligned}
&\frac{\mathrm{d}x\mathord{.}\delta x+\mathrm{d}y\mathord{.}\delta y+\mathrm{d}z\mathord{.}\delta z}{\BareRoot{(\mathrm{d}x^2+\mathrm{d}y^2+\mathrm{d}z^2)}}\\
&-\int(\delta x\mathord{.}\mathrm{d}\frac{\mathrm{d}x}{\BareRoot{(\mathrm{d}x^2+\mathrm{d}y^2+\mathrm{d}z^2)}}+\delta y\mathord{.}\mathrm{d}\frac{\mathrm{d}y}{\BareRoot{(\mathrm{d}x^2+\mathrm{d}y^2+\mathrm{d}z^2)}}\\
&\quad+\delta z\mathord{.}\mathrm{d}\frac{\mathrm{d}z}{\BareRoot{(\mathrm{d}x^2+\mathrm{d}y^2+\mathrm{d}z^2)}})
\end{aligned}
\]
In casu eo, ubi linea est brevissima inter puncta sua extrema, constat. ea, quae hic sub signo integrali sunt, evanescere debere. Quatenus linea esse debet in su%
%
\SourceLeaf{244}%
perficie data, cuius indoles exprimitur per aequationem \(P\mathrm{d}x+Q\mathrm{d}y+R\mathrm{d}z=0\), etiam variationes \(\delta x,\delta y,\delta z\) satisfacere debent aequationi \(P\delta x+Q\delta y+R\delta z=0\), unde per principia nota facile colligitur, differentialia
\[
\mathrm{d}\frac{\mathrm{d}x}{\BareRoot{(\mathrm{d}x^2+\mathrm{d}y^2+\mathrm{d}z^2)}},\quad
\mathrm{d}\frac{\mathrm{d}y}{\BareRoot{(\mathrm{d}x^2+\mathrm{d}y^2+\mathrm{d}z^2)}},\quad
\mathrm{d}\frac{\mathrm{d}z}{\BareRoot{(\mathrm{d}x^2+\mathrm{d}y^2+\mathrm{d}z^2)}}
\]
resp. quantitatibus \(P,Q,R\) proportionalia esse debere. Iam sit \(\mathrm{d}r\) elementum lineae curvae, \(\lambda\) punctum in superficie sphaerica repraesentans directionem huius elementi, \(L\) punctum in superficie sphaerica repraesentans directionem normalis in superficiem curvam; denique sint \(\xi,\eta,\zeta\) coordinatae puncti \(\lambda\), atque \(X,Y,Z\) coordinatae puncti \(L\) respectu centri sphaerae. Ita erit
\[
\mathrm{d}x=\xi\mathrm{d}r,\quad\mathrm{d}y=\eta\mathrm{d}r,\quad\mathrm{d}z=\zeta\mathrm{d}r
\]
unde colligimus, differentialia illa fieri \(\mathrm{d}\xi,\mathrm{d}\eta,\mathrm{d}\zeta\). Et quum quantitates \(P\mathord{.}\ Q\mathord{.}\ R\) proportionales sint ipsis \(X,Y,Z\), character lineae brevissimae consistit in aequationibus
\[
\frac{\mathrm{d}\xi}{X}=\frac{\mathrm{d}\eta}{Y}=\frac{\mathrm{d}\zeta}{Z}
\]
Ceterum facile perspicitur, \(\BareRoot{(\mathrm{d}\xi^2+\mathrm{d}\eta^2+\mathrm{d}\zeta^2)}\) aequari arculo in superficie sphaerica, qui mensurat angulum inter directiones tangentium in initio et fine elementi \(\mathrm{d}r\), adeoque esse \(=\frac{\mathrm{d}r}{\rho}\), si \(\rho\) denotet radium curvaturae in hoc loco curvae brevissimae; ita fiet
\[
\rho\mathrm{d}\xi=X\mathrm{d}r,\quad\rho\mathrm{d}\eta=Y\mathrm{d}r,\quad\rho\mathrm{d}\zeta=Z\mathrm{d}r
\]
\Article{15}
Supponamus, in superficie curva a puncto dato \(A\) proficisci innumeras curvas brevissimas, quas inter se distinguemus per angulum, quem constituit singularum elementum primum cum elemento primo unius ex his lineis pro prima assumtae: sit \(\varphi\) ille angulus, vel generalius functio illius anguli, nec non \(r\) longitudo talis lineae brevissimae a puncto \(A\) usque ad punctum, cuius coordinatae sunt \(x,y,z\). Quum itaque valoribus determinatis variabilium \(r,\varphi\) respondeant puncta determinata superficiei, coordinatae \(x,y,z\) considerari possunt tamquam functiones ipsarum \(r,\varphi\). Notationes \(\lambda,L,\xi,\eta,\zeta,X,Y,Z\) in eadem significa%
%
\SourceLeaf{245}%
tione retinebimus, in qua in art. praec. acceptae fuerunt, modo indefinite ad punctum indefinitum cuiuslibet linearum brevissimarum referantur.

Lineae brevissimae omnes, quae sunt aequalis longitudinis \(r\), terminabuntur ad aliam lineam, cuius longitudinem ab initio arbitrario numeratam denotamus per \(v\). Considerari poterit itaque \(v\) tamquam functio indeterminatarum \(r,\varphi\), et si per \(\lambda^{\prime}\) designamus punctum in superficie sphaerica respondens directioni elementi \(\mathrm{d}v\), nec non per \(\xi^{\prime},\eta^{\prime},\zeta^{\prime}\) coordinatas huius puncti respectu centri sphaerae, habebimus:
\[
\frac{\mathrm{d}x}{\mathrm{d}\varphi}=\xi^{\prime}\mathord{.}\frac{\mathrm{d}v}{\mathrm{d}\varphi},\quad
\frac{\mathrm{d}y}{\mathrm{d}\varphi}=\eta^{\prime}\mathord{.}\frac{\mathrm{d}v}{\mathrm{d}\varphi},\quad
\frac{\mathrm{d}z}{\mathrm{d}\varphi}=\zeta^{\prime}\mathord{.}\frac{\mathrm{d}v}{\mathrm{d}\varphi}
\]
Hinc et ex
\[
\frac{\mathrm{d}x}{\mathrm{d}r}=\xi,\quad\frac{\mathrm{d}y}{\mathrm{d}r}=\eta,\quad\frac{\mathrm{d}z}{\mathrm{d}r}=\zeta
\]
sequitur
\[
\begin{aligned}
\frac{\mathrm{d}x}{\mathrm{d}r}\mathord{.}\frac{\mathrm{d}x}{\mathrm{d}\varphi}+\frac{\mathrm{d}y}{\mathrm{d}r}\mathord{.}\frac{\mathrm{d}y}{\mathrm{d}\varphi}+\frac{\mathrm{d}z}{\mathrm{d}r}\mathord{.}\frac{\mathrm{d}z}{\mathrm{d}\varphi}
&=(\xi\xi^{\prime}+\eta\eta^{\prime}+\zeta\zeta^{\prime})\mathord{.}\frac{\mathrm{d}v}{\mathrm{d}\varphi}\\
&=\cos\lambda\lambda^{\prime}\mathord{.}\frac{\mathrm{d}v}{\mathrm{d}\varphi}
\end{aligned}
\]
Membrum primum huius aequationis, quod etiam erit functio ipsarum \(r,\varphi\), per \(S\) denotamus; cuius differentiatio secundum \(r\) suppeditat:
\[
\begin{aligned}
\frac{\mathrm{d}S}{\mathrm{d}r}&=\frac{\mathrm{d}\mathrm{d}x}{\mathrm{d}r^2}\mathord{.}\frac{\mathrm{d}x}{\mathrm{d}\varphi}+\frac{\mathrm{d}\mathrm{d}y}{\mathrm{d}r^2}\mathord{.}\frac{\mathrm{d}y}{\mathrm{d}\varphi}+\frac{\mathrm{d}\mathrm{d}z}{\mathrm{d}r^2}\mathord{.}\frac{\mathrm{d}z}{\mathrm{d}\varphi}\\
&\quad+\tfrac{1}{2}\mathord{.}\frac{\mathrm{d}((\tfrac{\mathrm{d}x}{\mathrm{d}r})^2+(\tfrac{\mathrm{d}y}{\mathrm{d}r})^2+(\tfrac{\mathrm{d}z}{\mathrm{d}r})^2)}{\mathrm{d}\varphi}\\
&=\frac{\mathrm{d}\xi}{\mathrm{d}r}\mathord{.}\frac{\mathrm{d}x}{\mathrm{d}\varphi}+\frac{\mathrm{d}\eta}{\mathrm{d}r}\mathord{.}\frac{\mathrm{d}y}{\mathrm{d}\varphi}+\frac{\mathrm{d}\zeta}{\mathrm{d}r}\mathord{.}\frac{\mathrm{d}z}{\mathrm{d}\varphi}\\
&\quad+\tfrac{1}{2}\mathord{.}\frac{\mathrm{d}(\xi\xi+\eta\eta+\zeta\zeta)}{\mathrm{d}\varphi}
\end{aligned}
\]
Sed \(\xi\xi+\eta\eta+\zeta\zeta=1\), adeoque ipsius differentiale \(=0\); et per art. praec. habemus, si etiam hic \(\rho\) denotat radium curvaturae in linea \(r\),
\[
\frac{\mathrm{d}\xi}{\mathrm{d}r}=\frac{X}{\rho},\quad\frac{\mathrm{d}\eta}{\mathrm{d}r}=\frac{Y}{\rho},\quad\frac{\mathrm{d}\zeta}{\mathrm{d}r}=\frac{Z}{\rho}
\]
Ita obtinemus
\[
\frac{\mathrm{d}S}{\mathrm{d}r}=\frac{1}{\rho}\mathord{.}(X\xi^{\prime}+Y\eta^{\prime}+Z\zeta^{\prime})\mathord{.}\frac{\mathrm{d}v}{\mathrm{d}\varphi}=\frac{1}{\rho}\mathord{.}\cos L\lambda^{\prime}\mathord{.}\frac{\mathrm{d}v}{\mathrm{d}\varphi}=0
\]
quoniam manifesto \(\lambda^{\prime}\) iacet in circulo maximo, cuius polus \(L\). Hinc itaque concludimus, \(S\) independentem esse ab \(r\) et proin functionem solius \(\varphi\). At pro \(r=0\) manifesto fit \(v=0\), et proin etiam \(\frac{\mathrm{d}v}{\mathrm{d}\varphi}=0\), nec non \(S=0\), independenter a \(\varphi\). Necessario itaque generaliter esse debebit \(S=0\), adeoque \(\cos\lambda\lambda^{\prime}=0\), i. e. \(\lambda\lambda^{\prime}=90^{0}\). Hinc colligimus
%
\par\indent\SourceLeaf{246}%
\textsc{Theorema.} \textit{Ductis in superficie curva ab eodem puncto initiali innumeris lineis brevissimis aequalis longitudinis, linea earum extremitates iungens ad illas singulas erit normalis.}

Operae pretium esse duximus, hoc theorema e proprietate fundamentali linearum brevissimarum deducere: ceterum eius veritas etiam absque calculo per sequens ratiocinium intelligi potest. Sint \(AB,AB^{\prime}\) duae lineae brevissimae eiusdem longitudinis, angulum infinite parvum ad \(A\) includentes, supponamusque, alterutrum angulorum elementi \(BB^{\prime}\) cum lineis \(BA,B^{\prime}A\) differre quantitate finita ab angulo recto, unde per legem continuitatis alter maior alter minor erit angulo recto. Supponamus, angulum ad \(B\) esse \(=90^{0}-\omega\), capiamusque in linea \(BA\) punctum \(C\), ita ut sit \(BC=BB^{\prime}\mathord{.}\mathrm{cosec}\,\omega\): hinc quum triangulum infinite parvum \(BB^{\prime}C\) tamquam planum tractare liceat, erit \(CB^{\prime}=BC\mathord{.}\cos\omega\), et proin
\[
\begin{aligned}
AC+CB^{\prime}&=AC+BC\mathord{.}\cos\omega=AB-BC\mathord{.}(1-\cos\omega)\\
&=AB^{\prime}-BC(1-\cos\omega)
\end{aligned}
\]
i. e. transitus a puncto \(A\) ad \(B^{\prime}\) per punctum \(C\) brevior linea brevissima. Q. E. A.
\Article{16}
Theoremati art. praec. associamus aliud, quod ita enunciamus. \textit{Si in superficie curva concipitur linea qualiscunque, a cuius punctis singulis proficiscantur sub angulis rectis et versus eandem plagam innumerae lineae brevissimae aequalis longitudinis, curva, quae earum extremitates alteras iungit, illas singulas sub angulis rectis secabit.} Ad demonstrationem nihil in analysi praecedente mutandum est, nisi quod \(\varphi\) designare debet longitudinem curvae \textit{datae} inde a puncto arbitrario numeratam, aut si mavis functionem huius longitudinis; ita omnia ratiocinia etiamnum valebunt, ea modificatione, quod veritas aequationis \(S=0\) pro \(r=0\) nunc iam in ipsa hypothesi implicatur. Ceterum hoc alterum theorema generalius est praecedente, quod adeo in illo comprehendi censeri potest, dum pro linea data adoptamus circulum infinite parvum circa centrum \(A\) descriptum. Denique monemus, hic quoque considerationes geometricas analyseos vice fungi posse, quibus tamen, quum satis obviae sint, hic non immoramur.
\Article{17}
Revertimur ad formulam \(\BareRoot{(E\mathrm{d}p^2+2F\mathrm{d}p\mathord{.}\mathrm{d}q+G\mathrm{d}q^2)}\), quae indefinite
%
\SourceLeaf{247}%
magnitudinem elementi linearis in superficie curva exprimit, atque ante omnia significationem geometricam coëfficientium \(E,F,G\) examinemus. Iam in art. 5 monuimus, in superficie curva concipi posse duo systemata linearum, alterum, in quibus singulis sola \(p\) sit variabilis, \(q\) constans; alterum, in quibus sola \(q\) variabilis, \(p\) constans. Quodlibet punctum superficiei considerari potest tamquam intersectio lineae primi systematis cum linea secundi: tumque elementum lineae primae huic puncto adiacens et variationi \(\mathrm{d}p\) respondens erit \(=\BareRoot{E}\mathord{.}\mathrm{d}p\), nec non elementum lineae secundae respondens variationi \(\mathrm{d}q\) erit \(=\BareRoot{G}\mathord{.}\mathrm{d}q\); denique denotando per \(\omega\) angulum inter haec elementa, facile perspicitur, fieri \(\cos\omega=\frac{F}{\BareRoot{EG}}\). Area autem elementi parallelogrammatici in superficie curva inter duas lineas primi systematis, quibus respondent \(q,q+\mathrm{d}q\), atque duas lineas systematis secundi, quibus respondent \(p,p+\mathrm{d}p\), erit \(\BareRoot{(EG-FF)}\mathrm{d}p\mathord{.}\mathrm{d}q\).

Linea quaecunque in superficie curva ad neutrum illorum systematum pertinens, oritur, dum \(p\) et \(q\) concipiuntur esse functiones unius variabilis novae, vel altera illarum functio alterius. Sit \(s\) longitudo talis curvae ab initio arbitrario numerata et versus directionem utramvis pro positiva habita. Denotemus per \(\theta\) angulum, quem efficit elementum \(\mathrm{d}s=\BareRoot{(E\mathrm{d}p^2+2F\mathrm{d}p\mathord{.}\mathrm{d}q+G\mathrm{d}q^2)}\) cum linea primi systematis per initium elementi ducta, et quidem ne ulla ambiguitas remaneat, hunc angulum semper ab eo ramo illius lineae, in quo valores ipsius \(p\) crescunt, inchoari, et versus eam plagam positive accipi supponemus, versus quam valores ipsius \(q\) crescunt. His ita intellectis facile perspicitur haberi
\[
\begin{aligned}
\cos\theta\mathord{.}\mathrm{d}s&=\BareRoot{E}\mathord{.}\mathrm{d}p+\BareRoot{G}\mathord{.}\cos\omega\mathord{.}\mathrm{d}q=\frac{E\mathrm{d}p+F\mathrm{d}q}{\BareRoot{E}}\\
\sin\theta\mathord{.}\mathrm{d}s&=\BareRoot{G}\mathord{.}\sin\omega\mathord{.}\mathrm{d}q=\frac{\BareRoot{(EG-FF)}\mathord{.}\mathrm{d}q}{\BareRoot{E}}
\end{aligned}
\]
\Article{18}
Investigabimus nunc, quaenam sit conditio, ut haec linea sit brevissima. Quum ipsius longitudo \(s\) expressa sit per integrale
\[
s=\int\BareRoot{(E\mathrm{d}p^2+2F\mathrm{d}p\mathord{.}\mathrm{d}q+G\mathrm{d}q^2)}
\]
conditio minimi requirit, ut variatio huius integralis a mutatione infinite parva tractus lineae oriunda fiat \(=0\). Calculus ad propositum nostrum in hoc casu commodius absolvitur, si \(p\) tamquam functionem ipsius \(q\) consideramus. Quo
%
\SourceLeaf{248}%
pacto, si variatio per characteristicam \(\delta\) denotatur, habemus
\[
\begin{aligned}
\delta s&=\int\frac{(\tfrac{\mathrm{d}E}{\mathrm{d}p}\mathord{.}\mathrm{d}p^2+\tfrac{2\mathrm{d}F}{\mathrm{d}p}\mathord{.}\mathrm{d}p\mathord{.}\mathrm{d}q+\tfrac{\mathrm{d}G}{\mathrm{d}p}\mathrm{d}q^2)\delta p+(2E\mathrm{d}p+2F\mathrm{d}q)\mathrm{d}\delta p}{2\mathrm{d}s}\\
&=\frac{E\mathrm{d}p+F\mathrm{d}q}{\mathrm{d}s}\mathord{.}\delta p+\int\delta p\mathord{.}\{\frac{\tfrac{\mathrm{d}E}{\mathrm{d}p}\mathord{.}\mathrm{d}p^2+\tfrac{2\mathrm{d}F}{\mathrm{d}p}\mathord{.}\mathrm{d}p\mathord{.}\mathrm{d}q+\tfrac{\mathrm{d}G}{\mathrm{d}p}\mathord{.}\mathrm{d}q^2}{2\mathrm{d}s}-\mathrm{d}\mathord{.}\frac{E\mathrm{d}p+F\mathrm{d}q}{\mathrm{d}s}\}
\end{aligned}
\]
constatque, quae hic sunt sub signo integrali, independenter a \(\delta p\) evanescere debere. Fit itaque
\[
\begin{aligned}
\frac{\mathrm{d}E}{\mathrm{d}p}\mathord{.}\mathrm{d}p^2+\frac{2\mathrm{d}F}{\mathrm{d}p}\mathord{.}\mathrm{d}p\mathord{.}\mathrm{d}q+\frac{\mathrm{d}G}{\mathrm{d}p}\mathord{.}\mathrm{d}q^2&=2\mathrm{d}s\mathord{.}\mathrm{d}\mathord{.}\frac{E\mathrm{d}p+F\mathrm{d}q}{\mathrm{d}s}\\
&=2\mathrm{d}s\mathord{.}\mathrm{d}\mathord{.}\BareRoot{E}\mathord{.}\cos\theta\\
&=\frac{\mathrm{d}s\mathord{.}\mathrm{d}E\mathord{.}\cos\theta}{\BareRoot{E}}-2\mathrm{d}s\mathord{.}\mathrm{d}\theta\mathord{.}\BareRoot{E}\mathord{.}\sin\theta\\
&=\frac{(E\mathrm{d}p+F\mathrm{d}q)\mathrm{d}E}{E}-\BareRoot{(EG-FF)}\mathord{.}\mathrm{d}q\mathord{.}\mathrm{d}\theta\\
&=(\frac{E\mathrm{d}p+F\mathrm{d}q}{E})\mathord{.}(\frac{\mathrm{d}E}{\mathrm{d}p}\mathord{.}\mathrm{d}p+\frac{\mathrm{d}E}{\mathrm{d}q}\mathord{.}\mathrm{d}q)\\
&\quad-2\BareRoot{(EG-FF)}\mathord{.}\mathrm{d}q\mathord{.}\mathrm{d}\theta
\end{aligned}
\]
Hinc itaque nanciscimur aequationem conditionalem pro linea brevissima sequentem:
\[
\begin{aligned}
\BareRoot{(EG-FF)}\mathord{.}\mathrm{d}\theta
&=\tfrac{1}{2}\frac{F}{E}\mathord{.}\frac{\mathrm{d}E}{\mathrm{d}p}\mathord{.}\mathrm{d}p+\tfrac{1}{2}\mathord{.}\frac{F}{E}\mathord{.}\frac{\mathrm{d}E}{\mathrm{d}q}\mathord{.}\mathrm{d}q\\
&\quad+\tfrac{1}{2}\mathord{.}\frac{\mathrm{d}E}{\mathrm{d}q}\mathord{.}\mathrm{d}p-\frac{\mathrm{d}F}{\mathrm{d}p}\mathrm{d}p-\tfrac{1}{2}\mathord{.}\frac{\mathrm{d}G}{\mathrm{d}p}\mathrm{d}q
\end{aligned}
\]
quam etiam ita scribere licet
\[
\BareRoot{(EG-FF)}\mathord{.}\mathrm{d}\theta=\tfrac{1}{2}\frac{F}{E}\mathord{.}\mathrm{d}E+\tfrac{1}{2}\mathord{.}\frac{\mathrm{d}E}{\mathrm{d}q}\mathord{.}\mathrm{d}p-\frac{\mathrm{d}F}{\mathrm{d}p}\mathord{.}\mathrm{d}p-\tfrac{1}{2}\mathord{.}\frac{\mathrm{d}G}{\mathrm{d}p}\mathord{.}\mathrm{d}q
\]
Ceterum adiumento aequationis
\[
\mathrm{cotg}\,\theta=\frac{E}{\BareRoot{(EG-FF)}}\mathord{.}\frac{\mathrm{d}p}{\mathrm{d}q}+\frac{F}{\BareRoot{(EG-FF)}}
\]
ex illa aequatione angulus \(\theta\) eliminari, atque sic aequatio differentio-differentialis inter \(p\) et \(q\) evolvi potest, quae tamen magis complicata et ad applicationes minus utilis evaderet, quam praecedens.
\Article{19}
Formulae generales, quas pro mensura curvaturae et pro variatione directionis lineae brevissimae in artt. 11, 18 eruimus, multo simpliciores fiunt, si quantitates \(p,q\) ita sunt electae, ut lineae primi systematis lineas secundi systematis ubique orthogonaliter secent, i. e. ut generaliter habeatur \(\omega=90^{0}\), sive \(F=0\). Tunc scilicet fit, pro mensura curvaturae,
%
\SourceLeaf{249}%
\[
\begin{aligned}
4EEGGk&=E\mathord{.}\frac{\mathrm{d}E}{\mathrm{d}q}\mathord{.}\frac{\mathrm{d}G}{\mathrm{d}q}+E(\frac{\mathrm{d}G}{\mathrm{d}p})^2+G\mathord{.}\frac{\mathrm{d}E}{\mathrm{d}p}\mathord{.}\frac{\mathrm{d}G}{\mathrm{d}p}\\
&\quad+G(\frac{\mathrm{d}E}{\mathrm{d}q})^2-2EG(\frac{\mathrm{d}\mathrm{d}E}{\mathrm{d}q^2}+\frac{\mathrm{d}\mathrm{d}G}{\mathrm{d}p^2})
\end{aligned}
\]
et pro variatione anguli \(\theta\)
\[
\BareRoot{EG}\mathord{.}\mathrm{d}\theta=\tfrac{1}{2}\mathord{.}\frac{\mathrm{d}E}{\mathrm{d}q}\mathord{.}\mathrm{d}p-\tfrac{1}{2}\mathord{.}\frac{\mathrm{d}G}{\mathrm{d}p}\mathord{.}\mathrm{d}q
\]
\par\indent Inter varios casus, in quibus haec conditio orthogonalitatis valet, primarium locum tenet is, ubi lineae omnes alterutrius systematis, e. g. primi, sunt lineae brevissimae. Hic itaque pro valore constante ipsius \(q\), angulus \(\theta\) fit \(=0\), unde aequatio pro variatione anguli \(\theta\) modo tradita docet, fieri debere \(\frac{\mathrm{d}E}{\mathrm{d}q}=0\), sive coëfficientem \(E\) a \(q\) independentem, i. e. \(E\) esse debet vel constans vel functio solius \(p\). Simplicissimum erit, pro \(p\) adoptare longitudinem ipsam cuiusque lineae primi systematis, et quidem, quoties omnes lineae primi systematis in uno puncto concurrunt, ab hoc puncto numeratam, vel, si communis intersectio non adest, a qualibet linea secundi systematis. Quibus ita intellectis patet, \(p\) et \(q\) iam eadem denotare, quae in artt. 15, 16 per \(r\) et \(\varphi\) expresseramus, atque fieri \(E=1\). Ita duae formulae praecedentes iam transeunt in has:
\[
\begin{aligned}
4GGk&=(\frac{\mathrm{d}G}{\mathrm{d}p})^2-2G\frac{\mathrm{d}\mathrm{d}G}{\mathrm{d}p^2}\\
\BareRoot{G}\mathord{.}\mathrm{d}\theta&=-\tfrac{1}{2}\mathord{.}\frac{\mathrm{d}G}{\mathrm{d}p}\mathord{.}\mathrm{d}q
\end{aligned}
\]
vel statuendo \(\BareRoot{G}=m\),
\[
k=-\frac{1}{m}\mathord{.}\frac{\mathrm{d}\mathrm{d}m}{\mathrm{d}p^2},\qquad\mathrm{d}\theta=-\frac{\mathrm{d}m}{\mathrm{d}p}\mathord{.}\mathrm{d}q
\]
Generaliter loquendo \(m\) erit functio ipsarum \(p,q\) atque \(m\mathrm{d}q\) expressio elementi cuiusvis lineae secundi systematis. In casu speciali autem, ubi omnes lineae \(p\) ab eodem puncto proficiscuntur, manifesto pro \(p=0\) esse debet \(m=0\); porro si in hoc casu pro \(q\) adoptamus angulum ipsum, quem elementum primum cuiusvis lineae primi systematis facit cum elemento alicuius ex ipsis ad arbitrium electae, quum pro valore infinite parvo ipsius \(p\), elementum lineae secundi systematis (quae considerari potest tamquam circulus radio \(p\) descriptus), sit \(=p\mathrm{d}q\), erit pro valore infinite parvo ipsius \(p,m=p\), adeoque, pro \(p=0\) simul \(m=0\) et \(\frac{\mathrm{d}m}{\mathrm{d}p}=1\).
\Article{20}
Immoremur adhuc eidem suppositioni, puta \(p\) designare indefinite longitudinem lineae brevissimae a puncto determinato \(A\) ad punctum quodlibet super%
%
\SourceLeaf{250}%
ficiei ductum, atque \(q\) angulum, quem primum elementum huius lineae efficit cum elemento primo alicuius lineae brevissimae ex \(A\) proficiscentis datae. Sit \(B\) punctum determinatum in hac linea pro qua \(q=0\), atque \(C\) aliud punctum determinatum superficiei, pro quo valorem ipsius \(q\) simpliciter per \(A\) designabimus. Supponamus, puncta \(B,C\) per lineam brevissimam iuncta, cuius partes, inde a puncto \(B\) numeratas, indefinite ut in art. 18 per \(s\) denotabimus, nec non perinde ut illic, per \(\theta\) angulum, quem quodvis elementum \(\mathrm{d}s\) facit cum elemento \(\mathrm{d}p\): denique sint \(\theta^{0},\theta^{\prime}\) valores anguli \(\theta\) in punctis \(B,C\). Habemus itaque in superficie curva triangulum lineis brevissimis inclusum, eiusque anguli ad \(B\) et \(C\), per has ipsas literas simpliciter designandi aequales erunt ille complemento anguli \(\theta^{0}\) ad \(180^{0}\), hic ipsi angulo \(\theta^{\prime}\). Sed quum analysin nostram inspicienti facile pateat, omnes angulos non per gradus sed per numeros expressos concipi, ita ut angulus \(57^{0}\,17^{\prime}\,45^{\prime\prime}\), cui respondet arcus radio aequalis, pro unitate habeatur, statuere oportet, denotando per \(2\pi\) peripheriam circuli
\[
\theta^{0}=\pi-B,\qquad\theta^{\prime}=C
\]
Inquiramus nunc in curvaturam integram huius trianguli, quae fit \(=\int k\mathrm{d}\sigma\), denotante \(\mathrm{d}\sigma\) elementum superficiale trianguli; quare quum hoc elementum exprimatur per \(m\mathrm{d}p\mathord{.}\mathrm{d}q\), eruere oportet integrale \(\int\!\int km\mathrm{d}p\mathord{.}\mathrm{d}q\) supra totam trianguli superficiem. Incipiamus ab integratione secundum \(p\), quae propter \(k=-\frac{1}{m}\mathord{.}\frac{\mathrm{d}\mathrm{d}m}{\mathrm{d}p^2}\), suppeditat \(\mathrm{d}q\mathord{.}(\mathrm{Const.}-\frac{\mathrm{d}m}{\mathrm{d}p})\) pro curvatura integra areae iacentis inter lineas primi systematis, quibus respondent valores indeterminatae secundae \(q,q+\mathrm{d}q\): quum haec curvatura pro \(p=0\) evanescere debeat, quantitas constans per integrationem introducta aequalis esse debet valori ipsius \(\frac{\mathrm{d}m}{\mathrm{d}p}\) pro \(p=0\), i. e. unitati. Habemus itaque \(\mathrm{d}q(1-\frac{\mathrm{d}m}{\mathrm{d}p})\), ubi pro \(\frac{\mathrm{d}m}{\mathrm{d}p}\) accipere oportet valorem respondentem fini illius areae in linea \(CB\). In hac linea vero fit per art. praec. \(\frac{\mathrm{d}m}{\mathrm{d}p}\mathord{.}\mathrm{d}q=-\mathrm{d}\theta\), unde expressio nostra mutatur in \(\mathrm{d}q+\mathrm{d}\theta\). Accedente iam integratione altera a \(q=0\) usque ad \(q=A\) extendenda, obtinemus curvaturam integram trianguli \(=A+\theta^{\prime}-\theta^{0}=A+B+C-\pi\).

Curvatura integra aequalis est areae eius partis superficiei sphaericae, quae respondet triangulo, signo positivo vel negativo affectae, prout superficies curva, in qua triangulum iacet, est concavo-concava vel concavo-convexa: pro unitate areae accipiendum est quadratum, cuius latus est unitas (radius sphaerae), quo pacto superficies tota sphaerae fit \(=4\pi\). Est itaque pars superficiei sphaericae
%
\SourceLeaf{251}%
triangulo respondens ad sphaerae superficiem integram ut \(\pm(A+B+C-\pi)\) ad \(4\pi\). Hoc theorema, quod ni fallimur ad elegantissima in theoria superficierum curvarum referendum esse videtur, etiam sequenti modo enuntiari potest:

\textit{Excessus summae angulorum trianguli a lineis brevissimis in superficie curva concavo-concava formati ultra \(180^{0}\), vel defectus summae angulorum trianguli a lineis brevissimis in superficie curva concavo-convexa formati a \(180^{0}\) mensuratur per aream partis superficiei sphaericae, quae illi triangulo per directiones normalium respondet, si superficies integra 720 gradibus aequiparatur.}

Generalius in quovis polygono \(n\) laterum, quae singula formantur per lineas brevissimas, excessus summae angulorum supra \(2n-4\) rectos, vel defectus a \(2n-4\) rectis (pro indole curvaturae superficiei), aequatur areae polygoni respondentis in superficie sphaerica, dum tota superficies sphaerae 720 gradibus aequiparatur, uti per discerptionem polygoni in triangula e theoremate praecedenti sponte demanat.
\Article{21}
Restituamus characteribus \(p,q,E,F,G,\omega\) significationes generales, quibus supra accepti fuerant, supponamusque, indolem superficiei curvae praeterea alio simili modo per duas alias variabiles \(p^{\prime},q^{\prime}\) determinari, ubi elementum lineare indefinitum exprimatur per
\[
\BareRoot{(E^{\prime}\mathrm{d}p^{\prime2}+2F^{\prime}\mathrm{d}p^{\prime}\mathord{.}\mathrm{d}q^{\prime}+G^{\prime}\mathrm{d}q^{\prime2})}
\]
Ita cuivis puncto superficiei per valores determinatos variabilium \(p,q\) definito respondebunt valores determinati variabilium \(p^{\prime},q^{\prime}\), quocirca hae erunt functiones ipsarum \(p,q\), e quarum differentiatione prodire supponemus
\[
\begin{aligned}
\mathrm{d}p^{\prime}&=\alpha\mathrm{d}p+\varbeta\mathrm{d}q\\
\mathrm{d}q^{\prime}&=\gamma\mathrm{d}p+\delta\mathrm{d}q
\end{aligned}
\]
Iam proponimus nobis investigare significationem geometricam horum coëfficientium \(\alpha,\varbeta,\gamma,\delta\).

\textit{Quatuor} itaque nunc systemata linearum in superficie curva concipi possunt, pro quibus resp. \(q,p,q^{\prime},p^{\prime}\) sint constantes. Si per punctum determinatum, cui respondent variabilium valores \(p,q,p^{\prime},q^{\prime}\). quatuor lineas ad singula illa systemata pertinentes ductas supponimus, harum elementa, variationibus positivis
%
\SourceLeaf{252}%
\(\mathrm{d}p,\mathrm{d}q,\mathrm{d}p^{\prime},\mathrm{d}q^{\prime}\), respondentes erunt
\[
\BareRoot{E}\mathord{.}\mathrm{d}p,\qquad\BareRoot{G}\mathord{.}\mathrm{d}q,\qquad\BareRoot{E^{\prime}}\mathord{.}\mathrm{d}q^{\prime},\qquad\BareRoot{G^{\prime}}\mathord{.}\mathrm{d}q^{\prime}
\]
Angulos, quos horum elementorum directiones faciunt cum directione fixa arbitraria, denotabimus per \(M,N,M^{\prime},N^{\prime}\), numerando eo sensu, quo iacet secunda respectu primae, ita ut \(\sin(N-M)\) fiat quantitas positiva: eodem sensu iacere supponemus (quod licet) quartam respectu tertiae, ita ut etiam \(\sin(N^{\prime}-M^{\prime})\) sit quantitas positiva. His ita intellectis, si consideramus punctum aliud, a priore infinite parvum distans, cui respondeant valores variabilium
\[
p+\mathrm{d}p,\quad q+\mathrm{d}q,\quad p^{\prime}+\mathrm{d}p^{\prime},\quad q^{\prime}+\mathrm{d}q^{\prime}
\]
levi attentione adhibita cognoscemus, fieri generaliter, i. e. independenter a valoribus variationum \(\mathrm{d}p,\mathrm{d}q,\mathrm{d}p^{\prime},\mathrm{d}q^{\prime}\),
\[
\begin{aligned}
&\BareRoot{E}\mathord{.}\mathrm{d}p\mathord{.}\sin M+\BareRoot{G}\mathord{.}\mathrm{d}q\mathord{.}\sin N\\
&=\BareRoot{E^{\prime}}\mathord{.}\mathrm{d}p^{\prime}\mathord{.}\sin M^{\prime}+\BareRoot{G^{\prime}}\mathord{.}\mathrm{d}q^{\prime}\mathord{.}\sin N^{\prime}
\end{aligned}
\]
quum utraque expressio nihil aliud sit, nisi distantia puncti novi a linea, a qua anguli directionum incipiunt. Sed habemus, per notationem iam supra introductam \(N-M=\omega\). et per analogiam statuemus \(N^{\prime}-M^{\prime}=\omega^{\prime}\), nec non insuper \(N-M^{\prime}=\psi\). Ita aequatio modo inventa exhiberi potest in forma sequenti
\[
\begin{aligned}
&\BareRoot{E}\mathord{.}\mathrm{d}p\mathord{.}\sin(M^{\prime}-\omega+\psi)+\BareRoot{G}\mathord{.}\mathrm{d}q\mathord{.}\sin(M^{\prime}+\psi)\\
&=\BareRoot{E^{\prime}}\mathord{.}\mathrm{d}p^{\prime}\mathord{.}\sin M^{\prime}+\BareRoot{G^{\prime}}\mathord{.}\mathrm{d}q^{\prime}\mathord{.}\sin(M^{\prime}+\omega^{\prime})
\end{aligned}
\]
vel ita
\[
\begin{aligned}
&\BareRoot{E}\mathord{.}\mathrm{d}p\mathord{.}\sin(N^{\prime}-\omega-\omega^{\prime}+\psi)+\BareRoot{G}\mathord{.}\mathrm{d}q\mathord{.}\sin(N^{\prime}-\omega^{\prime}+\psi)\\
&=\BareRoot{E^{\prime}}\mathord{.}\mathrm{d}p^{\prime}\mathord{.}\sin(N^{\prime}-\omega^{\prime})+\BareRoot{G^{\prime}}\mathord{.}\mathrm{d}q^{\prime}\mathord{.}\sin N^{\prime}
\end{aligned}
\]

Et quum aequatio manifesto independens esse debeat a directione initiali, hanc ad lubitum accipere licet. Statuendo itaque in forma secunda \(N^{\prime}=0\), vel in prima \(M^{\prime}=0\), obtinemus aequationes sequentes:
\[
\begin{aligned}
\BareRoot{E^{\prime}}\mathord{.}\sin\omega^{\prime}\mathord{.}\mathrm{d}p^{\prime}&=\BareRoot{E}\mathord{.}\sin(\omega+\omega^{\prime}-\psi)\mathord{.}\mathrm{d}p+\BareRoot{G}\mathord{.}\sin(\omega^{\prime}-\psi)\mathord{.}\mathrm{d}q\\
\BareRoot{G^{\prime}}\mathord{.}\sin\omega^{\prime}\mathord{.}\mathrm{d}q^{\prime}&=\BareRoot{E}\mathord{.}\sin(\psi-\omega)\mathord{.}\mathrm{d}p+\BareRoot{G}\mathord{.}\sin\psi\mathord{.}\mathrm{d}q
\end{aligned}
\]
quae aequationes quum identicae esse debeant cum his
\[
\begin{aligned}
\mathrm{d}p^{\prime}&=\alpha\mathrm{d}p+\beta\mathrm{d}q\\
\mathrm{d}q^{\prime}&=\gamma\mathrm{d}p+\delta\mathrm{d}q
\end{aligned}
\]
%
\SourceLeaf{253}%
suppeditabunt determinationem coëfficientium \(\alpha\mathord{.}\ \beta,\ \gamma\mathord{.}\ \delta\). Erit scilicet
\[
\begin{aligned}
\alpha&=\BareRoot{\frac{E}{E^{\prime}}}\mathord{.}\frac{\sin(\omega+\omega^{\prime}-\psi)}{\sin\omega^{\prime}},&\quad\beta&=\BareRoot{\frac{G}{E^{\prime}}}\mathord{.}\frac{\sin(\omega^{\prime}-\psi)}{\sin\omega^{\prime}}\\
\gamma&=\BareRoot{\frac{E}{G^{\prime}}}\mathord{.}\frac{\sin(\psi-\omega)}{\sin\omega^{\prime}},&\delta&=\BareRoot{\frac{G}{G^{\prime}}}\mathord{.}\frac{\sin\psi}{\sin\omega^{\prime}}
\end{aligned}
\]
Adiungi debent aequationes
\[
\begin{aligned}
\cos\omega&=\frac{F}{\BareRoot{EG}},&\cos\omega^{\prime}&=\frac{F^{\prime}}{\BareRoot{E^{\prime}G^{\prime}}},\\
\sin\omega&=\BareRoot{\frac{EG-FF}{EG}},&\sin\omega^{\prime}&=\BareRoot{\frac{E^{\prime}G^{\prime}-F^{\prime}F^{\prime}}{E^{\prime}G^{\prime}}}
\end{aligned}
\]
unde quatuor aequationes ita quoque exhiberi possunt
\[
\begin{aligned}
\alpha\BareRoot{(E^{\prime}G^{\prime}-F^{\prime}F^{\prime})}&=\BareRoot{EG^{\prime}}\mathord{.}\sin(\omega+\omega^{\prime}-\psi)\\
\beta\BareRoot{(E^{\prime}G^{\prime}-F^{\prime}F^{\prime})}&=\BareRoot{GG^{\prime}}\mathord{.}\sin(\omega^{\prime}-\psi)\\
\gamma\BareRoot{(E^{\prime}G^{\prime}-F^{\prime}F^{\prime})}&=\BareRoot{EE^{\prime}}\mathord{.}\sin(\psi-\omega)\\
\delta\BareRoot{(E^{\prime}G^{\prime}-F^{\prime}F^{\prime})}&=\BareRoot{GE^{\prime}}\mathord{.}\sin\psi
\end{aligned}
\]

Quum per substitutiones \(\mathrm{d}p^{\prime}=\alpha\mathrm{d}p+\varbeta\mathrm{d}q\), \(\mathrm{d}q^{\prime}=\gamma\mathrm{d}p+\delta\mathrm{d}q\) trinomium \(E^{\prime}\mathrm{d}p^{\prime2}+2F^{\prime}\mathrm{d}p^{\prime}\mathord{.}\mathrm{d}q^{\prime}+G^{\prime}\mathrm{d}q^{\prime2}\) transire debeat in \(E\mathrm{d}p^2+2F\mathrm{d}p\mathord{.}\mathrm{d}q+G\mathrm{d}q^2\), facile obtinemus
\[
EG-FF=(E^{\prime}G^{\prime}-F^{\prime}F^{\prime})(\alpha\delta-\varbeta\gamma)^2
\]
et quum vice versa trinomium posterius rursus transire debeat in prius per substitutionem
\[
(\alpha\delta-\varbeta\gamma)\mathrm{d}p=\delta\mathrm{d}p^{\prime}-\varbeta\mathrm{d}q^{\prime},\qquad(\alpha\delta-\varbeta\gamma)\mathrm{d}q=-\gamma\mathrm{d}p^{\prime}+\alpha\mathrm{d}q^{\prime}
\]
invenimus
\[
\begin{aligned}
E\delta\delta-2F\gamma\delta+G\gamma\gamma&=\frac{EG-FF}{E^{\prime}G^{\prime}-F^{\prime}F^{\prime}}\mathord{.}E^{\prime}\\
E\beta\delta-F(\alpha\delta+\beta\gamma)+G\alpha\gamma&=-\frac{EG-FF}{E^{\prime}G^{\prime}-F^{\prime}F^{\prime}}\mathord{.}F^{\prime}\\
E\beta\beta-2F\alpha\beta+G\alpha\alpha&=\frac{EG-FF}{E^{\prime}G^{\prime}-F^{\prime}F^{\prime}}\mathord{.}G^{\prime}
\end{aligned}
\]
\Article{22}
A disquisitione generali art. praec. descendimus ad applicationem latissime patentem, ubi, dum \(p\) et \(q\) etiam significatione generalissima accipiuntur, pro \(p^{\prime},q^{\prime}\) adoptamus quantitates in art. 15 per \(r,\varphi\) denotatas, quibus characteribus
%
\SourceLeaf{254}%
etiam hic utemur, scilicet ut pro quovis puncto superficiei \(r\) sit distantia minima a puncto determinato, atque \(\varphi\) angulus in hoc puncto inter elementum primum ipsius \(r\) atque directionem fixam. Ita habemus \(E^{\prime}=1\), \(F^{\prime}=0\), \(\omega^{\prime}=90^{0}\): statuemus insuper \(\BareRoot{G^{\prime}}=m\), ita ut elementum lineare quodcunque fiat \(=\BareRoot{(\mathrm{d}r^2+mm\mathrm{d}\varphi^2)}\). Hinc quatuor aequationes in art. praec. pro \(\alpha,\beta,\gamma,\delta\) erutae, suppeditant:
\[
\begin{aligned}
\BareRoot{E}\mathord{.}\cos(\omega-\psi)&=\frac{\mathrm{d}r}{\mathrm{d}p}\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(1)\\
\BareRoot{G}\mathord{.}\cos\psi&=\frac{\mathrm{d}r}{\mathrm{d}q}\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(2)\\
\BareRoot{E}\mathord{.}\sin(\psi-\omega)&=m\mathord{.}\frac{\mathrm{d}\varphi}{\mathrm{d}p}\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(3)\\
\BareRoot{G}\mathord{.}\sin\psi&=m\mathord{.}\frac{\mathrm{d}\varphi}{\mathrm{d}q}\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(4)
\end{aligned}
\]
Ultima et penultima vero has
\[
\begin{aligned}
EG-FF&=E(\frac{\mathrm{d}r}{\mathrm{d}q})^2-2F\mathord{.}\frac{\mathrm{d}r}{\mathrm{d}p}\mathord{.}\frac{\mathrm{d}r}{\mathrm{d}q}+G(\frac{\mathrm{d}r}{\mathrm{d}p})^2\quad .\ .\ .\ .\ .\ .\quad(5)\\
(E\mathord{.}\frac{\mathrm{d}r}{\mathrm{d}q}-F\mathord{.}\frac{\mathrm{d}r}{\mathrm{d}p})\mathord{.}\frac{\mathrm{d}\varphi}{\mathrm{d}q}&=(F\mathord{.}\frac{\mathrm{d}r}{\mathrm{d}q}-G\mathord{.}\frac{\mathrm{d}r}{\mathrm{d}p})\mathord{.}\frac{\mathrm{d}\varphi}{\mathrm{d}p}\quad .\ .\ .\ .\ .\ .\ .\quad(6)
\end{aligned}
\]

Ex his aequationibus petenda est determinatio quantitatum \(r,\varphi,\psi\) et (si opus videatur) \(m\), per \(p\) et \(q\): scilicet integratio aequationis (5) dabit \(r\), qua inventa integratio aequationis (6) dabit \(\varphi\), atque alterutra aequationum (1), (2) ipsam \(\psi\): denique \(m\) habebitur per alterutram aequationum (3), (4).

Integratio generalis aequationum (5), (6) necessario duas functiones arbitrarias introducere debet, quae quid sibi velint facile intelligemus, si perpendimus, illas aequationes ad casum eum quem hic consideramus non limitari, sed perinde valere, si \(r\) et \(\varphi\) accipiantur in significatione generaliore art. 16, ita ut sit \(r\) longitudo lineae brevissimae ad lineam arbitrariam determinatam normaliter ductae, atque \(\varphi\) functio arbitraria longitudinis eius partis lineae, quae inter lineam brevissimam indefinitam et punctum arbitrarium determinatum intercipitur. Solutio itaque generalis haec omnia indefinite amplecti debet, functionesque arbitrariae tunc demum in definitas abibunt, quando linea illa arbitraria atque functio partium, quam \(\varphi\) exhibere debet, praescriptae sunt. In casu nostro circulus infinite parvus adoptari potest, centrum in eo puncto habens, a quo distantiae \(r\) numerantur, et \(\varphi\) denotabit partes huius circuli ipsas per radium divisas,
%
\SourceLeaf{255}%
unde facile colligitur, aequationes (5), (6) pro casu nostro complete sufficere, dummodo ea, quae indefinita relinquunt, ei conditioni accommodentur, ut \(r\) et \(\varphi\) pro puncto illo initiali atque punctis ab eo infinite parvum distantibus quadrent.

Ceterum quod attinet ad integrationem ipsam aequationum (5), (6), constat, eam reduci posse ad integrationem aequationum differentialium vulgarium, quae tamen plerumque tam intricatae evadunt. ut parum lucri inde redundet. Contra evolutio in series, quae ad usus practicos, quoties de partibus superficiei modicis agitur, abunde sufficiunt, nullis difficultatibus obnoxia est, atque sic formulae allatae fontem uberem aperiunt, ad multa problemata gravissima solvenda. Hoc vero loco exemplum unicum ad methodi indolem monstrandam evolvemus.
\Article{23}
Considerabimus casum eum, ubi omnes lineae, pro quibus \(p\) constans est, sunt lineae brevissimae orthogonaliter secantes lineam, pro qua \(\varphi=0\), et quam tamquam lineam abscissarum contemplari possumus. Sit \(A\) punctum, pro quo \(r=0\), \(D\) punctum indefinitum in linea abscissarum, \(AD=p\), \(B\) punctum indefinitum in linea brevissima ipsi \(AD\) in \(D\) normali, atque \(BD=q\), ita ut \(p\) considerari possit tamquam abscissa, \(q\) tamquam ordinata puncti \(B\); abscissas positivas assumimus in eo ramo lineae abscissarum, cui respondet \(\varphi=0\), dum \(r\) semper tamquam quantitatem positivam spectamus; ordinatas positivas statuimus in plaga ea, ubi \(\varphi\) numeratur inter 0 et \(180^{0}\).

Per theorema art. 16 habebimus \(\omega=90^{0}\), \(F=0\). nec non \(G=1\); statuemus insuper \(\BareRoot{E}=n\). Erit itaque \(n\) functio ipsarum \(p,q\), et quidem talis, quae pro \(q=0\) fieri debet \(=1\). Applicatio formulae in art. 18 allatae ad casum nostrum docet, in \textit{quavis} linea brevissima esse debere \(\mathrm{d}\theta=-\frac{\mathrm{d}n}{\mathrm{d}q}\mathord{.}\mathrm{d}p\), denotante \(\theta\) angulum inter elementum huius lineae atque elementum lineae, pro qua \(q\) constans: iam quum linea abscissarum ipsa sit brevissima, atque pro ea ubique \(\theta=0\), patet, pro \(q=0\) ubique fieri debere \(\frac{\mathrm{d}n}{\mathrm{d}q}=0\). Hinc igitur colligimus, si \(n\) in seriem secundum potestates ipsius \(q\) progredientem evolvatur, hanc habere debere formam sequentem
\[
n=1+fqq+gq^3+hq^4+\text{etc.}
\]
ubi \(f,g,h\) etc. erunt functiones ipsius \(p\), et quidem statuemus
%
\SourceLeaf{256}%
\[
\begin{aligned}
f&=f^{0}+f^{\prime}p+f^{\prime\prime}pp+\text{etc.}\\
g&=g^{0}+g^{\prime}p+g^{\prime\prime}pp+\text{etc.}\\
h&=h^{0}+h^{\prime}p+h^{\prime\prime}pp+\text{etc.}
\end{aligned}
\]
etc. sive
\[
\begin{aligned}
n=1+f^{0}qq&+f^{\prime}pqq+f^{\prime\prime}ppqq+\text{etc.}\\
&+g^{0}q^3+g^{\prime}pq^3+\text{etc.}\\
&\phantom{+g^{0}q^3}+h^{0}q^4+\text{etc. etc.}
\end{aligned}
\]
\Article{24}
Aequationes art. 22 in casu nostro suppeditant
\[
\begin{gathered}
n\sin\psi=\frac{\mathrm{d}r}{\mathrm{d}p},\quad\cos\psi=\frac{\mathrm{d}r}{\mathrm{d}q},\quad-n\cos\psi=m\mathord{.}\frac{\mathrm{d}\varphi}{\mathrm{d}p},\quad\sin\psi=m\mathord{.}\frac{\mathrm{d}\varphi}{\mathrm{d}q}\\
nn=nn(\frac{\mathrm{d}r}{\mathrm{d}q})^2+(\frac{\mathrm{d}r}{\mathrm{d}p})^2,\quad nn\mathord{.}\frac{\mathrm{d}r}{\mathrm{d}q}\mathord{.}\frac{\mathrm{d}\varphi}{\mathrm{d}q}+\frac{\mathrm{d}r}{\mathrm{d}p}\mathord{.}\frac{\mathrm{d}\varphi}{\mathrm{d}p}=0
\end{gathered}
\]
Adiumento harum aequationum, quarum quinta et sexta iam in reliquis continentur, series evolvi poterunt pro \(r,\varphi,\psi,m\), vel pro quibuslibet functionibus harum quantitatum, e quibus eas, quae imprimis attentione sunt dignae, hic sistemus.

Quum pro valoribus infinite parvis ipsarum \(p,q\) fieri debeat \(rr=pp+qq\), series pro \(rr\) incipiet a terminis \(pp+qq\): terminos altiorum ordinum obtinemus per methodum coëfficientium indeterminatorum\footnote{Calculum, qui per nonnulla artificia paullum contrahi potest, hic adscribere superfluum duximus.} adiumento aequationis
\[
(\tfrac{1}{n}\mathord{.}\frac{\mathrm{d}rr}{\mathrm{d}p})^2+(\frac{\mathrm{d}rr}{\mathrm{d}q})^2=4rr
\]
scilicet
\[
\begin{aligned}
\relax[1]\quad rr={}&pp+\tfrac{2}{3}f^{0}ppqq+\tfrac{1}{2}f^{\prime}p^3qq+(\tfrac{2}{5}f^{\prime\prime}-\tfrac{4}{45}f^{0}f^{0})p^4qq\quad\text{etc.}\\
&+qq+\tfrac{1}{2}g^{0}ppq^3+\tfrac{2}{5}g^{\prime}p^3q^3\\
&+(\tfrac{2}{5}h^{0}-\tfrac{7}{45}f^{0}f^{0})ppq^4
\end{aligned}
\]

Dein habemus, ducente formula \(r\sin\psi=\frac{1}{2n}\mathord{.}\frac{\mathrm{d}rr}{\mathrm{d}p}\),
\[
\begin{aligned}
\relax[2]\quad r\sin\psi={}&p-\tfrac{1}{3}f^{0}pqq-\tfrac{1}{4}f^{\prime}ppqq-(\tfrac{1}{5}f^{\prime\prime}+\tfrac{8}{45}f^{0}f^{0})p^3qq\quad\text{etc.}\\
&-\tfrac{1}{2}g^{0}pq^3-\tfrac{2}{5}g^{\prime}ppq^3\\
&-(\tfrac{3}{5}h^{0}-\tfrac{8}{45}f^{0}f^{0})pq^4
\end{aligned}
\]
%
\SourceLeaf{257}%
nec non per formulam \(r\cos\psi=\tfrac{1}{2}\mathord{.}\frac{\mathrm{d}rr}{\mathrm{d}q}\)
\[
\begin{aligned}
\relax[3]\quad r\cos\psi={}&q+\tfrac{2}{3}f^{0}ppq+\tfrac{1}{2}f^{\prime}p^3q+(\tfrac{2}{5}f^{\prime\prime}-\tfrac{4}{45}f^{0}f^{0})p^4q\quad\text{etc.}\\
&+\tfrac{3}{4}g^{0}ppqq+\tfrac{3}{5}g^{\prime}p^3qq\\
&+(\tfrac{4}{5}h^{0}-\tfrac{14}{45}f^{0}f^{0})ppq^3
\end{aligned}
\]
Hinc simul innotescit angulus \(\psi\). Perinde ad computum anguli \(\varphi\) concinnius evolvuntur series pro \(r\cos\varphi\) atque \(r\sin\varphi\), quibus inserviunt aequationes differentiales partiales
\[
\begin{aligned}
\frac{\mathrm{d}\mathord{.}r\cos\varphi}{\mathrm{d}p}&=n\cos\varphi\mathord{.}\sin\psi-r\sin\varphi\mathord{.}\frac{\mathrm{d}\varphi}{\mathrm{d}p}\\
\frac{\mathrm{d}\mathord{.}r\cos\varphi}{\mathrm{d}q}&=\cos\varphi\mathord{.}\cos\psi-r\sin\varphi\mathord{.}\frac{\mathrm{d}\varphi}{\mathrm{d}q}\\
\frac{\mathrm{d}\mathord{.}r\sin\varphi}{\mathrm{d}p}&=n\sin\varphi\mathord{.}\sin\psi+r\cos\varphi\mathord{.}\frac{\mathrm{d}\varphi}{\mathrm{d}p}\\
\frac{\mathrm{d}\mathord{.}r\sin\varphi}{\mathrm{d}q}&=\sin\varphi\mathord{.}\cos\psi+r\cos\varphi\mathord{.}\frac{\mathrm{d}\varphi}{\mathrm{d}q}\\
n\cos\psi\mathord{.}\frac{\mathrm{d}\varphi}{\mathrm{d}q}+\sin\psi\mathord{.}\frac{\mathrm{d}\varphi}{\mathrm{d}p}&=0
\end{aligned}
\]
quarum combinatio suppeditat
\[
\begin{aligned}
\frac{r\sin\psi}{n}\mathord{.}\frac{\mathrm{d}\mathord{.}r\cos\varphi}{\mathrm{d}p}+r\cos\psi\mathord{.}\frac{\mathrm{d}\mathord{.}r\cos\varphi}{\mathrm{d}q}&=r\cos\varphi\\
\frac{r\sin\psi}{n}\mathord{.}\frac{\mathrm{d}\mathord{.}r\sin\varphi}{\mathrm{d}p}+r\cos\psi\mathord{.}\frac{\mathrm{d}\mathord{.}r\sin\varphi}{\mathrm{d}q}&=r\sin\varphi
\end{aligned}
\]
Hinc facile evolvuntur series pro \(r\cos\varphi,r\sin\varphi\), quarum termini primi manifesto esse debent \(p\) et \(q\), puta
\[
\begin{aligned}
\relax[4]\quad r\cos\varphi={}&p+\tfrac{2}{3}f^{0}pqq+\tfrac{5}{12}f^{\prime}ppqq+(\tfrac{3}{10}f^{\prime\prime}-\tfrac{8}{45}f^{0}f^{0})p^3qq\quad\text{etc.}\\
&+\tfrac{1}{2}g^{0}pq^3+\tfrac{7}{20}g^{\prime}ppq^3\\
&+(\tfrac{2}{5}h^{0}-\tfrac{7}{45}f^{0}f^{0})pq^4
\end{aligned}
\]
\[
\begin{aligned}
\relax[5]\quad r\sin\varphi={}&q-\tfrac{1}{3}f^{0}ppq-\tfrac{1}{6}f^{\prime}p^3q-(\tfrac{1}{10}f^{\prime\prime}-\tfrac{7}{90}f^{0}f^{0})p^4q\quad\text{etc.}\\
&-\tfrac{1}{4}g^{0}ppqq-\tfrac{3}{20}g^{\prime}p^3qq\\
&-(\tfrac{1}{5}h^{0}+\tfrac{13}{90}f^{0}f^{0})ppq^3
\end{aligned}
\]
E combinatione aequationum [2], [3], [4], [5] derivari posset series pro \(rr\cos(\psi+\varphi)\), atque hinc, dividendo per seriem [1], series pro \(\cos(\psi+\varphi)\), a qua ad seriem pro ipso angulo \(\psi+\varphi\) descendere liceret. Elegantius tamen eadem obtinetur se%
%
\SourceLeaf{258}%
quenti modo. Differentiando aequationem primam et secundam ex iis, quae initio huius art. allatae sunt, obtinemus
\[
\sin\psi\mathord{.}\frac{\mathrm{d}n}{\mathrm{d}q}+n\cos\psi\mathord{.}\frac{\mathrm{d}\psi}{\mathrm{d}q}+\sin\psi\mathord{.}\frac{\mathrm{d}\psi}{\mathrm{d}p}=0
\]
qua combinata cum hac
\[
n\cos\psi\mathord{.}\frac{\mathrm{d}\varphi}{\mathrm{d}q}+\sin\psi\mathord{.}\frac{\mathrm{d}\varphi}{\mathrm{d}p}=0
\]
prodit
\[
\frac{r\sin\psi}{n}\mathord{.}\frac{\mathrm{d}n}{\mathrm{d}q}+\frac{r\sin\psi}{n}\mathord{.}\frac{\mathrm{d}(\psi+\varphi)}{\mathrm{d}p}+r\cos\psi\mathord{.}\frac{\mathrm{d}(\psi+\varphi)}{\mathrm{d}q}=0
\]
Ex hac aequatione adiumento methodi coëfficientium indeterminatorum facile eliciemus seriem pro \(\psi+\varphi\), si perpendimus, ipsius terminum primum esse debere \(\tfrac{1}{2}\pi\), radio pro unitate accepto, atque denotante \(2\pi\) peripheriam circuli,
\[
\begin{aligned}
\relax[6]\quad\psi+\varphi={}&\tfrac{1}{2}\pi-f^{0}pq-\tfrac{2}{3}f^{\prime}ppq-(\tfrac{1}{2}f^{\prime\prime}-\tfrac{1}{6}f^{0}f^{0})p^3q\quad\text{etc.}\\
&-g^{0}pqq-\tfrac{3}{4}g^{\prime}ppqq\\
&-(h^{0}-\tfrac{1}{3}f^{0}f^{0})pq^3
\end{aligned}
\]

Operae pretium videtur, etiam aream trianguli \(ABD\) in seriem evolvere. Huic evolutioni inservit aequatio conditionalis sequens, quae e considerationibus geometricis satis obviis facile derivatur, et in qua \(S\) aream quaesitam denotat:
\[
\frac{r\sin\psi}{n}\mathord{.}\frac{\mathrm{d}S}{\mathrm{d}p}+r\cos\psi\mathord{.}\frac{\mathrm{d}S}{\mathrm{d}q}=\frac{r\sin\psi}{n}\mathord{.}\int n\,\mathrm{d}q
\]
integratione a \(q=0\) incepta. Hinc scilicet obtinemus per methodum coëfficientium indeterminatorum
\[
\begin{aligned}
\relax[7]\quad S={}&\tfrac{1}{2}pq-\tfrac{1}{12}f^{0}p^3q-\tfrac{1}{20}f^{\prime}p^4q-(\tfrac{1}{30}f^{\prime\prime}-\tfrac{1}{60}f^{0}f^{0})p^5q\quad\text{etc.}\\
&-\tfrac{1}{12}f^{0}pq^3-\tfrac{3}{40}g^{0}p^3qq-\tfrac{1}{20}g^{\prime}p^4qq\\
&-\tfrac{7}{120}f^{\prime}ppq^3-(\tfrac{1}{15}h^{0}+\tfrac{2}{45}f^{\prime\prime}+\tfrac{1}{60}f^{0}f^{0})p^3q^3\\
&-\tfrac{1}{10}g^{0}pq^4-\tfrac{3}{40}g^{\prime}ppq^4\\
&-(\tfrac{1}{10}h^{0}-\tfrac{1}{30}f^{0}f^{0})pq^5
\end{aligned}
\]
\Article{25}
A formulis art. praec., quae referuntur ad triangulum a lineis brevissimis formatum rectangulum, progredimur ad generalia. Sit \(C\) aliud punctum in ea%
%
\SourceLeaf{259}%
dem linea brevissima \(DB\), pro quo, manente \(p\), characteres \(q^{\prime},r^{\prime},\varphi^{\prime},\psi^{\prime},S^{\prime}\) eadem designent, quae \(q,r,\varphi,\psi,S\) pro puncto \(B\). Ita oritur triangulum inter puncta \(A,B,C\), cuius angulos per \(A,B,C\), latera opposita per \(a,b,c\), aream per \(\sigma\) denotamus; mensuram curvaturae in punctis \(A,B,C\) resp. per \(\alpha,\varbeta,\gamma\) exprimemus. Supponendo itaque (quod licet), quantitates \(p,q,q-q^{\prime}\) esse positivas, habemus
\[
\begin{gathered}
A=\varphi-\varphi^{\prime},\quad B=\psi,\quad C=\pi-\psi^{\prime},\\
a=q-q^{\prime},\quad b=r^{\prime},\quad c=r,\quad\sigma=S-S^{\prime}
\end{gathered}
\]

Ante omnia aream \(\sigma\) per seriem exprimemus. Mutando in [7] singulas quantitates ad \(B\) relatas in eas, quae ad \(C\) referuntur, prodit formula pro \(S^{\prime}\), unde, usque ad quantitates sexti ordinis obtinemus
\[
\begin{aligned}
\sigma=\tfrac{1}{2}p(q-q^{\prime})\{&1-\tfrac{1}{6}f^{0}(pp+qq+qq^{\prime}+q^{\prime}q^{\prime})\\
&-\tfrac{1}{60}f^{\prime}p(6pp+7qq+7qq^{\prime}+7q^{\prime}q^{\prime})\\
&-\tfrac{1}{20}g^{0}(q+q^{\prime})(3pp+4qq+4qq^{\prime}+4q^{\prime}q^{\prime})\}
\end{aligned}
\]
Haec formula, adiumento seriei [2] puta
\[
c\sin B=p(1-\tfrac{1}{3}f^{0}qq-\tfrac{1}{4}f^{\prime}pqq-\tfrac{1}{2}g^{0}q^3-\text{etc.})
\]
transit in sequentem
\[
\begin{aligned}
\sigma=\tfrac{1}{2}ac\sin B\{&1-\tfrac{1}{6}f^{0}(pp-qq+qq^{\prime}+q^{\prime}q^{\prime})\\
&-\tfrac{1}{60}f^{\prime}p(6pp-8qq+7qq^{\prime}+7q^{\prime}q^{\prime})\\
&-\tfrac{1}{20}g^{0}(3ppq+3ppq^{\prime}-6q^3+4qqq^{\prime}+4qq^{\prime}q^{\prime}+4q^{\prime3})\}
\end{aligned}
\]

Mensura curvaturae pro quovis superficiei puncto fit (per art. 19, ubi \(m,p,q\) erant quae hic sunt \(n,q,p\))
\[
\begin{aligned}
&=-\frac{1}{n}\mathord{.}\frac{\mathrm{d}\mathrm{d}n}{\mathrm{d}q^2}=-\frac{2f+6gq+12hqq+\text{etc.}}{1+fqq+\text{etc.}}\\
&=-2f-6gq-(12h-2ff)qq-\text{etc.}
\end{aligned}
\]
Hinc fit, quatenus \(p,q\) ad punctum \(B\) referuntur,
\[
\varbeta=-2f^{0}-2f^{\prime}p-6g^{0}q-2f^{\prime\prime}pp-6g^{\prime}pq-(12h^{0}-2f^{0}f^{0})qq-\text{etc.}
\]
nec non
\[
\begin{aligned}
\gamma&=-2f^{0}-2f^{\prime}p-6g^{0}q^{\prime}-2f^{\prime\prime}pp-6g^{\prime}pq^{\prime}-(12h^{0}-2f^{0}f^{0})q^{\prime}q^{\prime}-\text{etc.}\\
\alpha&=-2f^{0}
\end{aligned}
\]
%
\SourceLeaf{260}%
Introducendo has mensuras curvaturae in serie pro \(\sigma\), obtinemus expressionem sequentem, usque ad quantitates sexti ordinis (excl.) exactam:
\[
\begin{aligned}
\sigma=\tfrac{1}{2}ac\sin B\{&1+\tfrac{1}{120}\alpha(4pp-2qq+3qq^{\prime}+3q^{\prime}q^{\prime})\\
&+\tfrac{1}{120}\beta(3pp-6qq+6qq^{\prime}+3q^{\prime}q^{\prime})\\
&+\tfrac{1}{120}\gamma(3pp-2qq+qq^{\prime}+4q^{\prime}q^{\prime})\}
\end{aligned}
\]
Praecisio eadem manebit, si pro \(p,q,q^{\prime}\) substituimus \(c\sin B,c\cos B,c\cos B-a\), quo pacto prodit
\[
\begin{aligned}
\relax[8]\quad\sigma=\tfrac{1}{2}ac\sin B\{&1+\tfrac{1}{120}\alpha(3aa+4cc-9ac\cos B)\\
&+\tfrac{1}{120}\beta(3aa+3cc-12ac\cos B)\\
&+\tfrac{1}{120}\gamma(4aa+3cc-9ac\cos B)\}
\end{aligned}
\]
Quum ex hac aequatione omnia, quae ad lineam \(AD\) normaliter ad \(BC\) ductam referuntur, evanuerint, etiam puncta \(A,B,C\) cum correlatis inter se permutare licebit, quapropter erit eadem praecisione
\[
\begin{aligned}
\relax[9]\quad\sigma=\tfrac{1}{2}bc\sin A\{&1+\tfrac{1}{120}\alpha(3bb+3cc-12bc\cos A)\\
&+\tfrac{1}{120}\beta(3bb+4cc-9bc\cos A)\\
&+\tfrac{1}{120}\gamma(4bb+3cc-9bc\cos A)\}
\end{aligned}
\]
\[
\begin{aligned}
\relax[10]\quad\sigma=\tfrac{1}{2}ab\sin C\{&1+\tfrac{1}{120}\alpha(3aa+4bb-9ab\cos C)\\
&+\tfrac{1}{120}\beta(4aa+3bb-9ab\cos C)\\
&+\tfrac{1}{120}\gamma(3aa+3bb-12ab\cos C)\}
\end{aligned}
\]
\Article{26}
Magnam utilitatem affert consideratio trianguli plani rectilinei, cuius latera aequalia sunt ipsis \(a,b,c\); anguli illius trianguli, quos per \(A^*,B^*,C^*\) designabimus, different ab angulis trianguli in superficie curva, puta ab \(A,B,C\), quantitatibus secundi ordinis, operaeque pretium erit, has differentias accurate evolvere. Calculorum autem prolixiorum quam difficiliorum, primaria momenta apposuisse sufficiet.

Mutando in formulis [1], [4], [5], quantitates, quae referuntur ad \(B\), in eas, quae referuntur ad \(C\), nanciscemur formulas pro \(r^{\prime}r^{\prime},r^{\prime}\cos\varphi^{\prime},r^{\prime}\sin\varphi^{\prime}\). Tunc evolutio expressionis \(rr+r^{\prime}r^{\prime}-(q-q^{\prime})^2-2r\cos\varphi\mathord{.}r^{\prime}\cos\varphi^{\prime}-2r\sin\varphi\mathord{.}r^{\prime}\sin\varphi^{\prime}\), quae fit \(=bb+cc-aa-2bc\cos A=2bc(\cos A^*-\cos A)\), combinata cum evolutione
%
\SourceLeaf{261}%
expressionis \(r\sin\varphi\mathord{.}r^{\prime}\cos\varphi^{\prime}-r\cos\varphi\mathord{.}r^{\prime}\sin\varphi^{\prime}\), quae fit \(=bc\sin A\), suppeditat formulam sequentem
\[
\begin{aligned}
\cos A^*-\cos A=-(q-q^{\prime})p\sin A\{&\tfrac{1}{3}f^{0}+\tfrac{1}{6}f^{\prime}p+\tfrac{1}{4}g^{0}(q+q^{\prime})\\
&+(\tfrac{1}{10}f^{\prime\prime}-\tfrac{1}{45}f^{0}f^{0})pp+\tfrac{3}{20}g^{\prime}p(q+q^{\prime})\\
&+(\tfrac{1}{5}h^{0}-\tfrac{7}{90}f^{0}f^{0})(qq+qq^{\prime}+q^{\prime}q^{\prime})+\text{etc.}\}
\end{aligned}
\]
Hinc fit porro, usque ad quantitates quinti ordinis
\[
\begin{aligned}
A^*-A=-(q-q^{\prime})p\{&\tfrac{1}{3}f^{0}+\tfrac{1}{6}f^{\prime}p+\tfrac{1}{4}g^{0}(q+q^{\prime})+\tfrac{1}{10}f^{\prime\prime}pp\\
&+\tfrac{3}{20}g^{\prime}p(q+q^{\prime})+\tfrac{1}{5}h^{0}(qq+qq^{\prime}+q^{\prime}q^{\prime})\\
&-\tfrac{1}{90}f^{0}f^{0}(7pp+7qq+12qq^{\prime}+7q^{\prime}q^{\prime})\}
\end{aligned}
\]
Combinando hanc formulam cum hac
\[
2\sigma=ap(1-\tfrac{1}{6}f^{0}(pp+qq+qq^{\prime}+q^{\prime}q^{\prime}-\text{etc.}))
\]
atque cum valoribus quantitatum \(\alpha,\varbeta,\gamma\) in art. praec. allatis, obtinemus usque ad quantitates quinti ordinis
\[
\begin{aligned}
\relax[11]\quad A^*=A-\sigma\{&\tfrac{1}{6}\alpha+\tfrac{1}{12}\varbeta+\tfrac{1}{12}\gamma+\tfrac{2}{15}f^{\prime\prime}pp+\tfrac{1}{5}g^{\prime}p(q+q^{\prime})\\
&+\tfrac{1}{5}h^{0}(3qq-2qq^{\prime}+3q^{\prime}q^{\prime})\\
&+\tfrac{1}{90}f^{0}f^{0}(4pp-11qq+14qq^{\prime}-11q^{\prime}q^{\prime})\}
\end{aligned}
\]
Per operationes prorsus similes evolvimus
\[
\begin{aligned}
\relax[12]\quad B^*=B-\sigma\{&\tfrac{1}{12}\alpha+\tfrac{1}{6}\varbeta+\tfrac{1}{12}\gamma+\tfrac{1}{10}f^{\prime\prime}pp+\tfrac{1}{10}g^{\prime}p(2q+q^{\prime})\\
&+\tfrac{1}{5}h^{0}(4qq-4qq^{\prime}+3q^{\prime}q^{\prime})\\
&-\tfrac{1}{90}f^{0}f^{0}(2pp+8qq-8qq^{\prime}+11q^{\prime}q^{\prime})\}
\end{aligned}
\]
\[
\begin{aligned}
\relax[13]\quad C^*=C-\sigma\{&\tfrac{1}{12}\alpha+\tfrac{1}{12}\varbeta+\tfrac{1}{6}\gamma+\tfrac{1}{10}f^{\prime\prime}pp+\tfrac{1}{10}g^{\prime}p(q+2q^{\prime})\\
&+\tfrac{1}{5}h^{0}(3qq-4qq^{\prime}+4q^{\prime}q^{\prime})\\
&-\tfrac{1}{90}f^{0}f^{0}(2pp+11qq-8qq^{\prime}+8q^{\prime}q^{\prime})\}
\end{aligned}
\]
Hinc simul deducimus, quum summa \(A^*+B^*+C^*\) duobus rectis aequalis sit, excessum summae \(A+B+C\) supra duos angulos rectos, puta
\[
\begin{aligned}
\relax[14]\quad A+B+C=\pi+\sigma\{&\tfrac{1}{3}\alpha+\tfrac{1}{3}\varbeta+\tfrac{1}{3}\gamma+\tfrac{1}{3}f^{\prime\prime}pp+\tfrac{1}{2}g^{\prime}p(q+q^{\prime})\\
&+(2h^{0}-\tfrac{1}{3}f^{0}f^{0})(qq-qq^{\prime}+q^{\prime}q^{\prime})\}
\end{aligned}
\]
Haec ultima aequatio etiam formulae [6] superstrui potuisset.
%
\SourceLeaf{262}
\Article{27}
\indent Si superficies curva est sphaera, cuius radius \(=R\), erit
\[
\begin{gathered}
\alpha=\varbeta=\gamma=-2f^{0}=\frac{1}{RR};\quad f^{\prime\prime}=0,\quad g^{\prime}=0,\\
6h^{0}-f^{0}f^{0}=0\quad\text{sive}\quad k^{0}=\frac{1}{24R^4}
\end{gathered}
\]
Hinc formula [14] fit
\[
A+B+C=\pi+\frac{\sigma}{RR}
\]
quae praecisione absoluta gaudet; formulae 11—13 autem suppeditant
\[
\begin{aligned}
A^*&=A-\frac{\sigma}{3RR}-\frac{\sigma}{180R^4}(2pp-qq+4qq^{\prime}-q^{\prime}q^{\prime})\\
B^*&=B-\frac{\sigma}{3RR}+\frac{\sigma}{180R^4}(pp-2qq+2qq^{\prime}+q^{\prime}q^{\prime})\\
C^*&=C-\frac{\sigma}{3RR}+\frac{\sigma}{180R^4}(pp+qq+2qq^{\prime}-2q^{\prime}q^{\prime})
\end{aligned}
\]
sive aeque exacte
\[
\begin{aligned}
A^*&=A-\frac{\sigma}{3RR}-\frac{\sigma}{180R^4}(bb+cc-2aa)\\
B^*&=B-\frac{\sigma}{3RR}-\frac{\sigma}{180R^4}(aa+cc-2bb)\\
C^*&=C-\frac{\sigma}{3RR}-\frac{\sigma}{180R^4}(aa+bb-2cc)
\end{aligned}
\]
Neglectis quantitatibus quarti ordinis, prodit hinc theorema notum a clar. \textsc{Legendre} primo propositum.

\Article{28}
\indent Formulae nostrae generales, reiectis terminis quarti ordinis, persimplices evadunt, scilicet
\[
\begin{aligned}
A^*&=A-\tfrac{1}{12}\sigma(2\alpha+\varbeta+\gamma)\\
B^*&=B-\tfrac{1}{12}\sigma(\alpha+2\varbeta+\gamma)\\
C^*&=C-\tfrac{1}{12}\sigma(\alpha+\varbeta+2\gamma)
\end{aligned}
\]
Angulis itaque \(A,B,C\) in superficie non sphaerica reductiones inaequales applicandae sunt, ut mutatorum sinus lateribus oppositis fiant proportionales. Inaequalitas generaliter loquendo erit tertii ordinis, at si superficies parum a sphaera discrepat, illa ad ordinem altiorem referenda erit: in triangulis vel maximis in superficie telluris, quorum quidem angulos dimetiri licet, differentia semper pro
%
\SourceLeaf{263}%
insensibili haberi potest. Ita e. g. in triangulo maximo inter ea, quae annis praecedentibus dimensi sumus, puta inter puncta Hohenhagen, Brocken, Inselsberg, ubi excessus summae angulorum fuit \(=14^{\prime\prime}85348\), calculus sequentes reductiones angulis applicandas prodidit:
\begin{center}
\begin{tabular}{ll}
Hohenhagen \(.\ .\ .\ .\ .\)&\(-4^{\prime\prime}95113\)\\
Brocken \(.\ .\ .\ .\ .\ .\)&\(-4{,}95104\)\\
Inselsberg\(.\ .\ .\ .\ .\ .\)&\(-4{,}95131\)
\end{tabular}
\end{center}
\Article{29}
\indent Coronidis caussa adhuc comparationem areae trianguli in superficie curva cum area trianguli rectilinei, cuius latera sunt \(a,b,c\), adiiciemus. Aream posteriorem denotabimus per \(\sigma^*\), quae fit \(=\tfrac{1}{2}bc\sin A^*=\tfrac{1}{2}ac\sin B^*=\tfrac{1}{2}ab\sin C^*\)

Habemus, usque ad quantitates ordinis quarti
\[
\sin A^*=\sin A-\tfrac{1}{12}\sigma\cos A\mathord{.}(2\alpha+\beta+\gamma)
\]
sive aeque exacte
\[
\sin A=\sin A^*\mathord{.}(1+\tfrac{1}{24}bc\cos A\mathord{.}(2\alpha+\beta+\gamma))
\]
Substituto hoc valore in formula [9], erit usque ad quantitates sexti ordinis
\[
\begin{aligned}
\sigma=\tfrac{1}{2}bc\sin A^*\mathord{.}\{1&+\tfrac{1}{120}\alpha(3bb+3cc-2bc\cos A)\\
&+\tfrac{1}{120}\beta(3bb+4cc-4bc\cos A)\\
&+\tfrac{1}{120}\gamma(4bb+3cc-4bc\cos A)\}
\end{aligned}
\]
sive aeque exacte
\[
\begin{aligned}
\sigma=\sigma^*\{1&+\tfrac{1}{120}\alpha(aa+2bb+2cc)+\tfrac{1}{120}\beta(2aa+bb+2cc)\\
&+\tfrac{1}{120}\gamma(2aa+2bb+cc)\}
\end{aligned}
\]
Pro superficie sphaerica haec formula sequentem induit formam
\[
\sigma=\sigma^*(1+\tfrac{1}{24}\alpha(aa+bb+cc))
\]
cuius loco etiam sequentem salva eadem praecisione adoptari posse facile confirmatur
\[
\sigma=\sigma^*\BareRoot{\frac{\sin A\mathord{.}\sin B\mathord{.}\sin C}{\sin A^*\mathord{.}\sin B^*\mathord{.}\sin C^*}}
\]
Si eadem formula triangulis in superficie curva non sphaerica applicatur, error generaliter loquendo erit quinti ordinis, sed insensibilis in omnibus triangulis, qualia in superficie telluris dimetiri licet.
\par\medskip\centerline{\rule{.75in}{.3pt}}
%
\clearpage
\SourceLeaf{264}
\thispagestyle{empty}
\pdfbookmark[0]{Untersuchungen über Gegenstände der höhern Geodaesie. Erste Abhandlung}{orig-geodaesie1}\hypertarget{orig-geodaesie1}{}\zlabel{orig-geodaesie1}
\vspace*{.3in}
\begin{center}
{\large UNTERSUCHUNGEN}\par\bigskip
ÜBER\par\bigskip
{\Large GEGENSTÄNDE DER HÖHERN GEODAESIE}\par\vspace{25pt}
ERSTE ABHANDLUNG\par\vspace{35pt}
VON\par\vspace{35pt}
{\large CARL FRIEDRICH GAUSS}\par\vspace{35pt}
{\small DER KÖNIGL. SOCIETÄT ÜBERREICHT MDCCCXLIII OCT. XXIII.}
\end{center}
\vfill
\begin{center}
\rule{.8\linewidth}{.3pt}\par\smallskip
Abhandlungen der Königl. Gesellschaft der Wissenschaften zu Göttingen. Band II.\par
Göttingen 1844.\par\smallskip
\rule{.8\linewidth}{.3pt}
\end{center}
\clearpage
%
\SourceLeaf{266}
\fancyhead[L]{\small UNTERSUCHUNGEN ÜBER GEGENSTÄNDE DER HÖHERN GEODAESIE}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{orig-geodaesie1-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\begin{center}
UNTERSUCHUNGEN\par\bigskip
ÜBER\par\bigskip
{\large GEGENSTÄNDE DER HÖHERN GEODAESIE.}\par\medskip
\rule{.65in}{.3pt}
\end{center}
\noindent\hspace*{\parindent}Bei den, zum Theil von mir selbst, zum Theil unter meiner Leitung, ausgeführten über das ganze Königreich Hannover sich erstreckenden trigonometrischen Vermessungen sind, sowohl in Beziehung auf die Art, wie die Messungen angestellt wurden, als noch mehr in Beziehung auf ihre nachherige mathematische Behandlung und ihre Verarbeitung zu Resultaten, Wege eingeschlagen, die von den sonst gewöhnlichen abweichen. Mein früher gehegter Vorsatz, nach völliger Beendigung der Messungen diese nebst allen von mir angewandten Verfahrungsarten in einem besondern Werke darzulegen, hat, aus Ursachen, deren Auseinandersetzung nicht hieher gehört, bisher nicht zur Ausführung kommen können, und ich wähle daher das Auskunftsmittel, das im theoretischen Theile mir eigenthümliche in einer Reihe von Abhandlungen bekannt zu machen, um so lieber, weil ich auf diese Weise die Freiheit behalte, mit Ausführlichkeit manche Untersuchungen zu entwickeln, welche ein selbstständiges Interesse darbieten und mit den übrigen in enger Verwandtschaft stehen, auch wenn von denselben bei meinen Messungen keine unmittelbare Anwendung gemacht ist. Dies gilt namentlich von dem grössten Theile des Inhalts der gegenwärtigen ersten Abhandlung.
%
\SourceLeaf{267}
\Article{1}
\indent Von der Aufgabe:
\begin{quote}
die Theile einer gegebenen Fläche auf einer andern gegebenen Fläche so abzubilden, dass die Abbildung dem abgebildeten in den kleinsten Theilen ähnlich wird
\end{quote}
\noindent habe ich im Jahre 1822 eine allgemeine Auflösung gegeben, welche Herr Conferenzrath \textsc{Schumacher} im 3 Heft der Astronomischen Abhandlungen hat abdrucken lassen. Bei der Anwendung dieser Aufgabe auf die höhere Geodäsie, für welche sie eine vorzüglich ergiebige Hülfsquelle wird, macht sich das Bedürfniss fühlbar, Abbildungen, welche unter der angegebenen Bedingung stehen, durch eine besondere Benennung auszuzeichnen, und ich werde daher dieselben \textit{conforme} Abbildungen oder Übertragungen nennen, indem ich diesem sonst vagen Beiworte eine mathematisch scharf bestimmte Bedeutung beilege.

In der angeführten Schrift ist die allgemeine Auflösung, welche eine willkürliche Function einschliesst, auch auf mehrere \textit{bestimmte} Flächen angewandt; das letzte dort behandelte Beispiel betrifft die conforme Übertragung der Oberfläche des Umdrehungsellipsoids auf die Kugelfläche, und es ist [Art. 13] zugleich eine solche Bestimmung der arbiträren Function angegeben, die zu einer sehr brauchbaren Anwendung auf die höhere Geodäsie benutzt werden kann. Diese Benutzung war a. a. O. nur kurz angedeutet, und eine ausführlichere Entwickelung vorbehalten. Ich werde jedoch anstatt \textit{dieser} speciellen Auflösung eine etwas abgeänderte und für die geodätischen Anwendungen noch viel mehr geeignete Methode zur conformen Übertragung der ellipsoidischen Fläche auf die Kugelfläche in der gegenwärtigen Abhandlung entwickeln, und damit zugleich alles zu einer solchen Benutzung erforderliche verbinden.

\Article{2}
\indent Die allgemeine Auflösung der Aufgabe, angewandt auf die ellipsoidische und sphärische Fläche, gibt folgende alle conformen Übertragungen der einen auf die andere umfassende Formel (1):
\[
T+i\log\operatorname{cotg}\tfrac{1}{2}U=f(t+i\log\{\operatorname{cotg}\tfrac{1}{2}w\mathord{.}(\tfrac{1-e\cos w}{1+e\cos w})^{\frac{1}{2}e}\})
\]

Es bezeichnen hier
%
\SourceLeaf{268}
\begin{list}{}{\setlength{\leftmargin}{1.5em}\setlength{\itemindent}{-1.5em}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}}
\item \(e\) die Excentricität der Ellipse, durch deren Umdrehung um ihre kleine Achse die ellipsoidische Fläche erzeugt wird;
\item \(t\) und \(90^{0}-w\) die Länge und Breite eines unbestimmten Punkts auf dieser Fläche, mithin \(w\) den Winkel einer in diesem Punkte gegen die Fläche gezogenen Normale mit der kleinen Achse;
\item \(T\) und \(90^{0}-U\) die Länge und Breite des entsprechenden Punkts auf der Kugelfläche;
\item \(i\) die imaginäre Einheit \(\BareRoot{-1}\);
\item \(f\) die Charakteristik für eine willkürlich zu wählende Function.
\end{list}
\noindent Die Logarithmen sind immer die hyperbolischen.\par
\noindent Durch \(m\) wird das Vergrösserungsverhältniss bezeichnet werden, so verstanden, dass jedes Linearelement auf der ellipsoidischen Fläche sich zu dem entsprechenden Linearelement auf der Kugelfläche verhält wie 1 zu \(m\): dieses Verhältniss ist an jeder Stelle der einen und der andern Fläche ein bestimmtes, für verschiedene Stellen veränderlich.

Die einfachste Auflösung erhält man, indem man die willkürliche Function schlechthin ihrem Argumente gleich, oder
\[
f\upsilon=\upsilon
\]
setzt, und diese Übergangsart ist in der That auch die geeignetste, wenn die \textit{ganze} Oberfläche des Ellipsoids auf die Kugelfläche übertragen werden soll. Für die Anwendung auf geodätische Rechnungen, wo immer nur ein vergleichungsweise sehr kleiner Theil der Erdfläche in Betracht kommt, ist es aber, wie schon a. a. O. bemerkt ist, viel vortheilhafter, der Function noch einen constanten und zwar imaginären Theil beizufügen, oder
\[
f\upsilon=\upsilon-i\log k
\]
zu setzen. Es lassen sich dann der Halbmesser der Kugel und die Constante \(k\) so bestimmen, dass die das Vergrösserungsverhältniss ausdrückende Grösse \(m\), von deren geringer Ungleichheit innerhalb der Grenzen der dargestellten Fläche die Bequemlichkeit der Anwendung auf geodätische Rechnungen vornehmlich abhängt, für den mittlern Parallelkreis \(=1\), und bis zu einigen Graden Entfernung nach Norden und Süden kaum merklich von 1 verschieden wird; die Abweichung von dem Werthe 1 ist nemlich von der zweiten Ordnung in Beziehung
%
\SourceLeaf{269}%
auf den Abstand vom mittlern Parallelkreise, und enthält ausserdem noch die Abplattung oder das Quadrat von \(e\) als Factor.

Allein dieser Vortheil lässt sich noch sehr vergrössern, wenn man anstatt jener Bestimmung der willkürlichen Function eine etwas abgeänderte, für die Rechnung fast eben so bequeme wählt, indem man nemlich unter Zuziehung einer zweiten Constante \(\alpha\),
\[
f\upsilon=\alpha\upsilon-i\log k
\]
setzt. Man hat dann in seiner Gewalt, durch zweckmässige Bestimmung der beiden Constanten zu bewirken, dass die Abweichung des Vergrösserungsverhältnisses \(m\) von dem Werthe 1, in Beziehung auf den Abstand vom mittlern Parallelkreise eine Grösse der dritten Ordnung wird, ungerechnet den auch hier bleibenden Factor \(ee\).

\Article{3}
\indent Die Formel 1 gibt, bei dieser Bestimmung der Function \(f\).
\[
T=\alpha t \quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(2)
\]
\[
\operatorname{tang}\tfrac{1}{2}U=k\operatorname{tang}\tfrac{1}{2}w^\alpha(\tfrac{1+e\cos w}{1-e\cos w})^{\frac{1}{2}\alpha e} \quad .\ .\ .\ .\ .\ .\ .\ .\ .\quad(3)
\]
und für \(m\) findet man leicht, aus den in der mehrerwähnten Schrift entwickelten Grundsätzen, den Ausdruck
\[
m=\frac{\alpha A\sin U\BareRoot{(1-ee\cos w^2)}}{a\sin w} \quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(4)
\]
wenn durch \(a\) die halbe grosse Achse des Ellipsoids und durch \(A\) der Halbmesser der Kugel bezeichnet wird.

Die Differentiation der logarithmisch ausgedrückten Gleichung 3 ergibt
\[
\frac{\mathrm{d}U}{\sin U}=\frac{\alpha\mathrm{d}w}{\sin w}-\frac{\alpha ee\sin w\mathrm{d}w}{1-ee\cos w^2}
\]
oder
\[
\frac{\mathrm{d}U}{\mathrm{d}w}=\frac{\alpha(1-ee)\sin U}{(1-ee\cos w^2)\sin w} \quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(5)
\]
Ebenso ergibt die Differentiation der Gleichung 4
\[
\begin{aligned}
\mathrm{d}\log m&=\operatorname{cotg}U\mathrm{d}U-\operatorname{cotg}w\mathrm{d}w+\frac{ee\cos w\mathord{.}\sin w\mathrm{d}w}{1-ee\cos w^2}\\
&=\operatorname{cotg}U\mathrm{d}U-\frac{(1-ee)\cos w\mathrm{d}w}{(1-ee\cos w^2)\sin w}
\end{aligned}
\]
%
\SourceLeaf{270}%
folglich, wenn man mit Hülfe von 5 entweder \(\mathrm{d}U\) oder \(\mathrm{d}w\) eliminirt,
\[
\frac{\mathrm{d}\log m}{\mathrm{d}w}=\frac{(1-ee)(\alpha\cos U-\cos w)}{(1-ee\cos w^2)\sin w} \quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(6)
\]
\[
\frac{\mathrm{d}\log m}{\mathrm{d}U}=\operatorname{cotg}U-\frac{\cos w}{\alpha\sin U}=\frac{\alpha\cos U-\cos w}{\alpha\sin U} \quad .\ .\ .\ .\ .\ .\ .\quad(7)
\]

Durch eine nochmalige Differentiation der Gleichung 7 erhält man
\[
\begin{aligned}
\frac{\mathrm{dd}\log m}{\mathrm{d}U^2}&=-\frac{1}{\sin U^2}+\frac{\cos U\cos w}{\alpha\sin U^2}+\frac{\sin w}{\alpha\sin U}\mathord{.}\frac{\mathrm{d}w}{\mathrm{d}U}\\
&=-\frac{1}{\sin U^2}+\frac{\cos U\cos w}{\alpha\sin U^2}+\frac{(1-ee\cos w^2)\sin w^2}{\alpha\alpha(1-ee)\sin U^2} \quad .\ .\ .\ .\ .\ .\quad(8)
\end{aligned}
\]

Soll nun für eine bestimmte Breite (Normalbreite) der Werth von \(m\) der Einheit gleich werden, für andere Breiten hingegen nur um Grössen der dritten Ordnung von 1 abweichen, die Breitenunterschiede als Grössen erster Ordnung betrachtet, so muss, wenn die Normalbreite auf dem Ellipsoid mit \(P\), die entsprechende auf der Kugel mit \(Q\) bezeichnet wird, für \(w=90^{0}-P\), \(U=90^{0}-Q\) in Gemässheit der Gleichungen 4. 7, 8 sein:
\[
A=\frac{a\cos P}{\alpha\cos Q\BareRoot{(1-ee\sin P^2)}} \quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(9)
\]
\[
\alpha\sin Q=\sin P \quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(10)
\]
\[
0=1-\frac{\sin P\sin Q}{\alpha}-\frac{(1-ee\sin P^2)\cos P^2}{\alpha\alpha(1-ee)}
\]
oder, wenn man in letzterer Gleichung für \(\sin Q\) seinen Werth aus 10 substituirt,
\[
\alpha\alpha=1+\frac{ee\cos P^4}{1-ee} \quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(11)
\]

Durch diese Gleichung ist demnach \(\alpha\) gegeben, sobald für \(P\) ein bestimmter Werth gewählt ist; \(Q\) kann sodann durch Gleichung 10, und \(A\) durch Gleichung 9 bestimmt werden; endlich ergibt sich \(k\) durch die Substitution von \(w=90^{0}-P\), \(U=90^{0}-Q\) in der allgemeinen Gleichung 3, nemlich
\[
k=\frac{\operatorname{tang}(45^{0}+\frac{1}{2}P)^\alpha}{\operatorname{tang}(45^{0}+\frac{1}{2}Q)}\mathord{.}(\tfrac{1-e\sin P}{1+e\sin P})^{\frac{1}{2}\alpha e} \quad .\ .\ .\ .\ .\ .\ .\ .\quad(12)
\]

\Article{4}
\indent Die Berechnung der Constanten \(A,\alpha,k\) und der Normalbreite auf der Kugel \(Q\) aus \(P\) und \(e\) wird man, da alle diese Grössen wie Grundlagen für die
%
\SourceLeaf{271}%
Anwendung auf eine gewisse Zone zu betrachten sind, gern mit besonderer Sorgfalt und Schärfe auszuführen wünschen, und es verdienen daher einige dazu dienliche Umformungen hier einen Platz: eine Umformung wird ohnehin \textit{nothwendig}, wenn man von einer bestimmten Normalbreite nicht auf dem Ellipsoid sondern auf der Kugel, also von einem gegebenen Werthe von \(Q\) ausgehen, und daraus die übrigen Grössen berechnen will.

Führt man drei Hülfswinkel \(\varphi,\zeta,\eta\) ein, so dass
\[
\sin\varphi=e \quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(13)
\]
\[
\operatorname{tang}\zeta=\operatorname{tang}\varphi\cos P^2 \quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(14)
\]
\[
\operatorname{tang}\eta=\sin\zeta\operatorname{tang}P \quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(15)
\]
so wird
\[
\alpha=\frac{1}{\cos\zeta} \quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(16)
\]
\[
\sin Q=\cos\zeta\sin P \quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(17)
\]
\[
\cos\eta\cos Q=\cos P \quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(18)
\]
\[
\sin\eta=\operatorname{tang}\zeta\operatorname{tang}Q \quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(19)
\]
\[
\operatorname{tang}\tfrac{1}{2}(P-Q)=\operatorname{tang}\tfrac{1}{2}\zeta\mathord{.}\operatorname{tang}\tfrac{1}{2}\eta \quad .\ .\ .\ .\ .\ .\ .\ .\ .\quad(20)
\]
\[
\sin(2\zeta-\varphi)=e\cos2Q \quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(21)
\]

Die Gleichung 18 folgt leicht aus der Verbindung von 15 und 17; sodann 19 aus der Verbindung von 15, 17, 18; ferner 20 aus 17, 18, 19, endlich 21 aus 14 und 17.

Am schärfsten wird man rechnen, wenn man, in dem Falle wo \(P\) gegeben ist, sich der Formeln 14, 15, 20 bedient, um der Reihe nach \(\zeta,\eta,Q\) zu bestimmen; für den Fall hingegen, wo \(Q\) gegeben ist, vermittelst der Gleichungen 21, 19, 20 die Werthe von \(\zeta,\eta,P\) ableitet: zur Controlle mag man dann noch eine oder einige der übrigen Gleichungen benutzen. Führt man noch einen vierten Hülfswinkel \(\theta\) ein, nach der Formel
\[
\sin\theta=e\sin P \quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(22)
\]
so wird
\[
\cos\varphi=\cos\zeta\cos\eta\cos\theta \quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(23)
\]
und die Formeln 9 und 12 erhalten folgende Gestalt:
\[
A=\frac{a\cos P}{\alpha\cos\theta\cos Q}=\frac{a\cos\eta}{\alpha\cos\theta}=\frac{a\cos\varphi}{\cos\theta^2}=\frac{a\cos\varphi}{1-ee\sin P^2}
\]
\[
k=\frac{\operatorname{tang}(45^{0}+\frac{1}{2}P)^\alpha}{\operatorname{tang}(45^{0}+\frac{1}{2}Q)\operatorname{tang}(45^{0}+\frac{1}{2}\theta)^{\alpha e}}
\]
%
\SourceLeaf{272}
\Article{5}
\indent Ich begleite die Vorschriften dieser ganzen Abhandlung mit einer auf das schärfste durchgeführten numerischen Anwendung, welche andern, die zur Verarbeitung ihrer Messungen die hier vorgetragene Methode benutzen wollen, entweder als Rechnungsmuster zur Construction der erforderlichen Hülfstafeln, oder auch schon unmittelbar als Hülfsapparat für einen grossen Theil der gemässigten Zone dienen kann. In den meisten Fällen wird man übrigens sich mit einer \textit{viel} geringern Schärfe begnügen können.

Als Normalbreite wähle ich \(52^{0}\ 40^{\prime}\), welche ungefähr dem mittlern Parallelkreise des Königreichs Hannover entspricht; da es jedoch in einigen Beziehungen vortheilhafter ist, wenn für die Normalbreite auf der Kugel, als wenn für die auf dem Ellipsoid eine runde Zahl gewählt wird, so setze ich
\[
Q=52^{0}\ 40^{\prime}\ 0^{\prime\prime}
\]
\indent Die Rechnung führe ich nach den neuesten von \textsc{Bessel} aus den Gradmessungen abgeleiteten Erddimensionen (Astronomische Nachrichten 19. Band S. 116), wonach, die Toise zur Einheit angenommen,
\[
\begin{aligned}
\log a&=6{,}5148235337\\
\log\cos\varphi&=9{,}9985458202
\end{aligned}
\]
Es folgt hieraus, mit Hülfe der zehnziffrigen Logarithmen,
\[
\begin{aligned}
\varphi&=4^{0}\ 41^{\prime}\ 9^{\prime\prime}98262\\
\log e&=8{,}9122052079\\
\zeta&=1^{0}\ 43^{\prime}\ 26^{\prime\prime}80402\\
\eta&=2\quad15\quad42\ 34083\\
P&=52\quad42\quad2{,}53251\\
\log\alpha&=0{,}0001966553\\
\theta&=3^{0}\ 43^{\prime}\ 34^{\prime\prime}24669\\
\log\frac{1}{k}&=0{,}0016708804\\
\log A&=6{,}5152074703
\end{aligned}
\]
Nimmt man das französische gesetzliche Meter als Einheit an, so wird
\[
\log A=6{,}8050274003
\]
%
\SourceLeaf{273}%
\noindent Wählte man hingegen den zehnmillionsten Theil des Erdquadranten selbst, nach obigen Dimensionen, zur Einheit, so würde sein
\[
\log A=6{,}8049902365
\]
\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. 6}{orig-geodaesie1-art-6}\centerline{\textbf{6}}\nobreak\smallskip
\indent Die Berechnung der Breite auf der Kugel aus der Breite auf dem Ellipsoid kann füglich nach der Formel 3 geführt werden, wenn sie nur für wenige Fälle gefordert wird; für ausgedehntere Anwendungen hingegen wird der Gebrauch einer Reihe vortheilhaft sein. zu deren Entwickelung hier die nöthigen Formeln gegeben werden sollen.

Ich bezeichne eine unbestimmte Breite auf dem Ellipsoid, oder einen unbestimmten Werth von \(90^{0}-w\), durch \(P+p\), und die entsprechende Breite auf der Kugel, oder den Werth von \(90^{0}-U\) durch \(Q+q\). Nach dem \textsc{Taylor}schen Lehrsatze wird
\[
q=\frac{\mathrm{d}U}{\mathrm{d}w}\mathord{.}p-\frac{1}{2}\mathord{.}\frac{\mathrm{dd}U}{\mathrm{d}w^2}\mathord{.}pp+\frac{1}{6}\mathord{.}\frac{\mathrm{d}^3U}{\mathrm{d}w^3}\mathord{.}p^3-\frac{1}{24}\mathord{.}\frac{\mathrm{d}^4U}{\mathrm{d}w^4}\mathord{.}p^4+\text{u.\,s.\,w.}
\]
wo für die Differentialquotienten diejenigen bestimmten Werthe zu substituiren sind, welche zu \(p=0\), oder zu \(w=90^{0}-P\), \(U=90^{0}-Q\) gehören. Die successive Entwickelung der unbestimmten Differentialquotienten ergibt
\[
\frac{\mathrm{d}U}{\mathrm{d}w}=\frac{\alpha(1-ee)\sin U}{(1-ee\cos w^2)\sin w}
\]
\[
\begin{aligned}
\frac{\mathrm{dd}U}{\mathrm{d}w^2}={}&\frac{\alpha(1-ee)\sin U}{(1-ee\cos w^2)^2\sin w^2}\\
&\quad\{\alpha(1-ee)\cos U-\cos w+ee(\cos w^3-2\cos w\sin w^2)\}
\end{aligned}
\]
\[
\begin{aligned}
\frac{\mathrm{d}^3U}{\mathrm{d}w^3}={}&\frac{\alpha(1-ee)\sin U}{(1-ee\cos w^2)^3\sin w^3}\{\alpha\alpha(1-ee)^2(\cos U^2-\sin U^2)\\
&-3\alpha(1-ee)\cos U(\cos w-ee(\cos w^3-2\cos w\sin w^2))\\
&+2\cos w^2+\sin w^2-ee(4\cos w^4-2\sin w^4)\\
&+e^4(2\cos w^6-\cos w^4\sin w^2+6\cos w^2\sin w^4)\}
\end{aligned}
\]
Die beiden folgenden, welche ich gleichfalls entwickelt habe, setze ich um den Raum zu schonen in ihrer unbestimmten Form nicht hieher.

Die Substitution von \(w=90^{0}-P\), \(U=90^{0}-Q\) ergibt dann, wenn zugleich
\par\noindent anstatt \(\alpha\sin Q\) der Werth \(\sin P\) (nach Gleichung 10), und
\par\noindent anstatt \(\alpha\cos Q\) der Werth \(\frac{\cos P}{\cos\zeta\cos\eta}=\frac{\cos\theta\cos P}{\cos\varphi}\) (nach Gleichungen 18, 16, 23)
\par\noindent substituirt, und zur Abkürzung \(\cos P=c\), \(\sin P=s\) geschrieben wird,
%
\SourceLeaf{274}
\[
\begin{aligned}
\frac{\mathrm{d}U}{\mathrm{d}w}&=\frac{\cos\varphi}{\cos\theta}\\
\frac{\mathrm{dd}U}{\mathrm{d}w^2}&=-\frac{3ee\cos\varphi}{\cos\theta^3}\mathord{.}cs\\
\frac{\mathrm{d}^3U}{\mathrm{d}w^3}&=\frac{ee\cos\varphi}{\cos\theta^5}(3cc-3ss+ee(12ccss+3s^4))
\end{aligned}
\]
\[
\frac{\mathrm{d}^4U}{\mathrm{d}w^4}=\frac{ee\cos\varphi}{\cos\theta^7}\mathord{.}cs(16-ee(49cc-13ss)-e^4(56ccss+29s^4))
\]
\[
\begin{aligned}
\frac{\mathrm{d}^5U}{\mathrm{d}w^5}={}&\frac{ee\cos\varphi}{\cos\theta^9}(-16cc+12ss+ee(49c^4-378ccss+9s^4)\\
&+e^4(628c^4ss+174ccs^4-54s^6)+e^6(268c^4s^4+220ccs^6+33s^8))
\end{aligned}
\]
\indent Bei dieser Entwickelung von \(q\) in eine Reihe nach \(p\) ist stillschweigend vorausgesetzt, dass beide Grössen in Theilen des dem Halbmesser gleichen Bogens ausgedrückt sind: soll dagegen \(q\) Secunden und \(p\) Grade bedeuten, so muss dem ersten Gliede der Reihe der Factor \(3600\), dem zweiten der Factor \(\tfrac{3600\pi}{180}=20\pi\), dem dritten der Factor \(3600(\tfrac{\pi}{180})^2=\tfrac{1}{9}\pi\pi\) u.\,s.\,f. beigefügt werden. Unter dieser Voraussetzung gibt die Anwendung der Formeln auf unser Beispiel folgende Zahlenwerthe, welche ich in eine solche Form setze, dass weitgestreckte Decimalbrüche vermieden werden:
\[
\begin{aligned}
q={}&359556^{\prime\prime}69447\mathord{.}\frac{p}{100}\\
&+3041{,}386524\mathord{.}(\frac{p}{100})^2\\
&-946{,}260563\mathord{.}(\frac{p}{100})^3\\
&-4135{,}396057\mathord{.}(\frac{p}{100})^4\\
&+227{,}04342\mathord{.}(\frac{p}{100})^5
\end{aligned}
\]
welche Reihe, da \(p\) in der Anwendung nur wenige Einheiten betragen soll, immer sehr schnell convergirt. Um für die Richtigkeit dieser Zahlen eine Bestätigung zu erhalten, habe ich die Rechnung für \(p=-6\) und für \(p=+6\), d.\,i. für
\[
\begin{aligned}
P+p&=46^{0}\ 42^{\prime}\ 2^{\prime\prime}53251\quad\text{und für}\\
P+p&=58\quad42\quad2{,}53251
\end{aligned}
\]
sowohl nach der Reihe, als nach der endlichen Formel 3 ausgeführt. Die Reihe gibt
%
\SourceLeaf{275}
\[
\begin{aligned}
Q+q&=46^{0}\ 40^{\prime}\ 37^{\prime\prime}69794\\
Q+q&=58\quad39\quad44{,}09285
\end{aligned}
\]
die endliche Formel hingegen
\[
\begin{aligned}
Q+q&=46^{0}\ 40^{\prime}\ 37^{\prime\prime}69794\\
Q+q&=58\quad39\quad44{,}09283
\end{aligned}
\]
also so genau übereinstimmend, wie zehnziffrige Logarithmen nur verstatten.
\Article{7}
\indent Auf ähnliche Weise lässt sich der Logarithm von \(m\) in eine Reihe entwickeln, deren erste Glieder folgende sind:
\[
\begin{aligned}
\log m={}&-\frac{\sin2\varphi^2}{6\cos\theta^4}\mathord{.}csp^3-\frac{\sin2\varphi^2}{24\cos\theta^6}(cc+11eess)p^4\\
&+\frac{\sin2\varphi^2}{120\cos\theta^8}\mathord{.}\frac{s}{c}(2cc-3ss-ee(40c^4-20ccss-6s^4)\\
&\qquad-e^4ss(104c^4+22ccss+3s^4))p^5
\end{aligned}
\]
Auch das folgende Glied habe ich (auf einem andern Wege) entwickelt, jedoch nur nach dem Hauptbestandtheile des Coëfficienten, welcher von der Ordnung \(ee\) ist, und dafür gefunden:
\[
+\frac{\sin2\varphi^2}{720\cos\theta^{10}}\mathord{.}\frac{1}{cc}(2c^4-18ccss-15s^4)p^6
\]
\indent Der durch diese Reihe ausgedrückte Logarithm ist der hyperbolische, und \(p\) wird, wie oben, in Theilen des Halbmessers ausgedrückt verstanden: verlangt man den briggischen Logarithmen, indem man \(p\) Grade bedeuten lässt, so muss noch der Modulus als Factor hinzukommen und \(\tfrac{\pi p}{180}\) für \(p\) geschrieben werden. In dieser Gestalt wird für unser Beispiel
\[
\begin{aligned}
\log m={}&-0{,}0049612433(\frac{p}{100})^3\\
&-0{,}0017329876(\frac{p}{100})^4\\
&-0{,}002393772(\frac{p}{100})^5\\
&-0{,}0124746(\frac{p}{100})^6
\end{aligned}
\]
%
\SourceLeaf{276}%
\noindent Die Anwendung dieser Reihe auf die oben betrachteten einzelnen Fälle gibt
\[
\begin{aligned}
\text{für}\quad p&=-6,\quad\log m=+0{,}000001050448\\
\text{für}\quad p&=+6,\quad\log m=-0{,}000001096531
\end{aligned}
\]
Die endliche Formel 4, welche man auch so schreiben kann
\[
\begin{aligned}
m&=\frac{\alpha A\cos(Q+q)\BareRoot{(1-ee\sin(P+p)^2)}}{a\cos(P+p)}\\
&=\frac{\cos\eta\cos(Q+q)\BareRoot{(1-ee\sin(P+p)^2)}}{\cos\theta\cos(P+p)}
\end{aligned}
\]
gibt, mit zehnziffrigen Logarithmen berechnet, bis auf die zehnte Ziffer genau dasselbe.
\Article{8}
\indent Für die umgekehrte Aufgabe, wo \(q\) gegeben und \(p\) gesucht wird, ist die Entwickelung in eine Reihe noch wesentlicher, da die endliche Formel 3 in diesem Falle nur auf indirectem Wege zum Ziele führen könnte. Der \textsc{Taylor}sche Lehrsatz gibt
\[
p=\frac{\mathrm{d}w}{\mathrm{d}U}\mathord{.}q-\frac{\mathrm{dd}w}{2\mathrm{d}U^2}\mathord{.}qq+\frac{\mathrm{d}^3w}{6\mathrm{d}U^3}\mathord{.}q^3-\text{u.\,s.\,f.}
\]
wo für die Differentialquotienten diejenigen bestimmten Werthe zu setzen sind, welche zu \(q=0\) oder \(U=90^{0}-Q\), \(w=90^{0}-P\) gehören. Für die unbestimmten Werthe der drei ersten Differentialquotienten ergeben sich folgende Ausdrücke
\[
\frac{\mathrm{d}w}{\mathrm{d}U}=\frac{(1-ee\cos w^2)\sin w}{\alpha(1-ee)\sin U}
\]
\[
\begin{aligned}
\frac{\mathrm{dd}w}{\mathrm{d}U^2}={}&\frac{(1-ee\cos w^2)\sin w}{\alpha\alpha(1-ee)^2\sin U^2}\\
&\quad(\alpha(1-ee)\cos U-\cos w+ee\cos w(\cos w^2-2\sin w^2))
\end{aligned}
\]
\[
\begin{aligned}
\frac{\mathrm{d}^3w}{\mathrm{d}U^3}={}&\frac{(1-ee\cos w^2)\sin w}{\alpha^3(1-ee)^3\sin U^3}\{\alpha\alpha(1-ee)^2(\cos U^2+2\sin U^2)\\
&-3\alpha(1-ee)\cos U\cos w(1-ee(\cos w^2-2\sin w^2))\\
&+\cos w^2-\sin w^2-ee(2\cos w^4-12\cos w^2\sin w^2+2\sin w^4)\\
&+e^4(\cos w^6-11\cos w^4\sin w^2+6\cos w^2\sin w^4)\}
\end{aligned}
\]
\indent Die beiden folgenden gleichfalls vollständig entwickelten Coëfficienten setze ich um den Raum zu schonen, nicht hieher, da sie doch nur Zwischengrössen sind, um zu den Endresultaten zu gelangen. Diese finden sich nach der Sub%
%
\SourceLeaf{277}%
stitution von \(90^{0}-P\), \(90^{0}-Q\) anstatt \(w,U\), und nach Anwendung der im 6. Art. angegebenen Umformung von \(\alpha\cos U\) und \(\alpha\sin U\), indem zugleich zur Abkürzung \(c,s\) anstatt \(\cos P,\sin P\) geschrieben wird, wie folgt:
\[
\begin{aligned}
p={}&\frac{\cos\theta}{\cos\varphi}\mathord{.}q\\
&-\frac{3ee}{2\cos\varphi^2}\mathord{.}csqq\\
&+\frac{ee}{2\cos\varphi^3\cos\theta}\{-cc+ss+ee(5ccss-s^4)\}q^3\\
&+\frac{ee}{24\cos\varphi^4\cos\theta^2}cs\{16+ee(41cc-77ss)-e^4(101ccss-61s^4)\}q^4
\end{aligned}
\]
\[
\begin{aligned}
&+\frac{ee}{120\cos\varphi^5\cos\theta^3}\{16cc-12ss+ee(41c^4-522ccss+81s^4)\\
&\quad-e^4(538c^4ss-1536ccs^4+126s^6)+e^6(857c^4s^4-1030ccs^6+57s^8)\}q^5\\
&+\text{u.\,s.\,f.}
\end{aligned}
\]
\indent Die numerischen Werthe für unser Beispiel finden sich daraus in ähnlicher Form wie oben, d.\,i. wenn \(p\) in Secunden, \(q\) in Graden ausgedrückt wird,
\[
\begin{aligned}
p={}&360443^{\prime\prime}852122(\frac{q}{100})\\
&-3052{,}649780(\frac{q}{100})^2\\
&+1002{,}642506(\frac{q}{100})^3\\
&+4119{,}589282(\frac{q}{100})^4\\
&-431{,}181623(\frac{q}{100})^5\quad\text{u.\,s.\,f.}
\end{aligned}
\]
\Article{9}
\indent Auf ähnliche Weise ist der hyperbolische Logarithm von \(m\) in folgende nach Potenzen von \(q\) fortschreitende Reihe entwickelt, wobei der Coëfficient von \(q^6\) nur nach seinem Haupttheile auf anderm Wege abgeleitet ist:
\[
\begin{aligned}
\log m={}&-\frac{2ee}{3\cos\varphi\cos\theta}\mathord{.}csq^3\\
&-\frac{ee}{6\cos\varphi^2\cos\theta^2}\mathord{.}cc(1-7eess)q^4\\
&+\frac{ee}{30\cos\varphi^3\cos\theta^3}\mathord{.}\frac{s}{c}\{2cc-3ss+ee(20c^4-10ccss+6s^4)\\
&\qquad-e^4(59c^4ss-8ccs^4+3s^6)\}q^5\\
&+\frac{ee}{180\cos\varphi^4\cos\theta^4}\mathord{.}\frac{1}{cc}(2c^4-18ccss-15s^4)q^6
\end{aligned}
\]
%
\SourceLeaf{278}
\par\indent Die Zahlenwerthe in unserm Beispiele (für den briggischen Logarithmen, und \(q\) in Graden ausgedrückt) sind
\[
\begin{aligned}
\log m={}&-0{,}0049796163\ 94(\frac{q}{100})^3\\
&-0{,}0016150307\ 6(\frac{q}{100})^4\\
&-0{,}0023973954(\frac{q}{100})^5\\
&-0{,}0125671(\frac{q}{100})^6
\end{aligned}
\]
\Article{10}
\indent Bei einer weitumfassenden Vermessung, wo die Übertragung vom Sphäroid auf die Kugel oder umgekehrt für sehr viele Punkte vorkommt, wird man, anstatt jedesmal auf die Formeln zurückzukommen, lieber ein für allemal eine ausgedehnte Tafel berechnen. Der Gebrauch einer solchen Tafel wird aber bequemer sein, wenn man ihr die Breite auf der Kugel \(Q+q\) zum Argument gibt, als wenn man die Breite auf dem Sphäroid dazu wählen wollte, indem der Übergang von ersterer auf die andere viel häufiger erfordert wird, als der umgekehrte. Für jeden Rechnungserfahrnen wird übrigens die Bemerkung überflüssig sein, dass man behuf Construction einer solchen Tafel nur eine mässige Anzahl von Gliedern direct berechnet, aus denen die übrigen mit eben so grosser Schärfe und sehr geringer Mühe durch ein angemessenes Interpolationsverfahren bestimmt werden. Es werden also dafür die im 8. und 9. Artikel mitgetheilten Reihen zur Anwendung kommen, und gerade deswegen ist es vortheilhaft, dass nicht \(P\), sondern \(Q\) eine runde Zahl sei.

Ich füge am Schluss dieser Abhandlung eine solche Tafel bei, welcher der Normalwerth \(Q=52^{0} 40^{\prime}\) (wie dem bisher betrachteten Beispiele) zum Grunde liegt, und die durch zwölf Grade, von \(46^{0} 40^{\prime}\) bis \(58^{0} 40^{\prime}\), für alle Werthe des Arguments \(Q+q\) von Minute zu Minute fortschreitet. Sie gibt den zugehörigen Werth von \(P+p\) auf fünf Decimalen der Secunde genau; ferner den briggischen Logarithmen von \(m\) auf zehn Stellen, nemlich in Einheiten der zehnten Decimale; endlich auch noch, in Secunden ausgedrückt, den Werth von \(-\tfrac{\mathrm{d}m}{2m\mathrm{d}q}\); der Gebrauch dieser letzten Columne wird weiter unten erklärt werden. Ich habe die Tafel deshalb mit so vielen Decimalen gegeben, damit sie auch für die allerschärfste Berechnung einer trigonometrischen Vermessung, nemlich für eine
%
\SourceLeaf{279}%
Durchführung derselben mit zehnziffrigen Logarithmen, vollkommen zureiche. Jeder, der diese Tafel zur Berechnung von Messungen innerhalb dieser Zone benutzen will, wird, wenn eine geringere Schärfe ihm genügt (und diess ist allerdings der gewöhnlichste Fall) nach Gefallen einige der letzten Decimalen weglassen. In welcher Form man übrigens auch die \textit{Resultate} einer Messung darstellen mag, so sollte diess, consequenter Weise, immer in einer Schärfe geschehen, die der Schärfe der Messungen selbst entsprechend ist, so dass man aus den Zahlen der Resultate immer rückwärts die beobachteten Grössen eben so scharf wieder finden kann, wie sie gemessen waren. Wählt man also dazu ausschliesslich die Längen und Breiten, so würde trigonometrischen Messungen selbst von nur mässiger Schärfe, durchaus nicht ihr Recht widerfahren, wenn man die Resultate nur in solcher Schärfe ansetzen wollte, wie Längen und Breiten sich auf astronomischem Wege bestimmen lassen: man würde dadurch nur einen falschen Maassstab für die Güte der Arbeit erhalten, und sich oft gerade der durchgreifendsten Prüfungen dieser Güte entäussern.
\Article{11}
\indent Die Benutzung der hier betrachteten conformen Übertragung der Ellipsoidfläche auf die Kugelfläche zur Berechnung trigonometrischer Messungen kann auf mehr als Eine Art geschehen: in der gegenwärtigen Abhandlung wird nur von der unmittelbaren Benutzung die Rede sein; andere abgeleitete Arten, sie zu jenem Zwecke zu benutzen, sollen einer zweiten Abhandlung vorbehalten bleiben.

Die unmittelbare Benutzung ist im Wesentlichen schon in der oben angeführten Schrift kurz angedeutet. Ein auf der Oberfläche des Ellipsoids durch kürzeste oder sogenannte geodaetische Linien gebildetes System von Dreiecken wird auf der Oberfläche der Kugel durch ein Dreieckssystem dargestellt, worin die Winkel den entsprechenden auf dem Sphaeroid genau gleich sind, die Seiten hingegen, wenn sie nicht Meridianbögen sind, zwar nicht in aller Strenge Bögen Grösster Kreise werden, aber doch von solchen so wenig abweichen, dass sie in den meisten Fällen als damit ganz zusammenfallend betrachtet werden dürfen, oder dass wenigstens die Abweichung, da, wo die grösste Genauigkeit gefordert wird, mit aller nöthigen Schärfe leicht berechnet werden kann, immer vorausgesetzt, dass
%
\SourceLeaf{280}
\begin{list}{}{\leftmargin=2em\rightmargin=0pt\itemindent=0pt\itemsep=0pt\parsep=0pt}
\item erstens die Dreiecke sich nicht gar zu weit von dem Normal-Parallelkreise entfernen, und
\item zweitens, dass sie vergleichungsweise, nemlich nach dem Verhältnisse der Seiten zu einem ganzen Erdquadranten, klein sind, wie bei wirklich messbaren Dreiecken immer der Fall ist.
\end{list}
\noindent\hspace*{\parindent}Dieses genaue Anschmiegen der auf die Kugelfläche übertragenen Dreiecksseiten an Grösste Kreisbögen findet nun bei der in Obigem betrachteten conformen Darstellung in noch viel höherm Grade Statt, als bei der a.\,a.\,O. vorgeschlagenen. Wo diese [nach Art. 13] bei einem Abstände von \(2\tfrac{1}{2}\) Grad von dem Normal-Parallelkreise eine linearische Vergrösserung von \(\tfrac{1}{530000}\) ergab, würde die neue Methode nur eine Aenderung von \(\tfrac{1}{5800000}\) geben.

Man kann daher das ganze System, nachdem man zuvörderst eine Dreiecksseite auf die Kugelfläche gehörig übertragen hat, ganz so, als wenn es auf dieser selbst läge, vermittelst der Winkel berechnen, nöthigenfalls mit der eben angedeuteten Modification, sodann für alle Punkte die Werthe der Breiten und Längen bestimmen, und von diesen vermittelst der oben gegebenen Formeln, oder vielmehr was die Breiten betrifft, vermittelst einer solchen Hülfstafel, wie hier beigefügt ist, auf die Breiten und Längen auf der Ellipsoidfläche übergehen.
\Article{12}
\indent Es bleibt demnach hier noch übrig, die Bestimmung der Abweichung einer auf die Kugelfläche übertragenen geodaetischen Linie von dem zwischen denselben Endpunkten enthaltenen Grössten Kreisbogen zu entwickeln, wonach sich zugleich in jedem Falle beurtheilen lässt, ob die Berücksichtigung dieser Abweichung nöthig werde. Man kann diese Aufgabe auf mehr als eine Art behandeln: für den gegenwärtigen Zweck, wo die Reduction immer nur eine sehr kleine Grösse betragen kann, scheint folgende Methode die angemessenste zu sein.

Es sei \(L\) die in Rede stehende geodaetische Linie auf dem Ellipsoid in unbestimmter Ausdehnung betrachtet, \(M\) ihre conforme Darstellung auf der Kugelfläche, \(F\) und \(G\) die Endpunkte eines bestimmten Stückes von \(M\), endlich \(N\) ein durch diese beiden Punkte geführter Grösster Kreis. Jeder Punkt in \(N\) werde bestimmt durch seinen Abstand \(x\) von einem zunächst willkürlich auf \(N\) gewählten Anfangspunkte; jeder Punkt von \(M\) durch seinen senkrechten Abstand \(y\) von \(N\) und durch das dem Fusspunkte dieses Perpendikels zukommende
%
\SourceLeaf{281}%
\(x\). Diese Coordinaten sind als in Theilen des Halbmessers ausgedrückt verstanden, und müssen demnach noch multiplicirt werden mit \(A\), wenn man sie nach ihrer Lineargrösse, oder mit \(206265^{\prime\prime}\), wenn man sie in Bogentheilen ausgedrückt verlangt.

Ein Element von \(M\) wird durch
\[
\BareRoot{(\cos y^2\mathrm{d}x^2+\mathrm{d}y^2)}
\]
oder durch \(\frac{\cos y}{\cos\psi}\mathord{.}\mathrm{d}x\) ausgedrückt, wenn man
\[
\frac{\mathrm{d}y}{\cos y\mathrm{d}x}=\operatorname{tang}\psi
\]
setzt, wo mithin \(\psi\) die Neigung des Elements gegen die Parallele mit \(N\) bedeutet. Um die Vorstellung zu fixiren, mag man sich die \(x\) von der Rechten nach der Linken, die \(y\) von unten nach oben wachsend denken, wodurch also der Sinn positiver \(\psi\) von selbst bestimmt ist.

Das wie oben mit \(m\) bezeichnete Vergrösserungsverhältniss beim Uebertragen der ellipsoidischen Fläche auf die Kugelfläche kann hier wie eine Function von \(x\) und \(y\) betrachtet werden: die Grösse des Elements von \(L\), dem jenes Element von \(M\) entspricht, wird
\[
=\frac{A\cos y}{m\cos\psi}\mathord{.}\mathrm{d}x
\]
sein, und wenn zur Abkürzung
\[
\begin{aligned}
\log\operatorname{tang}(45^{0}+\tfrac{1}{2}y)&=u\\
\frac{\cos y}{m}&=n
\end{aligned}
\]
gesetzt wird, wo mithin \(n\) gleichfalls Function von \(x\) und \(y\), oder was auf Eines hinausläuft, von \(x\) und \(u\) sein wird, so hat man
\[
\operatorname{tang}\psi=\frac{\mathrm{d}u}{\mathrm{d}x}
\]
und das Element von \(L\)
\[
=\frac{An}{\cos\psi}\mathord{.}\mathrm{d}x
\]
\indent Die Natur der Linie \(M\) wird also durch die Bedingung bestimmt. dass zwischen irgendwelchen bestimmten Grenzen das Integral \(\int\frac{n}{\cos\psi}\mathrm{d}x\) oder
\[
\int n\BareRoot{(1+\frac{\mathrm{d}u^2}{\mathrm{d}x^2})}\mathrm{d}x
\]
%
\SourceLeaf{282}%
ein Minimum werden soll, wofür nach den Regeln der Variationsrechnung sich die Gleichung ergibt
\[
\frac{\mathrm{d}n}{\mathrm{d}u}\mathord{.}\BareRoot{(1+\frac{\mathrm{d}u^2}{\mathrm{d}x^2})}\mathrm{d}x=\mathrm{d}\frac{\frac{n\mathrm{d}u}{\mathrm{d}x}}{\BareRoot{(1+\frac{\mathrm{d}u^2}{\mathrm{d}x^2})}}
\]
oder
\[
\frac{\mathrm{d}n}{\mathrm{d}u}\mathord{.}\frac{\mathrm{d}x}{\cos\psi}=\mathrm{d}\mathord{.}n\sin\psi
\]
Unter \(\tfrac{\mathrm{d}n}{\mathrm{d}u}\) ist der partielle Differentialquotient verstanden. Diese Formel ist strenge und allgemeingültig. Für unsern Zweck aber, wo bloss das zwischen \(F\) und \(G\) liegende Stück der Curve \(M\) in Betracht kommt, in deren sämmtlichen Punkten \(u\) und \(\psi\) nur sehr kleine Werthe haben können, dürfen wir \(1\) anstatt \(\cos\psi\) und \(\operatorname{tang}\psi\) anstatt \(\sin\psi\) schreiben, mithin
\[
\frac{\mathrm{d}n}{\mathrm{d}u}\mathord{.}\mathrm{d}x=\mathrm{d}\mathord{.}n\operatorname{tang}\psi
\]
oder
\[
n\operatorname{tang}\psi=\int\frac{\mathrm{d}n}{\mathrm{d}u}\mathrm{d}x+\text{Const.}
\]
setzen, zugleich aber auch in dieser Formel anstatt der Werthe, welche \(n\) und \(\tfrac{\mathrm{d}n}{\mathrm{d}u}\) in der Linie \(M\) haben, diejenigen anwenden, welche in den correspondirenden Punkten der Linie \(N\) (für \(u=0\) oder \(y=0\)) Statt finden, und folglich mit den Werthen von \(\tfrac{1}{m}\) und \(-\tfrac{\mathrm{d}m}{mm\mathrm{d}u}=-\tfrac{\mathrm{d}m}{mm\mathrm{d}y}\) übereinstimmen.

Zur bequemern Ausführung der weitern Entwicklungen sollen jetzt die Abscissen von dem Punkte \(F\) an gezählt, oder in diesem Punkte \(x=0\), in \(G\) hingegen \(x=h\) gesetzt werden; ich setze ferner \(\tfrac{\mathrm{d}m}{m\mathrm{d}y}=l\), welches im Allgemeinen zwar Function von \(x\) und \(y\) ist, hier aber bloss nach seinem in der Linie \(N\) oder für \(y=0\) geltenden Werthe, also als Function von \(x\) allein betrachtet wird; endlich seien \(\psi^{0},m^{0},l^{0}\), die bestimmten Werthe von \(\psi,m,l\) in dem Punkte \(F\), und \(\psi^{\prime},m^{\prime},l^{\prime}\) die in dem Punkte \(G\). Die obige Formel wird hienach
\[
\operatorname{tang}\psi=\frac{m\operatorname{tang}\psi^{0}}{m^{0}}-m\int\frac{l}{m}\mathrm{d}x
\]
wo die Integration von \(x=0\) anfängt. Nehmen wir nun an, dass \(l\) und \(m\) in folgende nach Potenzen von \(x\) fortschreitende Reihen
%
\SourceLeaf{283}%
\[
\begin{aligned}
l&=l^{0}+\lambda x+\lambda^{\prime}xx+\text{u.\,s.\,w.}\\
m&=m^{0}(1+\mu x+\mu^{\prime}xx+\text{u.\,s.\,w.})
\end{aligned}
\]
entwickelt sind, so ergibt die Rechnung
\[
\begin{aligned}
\operatorname{tang}\psi={}&(1+\mu x+\mu^{\prime}xx+\text{u.\,s.\,w.})\operatorname{tang}\psi^{0}\\
&-l^{0}x-\tfrac{1}{2}(\lambda+l^{0}\mu)xx\\
&-(\tfrac{1}{3}\lambda^{\prime}+\tfrac{1}{6}\lambda\mu-\tfrac{1}{6}l^{0}\mu\mu+\tfrac{2}{3}l^{0}\mu^{\prime})x^3-\text{u.\,s.\,w.}
\end{aligned}
\]
und hieraus, weil \(u=\int\operatorname{tang}\psi\mathord{.}\mathrm{d}x\)
\[
\begin{aligned}
u={}&(x+\tfrac{1}{2}\mu xx+\tfrac{1}{3}\mu^{\prime}x^3+\text{u.\,s.\,w.})\operatorname{tang}\psi^{0}\\
&-\tfrac{1}{2}l^{0}xx-\tfrac{1}{6}(\lambda+l^{0}\mu)x^3\\
&-(\tfrac{1}{12}\lambda^{\prime}+\tfrac{1}{24}\lambda\mu-\tfrac{1}{24}l^{0}\mu\mu+\tfrac{1}{6}l^{0}\mu^{\prime})x^4-\text{u.\,s.\,w.}
\end{aligned}
\]
wo keine Constante hinzuzufügen ist, weil für \(x=0\) auch \(u=0\) wird. Da nun auch für \(x=h\), \(u=0\) wird, so folgt aus dieser Gleichung
\[
\operatorname{tang}\psi^{0}=\tfrac{1}{2}l^{0}h+(\tfrac{1}{6}\lambda-\tfrac{1}{12}l^{0}\mu)hh+(\tfrac{1}{12}\lambda^{\prime}-\tfrac{1}{24}\lambda\mu)h^3+\text{u.\,s.\,w.}
\]
Wird in der Gleichung für \(\psi\) auch anstatt \(x\) der Werth \(h\), und statt \(\operatorname{tang}\psi^{0}\) der eben gefundene substituirt, so ergibt sich
\[
\begin{aligned}
\operatorname{tang}\psi^{\prime}={}&-\tfrac{1}{2}l^{0}h-(\tfrac{1}{3}\lambda+\tfrac{1}{12}l^{0}\mu)hh\\
&-(\tfrac{1}{4}\lambda^{\prime}+\tfrac{1}{24}\lambda\mu-\tfrac{1}{12}l^{0}\mu\mu+\tfrac{1}{6}l^{0}\mu^{\prime})h^3\quad\text{u.\,s.\,w.}
\end{aligned}
\]
Da
\[
\begin{aligned}
l^{\prime}&=l^{0}+\lambda h+\lambda^{\prime}hh+\text{u.\,s.\,w}\\
m^{\prime}&=m^{0}(1+\mu h+\mu^{\prime}hh+\text{u.\,s.\,w.})
\end{aligned}
\]
so wird
\[
\begin{aligned}
(\tfrac{1}{3}l^{0}+\tfrac{1}{6}l^{\prime})h\BareRoot[6]{\frac{m^{0}}{m^{\prime}}}={}&\tfrac{1}{2}l^{0}h+(\tfrac{1}{6}\lambda-\tfrac{1}{12}l^{0}\mu)hh\\
&+(\tfrac{1}{6}\lambda^{\prime}-\tfrac{1}{36}\lambda\mu+\tfrac{7}{144}l^{0}\mu\mu-\tfrac{1}{12}l^{0}\mu^{\prime})h^3\quad\text{u.\,s.\,w.}
\end{aligned}
\]
\[
\begin{aligned}
-(\tfrac{1}{6}l^{0}+\tfrac{1}{3}l^{\prime})h\BareRoot[6]{\frac{m^{\prime}}{m^{0}}}={}&-\tfrac{1}{2}l^{0}h-(\tfrac{1}{3}\lambda+\tfrac{1}{12}l^{0}\mu)hh\\
&-(\tfrac{1}{3}\lambda^{\prime}+\tfrac{1}{18}\lambda\mu-\tfrac{5}{144}l^{0}\mu\mu+\tfrac{1}{12}l^{0}\mu^{\prime})h^3\quad\text{u.\,s.\,w.}
\end{aligned}
\]
also in den beiden ersten Gliedern oder bis auf die Ordnung \(hh\) mit obigen Werthen von \(\operatorname{tang}\psi^{0},\operatorname{tang}\psi^{\prime}\) übereinstimmend: diese bequemen Ausdrücke können daher als hinreichend scharfe Werthe dieser Tangenten, oder unter Hinzufügung des Factors \(206265^{\prime\prime}\) als die Werthe der Winkel \(\psi^{0},\psi^{\prime}\) selbst angenommen werden.

Die Länge der Linie \(L\) selbst, zwischen den Punkten auf dem Ellipsoid, denen auf der Kugel die Punkte \(F,G\) entsprechen, ist das Integral
%
\SourceLeaf{284}%
\[
A\int\frac{\cos y}{m\cos\psi}\mathrm{d}x
\]
von \(x=0\) bis \(x=h\) ausgedehnt; es wird aber immer erlaubt sein, darin sowohl \(\cos y\) als \(\cos\psi=1\) zu setzen, und für \(m\) denjenigen Werth, welcher in der Linie \(M\) oder für \(y=0\) gilt, wodurch also das Integral
\[
\begin{aligned}
&=A\int\frac{\mathrm{d}x}{m^{0}(1+\mu x+\mu^{\prime}xx+\text{u.\,s.\,w.})}\\
&=\frac{A}{m^{0}}(h-\tfrac{1}{2}\mu hh+(\tfrac{1}{3}\mu\mu-\tfrac{1}{3}\mu^{\prime})h^3-\text{u.\,s.\,w.})
\end{aligned}
\]
wird. Es ist immer zureichend, den bis auf die Ordnung \(hh\) damit übereinstimmenden Werth
\[
\frac{Ah}{\BareRoot{m^{0}m^{\prime}}}
\]
dafür anzunehmen.
\Article{13}
Die Bestimmung der Grössen \(l^{0},l^{\prime}\) geschieht auf folgende Weise. Es sei \(\chi\) der Winkel, welchen an irgend einer Stelle des Grössten Kreisbogens \(N\) dieser in dem Sinne wachsender \(x\) mit dem Meridian in dem Sinne von Norden nach Süden genommen macht, den Winkel von diesem zu jenem in dem Sinne von der Linken nach der Rechten gezählt; es sei ferner \(S\) die Breite an jener Stelle, \(T\) die Länge von einem beliebigen Meridian an ostwärts gerechnet. Man hat dann daselbst
\[
\begin{aligned}
\mathrm{d}S&=-\cos\chi\mathord{.}\mathrm{d}x+\sin\chi\mathord{.}\mathrm{d}y\\
\mathrm{d}T&=-\frac{\sin\chi}{\cos S}\mathrm{d}x-\frac{\cos\chi}{\cos S}\mathrm{d}y
\end{aligned}
\]
und folglich den partiellen Differentialquotienten
\[
\frac{\mathrm{d}m}{m\mathrm{d}y}=\sin\chi\mathord{.}\frac{\mathrm{d}m}{m\mathrm{d}S}-\frac{\cos\chi}{\cos S}\mathord{.}\frac{\mathrm{d}m}{m\mathrm{d}T}
\]

Da nun bei unserer conformen Uebertragung \(m\) von der Länge unabhängig oder \(\tfrac{\mathrm{d}m}{m\mathrm{d}T}=0\) ist, so wird
\[
l=\sin\chi\mathord{.}\frac{\mathrm{d}m}{m\mathrm{d}S}
\]

Bezeichnet man die Werthe von \(\chi\) in den Punkten \(F\) und \(G\) mit \(V^{0}\) und \(180^{0}+V^{\prime}\) (so dass nach gewöhnlichem Sprachgebrauche \(V^{0}\) das Azimuth des Grössten Kreisbogens \(FG\) in \(F\), und \(V^{\prime}\) das Azimuth des Grössten Kreisbogens
%
\SourceLeaf{285}%
\(GF\) in \(G\) bedeutet); imgleichen die (immer negativen) Werthe von \(\tfrac{206265^{\prime\prime}\mathrm{d}m}{2m\mathrm{d}S}\) in denselben Punkten mit \(-k^{0},-k^{\prime}\), so wird
\[
\begin{aligned}
206265^{\prime\prime}l^{0}&=-2k^{0}\sin V^{0}\\
206265^{\prime\prime}l^{\prime}&=+2k^{\prime}\sin V^{\prime}
\end{aligned}
\]

Die im vorhergehenden Artikel gegebenen Ausdrücke für \(\psi^{0},\psi^{\prime}\), in Secunden verwandelt, werden daher, wenn man die von der Einheit hier nur unmerklich abweichenden Factoren \(\BareRoot[6]{\tfrac{m^{0}}{m^{\prime}}},\BareRoot[6]{\tfrac{m^{\prime}}{m^{0}}}\) weglässt,
\[
\begin{aligned}
\psi^{0}&=-\tfrac{1}{3}h(2k^{0}\sin V^{0}-k^{\prime}\sin V^{\prime})\\
\psi^{\prime}&=-\tfrac{1}{3}h(2k^{\prime}\sin V^{\prime}-k^{0}\sin V^{0})
\end{aligned}
\]

Die dieser Abhandlung beigefügte Tafel gibt in der letzten Columne unter der Ueberschrift \(k\) die Werthe von \(k^{0},k^{\prime}\) für die entsprechenden Werthe von \(S\), die in der ersten Columne unter der Ueberschrift \(Q+q\) aufzusuchen sind; da \(k\) immer positiv ist, und \(\sin V^{0},\sin V^{\prime}\) immer entgegengesetzte Zeichen haben, so wird \(\psi^{0}\) negativ, \(\psi^{\prime}\) positiv, wenn \(G\) westlich von \(F\) liegt und umgekehrt: bei der Berechnung erinnere man sich, dass in diesen Formeln \(h\) als in Theilen des Halbmessers ausgedrückt verstanden wird, also der in irgend einem Längenmaasse gegebene Abstand der Punkte \(F,G\) zuvor mit dem in gleichem Maasse ausgedrücktem Werthe von \(A\) zu dividiren ist.

\begingroup\rightskip=0pt plus 1em
Da in unserer conformen Übertragung der Ellipsoidfläche auf die Kugelfläche ein Meridian auf jener wiederum durch einen Meridian auf dieser dargestellt wird, so ist klar, dass jedes Element von \(L\) dieselbe Neigung gegen den Meridian hat wie das entsprechende Element von \(M\), und dass folglich die Azimuthe der geodaetischen Linie in ihren beiden Endpunkten resp. \(V^{0}+\psi^{0}\) und \(V^{\prime}+\psi^{\prime}\) sein werden: sind aber umgekehrt diese gegeben, so werden sie auf die Kugelfläche reducirt durch Anbringung von \(-\psi^{0},-\psi^{\prime}\). und für die Berechnung dieser stets fast ganz verschwindenden Reductionen ist es offenbar ganz gleichgültig, wenn man in den obigen Formeln anstatt \(V^{0},V^{\prime}\) die Azimuthe auf dem Ellipsoid anwendet.\par\endgroup
\Article{14}
Um nach den gegebenen Vorschriften die Reductionen der Richtungen, behuf der Übertragung vom Ellipsoid auf die Kugel oder umgekehrt, berechnen zu
%
\SourceLeaf{286}%
können, ist zwar eine genäherte Kenntniss der Grösse der Linien, der orientirten Azimuthe, und der Breiten der Endpunkte erforderlich, was nur durch eine vorläufige Berechnung der Dreiecke zu erhalten ist: allein dieser Umstand ist durchaus unerheblich, da eine vorläufige schon die Ausführung der Messungen Schritt für Schritt begleitende Berechnung ohnehin in vielen Beziehungen räthlich, und zur Centrirung der excentrisch gemessenen Winkel, so wie zur Bestimmung des sphärischen oder sphäroidischen Excesses der Winkelsumme jedes Dreiecks sogar nothwendig ist; ja für den ersten Zweck wird, bei der Geringfügigkeit jener Reductionen, schon eine ganz rohe Annäherung immer zureichen, während das scharfe Centriren zuweilen, bei etwas beträchtlicher Excentricität der Standpunkte eine viel weiter getriebene Annäherung erfordern kann. Ich habe die Vorschriften deshalb entwickelt, damit man, \textit{wenn} man jene Reductionen berücksichtigen will, alles zu ihrer schärfsten Berechnung nöthige bereit finde, oder wenn man sie \textit{nicht} berücksichtigen will, leicht und bestimmt übersehen könne, wie wenig man dadurch aufopfert. Bei dem ganzen Hannoverschen Dreieckssystem sind die Reductionen durchgehends so äusserst gering, dass ihre Berücksichtigung als gänzlich überflüssig erscheint, und in der ganzen Ausdehnung der Zone von zwölf Breitegraden, für welche ich den Hülfsapparat beifüge, bleiben sie noch unterhalb derjenigen Bogensecundentheile, auf welche man sich bei den meisten Messungen in der Rechnung zu beschränken pflegt. Um diess recht evident hervortreten zu lassen, füge ich hier noch die numerische Rechnung für ein Paar Beispiele bei.

In dem Hannoverschen Dreieckssystem kommen die grössten Reductionen vor bei den Richtungen der Seiten des Dreiecks Brocken-Hohehagen-Inselsberg, welches Dreieck zugleich das grösste und das von dem Normal-Parallelkreise am entferntesten liegende ist; bei allen übrigen Dreiecksseiten überschreiten die Reductionen nirgends zwei Tausendtheile der Secunde, und die meisten erreichen nicht einmal den Werth \(0^{\prime\prime}001\).

Es ist für diese Punkte
\begin{center}
\begin{tabular}{l|c|c|r}
&\multicolumn{2}{c|}{Breite}&\\
&auf dem Ellipsoid&auf der Kugel&\(k\)\\\hline
Brocken&\(51^{0}\quad48^{\prime}\quad2^{\prime\prime}\)&\(51^{0}\quad46^{\prime}\quad3^{\prime\prime}\)&\(0^{\prime\prime}164\)\\
Hohehagen&\(51\quad28\quad31\)&\(51\quad26\quad35\)&\(0{,}303\)\\
Inselsberg&\(50\quad51\quad9\)&\(50\quad49\quad16\)&\(0{,}687\)
\end{tabular}
\end{center}
%
\SourceLeaf{287}
\hspace*{\parindent}Die Logarithmen der Seiten des Dreiecks in Toisen sind
\begin{center}
\begin{tabular}{lr}
Hohehagen-Inselsberg&\(4{,}6393865\)\\
Inselsberg-Brocken&\(4{,}7353929\)\\
Brocken-Hohehagen&\(4{,}5502669\)
\end{tabular}
\end{center}
\hspace*{\parindent}Die Azimuthe sind
\begin{center}
\begin{tabular}{lrrr}
&\multicolumn{3}{c}{Standpunkt Brocken}\\
Inselsberg&\(5^{0}\)&\(42^{\prime}\)&\(22^{\prime\prime}\)\\
Hohehagen&58&49&8\\
&\multicolumn{3}{c}{Standpunkt Hohehagen}\\
Brocken&238&9&2\\
Inselsberg&324&23&1\\
&\multicolumn{3}{c}{Standpunkt Inselsberg}\\
Hohehagen&144&55&51\\
Brocken&185&35&21
\end{tabular}
\end{center}
\hspace*{\parindent}Man braucht hiebei zwischen Werthen auf dem Sphaeroid und denen auf der Kugel nicht zu unterscheiden, da für die Logarithmen der Abstände erst in der achten oder neunten Decimale, für die Azimuthe erst in dem Tausendtheilen der Secunde Ungleichheit eintritt, und für unsern Zweck Logarithmen mit vier Decimalen und Azimuthe in Minuten schon überflüssig genau sind. Die Rechnung nach obigen Formeln gibt hiermit folgende Reductionen, wie sie mit ihren Zeichen zu den Azimuthen auf dem Sphaeroid addirt werden müssen, um die Azimuthe auf der Kugel zu erhalten:
\begin{center}
\begin{tabular}{lr}
Brocken-Inselsberg&\(+0^{\prime\prime}00055\)\\
Brocken-Hohehagen&\(+0{,}00196\)\\
Hohehagen-Brocken&\(-0{,}00238\)\\
Hohehagen-Inselsberg&\(-0{,}00332\)\\
Inselsberg-Hohehagen&\(+0{,}00428\)\\
Inselsberg-Brocken&\(-0{,}00083\)
\end{tabular}
\end{center}
\hspace*{\parindent}Die Winkel des Dreiecks auf dem Sphaeroid (zwischen den geodätischen Linien) empfangen also zur Reduction auf die Winkel des Kugeldreiecks (zwischen Grössten Kreisbögen) die Aenderungen
%
\SourceLeaf{288}%
\begin{center}
\begin{tabular}{lr}
Brocken&\(+0^{\prime\prime}00141\)\\
Hohehagen&\(-0{,}00094\)\\
Inselsberg&\(-0{,}00511\)
\end{tabular}
\end{center}
\hspace*{\parindent}Ein zweites Beispiel entlehne ich aus der trigonometrischen Vermessung der Schweiz\footnote{Ergebnisse der trigonometrischen Vermessungen in der Schweiz, herausgegeben von J. \textsc{Eschmann}. Zurich 1840. S. 79. 99. 189. 190. 196.}, wo das grösste Hauptdreieck zwischen den Punkten Chasseral, Suchet, Berra eben an die Grenze der Ausdehnung unserer Hülfstafel fällt. Wir haben für diese Punkte
\begin{center}
\begin{tabular}{l|c|c|r}
&\multicolumn{2}{c|}{Breite.}&\\
&auf dem Ellipsoid&auf der Kugel&\(k\)\\\hline
Chasseral&\(47^{0}\quad8^{\prime}\quad1^{\prime\prime}\)&\(47^{0}\quad6^{\prime}\quad33^{\prime\prime}\)&\(6^{\prime\prime}137\)\\
Suchet&\(46\quad46\quad23\)&\(46\quad44\quad57\)&\(6{,}948\)\\
Berra&\(46\quad40\quad36\)&\(46\quad39\quad11\)&\(7{,}173\)
\end{tabular}
\end{center}
Die Logarithmen der Dreiecksseiten in Metern sind
\begin{center}
\begin{tabular}{lr}
Suchet-Berra&\(4{,}7474503\)\\
Berra-Chasseral&\(4{,}7133766\)\\
Chasseral-Suchet&\(4{,}7808768\)
\end{tabular}
\end{center}
Die Azimuthe
\begin{center}
\begin{tabular}{lrrr}
&\multicolumn{3}{c}{Standpunkt Chasseral}\\
Suchet&\(48^{0}\)&\(36^{\prime}\)&\(41^{\prime\prime}\)\\
Berra&349&21&54\\
&\multicolumn{3}{c}{Standpunkt Suchet}\\
Chasseral&228&10&40\\
Berra&280&47&19\\
&\multicolumn{3}{c}{Standpunkt Berra}\\
Suchet&101&18&40\\
Chasseral&169&27&22
\end{tabular}
\end{center}
\hspace*{\parindent}Hieraus ergeben sich die Reductionen der Sphaeroid-Azimuthe auf die Kugel-Azimuthe
%
\SourceLeaf{289}%
\begin{center}
\begin{tabular}{lr}
Chasseral-Suchet&\(+0^{\prime\prime}04536\)\\
Chasseral-Berra&\(-0{,}00966\)\\
Suchet-Chasseral&\(+0{,}06221\)\\
Suchet-Berra&\(+0{,}01014\)\\
Berra-Suchet&\(-0{,}04717\)\\
Berra-Chasseral&\(-0{,}06039\)
\end{tabular}
\end{center}
also auch hier ohne Einfluss auf die Rechnung, die in dem angeführten Werke auf Zehntel der Secunde geführt ist.
\Article{15}
Die in den Artt. 12 und 13 behandelte Aufgabe ist zwar durch die gegebenen Vorschriften mit einer für die Anwendung überflüssig ausreichenden Genauigkeit aufgelöset; indessen ist es doch der Mühe werth, und zur gleichmässigen Vollendung einer in der Folge mitzutheilenden Untersuchung sogar nothwendig, für einen speciellen Fall die Genauigkeit noch um eine Ordnung weiter zu treiben: dieser specielle Fall steht unter der Bedingung, dass die Linie \(N\) in einem zwischen \(F\) und \(G\) liegenden Punkte \(H\) den Normalparallelkreis treffe. Es ist in diesem Falle vortheilhafter, den Anfangspunkt der \(x\), nicht wie oben in \(F\), sondern in \(H\) zu setzen, wodurch bewirkt wird, dass bei der Entwicklung von \(l\) und \(m\) in nach Potenzen von \(x\) fortschreitende Reihen in der erstern das erste und zweite Glied, in der andern das zweite und dritte ausfallen, oder dass sie folgende Form haben:
\[
\begin{aligned}
l&=\lambda xx+\lambda^{\prime}x^3+\text{u.\,s.\,w.}\\
m&=1+\mu x^3+\mu^{\prime}x^4+\text{u.\,s.\,w.}
\end{aligned}
\]
\indent Für unsern Zweck wird von den Coëfficienten in diesen Reihen nur der eine \(\lambda\) erforderlich sein, wofür sich aus der im 9. Art. für \(\log m\) gegebenen Formel verbunden mit den Entwicklungen des 13 Art. leicht folgender Ausdruck ableiten lässt:
\[
\lambda=-\frac{2ee\cos P\sin P\sin\chi\cos\chi^2}{\cos\varphi\cos\theta}
\]
in welcher \(e,P,\varphi,\theta\) ihre oben erklärten Bedeutungen behalten, und für \(\chi\) das in dem Punkte \(H\) Statt findende Azimuth des Bogens \(N\) zu setzen ist.

Werden obige Reihen bei der Integration der Gleichungen
%
\SourceLeaf{290}%
\[
\begin{aligned}
\mathrm{d}\mathord{.}\frac{\operatorname{tang}\psi}{m}&=-\frac{l\mathrm{d}x}{m}\\
\mathrm{d}u&=\operatorname{tang}\psi\mathord{.}\mathrm{d}x
\end{aligned}
\]
angewandt, so ergibt sich
\[
\begin{aligned}
\operatorname{tang}\psi&=\mathfrak{A}(1+\mu x^3+\mu^{\prime}x^4+\text{u.\,s.\,w.})-\tfrac{1}{3}\lambda x^3-\tfrac{1}{4}\lambda^{\prime}x^4-\text{u.\,s.\,w.}\\
u&=\mathfrak{B}+\mathfrak{A}(x+\tfrac{1}{4}\mu x^4+\tfrac{1}{5}\mu^{\prime}x^5+\text{u.\,s.\,w.})-\tfrac{1}{12}\lambda x^4-\tfrac{1}{20}\lambda^{\prime}x^5-\text{u.\,s.\,w.}
\end{aligned}
\]
\indent Die durch die Integration eingeführten Constanten, \(\mathfrak{A},\mathfrak{B}\), lassen sich durch die Bedingung bestimmen, dass \(u=0\) werden muss für die beiden Werthe von \(x\), welche den Punkten \(F,G\) entsprechen. Es seien diese Werthe \(x=-\tfrac{1}{2}(h-\delta)\) und \(x=+\tfrac{1}{2}(h+\delta)\), wo \(\delta\) den Werth von \(2x\) in dem mitten zwischen \(F\) und \(G\) liegenden Punkte ausdrückt, und allgemein zu reden eine Grösse von derselben Ordnung wie \(h\) ist, oder von einer höhern, wenn \(H\) dieser Mitte sehr nahe liegt. Man leitet hieraus leicht folgenden auf die Ordnung \(h^3\) (einschl.) genauen Ausdruck für \(\mathfrak{A}\) ab
\[
\mathfrak{A}=\frac{\lambda((h+\delta)^4-(h-\delta)^4)}{192h}=\tfrac{1}{24}\lambda\delta(hh+\delta\delta)
\]
\indent Substituirt man diesen in der Reihe für \(\operatorname{tang}\psi\). und legt dann der Veränderlichen \(x\) die bestimmten Werthe \(-\tfrac{1}{2}(h-\delta),+\tfrac{1}{2}(h+\delta)\) bei, so ergibt sich, gleichfalls auf die dritte Ordnung genau,
\[
\begin{aligned}
\operatorname{tang}\psi^{0}&=\tfrac{1}{24}\lambda h(hh-2h\delta+3\delta\delta)\\
\operatorname{tang}\psi^{\prime}&=-\tfrac{1}{24}\lambda h(hh-2h\delta+3\delta\delta)
\end{aligned}
\]
\indent In dem speciellen Fall der in der Folge zu entwickelnden Untersuchung kommt übrigens zu der oben bezeichneten Bedingung noch der Umstand hinzu, dass der Normalparallelkreis mitten inne liegt zwischen den beiden Parallelkreisen, auf welchen sich die Punkte \(F,G\) befinden, und in Folge dieses Umstandes werden schon die abgekürzten Ausdrücke
\[
\begin{aligned}
\operatorname{tang}\psi^{0}&=\tfrac{1}{24}\lambda h^3\\
\operatorname{tang}\psi^{\prime}&=-\tfrac{1}{24}\lambda h^3
\end{aligned}
\]
auf die dritte Ordnung genau sein, wie sich leicht auf folgende Art zeigen lässt. Bezeichnet man die Breite von \(F\) mit \(Q+q\), die von \(G\) mit \(Q-q\), so geben die sphaerischen Dreiecke \(F,H\), Pol und \(G,H\), Pol die Gleichungen
%
\SourceLeaf{291}%
\[
\begin{aligned}
\sin(Q+q)&=\sin Q\cos\tfrac{1}{2}(h-\delta)+\cos Q\sin\tfrac{1}{2}(h-\delta)\cos\chi\\
\sin(Q-q)&=\sin Q\cos\tfrac{1}{2}(h+\delta)-\cos Q\sin\tfrac{1}{2}(h+\delta)\cos\chi
\end{aligned}
\]
und ihre Summe mit \(2\cos Q\) dividirt
\[
\operatorname{tang}Q\mathord{.}(\cos q-\cos\tfrac{1}{2}h\mathord{.}\cos\tfrac{1}{2}\delta)=-\cos\tfrac{1}{2}h\sin\tfrac{1}{2}\delta\cos\chi
\]
\indent Da nun offenbar \(\cos q-\cos\tfrac{1}{2}h\mathord{.}\cos\tfrac{1}{2}\delta\) eine Grösse zweiter Ordnung ist, so wird auch \(\sin\tfrac{1}{2}\delta\cos\chi\), und \(\delta\cos\chi\) von dieser Ordnung sein, mithin, da \(\lambda\) den Factor \(\cos\chi^2\) implicirt, \(\lambda hh\delta\) von der vierten, und \(\lambda h\delta\delta\) von der fünften Ordnung; hiedurch ist also die Weglassung dieser Glieder gerechtfertigt.

Das Endresultat dieser Entwicklung ist demnach, unter der angegebenen Voraussetzung, in folgenden Formeln enthalten, wo anstatt der Tangenten von \(\psi^{0},\psi^{\prime}\) die Bögen selbst geschrieben sind:
\[
\begin{aligned}
\psi^{0}&=-\frac{ee\cos P\sin P\sin\chi\cos\chi^2h^3}{12\cos\varphi\cos\theta}\\
\psi^{\prime}&=+\frac{ee\cos P\sin P\sin\chi\cos\chi^2h^3}{12\cos\varphi\cos\theta}
\end{aligned}
\]
\Article{16}
Die Berechnung des Dreieckssystems auf der Kugel zerfällt in drei Hauptstücke:
\begin{list}{}{\setlength{\leftmargin}{1.8em}\setlength{\labelwidth}{1.4em}\setlength{\labelsep}{.4em}\setlength{\itemsep}{0pt}}
\item[1)] die Ausgleichung der Winkel nach allen den Bedingungsgleichungen, welche die Beschaffenheit des Systems darbietet.
\item[2)] die Berechnung der sämmtlichen Dreiecksseiten.
\item[3)] \begingroup\rightskip=0pt plus 1em
die Bestimmung der Längen und Breiten der Dreieckspunkte, in Verbindung mit der Orientirung der von jedem derselben ausgehenden Dreiecksseiten.\par\endgroup
\end{list}
\hspace*{\parindent}Die Verwandlung der Längen und Breiten auf der Kugel in die wahren Längen und Breiten auf dem Sphaeroid geschieht dann für die Längen durch die Division mit dem constanten Divisor \(\alpha\), für die Breiten vermittelst der hier beigefügten Hülfstafel, oder einer andern auf ähnliche Weise besonders construirten, wenn man einen andern Normal-Parallelkreis zu wählen Ursache hat.

Mit Übergehung der beiden ersten auf bekannten Gründen beruhenden Geschäfte füge ich hier noch einiges in Beziehung auf das dritte bei, welches sich auf die Auflösung der Aufgabe reducirt\footnote{Da diese Aufgabe hier wie eine für sich bestehende betrachtet wird, so können ohne Nachtheil einige Buchstaben hier in anderer Bedeutung als oben gebraucht werden.}: aus der in Bogentheilen ausgedrückten
%
\SourceLeaf{292}%
Grösse einer Dreiecksseite \(r\), ihrem Azimuthe \(T\) an dem Anfangspunkte, und der Breite dieses Anfangspunkts \(S\), abzuleiten das Azimuth der Seite an dem andern Endpunkte \(T^{\prime}\pm180^{0}\), die Breite desselben \(S^{\prime}\) und den Längenunterschied beider Punkte \(\lambda\). Da dies nichts weiter ist als die Auflösung eines sphärischen Dreiecks, so verdient diese Aufgabe nur deshalb hier einen Platz, weil die gewöhnlich gebrauchten Formeln hier einiger Umformung bedürfen, wenn man in den Resultaten (nach der Bemerkung im 10 Art.) dieselbe Genauigkeit erreichen will, in welcher \(r\) gegeben ist, ohne mehrziffrige Logarithmen zu Hülfe zu nehmen. Um unter den verschiedenen Auflösungsarten nach jedesmaligem Bedürfniss wählen zu können, setze ich zuvörderst diejenigen hieher, die auf den bekannten elementaren Formeln der sphärischen Trigonometrie beruhen.

Erste Methode
\[
\begin{aligned}
\operatorname{tang}s&=\cos T\operatorname{tang}r\\
\operatorname{tang}\lambda&=\frac{\operatorname{tang}T\sin s}{\cos(S-s)}\\
\operatorname{tang}S^{\prime}&=\cos\lambda\operatorname{tang}(S-s)\\
\sin T^{\prime}&=\frac{\sin T\cos S}{\cos S^{\prime}}
\end{aligned}
\]
\indent Zweite Methode
\[
\begin{aligned}
\operatorname{tang}R&=\frac{\operatorname{tang}S}{\cos T}\\
\operatorname{tang}T^{\prime}&=\frac{\operatorname{tang}T\cos R}{\cos(R-r)}\\
\operatorname{tang}S^{\prime}&=\cos T^{\prime}\operatorname{tang}(R-r)\\
\sin\lambda&=\frac{\sin r\sin T}{\cos S^{\prime}}=\frac{\sin r\sin T^{\prime}}{\cos S}
\end{aligned}
\]
\indent Dritte Methode
\[
\begin{aligned}
\sin(45^{0}+\tfrac{1}{2}S^{\prime})\sin\tfrac{1}{2}(T^{\prime}+\lambda)&=\sin(45^{0}+\tfrac{1}{2}(S+r))\sin\tfrac{1}{2}T\\
\sin(45^{0}+\tfrac{1}{2}S^{\prime})\cos\tfrac{1}{2}(T^{\prime}+\lambda)&=\sin(45^{0}+\tfrac{1}{2}(S-r))\cos\tfrac{1}{2}T\\
\cos(45^{0}+\tfrac{1}{2}S^{\prime})\sin\tfrac{1}{2}(T^{\prime}-\lambda)&=\cos(45^{0}+\tfrac{1}{2}(S+r))\sin\tfrac{1}{2}T\\
\cos(45^{0}+\tfrac{1}{2}S^{\prime})\cos\tfrac{1}{2}(T^{\prime}-\lambda)&=\cos(45^{0}+\tfrac{1}{2}(S-r))\cos\tfrac{1}{2}T
\end{aligned}
\]
\indent In Beziehung auf die Kürze der Rechnung hat die dritte Methode einigen Vorzug vor den beiden andern, während diese im Allgemeinen die Resultate ein wenig schärfer geben können, namentlich \(\lambda\) immer mit völlig genügender Schärfe: \(T^{\prime}\) wird aber, wenn es einem rechten Winkel nahe kommt, durch die erste Methode vergleichungsweise nur ungenau bestimmt. Verlangt man aber alle drei Resultate mit gleichmässiger und, aus dem Gesichtspunkte des 10 Art. betrach%
%
\SourceLeaf{293}%
tet, zureichender Schärfe, so ist zu einer directen strengen Auflösung folgende Umformung am vortheilhaftesten, wobei die beiden ersten Formeln dieselben bleiben wie in der ersten Methode.

Vierte Methode
\[
\begin{aligned}
\operatorname{tang}s&=\cos T\operatorname{tang}r\\
\operatorname{tang}\lambda&=\frac{\operatorname{tang}T\sin s}{\cos(S-s)}\\
\operatorname{tang}t&=\sin T\sin r\operatorname{tang}(S-s)\\
\sin\tau&=\sin T\operatorname{tang}\tfrac{1}{2}r\sin s\\
\sin\sigma&=\operatorname{tang}t\operatorname{tang}\tfrac{1}{2}\lambda\cos(S-s)\\
S^{\prime}&=S-s-\sigma\\
T^{\prime}&=T-t-\tau
\end{aligned}
\]
\indent Diese vierte Methode lässt für die Schärfe nichts zu wünschen übrig; aber die unmittelbar in dieser Form geführte Rechnung erfordert ein etwas beschwerliches Interpoliren bei Bestimmung der kleinen Bögen durch die Logarithmen der Tangenten oder Sinus; man kann jedoch diesem Übelstande leicht ausweichen, indem man die trigonometrischen Functionen in Reihen entwickelt, wodurch man in den Stand gesetzt wird, ohne Nachtheil für die Schärfe, die Rechnungen vermittelst der Logarithmen der Zahlen zu führen. Es wird zureichend sein, von dieser Verwandlung nur die Hauptmomente hieher zu setzen.

Es sei
\[
\begin{aligned}
r\cos T&=s^{0}\\
r\sin T&=v
\end{aligned}
\]
Es wird dann, wenn zur Abkürzung die Grösse des Bogens von einer Secunde in Theilen des Halbmessers oder der Bruch \(\tfrac{\pi}{648000}\) durch \(\rho\) bezeichnet und \(r\) wie eine Grösse erster Ordnung betrachtet wird, bis auf Grössen fünfter Ordnung (ausschliesslich) genau
\[
s=s^{0}(1+\tfrac{1}{3}\rho\rho rr-\tfrac{1}{3}\rho\rho s^{0}s^{0})=s^{0}(1+\tfrac{1}{3}\rho\rho vv)
\]
Setzt man dann ferner
\[
\begin{aligned}
v\operatorname{tang}(S-s)&=t^{0}\\
\frac{v}{\cos(S-s)}&=\lambda^{0}
\end{aligned}
\]
so wird
%
\SourceLeaf{294}%
\[
\begin{aligned}
t&=t^{0}(1-\tfrac{1}{6}\rho\rho rr-\tfrac{1}{3}\rho\rho t^{0}t^{0})\\
\lambda&=\lambda^{0}(1-\tfrac{1}{6}\rho\rho s^{0}s^{0}-\tfrac{1}{3}\rho\rho t^{0}t^{0})\\
\sigma&=\tfrac{1}{2}\rho vt^{0}(1-\tfrac{1}{12}\rho\rho rr-\tfrac{1}{4}\rho\rho s^{0}s^{0}-\tfrac{1}{4}\rho\rho t^{0}t^{0})\\
\tau&=\tfrac{1}{2}\rho vs^{0}(1+\tfrac{5}{12}\rho\rho rr-\tfrac{1}{2}\rho\rho s^{0}s^{0})
\end{aligned}
\]
für \(t\) und \(\lambda\) auf die fünfte, für \(\sigma\) und \(\tau\) auf die sechste Ordnung (ausschl.) genau. Noch bequemer und eben so genau ist es, hiebei sogleich die Logarithmen zu gebrauchen, wodurch die Formeln, wenn man zur Abkürzung das Product der Grösse \(\tfrac{1}{12}\rho\rho\) in den Modulus der briggischen Logarithmen mit \(\mu\) bezeichnet, folgende Gestalt erhalten:
\[
\begin{aligned}
\log s&=\log s^{0}+4\mu rr-4\mu s^{0}s^{0}\\
\log t&=\log t^{0}-2\mu rr-4\mu t^{0}t^{0}\\
\log\lambda&=\log\lambda^{0}-2\mu s^{0}s^{0}-4\mu t^{0}t^{0}\\
\log\sigma&=\log\tfrac{1}{2}\rho vt^{0}-\mu rr-3\mu s^{0}s^{0}-3\mu t^{0}t^{0}\\
\log\tau&=\log\tfrac{1}{2}\rho vs^{0}+5\mu rr-6\mu s^{0}s^{0}
\end{aligned}
\]
\indent Diese fünf Formeln in Verbindung mit den vorhergehenden für \(s^{0},t^{0},\lambda^{0}\) bilden eine fünfte Auflösungsart, deren eigenthümliches es ist, dass genäherte Werthe der Grössen \(s,t,\lambda,\sigma,\tau\) durch kleine sehr leicht zu berechnende an den Logarithmen anzubringende Correctionen zu scharfen erhoben werden. Die hiebei vorkommenden constanten Logarithmen sind
\[
\begin{aligned}
\log\rho&=4{,}6855748668&&(-10)\\
\log\tfrac{1}{2}\rho&=4{,}3845448712&&(-10)\\
\log\mu&=7{,}9297527989&&(-20)
\end{aligned}
\]
oder wenn jene Correctionen sofort als Einheiten der siebenten Decimale erscheinen sollen
\[
\log\mu=4{,}9297527989\qquad(-10)
\]
von welchen Logarithmen jedoch hier nur die ersten Ziffern zur Anwendung kommen.
\Article{17}
Viel einfacher lassen sich aber die Relationen zwischen den Grössen \(r,S,S^{\prime},T,T^{\prime},\lambda\) ausdrücken, wenn man von dem Mittel der beiden Breiten
%
\SourceLeaf{295}%
und der beiden Azimuthe ausgeht. Schreiben wir
\[
\tfrac{1}{2}(S+S^{\prime})=B,\quad\tfrac{1}{2}(T+T^{\prime})=A,\quad S-S^{\prime}=b,\quad T-T^{\prime}=a
\]
so haben wir zuvörderst die Formeln
\[
\begin{aligned}
\sin\tfrac{1}{2}r\sin A&=\sin\tfrac{1}{2}\lambda\cos B\\
\sin\tfrac{1}{2}r\cos A&=\cos\tfrac{1}{2}\lambda\sin\tfrac{1}{2}b\\
\cos\tfrac{1}{2}r\sin\tfrac{1}{2}a&=\sin\tfrac{1}{2}\lambda\sin B\\
\cos\tfrac{1}{2}r\cos\tfrac{1}{2}a&=\cos\tfrac{1}{2}\lambda\cos\tfrac{1}{2}b
\end{aligned}
\]
wonach man also, wenn \(A,B,r\) als gegeben betrachtet werden, \(a\) und \(\lambda\) durch die Formeln
\[
\begin{aligned}
\sin A\operatorname{tang}B\operatorname{tang}\tfrac{1}{2}r&=\sin\tfrac{1}{2}a\\
\frac{\sin A\sin\tfrac{1}{2}r}{\cos B}&=\sin\tfrac{1}{2}\lambda
\end{aligned}
\]
und sodann \(b\) aus
\[
\frac{\cos A\operatorname{tang}\tfrac{1}{2}r}{\cos\tfrac{1}{2}a}=\operatorname{tang}\tfrac{1}{2}b
\]
oder
\[
\frac{\cos A\sin\tfrac{1}{2}r}{\cos\tfrac{1}{2}\lambda}=\sin\tfrac{1}{2}b
\]
bestimmt. Anstatt dieser Formeln wird man aber, wegen der Kleinheit von \(r,a,\lambda,b\), lieber die folgenden anwenden, welche viel bequemer, und bis auf die fünfte Ordnung (ausschl.) genau sind:
\[
\begin{aligned}
a^{0}&=r\sin A\operatorname{tang}B\\
\lambda^{0}&=\frac{r\sin A}{\cos B}\\
b^{0}&=r\cos A\\
\log a&=\log a^{0}+\mu rr+\tfrac{1}{2}\mu a^{0}a^{0}\\
\log\lambda&=\log\lambda^{0}-\tfrac{1}{2}\mu rr+\tfrac{1}{2}\mu\lambda^{0}\lambda^{0}\\
\log b&=\log b^{0}+\tfrac{1}{2}\mu a^{0}a^{0}+\mu\lambda^{0}\lambda^{0}
\end{aligned}
\]
wo, wie man sieht, die dritte Correction der Summe der ersten und der doppelten zweiten gleich ist.

Für unsere Aufgabe geben zwar diese Formeln keine directe Auflösung: indessen kann man sie als Controlle oder als concentrirte übersichtliche Inhaltswiederholung der directen Auflösung gebrauchen. Wer aber in numerischen Rechnungen einige Gewandtheit besitzt, wird sie auch leicht zu einer indirecten Auflösung benutzen können, und dieser, zumal wo anderer Zwecke wegen eine grob genäherte schon vorangegangen ist, wegen ihrer Bequemlichkeit und Schärfe vor allen andern Auflösungen den Vorzug geben.
\par\medskip\centerline{\rule{.25\textwidth}{.3pt}}
%
\clearpage
\SourceLeaf{296}
\pdfbookmark[0]{Tafeln.}{orig-geodaesie1-tafeln}\hypertarget{orig-geodaesie1-tafeln}{}\zlabel{orig-geodaesie1-tafeln}
\thispagestyle{empty}
\vspace*{.32\textheight}
\begin{center}\Large TAFELN.\end{center}
\clearpage
%
\clearpage
\SourceLeaf{298}
\begingroup
\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{3pt}
\GaussNewcommand{\arraystretch}{1.08}
\begin{center}
\begin{tabular}{|r|r|r|r||r|r|r|r|}
\hline
\(Q+q\)&\(P+p\)&\(\log m\)&\(k\)&\(Q+q\)&\(P+p\)&\(\log m\)&\(k\)\\
&&\(+\)&&&&\(+\)&\\\hline
\(46^{\circ}\;40^{\prime}\)&\(46^{\circ}\;41^{\prime}\;24^{\prime\prime}74900\)&10559&\(7^{\prime\prime}141\)&\(47^{\circ}\;30^{\prime}\)&\(47^{\circ}\;31^{\prime}\;31^{\prime\prime}34250\)&6759&\(5^{\prime\prime}313\)\\
\(41\)&\(42\;24.88515\)&10472&7.101&\(31\)&\(32\;31.46992\)&6694&5.279\\
\(42\)&\(43\;25.02112\)&10385&7.062&\(32\)&\(33\;31.59717\)&6630&5.245\\
\(43\)&\(44\;25.15692\)&10299&7.024&\(33\)&\(34\;31.72424\)&6566&5.211\\
\(44\)&\(45\;25.29255\)&10213&6.985&\(34\)&\(35\;31.85113\)&6502&5.178\\
\(45\)&\(46\;25.42799\)&10128&6.946&\(35\)&\(36\;31.97785\)&6439&5.144\\
\hline
\end{tabular}
\end{center}
\endgroup
%
\clearpage
\SourceLeaf{299}
\begingroup
\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{3pt}
\GaussNewcommand{\arraystretch}{1.08}
\begin{center}
\begin{tabular}{|r|r|r|r||r|r|r|r|}
\hline
\(Q+q\)&\(P+p\)&\(\log m\)&\(k\)&\(Q+q\)&\(P+p\)&\(\log m\)&\(k\)\\
&&\(+\)&&&&\(+\)&\\\hline
\(48^{\circ}\;20^{\prime}\)&\(48^{\circ}\;21^{\prime}\;37^{\prime\prime}49973\)&3998&\(3^{\prime\prime}749\)&\(49^{\circ}\;10^{\prime}\)&\(49^{\circ}\;11^{\prime}\;43^{\prime\prime}22141\)&2112&\(2^{\prime\prime}454\)\\
\(21\)&\(22\;37.61843\)&3952&3.721&\(11\)&\(12\;43.33141\)&2082&2.431\\
\(22\)&\(23\;37.73695\)&3907&3.692&\(12\)&\(13\;43.44123\)&2052&2.408\\
\(23\)&\(24\;37.85530\)&3862&3.664&\(13\)&\(14\;43.55088\)&2023&2.385\\
\(24\)&\(25\;37.97348\)&3817&3.636&\(14\)&\(15\;43.66036\)&1994&2.362\\
\(25\)&\(26\;38.09148\)&3773&3.608&\(15\)&\(16\;43.76967\)&1965&2.339\\
\hline
\end{tabular}
\end{center}
\endgroup
%
\clearpage
\SourceLeaf{300}
\begingroup
\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{3pt}
\GaussNewcommand{\arraystretch}{1.08}
\begin{center}
\begin{tabular}{|r|r|r|r||r|r|r|r|}
\hline
\(Q+q\)&\(P+p\)&\(\log m\)&\(k\)&\(Q+q\)&\(P+p\)&\(\log m\)&\(k\)\\
&&\(+\)&&&&\(+\)&\\\hline
\(50^{\circ}\;0^{\prime}\)&\(50^{\circ}\;1^{\prime}\;48^{\prime\prime}50876\)&936&\(1^{\prime\prime}429\)&\(50^{\circ}\;50^{\prime}\)&\(50^{\circ}\;51^{\prime}\;53^{\prime\prime}36348\)&305&\(0^{\prime\prime}678\)\\
\(1\)&\(2\;48.61009\)&919&1.412&\(51\)&\(52\;53.45618\)&297&0.666\\
\(2\)&\(3\;48.71124\)&902&1.394&\(52\)&\(53\;53.54870\)&289&0.654\\
\(3\)&\(4\;48.81222\)&885&1.377&\(53\)&\(54\;53.64105\)&281&0.642\\
\(4\)&\(5\;48.91303\)&868&1.359&\(54\)&\(55\;53.73323\)&273&0.630\\
\(5\)&\(6\;49.01367\)&852&1.342&\(55\)&\(56\;53.82524\)&265&0.618\\
\hline
\end{tabular}
\end{center}
\endgroup
%
\clearpage
\SourceLeaf{301}
\begingroup
\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{3pt}
\GaussNewcommand{\arraystretch}{1.08}
\begin{center}
\begin{tabular}{|r|r|r|r||r|r|r|r|}
\hline
\(Q+q\)&\(P+p\)&\(\log m\)&\(k\)&\(Q+q\)&\(P+p\)&\(\log m\)&\(k\)\\
&&\(+\)&&&&\(+\)&\\\hline
\(51^{\circ}\;40^{\prime}\)&\(51^{\circ}\;41^{\prime}\;57^{\prime\prime}78777\)&50&\(0^{\prime\prime}202\)&\(52^{\circ}\;30^{\prime}\)&\(52^{\circ}\;32^{\prime}\;1^{\prime\prime}78428\)&0&\(0^{\prime\prime}006\)\\
\(41\)&\(42\;57.87188\)&47&0.196&\(31\)&\(33\;1.85986\)&&0.005\\
\(42\)&\(43\;57.95582\)&45&0.189&\(32\)&\(34\;1.93528\)&&0.004\\
\(43\)&\(44\;58.03959\)&43&0.183&\(33\)&\(35\;2.01053\)&&0.003\\
\(44\)&\(45\;58.12319\)&40&0.176&\(34\)&\(36\;2.08561\)&&0.002\\
\(45\)&\(46\;58.20662\)&38&0.170&\(35\)&\(37\;2.16052\)&&0.001\\
\hline
\end{tabular}
\end{center}
\endgroup
%
\clearpage
\SourceLeaf{302}
\begingroup
\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{3pt}
\GaussNewcommand{\arraystretch}{1.08}
\begin{center}
\begin{tabular}{|r|r|r|r||r|r|r|r|}
\hline
\(Q+q\)&\(P+p\)&\(\log m\)&\(k\)&\(Q+q\)&\(P+p\)&\(\log m\)&\(k\)\\
&&\(-\)&&&&\(-\)&\\\hline
\(53^{\circ}\;20^{\prime}\)&\(53^{\circ}\;22^{\prime}\;5^{\prime\prime}35616\)&15&\(0^{\prime\prime}091\)&\(54^{\circ}\;10^{\prime}\)&\(54^{\circ}\;12^{\prime}\;8^{\prime\prime}50704\)&169&\(0^{\prime\prime}460\)\\
\(21\)&\(23\;5.42329\)&16&0.095&\(11\)&\(13\;8.56579\)&175&0.471\\
\(22\)&\(24\;5.49025\)&17&0.100&\(12\)&\(14\;8.62438\)&180&0.481\\
\(23\)&\(25\;5.55705\)&18&0.105&\(13\)&\(15\;8.68279\)&186&0.492\\
\(24\)&\(26\;5.62367\)&20&0.110&\(14\)&\(16\;8.74104\)&192&0.502\\
\(25\)&\(27\;5.69013\)&21&0.115&\(15\)&\(17\;8.79913\)&199&0.513\\
\hline
\end{tabular}
\end{center}
\endgroup
%
\clearpage
\SourceLeaf{303}
\begingroup
\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{3pt}
\GaussNewcommand{\arraystretch}{1.08}
\begin{center}
\begin{tabular}{|r|r|r|r||r|r|r|r|}
\hline
\(Q+q\)&\(P+p\)&\(\log m\)&\(k\)&\(Q+q\)&\(P+p\)&\(\log m\)&\(k\)\\
&&\(-\)&&&&\(-\)&\\\hline
\(55^{\circ}\;0^{\prime}\)&\(55^{\circ}\;2^{\prime}\;11^{\prime\prime}24102\)&638&\(1^{\prime\prime}118\)&\(55^{\circ}\;50^{\prime}\)&\(55^{\circ}\;52^{\prime}\;13^{\prime\prime}56267\)&1598&\(2^{\prime\prime}068\)\\
\(1\)&\(3\;11.29148\)&651&1.134&\(51\)&\(53\;13.60493\)&1624&2.090\\
\(2\)&\(4\;11.34177\)&665&1.151&\(52\)&\(54\;13.64703\)&1650&2.112\\
\(3\)&\(5\;11.39190\)&680&1.167&\(53\)&\(55\;13.68896\)&1676&2.134\\
\(4\)&\(6\;11.44186\)&694&1.184&\(54\)&\(56\;13.73074\)&1702&2.157\\
\(5\)&\(7\;11.49166\)&709&1.200&\(55\)&\(57\;13.77235\)&1728&2.179\\
\hline
\end{tabular}
\end{center}
\endgroup
%
\clearpage
\SourceLeaf{304}
\begingroup
\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{3pt}
\GaussNewcommand{\arraystretch}{1.08}
\begin{center}
\begin{tabular}{|r|r|r|r||r|r|r|r|}
\hline
\(Q+q\)&\(P+p\)&\(\log m\)&\(k\)&\(Q+q\)&\(P+p\)&\(\log m\)&\(k\)\\
&&\(-\)&&&&\(-\)&\\\hline
\(56^{\circ}\;40^{\prime}\)&\(56^{\circ}\;42^{\prime}\;15^{\prime\prime}47703\)&3231&\(3^{\prime\prime}314\)&\(57^{\circ}\;30^{\prime}\)&\(57^{\circ}\;32^{\prime}\;16^{\prime\prime}98962\)&5719&\(4^{\prime\prime}859\)\\
\(41\)&\(43\;15.51120\)&3272&3.342&\(31\)&\(33\;17.01581\)&5778&4.893\\
\(42\)&\(44\;15.54521\)&3313&3.370&\(32\)&\(34\;17.04185\)&5839&4.927\\
\(43\)&\(45\;15.57906\)&3355&3.398&\(33\)&\(35\;17.06772\)&5899&4.962\\
\(44\)&\(46\;15.61275\)&3396&3.426&\(34\)&\(36\;17.09344\)&5960&4.996\\
\(45\)&\(47\;15.64627\)&3439&3.455&\(35\)&\(37\;17.11900\)&6021&5.030\\
\hline
\end{tabular}
\end{center}
\endgroup
%
\clearpage
\SourceLeaf{305}
\begingroup
\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{3pt}
\GaussNewcommand{\arraystretch}{1.08}
\begin{center}
\begin{tabular}{|r|r|r|r||r|r|r|r|}
\hline
\(Q+q\)&\(P+p\)&\(\log m\)&\(k\)&\(Q+q\)&\(P+p\)&\(\log m\)&\(k\)\\
&&\(-\)&&&&\(-\)&\\\hline
\(58^{\circ}\;20^{\prime}\)&\(58^{\circ}\;22^{\prime}\;18^{\prime\prime}10641\)&9246&\(6^{\prime\prime}710\)&\(58^{\circ}\;30^{\prime}\)&\(58^{\circ}\;32^{\prime}\;18^{\prime\prime}28283\)&10092&\(7^{\prime\prime}117\)\\
\(21\)&\(23\;18.12475\)&9328&6.750&\(31\)&\(33\;18.29962\)&10180&7.158\\
\(22\)&\(24\;18.14293\)&9411&6.790&\(32\)&\(34\;18.31625\)&10268&7.200\\
\(23\)&\(25\;18.16097\)&9495&6.830&\(33\)&\(35\;18.33272\)&10356&7.241\\
\(24\)&\(26\;18.17884\)&9578&6.871&\(34\)&\(36\;18.34905\)&10445&7.283\\
\(25\)&\(27\;18.19656\)&9663&6.912&\(35\)&\(37\;18.36521\)&10535&7.325\\
\(26\)&\(28\;18.21412\)&9748&6.952&\(36\)&\(38\;18.38123\)&10625&7.367\\
\(27\)&\(29\;18.23153\)&9833&6.993&\(37\)&\(39\;18.39708\)&10715&7.409\\
\(28\)&\(30\;18.24879\)&9919&7.034&\(38\)&\(40\;18.41279\)&10806&7.451\\
\(29\)&\(31\;18.26588\)&10006&7.075&\(39\)&\(41\;18.42833\)&10898&7.484\\
\(30\)&\(32\;18.28283\)&10092&7.117&\(40\)&\(42\;18.44373\)&10990&7.536\\
\hline
\end{tabular}
\end{center}
\endgroup
%
\clearpage
\SourceLeaf{306}
\thispagestyle{empty}
\pdfbookmark[0]{Untersuchungen über Gegenstände der höhern Geodaesie. Zweite Abhandlung}{orig-geodaesie2}\hypertarget{orig-geodaesie2}{}\zlabel{orig-geodaesie2}
\vspace*{.3in}
\begin{center}
{\large UNTERSUCHUNGEN}\par\bigskip
ÜBER\par\bigskip
{\Large GEGENSTÄNDE DER HÖHERN GEODAESIE}\par\vspace{25pt}
ZWEITE ABHANDLUNG\par\vspace{35pt}
VON\par\vspace{35pt}
{\large CARL FRIEDRICH GAUSS}\par\vspace{35pt}
{\small DER KÖNIGL. SOCIETÄT ÜBERREICHT MDCCCXLVI SEPT. I.}
\end{center}
\vfill
\begin{center}
\rule{.8\linewidth}{.3pt}\par\smallskip
Abhandlungen der Königl. Gesellschaft der Wissenschaften zu Göttingen. Band III.\par
Göttingen 1847.\par\smallskip
\rule{.8\linewidth}{.3pt}
\end{center}
\clearpage
%
\SourceLeaf{308}
\fancyhead[L]{\small UNTERSUCHUNGEN ÜBER GEGENSTÄNDE DER HÖHERN GEODAESIE}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{orig-geodaesie2-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\begin{center}
UNTERSUCHUNGEN\par\bigskip
ÜBER\par\bigskip
{\large GEGENSTÄNDE DER HÖHERN GEODAESIE.}\par\medskip
\rule{.65in}{.3pt}
\end{center}
\noindent\hspace*{\parindent}Die Aufgabe, aus der Grösse der Seite eines Dreiecks auf der Erdoberfläche, dem Azimuthe an dem einen Endpunkte, und der geographischen Breite dieses Endpunkts abzuleiten das Azimuth an dem andern Endpunkte, dessen Breite und den Längenunterschied beider Punkte, gehört zu den Hauptgeschäften der höhern Geodäsie. Für den Fall der Kugelfläche ist der Zusammenhang zwischen jenen sechs Grössen am Schluss der ersten Abhandlung in der einfachsten und zur schärfsten Rechnung geeigneten Form aufgestellt, welche auch leicht zu einer bequemen Auflösung der Aufgabe selbst benutzt werden kann. Es wird dadurch das Verlangen nach dem Besitz einer analogen unmittelbar für die Ellipsoidfläche gültigen Auflösungsart erweckt, und der Zweck der gegenwärtigen Abhandlung ist, eine solche zu entwickeln. Vorher soll jedoch erst die Auflösung für den Fall der Kugelfläche in ein noch helleres Licht gestellt werden. Des bequemern Zurückweisens wegen lasse ich die Zahlenbezeichnung der Artikel sich an die erste Abhandlung anschliessen.

\Article{18}
Um den Grad der Genauigkeit, welcher durch die Formeln des 17. Art. erreicht wird, besser beurtheilen zu können, werden noch die Glieder der nächstfolgenden Ordnung entwickelt werden müssen; es ist jedoch wohl der Mühe
%
\SourceLeaf{309}%
werth, das Verfahren anzugeben, nach welchem diese Entwicklung beliebig weit getrieben werden kann.

Ich erlaube mir an den dort gebrauchten Bezeichnungen einige Abänderungen, theils des bequemern Drucks wegen, theils um den verschiedenen Bezeichnungen in den einzelnen Theilen der gegenwärtigen Abhandlung etwas mehr Symmetrie geben zu können. Zunächst bedeute hier
\begin{list}{}{\setlength{\leftmargin}{1.4em}\setlength{\itemindent}{-1.4em}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}}
\item \(r\) die Entfernung der beiden Punkte von einander, den Halbmesser der Kugel als Einheit angenommen.
\item \(B+\frac12b\) und \(B-\frac12b\) die Breite am ersten und zweiten Endpunkte von \(r\).
\item \(T+\frac12t\) und \(T-\frac12t\pm180^{0}\) das Azimuth des zweiten und ersten Endpunkts resp. vom ersten und zweiten aus.
\item \(l\) den Längenunterschied.
\end{list}
\noindent Es wird angenommen, dass das Azimuth von Süden nach Westen zu gezählt und \(l\) als positiv betrachtet wird, wenn der zweite Punkt westlicher liegt als der erste.

Es soll ferner gesetzt werden
\[
\begin{aligned}
\beta&=r\cos T\\
\tau&=r\sin T\mathord{.}\operatorname{tang}B\\
\lambda&=\frac{r\sin T}{\cos B}
\end{aligned}
\]
welche Grössen dasselbe ausdrücken, was im 17. Art. mit \(b^{0},a^{0},\lambda^{0}\) bezeichnet war, nemlich die bis auf die dritte Ordnung (ausschliesslich) genauen Werthe von \(b,t,l\), und zwischen denen die Gleichung
\[
rr+\tau\tau=\beta\beta+\lambda\lambda
\]
Statt findet. Die Ordnungen werden hier immer so verstanden, dass \(r\) wie eine Grösse erster Ordnung betrachtet wird.

\indent Zur Abkürzung wird noch geschrieben
\[
\begin{aligned}
\frac{2\operatorname{tang}\frac12r}{r}&=m\\
\frac{2\sin\frac12r}{r}&=n
\end{aligned}
\]
Zu der beabsichtigten Entwicklung gelangen wir am leichtesten durch Benutzung der Umwandlung der Formel
\[
x=\sin y
\]
%
\SourceLeaf{310}%
in die Reihe
\[
\log y=\log x+\tfrac16xx+\tfrac{11}{180}x^4+\tfrac{191}{5670}x^6+\tfrac{2497}{113400}x^8+\text{u.\,s.\,w.}
\]
welche man leicht aus der bekannten
\[
y=x(1+\tfrac16xx+\tfrac3{40}x^4+\tfrac5{112}x^6+\tfrac{35}{1152}x^8+\text{u.\,s.\,w.})
\]
ableitet. Wendet man dieselbe zuvörderst an auf die Gleichung
\[
\operatorname{tang}B\mathord{.}\sin T\mathord{.}\operatorname{tang}\tfrac12r=\sin\tfrac12t
\]
oder
\[
\tfrac12m\tau=\sin\tfrac12t
\]
indem man \(x=\frac12m\tau\), \(y=\frac12t\) setzt, so wird (I)
\[
\begin{aligned}
\log t={}&\log\tau+\log m+\tfrac1{24}mm\tau\tau+\tfrac{11}{2880}m^4\tau^4\\
&+\tfrac{191}{362880}m^6\tau^6+\tfrac{2497}{29030400}m^8\tau^8+\text{u.\,s.\,w.}
\end{aligned}
\]

\indent Eben so, aus der Anwendung auf die Gleichung
\[
\frac{\sin T\sin\frac12r}{\cos B}=\sin\tfrac12l
\]
oder
\[
\tfrac12n\lambda=\sin\tfrac12l
\]
ergibt sich (II)
\[
\begin{aligned}
\log l={}&\log\lambda+\log n+\tfrac1{24}nn\lambda\lambda+\tfrac{11}{2880}n^4\lambda^4\\
&+\tfrac{191}{362880}n^6\lambda^6+\tfrac{2497}{29030400}n^8\lambda^8+\text{u.\,s.\,w.}
\end{aligned}
\]

\indent Die dritte Anwendung wird gemacht auf die Gleichung
\[
\frac{\cos B\operatorname{tang}\frac12l}{\operatorname{tang}T}=\sin\tfrac12b
\]
nachdem derselben vermöge der Substitutionen
\[
\begin{aligned}
\operatorname{tang}\tfrac12l&=\frac{n\lambda}{2\BareRoot{(1-\frac14nn\lambda\lambda)}}\\
\frac{\cos B}{\operatorname{tang}T}&=\frac\beta\lambda
\end{aligned}
\]
folgende Gestalt gegeben ist
\[
\frac{n\beta}{2\BareRoot{(1-\frac14nn\lambda\lambda)}}=\sin\tfrac12b
\]
Es ergibt sich dann (III)
%
\SourceLeaf{311}
\[
\begin{aligned}
\log b={}&\log\beta+\log n+\tfrac18nn\lambda\lambda+\tfrac1{64}n^4\lambda^4+\tfrac1{384}n^6\lambda^6+\tfrac1{2048}n^8\lambda^8+\text{u.\,s.\,w.}\\
&+\tfrac1{24}\beta\beta(nn+\tfrac14n^4\lambda\lambda+\tfrac1{16}n^6\lambda^4+\tfrac1{64}n^8\lambda^6+\text{u.\,s.\,w.})\\
&+\tfrac{11}{2880}\beta^4(n^4+\tfrac12n^6\lambda\lambda+\tfrac3{16}n^8\lambda^4+\text{u.\,s.\,w.})\\
&+\tfrac{191}{362880}\beta^6(n^6+\tfrac34n^8\lambda\lambda+\text{u.\,s.\,w.})\\
&+\tfrac{2497}{29030400}\beta^8(n^8+\text{u.\,s.\,w.})\\
&+\text{u.\,s.\,w.}
\end{aligned}
\]
oder, indem man die Glieder gleicher Ordnung zusammenfasst,
\[
\begin{aligned}
\log b={}&\log\beta+\log n\\
&+\tfrac1{24}nn(\beta\beta+3\lambda\lambda)\\
&+\tfrac1{2880}n^4(11\beta^4+30\beta\beta\lambda\lambda+45\lambda^4)\\
&+\tfrac1{362880}n^6(191\beta^6+693\beta^4\lambda\lambda+945\beta\beta\lambda^4+945\lambda^6)\\
&+\tfrac1{29030400}n^8(2497\beta^8+11460\beta^6\lambda\lambda+20790\beta^4\lambda^4\\
&\qquad\qquad+18900\beta\beta\lambda^6+14175\lambda^8)\\
&+\text{u.\,s.\,w.}
\end{aligned}
\]

\indent Um die Gleichungen I, II, III in eine ganz entwickelte Gestalt zu bringen, wird man in denselben noch substituiren
\[
\begin{aligned}
\log m&=\tfrac1{12}rr+\tfrac7{1440}r^4+\tfrac{31}{90720}r^6+\tfrac{127}{4838400}r^8+\text{u.\,s.\,w.}\\
mm&=1+\tfrac16rr+\tfrac{17}{720}r^4+\tfrac{31}{10080}r^6+\text{u.\,s.\,w.}\\
m^4&=1+\tfrac13rr+\tfrac3{40}r^4+\text{u.\,s.\,w.}\\
m^6&=1+\tfrac12rr+\text{u.\,s.\,w.}\\
&\text{u.\,s.\,w.}\\
\log n&=-\tfrac1{24}rr-\tfrac1{2880}r^4-\tfrac1{181440}r^6-\tfrac1{9676800}r^8-\text{u.\,s.\,w.}\\
nn&=1-\tfrac1{12}rr+\tfrac1{360}r^4-\tfrac1{20160}r^6+\text{u.\,s.\,w.}\\
n^4&=1-\tfrac16rr+\tfrac1{80}r^4-\text{u.\,s.\,w.}\\
n^6&=1-\tfrac14rr+\text{u.\,s.\,w.}\\
&\text{u.\,s.\,w.}
\end{aligned}
\]

\indent Wir erhalten demnach für die Logarithmen von \(t,l,b\), oder vielmehr für die Unterschiede dieser Logarithmen von den genäherten Werthen \(\log\tau,\log\lambda,\log\beta\), zusammengesetzte Reihen; welche fortschreiten
\begin{list}{}{\setlength{\leftmargin}{1.4em}\setlength{\itemindent}{0pt}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}}
\item für \(\log t\) nach den geraden Potenzen von \(\tau\) und \(r\), und deren Producten,
\item für \(\log l\) eben so nach \(\lambda\) und \(r\),
\item für \(\log b\) nach \(\beta,\lambda\) und \(r\),
\end{list}
%
\SourceLeaf{312}%
und die beigebrachten Zahlen enthalten diese Entwicklung bis zu den Grössen der achten Ordnung (einschl.), daher \(t,l,b\) selbst dadurch bis zu den Grössen der neunten Ordnung einschliesslich, oder der eilften Ordnung ausschliesslich bestimmt werden.

Die Entwicklung von \(\log b\) kann auch auf eine andere Art, nemlich nach den Potenzen von \(\beta,\tau\) und \(r\) geschehen. Setzt man
\[
z=\operatorname{tang}y
\]
so wird
\[
y=z-\tfrac13z^3+\tfrac15z^5-\tfrac17z^7+\tfrac19z^9-\text{u.\,s.\,w.}
\]
und hieraus
\[
\log y=\log z-\tfrac13zz+\tfrac{13}{90}z^4-\tfrac{251}{2835}z^6+\tfrac{3551}{56700}z^8-\text{u.\,s.\,w.}
\]
Wendet man diese Reihe an auf die Gleichung
\[
\operatorname{tang}\tfrac12b=\frac{\operatorname{tang}\frac12t}{\operatorname{tang}B\mathord{.}\operatorname{tang}T}
\]
nachdem man derselben vermöge der Substitutionen
\[
\begin{aligned}
\operatorname{tang}B\mathord{.}\operatorname{tang}T&=\frac\tau\beta\\
\operatorname{tang}\tfrac12t&=\frac{m\tau}{2\BareRoot{(1-\frac14mm\tau\tau)}}
\end{aligned}
\]
folgende Gestalt gegeben hat
\[
\frac{\beta m}{2\BareRoot{(1-\frac14mm\tau\tau)}}=\operatorname{tang}\tfrac12b
\]
so ergibt sich
\[
\begin{aligned}
\log b={}&\log\beta+\log m+\tfrac18mm\tau\tau+\tfrac1{64}m^4\tau^4+\tfrac1{384}m^6\tau^6+\tfrac1{2048}m^8\tau^8+\text{u.\,s.\,w.}\\
&-\tfrac1{12}\beta\beta(mm+\tfrac14m^4\tau\tau+\tfrac1{16}m^6\tau^4+\tfrac1{64}m^8\tau^6+\text{u.\,s.\,w.})\\
&+\tfrac{13}{1440}\beta^4(m^4+\tfrac12m^6\tau\tau+\tfrac3{16}m^8\tau^4+\text{u.\,s.\,w.})\\
&-\tfrac{251}{181440}\beta^6(m^6+\tfrac34m^8\tau\tau+\text{u.\,s.\,w.})\\
&+\tfrac{3551}{14515200}\beta^8(m^8+\text{u.\,s.\,w.})\\
&+\text{u.\,s.\,w.}
\end{aligned}
\]
oder, indem man die Glieder gleicher Ordnung zusammenfasst,
%
\SourceLeaf{313}
\[
\begin{aligned}
\log b={}&\log\beta+\log m\\
&-\tfrac1{24}mm(2\beta\beta-3\tau\tau)\\
&+\tfrac1{2880}m^4(26\beta^4-60\beta\beta\tau\tau+45\tau^4)\\
&-\tfrac1{362880}m^6(502\beta^6-1638\beta^4\tau\tau+1890\beta\beta\tau^4-945\tau^6)\\
&+\tfrac1{29030400}m^8(7102\beta^8-30120\beta^6\tau\tau+49140\beta^4\tau^4\\
&\qquad\qquad-37800\beta\beta\tau^6+14175\tau^8)\\
&-\text{u.\,s.\,w.}
\end{aligned}
\]

\indent Durch Substitution der oben gegebenen Werthe von \(\log m,mm,m^4\) u.\,s.\,w. erhält man hieraus die gesuchte Reihe, welche sich übrigens auch aus der erstern nach \(\beta,\lambda,r\) fortschreitenden unmittelbar ableiten lässt, indem man \(rr-\beta\beta-\tau\tau\) für \(\lambda\lambda\) substituirt.

\Article{19}
Für unsern Zweck reicht es hin, die Formeln nur bis zur vierten Ordnung (einschl.) genau aufzustellen, nemlich
\[
\begin{aligned}
\log t={}&\log\tau+\tfrac1{24}(2rr+\tau\tau)+\tfrac1{2880}(14r^4+20rr\tau\tau+11\tau^4)\\
\log l={}&\log\lambda-\tfrac1{24}(rr-\lambda\lambda)-\tfrac1{2880}(r^4+10rr\lambda\lambda-11\lambda^4)\\
\log b={}&\log\beta-\tfrac1{24}(rr-\beta\beta-3\lambda\lambda)\\
&-\tfrac1{2880}(r^4+10rr\beta\beta+30rr\lambda\lambda-11\beta^4-30\beta\beta\lambda\lambda-45\lambda^4)
\end{aligned}
\]
Anstatt der letzten Formel kann man auch eine der folgenden gebrauchen:
\[
\begin{aligned}
\log b={}&\log\beta+\tfrac1{24}(2rr-2\beta\beta+3\tau\tau)\\
&+\tfrac1{2880}(14r^4-40rr\beta\beta+60rr\tau\tau+26\beta^4-60\beta\beta\tau\tau+45\tau^4)\\
\log b={}&\log\beta+\tfrac1{24}(2\lambda\lambda+\tau\tau)\\
&-\tfrac1{2880}(12\beta\beta\lambda\lambda-12\beta\beta\tau\tau-14\lambda^4-32\lambda\lambda\tau\tau+\tau^4)\\
\log b={}&\log\beta+\tfrac1{24}(2\lambda\lambda+\tau\tau)\\
&-\tfrac1{2880}(12rr\lambda\lambda-12rr\tau\tau-26\lambda^4-8\lambda\lambda\tau\tau-11\tau^4)
\end{aligned}
\]
In allen diesen Formeln sind \(r,\beta,\lambda,\tau,b,l,t\) als in Theilen des Halbmessers ausgedrückt und die Logarithmen als hyperbolische zu verstehen. Sollen dagegen jene sieben Grössen in Bogensecunden ausgedrückt und die Logarithmen die briggischen sein, so erleiden die Formeln weiter keine Veränderung, als dass der gemeinschaftliche Zahlencoëfficient der Glieder zweiter Ordnung \(\frac1{24}\) in \(\frac12\mu\), und der gemeinschaftliche Zahlencoëfficient der Glieder vierter Ordnung \(\frac1{2880}\) in \(\nu\) verwandelt werden muss, wo \(\mu,\nu\) die Producte der Grössen \(\frac1{12}\rho\rho\) und \(\frac1{2880}\rho^4\)
%
\SourceLeaf{314}%
in den Modulus der briggischen Logarithmen bezeichnen, \(\rho\) in der im Art. 16 angegebenen Bedeutung genommen (und damit auch \(\mu\)). Man hat für diese constanten Factoren
\[
\begin{aligned}
\log\mu&=7.9297527989\,(-20)\\
\log\nu&=4.9206912908\,(-30)
\end{aligned}
\]

\indent Bis zu den Gliedern zweiter Ordnung stimmen diese Resultate mit den im 17. Art. gegebenen überein. Der Zweck der vorstehenden weitern Entwicklung war nur, klar hervortreten zu lassen, dass selbst zur schärfsten Rechnung die Glieder zweiter Ordnung völlig zureichen: in der That kommt in dem ganzen Hannoverschen Dreieckssysteme kein Fall vor, wo die Glieder vierter Ordnung den Betrag von zwei Einheiten der zehnten Decimale erreichten, und nur ein Paar Fälle, wo sie \textit{Eine} Einheit der zehnten Decimale überschreiten.

\Article{20}
Wenn unsere Formeln. welche nicht von der Breite und dem Azimuth an dem einen Orte, sondern von dem Mittelwerthe dieser Grössen an den beiden Örtern ausgehen, zur Auflösung der zu Anfang dieser Abhandlung aufgeführten Aufgabe benutzt werden sollen, so wird diess auf eine indirecte Art, oder richtiger durch stufenweise beliebig weit getriebene Annäherung geschehen müssen. Der Gang der Arbeit besteht darin, dass man von irgend einem genäherten Werthe von \(T\) ausgeht (wofür man in Ermangelung aller anderweitigen Kenntniss oder Schätzung zuerst das gegebene Azimuth an dem ersten Orte annehmen kann) und daraus einen viel schärfern ableitet; mit diesem dann dieselbe Rechnung wiederholt, und damit so lange fortfährt, bis man zu stehenden Resultaten gelangt. Man hat dabei zu beachten, dass bei den ersten Rechnungen nur 4 oder 5 Zifern der Logarithmen berücksichtigt zu werden brauchen, und dabei \(\beta\) und \(\tau\) anstatt der corrigirten \(b\) und \(t\) angewandt werden dürfen, daher man auch, bei diesen ersten Rechnungen, sich um \(\lambda\) und \(l\) noch nicht zu bekümmern braucht. Die Formeln sind so, wenn für den ersten Ort die Breite mit \(B^{0}\), das Azimuth mit \(T^{0}\) bezeichnet wird, der Reihe nach folgende:
\[
\begin{aligned}
\varbeta&=r\cos T\\
B&=B^{0}-\tfrac12\varbeta\\
\tau&=r\sin T\operatorname{tang}B\\
T&=T^{0}-\tfrac12\tau
\end{aligned}
\]
%
\SourceLeaf{315}%
Nachdem man dahin gelangt ist, dass bei dem Gebrauch von fünfziffrigen Logarithmen der Werth von \(T\) sich nicht mehr ändert, berechnet man \(\lambda\) nach der Formel
\[
\lambda=r\sin T\sec B
\]
und führt dann eine neue Rechnung mit sieben Decimalen, wobei man die logarithmischen Correctionen vermittelst der Formeln
\[
\begin{aligned}
\log b&=\log\beta+\mu\lambda\lambda+\tfrac12\mu\tau\tau\\
\log t&=\log\tau+\mu rr+\tfrac12\mu\tau\tau
\end{aligned}
\]
zuzieht und \(B=B^{0}-\frac12b\), \(T=T^{0}-\frac12t\) setzt. Eine nochmalige Wiederholung wird in der Regel dieselben, oder kaum merklich geänderte Resultate wiedergeben, und dann erst wird auch noch die Berechnung von \(l\) nach der Formel
\[
\log l=\log\lambda-\tfrac12\mu rr+\tfrac12\mu\lambda\lambda
\]
beigefügt. Um die Schnelligkeit der Annäherung (die hauptsächlich von der Kleinheit von \(r\) abhängt), an einem Beispiele zu zeigen, setze ich die Hauptmomente der Rechnung für den Übergang von dem Dreieckspunkte Brocken zu dem Punkte Inselsberg hieher. Es ist diess die grösste Dreiecksseite in dem Hannoverschen Dreieckssystem, viel grösser, als sonst bei trigonometrischen Operationen vorzukommen pflegen.

Bei der nach den Grundlagen der ersten Abhandlung bearbeiteten conformen Darstellung auf der Kugelfläche ist die Breite des Brockens \(B^{0}=51^{0}\,46^{\prime}\,3^{\prime\prime}\,6345\); das Azimuth der Seite Brocken-Inselsberg \(T^{0}=5^{0}\,42^{\prime}\,21^{\prime\prime}\,7704\); der Logarithm dieser Seite in Toisen \(=4{,}7353929\) oder in Theilen des Halbmessers \(=8{,}22018543\), oder in Bogensecunden, wie bei unsern Formeln vorausgesetzt ist, \(\log r=3{,}5346106\). Setzt man zuerst \(T=5^{0}\,42^{\prime}\), so wird
\[
\begin{aligned}
\varbeta&=3408^{\prime\prime}\\
B&=51^{0}\,17^{\prime}\,40^{\prime\prime}\\
\tau&=424^{\prime\prime}
\end{aligned}
\]
und folglich ein genäherterer Werth
\[
T=5^{0}\,38^{\prime}\,50^{\prime\prime}
\]
%
\SourceLeaf{316}%
Die hiemit wiederholte Rechnung ergibt
\[
\begin{aligned}
\varbeta&=3407^{\prime\prime}\,9\\
B&=51^{0}\,17^{\prime}\,39^{\prime\prime}\,7\\
\tau&=420^{\prime\prime}\,55\\
T&=5^{0}\,38^{\prime}\,51^{\prime\prime}\,5
\end{aligned}
\]
Mit diesem Werthe von \(T\) wird nun die schärfere Rechnung angefangen und dabei zugleich die logarithmische Correction mit zugezogen. Es findet sich. in Einheiten der siebenten Decimale,
\[
\begin{aligned}
\mu rr&=99.76\\
\mu\lambda\lambda&=2.47\\
\mu\tau\tau&=1.50
\end{aligned}
\]
folglich
\[
\begin{aligned}
\mu\lambda\lambda+\tfrac12\mu\tau\tau&=+3\\
\mu rr+\tfrac12\mu\tau\tau&=+101\\
-\tfrac12\mu rr+\tfrac12\mu\lambda\lambda&=-49
\end{aligned}
\]
und
\[
\begin{aligned}
\log\varbeta&=3.5324974\\
\log b&=3.5324977\\
b&=3407^{\prime\prime}\,9852\\
B&=51^{0}\,17^{\prime}\,39^{\prime\prime}\,6419\\
\log\tau&=2.6238492\\
\log t&=2.6238593\\
t&=420^{\prime\prime}\,5904\\
T&=5^{0}\,38^{\prime}\,51^{\prime\prime}\,4752
\end{aligned}
\]
Eine nochmalige Wiederholung der Rechnung mit diesem Werthe von \(T\) bringt bei \(b\) gar keine Änderung hervor, und \(t\) verwandelt sich in \(420^{\prime\prime}\,5898\). Man erhält daher
\begin{center}Breite des Punkts Inselsberg\end{center}
\[
B^{0}-\varbeta=50^{0}\,49^{\prime}\,15^{\prime\prime}\,6493
\]
\begin{center}Azimuth der Dreiecksseite Inselsberg-Brocken\end{center}
\[
T^{0}-\tau+180^{0}=185^{0}\,35^{\prime}\,21^{\prime\prime}\,1806
\]
%
\SourceLeaf{317}%
Endlich findet sich
\[
\begin{aligned}
\log\lambda&=2.7315487\\
\log l&=2.7315438\\
l&=538^{\prime\prime}\,9442=0^{0}\,8^{\prime}\,58^{\prime\prime}\,9442.
\end{aligned}
\]

\indent Die Bequemlichkeit dieses Verfahrens wird allerdings erst dann in ihrer vollen Grösse fühlbar, wenn man sich die Hülfen des kleinen Mechanismus bei Handhabung derartiger Methoden zu eigen gemacht hat, wozu eine Anweisung hier nicht an ihrem Platze sein würde. Ich begnüge mich hier nur anzudeuten, dass, was in obigem Beispiele wie eine viermalige Rechnung erscheint, nicht in der Form von vier getrennten Rechnungen, sondern wie eine einzige geschrieben werden soll, indem man bei jeder neuen Überarbeitung nur die letzten Zifern ergänzt oder verbessert. Jedenfalls braucht man immer nur die letzte Rechnung aufzubewahren, und gerade darin besteht ein grosser Vortheil, zumal bei Messungen von bedeutendem Umfange, dass man dann den ganzen wesentlichen Kern der Berechnung für alle Dreiecksseiten im möglich kleinsten Raume und in der übersichtlichsten zu beliebiger Prüfung der Richtigkeit geeignetsten Form besitzt.

\Article{21}
Ich gehe jetzt zu der Hauptaufgabe selbst über, welche für die Ellipsoidfläche eine ähnliche Methode fordert, wie für die Kugelfläche im Vorhergehenden gegeben ist. Die Auflösung dieser allerdings etwas verwickelten Aufgabe soll hier auf zwei ganz von einander verschiedenen Wegen abgeleitet werden. Da die eine Ableitung, mit welcher der Anfang gemacht werden wird, sich auf diejenige conforme Übertragung der Ellipsoidfläche auf die Kugelfläche gründet, deren Theorie in der ersten Abhandlung entwickelt ist, so kann die Auffindung dieser Auflösung wie die \textit{erste mittelbare} Benutzung dieser Theorie für die Zwecke der höhern Geodaesie betrachtet werden. (Vergl. Art. 11).

Es mögen demnach jetzt durch \(B+\frac12b\) und \(B-\frac12b\) die Breiten zweier Punkte auf der Ellipsoidfläche bezeichnet werden; ihr Längenunterschied durch \(l\); das zwischen ihnen enthaltene Stück einer geodaetischen Linie (und zwar hier nach beliebiger Einheit gemessen) durch \(r\); die Azimuthe der Linie am ersten und zweiten Endpunkte durch \(T+\frac12t\) und \(T-\frac12t\pm180^{0}\). Es handelt sich also darum, \(b,l\) und \(t\) aus \(r,B\) und \(T\) zu finden durch Formeln, welche den oben
%
\SourceLeaf{318}%
für die Kugelfläche gegebenen analog sind, und in dieselben übergehen, wenn man die Excentricität \(=0\), oder die beiden Halbachsen der erzeugenden Ellipse unter sich gleich und \(=1\) setzt.

Die Breite des der conformen Übertragung auf die Kugelfläche zum Grunde liegenden Normalparallelkreises bezeichne ich (wie oben Art. 3) mit \(P\) für die Ellipsoidfläche, und mit \(Q\) für die Kugelfläche; zugleich nehme ich an, dieser Normalparallelkreis sei so gewählt, dass \(Q\) dem arithmetischen Mittel der Breiten der beiden betreffenden Punkte auf der Kugelfläche gleich wird: diese Breiten selbst seien \(Q+\frac12q\) und \(Q-\frac12q\). Es sollen ferner \(a,A,\alpha,e,\varphi,\theta\) dieselben Bedeutungen behalten, wie in der ersten Abhandlung, Art. 2. 3. 4 ff.: es bedeuten nemlich
\begin{list}{}{\setlength{\leftmargin}{1em}\setlength{\itemindent}{0pt}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}}
\item \(a\) die halbe grosse Achse des Ellipsoids, oder den Halbmesser des Äquators,
\item \(A\) den Halbmesser der Kugel,
\item \(1:\alpha\) das constante Verhältniss der Längenunterschiede auf dem Ellipsoid zu den entsprechenden auf der Kugel,
\item \(e=\sin\varphi\) die Excentricität der erzeugenden Ellipse,
\item \(\sin\theta=e\sin P\).
\end{list}

\indent Den zwischen den beiden Punkten auf der Kugelfläche enthaltenen Grösstekreisbogen bezeichne ich mit \(s\); die Azimuthe dieses Bogens am ersten und zweiten Endpunkte mit \(U+\frac12u\) und \(U-\frac12u\pm180^{0}\). Erwägt man nun noch, dass der Längenunterschied zwischen beiden Punkten \(=\alpha l\) ist, so findet man zunächst die vier strengen Formeln
\[
\begin{aligned}
\sin\tfrac12s\mathord{.}\cos U&=\cos\tfrac12\alpha l\mathord{.}\sin\tfrac12q\\
\sin\tfrac12s\mathord{.}\sin U&=\sin\tfrac12\alpha l\mathord{.}\cos Q\\
\cos\tfrac12s\mathord{.}\cos\tfrac12u&=\cos\tfrac12\alpha l\mathord{.}\cos\tfrac12q\\
\cos\tfrac12s\mathord{.}\sin\tfrac12u&=\sin\tfrac12\alpha l\mathord{.}\sin Q
\end{aligned}
\]
und hieraus die näherungsweise richtigen
\[
\begin{aligned}
q&=s\mathord{.}\cos U(1+\tfrac1{24}qq-\tfrac1{24}ss+\tfrac18\alpha\alpha ll)\quad .\ .\ .\ .\ .\ .\ .\quad(1)\\
\alpha l&=s\mathord{.}\frac{\sin U}{\cos Q}(1-\tfrac1{24}ss+\tfrac1{24}\alpha\alpha ll)\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(2)\\
u&=s\mathord{.}\sin U\mathord{.}\operatorname{tang}Q(1+\tfrac1{12}ss+\tfrac1{24}uu)\quad .\ .\ .\ .\ .\ .\ .\ .\quad(3)
\end{aligned}
\]
Es ist unnöthig zu erinnern, dass in diesen drei Gleichungen \(l,q,s,u\) in Theilen des Halbmessers ausgedrückt verstanden werden. Man sieht leicht, dass sie
%
\SourceLeaf{319}%
bis auf die fünfte Ordnung (ausschl.) richtig sind, indem \(s\) wie eine Grösse erster Ordnung betrachtet wird, und dass man, ohne den Grad der Schärfe zu vermindern, in den eingeklammerten Gliedern rechter Hand statt \(q,\alpha l\) und \(u\) auch \(s\mathord{.}\cos U\), \(s\mathord{.}\frac{\sin U}{\cos Q}\), \(s\mathord{.}\sin U\mathord{.}\operatorname{tang}Q\) substituiren darf.

\Article{22}
Es müssen nun zuvörderst die Grössen \(B,b,T,t,r\), welche auf der Ellipsoidfläche ihre Bedeutung haben, mit ihren Correlaten auf der Kugelfläche \(Q,q,U,u,As\) verglichen werden. Alle dafür hier aufzustellenden Gleichungen werden bis wenigstens auf die dritte Ordnung (einschl.) genau sein, und, dass dieser Bedingung genügt werde, wird sich aus der Entwicklung selbst leicht erkennen lassen.

Wendet man die im 8. Art. gegebene Reihe auf unsere beiden Punkte an, so müssen die dort allgemein mit \(p\) und \(q\) bezeichneten Grössen nach unserer jetzigen Bezeichnung ausgedrückt werden
\begin{center}
\begin{tabular}{ll}
für den ersten Punkt durch & \(B+\frac12b-P\) und \(\frac12q\)\\
für den zweiten Punkt durch & \(B-\frac12b-P\) und \(-\frac12q\)
\end{tabular}
\end{center}
und wir haben demnach die beiden Gleichungen
\begingroup\fontsize{10}{12}\selectfont
\[
\begin{aligned}
B+\tfrac12b={}&P+\frac{\cos\theta}{2\cos\varphi}\mathord{.}q-\frac{3ee}{8\cos\varphi^2}\mathord{.}\cos P\mathord{.}\sin P\mathord{.}qq\\
&+\frac{ee}{16\cos\varphi^3\cos\theta}(-\cos P^2+\sin P^2+ee(5\cos P^2\mathord{.}\sin P^2-\sin P^4))q^3\\
B-\tfrac12b={}&P-\frac{\cos\theta}{2\cos\varphi}\mathord{.}q-\frac{3ee}{8\cos\varphi^2}\mathord{.}\cos P\mathord{.}\sin P\mathord{.}qq\\
&-\frac{ee}{16\cos\varphi^3\cos\theta}(-\cos P^2+\sin P^2+ee(5\cos P^2\mathord{.}\sin P^2-\sin P^4))q^3
\end{aligned}
\]
\endgroup
Durch Addition und Subtraction ergibt sich also
\[
\begin{aligned}
B={}&P-\frac{3ee}{8\cos\varphi^2}\mathord{.}\cos P\mathord{.}\sin P\mathord{.}qq\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(4)\\
b={}&\frac{\cos\theta}{\cos\varphi}\mathord{.}q+\frac{ee}{8\cos\varphi^3\cos\theta}(-\cos P^2+\sin P^2\\
&\qquad+ee(5\cos P^2\mathord{.}\sin P^2-\sin P^4))q^3\qquad(5)
\end{aligned}
\]
Man sieht übrigens leicht, dass die Gleichung (4) um Grössen vierter, die Gleichung (5) hingegen nur um Grössen fünfter Ordnung ungenau ist.

Um \(T\) und \(t\) mit \(U\) und \(u\) zu vergleichen, werden die am Schluss des 15. Art. entwickelten Formeln benutzt werden müssen, denen eine Voraussetzung
%
\SourceLeaf{320}%
zum Grunde lag, welcher in der gegenwärtigen Untersuchung genügt ist. Man hat dabei nur zu erwägen, dass die dortigen \(\psi^{0}\) und \(\psi^{\prime}\) nichts anderes sind, als hier \(T+\frac12t-(U+\frac12u)\) und \(T-\frac12t-(U-\frac12u)\); ferner das dortige \(h\) dasselbe was hier \(s\); endlich dass das dortige \(\chi\) von der hier mit \(U\) bezeichneten Grösse im Allgemeinen nur um eine Grösse zweiter Ordnung verschieden sein kann, jedenfalls aber der Unterschied wenigstens von der ersten Ordnung ist. Es ergibt sich so, auf die dritte Ordnung einschl. genau
\[
\begin{aligned}
T+\tfrac12t&=U+\tfrac12u-\frac{ee\cos P\mathord{.}\sin P\mathord{.}\sin U\mathord{.}\cos U^2}{12\cos\varphi\cos\theta}\mathord{.}s^3\\
T-\tfrac12t&=U-\tfrac12u+\frac{ee\cos P\mathord{.}\sin P\mathord{.}\sin U\mathord{.}\cos U^2}{12\cos\varphi\cos\theta}\mathord{.}s^3
\end{aligned}
\]
und folglich, eben so genau,
\[
\begin{aligned}
T&=U\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(6)\\
t&=u-\frac{ee\cos P\mathord{.}\sin P\mathord{.}\sin U\mathord{.}\cos U^2}{6\cos\varphi\cos\theta}\mathord{.}s^3\quad .\ .\ .\ .\ .\ .\ .\ .\ .\quad(7)
\end{aligned}
\]

\indent Die Vergleichung der Länge der geodaetischen Linie auf dem Ellipsoid mit dem Grösstekreisbogen auf der Kugel ist zwar in Art. 15 für den in Rede stehenden Fall nicht besonders entwickelt: es ist jedoch sehr leicht, diess zu ergänzen. Es ist nemlich in den dortigen Bezeichnungen die Länge des geodaetischen Bogens
\[
=A\int\frac{\cos y}{m\cos\psi}\mathord{.}\mathrm{d}x
\]
welche Integration von \(x=-\frac12(h-\delta)\) bis \(x=+\frac12(h+\delta)\) auszudehnen ist. Da \(y\) und \(\psi\) nur Grössen von der dritten Ordnung sind, so sieht man leicht, dass die Weglassung des Factors \(\frac{\cos y}{\cos\psi}\) in dem Werthe des Integrals nur einen Fehler der siebenten Ordnung hervorbringen kann. Jene Länge ist also, bis auf die fünfte Ordnung einschl. genau,
\[
\begin{aligned}
=A\int\frac{\mathrm{d}x}{m}&=A\int\mathrm{d}x(1-\mu x^3-\mu^{\prime}x^4)\\
&=A(x-\tfrac14\mu x^4-\tfrac15\mu^{\prime}x^5)+\text{Const.}\\
&=A\{h-\tfrac18(h^3\delta+h\delta^3)\mu-\tfrac1{80}(h^5+10h^3\delta\delta+5h\delta^4)\mu^{\prime}\}
\end{aligned}
\]
Die Coëfficienten \(\mu,\mu^{\prime}\) lassen sich angeben, wenn man in der Reihe
\[
m=1-\frac{2ee\cos P\mathord{.}\sin P}{3\cos\varphi\cos\theta}\mathord{.}q^3-\frac{ee\cos P^2}{6\cos\varphi^2\cos\theta^2}(1-7ee\sin P^2)q^4\quad .\ .\ .\ .
\]
(welche von selbst aus der Art 9 gegebenen folgt) für \(q\) die Substitution macht
%
\SourceLeaf{321}
\[
q=-\cos\chi\mathord{.}x-\tfrac12\operatorname{tang}Q\mathord{.}\sin\chi^2xx\quad .\ .\ .
\]
(deren leichte Ableitung hier weggelassen werden kann), und das Resultat mit der Reihe
\[
m=1+\mu x^3+\mu^{\prime}x^4\quad .\ .\ .
\]
zusammenhält. Für unsern gegenwärtigen Zweck ist jedoch mehr nicht nöthig, als nachzuweisen, dass die gesuchte Länge des geodaetischen Bogens vom \(Ah\) nicht mehr als um eine Grösse fünfter Ordnung abweicht. Da nun ersichtlich \(h^5+10h^3\delta\delta+5h\delta^4\) eine solche Grösse ist, so braucht der entwickelte Werth von \(\mu^{\prime}\) nicht hiehergesetzt zu werden. Für \(\mu\) aber ergibt sich der Werth
\[
\mu=\frac{2ee\cos P\mathord{.}\sin P}{3\cos\varphi\cos\theta}\mathord{.}\cos\chi^3
\]
und da \(\delta\cos\chi\) nach Art. 15 eine Grösse zweiter Ordnung ist, so wird offenbar auch \((h^3\delta+h\delta^3)\mu\) eine Grösse fünfter Ordnung.

Wir haben demnach, da \(h\) dasselbe bedeutet, was jetzt mit \(s\) bezeichnet ist, bis auf die fünfte Ordnung ausschliesslich genau
\[
s=\frac rA\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(8)
\]

\indent Endlich, damit alles für die weitere Entwicklung erforderliche hier beisammen sei, setze ich noch folgende schon in der ersten Abhandlung (Art. 4, 6 und 3) gebrauchte strenge richtige Gleichungen hieher:
\[
\begin{aligned}
A&=\frac{a\cos\varphi}{\cos\theta^2}\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(9)\\
\cos Q&=\frac{\cos\theta\cos P}{\alpha\cos\varphi}\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(10)\\
\sin Q&=\frac{\sin P}{\alpha}
\end{aligned}
\]
und die aus der Verbindung dieser beiden hervorgehende
\[
\operatorname{tang}Q=\frac{\cos\varphi\operatorname{tang}P}{\cos\theta}\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(11)
\]

\Article{23}
Zur Erreichung unsers Zwecks brauchen nun bloss diese Gleichungen gehörig combinirt zu werden.
%
\SourceLeaf{322}%
\par\noindent\hspace*{\parindent} Zuvörderst ergibt sich aus der Verbindung der Gleichungen (1), (2), (3), dass \(qq+\alpha\alpha ll-uu-ss\) eine Grösse vierter Ordnung ist, daher man anstatt (2) auch schreiben kann
\[
l=\frac{s\mathord{.}\sin U}{\alpha\mathord{.}\cos Q}(1-\tfrac1{24}qq+\tfrac1{24}uu)
\]
oder wenn man nach (8), (9) und (10)
\[
s=\frac{r\cos\theta^2}{a\cos\varphi},\qquad \alpha\cos Q=\frac{\cos\theta\cos P}{\cos\varphi}
\]
schreibt,
\[
l=\frac{r\cos\theta\sin U}{a\cos P}(1-\tfrac1{24}qq+\tfrac1{24}uu)
\]
Es wird ferner \(\frac{\cos\theta}{\cos P}=\frac{\BareRoot{(1-ee\sin P^2)}}{\cos P}\) vermittelst der Gleichung (4) und durch eine leichte Rechnung entwickelt in
\[
\frac{\cos\theta}{\cos P}=\frac{\BareRoot{(1-ee\sin B^2)}}{\cos B}(1+\frac{3ee\sin P^2}{8(1-ee\sin P^2)}\mathord{.}qq)
\]
was bis auf die vierte Ordnung ausschl. genau ist. Wir haben daher, wenn zugleich \(T\) für \(U\) geschrieben wird, gemäss der Gleichung (6),
\[
l=\frac{r\BareRoot{(1-ee\sin B^2)}\mathord{.}\sin T}{a\cos B}(1-\frac{1-10ee\sin P^2}{24(1-ee\sin P^2)}\mathord{.}qq+\tfrac1{24}uu)
\]
Nachdem in dem eingeklammerten Theile noch substituirt ist \(\frac{\cos\varphi}{\BareRoot{(1-ee\sin P^2)}}\mathord{.}b\) für \(q\), sodann \(t\) für \(u\) und endlich \(B\) für \(P\), was alles, nach Gleichung (5), (7), (4), wie man leicht sieht, geschehen kann, ohne den Grad der Genauigkeit zu vermindern, und wenn wir ausserdem, zur Abkürzung,
\[
\BareRoot{(1-ee\sin B^2)}=k
\]
schreiben, so erhalten wir (I)
\[
l=\frac{kr\sin T}{a\cos B}(1-\frac{(1-10ee\sin B^2)\cos\varphi^2}{24k^4}\mathord{.}bb+\tfrac1{24}tt)
\]

\Article{24}
Auf ähnliche Weise verwandelt sich Gleichung (1) in
\[
q=s\cos U(1-\tfrac1{12}qq+\tfrac1{12}ss+\tfrac18uu)
\]
und daher Gleichung (5) in
%
\SourceLeaf{323}%
\[
\begin{aligned}
b={}&\frac{r\cos\theta^3\cos U}{a\cos\varphi^2}\{1-[\tfrac1{12}+\frac{ee}{8\cos\varphi^2\cos\theta^2}(\cos P^2-\sin P^2\\
&\qquad-ee(5\cos P^2\sin P^2-\sin P^4))]qq+\tfrac1{12}ss+\tfrac18uu\}
\end{aligned}
\]
Für \(\cos\theta^3=(1-ee\sin P^2)^{\frac32}\) findet man leicht die vermittelst (4) so weit, wie hier nöthig ist, geführte Entwicklung
\[
\cos\theta^3=(1-ee\sin B^2)^{\frac32}(1-\frac{9e^4\cos P^2\sin P^2}{8\cos\varphi^2(1-ee\sin P^2)}\mathord{.}qq)
\]
wodurch die vorhergehende Gleichung sich verwandelt in
\[
\begin{aligned}
b={}&\frac{r(1-ee\sin B^2)^{\frac32}\cos U}{a\cos\varphi^2}\{1-[\tfrac1{12}+\frac{ee}{8\cos\varphi^2(1-ee\sin P^2)}(\cos P^2-\sin P^2\\
&\qquad+ee(4\cos P^2\sin P^2+\sin P^4))]qq+\tfrac1{12}ss+\tfrac18uu\}
\end{aligned}
\]
oder in einer etwas veränderten Form
\[
\begin{aligned}
b={}&\frac{rk^3\cos U}{a\cos\varphi^2}\{1-\frac{1}{24\cos\varphi^2(1-ee\sin P^2)}\\
&\qquad(2+ee-(8ee-14e^4)\sin P^2-9e^4\sin P^4)qq\\
&\qquad+\tfrac1{12}ss+\tfrac18uu\}
\end{aligned}
\]
Schreibt man nun noch hierin
\[
\begin{aligned}
&\frac{\cos\varphi\mathord{.}b}{\BareRoot{(1-ee\sin P^2)}}\quad\text{anstatt }q,\quad\text{wegen }(5)\\
&\frac{rr(1-ee\sin P^2)^2}{aa\cos\varphi^2}\quad\text{anstatt }ss,\quad\text{wegen }(8)\text{ und }(9)\\
&T\text{ und }t\text{ anstatt }U\text{ und }u,\quad\text{wegen }(6)\text{ und }(7)
\end{aligned}
\]
und zuletzt
\[
B\text{ für }P\text{ wegen }(4),
\]
was alles, ohne Nachtheil für die Genauigkeit geschehen kann, so erhält man (II)
\[
\begin{aligned}
b={}&\frac{rk^3}{a\cos\varphi^2}\mathord{.}\cos T\{1-\frac1{24k^4}(2+ee-(8ee-14e^4)\sin B^2-9e^4\sin B^4)\mathord{.}bb\\
&\qquad+\frac{k^4}{12aa\cos\varphi^2}\mathord{.}rr+\tfrac18tt\}
\end{aligned}
\]

\Article{25}
\begingroup\raggedright
\hspace*{1.2em}Aus den Gleichungen (1) und (3) erhellet, dass \(qqu\) von \(s^3\cos U^2\sin U\operatorname{tang}Q\), oder nach (11), von \(\frac{s^3\cos\varphi\cos U^2\sin U\mathord{.}\operatorname{tang}P}{\cos\theta}\) nur um eine Grösse fünfter Ordnung verschieden ist: es ist daher verstattet, die Gleichung (7) auch so zu schreiben\par\endgroup
\[
t=u(1-\frac{ee\cos P^2}{6\cos\varphi^2}\mathord{.}qq)
\]
%
\SourceLeaf{324}%
oder wenn man für \(u\) den Werth aus (3) substituirt, und nach (8), (9), (11),
\[
s=\frac{r\cos\theta^2}{a\cos\varphi}=\frac{r\cos\theta\operatorname{tang}P}{a\operatorname{tang}Q}
\]
setzt
\[
t=\frac{r\cos\theta\operatorname{tang}P\mathord{.}\sin U}{a}(1+\tfrac1{24}uu+\tfrac1{12}ss-\frac{ee\cos P^2}{6\cos\varphi^2}\mathord{.}qq)
\]
Für \(\cos\theta\mathord{.}\operatorname{tang}P=\BareRoot{(1-ee\sin P^2)}\mathord{.}\operatorname{tang}P\) findet man nach (4) den so weit wie hier nöthig ist entwickelten Werth
\[
\BareRoot{(1-ee\sin B^2)}\mathord{.}\operatorname{tang}B(1+\frac{3ee-6e^4\sin P^2+3e^4\sin P^4}{8\cos\varphi^2(1-ee\sin P^2)}\mathord{.}qq)
\]
und folglich
\[
\begin{aligned}
t={}&\frac{rk\operatorname{tang}B\sin U}{a}(1+\frac{5ee+(4ee-14e^4)\sin P^2+5e^4\sin P^4}{24\cos\varphi^2(1-ee\sin P^2)}\mathord{.}qq\\
&\qquad+\tfrac1{12}ss+\tfrac1{24}uu)
\end{aligned}
\]
Macht man nun noch hierin dieselben Substitutionen, wie im vorhergehenden Art., so erhält man als Endresultat (III)
\[
\begin{aligned}
t={}&\frac{rk\operatorname{tang}B\mathord{.}\sin T}{a}(1+\frac{5ee+(4ee-14e^4)\sin B^2+5e^4\sin B^4}{24k^4}\mathord{.}bb\\
&\qquad+\frac{k^4}{12aa\cos\varphi^2}\mathord{.}rr+\tfrac1{24}tt)
\end{aligned}
\]

\indent Die drei Formeln I, II, III enthalten im Wesentlichen die Auflösung unsrer Aufgabe. Dass sie bis zur dritten Ordnung einschliesslich genau sind, steht durch ihre Ableitung unmittelbar fest. Dass aber in der Wirklichkeit ihre Genauigkeit noch eine Ordnung weiter reicht, oder dass der Fehler jeder der Formeln von der fünften Ordnung ist, würde sich leicht durch einige ergänzende Zwischenentwicklungen, oder auch dadurch darthun lassen, dass in den Ausdrücken ihrer Natur nach keine Grössen gerader Ordnung Statt finden können: ich halte mich jedoch dabei nicht auf, da die \textit{zweite} in den folgenden Artikeln (26---32) auszuführende Ableitung der Formeln dasselbe Resultat von selbst in sich begreift.

\Article{26}
Diese Untersuchung ist wie eine selbstständige von allem vorhergehenden unabhängige zu betrachten, und es sollen daher zur Bequemlichkeit und zur Verhütung von Ungewissheiten alle dabei zu verwendenden Bezeichnungen so wie sie auftreten erst erklärt werden. Meistens werden diejenigen Buchstaben, welche schon in der ersten Ableitung gebraucht sind, ihre dortige Bedeutung behalten, doch werden ein Paar derselben (\(u\) und \(s\)), da sie dort bloss Hülfsgrössen vorstel%
%
\SourceLeaf{325}%
len, die in den Resultaten nicht mehr erscheinen, hier ohne Übelstand zu anderm Zweck benutzt werden dürfen.

Durch die zwei Punkte der Ellipsoidfläche, auf welche die Aufgabe sich bezieht, werde eine geodaetische Linie, zunächst von unbestimmter Ausdehnung, geführt, und auf derselben ein beliebiger Anfangspunkt gewählt. Das Stück jener Linie von dem Anfangspunkte bis zu einem unbestimmten Punkte werde durch \(u\) bezeichnet; der Winkel, welchen, an letzterm Punkte, die geodaetische Linie mit dem Meridian macht, jene in dem Sinne wachsender \(u\), diesen von Norden nach Süden genommen, durch \(X\); Breite und Länge des unbestimmten Punktes durch \(Y\) und \(Z\). Ich nehme an, dass die Längen von Westen nach Osten, die Azimuthe \(X\) in dem Sinn von Süden nach Westen zu wachsen. Werden nun noch, wie immer bisher, halbe grosse Achse und Excentricität der erzeugenden Ellipse durch \(a\) und \(e\) bezeichnet, so hat man, aus bekannten Gründen
\[
\begin{aligned}
\frac{\mathrm{d}Y}{\mathrm{d}u}&=-\frac{\cos X(1-ee\sin Y^2)^{\frac32}}{(1-ee)a}\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(1)\\
\frac{\mathrm{d}Z}{\mathrm{d}u}&=-\frac{\sin X(1-ee\sin Y^2)^{\frac12}}{a\cos Y}\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(2)
\end{aligned}
\]
Es ist ferner, nach einem bekannten Lehrsatze die Grösse
\[
\frac{\sin X\cos Y}{\BareRoot{(1-ee\sin Y^2)}}
\]
für alle Punkte derselben geodaetischen Linie constant, und hieraus, wenn man logarithmisch differentiirt
\[
\operatorname{cotang}X\,\mathrm{d}X=(\operatorname{tang}Y-\frac{ee\cos Y\sin Y}{1-ee\sin Y^2})\mathrm{d}Y=\frac{(1-ee)\operatorname{tang}Y}{1-ee\sin Y^2}\mathord{.}\mathrm{d}Y
\]
folglich, aus der Verbindung mit (1),
\[
\frac{\mathrm{d}X}{\mathrm{d}u}=-\frac{\sin X\operatorname{tang}Y(1-ee\sin Y^2)^{\frac12}}{a}\quad .\ .\ .\ .\ .\ .\ .\ .\ .\quad(3)
\]

\indent Wir wollen jedoch unsere Aufgabe allgemeiner fassen, und
\[
\frac{\mathrm{d}X}{\mathrm{d}u}=x,\qquad\frac{\mathrm{d}Y}{\mathrm{d}u}=y,\qquad\frac{\mathrm{d}Z}{\mathrm{d}u}=z
\]
setzen, indem wir zunächst nur voraussetzen, dass \(x,y,z\) irgendwelche gegebene Functionen der beiden Veränderlichen \(X\) und \(Y\) sind. Es entstehe ferner durch neue Differentiation
%
\SourceLeaf{326}%
\[
\begin{aligned}
\mathrm{d}x&=x^{\prime}\mathrm{d}X+x^{\prime\prime}\mathrm{d}Y\\
\mathrm{d}y&=y^{\prime}\mathrm{d}X+y^{\prime\prime}\mathrm{d}Y\\
\mathrm{d}z&=z^{\prime}\mathrm{d}X+z^{\prime\prime}\mathrm{d}Y
\end{aligned}
\]
und dann durch nochmalige Differentiation
\[
\begin{aligned}
\mathrm{d}x^{\prime}&=x^{\prime\prime\prime}\mathrm{d}X+x^{\prime\prime\prime\prime}\mathrm{d}Y,&\qquad \mathrm{d}x^{\prime\prime}&=x^{\prime\prime\prime\prime}\mathrm{d}X+x^{\mathrm{v}}\mathrm{d}Y\\
\mathrm{d}y^{\prime}&=y^{\prime\prime\prime}\mathrm{d}X+y^{\prime\prime\prime\prime}\mathrm{d}Y,&\mathrm{d}y^{\prime\prime}&=y^{\prime\prime\prime\prime}\mathrm{d}X+y^{\mathrm{v}}\mathrm{d}Y\\
\mathrm{d}z^{\prime}&=z^{\prime\prime\prime}\mathrm{d}X+z^{\prime\prime\prime\prime}\mathrm{d}Y,&\mathrm{d}z^{\prime\prime}&=z^{\prime\prime\prime\prime}\mathrm{d}X+z^{\mathrm{v}}\mathrm{d}Y
\end{aligned}
\]
Es wird demnach, insofern \(Z\), implicite, nur eine Function von \(u\) ist,
\[
\begin{aligned}
\frac{\mathrm{d}Z}{\mathrm{d}u}&=z\\
\frac{\mathrm{dd}Z}{\mathrm{d}u^2}&=xz^{\prime}+yz^{\prime\prime}\\
\frac{\mathrm{d}^3Z}{\mathrm{d}u^3}&=xx^{\prime}z^{\prime}+xy^{\prime}z^{\prime\prime}+x^{\prime\prime}yz^{\prime}+yy^{\prime\prime}z^{\prime\prime}+xxz^{\prime\prime\prime}+2xyz^{\prime\prime\prime\prime}+yyz^{\mathrm{v}}
\end{aligned}
\]

\indent Die successiven Differentialquotienten von \(X\) und \(Y\) lassen sich auf dieselbe Art entwickeln, oder unmittelbar aus denen von \(Z\) ableiten, wenn man nur darin für \(z\) ohne und mit Accenten beziehungsweise \(x\) und \(y\) ebenso accentuirt substituirt.

\Article{27}
Es seien nun die \textit{bestimmten} Werthe, welche die vier Grössen \(u,X,Y,Z\) in den beiden Punkten annehmen, auf welche unsre Aufgabe sich bezieht, der Reihe nach,
\[
\begin{array}{lllll}
\text{für den ersten Punkt}&R-\tfrac12r,&T+\tfrac12t,&B+\tfrac12b,&L+\tfrac12l\\
\text{für den zweiten Punkt}&R+\tfrac12r,&T-\tfrac12t,&B-\tfrac12b,&L-\tfrac12l
\end{array}
\]
und eben so, für denjenigen Punkt der geodaetischen Linie, welcher zwischen jenen in der Mitte liegt, beziehungsweise \(R,\mathrm{T},\mathrm{B},\mathrm{L}\), wo demnach die Cursivtypen \(T,B,L\) von den Antiqua \(\mathrm{T},\mathrm{B},\mathrm{L}\) wohl unterschieden werden müssen.

Es mögen ferner die in der Gestalt von Functionen von \(X\) und \(Y\) erscheinenden achtzehn unbestimmten Grössen
\[
\begin{aligned}
&x,\ x^{\prime},\ x^{\prime\prime},\ x^{\prime\prime\prime},\ x^{\prime\prime\prime\prime},\ x^{\mathrm{v}}\\
&y,\ y^{\prime},\ y^{\prime\prime},\ y^{\prime\prime\prime},\ y^{\prime\prime\prime\prime},\ y^{\mathrm{v}}\\
&z,\ z^{\prime},\ z^{\prime\prime},\ z^{\prime\prime\prime},\ z^{\prime\prime\prime\prime},\ z^{\mathrm{v}}
\end{aligned}
\]
%
\SourceLeaf{327}%
durch die Substitution \(X=T,\ Y=B\) die bestimmten Werthe
\[
\begin{aligned}
&f,\ f^{\prime},\ f^{\prime\prime},\ f^{\prime\prime\prime},\ f^{\prime\prime\prime\prime},\ f^{\mathrm{v}}\\
&g,\ g^{\prime},\ g^{\prime\prime},\ g^{\prime\prime\prime},\ g^{\prime\prime\prime\prime},\ g^{\mathrm{v}}\\
&h,\ h^{\prime},\ h^{\prime\prime},\ h^{\prime\prime\prime},\ h^{\prime\prime\prime\prime},\ h^{\mathrm{v}}
\end{aligned}
\]
annehmen; hingegen durch die Substitution \(X=\mathrm{T},\ Y=\mathrm{B}\) folgende
\[
\begin{aligned}
&\mathrm{f},\ \mathrm{f}^{\prime},\ \mathrm{f}^{\prime\prime},\ \mathrm{f}^{\prime\prime\prime},\ \mathrm{f}^{\prime\prime\prime\prime},\ \mathrm{f}^{\mathrm{v}}\\
&\mathrm{g},\ \mathrm{g}^{\prime},\ \mathrm{g}^{\prime\prime},\ \mathrm{g}^{\prime\prime\prime},\ \mathrm{g}^{\prime\prime\prime\prime},\ \mathrm{g}^{\mathrm{v}}\\
&\mathrm{h},\ \mathrm{h}^{\prime},\ \mathrm{h}^{\prime\prime},\ \mathrm{h}^{\prime\prime\prime},\ \mathrm{h}^{\prime\prime\prime\prime},\ \mathrm{h}^{\mathrm{v}}
\end{aligned}
\]
Durch den \textsc{Taylor}schen Lehrsatz wird der Werth von \(Z\) für \(u=R-\frac12r\) in die Reihe
\[
\mathrm{L}-\tfrac12r\mathord{.}\frac{\mathrm{d}Z}{\mathrm{d}u}+\tfrac18rr\mathord{.}\frac{\mathrm{dd}Z}{\mathrm{d}u^2}-\tfrac1{48}r^3\mathord{.}\frac{\mathrm{d}^3Z}{\mathrm{d}u^3}+\text{u.\,s.\,w.}
\]
entwickelt, und der für \(u=R+\frac12r\) in
\[
\mathrm{L}+\tfrac12r\mathord{.}\frac{\mathrm{d}Z}{\mathrm{d}u}+\tfrac18rr\mathord{.}\frac{\mathrm{dd}Z}{\mathrm{d}u^2}+\tfrac1{48}r^3\mathord{.}\frac{\mathrm{d}^3Z}{\mathrm{d}u^3}+\text{u.\,s.\,w.}
\]
wo für die Differentialquotienten diejenigen bestimmten Werthe gesetzt werden müssen, welche dem Werthe \(u=R\) entsprechen, also
\[
\begin{aligned}
\frac{\mathrm{d}Z}{\mathrm{d}u}&=\mathrm{h}\\
\frac{\mathrm{dd}Z}{\mathrm{d}u^2}&=\mathrm{fh}^{\prime}+\mathrm{gh}^{\prime\prime}\\
\frac{\mathrm{d}^3Z}{\mathrm{d}u^3}&=\mathrm{ff^{\prime}h}^{\prime}+\mathrm{fg^{\prime}h}^{\prime\prime}+\mathrm{f^{\prime\prime}gh}^{\prime}+\mathrm{gg^{\prime\prime}h}^{\prime\prime}+\mathrm{ffh}^{\prime\prime\prime}+2\mathrm{fgh}^{\prime\prime\prime\prime}+\mathrm{ggh}^{\mathrm{v}}
\end{aligned}
\]
Da nun jene beiden Werthe von \(Z\) beziehungsweise \(=L+\frac12l\) und \(L-\frac12l\) sind, so erhält man
\begingroup\fontsize{10}{12}\selectfont
\[
\begin{aligned}
L={}&\mathrm{L}+\tfrac18(\mathrm{fh}^{\prime}+\mathrm{gh}^{\prime\prime})rr\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(4)\\
l={}&-\mathrm{h}r-\tfrac1{24}(\mathrm{ff^{\prime}h}^{\prime}+\mathrm{fg^{\prime}h}^{\prime\prime}+\mathrm{f^{\prime\prime}gh}^{\prime}+\mathrm{gg^{\prime\prime}h}^{\prime\prime}+\mathrm{ffh}^{\prime\prime\prime}+2\mathrm{fgh}^{\prime\prime\prime\prime}+\mathrm{ggh}^{\mathrm{v}})r^3\ .\ .\quad(5)
\end{aligned}
\]
\endgroup
wo die erstere Gleichung bis auf Grössen der vierten, die andere bis auf Grössen der fünften Ordnung ausschl. genau ist\footnote{Die Bemessung der Ordnungen geschieht so, dass \(\frac ra\) wie eine Grösse erster Ordnung betrachtet wird. Man erkennt leicht, dass die Coëfficienten von \(r,\ rr,\ r^3\) u.\,s.\,w. die Divisoren \(a,\ aa,\ a^3\) u.\,s.\,w. impliciren.}.
%
\SourceLeaf{328}%
\par\noindent\hspace*{\parindent} Wenn man erwägt, dass in der obigen Entwicklung in Beziehung auf \(Z\) nichts weiter vorausgesetzt ist, als dass es eine von \(u\) abhängige veränderliche Grösse ist, deren Differentialquotient \(\frac{\mathrm{d}Z}{\mathrm{d}u}=z\) durch irgend eine Function von \(X\) und \(Y\) ausgedrückt werde, so kann man die gefundenen Resultate auch unmittelbar auf jede andere in gleichem Falle sich befindende veränderliche Grösse, namentlich auf \(X\) oder \(Y\) selbst, übertragen, wenn man nur anstatt \(L,\mathrm{L},l\), und der verschieden accentuirten \(\mathrm{h}\) beziehungsweise \(T,\mathrm{T},t\) und die verschiedenen \(\mathrm{f}\), oder \(B,\mathrm{B},b\), und die verschiedenen \(\mathrm{g}\) einschiebt. Zunächst gibt uns demnach die Gleichung (4), von welcher hier sonst kein directer Gebrauch gemacht wird, folgende beiden, gleichfalls bis zur vierten Ordnung ausschl. genauen:
\[
\begin{aligned}
T&=\mathrm{T}+\tfrac18(\mathrm{ff}^{\prime}+\mathrm{f}^{\prime\prime}\mathrm{g})rr\\
B&=\mathrm{B}+\tfrac18(\mathrm{fg}^{\prime}+\mathrm{gg}^{\prime\prime})rr
\end{aligned}
\]
Man schliesst hieraus zuvörderst, dass \(h\) und \(\mathrm{h}\), als die Werthe von \(z\), je nachdem man \(T\) und \(B\), oder \(\mathrm{T}\) und \(\mathrm{B}\) für \(X\) und \(Y\) substituirt, von einander um eine Grösse zweiter Ordnung verschieden sind, und zwar wird dieser Unterschied, bis auf die vierte Ordnung ausschl. genau, bestimmt durch die Formel
\[
h=\mathrm{h}+\tfrac18(\mathrm{ff}^{\prime}+\mathrm{f}^{\prime\prime}\mathrm{g})rr\mathord{.}(\tfrac{\mathrm{d}z}{\mathrm{d}X})+\tfrac18(\mathrm{fg}^{\prime}+\mathrm{gg}^{\prime\prime})rr(\tfrac{\mathrm{d}z}{\mathrm{d}Y})
\]
wo für die partiellen Differentialquotienten \((\frac{\mathrm{d}z}{\mathrm{d}X})\) und \((\frac{\mathrm{d}z}{\mathrm{d}Y})\), oder \(z^{\prime},z^{\prime\prime}\) ihre bestimmten Werthe bei \(X=\mathrm{T},\ Y=\mathrm{B}\) anzunehmen sind, nemlich \(\mathrm{h}^{\prime}\) und \(\mathrm{h}^{\prime\prime}\). Es ist also, bis auf die vierte Ordnung genau,
\[
\mathrm{h}=h-\tfrac18(\mathrm{ff^{\prime}h}^{\prime}+\mathrm{fg^{\prime}h}^{\prime\prime}+\mathrm{f^{\prime\prime}gh}^{\prime}+\mathrm{gg^{\prime\prime}h}^{\prime\prime})rr
\]
und vermöge der Substitution dieses Werths in der Gleichung (5) wird bis auf die fünfte Ordnung ausschl. genau
\[
\begin{aligned}
l={}&-hr+\tfrac1{24}(2\mathrm{ff^{\prime}h}^{\prime}+2\mathrm{fg^{\prime}h}^{\prime\prime}+2\mathrm{f^{\prime\prime}gh}^{\prime}+2\mathrm{gg^{\prime\prime}h}^{\prime\prime}\\
&\qquad-\mathrm{ffh}^{\prime\prime\prime}-2\mathrm{fgh}^{\prime\prime\prime\prime}-\mathrm{ggh}^{\mathrm{v}})r^3
\end{aligned}
\]

\indent Aus gleichen Gründen wie \(\mathrm{h}\) von \(h\), werden auch \(\mathrm{f},\mathrm{f}^{\prime},\mathrm{f}^{\prime\prime}\) u.\,s.\,w. \(\mathrm{g},\mathrm{g}^{\prime},\mathrm{g}^{\prime\prime}\) u.\,s.\,w. \(\mathrm{h}^{\prime},\mathrm{h}^{\prime\prime}\) u.\,s.\,w. von \(f,f^{\prime},f^{\prime\prime}\) u.\,s.\,w. \(g,g^{\prime},g^{\prime\prime}\) u.\,s.\,w. \(h^{\prime},h^{\prime\prime}\) u.\,s.\,w. beziehungsweise um Grössen zweiter Ordnung verschieden sein, und man kann daher in den eben gegebenen Ausdruck für \(l\) anstatt jener Grössen die letztern ohne Verminderung des Grades der Genauigkeit substituiren. Es ist also gleichfalls bis auf die fünfte Ordnung ausschl. genau
%
\SourceLeaf{329}%
\[
\begin{aligned}
l={}&-hr+\tfrac1{24}(2ff^{\prime}h^{\prime}+2f^{\prime\prime}gh^{\prime}+2fg^{\prime}h^{\prime\prime}+2gg^{\prime\prime}h^{\prime\prime}\\
&\qquad-ffh^{\prime\prime\prime}-2fgh^{\prime\prime\prime\prime}-ggh^{\mathrm{v}})r^3\ .\ .\quad(6)
\end{aligned}
\]
Der obigen Bemerkung zufolge darf man nun auch in dieser Gleichung \(l\) mit \(t\) oder mit \(b\) vertauschen. wenn man nur
\[
\begin{array}{rl}
\text{anstatt}&h,\ h^{\prime},\ h^{\prime\prime},\ h^{\prime\prime\prime},\ h^{\prime\prime\prime\prime},\ h^{\mathrm{v}}\\
\text{im erstern Falle}&f,\ f^{\prime},\ f^{\prime\prime},\ f^{\prime\prime\prime},\ f^{\prime\prime\prime\prime},\ f^{\mathrm{v}}\\
\text{und im andern}&g,\ g^{\prime},\ g^{\prime\prime},\ g^{\prime\prime\prime},\ g^{\prime\prime\prime\prime},\ g^{\mathrm{v}}
\end{array}
\]
setzt, so dass man hat
\[
\begin{aligned}
t={}&-fr+\tfrac1{24}(2ff^{\prime}f^{\prime}+2f^{\prime}f^{\prime\prime}g+2ff^{\prime\prime}g^{\prime}+2f^{\prime\prime}gg^{\prime\prime}\\
&\qquad-fff^{\prime\prime\prime}-2ff^{\prime\prime\prime\prime}g-f^{\mathrm{v}}gg)r^3\ .\ .\quad(7)\\
b={}&-gr+\tfrac1{24}(2ff^{\prime}g^{\prime}+2f^{\prime\prime}gg^{\prime}+2fg^{\prime}g^{\prime\prime}+2gg^{\prime\prime}g^{\prime\prime}\\
&\qquad-ffg^{\prime\prime\prime}-2fgg^{\prime\prime\prime\prime}-ggg^{\mathrm{v}})r^3\ .\ .\quad(8)
\end{aligned}
\]

\Article{28}
Die drei Formeln (6), (7), (8) enthalten bereits das Wesentliche zur Auflösung unsrer Aufgabe, so dass zu ihrer Vervollständigung nur noch eine mechanische Rechnung, nemlich die Entwicklung der Werthe der verschiedenen Differentialquotienten und deren Substitution übrig bleibt. Jene Entwicklung gibt, indem wir sofort anstatt der unbestimmten Werthe \(x,x^{\prime}\) u.\,s.\,w. \(y\) u.\,s.\,w. die zu \(X=T,\ Y=B\) gehörigen bestimmten \(f,f^{\prime}\) u.\,s.\,w., \(g\) u.\,s.\,w. schreiben, und zur Abkürzung noch setzen
\[
\begin{aligned}
\cos B&=c\\
\sin B&=s\\
\BareRoot{(1-ee\sin B^2)}&=k
\end{aligned}
\]
folgende achtzehn Werthe:
\[
\begin{aligned}
f&=-\frac{k\sin T}{ac}\mathord{.}s\\
f^{\prime}&=-\frac{k\cos T}{ac}\mathord{.}s\\
f^{\prime\prime}&=-\frac{\sin T}{akcc}\mathord{.}(1-2eess+ees^4)\\
f^{\prime\prime\prime}&=+\frac{k\sin T}{ac}\mathord{.}s\\
f^{\prime\prime\prime\prime}&=-\frac{\cos T}{akcc}\mathord{.}(1-2eess+ees^4)\\
f^{\mathrm{v}}&=-\frac{\sin T}{ak^3c^3}\mathord{.}((2-3ee)s+(ee+2e^4)s^3-(2ee+e^4)s^5+e^4s^7)
\end{aligned}
\]
%
\SourceLeaf{330}%
\[
\begin{aligned}
g&=-\frac{k^3\cos T}{a(1-ee)}\\
g^{\prime}&=+\frac{k^3\sin T}{a(1-ee)}\\
g^{\prime\prime}&=+\frac{3kee\cos T}{a(1-ee)}\mathord{.}cs\\
g^{\prime\prime\prime}&=+\frac{k^3\cos T}{a(1-ee)}\\
g^{\prime\prime\prime\prime}&=-\frac{3kee\sin T}{a(1-ee)}\mathord{.}cs\\
g^{\mathrm{v}}&=+\frac{3ee\cos T}{a(1-ee)k}\mathord{.}(1-(2+2ee)ss+3ees^4)\\
h&=-\frac{k\sin T}{ac}\\
h^{\prime}&=-\frac{k\cos T}{ac}\\
h^{\prime\prime}&=-\frac{\sin T}{acck}\mathord{.}(1-ee)s\\
h^{\prime\prime\prime}&=+\frac{k\sin T}{ac}\\
h^{\prime\prime\prime\prime}&=-\frac{\cos T}{acck}\mathord{.}(1-ee)s\\
h^{\mathrm{v}}&=-\frac{(1-ee)\sin T}{ac^3k^3}\mathord{.}(1+ss-2ees^4)
\end{aligned}
\]

\Article{29}
Wir wollen nun die drei Gleichungen (7), (8), (6) in folgende Form setzen
\[
\begin{aligned}
t&=-fr(1+Frr)\\
b&=-gr(1+Grr)\\
l&=-hr(1+Hrr)
\end{aligned}
\]
wo
\[
\begin{aligned}
-fr&=\frac{k\sin T\mathord{.}\operatorname{tang}B}{a}\mathord{.}r\\
-gr&=\frac{k^3\cos T}{a(1-ee)}\mathord{.}r\\
-hr&=\frac{k\sin T}{a\cos B}\mathord{.}r
\end{aligned}
\]
beziehungsweise die genäherten und bis auf die dritte Ordnung ausschl. genauen Werthe von \(t,b,l\) sind, die zur Abkürzung mit \(\tau,\beta,\lambda\) bezeichnet werden sollen. Jede der Grössen \(F,G,H\) ist das Aggregat von sieben Theilen, nemlich
%
\SourceLeaf{331}%
\[
\begin{aligned}
F={}&-\tfrac1{12}f^{\prime}f^{\prime}-\frac{f^{\prime}f^{\prime\prime}g}{12f}-\tfrac1{12}f^{\prime\prime}g^{\prime}-\frac{f^{\prime\prime}gg^{\prime\prime}}{12f}+\tfrac1{24}ff^{\prime\prime\prime}+\tfrac1{12}f^{\prime\prime\prime\prime}g+\frac{f^{\mathrm{v}}gg}{24f}\\
G={}&-\frac{ff^{\prime}g^{\prime}}{12g}-\tfrac1{12}f^{\prime\prime}g^{\prime}-\frac{fg^{\prime}g^{\prime\prime}}{12g}-\tfrac1{12}g^{\prime\prime}g^{\prime\prime}+\frac{ffg^{\prime\prime\prime}}{24g}+\tfrac1{12}fg^{\prime\prime\prime\prime}+\tfrac1{24}gg^{\mathrm{v}}\\
H={}&-\frac{ff^{\prime}h^{\prime}}{12h}-\frac{f^{\prime\prime}gh^{\prime}}{12h}-\frac{fg^{\prime}h^{\prime\prime}}{12h}-\frac{gg^{\prime\prime}h^{\prime\prime}}{12h}+\frac{ffh^{\prime\prime\prime}}{24h}+\frac{fgh^{\prime\prime\prime\prime}}{12h}+\frac{ggh^{\mathrm{v}}}{24h}
\end{aligned}
\]

\Article{30}
Die Werthe der sieben Bestandtheile von \(F\) ergeben sich der Reihe nach
\[
\begin{aligned}
1)\quad&-\frac{kk\cos T^2}{12aacc}\mathord{.}ss\\
2)\quad&-\frac{kk\cos T^2}{12aa(1-ee)cc}\mathord{.}(1-2eess+ees^4)\\
3)\quad&+\frac{kk\sin T^2}{12aa(1-ee)cc}\mathord{.}(1-2eess+ees^4)\\
4)\quad&+\frac{eekk\cos T^2}{4aa(1-ee)^2}\mathord{.}(1-2eess+ees^4)\\
5)\quad&-\frac{kk\sin T^2}{24aacc}\mathord{.}ss\\
6)\quad&+\frac{kk\cos T^2}{12aa(1-ee)cc}\mathord{.}(1-2eess+ees^4)\\
7)\quad&+\frac{kk\cos T^2}{24aa(1-ee)^2cc}\mathord{.}(2-3ee+(ee+2e^4)ss-(2ee+e^4)s^4)
\end{aligned}
\]
Hier destruiren die Bestandtheile 2 und 6 einander; 1, 4 und 7 vereinigen sich zu
\[
+\frac{kk\cos T^2}{24aa(1-ee)^2}\mathord{.}(2+3ee+(2ee-12e^4)ss+5e^4s^4)
\]
die Bestandtheile 3 und 5 hingegen zu
\[
+\frac{kk\sin T^2}{24aa(1-ee)cc}\mathord{.}(2-(1+3ee)ss+2ees^4)
\]
oder, da \(2-(1+3ee)ss+2ees^4\) identisch ist mit \(2cckk+(1-ee)ss\), zu
\[
+\frac{k^4\sin T^2}{12aa(1-ee)}+\frac{kk\sin T^2}{24aacc}\mathord{.}ss
\]
Indem man nun noch \(\frac{k^4\sin T^2}{12aa(1-ee)}\) in
\[
\frac{k^4}{12aa(1-ee)}-\frac{k^4\sin T^2}{12aa(1-ee)}
\]
verwandelt, und alles vereinigt, erhält man
\begingroup\fontsize{10}{12}\selectfont
\[
F=\frac{k^4}{12aa(1-ee)}+\frac{kk\sin T^2\operatorname{tang}B^2}{24aa}+\frac{kk\cos T^2}{24aa(1-ee)^2}\mathord{.}(5ee+(4ee-14e^4)ss+5e^4s^4)
\]
\endgroup
%
\SourceLeaf{332}%
und hieraus, in Gemässheit von \(t=\tau(1+Frr)\),
\[
\begin{aligned}
t=\tau\{1+\frac{k^4}{12aa(1-ee)}\mathord{.}rr+\tfrac1{24}\tau\tau\\
{}+\frac1{24k^4}(5ee+(4ee-14e^4)ss+5e^4s^4)\beta\beta\}\quad .\ .\quad(9)
\end{aligned}
\]
\Article{31}
Für die sieben Bestandtheile von \(G\) ergeben sich folgende Werthe:
\[
\begin{aligned}
1)\quad&+\frac{kk\sin T^2}{12aacc}\mathord{.}ss\\
2)\quad&+\frac{kk\sin T^2}{12aa(1-ee)cc}\mathord{.}(1-2eess+ees^4)\\
3)\quad&-\frac{eekk\sin T^2}{4aa(1-ee)}\mathord{.}ss\\
4)\quad&-\frac{3e^4kk\cos T^2}{4aa(1-ee)^2}\mathord{.}ccss\\
5)\quad&-\frac{kk\sin T^2}{24aacc}\mathord{.}ss\\
6)\quad&+\frac{eekk\sin T^2}{4aa(1-ee)}\mathord{.}ss\\
7)\quad&-\frac{eekk\cos T^2}{8aa(1-ee)^2}\mathord{.}(1-(2+2ee)ss+3ees^4)
\end{aligned}
\]
Hier destruiren die Theile 3 und 6 einander; die übrigen vereinigen sich, indem man einerseits 1, 2 und 5, andererseits 4 und 7 zusammenfasst, in
\[
\begin{aligned}
&+\frac{kk\sin T^2}{24aa(1-ee)cc}\mathord{.}(2+(1-5ee)ss+2ees^4)\\
&-\frac{eekk\cos T^2}{8aa(1-ee)^2}\mathord{.}(1-(2-4ee)ss-3ees^4)
\end{aligned}
\]
Das erste Glied verwandelt sich, da \(2+(1-5ee)ss+2ees^4\) mit \(2cckk+3(1-ee)ss\) identisch ist, in
\[
\frac{k^4\sin T^2}{12aa(1-ee)}+\frac{kk\sin T^2}{8aacc}\mathord{.}ss
\]
Lösen wir hier \(\frac{k^4\sin T^2}{12aa(1-ee)}\) in \(\frac{k^4}{12aa(1-ee)}-\frac{kk\cos T^2}{12aa(1-ee)}\mathord{.}(1-eess)\) auf, so gibt die Vereinigung aller Theile
\[
\begin{aligned}
G={}&\frac{k^4}{12aa(1-ee)}+\frac{kk\sin T^2\operatorname{tang}B^2}{8aa}\\
&-\frac{kk\cos T^2}{24aa(1-ee)^2}\mathord{.}(2+ee-(8ee-14e^4)ss-9e^4s^4)
\end{aligned}
\]
und hieraus, in Gemässheit von \(b=\beta(1+Grr)\),
\[
\begin{aligned}
b=\beta\{1+\frac{k^4}{12aa(1-ee)}\mathord{.}rr+\tfrac18\tau\tau\\
{}-\frac1{24k^4}\mathord{.}(2+ee-(8ee-14e^4)ss-9e^4s^4)\beta\beta\}\quad .\ .\quad(10)
\end{aligned}
\]
%
\SourceLeaf{333}%
\Article{32}
Endlich ergeben sich die Werthe der sieben Bestandtheile von \(H\) folgendermaassen:
\[
\begin{aligned}
1)\quad&-\frac{kk\cos T^2}{aacc}\mathord{.}ss\\
2)\quad&-\frac{kk\cos T^2}{12aa(1-ee)cc}\mathord{.}(1-2eess+ees^4)\\
3)\quad&+\frac{kk\sin T^2}{12aacc}\mathord{.}ss\\
4)\quad&+\frac{eekk\cos T^2}{4aa(1-ee)}\mathord{.}ss\\
5)\quad&-\frac{kk\sin T^2}{24aacc}\mathord{.}ss\\
6)\quad&+\frac{kk\cos T^2}{12aacc}\mathord{.}ss\\
7)\quad&+\frac{kk\cos T^2}{24aa(1-ee)cc}\mathord{.}(1+ss-2ees^4)
\end{aligned}
\]
Die Glieder 1 und 6 destruiren einander; die übrigen ergeben durch ihre Vereinigung
\[
H=\frac{kk\sin T^2}{24aacc}\mathord{.}ss-\frac{kk\cos T^2}{24aa(1-ee)}\mathord{.}(1-10eess)
\]
woraus, in Gemässheit von \(l=\lambda(1+Hrr)\) hervorgeht
\[
l=\lambda(1+\tfrac1{24}\tau\tau-\frac{1-ee}{24k^4}\mathord{.}(1-10eess)\beta\beta)\quad .\ .\ .\ .\ .\ .\quad(11)
\]

Die Formeln 9, 10, 11, welche die Auflösung unsrer Aufgabe in sich fassen, unterscheiden sich von den Formeln III, II, I, (Artt. 25, 24, 23) bloss darin, dass jene innerhalb der Parenthesen da \(\tau\) und \(\beta\) haben, wo in diesen \(t\) und \(b\) steht, was, wie man leicht sieht, in den Endresultaten nur Unterschiede fünfter Ordnung hervorbringt: da nun jene, wie aus ihrer Ableitung erhellet, bis zur fünften Ordnung ausschl. genau sind, so ist bewiesen, dass auch die nach der ersten Methode gefundenen Formeln I, II, III (Art. 23---25) dieselbe Genauigkeit besitzen.

\Article{33}
Zur numerischen Berechnung wird man die Formeln 9, 10, 11 lieber in folgende logarithmische Form bringen, bei welcher offenbar der Grad der Genauigkeit unverändert bleibt; \(M\) bezeichnet darin den Modulus des gewählten Logarithmensystems:
%
\SourceLeaf{334}%
\[
\begin{aligned}
\log t={}&\log\tau+\frac{Mk^4}{12aa(1-ee)}\mathord{.}rr+\tfrac1{24}M\tau\tau\\
&+\frac M{24k^4}(5ee+(4ee-14e^4)ss+5e^4s^4)\beta\beta\\
\log b={}&\log\beta+\frac{Mk^4}{12aa(1-ee)}\mathord{.}rr+\tfrac18M\tau\tau\\
&-\frac M{24k^4}(2+ee-(8ee-14e^4)ss-9e^4s^4)\beta\beta\\
\log l={}&\log\lambda+\tfrac1{24}M\tau\tau-\frac{(1-ee)M}{24k^4}(1-10eess)\beta\beta
\end{aligned}
\]

Da, wie man leicht sieht, in allen bisher entwickelten Formeln die Grössen \(t,\tau,b,\beta,l,\lambda\) als in Theilen des Halbmessers ausgedrückt angenommen sind, so wird man, wenn jene in Secunden ausgedrückt und dieselben Bezeichnungen für sie beibehalten werden sollen, den Formeln für \(\tau,\beta,\lambda\) (Art. 29) noch den Factor \(\frac1\rho\) beifügen müssen; in den Gleichungen 9, 10, 11 hingegen, so wie in den daraus abgeleiteten logarithmischen, muss den Gliedern, die \(\tau\tau\) oder \(\beta\beta\) enthalten, noch der Factor \(\rho\rho\) zugesetzt werden, wo \(\rho\) (eben so wie oben Art. 16 und 19) die Grösse des Bogens von einer Secunde in Theilen des Halbmessers bedeutet. Behält man nun auch noch \(\mu\) in der oben gebrauchten Bedeutung bei, nemlich
\[
\mu=\tfrac1{12}M\rho\rho
\]
und schreibt zur Abkürzung
\[
\begin{aligned}
(1)&=\frac{k}{a\rho}\\
(2)&=\frac{k^3}{a(1-ee)\rho}\\
(3)&=\frac{Mk^4}{12aa(1-ee)}\\
(4)&=\frac{\mu}{2k^4}(5ee+(4ee-14e^4)ss+5e^4s^4)\\
(5)&=\frac{\mu}{2k^4}(2+ee-(8ee-14e^4)ss-9e^4s^4)\\
(6)&=\frac{(1-ee)\mu}{2k^4}(1-10eess)\\
(7)&=\tfrac12\mu
\end{aligned}
\]
so ist unsre Auflösung in folgenden sechs Formeln enthalten:
\[
\begin{aligned}
\tau&=(1)r\sin T\operatorname{tang}B\\
\beta&=(2)r\cos T\\
\lambda&=(1)r\sin T\sec B\\
\log t&=\log\tau+(3)rr+(4)\beta\beta+(7)\tau\tau\\
\log b&=\log\beta+(3)rr-(5)\beta\beta+3(7)\tau\tau\\
\log l&=\log\lambda-(6)\beta\beta+(7)\tau\tau
\end{aligned}
\]
%
\SourceLeaf{335}%
\Article{34}
Von den sieben Coëfficienten (1), (2) u.\,s.\,w. ist der letzte constant, nemlich
\[
\log(7)=7{,}6287228032(-20)
\]
und
\[
\log3(7)=8{,}1058440580(-20)
\]
die übrigen werden, sobald bestimmte Werthe für die Dimensionen des Ellipsoids gewählt sind, Functionen der Breite \(B\), und lassen sich also in eine Tafel bringen, deren Argument \(B\) ist. Steht eine solche Tafel zu Gebote, so ist die Rechnung nach dieser Methode für das Ellipsoid eben so bequem, wie die Rechnung für die Kugel.

Ich füge am Schlusse dieser Abhandlung eine solche Tafel für die Zone von \(51^{0}\) bis \(54^{0}\) bei, in welcher die Werthe von \(B\) von Minute zu Minute fortschreiten, und bemerke dazu folgendes.

Von den Ellipsoidelementen ist die Tafel nur in so fern abhängig, als darin eine bestimmte Abplattung oder ein bestimmter Werth von \(e\) zum Grunde gelegt ist, derjenige nemlich, welchen die letzte von \textsc{Bessel} ausgeführte Rechnung ergeben hat, und der auch der der ersten Abhandlung beigefügten Tafel zum Grunde liegt (s. Art. 5). Damit der Zahlenwerth von \(a\) bloss von der Abplattung abhängig werde, ist als Einheit nicht die Toise oder ein sonstiges willkürliches Maass angenommen, sondern der zehnmillionste Theil des Erdmeridians, wonach also \(a\) unmittelbar durch \(e\) vermittelst der Gleichung
\[
\begin{aligned}
\pi a(1-\tfrac14ee-\frac{1\mathord{.}3}{4\mathord{.}16}e^4-\frac{1\mathord{.}3\mathord{.}15}{4\mathord{.}16\mathord{.}36}e^6\\
{}-\frac{1\mathord{.}3\mathord{.}15\mathord{.}35}{4\mathord{.}16\mathord{.}36\mathord{.}64}e^8
-\frac{1\mathord{.}3\mathord{.}15\mathord{.}35\mathord{.}63}{4\mathord{.}16\mathord{.}36\mathord{.}64\mathord{.}100}e^{10}-\text{u.\,s.\,w.})\\
=20000000
\end{aligned}
\]
deren Gesetz offenbar ist, gefunden werden kann, oder vermittelst der ihr gleichgeltenden
\[
a=\frac{20000000}{\pi}(1+\tfrac14ee+\tfrac7{64}e^4+\tfrac{15}{256}e^6+\tfrac{579}{16384}\mathord{.}e^8+\tfrac{1515}{65536}e^{10}+\text{u.\,s.\,w.})
\]
Man findet so, mit jenem Werthe von \(e\).
\[
\begin{aligned}
a&=6376851{,}447\\
\log a&=6{,}8046062999
\end{aligned}
\]
Es versteht sich, dass bei Anwendung unsrer Tafel auch \(r\) erst in derselben Einheit ausgedrückt sein muss; um dies zu erreichen, wird man (gemäss dem von
%
\SourceLeaf{336}%
\textsc{Bessel} in Toisen angegebenen Werthe von \(a\), Art. 5), wenn \(r\) ursprünglich in Toisen ausgedrückt war, zu dem Logarithmen hinzusetzen haben
\[
0{,}2897827662
\]
oder, wenn \(r\) ursprünglich in französischen gesetzlichen Metern gegeben war, wird von dem Logarithmen subtrahirt werden müssen
\[
0{,}0000371638
\]

Die Glieder, welche die Factoren (3), (4) u.\,s.\,w. enthalten, können als Correctionen betrachtet werden, durch welche die genäherten Logarithmen \(\log\tau,\log\beta,\log\lambda\) in die berichtigten \(\log t,\log b,\log l\) verwandelt werden. Diese Correctionen sind in allen Fällen, für welche unsre Methode angewandt werden soll, nur sehr kleine Decimalbrüche, und da jene Logarithmen in der Regel siebenzifrig gerechnet werden, so ist es bequem, auch jene Correctionen sofort in Einheiten der siebenten Decimale ausgedrückt zu erhalten. Dies geschieht, indem man den Coëfficienten (3), (4) u.\,s.\,w. anstatt der im vorhergehenden Art. angegebenen Werthe zehnmillionenmal grössere beilegt, oder ihre Logarithmen um sieben Einheiten vergrössert. Auf diese Weise sind sie in unsrer Tafel angesetzt, und so wird denn auch
\[
\begin{aligned}
\log(7)&=4{,}62872\ (-10)\\
\log3(7)&=5{,}10584\ (-10)
\end{aligned}
\]
gesetzt werden. Übrigens sind auch so noch (3), (4), (5), (6), eben so wie (1) und (2) ächte Brüche, oder ihre Logarithmen an sich negativ: in der Tafel stehen sie aber nach üblicher Art, indem sämmtlichen Logarithmen 10 Einheiten geborgt sind.

\Article{35}
Von der Benutzung unsrer Formeln zur Auflösung der zu Anfang dieser Abhandlung aufgestellten Aufgabe gilt nun alles, was oben (Art. 20) in Beziehung auf dieselbe Aufgabe für die Kugelfläche gesagt ist, fast unverändert und unter geringen Modificationen. Bezeichnet man die wirklich gegebenen Grössen, nemlich die Breite und das Azimuth an dem ersten Orte mit \(B^{0}\) und \(T^{0}\), so wird man zuerst, von einem genäherten Werthe von \(T\) ausgehend (wofür man in Er%
%
\SourceLeaf{337}%
mangelung aller andern Kenntniss \(T^{0}\) annehmen mag), die vier Formeln berechnen
\[
\begin{aligned}
\varbeta&=(2)r\cos T\\
B&=B^{0}-\tfrac12\varbeta\\
\tau&=(1)r\sin T\operatorname{tang}B\\
T&=T^{0}-\tfrac12\tau
\end{aligned}
\]
und zwar wird man den Werth von (2), der aus der Tafel mit dem Argument \(B\) entnommen werden sollte, das erstemal mit dem Argument \(B^{0}\) entnehmen können, wenn man nicht durch Schätzung einen schon mehr genäherten Werth von \(B\) anticipiren zu können glaubt; den Werth von (1) nimmt man aus der Tafel mit dem eben gefundenen Werthe von \(B\).

Dieselbe Rechnung wiederholt man mit dem durch die vierte Gleichung gefundenen Werthe von \(T\), indem man (1) und (2) mit dem schon verbesserten \(B\) aus der Tafel entlehnt; und so macht man nöthigenfalls eine abermalige Wiederholung, bis das Resultat zum Stehen kommt, d.\,i. bis man durch die vierte Formel denselben Werth von \(T\) wiedererhält, von dem man zuletzt ausgegangen war. Zu allen diesen Rechnungen wird man nur fünfzifrige Logarithmen verwenden.

Bei den weitern Wiederholungen wird man die Rechnung mit siebenzifrigen Logarithmen führen, die logarithmischen Correctionen von \(\log\tau\) und \(\log\beta\) mit zuziehen, und \(B=B^{0}-\tfrac12b,\ T=T^{0}-\tfrac12t\) setzen. Erst wenn auch diese Rechnung stehende Resultate gegeben hat, wird man auch \(\lambda\) und \(l\) nach den am Schluss des 33. Art. gegebenen Formeln berechnen. Zur Erläuterung dieser Vorschriften mögen hier die Hauptmomente eines Beispiels stehen, welches eben so wie oben Art. 20 bei der sphärischen Rechnung von der Dreiecksseite Brocken-Inselsberg hergenommen ist.

Bei der ellipsoidischen Rechnung ist die Breite des Brockens
\[
=51^{0}\ 48^{\prime}\ 1^{\prime\prime}\ 9294=B^{0}
\]
das Azimuth der Seite Brocken-Inselsberg
\[
=5^{0}\ 42^{\prime}\ 21^{\prime\prime}\ 7699=T^{0}
\]
Der Logarithm der Dreiecksseite in Toisen ist bis auf die siebente Decimale derselbe wie in der conformen Darstellung auf der Kugelfläche, nemlich \(=4{,}7353929\), folglich in der unsrer Hülfstafel zum Grunde liegenden Einheit \(\log r=5{,}0251757\).
%
\SourceLeaf{338}%
\par\indent Wenn man, Behuf der ersten Annäherung, \(T=5^{0}\ 42^{\prime}\ 22^{\prime\prime}\), und aus der Tafel mit Argument \(51^{0}\ 48^{\prime}\) den Logarithmen von \((2)=8{,}51004\) setzt, so findet sich \(\varbeta=3412^{\prime\prime},\ B=51^{0} 19^{\prime}36^{\prime\prime}\); und, wenn man hiemit \(\log(1)=8{,}50893\) setzt. \(\tau=425\) und \(T=5^{0}\ 38^{\prime}\ 49^{\prime\prime}\). Eine neue Rechnung mit diesem Werthe, wobei man (mit dem vorher gefundenen Werthe von \(B\)) \(\log(2)=8{,}51007\) setzt, ergibt
\[
\varbeta=3413^{\prime\prime},\quad B=51^{0}\ 19^{\prime}\ 35^{\prime\prime},\quad\tau=420^{\prime\prime}\ 5,\quad T=5^{0}\ 38^{\prime}\ 51^{\prime\prime}\ 5
\]
Mit dem gefundenen Werthe von \(B\) entlehnt man aus der Tafel
\[
\begin{aligned}
\log(1)&=8{,}5089337\\
\log(2)&=8{,}5100716\\
\log(3)&=1{,}94876\\
\log(4)&=3{,}32553\\
\log(5)&=4{,}92770\\
\log(6)&=4{,}61132
\end{aligned}
\]
Mit \(T=5^{0}\ 38^{\prime}\ 51^{\prime\prime}\ 5\) findet sich zuvörderst \(\log\varbeta=3{,}5331341\), oder \(\varbeta=3412^{\prime\prime}\ 983\), und indem man hier noch einmal \(\varbeta\) anstatt \(b\) anwendet, \(B=51^{0} 19^{\prime}35^{\prime\prime}\ 4379\). Hiemit ferner \(\log\tau=2{,}6238475\). Hiernächst findet man, in Einheiten der siebenten Decimale
\[
\begin{aligned}
(3)rr&=99{,}80\\
(4)\beta\beta&=2{,}46\\
(5)\beta\beta&=98{,}62\\
(6)\beta\beta&=47{,}60\\
3(7)\tau\tau&=2{,}26\\
(7)\tau\tau&=0{,}75
\end{aligned}
\]
und hiemit die logarithmischen Correctionen
\[
\begin{aligned}
\text{von}\quad\log\beta\quad .\ .\ .\ .\ .\quad&+\phantom{10}3\\
\log\tau\quad .\ .\ .\ .\ .\quad&+103\\
\log\lambda\quad .\ .\ .\ .\ .\quad&-\phantom{1}47
\end{aligned}
\]
Man hätte diese Rechnung auch schon mit den frühern Werthen von \(\log\beta\) und \(\log\tau\) machen können, ohne ein anderes Resultat zu erhalten; es würde dann sogleich mit \(\log b=3{,}5331344\) der Werth von \(b=3412^{\prime\prime}\ 985\), und \(B=51^{0} 19^{\prime}35^{\prime\prime}4369\)
%
\SourceLeaf{339}%
sich ergeben haben. Auf \(\log\tau\) hat dies keinen ändernden Einfluss; wir haben mithin \(\log t=2{,}6238578,\ t=420^{\prime\prime}\ 5889,\ T=5^{0} 38^{\prime}51^{\prime\prime}4755\). Wollte man mit diesem Werthe von \(T\) die Rechnung noch einmal durchgehen, so würde \(B\) keine Änderung erleiden; für \(\log\tau\) würde man finden \(2{,}6238470\), also \(\log t=2{,}6238573,\ t=420^{\prime\prime}\ 5884\), mithin \(T=5^{0} 38^{\prime}51^{\prime\prime}4757\). Eine nochmalige Rechnung mit diesem Werthe würde gar keine Änderung hervorbringen, und offenbar hätte man auch bei dem vorhergehenden Resultate schon stehen bleiben können, da bei der Anwendung siebenzifriger Logarithmen die vierte Decimale der Secunde um eine oder einige Einheiten schwankend bleiben kann. Das Endresultat ist also
\[
\begin{gathered}
\text{Breite von Inselsberg}=B^{0}-b=50^{0}\ 51^{\prime}\ 8^{\prime\prime}\ 9444\\
\text{Azimuth der Seite Inselsberg-Brocken}=180^{0}+T^{0}-t\\
=185^{0}\ 35^{\prime}\ 21^{\prime\prime}\ 1815
\end{gathered}
\]
Endlich findet sich für den Längenunterschied
\[
\begin{aligned}
\log\lambda&=2{,}7313519\\
\log l&=2{,}7313472\\
l&=538^{\prime\prime}7002=0^{0}\ 8^{\prime}\ 58^{\prime\prime}\ 7002
\end{aligned}
\]

Es ist übrigens nicht nöthig, hier die am Schluss des Art. 20 gemachten Bemerkungen zu wiederholen, welche auch hier ihre vollkommene Geltung behalten.
\par\medskip\centerline{\rule{.25\textwidth}{.3pt}}
%
\clearpage
\SourceLeaf{340}
\pdfbookmark[0]{Tafel.}{orig-geodaesie2-tafel}\hypertarget{orig-geodaesie2-tafel}{}\zlabel{orig-geodaesie2-tafel}
\thispagestyle{empty}
\vspace*{.32\textheight}
\begin{center}\Large TAFEL.\end{center}
\clearpage
%
\clearpage
\SourceLeaf{342}
\begingroup
\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{5pt}
\GaussNewcommand{\arraystretch}{1.09}
\begin{center}
\begin{tabular}{||r||r|r|r|r|r|r||}
\hline\hline
\(B\)&\(\log(1)\)&\(\log(2)\)&\(\log(3)\)&\(\log(4)\)&\(\log(5)\)&\(\log(6)\)\\
\hline
\(51^{\circ}\ 0^{\prime}\) & \(8.5089417\) & \(8.5100959\) & \(1.94879\) & \(3.32421\) & \(4.92773\) & \(4.61145\)\\
\(1\) & \(13\) & \(47\) & \(79\) & \(27\) & \(73\) & \(45\)\\
\(2\) & \(09\) & \(34\) & \(79\) & \(34\) & \(73\) & \(44\)\\
\(3\) & \(05\) & \(22\) & \(79\) & \(41\) & \(72\) & \(43\)\\
\(4\) & \(8.5089401\) & \(8.5100909\) & \(78\) & \(48\) & \(72\) & \(43\)\\
\(5\) & \(8.5089397\) & \(8.5100897\) & \(78\) & \(55\) & \(72\) & \(42\)\\
\(6\) & \(93\) & \(85\) & \(78\) & \(61\) & \(72\) & \(41\)\\
\(7\) & \(88\) & \(72\) & \(78\) & \(68\) & \(72\) & \(41\)\\
\(8\) & \(84\) & \(60\) & \(78\) & \(75\) & \(72\) & \(40\)\\
\(9\) & \(80\) & \(47\) & \(78\) & \(82\) & \(71\) & \(39\)\\[3pt]
\(10\) & \(8.5089376\) & \(8.5100835\) & \(1.94877\) & \(3.32488\) & \(4.92771\) & \(4.61138\)\\
\(11\) & \(72\) & \(23\) & \(77\) & \(3.32495\) & \(71\) & \(38\)\\
\(12\) & \(68\) & \(8.5100810\) & \(77\) & \(3.32502\) & \(71\) & \(37\)\\
\(13\) & \(64\) & \(8.5100798\) & \(77\) & \(09\) & \(71\) & \(36\)\\
\(14\) & \(59\) & \(85\) & \(77\) & \(15\) & \(71\) & \(36\)\\
\(15\) & \(55\) & \(73\) & \(77\) & \(22\) & \(70\) & \(35\)\\
\(16\) & \(51\) & \(61\) & \(76\) & \(29\) & \(70\) & \(34\)\\
\(17\) & \(47\) & \(48\) & \(76\) & \(36\) & \(70\) & \(34\)\\
\(18\) & \(43\) & \(36\) & \(76\) & \(42\) & \(70\) & \(33\)\\
\(19\) & \(39\) & \(23\) & \(76\) & \(49\) & \(70\) & \(32\)\\[3pt]
\(20\) & \(8.5089335\) & \(8.5100711\) & \(1.94876\) & \(3.32556\) & \(4.92770\) & \(4.61132\)\\
\(21\) & \(31\) & \(8.5100699\) & \(76\) & \(63\) & \(69\) & \(31\)\\
\(22\) & \(26\) & \(86\) & \(75\) & \(69\) & \(69\) & \(30\)\\
\(23\) & \(22\) & \(74\) & \(75\) & \(76\) & \(69\) & \(29\)\\
\(24\) & \(18\) & \(61\) & \(75\) & \(83\) & \(69\) & \(29\)\\
\(25\) & \(14\) & \(49\) & \(75\) & \(90\) & \(69\) & \(28\)\\
\(26\) & \(10\) & \(37\) & \(75\) & \(3.32596\) & \(69\) & \(27\)\\
\(27\) & \(06\) & \(24\) & \(75\) & \(3.32603\) & \(68\) & \(27\)\\
\(28\) & \(8.5089302\) & \(12\) & \(74\) & \(10\) & \(68\) & \(26\)\\
\(29\) & \(8.5089298\) & \(8.5100600\) & \(74\) & \(17\) & \(68\) & \(25\)\\[3pt]
\(30\) & \(8.5089293\) & \(8.5100587\) & \(1.94874\) & \(3.32623\) & \(4.92768\) & \(4.61125\)\\
\(31\) & \(89\) & \(75\) & \(74\) & \(30\) & \(68\) & \(24\)\\
\(32\) & \(85\) & \(62\) & \(74\) & \(37\) & \(68\) & \(23\)\\
\(33\) & \(81\) & \(50\) & \(74\) & \(44\) & \(67\) & \(23\)\\
\(34\) & \(77\) & \(38\) & \(73\) & \(50\) & \(67\) & \(22\)\\
\(35\) & \(73\) & \(25\) & \(73\) & \(57\) & \(67\) & \(21\)\\
\(36\) & \(69\) & \(13\) & \(73\) & \(64\) & \(67\) & \(20\)\\
\(37\) & \(65\) & \(8.5100501\) & \(72\) & \(70\) & \(67\) & \(20\)\\
\(38\) & \(60\) & \(8.5100488\) & \(73\) & \(77\) & \(67\) & \(19\)\\
\(39\) & \(56\) & \(76\) & \(73\) & \(84\) & \(66\) & \(18\)\\[3pt]
\(40\) & \(8.5089252\) & \(8.5100463\) & \(1.94872\) & \(3.32691\) & \(4.92766\) & \(4.61118\)\\
\(41\) & \(48\) & \(51\) & \(72\) & \(3.32697\) & \(66\) & \(17\)\\
\(42\) & \(44\) & \(39\) & \(72\) & \(3.32704\) & \(66\) & \(16\)\\
\(43\) & \(40\) & \(26\) & \(72\) & \(11\) & \(66\) & \(16\)\\
\(44\) & \(36\) & \(14\) & \(72\) & \(17\) & \(66\) & \(15\)\\
\(45\) & \(32\) & \(0.5100402\) & \(72\) & \(24\) & \(65\) & \(14\)\\
\(46\) & \(27\) & \(8.5100389\) & \(71\) & \(31\) & \(65\) & \(14\)\\
\(47\) & \(23\) & \(77\) & \(71\) & \(37\) & \(65\) & \(13\)\\
\(48\) & \(19\) & \(65\) & \(71\) & \(44\) & \(65\) & \(12\)\\
\(49\) & \(15\) & \(52\) & \(71\) & \(51\) & \(65\) & \(11\)\\[3pt]
\(50\) & \(8.5089211\) & \(8.5100340\) & \(1.94871\) & \(3.32757\) & \(4.92765\) & \(4.61111\)\\
\hline\hline
\end{tabular}
\end{center}
\endgroup
\clearpage
%
\clearpage
\SourceLeaf{343}
\begingroup
\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{5pt}
\GaussNewcommand{\arraystretch}{1.09}
\begin{center}
\begin{tabular}{||r||r|r|r|r|r|r||}
\hline\hline
\(B\)&\(\log(1)\)&\(\log(2)\)&\(\log(3)\)&\(\log(4)\)&\(\log(5)\)&\(\log(6)\)\\
\hline
\(51^{\circ}\ 50^{\prime}\) & \(8.5089211\) & \(8.5100340\) & \(1.94871\) & \(3.32757\) & \(4.92765\) & \(4.61111\)\\
\(51\) & \(07\) & \(28\) & \(71\) & \(64\) & \(64\) & \(10\)\\
\(52\) & \(8.5089203\) & \(15\) & \(70\) & \(71\) & \(64\) & \(09\)\\
\(53\) & \(8.5089199\) & \(8.5100303\) & \(70\) & \(78\) & \(64\) & \(09\)\\
\(54\) & \(95\) & \(8.5100291\) & \(70\) & \(84\) & \(64\) & \(08\)\\
\(55\) & \(90\) & \(78\) & \(70\) & \(91\) & \(64\) & \(07\)\\
\(56\) & \(86\) & \(66\) & \(70\) & \(3.32798\) & \(64\) & \(07\)\\
\(57\) & \(82\) & \(54\) & \(70\) & \(3.32804\) & \(63\) & \(06\)\\
\(58\) & \(78\) & \(41\) & \(69\) & \(11\) & \(63\) & \(05\)\\
\(59\) & \(74\) & \(29\) & \(69\) & \(18\) & \(63\) & \(05\)\\[3pt]
\(52\ 0\) & \(8.5089170\) & \(8.5100217\) & \(1.94869\) & \(3.32824\) & \(4.92763\) & \(4.61104\)\\
\(1\) & \(66\) & \(8.5100204\) & \(69\) & \(31\) & \(63\) & \(03\)\\
\(2\) & \(62\) & \(8.5100192\) & \(69\) & \(38\) & \(63\) & \(02\)\\
\(3\) & \(58\) & \(80\) & \(69\) & \(44\) & \(62\) & \(02\)\\
\(4\) & \(53\) & \(67\) & \(68\) & \(51\) & \(62\) & \(01\)\\
\(5\) & \(49\) & \(55\) & \(68\) & \(58\) & \(62\) & \(00\)\\
\(6\) & \(45\) & \(43\) & \(68\) & \(64\) & \(62\) & \(4.61100\)\\
\(7\) & \(41\) & \(30\) & \(68\) & \(71\) & \(62\) & \(4.61099\)\\
\(8\) & \(37\) & \(18\) & \(68\) & \(78\) & \(62\) & \(98\)\\
\(9\) & \(33\) & \(8.5100106\) & \(68\) & \(84\) & \(61\) & \(98\)\\[3pt]
\(10\) & \(8.5089129\) & \(8.5100094\) & \(1.94868\) & \(3.32891\) & \(4.92761\) & \(4.61097\)\\
\(11\) & \(25\) & \(81\) & \(67\) & \(3.32898\) & \(61\) & \(96\)\\
\(12\) & \(21\) & \(69\) & \(67\) & \(3.32904\) & \(61\) & \(96\)\\
\(13\) & \(17\) & \(57\) & \(67\) & \(11\) & \(61\) & \(95\)\\
\(14\) & \(12\) & \(44\) & \(67\) & \(17\) & \(61\) & \(94\)\\
\(15\) & \(08\) & \(32\) & \(67\) & \(24\) & \(60\) & \(94\)\\
\(16\) & \(04\) & \(20\) & \(67\) & \(31\) & \(60\) & \(93\)\\
\(17\) & \(8.5089100\) & \(8.5100007\) & \(66\) & \(37\) & \(60\) & \(92\)\\
\(18\) & \(8.5089096\) & \(8.5099995\) & \(66\) & \(44\) & \(60\) & \(91\)\\
\(19\) & \(92\) & \(83\) & \(66\) & \(51\) & \(60\) & \(91\)\\[3pt]
\(20\) & \(8.5089088\) & \(8.5099971\) & \(1.94866\) & \(3.32957\) & \(4.92760\) & \(4.61090\)\\
\(21\) & \(84\) & \(58\) & \(66\) & \(64\) & \(59\) & \(89\)\\
\(22\) & \(80\) & \(46\) & \(66\) & \(71\) & \(59\) & \(89\)\\
\(23\) & \(76\) & \(34\) & \(65\) & \(77\) & \(59\) & \(88\)\\
\(24\) & \(71\) & \(21\) & \(65\) & \(84\) & \(59\) & \(87\)\\
\(25\) & \(67\) & \(8.5099909\) & \(65\) & \(90\) & \(59\) & \(87\)\\
\(26\) & \(63\) & \(8.5099897\) & \(65\) & \(3.32997\) & \(59\) & \(86\)\\
\(27\) & \(59\) & \(85\) & \(65\) & \(3.33004\) & \(58\) & \(85\)\\
\(28\) & \(55\) & \(72\) & \(65\) & \(10\) & \(58\) & \(85\)\\
\(29\) & \(51\) & \(60\) & \(64\) & \(17\) & \(58\) & \(84\)\\[3pt]
\(30\) & \(8.5089047\) & \(8.5099848\) & \(1.94864\) & \(3.33024\) & \(4.92758\) & \(4.61083\)\\
\(31\) & \(43\) & \(36\) & \(64\) & \(30\) & \(58\) & \(83\)\\
\(32\) & \(39\) & \(23\) & \(64\) & \(37\) & \(58\) & \(82\)\\
\(33\) & \(35\) & \(8.5099811\) & \(64\) & \(43\) & \(57\) & \(81\)\\
\(34\) & \(31\) & \(8.5099799\) & \(64\) & \(50\) & \(57\) & \(80\)\\
\(35\) & \(27\) & \(86\) & \(63\) & \(57\) & \(57\) & \(80\)\\
\(36\) & \(22\) & \(74\) & \(63\) & \(63\) & \(57\) & \(79\)\\
\(37\) & \(18\) & \(62\) & \(63\) & \(70\) & \(57\) & \(78\)\\
\(38\) & \(14\) & \(50\) & \(63\) & \(76\) & \(57\) & \(78\)\\
\(39\) & \(10\) & \(37\) & \(63\) & \(83\) & \(56\) & \(77\)\\[3pt]
\(40\) & \(8.5089006\) & \(8.5099725\) & \(1.94863\) & \(3.33090\) & \(4.92756\) & \(4.61076\)\\
\hline\hline
\end{tabular}
\end{center}
\endgroup
\clearpage
%
\clearpage
\SourceLeaf{344}
\begingroup
\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{5pt}
\GaussNewcommand{\arraystretch}{1.09}
\begin{center}
\begin{tabular}{||r||r|r|r|r|r|r||}
\hline\hline
\(B\)&\(\log(1)\)&\(\log(2)\)&\(\log(3)\)&\(\log(4)\)&\(\log(5)\)&\(\log(6)\)\\
\hline
\(52^{\circ}\ 40^{\prime}\) & \(8.5089006\) & \(8.5099725\) & \(1.94863\) & \(3.33090\) & \(4.92756\) & \(4.61076\)\\
\(41\) & \(8.5089002\) & \(13\) & \(62\) & \(3.33096\) & \(56\) & \(76\)\\
\(42\) & \(8.5088998\) & \(8.5099701\) & \(62\) & \(3.33103\) & \(56\) & \(75\)\\
\(43\) & \(94\) & \(8.5099688\) & \(62\) & \(09\) & \(56\) & \(74\)\\
\(44\) & \(90\) & \(76\) & \(62\) & \(16\) & \(56\) & \(74\)\\
\(45\) & \(86\) & \(64\) & \(62\) & \(22\) & \(55\) & \(73\)\\
\(46\) & \(82\) & \(52\) & \(62\) & \(29\) & \(55\) & \(72\)\\
\(47\) & \(78\) & \(40\) & \(61\) & \(36\) & \(55\) & \(72\)\\
\(48\) & \(73\) & \(27\) & \(61\) & \(42\) & \(55\) & \(71\)\\
\(49\) & \(69\) & \(15\) & \(61\) & \(49\) & \(55\) & \(70\)\\[3pt]
\(50\) & \(8.5088965\) & \(8.5099603\) & \(1.94861\) & \(3.33155\) & \(4.92755\) & \(4.61070\)\\
\(51\) & \(61\) & \(8.5099591\) & \(61\) & \(62\) & \(54\) & \(69\)\\
\(52\) & \(57\) & \(78\) & \(61\) & \(69\) & \(54\) & \(68\)\\
\(53\) & \(53\) & \(66\) & \(60\) & \(75\) & \(54\) & \(67\)\\
\(54\) & \(49\) & \(54\) & \(60\) & \(82\) & \(54\) & \(67\)\\
\(55\) & \(45\) & \(42\) & \(60\) & \(88\) & \(54\) & \(66\)\\
\(56\) & \(41\) & \(29\) & \(60\) & \(3.33195\) & \(54\) & \(65\)\\
\(57\) & \(37\) & \(17\) & \(60\) & \(3.33201\) & \(53\) & \(65\)\\
\(58\) & \(33\) & \(8.5099505\) & \(60\) & \(08\) & \(53\) & \(64\)\\
\(59\) & \(29\) & \(8.5099493\) & \(59\) & \(14\) & \(53\) & \(63\)\\[3pt]
\(53\ 0\) & \(8.5088925\) & \(8.5099481\) & \(1.94859\) & \(3.33221\) & \(4.92753\) & \(4.61063\)\\
\(1\) & \(20\) & \(68\) & \(59\) & \(28\) & \(53\) & \(62\)\\
\(2\) & \(16\) & \(56\) & \(59\) & \(34\) & \(53\) & \(61\)\\
\(3\) & \(12\) & \(44\) & \(59\) & \(41\) & \(52\) & \(61\)\\
\(4\) & \(08\) & \(32\) & \(59\) & \(47\) & \(52\) & \(60\)\\
\(5\) & \(04\) & \(20\) & \(59\) & \(54\) & \(52\) & \(59\)\\
\(6\) & \(8.5088900\) & \(8.5099407\) & \(58\) & \(60\) & \(52\) & \(59\)\\
\(7\) & \(8.5088896\) & \(8.5099395\) & \(58\) & \(67\) & \(52\) & \(58\)\\
\(8\) & \(92\) & \(83\) & \(58\) & \(73\) & \(52\) & \(57\)\\
\(9\) & \(88\) & \(71\) & \(58\) & \(80\) & \(51\) & \(57\)\\[3pt]
\(10\) & \(8.5088884\) & \(8.5099359\) & \(1.94858\) & \(3.33286\) & \(4.92751\) & \(4.61056\)\\
\(11\) & \(80\) & \(46\) & \(58\) & \(93\) & \(51\) & \(55\)\\
\(12\) & \(76\) & \(34\) & \(57\) & \(3.33299\) & \(51\) & \(54\)\\
\(13\) & \(72\) & \(22\) & \(57\) & \(3.33306\) & \(51\) & \(54\)\\
\(14\) & \(68\) & \(8.5099310\) & \(57\) & \(13\) & \(51\) & \(53\)\\
\(15\) & \(64\) & \(8.5099298\) & \(57\) & \(19\) & \(51\) & \(52\)\\
\(16\) & \(60\) & \(86\) & \(57\) & \(26\) & \(50\) & \(52\)\\
\(17\) & \(55\) & \(73\) & \(57\) & \(32\) & \(50\) & \(51\)\\
\(18\) & \(51\) & \(61\) & \(56\) & \(39\) & \(50\) & \(50\)\\
\(19\) & \(47\) & \(49\) & \(56\) & \(45\) & \(50\) & \(50\)\\[3pt]
\(20\) & \(8.5088843\) & \(8.5099237\) & \(1.94856\) & \(3.33352\) & \(4.92750\) & \(4.61049\)\\
\(21\) & \(39\) & \(25\) & \(56\) & \(58\) & \(50\) & \(48\)\\
\(22\) & \(35\) & \(13\) & \(56\) & \(65\) & \(49\) & \(48\)\\
\(23\) & \(31\) & \(8.5099200\) & \(56\) & \(71\) & \(49\) & \(47\)\\
\(24\) & \(27\) & \(8.5099188\) & \(55\) & \(78\) & \(49\) & \(46\)\\
\(25\) & \(23\) & \(76\) & \(55\) & \(84\) & \(49\) & \(46\)\\
\(26\) & \(19\) & \(64\) & \(55\) & \(91\) & \(49\) & \(45\)\\
\(27\) & \(15\) & \(52\) & \(55\) & \(3.33397\) & \(49\) & \(44\)\\
\(28\) & \(11\) & \(40\) & \(55\) & \(3.33404\) & \(48\) & \(44\)\\
\(29\) & \(07\) & \(27\) & \(55\) & \(10\) & \(48\) & \(43\)\\[3pt]
\(30\) & \(8.5088803\) & \(8.5099115\) & \(1.94854\) & \(3.33417\) & \(4.92748\) & \(4.61042\)\\
\hline\hline
\end{tabular}
\end{center}
\endgroup
\clearpage
%
\clearpage
\SourceLeaf{345}
\begingroup
\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{5pt}
\GaussNewcommand{\arraystretch}{1.09}
\begin{center}
\begin{tabular}{||r||r|r|r|r|r|r||}
\hline\hline
\(B\)&\(\log(1)\)&\(\log(2)\)&\(\log(3)\)&\(\log(4)\)&\(\log(5)\)&\(\log(6)\)\\
\hline
\(53^{\circ}\ 30^{\prime}\) & \(8.5088803\) & \(8.5099115\) & \(1.94854\) & \(3.33417\) & \(4.92748\) & \(4.61042\)\\
\(31\) & \(8.5088799\) & \(8.5099103\) & \(54\) & \(23\) & \(48\) & \(42\)\\
\(32\) & \(95\) & \(8.5099091\) & \(54\) & \(30\) & \(48\) & \(41\)\\
\(33\) & \(91\) & \(79\) & \(54\) & \(36\) & \(48\) & \(40\)\\
\(34\) & \(87\) & \(67\) & \(54\) & \(43\) & \(47\) & \(39\)\\
\(35\) & \(83\) & \(55\) & \(54\) & \(49\) & \(47\) & \(39\)\\
\(36\) & \(78\) & \(42\) & \(53\) & \(56\) & \(47\) & \(38\)\\
\(37\) & \(74\) & \(30\) & \(53\) & \(62\) & \(47\) & \(37\)\\
\(38\) & \(70\) & \(18\) & \(53\) & \(69\) & \(47\) & \(37\)\\
\(39\) & \(66\) & \(8.5099006\) & \(53\) & \(75\) & \(47\) & \(36\)\\[3pt]
\(40\) & \(8.5088762\) & \(8.5098994\) & \(1.94853\) & \(3.33481\) & \(4.92746\) & \(4.61035\)\\
\(41\) & \(58\) & \(82\) & \(53\) & \(88\) & \(46\) & \(35\)\\
\(42\) & \(54\) & \(70\) & \(53\) & \(3.33494\) & \(46\) & \(34\)\\
\(43\) & \(50\) & \(58\) & \(52\) & \(3.33501\) & \(46\) & \(33\)\\
\(44\) & \(46\) & \(45\) & \(52\) & \(07\) & \(46\) & \(33\)\\
\(45\) & \(42\) & \(33\) & \(52\) & \(14\) & \(46\) & \(32\)\\
\(46\) & \(38\) & \(21\) & \(52\) & \(20\) & \(45\) & \(31\)\\
\(47\) & \(34\) & \(8.5098909\) & \(52\) & \(27\) & \(45\) & \(31\)\\
\(48\) & \(30\) & \(8.5098897\) & \(52\) & \(33\) & \(45\) & \(30\)\\
\(49\) & \(26\) & \(85\) & \(51\) & \(40\) & \(45\) & \(29\)\\[3pt]
\(50\) & \(8.5088722\) & \(8.5098873\) & \(1.94851\) & \(3.33546\) & \(4.92745\) & \(4.61029\)\\
\(51\) & \(18\) & \(61\) & \(51\) & \(53\) & \(45\) & \(28\)\\
\(52\) & \(14\) & \(49\) & \(51\) & \(59\) & \(44\) & \(27\)\\
\(53\) & \(10\) & \(36\) & \(51\) & \(65\) & \(44\) & \(27\)\\
\(54\) & \(06\) & \(24\) & \(51\) & \(72\) & \(44\) & \(26\)\\
\(55\) & \(8.5088702\) & \(12\) & \(50\) & \(78\) & \(44\) & \(25\)\\
\(56\) & \(8.5088698\) & \(8.5098800\) & \(50\) & \(85\) & \(44\) & \(25\)\\
\(57\) & \(94\) & \(8.5098788\) & \(50\) & \(91\) & \(44\) & \(24\)\\
\(58\) & \(90\) & \(76\) & \(50\) & \(3.33598\) & \(43\) & \(23\)\\
\(59\) & \(86\) & \(64\) & \(50\) & \(3.33604\) & \(43\) & \(23\)\\[3pt]
\(54^{\circ}\ 0\) & \(8.5088682\) & \(8.5098752\) & \(1.94850\) & \(3.33611\) & \(4.92743\) & \(4.61022\)\\
\multicolumn{7}{||c||}{\rule{0pt}{140pt}}\\
\hline\hline
\end{tabular}
\end{center}
\endgroup
\clearpage
%
\fancyhead[L]{\small ANZEIGEN.}
\SourceLeaf{346}
\pdfbookmark[0]{Anzeigen. Disquisitiones generales circa superficies curvas.}{orig-anzeigen-curvas}\hypertarget{orig-anzeigen-curvas}{}\zlabel{orig-anzeigen-curvas}
\begin{center}
\Large ANZEIGEN.\par\medskip
\normalsize\rule{.85\textwidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad 1827 November 5.\par
\rule{.85\textwidth}{.3pt}
\end{center}
\hspace*{\parindent}Am 8. October überreichte Hr. Hofr. \textsc{Gauss} der Königl. Societät eine Vorlesung:
\begin{center}\textit{Disquisitiones generales circa superficies curvas.}\end{center}
\hspace*{\parindent}Obgleich die Geometer sich viel mit allgemeinen Untersuchungen über die krummen Flächen beschäftigt haben, und ihre Resultate einen bedeutenden Theil des Gebiets der höhern Geometrie ausmachen, so ist doch dieser Gegenstand noch so weit davon entfernt, erschöpft zu sein, dass man vielmehr behaupten kann, es sei bisher nur erst ein kleiner Theil eines höchst fruchtbaren Feldes angebauet. Der Verf. hat schon vor einigen Jahren durch die Auflösung der Aufgabe, alle Darstellungen einer gegebenen Fläche auf einer andern zu finden, bei welchen die kleinsten Theile ähnlich bleiben, dieser Lehre eine neue Seite abzugewinnen gesucht: der Zweck der gegenwärtigen Abhandlung ist, abermals andere neue Gesichtspunkte zu eröffnen, und einen Theil der neuen Wahrheiten, die dadurch zugänglich werden, zu entwickeln. Wir werden davon hier anzeigen, was ohne zu grosse Weitläuftigkeit verständlich gemacht werden kann, müssen aber dabei im Voraus bemerken, dass sowohl die neuen Begriffsbildungen, als die Theoreme, wenn die grösste Allgemeinheit umfasst werden soll, zum Theil noch einiger Beschränkungen oder nähern Bestimmungen bedürfen, welche hier übergangen werden müssen.
%
\SourceLeaf{347}%
\par\indent Bei Untersuchungen, wo eine Mannigfaltigkeit von Richtungen gerader Linien im Raume ins Spiel kommt, ist es vortheilhaft, diese Richtungen durch diejenigen Punkte auf der Oberfläche einer festen Kugel zu bezeichnen, welche die Endpunkte der mit jenen parallel gezogenen Radien sind: Mittelpunkt und Halbmesser dieser \textit{Hülfskugel} sind hierbei ganz willkürlich; für letztern mag die Lineareinheit gewählt werden. Diess Verfahren kommt im Grunde mit demjenigen überein, welches in der Astronomie in stetem Gebrauch ist, wo man alle Richtungen auf eine fingirte Himmelskugel von unendlich grosem Halbmesser bezieht. Die sphärische Trigonometrie, und einige andere Lehrsätze, welchen der Verf. noch einen neuen von häufiger Anwendbarkeit beigefügt hat, dienen dann zur Auflösung der Aufgaben, welche die Vergleichung der verschiedenen vorkommenden Richtungen darbieten kann.

Wenn man die Richtung der an jedem Punkt einer krummen Fläche auf diese errichteten Normale durch den nach dem angedeuteten Verfahren entsprechenden Punkt der Kugelfläche bezeichnet, also jedem Punkt der krummen Fläche in dieser Beziehung einen Punkt der Oberfläche der Hülfskugel entsprechen lässt, so wird, allgemein zu reden, jeder Linie auf der krummen Fläche eine Linie auf der Oberfläche der Hülfskugel, und jedem Flächenstück von jener ein Flächenstück von dieser entsprechen. Je geringer die Abweichung jenes Stücks von der Ebene ist, desto kleiner wird der entsprechende Theil der Kugelfläche sein, und es ist mithin ein sehr natürlicher Gedanke zum Maassstabe der Totalkrümmung, welche einem Stück der krummen Fläche beizulegen ist, den Inhalt des entsprechenden Stücks der Kugelfläche zu gebrauchen. Der Verf. nennt daher diesen Inhalt die \textit{ganze Krümmung} des entsprechenden Stücks der krummen Fläche. Ausser der Grösse kommt aber zugleich noch die \textit{Lage} der Theile in Betracht, die, ganz abgesehen von dem Grössenverhältniss, in den beiden Stücken entweder eine ähnliche, oder eine verkehrte sein kann: diese beiden Fälle werden durch das der Totalkrümmung vorzusetzende positive oder negative Zeichen unterschieden werden können. Diese Unterscheidung hat jedoch nur insofern eine bestimmte Bedeutung, als die Figuren auf bestimmten Seiten der beiden Flächen gedacht werden: der Verf. nimmt sie bei der Kugelfläche auf der äussern und bei der krummen Fläche auf derjenigen Seite, wo man sich die Normale errichtet denkt, und es folgt dann, dass das positive Zeichen bei convex-convexen oder concav-concaven Flächen (die nicht wesentlich verschieden sind), und das nega%
%
\SourceLeaf{348}%
tive bei concav-convexen Statt hat. Wenn das in Rede stehende Stück der krummen Fläche in dieser Beziehung aus Theilen ungleicher Art besteht, so werden noch nähere Bestimmungen nothwendig, die hier übergangen werden müssen.

Die Vergleichung des Inhalts zweier einander correspondirender Stücke der krummen Fläche und der Oberfläche der Hülfskugel führt nun (auf dieselbe Art wie z.\,B. aus der Vergleichung von Volumen und Masse der Begriff von Dichtigkeit hervorgeht) zu einem neuen Begriffe. Der Verf. nennt nämlich \textit{Krümmungsmaass} in einem Punkt der krummen Fläche den Werth des Bruches, dessen Nenner der Inhalt eines unendlich kleinen Stücks der krummen Fläche in diesem Punkt, und der Zähler der Inhalt des entsprechenden Stücks der Fläche der Hülfskugel, oder die ganze Krümmung jenes Elements ist. Man sieht, dass, in dem Sinn des Verf., ganze Krümmung und Krümmungsmaass bei krummen Flächen dem analog ist, was bei krummen Linien resp. Amplitudo und schlechthin Krümmung genannt wird; er fand Bedenken, die letztern mehr durch Gewohnheit als wegen Angemessenheit recipirten Ausdrücke auf die krummen Flächen zu übertragen. Uebrigens liegt weniger an den Benennungen selbst, als daran, dass ihre Einführung durch prägnante Sätze gerechtfertigt wird.

Die Auflösung der Aufgabe, das Krümmungsmaass in jedem Punkt einer krummen Fläche zu finden, erscheint in verschiedener Gestalt, nach Maassgabe der Art, wie die Natur der krummen Fläche gegeben ist. Die einfachste Art ist, indem die Punkte im Raum allgemein durch drei rechtwinklige Coordinaten \(x,y.\ z\) unterschieden werden, eine Coordinate als Function der beiden andern darzustellen: dabei erhält man den einfachsten Ausdruck für das Krümmungsmaass. Zugleich ergibt sich aber ein merkwürdiger Zusammenhang zwischen diesem Krümmungsmaass und den Krümmungen derjenigen Curven, die durch den Schnitt der krummen Fläche mit Ebenen senkrecht auf dieselbe, hervorgehen. Bekanntlich hat \textsc{Euler} zuerst gezeigt, dass zwei dieser schneidenden Ebenen, die einander gleichfalls unter einem rechten Winkel schneiden, die Eigenschaft haben, dass in der einen der grösste, in der andern der kleinste Krümmungshalbmesser Statt findet, oder richtiger, dass in ihnen die beiden äussersten Krümmungen vorkommen. Hier ergibt sich nun aus dem erwähnten Ausdruck für das Krümmungsmaass, dass dieses einem Bruche gleich wird, dessen Zähler die Einheit, der Nenner das Product der beiden äussersten Krümmungshalbmesser wird. --- Weniger einfach wird der Ausdruck für das Krümmungsmaass, wenn
%
\SourceLeaf{349}%
die Natur der krummen Fläche durch eine Gleichung zwischen \(x,y,z\), bestimmt ist, und noch zusammengesetzter wird jener, wenn die Natur der krummen Fläche dadurch gegeben ist, dass \(x,y,z\) in der Gestalt von Functionen zweier neuen veränderlichen Grössen \(p,q\) dargestellt sind. Im letzten Fall enthält der Ausdruck funfzehn Elemente, nemlich die partiellen Differentialquotienten der ersten und zweiten Ordnung von \(x,y,z\) nach \(p\) und \(q\): allein er ist weniger wichtig an sich, als weil er den Übergang zu einem andern bahnt, der zu den merkwürdigsten Sätzen in dieser Lehre gerechnet werden muss. Bei jener Art, die Natur der krummen Fläche darzustellen, hat der allgemeine Ausdruck für irgend ein Linearelement auf derselben,
\[
\text{oder für}\quad\BareRoot(\mathrm{d}x^2+\mathrm{d}y^2+\mathrm{d}z^2),\quad\text{die Form}\quad\BareRoot(E\mathrm{d}x^2+2F\mathrm{d}x\mathord{.}\mathrm{d}y+G\mathrm{d}y^2)
\]
wo \(E,F.\ G\) wiederum Functionen von \(p\) und \(q\) werden, der erwähnte neue Ausdruck für das Krümmungsmaass enthält nun bloss diese Grössen, und ihre partiellen Differentialquotienten der ersten und zweiten Ordnung. Man sieht also, dass zur Bestimmung des Krümmungsmaasses bloss die Kenntniss des allgemeinen Ausdrucks eines Linearelements erforderlich ist, ohne dass es der Ausdrücke für die Coordinaten \(x,y,z\) selbst bedarf. Eine unmittelbare Folge davon ist der merkwürdige Lehrsatz: Wenn eine krumme Fläche, oder ein Stück derselben auf eine andere Fläche abgewickelt werden kann, so bleibt nach der Abwickelung das Krümmungsmaass in jedem Punkt ungeändert. Als specieller Fall folgt hieraus ferner: In einer krummen Fläche, die in eine Ebene abgewickelt werden kann, ist das Krümmungsmaass überall \(=0\). Man leitet daraus sofort die characteristische Gleichung der in eine Ebene abwickelungsfähigen Flächen ab, nemlich, in so fern \(z\) als Function von \(x\) und \(y\) betrachtet wird,
\[
\frac{\mathrm{dd}z}{\mathrm{d}x^2}\mathord{.}\frac{\mathrm{dd}z}{\mathrm{d}y^2}-(\frac{\mathrm{dd}z}{\mathrm{d}x\mathord{.}\mathrm{d}y})^2=0
\]
eine Gleichung, die zwar längst bekannt, aber nach des Verf. Urtheil bisher nicht mit der erforderlichen Strenge bewiesen war.

Diese Sätze führen dahin, die Theorie der krummen Flächen aus einem neuen Gesichtspunkte zu betrachten, wo sich der Untersuchung ein weites noch ganz unangebautes Feld öffnet. Wenn man die Flächen nicht als Grenzen von Körpern, sondern als Körper, deren eine Dimension verschwindet, und zugleich als biegsam, aber nicht als dehnbar betrachtet, so begreift man, dass zweierlei
%
\SourceLeaf{350}%
wesentlich verschiedene Relationen zu unterscheiden sind, theils nemlich solche, die eine bestimmte Form der Fläche im Raume voraussetzen, theils solche, welche von den verschiedenen Formen, die die Fläche annehmen kann, unabhängig sind. Die letztern sind es, wovon hier die Rede ist; nach dem, was vorhin bemerkt ist, gehört dazu das Krümmungsmaass; man sieht aber leicht, dass eben dahin die Betrachtung der auf der Fläche construirten Figuren, ihrer Winkel, ihres Flächeninhalts und ihrer Totalkrümmung, die Verbindung der Punkte durch kürzeste Linien u.\,dgl. gehört. Alle solche Untersuchungen müssen davon ausgehen, dass die Natur der krummen Fläche an sich durch den Ausdruck eines unbestimmten Linearelements in der Form \(\BareRoot(E\mathrm{d}p^2+2F\mathrm{d}p\mathord{.}\mathrm{d}q+G\mathrm{d}q^2)\) gegeben ist. Der Verf. hat gegenwärtiger Abhandlung einen Theil seiner seit mehreren Jahren auf diesem Felde angestellten Untersuchungen einverleibt, indem er sich auf solche einschränkte, die von dem ersten Eintritt nicht zu entfernt liegen und zum Theil als allgemeine Hülfsmittel zu vielfachen weitern Untersuchungen dienen können. Bei unsrer Anzeige müssen wir uns noch mehr beschränken, und uns begnügen, nur einiges als Probe anzuführen. Als solche mögen folgende Lehrsätze dienen.

Wenn auf einer krummen Fläche von Einem Anfangspunkte ein System unendlich vieler kürzester Linien von gleicher Länge ausläuft, so schneidet die durch ihre Endpunkte gehende Linie jede derselben unter rechten Winkeln. Wenn an jedem Punkte einer beliebigen Linie auf einer krummen Fläche kürzeste Linien von gleicher Länge senkrecht gegen jene Linie gezogen sind, so sind diese alle auch senkrecht gegen diejenige Linie, welche ihre andern Endpunkte verbindet. Diese beiden Lehrsätze, wovon der zweite als eine Generalisirung des ersten betrachtet werden kann, werden sowohl analytisch, als durch einfache geometrische Betrachtungen bewiesen. \textit{Der Überschuss der Summe der Winkel eines aus kürzesten Linien gebildeten Dreiecks über zwei Rechte ist der Totalkrümmung des Dreiecks gleich.} Es wird hiebei angenommen, dass für die Winkel derjenige. dem ein dem Halbmesser gleicher Bogen entspricht, \((57^{0}\ 17^{\prime}\ 45^{\prime\prime})\), und für die ganze Krümmung, als Stück der Fläche der Hülfskugel, der Inhalt eines Quadrats, dessen Seite der Halbmesser der Hülfskugel ist, als Einheit zum Grunde liegt. Offenbar kann man diess wichtige Theorem auch so ausdrücken: der Überschuss der Winkel eines aus kürzesten Linien gebildeten Dreiecks über zwei Rechte verhält sich zu acht Rechten, wie das Stück der Oberfläche der Hülfsku%
%
\SourceLeaf{351}%
gel, welches jenem als ganze Krümmung entspricht, zu der ganzen Oberfläche der Hülfskugel. Allgemein wird der Überschuss der Winkel eines Polygons von \(n\) Seiten, wenn diese kürzeste Linien sind, über \(2n-4\) Rechte, der ganzen Krümmung des Polygons gleich sein.

Die allgemeinen in der Abhandlung entwickelten Untersuchungen werden am Schluss derselben noch auf die Theorie der durch kürzeste Linien gebildeten Dreiecke angewandt, wovon wir hier nur ein paar Haupttheoreme anführen. Sind \(a,b,c\) die Seiten eines solchen Dreiecks (die als Grössen der ersten Ordnung betrachtet werden); \(A,B,C\) die gegenüberstehenden Winkel; \(\alpha,\beta,\gamma\) die Krümmungsmaasse in den Winkelpunkten; \(\sigma\) der Flächeninhalt des Dreiecks, so ist, bis auf Grössen der vierten Ordnung, \(\tfrac13(\alpha+\beta+\gamma)\sigma\) der Überschuss der Summe \(A+B+C\) über zwei Rechte. Ferner sind, mit derselben Genauigkeit, die Winkel eines ebenen geradlinigen Dreiecks, dessen Seiten \(a,b,c\) sind, der Ordnung nach
\[
\begin{aligned}
&A-\tfrac1{12}(2\alpha+\beta+\gamma)\sigma\\
&B-\tfrac1{12}(\alpha+2\beta+\gamma)\sigma\\
&C-\tfrac1{12}(\alpha+\beta+2\gamma)\sigma
\end{aligned}
\]
Man sieht sogleich, dass das letzte Theorem eine Generalisirung des bekannten von \textsc{Legendre} zuerst aufgestellten ist, nach welchem man, bis auf Grössen der vierten Ordnung, die Winkel des geradlinigen Dreiecks erhält, wenn man die Winkel des sphärischen jeden um den dritten Theil des sphärischen Excesses vermindert. Auf einer nichtsphärischen Fläche muss man also den Winkeln ungleiche Reductionen beifügen, und die Ungleichheit ist allgemein zu reden eine Grösse der dritten Ordnung; wenn jedoch die ganze Fläche nur wenig von der Kugelgestalt abweicht, so involvirt jene noch ausserdem einen Factor von der Ordnung der Abweichung von der Kugelgestalt. Es ist unstreitig für die höhere Geodaesie wichtig, dass man im Stande ist, die Ungleichheiten jener Reductionen zu berechnen, und dadurch die volle Ueberzeugung zu erhalten, dass sie für alle messbaren Dreiecke auf der Oberfläche der Erde als ganz unmerklich zu betrachten sind. So. finden sich z.\,B. in dem grössten Dreiecke der von dem Verf. ausgeführten Triangulirung, dessen grösste Seite fast 15 geographische Meilen lang ist, und in welchem der Ueberschuss der Summe der drei Winkel über zwei Rechte fast 15 Secunden beträgt, die drei Reductionen der Winkel auf die Win%
%
\SourceLeaf{352}%
kel eines geradlinigen Dreiecks \(4^{\prime\prime}95113,\ 4^{\prime\prime}95104,\ 4^{\prime\prime}95131\). Übrigens hat der Verf. auch die in den obigen Ausdrücken fehlenden Glieder der vierten Ordnung entwickelt, die für die Kugelfläche eine sehr einfache Form erhalten; bei messbaren Dreiecken auf der Oberfläche der Erde sind sie aber ganz unmerklich, und in dem angeführten Beispiel würden sie die erste Reduction nur um zwei Einheiten der fünften Decimale vermindert und die dritte eben so viel vergrössert haben.

\pdfbookmark[0]{Anzeigen. Untersuchungen über Gegenstände der höhern Geodaesie. 1843.}{orig-anzeigen-geodaesie-erste}\hypertarget{orig-anzeigen-geodaesie-erste}{}\zlabel{orig-anzeigen-geodaesie-erste}
\begin{center}
\rule{.85\textwidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad 1843 November 6.\par
\rule{.85\textwidth}{.3pt}
\end{center}
\hspace*{\parindent}Der königlichen Societät ist am 23. October von dem Hofrath \textsc{Gauss} eine Vorlesung überreicht, mit der Überschrift:
\begin{center}\textit{Untersuchungen über Gegenstände der höhern Geodaesie},\end{center}
\noindent von welcher hier ein kurzer Bericht gegeben werden soll.

Bei dem trigonometrischen Theile der von dem Verf. in den Jahren 1821---1827 ausgeführten Gradmessung, und bei den spätern damit zusammenhängenden und über das ganze Königreich Hannover sich erstreckenden trigonometrischen Vermessungen sind, sowohl in Beziehung auf die Art, wie die Messungen angestellt wurden, als noch mehr in Beziehung auf ihre nachherige mathematische Behandlung und ihre Verarbeitung zu Resultaten, Wege eingeschlagen, die von den sonst betretenen abwichen. Manches von diesen dem Hofr. \textsc{Gauss} eigenthümlichen Methoden ist zwar bereits zur Öffentlichkeit gebracht, theils von ihm selbst in verschiedenen vorlängst erschienenen Aufsätzen, theils durch andere, welche nach mündlichen oder brieflichen Mittheilungen bei ihren eigenen trigonometrischen Messungen Anwendungen davon gemacht hatten. Allein der erheblichere Theil jener Methoden, diejenigen, welche sich am meisten von den sonst gebräuchlichen unterscheiden, und deren Verständniss eine tiefere mathematische Begründung erfordert, ist bisher noch nicht dargestellt. Des Verf. frühern Vorsatz, nach völliger Beendigung der Messungen diese selbst nebst allen von ihm angewandten Verfahrungsarten in einem besondern Werke darzulegen, haben Umstände, deren Auseinandersetzung nicht hieher gehört, zur Zeit noch procrastinirt, und er hat deshalb das Auskunftsmittel gewählt, das im theoreti%
%
\SourceLeaf{353}%
schen Theile ihm eigenthümliche in einer Reihe von einzelnen Abhandlungen bekannt zu machen. Es wird dadurch noch der Vortheil gewonnen, dass auf diese Art manche ein selbstständiges Interesse darbietende Untersuchungen, welche mit den übrigen in enger Verwandtschaft stehen, sie vorbereiten und in ein helleres Licht setzen, auch wenn von denselben bei den in Rede stehenden Messungen selbst keine unmittelbare Anwendung gemacht ist, doch mit grösserer Ausführlichkeit entwickelt werden können, als bei dem frühern Plane mit einer gleichmässigen Behandlung der Gegenstände verträglich sein würde.

In die Klasse solcher Untersuchungen gehört namentlich diejenige, welche den Gegenstand der vorliegenden \textit{ersten} Abhandlung ausmacht. Den Hauptinhalt derselben bildet eine Methode, nach welcher ein System von Dreiecken auf der Oberfläche eines Umdrehungs-Ellipsoids, ohne etwas von der Schärfe aufzuopfern, so berechnet werden kann, als wenn es auf einer Kugelfläche sich befände. Diese Methode findet ihre Grundlage in der Auflösung eines viel umfassendern Problems, welche der Verf. in einer 1822 geschriebenen und von Herrn Conferenzrath \textsc{Schumacher} im dritten Heft der Astronomischen Abhandlungen zum Druck beförderten Denkschrift gegeben hat, unter dem Titel: \textit{Allgemeine Auflösung der Aufgabe, die Theile einer gegebenen Fläche auf einer andern gegebenen Fläche so abzubilden, dass die Abbildung dem Abgebildeten in den kleinsten Theilen ähnlich wird.} Der Verf hat diejenigen Darstellungen einer Fläche auf einer andern, welche der angegebenen Bedingung Genüge leisten, zur Abkürzung des Vortrags und weil sie überhaupt als eine sehr reiche Hülfsquelle für die Rechnungen der höhern Geodaesie eine besondere Benennung wohl verdienen, mit dem Namen \textit{conforme Darstellungen} belegt, welches sonst vage Beiwort also hier immer in einer präcis bestimmten Bedeutung zu verstehen ist. \textsc{Mercators} und die stereographische Projection sind bekannte Beispiele conformer Darstellungen der Kugelfläche auf der Ebene.

Es ist kaum nöthig, zu bemerken, dass die Aehnlichkeit in den kleinsten (unendlich kleinen) Theilen wohl unterschieden werden muss von der Ähnlichkeit in allen endlichen Theilen. Die letztere ist nur in speciellen Fällen zu erreichen möglich, wenn nemlich die erste Fläche entweder auf die zweite selbst oder auf eine ihr ähnliche abgewickelt werden kann; im Allgemeinen aber, wo die Conformität \textit{nur} in der Ähnlichkeit der kleinsten Theile besteht, ist das \textit{Vergrösserungsverhältniss}, d.\,i. das Verhältniss, in welchem die auf beiden Flächen einan%
%
\SourceLeaf{354}%
der entsprechenden unendlich kleinen Linien zu einander stehen, eine nach Verschiedenheit der Stellen in den Flächen veränderliche Zahl. In \textsc{Mercators} Projection z.\,B. ist die Vergrösserungszahl desto grösser, je entfernter vom Äquator, in der stereographischen Projection, je entfernter vom Augenpunkte die betreffenden Stellen sind.

Von jeder gegebenen Fläche sind auf einer andern gegebenen Fläche unendlich viele conforme Darstellungen möglich; die allgemeine Auflösung umfasst sie sämmtlich, indem sie eine arbiträre Function enthält, welche nach Gefallen oder den jedesmaligen Zwecken gemäss bestimmt werden kann. Wenn nur ein Theil der einen Fläche übertragen werden soll, ist es in der Regel am vortheilhaftesten, eine solche conforme Darstellung zu wählen, bei welcher innerhalb der darzustellenden Fläche die Ungleichheiten des Vergrösserungsverhältnisses in den möglich engsten Grenzen bleiben.

Die Aufgabe der conformen Übertragung der Ellipsoidfläche auf die Kugelfläche ist in der angeführten Schrift unter den Beispielen besonders abgehandelt, und der allgemeinen Auflösung sind zwei specielle beigefügt, wovon die eine vorzugsweise für die Darstellung der ganzen Ellipsoidfläche geeignet, die andere hingegen weit zweckmässiger ist, wenn (wie es immer bei bestimmten Anwendungen auf die Geodaesie der Fall ist) nur ein mässiger Theil der als ellipsoidisch betrachteten Erdfläche auf eine Kugelfläche conform übertragen werden soll. In wie hohem Grade diese zweite Darstellungsart der oben ausgesprochenen Forderung genügt, ist aus einem a.\,a.\,O. aufgestellten Beispiele abzunehmen, wo die Veränderlichkeit des Vergrösserungsverhältnisses innerhalb einer Zone von fünf Breitengraden nur \(\frac1{530000}\) beträgt. Es sind ferner daselbst die Hauptzüge der Methode, wie überhaupt eine conforme Übertragung zur Berechnung eines Dreieckssystems benutzt werden kann, im Allgemeinen angedeutet, die eigentliche Ausführung aber, und die Anwendung auf diese bestimmte Übertragungsart einer späteren Bearbeitung vorbehalten.

Die gegenwärtige Abhandlung ist nun dazu bestimmt, diese Verpflichtung auszulösen, obwohl nicht ganz in derselben Art, wie sie eingegangen war: es wird nemlich darin nicht die eben erwähnte, sondern eine davon verschiedene dritte specielle Auflösung der Aufgabe zum Grunde gelegt, durch welche der beabsichtigte Zweck noch vollkommener erreicht wird. In diesen Blättern müssen wir uns damit begnügen, nur im Allgemeinen einen Begriff davon zu geben.
%
\SourceLeaf{355}%
\par\indent Ein System von Dreiecken auf dem Sphäroid, dessen Seiten sogenannte geodaetische Linien sind, wird bei einer conformen Übertragung auf die Kugelfläche durch ein analoges Dreieckssystem dargestellt, worin die Winkel, wie schon aus dem Begriffe der Conformität von selbst folgt, den entsprechenden Winkeln des erstern Systems \textit{genau} gleich sind, während die Seiten zwar nicht in mathematischer Schärfe Bögen von grössten Kreisen werden, aber doch davon nur sehr wenig abweichen. Kann man nun bewirken, dass diese Abweichungen in dem ganzen Umfange des Systems nach Massgabe der in die Berechnung zu legenden Genauigkeit wie ganz verschwindend betrachtet werden dürfen, so ist klar, dass nachdem eine Seite des sphäroidischen Systems auf die Kugelfläche übertragen ist, man ohne weiteres das ganze System wie eines von gewöhnlichen sphärischen Dreiecken berechnen darf, und nur am Schluss von den Längen und Breiten auf der Kugelfläche auf die Längen und Breiten auf dem Sphäroid zurückzugehen braucht, insofern man die Endresultate der Messung in dieser Form verlangt. Dieser Übergang wird entweder vermittelst der Formeln, welche die gewählte Übertragungsart darbietet, geschehen können, oder vermittelst einer im Voraus berechneten Hülfstafel. In den Fällen hingegen, wo jene Abweichung merklich genug wird, um eine Berücksichtigung zu verdienen, wird jeder aus den Messungen hervorgegangene Winkel vor der scharfen Berechnung auf der Kugel erst einer kleinen Reduction bedürfen, und die Arbeit wird dadurch nur unbedeutend vergrössert werden, wenn die Zahlwerthe der Reductionen sich mit Leichtigkeit berechnen lassen.

Die in der vorliegenden Abhandlung entwickelte Übertragungsart ist so beschaffen, dass die Abweichung derjenigen Curve, durch welche ein geodaetischer Bogen auf der Kugelfläche dargestellt wird, von Grösstenkreisbogen zwischen denselben Endpunkten, immer wie ganz verschwindend zu betrachten ist in der Nähe eines bestimmten Parallelkreises (Normal-Parallelkreises), welchen man nach Gefallen wählen kann, und, wenn man die ganze Rechnungsanlage von vorne her für ein bestimmtes Dreieckssystem selbst ausführt, am schicklichsten ungefähr durch die Mitte des ganzen Systems legen mag. Je weiter man sich von diesem Normal-Parallelkreise nach Norden oder Süden entfernt. desto grösser können jene Abweichungen werden. die übrigens daneben zugleich von der Grösse der Dreiecksseiten und von ihrer Lage gegen den Meridian abhängig sind; immer aber bleiben sie, selbst bei sehr beträchtlicher Entfernung von dem Normal-Pa%
%
\SourceLeaf{356}%
rallelkreise, noch so geringfügig, dass man ihre Berücksichtigung bei den meisten Messungen kaum der wenn auch leichten Mühe werth halten wird.

In der Abhandlung ist die Theorie aller dieser und anderer damit zusammenhängenden Rechnungen vollständig entwickelt, an einer durchgehenden Musterrechnung erläutert, und mit einer Hülfstafel begleitet, die allerdings zunächst für diejenige Zone bestimmt ist, in welcher das Hannoversche Dreieckssystem liegt, aber auch ohne weiteres für Messungen benutzt werden kann, die diese Zone weit überschreiten: sie erstreckt sich nemlich über eine Zone von zwölf Breitengraden, in deren Mitte der gewählte Normal-Parallelkreis von \(52^{0}\,40^{\prime}\) Breite liegt. Diese Tafel ist mit einer Schärfe berechnet, die ausreicht selbst wenn ein Dreieckssystem mit zehnziffrigen Logarithmen berechnet werden soll, also mit einer viel grösseren Schärfe, als man in den meisten Fällen beibehalten wird: indessen schien die kleine Raumersparniss, die durch Weglassung von ein paar Decimalen gewonnen sein würde, zu unerheblich, um beim Abdruck etwas davon zu unterdrücken.

Merklich und unmerklich sind bei Rechnungsoperationen relative Begriffe, und es ist also wohl der Mühe werth, sie nach ein paar aus der Abhandlung entlehnten Beispielen auf ein bestimmtes Maass zurückzuführen.

In dem Hannoverschen Dreieckssysteme ist das grösste Dreieck, welches auch zugleich am weitesten von dem Normal-Parallelkreise abliegt, dasjenige, welches zwischen den Punkten Brocken, Hohenhagen, Inselsberg gebildet wird. In diesem kommen daher auch die grössten Werthe der Richtungsreductionen vor, und zwar bei der Seite Hohenhagen-Inselsberg, wo die Reduction des Azimuths an dem erstern Endpunkte \(-0^{\prime\prime}00332\), am andern \(+0^{\prime\prime}00428\) beträgt. In dem ganzen Systeme kommen nur noch zwei andere Dreiecksseiten vor, wo die Reductionen \(0^{\prime\prime}001\) übersteigen, bei allen übrigen bleiben sie unter dieser Grösse.

Das grösste Hauptdreieck der trigonometrischen Vermessungen der Schweiz ist das zwischen den Punkten Chasseral, Suchet, Berra enthaltene; es berührt eben die südliche Grenze, bis zu welcher die Hülfstafel sich erstreckt, so dass die Richtungsreductionen sich noch vermittelst derselben berechnen lassen. Die grösste Reduction ist die, welche das Azimuth von Chasseral in Suchet trifft, und beträgt \(+0^{\prime\prime}06221\).

Es ist hieraus ersichtlich, dass in der ganzen Zone, worin das Hannoversche Dreieckssystem liegt, die Reduction ganz wegfällt, wenn die Rechnung auf
%
\SourceLeaf{357}%
Hunderttheile der Secunde geführt wird, und dass man sogar in der ganzen Zone von zwölf Graden, welche die Hülfstafel umfasst, die Berücksichtigung der Reductionen unterlassen kann, wenn man in der Rechnung nur Zehntel der Secunde notirt.

\pdfbookmark[0]{Anzeigen. Untersuchungen über Gegenstände der höhern Geodaesie. 1846.}{orig-anzeigen-geodaesie-zweite}\hypertarget{orig-anzeigen-geodaesie-zweite}{}\zlabel{orig-anzeigen-geodaesie-zweite}
\begin{center}
\rule{.85\textwidth}{.3pt}\par
Nachrichten von der K. Gesellschaft der Wissenschaften zu Göttingen.\quad 1846 September 28.\par
\rule{.85\textwidth}{.3pt}
\end{center}
\hspace*{\parindent}Am 1\textsuperscript{sten} September wurde von dem geh. Hofrath \textsc{Gauss} der Königlichen Gesellschaft der Wissenschaften eine Vorlesung überreicht mit der Überschrift:
\begin{center}\textit{Untersuchungen über Gegenstände der höhern Geodaesie, zweite Abhandlung},\end{center}
\noindent über deren Inhalt und Zusammenhang mit der ersten Abhandlung ein kurzer Bericht hier zu geben ist.

In der ersten Abhandlung war eine neue Methode, die geodaetischen Messungen zu behandeln, vorgetragen, deren Haupteigenthümlichkeit darin besteht, dass die meisten Berechnungen ganz oder fast ganz eben so geführt werden, als befände sich das Dreieckssystem nicht auf einer sphäroidischen, sondern auf einer Kugelfläche, und zwar ohne allen Abbruch für die äusserste Schärfe der Resultate. Eine der Hauptaufgaben im Gebiete der geodaetischen Rechnungen, nemlich aus der Grösse einer als geodaetische Linie auftretenden Dreiecksseite, der Breite des einen Endpunkts, und dem Azimuthe, unter welchem daselbst der andere Endpunkt erscheint, abzuleiten die Breite dieses andern Endpunkts, das dortige Azimuth der Dreiecksseite, und den Längenunterschied der beiden Punkte, reducirt sich bei jener Behandlungsweise auf die blosse Auflösung eines sphärischen Dreiecks. Ein Paar Seiten sind gleichwohl dieser Aufgabe in der erwähnten Abhandlung aus dem Grunde gewidmet, weil die gewöhnlichen Formeln der sphärischen Trigonometrie, wenn man nicht zu mehrziffrigen Logarithmen greifen will, nicht immer ausreichen würden, den Resultaten eine ganz genügende Schärfe zu geben, und deshalb gewisse Umformungen jener Formeln nothwendig werden. Ausserdem aber verstattet der Umstand, dass die Seiten solcher Dreiecke, deren Winkel wirklich gemessen werden, immer in Vergleich zu den Dimensionen des gan%
%
\SourceLeaf{358}%
zen Erdkörpers nur kleine Grössen sein können, solche Umwandlungen der Formeln, welche die Geschmeidigkeit und Bequemlichkeit derselben sehr vergrössern; ja, wenn gleich diese Umwandlungen eigentlich nur Näherungsformeln sind, so können sie doch nicht bloss eben so grosse, sondern selbst grössere Schärfe gewähren, als die absolut strengen Formeln, was man. nicht paradox finden wird, wenn man erwägt, dass die letztern doch immer vermittelst der trigonometrischen Tafeln zur Ausübung kommen müssen, deren Schärfe keine absolute, sondern durch die Anzahl der Decimalzifern begrenzt ist. Unter den verschiedenen in der ersten Abhandlung mitgetheilten für den angedeuteten Zweck bestimmten Formeln zeichnet sich nun besonders die am Schluss derselben aufgeführte Combination dadurch aus, dass sie den Zusammenhang jener sechs Quantitäten in der zur Rechnung möglich bequemsten Gestalt aufstellt, und eine Schärfe gewährt, die auch bei den grössten wirklich messbaren Dreiecken überflüssig ausreicht. Es musste dadurch das Verlangen nach dem Besitz analoger unmittelbar für die Ellipsoidfläche geltender Formeln erweckt werden, und die Entwicklung derselben bildet den Hauptinhalt der gegenwärtigen \textit{zweiten} Abhandlung.

Während die Auffindung der erwähnten für die Kugelfläche gültigen Formeln auf ganz elementarischen Sätzen beruhete, erfordert hingegen die Ermittlung ihrer Gegenstücke auf der Ellipsoidfläche eine Reihe ziemlich verwickelter Operationen, und es muss daher ohne Zweifel angenehm sein, wenn mehr als Ein Weg zu demselben Ziele zu gelangen nachgewiesen wird. Der Verf., welcher alle diese Untersuchungen schon vor mehr als dreissig Jahren zu seinem Privatgebrauch durchgeführt, und nur bisher zur Veröffentlichung noch keine besondere Veranlassung gefunden hatte, theilt nun in der vorliegenden Abhandlung \textit{zwei} unter sich durchaus verschiedene, aber zuletzt zu ganz gleichen Resultaten führende Ableitungsarten mit, von denen eine in der Theorie der conformen Übertragung der Ellipsoidfläche auf die Kugelfläche wurzelt. In dieser Beziehung schliesst sich die zweite Abhandlung auch an die erste an, obwohl übrigens beide insofern als gänzlich unabhängig von einander zu betrachten sind, als man freie Wahl behält, die geodaetischen Rechnungen entweder bloss nach der in der ersten Abhandlung, oder bloss nach der in der zweiten Abhandlung gelehrten Methode zu führen.

Die Aufgabe, von der geographischen Lage eines Punkts auf der Sphäroidfläche zu der eines andern Punktes überzugehen, der mit jenem durch eine geo%
%
\SourceLeaf{359}%
daetische Linie von bekannter Grösse und Richtung verbunden ist, ist schon seit langer Zeit vielfältig behandelt, und um unter verschiedenen Methoden zu seinem Gebrauch passend zu wählen, muss man allerdings mancherlei Umstände berücksichtigen. Es ist z.\,B. erheblich dabei, ob man die Aufgabe nur für Einen oder einige wenige concrete Fälle aufzulösen hat, oder für sehr viele. In der letztern Voraussetzung wird es von Wichtigkeit sein, dass die Methode jedesmal die möglich grösste Bequemlichkeit und Übersichtlichkeit der Definitivrechnung gewähre, wenn auch die Anwendbarkeit der Methode vielleicht erst gewisse allgemeine Vorbereitungsarbeiten erfordern sollte. Eben so wichtig ist der Umstand, ob man die Resultate einer ausgedehnten trigonometrischen Vermessung alle in der Form von geographischer Länge und Breite und zwar ausschliesslich \textit{nur} in \textit{dieser} Form verlange, oder ob daneben die Resultate für die Lage sämmtlicher Punkte auch noch in einer andern Form, z.\,B. der der rechtwinkligen Coordinaten, aufgestellt werden; im letztern Fall wird es weniger nothwendig sein, die geographische Lage mit der alleräussersten Schärfe anzugeben.

Die von \textsc{Dusejour}, \textsc{Legendre}, \textsc{Delambre} u.\,A. gegebenen Formeln berücksichtigen nur die erste Potenz der Abplattung, was allerdings in practischer Hinsicht von nicht grosser Erheblichkeit sein wird, da einmal die Abplattung des Erdsphäroids nur ein kleiner Bruch ist. Es ist daher auch nicht die Meinung, es als einen in practischer Beziehung wichtigen Vorzug geltend zu machen, dass die neue Methode von der Kleinheit der Abplattung ganz unabhängig ist. Die bessern unter jenen Methoden mögen allerdings eine in den meisten Fällen zureichende Schärfe gewähren, obwohl man einen in mathematischer Beziehung genügenden Nachweis dafür vermisst. Dagegen darf man behaupten, dass die neue Methode, wenn die nöthigen Erfordernisse bereit sind, eine bequemere und nach ihrem wesentlichen Inhalt in einem bedeutend kleinern Raum zu concentrirende Rechnung ergibt. \textsc{Bessels} im Jahre 1825 gegebene Auflösung trägt das Gepräge einer grossen mathematischen Vollendung, und ist auch gar nicht abhängig von der Voraussetzung, dass die Entfernung der beiden Punkte von einander im Vergleich zu den Dimensionen des ganzen Erdsphäroids klein sei. In theoretischer Rücksicht ist dies ohne Zweifel ein Vorzug dieser Methode; bei Beurtheilung des practischen Werthes hat man aber folgende Umstände in Betracht zu ziehen. Die Methode macht gar keinen Unterschied zwischen dem Fall grosser und dem Fall kleinerer Entfernungen, sondern erfordert für alle Fälle gleich lange Rechnungen,
%
\SourceLeaf{360}%
verzichtet also auf die Vortheile, die man in dem letztern in der Ausübung ungleich häufiger vorkommenden Falle bei dem Gebrauch anderer Methoden von diesem Umstande ziehen kann. Der nützliche Gebrauch der \textsc{Bessels}chen Methode wird sich also auf den Fall beschränken, wo die beiden Punkte nicht unmittelbar durch die Seite eines wirklich gemessenen Dreiecks zusammenhängen, sondern wo der Zusammenhang durch eine grössere Reihe von Dreiecken vermittelt ist. Allein dann muss man mit Recht fragen. wie denn die \textit{Data} zu der Aufgabe erlangt werden sollen, nemlich die wirkliche Länge der die beiden Punkte verbindenden geodaetischen Linie, und der Winkel, welchen sie an dem einen Endpunkte mit dem Meridian macht? Diese Bestimmung durch eine bloss \textit{sphärische} Berechnung der Übergangsdreiecke zu machen (wie \textsc{Bessel} bei der wenig ausgedehnten preussischen Gradmessung gethan hat), würde bei einer viel grössern Entfernung nicht mehr zulässig bleiben: soll aber dieser Übergang sphäroidisch gerechnet werden, so wird dies schon für sich allein eben so viel Arbeit erfordern, als wenn man gleich von jedem folgenden Punkt Breite, Länge und das rückwärts geltende Azimuth bestimmt. Übrigens gelten diese Bemerkungen auch von \textsc{Ivory}'s Auflösungsmethode, die mit der von \textsc{Bessel} viele Ähnlichkeit hat, aber das eigentliche practische Bedürfniss wenig berücksichtigt.

Über die in der vorliegenden Abhandlung gegebene Methode möge hier noch Folgendes bemerkt werden.

Die Formeln geben unmittelbar die \textit{Differenzen} zwischen den beiden Breiten und den beiden Azimuthen, so wie den Längenunterschied, und eben hierauf beruht, bei der Kleinheit dieser Differenzen (insofern rücksichtlich der Azimuthe das eine von der Südseite, das andere von der Nordseite des Meridians gezählt wird) die Schärfe der Rechnung, ohne mehrstellige Logarithmen zu erfordern. Die Symmetrie und Einfachheit der Formeln hingegen beruhet darauf, dass sie zunächst nicht von der Breite und dem Azimuthe an dem einen Endpunkte, sondern von dem Mittel der beiden Breiten und dem Mittel der beiden Azimuthe abhängen. Es folgt daraus, dass die Formeln, zur Auflösung der Aufgabe, wie sie oben ausgesprochen ist, nur vermöge eines indirecten Verfahrens oder einer successiven Annäherung benutzt werden können. Geübte und mit den Hülfen des kleinen Mechanismus derartiger Operationen vertraute Rechner werden in diesem Umstande kaum eine Unbequemlichkeit finden, zumal da man annehmen kann, dass fast immer zu der Zeit, wo die scharfe Ausführung der Rech%
%
\SourceLeaf{361}%
nung vorgenommen werden soll, sehr genäherte Werthe der zu bestimmenden Grössen schon vorliegen. Genau genommen haben übrigens auch alle andern Auflösungsarten des Problems, namentlich auch die \textsc{Bessels}che, theilweise diesen Charakter indirecter Operationen. Der wesentlichste Umstand bleibt aber der, dass von den wiederholten Annäherungen nur die letzte, die den ganzen Kern der Rechnung vollständig enthält, aufbewahrt zu werden braucht, und dass diese eine Kürze und Übersichtlichkeit hat, wie keine andere Methode.

Die Formeln für die Auflösung der Aufgabe auf der Sphäroidfläche unterscheiden sich von denen für die Kugelfläche lediglich dadurch, dass gewisse Zwischengrössen, die bei diesen constant sind. bei jenen von der Breite abhängig werden; diese lassen sich folglich in eine Hülfstafel bringen, deren Argument die Breite bildet. Steht eine solche Hülfstafel zu Gebote, so wird in jedem concreten Falle die Rechnung auf der Sphäroidfläche ganz eben so leicht, wie auf der Kugelfläche. Für die Zone von 51---54 Grad Breite, welche für das Hannoversche Dreieckssystem ausreicht, ist eine solche Hülfstafel am Schlusse der Abhandlung beigefügt, und zwar nach demjenigen Werthe der Abplattung, welchen \textsc{Bessel} aus allen bisherigen Gradmessungen abgeleitet hat, und der auch schon in der ersten Abhandlung zum Grunde gelegt war. Wer dieselbe Methode auf ein ausserhalb dieser Zone liegendes Dreieckssystem anwenden wollte, würde damit anfangen müssen, jene Hülfstafel für seinen Zweck weiter auszudehnen, oder, falls er eine andere Abplattung zum Grunde legen wollte, sich erst eine neue Hülfstafel zu construiren. Wo es die Bearbeitung eines grossen Dreieckssystems gilt, kommt eine solche vorgängige Hülfsarbeit gar nicht in Betracht, und die darauf gewandte Mühe wird durch die Bequemlichkeit der Benutzung reichlich ersetzt. Für den Fall hingegen, wo man nur eine oder ein paar concrete Auflösungen der in Rede stehenden Aufgabe suchen soll, hat die Methode nicht vorzugsweise bestimmt sein sollen.
%
\clearpage
\SourceLeaf{362}%
\pdfbookmark[0]{Anzeigen. Mollweide: Archimedes. 1808.}{orig-anzeigen-mollweide-1808}\hypertarget{orig-anzeigen-mollweide-1808}{}\zlabel{orig-anzeigen-mollweide-1808}
\begin{center}
\rule{.85\textwidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad 1808 Januar 9.\par
\rule{.85\textwidth}{.3pt}
\end{center}
\hspace*{\parindent}\textsc{Archimedes} gründete bekanntlich in seiner Schrift, \textit{Circuli dimensio}, seine Bestimmung der Grenzen für den Umfang des Kreises darauf, dass er denselben zwischen den Umfang eines umgeschriebenen und eines eingeschriebenen 96 Ecks einschloss. Die Berechnung dieser Zahlen, oder vielmehr die Bestimmung einer grössern Zahl, als jener, und einer kleinern, als dieser, verrichtet er durch stufenweises Fortschreiten vom Sechseck zum Zwölfeck, von diesem zum 24 Eck u.\,s.\,f. Für beide 96 Ecke geht er daher, nach unserer Art zu reden, von einem genäherten Werthe der Irrationalgrösse \(\BareRoot{3}\) aus, wovon der eine, nemlich \(\frac{265}{153}\), etwas zu klein, der andere, \(\frac{1351}{780}\). etwas zu gross ist; jener wird bei den umschriebenen, dieser bei den eingeschriebenen Vielecken gebraucht. Bei genauerer Ansicht findet man, dass diese genäherten Werthe in der Reihe \(\frac21,\frac53,\frac74,\frac{19}{11},\frac{26}{15}\) u.\,s.\,f., deren Glieder abwechselnd grösser und kleiner sind als \(\BareRoot{3}\), und jedes weniger davon verschieden, als irgend ein andrer, durch kleinere Zahlen ausgedrückter, Bruch, --- mit vorkommen; der Bruch \(\frac{265}{153}\) ist nemlich das achte, und \(\frac{1351}{780}\) das eilfte Glied der Reihe. Es scheint demnach, dass \textsc{Archimed} diese genäherten Werthe nicht durch Zufall, sondern methodisch gefunden habe; da er selbst sich aber über die Art, wie er dazu gekommen ist, gar nicht erklärt, und man übrigens nicht findet, dass unsre Methoden dergleichen Aufgaben aufzulösen, den Alten bekannt gewesen wären, so bietet sich hier ein Gegenstand zu Conjecturen dar. Hr. Prof. \textsc{Mollweide} in Halle hat in einer kürzlich an die Königl. Societät, deren Correspondent er ist, eingeschickten kleinen Abhandlung, welche
\begin{center}\textit{De methodo ab Archimede adhibita ad rationem, in qua inter se sunt latus trianguli aequilateri et radius circuli circumscripti, numeris veritati proxime exprimendam}\end{center}
\noindent überschrieben ist, eine Untersuchung angestellt, und ein Verfahren angegeben, das dem Zustande der Arithmetik der Alten angemessen ist, und also vielleicht das von \textsc{Archimed} gebrauchte selbst sein könnte. Hr. M. leitet nemlich, indem er die Seite des Dreiecks durch \(AC\), und den Halbmesser des umschriebenen
%
\SourceLeaf{363}%
Kreises durch \(AB\), ferner eine Linie \(=AC-AB\) durch \(CF\) bezeichnet, durch Schlüsse in der bei den alten Geometern üblichen Form folgende Proportionen ab:
\par
{\fontsize{10}{12}\selectfont
\[
\begin{aligned}
AC:AB&=5AB+2CF:3AB+CF=19AB+7CF:11AB+4CF\\
&=71AB+26CF:41AB+15CF=265AB+97CF:153AB+56CF\\
&=989AB+362CF:571AB+209CF
\end{aligned}
\]
}
Aus der vorletzten folgt dann leicht \(AC:AB>265:153\), so wie aus der letzten, wenn man eine Linie \(BD=2AB-AC=AB-CF\) einführt,
\[
AC:AB=1351AB-362BD:780AB-209BD<1351:780
\]
Dass Hr. M., welcher sich mit der bei den alten Geometern üblichen Einkleidung arithmetischer Schlüsse sehr vertraut gemacht hat, \textsc{Archimed}'s Ideengang wirklich errathen haben könne, wollen wir gern zugeben; entscheiden wird sich aber hierüber um so weniger etwas lassen, da dergleichen Untersuchungen auf sehr mannigfaltige Art angegriffen werden können, und überdies auch sonst Spuren vorhanden sind, dass der grosse Grieche im Besitz mancher nichts weniger als gemeiner Wahrheiten und Kunstgriffe, selbst aus der höhern Arithmetik, gewesen sein muss.

Eine Frage bleibt übrigens hier noch übrig, warum nemlich \textsc{Archimed}, wenn er seine genäherten Werthe methodisch gefunden hat. bei den grössern bis zum eilften Gliede gegangen ist, da er doch bei den kleinern nur bis zum achten ging; man sollte glauben, er würde bei jenen sich mit dem neunten Gliede \(\frac{362}{209}\) begnügt haben, welches immer zur Ausmittelung der untern Grenze \(3\frac{10}{71}\) hinreichend gewesen wäre, und könnte vielleicht verleitet werden, hieraus die Folge zu ziehen, dass \textsc{Archimed} doch den Bruch \(\frac{1351}{780}\) durch eine Art von glücklichem Zufall gefunden habe, und der einfachere \(\frac{362}{209}\) ihm entgangen sei. Hr. M. glaubt, \textsc{Archimed} habe jenen Bruch desswegen gewählt, weil er der einfachste von denen sei, deren Zähler zu der Ordnung der Tausender gehören, so wie er den Bruch \(\frac{265}{153}\) als den einfachsten aus der Ordnung der Hunderter gewählt habe: allein dieser Grund scheint uns nicht befriedigend. Wir finden es vielmehr wahrscheinlicher, dass er den Bruch \(\frac{1351}{780}\) desswegen vorzog, weil er fand, dass derselbe zufälliger Weise beim weitern Fortgange der Rechnung eine bequeme Vereinfachung darbietet, so dass sich beim 24 Eck für dasjenige Verhältniss, welches, nach unsrer Art zu reden, \(1:\operatorname{cotang}7^{0}\,30^{\prime}\) ist, eine äusserst nahe Grenze sehr
%
\SourceLeaf{364}%
einfach durch \(240:1823\) vorstellen liess; diesen Vortheil hätte er entbehren müssen, wäre er ursprünglich von dem Bruche \(\frac{362}{209}\) ausgegangen.

Am Schlusse der Abhandlung macht Hr. M. noch die Bemerkung, dass auch \textsc{Columella} \textit{de re rustica} V, 2 von einem der genäherten Werthe von \(\BareRoot{3}\) (nemlich von \(\frac{26}{15}\)) Gebrauch gemacht hat, indem er für den Inhalt des gleichseitigen Dreiecks die Summe des dritten und des zehnten Theils des auf seiner Seite beschriebenen Quadrats annimmt.

\pdfbookmark[0]{Anzeigen. Monge: Géométrie descriptive. 1813.}{orig-anzeigen-monge-1813}\hypertarget{orig-anzeigen-monge-1813}{}\zlabel{orig-anzeigen-monge-1813}
\begin{center}
\rule{.85\textwidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad 1813 Juli 31.\par
\rule{.85\textwidth}{.3pt}
\end{center}
\hspace*{\parindent}\textit{Géométrie descriptive par} \textsc{Gaspard Monge}, \textit{de l’institut des sciences etc. Nouvelle édition. Avec un supplément par} \textsc{M. Hachette}, \textit{instituteur à l’école impériale polytechnique etc.} Paris, bei \textsc{J. Klostermann} dem jüngern. 162 und 118 Seiten in Quart.

Die Geometrie, deren Gegenstand die Raumverhältnisse sind, zerfällt in zwei grosse Abtheilungen, je nachdem der Raum nur nach zwei Dimensionen betrachtet wird (in der Ebene), oder nach allen drei Dimensionen zugleich. Man begreift leicht, dass der andere Theil seiner Natur nach von einem viel grössern Umfange sein, und eine viel grössere Mannigfaltigkeit von Fragen und Untersuchungen darbieten müsse, als der erste. Wenn daher schon von unserer Elementar-Geometrie die Planimetrie einen grössern Theil ausmacht, als die Stereometrie, so rührt dies nur daher, dass letztere verhältnissmässig viel weniger entwickelt und ausgebildet ist. In der That hat man vorzüglich die Untersuchungen der letztern Art in neuern Zeiten lieber mit Hülfe der Analyse behandelt, und sie so gleichsam der Geometrie entzogen, welche sich nur der unmittelbaren Anschauung bedient. Es ist auch nicht zu läugnen, dass die Vorzüge der analytischen Behandlung vor der geometrischen, ihre Kürze, Einfachheit, ihr gleichförmiger Gang, und besonders ihre Allgemeinheit, sich gewöhnlich um so entschiedener zeigen, je schwieriger und verwickelter die Untersuchungen sind. Inzwischen ist es doch immer von hoher Wichtigkeit, dass auch die geometrische Methode fortwährend cultivirt werde. Abgesehen davon, dass sie doch in manchen einzelnen
%
\SourceLeaf{365}%
Fällen unmittelbarer und kürzer zum Ziele führt, als die Analyse, besonders wenn diese nicht mit Gewandtheit gehandhabt wird, dass jene dann eine ihr eigenthümliche Eleganz hat, wird sie auch besonders in formeller Hinsicht und beim frühern jugendlichen Studium unentbehrlich bleiben, um Einseitigkeit zu verhüten, den Sinn für Strenge und Klarheit zu schärfen, und den Einsichten eine Lebendigkeit und Unmittelbarkeit zu geben, welche durch die analytischen Methoden weit weniger befördert, mitunter eher gefährdet werden. Aus diesen Gründen sieht man mit Vergnügen, dass einige Französische Geometer in den letzten Jahrzehnten angefangen haben, den Theil der Geometrie, welcher sich mit den Verhältnissen von Punkten und Linien, die nicht in Einer Ebene liegen, von verschiedenen Ebenen gegen einander, mit Linien von doppelter Krümmung und mit krummen Flächen beschäftigt, mit besonderer Sorgfalt, und, in so fern dabei bloss geometrische Methoden angewandt werden, als eine besondere Disciplin unter dem Namen der \textit{Géométrie descriptive} zu cultiviren. Dem vorliegenden Werke über diese Wissenschaft müssen wir insbesondere das Lob einer grossen Klarheit und Concision im Vortrage, eines wohlgeordneten Überganges vom Leichtern zum Schwerern, und der Reichhaltigkeit an neuen Ansichten und gelungenen Ausführungen beilegen, und daher das Studium desselben als eine kräftige Geistesnahrung empfehlen, wodurch unstreitig zur Belebung und Erhaltung des echten, in der Mathematik der Neuern sonst manchmal vermissten, geometrischen Geistes viel mit beigetragen werden kann. Ausser dieser rein wissenschaftlichen Seite dieser Untersuchungen kommt auch noch der mannigfaltige Nutzen in Betracht, welchen sie in den Künsten haben, die sich auf Raumverhältnisse beziehen, namentlich in der Zeichenkunst, der Feldmesskunst, der Baukunst, der Befestigungskunst. Auch in dieser Hinsicht hat der Verfasser seine Schrift durch mancherlei Anwendungen interessanter zu machen gewusst, wenn er gleich meistens nur mehr auf sie hingedeutet, als sie wirklich ausgeführt hat.
%
\par
\SourceLeaf{366}%
\pdfbookmark[0]{Anzeigen. Herschel: Cotesischer Lehrsatz. 1814.}{orig-anzeigen-herschel-1814}\hypertarget{orig-anzeigen-herschel-1814}{}\zlabel{orig-anzeigen-herschel-1814}
\begin{center}
\rule{.85\textwidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad 1814 Februar 14.\par
\rule{.85\textwidth}{.3pt}
\end{center}
\hspace*{\parindent}\textit{Philosophical Transactions of the Royal Society of London for the Year} 1813. IV und 304 Seiten. 26 S. \textit{Meteorological Journal} und 8 S. \textit{Index} in Quart.

\textit{Mathematische und astronomische Abhandlungen. --- Über eine merkwürdige Anwendung des} \textsc{Cotes}\textit{ischen Lehrsatzes, von} \textsc{J. F. W. Herschel} (Sohn des Astronomen). Es sei \(n\) eine beliebige ganze Zahl, \(n\omega=360^{0}\) und \(N\) irgend ein Winkel. Unter diesen Voraussetzungen gibt der \textsc{Cotes}ische Lehrsatz das Product aus allen Radiis Vectoribus, denen in einem Kegelschnitt, nach astronomischer Art zu reden, die wahren Anomalien \(N,\ N+\omega,\ N+2\omega,\ N+3\omega\mathpunct{.}\mathpunct{.}\mathpunct{.}\mathpunct{.}N+(n-1)\omega\) entsprechen, durch einen einfachen Ausdruck. Wenn gleich diese und andere ähnliche Entwickelungen, welche den Gegenstand des Aufsatzes ausmachen, an sich keine besondere Schwierigkeiten haben, so liest man diesen doch mit Vergnügen wegen der Art der Behandlung. Was der Verf. über die Bezeichnung \(\cos^2 A\) sagt, welches einige neuere mathematische Schriftsteller für das Quadrat von \(\cos A\), ganz gegen alle Analogie, gebrauchen, da es dieser zufolge den Cosinus eines Bogens \(=\cos A\) bedeuten sollte, hat ganz unsern Beifall.

\pdfbookmark[0]{Anzeigen. Mollweide: Commentationes mathematico-philologicae. 1814.}{orig-anzeigen-mollweide-1814}\hypertarget{orig-anzeigen-mollweide-1814}{}\zlabel{orig-anzeigen-mollweide-1814}
\begin{center}
\rule{.85\textwidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad 1814 Mai 2.\par
\rule{.85\textwidth}{.3pt}
\end{center}
\hspace*{\parindent}\textit{Commentationes mathematico-philologicae tres, sistentes explicationem duorum locorum difficilium, alterius} \textsc{Virgilii}, \textit{alterius} \textsc{Platonis}, \textit{itemque examinationem duorum mensurarum praeceptorum} \textsc{Columellae}. \textit{Adjecta est epistola ad v.\,cl.} \textsc{J. G. Schneider} \textit{de excerptis geometricis} \textsc{Epaphroditi} \textit{et} \textsc{Vitruvii Rufi} \textit{scripta ab auctore harum commentationum} \textsc{Carolo Brandano Mollweide}, \textit{astron. in acad. Lipsiensi professore.} Leipzig 1813. 122 Seiten in Octav, nebst einer Kupfertafel.

[Die Anzeige der ersten Abhandlung ist in dem Bande für Astronomie der Werke von \textsc{Gauss} abgedruckt.]

Die zweite Abhandlung, über eine dunkle Stelle in \textsc{Plato}'s Menon, war schon im Jahre 1805 der hiesigen Königl. Soc. der Wissenschaften handschrift%
%
\SourceLeaf{367}%
lich vorgelegt, und ein kurzer Auszug daraus schon damals in unsern Blättern mitgetheilt (1805 St. 124). Wir bemerken also hier nur, dass dies diejenige Stelle ist, wo Socrates durch ein Beispiel aus der Geometrie anschaulich machen will, wie man sich zur Auflösung einer Aufgabe vorher durch Annahme gewisser näherer Bestimmungen vorzubereiten hat. Die geometrische Aufgabe, welche Socrates hierzu wählt, ist die Frage über die Möglichkeit, ein gegebenes Dreieck in einen gegebenen Kreis einzutragen, aber die Worte, wodurch er erst gewisse Einschränkungen über die Art des Dreiecks festsetzen will, haben den Auslegern viel zu schaffen gemacht. Herr \textsc{Mollweide} führt mit vielem gelehrten Scharfsinn hier aus, dass die dadurch bezeichnete Eigenschaft keine andere ist, als die Zerlegbarkeit des Dreiecks in zwei andere dem Ganzen ähnliche, welches denn freilich im Grunde nichts anders als eine pretiöse Umschreibung des \textit{rechtwinkligen} Dreiecks ist. Die Art wie Hr. M. beweist, dass jene Eigenschaft nur dem rechtwinkligen Dreiecke zukommen kann, ist viel künstlicher und weitläufiger als hier eben nöthig gewesen wäre, da dies gleich unmittelbar aus der Gleichheit der drei Winkel \(ABC,ADB,BDC\) folgt (S. 46).

Die dritte Abhandlung war gleichfalls schon früher unserer Societät handschriftlich vorgelegt, und ein Bericht darüber in unsern gel. Anz. (1807 St. 74) gegeben; sie erscheint hier mit bedeutenden Vermehrungen. Es werden darin zwei von \textsc{Columella} gelehrte Näherungsmethoden erläutert, die Fläche des gleichseitigen Dreiecks und die Fläche eines Kreissegments zu berechnen. Eine kleine Übereilung findet sich S. 71, wo behauptet wird, dass kein anderer Bruch, dessen Zähler und Nenner unter 100 sei, dem wahren Verhältnisse des gleichseitigen Dreiecks zum Quadrate über derselben Seite so nahe kommen könne, als \(\frac{13}{30}\); in der That sind die beiden Brüche \(\frac{29}{67}\) und \(\frac{42}{97}\) genauer.

Der Brief an den verdienten Prof. \textsc{Schneider} in Breslau enthält einige Anmerkungen zu den von \textsc{Hase} in \textsc{Bredows} \textit{Epistolae Parisienses} mitgetheilten Stücken von den freilich sehr unbedeutenden mathematischen Schriften des \textsc{Vitruvius Rufus} und \textsc{Epaphroditus}.
%
\par
\SourceLeaf{368}%
\pdfbookmark[0]{Anzeigen. Kries: Mathematische Geographie. 1814.}{orig-anzeigen-kries-1814}\hypertarget{orig-anzeigen-kries-1814}{}\zlabel{orig-anzeigen-kries-1814}
\begin{center}
\rule{.85\textwidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad 1814 Juni 13.\par
\rule{.85\textwidth}{.3pt}
\end{center}
\hspace*{\parindent}\textit{Lehrbuch der mathematischen Geographie von} \textsc{Friedrich Kries}, Professor am Gymnasium zu Gotha. Mit sieben Kupfertafeln. 236 Seiten in Octav. Leipzig, bei \textsc{G. J. Göschen}.

Der Plan des Verfassers bei Abfassung dieses Lehrbuchs für eine Wissenschaft, welche für jeden Gebildeten ein so vielseitiges Interesse hat, ging dahin, zwischen den dürftigen und oberflächlichen Abrissen derselben, die den Lehrbüchern der politischen Erdbeschreibung vorangeschickt zu werden pflegen, und sich nur auf die Aufzählung von Hauptresultaten beschränken, ohne sie durch mathematische Behandlung zu begründen oder zu erläutern, --- und den grössern Werken, welche feinere, weniger allgemein verbreitete Kenntnisse der höhern Mathematik voraussetzen, eine schickliche Mittelstrasse zu treffen. In einem solchen Werke erwartet man nicht neue Aufklärungen, die die Wissenschaft selbst weiter bringen, sondern nur, dass eine zweckmässige Auswahl aus dem Bekannten mit Ordnung, Gründlichkeit und Klarheit dargestellt werde, und dieses Ziel hat der Verf. in der That erreicht. Er handelt in zehn Abschnitten von der Gestalt des Erdkörpers im Allgemeinen; von der mathematischen Eintheilung der Erdkugel und ihrer Grösse; von der Umdrehung derselben um ihre Axe und den damit zusammenhängenden Erscheinungen; von den Mitteln, die geographische Breite eines Orts zu bestimmen, und eine Mittagslinie zu ziehen; von der Bewegung der Erde um die Sonne; von der Eintheilung der Himmels- und der Erdkugel in Beziehung auf die Bewegung der Erde um die Sonne, und den Erscheinungen, die auf der Erde aus dieser Bewegung entstehen; von der Zeitbestimmung und den Mitteln zur Bestimmung der geographischen Länge; von der sphäroidischen Gestalt der Erde; von der Verfertigung künstlicher Erdkugeln und der Landkarten; vom Gebrauch der künstlichen Erdkugel zur Auflösung mathematisch geographischer Aufgaben. Wir können nicht anders, als dieser Anordnung und Auswahl im Allgemeinen unsern Beifall geben, wenn gleich unsrer Ansicht nach hie und da noch einige Gegenstände, die nicht berührt sind, hätten aufgenommen, und dagegen andere z.\,B. die verschiedenen Projectionsarten der Karten allenfalls etwas kürzer hätten abgehandelt werden können. So hätten wir unter andern einige Anleitung gewünscht, die Oberfläche einzelner Länder, wenn
%
\SourceLeaf{369}%
auch nur bei der Kugelgestalt der Erde, und den Abstand einzelner Punkte auf der Erdfläche von einander zu berechnen, so wie überhaupt, dass der Gebrauch der sphärischen Trigonometrie nicht so ganz ausgeschlossen wäre. Auch bei der sphäroidischen Gestalt der Erde hätte wohl \textit{bestimmter} herausgehoben werden können, wie der Begriff der geographischen Breite anders modificirt werden müsse als auf der Kugel, und wie von dieser Breite die relative Lage gegen den Erdäquator, die Erdaxe und den Erdmittelpunkt abhängt. Doch diess sind Kleinigkeiten, die dem allgemeinen Werthe des Buchs keinen Abbruch thun, und auf die der Verfasser, wenn vielleicht eine neue Auflage erforderlich sein sollte, zu welcher ein für den Unterricht sehr empfehlenswerthes Buch wohl gelangen kann, leicht wird Rücksicht nehmen können.

\Needspace{7\baselineskip}
\pdfbookmark[0]{Anzeigen. Schwab und Metternich: Parallel-Linien. 1816.}{orig-anzeigen-schwab-metternich-1816}\hypertarget{orig-anzeigen-schwab-metternich-1816}{}\zlabel{orig-anzeigen-schwab-metternich-1816}
\begin{center}
\rule{.85\textwidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad 1816 April 20.\par
\rule{.85\textwidth}{.3pt}
\end{center}
\hspace*{\parindent}\textit{Commentatio in primum elementorum} \textsc{Euclidis} \textit{librum, qua veritatem geometriae principiis ontologicis niti evincitur, omnesque propositiones, axiomatum geometricorum loco habitae, demonstrantur. Auctore} \textsc{J. C. Schwab}, \textit{Regi Württembergiae a consiliis aulicis secretioribus, academiae scientiarum Petropolitanae, Berolinensis et Harlemensis Sodali.} (65 Seiten in Octav.) Stuttgart 1814. Typis \textsc{J. F. Steinkopf}.

\textit{Vollständige Theorie der Parallel-Linien. Nebst einem Anhange, in welchem der erste Grundsatz zur Technik der geraden Linie angegeben wird. Herausgegeben von} \textsc{Matthias Metternich}, \textit{Doctor der Philosophie, Professor der Mathematik, Mitglied der gelehrten Gesellschaft nützlicher Wissenschaften zu Erfurt.} 44 Seiten in Octav. Mainz 1815. Auf Kosten des Verfassers in Commission bei \textsc{Florian Kupferberg}.

Es wird wenige Gegenstände im Gebiete der Mathematik geben, über welche so viel geschrieben wäre, wie über die Lücke im Anfange der Geometrie bei Begründung der Theorie der Parallel-Linien. Selten vergeht ein Jahr, wo nicht irgend ein neuer Versuch zum Vorschein käme, diese Lücke auszufüllen, ohne dass wir doch, wenn wir ehrlich und offen reden wollen, sagen könnten, dass wir im Wesentlichen irgend weiter gekommen wären, als \textsc{Euklides} vor 2000 Jah%
%
\SourceLeaf{370}%
ren war. Ein solches aufrichtiges und unumwundenes Geständniss scheint uns der Würde der Wissenschaft angemessener, als das eitele Bemühen, die Lücke, die man nicht ausfüllen kann, durch ein unhaltbares Gewebe von Scheinbeweisen zu verbergen.

Der Verfasser der erstern Schrift hatte bereits vor 15 Jahren in einer kleinen Abhandlung: \textit{Tentamen novae parallelarum theoriae notione situs fundatae} einen ähnlichen Versuch gemacht, indem er Alles auf den Begriff von Identität der Lage zu stützen suchte. Er definirt Parallel-Linien als solche gerade Linien, die einerlei Lage haben, und schliesst daraus, dass solche Linien von jeder dritten geraden Linie nothwendig unter gleichen Winkeln geschnitten werden müssen, weil diese Winkel nichts anders seien, als das Maass der Verschiedenheit der Lage dieser dritten Linie von den Lagen der beiden Parallel-Linien. Diese Beweisart ist in der vorliegenden neuen Schrift wiederholt, ohne dass wir sagen könnten, dass sie durch die eingewebten philosophischen Betrachtungen an Stärke gewonnen hätte. Der Behauptung S. 24: Notionem situs e geometria adeo non excludi posse, ut potius notionibus eius fundamentalibus annumeranda sit, \textit{dudum omnes agnovere geometrae} muss in dem Sinne, in welchem der Verf. den Begriff Lage in seinem Beweise gebraucht, jeder Geometer widersprechen. Wenn wir von des Verfassers Definition: Situs est modus, quo plura coëxistunt vel iuxta se existunt in spatio ausgehen, so ist Lage ein blosser Verhältniss-Begriff, und man kann wohl sagen, dass zwei gerade Linien \(A,B\) eine gewisse Lage gegen einander haben, die mit der gegenseitigen Lage zweier andern \(C,D\) einerlei ist. Aber der Verf. gebraucht das Wort Lage in seinem Beweise als absoluten Begriff, indem er von Identität der Lage zweier nicht coincidirenden geraden Linien spricht. Diese Bedeutung ist offenbar so lange leer und ohne Haltung, bis wir wissen, was wir uns bei einer solchen Identität denken und woran wir dieselbe erkennen sollen. Soll sie an der Gleichheit der Winkel mit \textit{einer} dritten geraden Linie erkannt werden, so wissen wir ohne vorangegangenen Beweis noch nicht, ob eben dieselbe Gleichheit auch bei den Winkeln mit einer vierten geraden Linie Statt haben werde: soll die Gleichheit der Winkel mit \textit{jeder} andern geraden Linie das Criterium sein, so wissen wir wiederum nicht, ob gleiche Lage ohne Coincidenz möglich ist. Wir stehen mithin \textit{nach} des Verf. Beweise noch gerade auf demselben Punkte, wo wir \textit{vor} demselben standen.

Ein grosser Theil der Schrift dreht sich um die Behauptung gegen \textsc{Kant},
%
\SourceLeaf{371}%
dass die Gewissheit der Geometrie sich nicht auf Anschauung, sondern auf Definitionen und auf das Principium identitatis und das Principium contradictionis gründe. Dass von diesen logischen Hülfsmitteln zur Einkleidung und Verkettung der Wahrheiten in der Geometrie fort und fort Gebrauch gemacht werde, hat wohl \textsc{Kant} nicht läugnen wollen: aber dass dieselben für sich nichts zu leisten vermögen, und nur taube Blüthen treiben, wenn nicht die befruchtende lebendige Anschauung des Gegenstandes überall waltet, kann wohl niemand verkennen, der mit dem Wesen der Geometrie vertraut ist. Hrn. \textsc{Schwab}'s Widerspruch scheint übrigens zum Theil nur auf Missverständniss zu beruhen: wenigstens scheint uns, nach dem 16. Paragraph seiner Schrift, welcher von Anfang bis zu Ende gerade das Anschauungsvermögen in Anspruch nimmt, und am Ende beweisen soll, postulata \textsc{Euclidis} in generaliora resolvi posse, non sensu et \textit{intuitione} sed \textit{intellectu} fundata, dass Hr. \textsc{Schwab} sich bei diesen Benennungen verschiedener Zweige des Erkenntnissvermögens etwas anderes gedacht haben müsse, als der Königsberger Philosoph.

Obgleich der Verfasser der zweiten Schrift seinen Gegenstand auf eine ganz andere und wirklich mathematische Art behandelt hat, so können wir doch über das Resultat derselben nicht günstiger urtheilen. Wir haben nicht die Absicht, hier den ganzen Gang seines versuchten Beweises darzulegen, sondern begnügen uns, dasjenige hier herauszuheben, worauf im Grunde alles ankommt. Man denke sich zwei im Punkte \(N\) unter rechten Winkeln einander schneidende gerade Linien, und fälle von einem Punkte \(S\), der ausserhalb dieser geraden Linien aber in derselben Ebene liegt, senkrechte auf dieselben \(ST\) und \(SM\). Es kommt nun darauf an zu beweisen, dass \(MST\) ein rechter Winkel wird. Der Verf. sucht dies apagogisch zu beweisen; zuvörderst nimmt er an, \(MST\) sei spitz, fällt von \(T\) auf \(MS\) das Perpendikel \(Tp\), und beweist, dass \(p\) zwischen \(S\) und \(M\) fallen muss. Hierauf fällt er wieder aus \(p\) auf \(NT\) das Perpendikel \(pq\), wo \(q\) zwischen \(T\) und \(N\) fallen wird. Dann fällt er abermals aus \(q\) auf \(MS\) das Perpendikel \(qp^{\prime}\), wo \(p^{\prime}\) zwischen \(p\) und \(M\) liegen wird. Sodann abermals aus \(p^{\prime}\) auf \(NT\) das Perpendikel \(p^{\prime}q^{\prime}\) u.\,s.\,w. Diese Operationen lassen sich ohne Aufhören fortsetzen, und so werden von der Linie \(MS\) nach und nach die Stücke \(Sp,pp^{\prime}\) u.\,s.\,w. abgeschnitten, die jedes eine angebliche Grösse haben, und deren Zahl unbegrenzt ist. Der Verfasser meint nun, dass dies widersprechend sei, weil auf diese Weise nothwendig \(MS\) zuletzt erschöpft werden müsste.
%
\SourceLeaf{372}%
Es ist kaum begreiflich, wie er sich auf eine solche Weise selbst täuschen konnte. Er macht sich sogar selbst den Einwurf, dass die Summe der Stücke \(Sp,pp^{\prime}\) u.\,s.\,w., wenn die Stücke immer kleiner und kleiner werden, doch, ungeachtet ihre Anzahl ohne Aufhören zunehme, nicht über eine gewisse Grenze hinauswachsen könnte, und meint diesen Einwurf damit zu heben, dass jene Stücke, auch wenn sie immer kleiner und kleiner werden, doch immer grösser bleiben, als \textit{eine angebliche Grösse}; nemlich jene Stücke sind Katheten von rechtwinkligen Dreiecken, und folglich immer grösser als der Unterschied zwischen Hypotenuse und der andern Kathete. Fast scheint es, dass eine grammatische Zweideutigkeit den Verf. irre geleitet hat, nemlich der zwiefache Sinn des Artikels \textit{eine} angebliche Grösse. Der Schluss des Verf. würde nur dann richtig sein, wenn sich zeigen liesse, dass die Stücke \(Sp,pp^{\prime}\) u.\,s.\,w. immer grösser bleiben. als \textit{eine bestimmte} angebliche Grösse, z.\,B. als der Unterschied zwischen der Hypotenuse \(pT\) und der Kathete \(ST\). Aber das lässt sich nicht beweisen, sondern nur, dass jedes Stück immer grösser bleibt, als eine angebliche Grösse, die aber selbst für jedes Stück eine andere ist, nemlich \(Sp\) grösser als der Unterschied zwischen \(pT\) und \(ST\), ferner \(pp^{\prime}\) grösser als der Unterschied zwischen \(qp^{\prime}\) und \(qp\) u.\,s.\,w. Hiemit verschwindet nun aber die ganze Kraft des Beweises.

Auf dieselbe Art, wie er seinen Beweis führen zu können geglaubt hat, könnte er auch beweisen, dass in einem ebnen Dreiecke \(ABC\), worin \(B\) ein rechter Winkel ist, \(C\) nicht spitz sein könne; er brauchte nur aus \(B\) ein Perpendikel \(BD\) auf die Hypotenuse \(AC\) zu fällen, dann wieder das Perpendikel \(DE\) auf \(AB\) und so ohne Aufhören die Perpendikel \(EF,FG,GH\) u.\,s.\,w. wechselsweise auf \(AC\) und \(AB\). Die Stücke \(CD,DF,FH\) u.\,s.\,w. sind immer grösser als der angebliche Unterschied zwischenHypotenuse und einer Kathete \textit{desjenigen} rechtwinkligen Dreiecks, worin jede der Reihe nach die andere Kathete ist, demungeachtet erschöpft ihre Summe offenbar die Hypotenuse \(AC\) nie, so gross auch ihre Anzahl genommen wird.

Wir müssten fast bedauern, bei so bekannten und leichten Dingen so lange verweilt zu haben, wenn nicht diese Schrift, deren Verf. es übrigens wirklich um Wahrheit zu thun zu sein scheint, durch die Art wie sie schon vor ihrer Erscheinung in öffentlichen Blättern angekündigt wurde, eine mehr als gewöhnliche Aufmerksamkeit auf sich gezogen hätte. Wir bemerken daher hier nur noch, dass der Verf. nachher auf eine ganz ähnliche, und daher eben so nichtige Art bewei%
%
\SourceLeaf{373}%
sen will, dass der Winkel \(MST\) nicht stumpf sein kann: allein hierbei ist doch ein wesentlicher Unterschied, weil in der That die Unmöglichkeit dieses Falles in aller Strenge bewiesen werden kann, welches weiter auszuführen aber hier nicht der Ort ist.

\Needspace{7\baselineskip}
\pdfbookmark[0]{Anzeigen. Müller: Theorie der Parallelen. 1822.}{orig-anzeigen-mueller-1822}\hypertarget{orig-anzeigen-mueller-1822}{}\zlabel{orig-anzeigen-mueller-1822}
\begin{center}
\rule{.85\textwidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad 1822 October 28.\par
\rule{.85\textwidth}{.3pt}
\end{center}
\hspace*{\parindent}\textit{Theorie der Parallelen, von} \textsc{Carl Reinhard Müller}, \textit{Doctor der Philosophie, ausserordentlichem Professor der Mathematik u.\,s.\,w.} 40 S. in 4. Marburg 1822.

Rec. hat bereits vor sechs Jahren in diesen Blättern seine Überzeugung ausgesprochen, dass alle bisherigen Versuche, die Theorie der Parallellinien streng zu beweisen, oder die Lücke in der \textsc{Euklid}ischen Geometrie auszufüllen, uns diesem Ziele nicht näher gebracht haben, und kann nicht anders, als dies Urtheil auch auf alle späteren ihm bekannt gewordenen Versuche ausdehnen. Inzwischen bleiben doch manche solche Versuche, obgleich der eigentliche Hauptzweck verfehlt ist, wegen des darin bewiesenen Scharfsinns den Freunden der Geometrie lesenswerth, und. Rec. glaubt in dieser Rücksicht die vorliegende bei Gelegenheit einer Schulprüfung bekannt gemachte kleine Schrift besonders auszeichnen zu müssen. Den ganzen sinnreichen Ideengang des Verf. hier ausführlich darzulegen, wäre für unsre Blätter zu weitläufig und auch überflüssig, da die Schrift selbst gelesen zu werden verdient: aber sie hat ihre schwache Stelle, wie alle übrigen Versuche, und diese herauszuheben, ist der Zweck dieser Anzeige. Wir finden diese schwache Stelle S.\,15 in dem Beweise des Lehrsatzes des 15. Artikels. Dieser Lehrsatz ist der wahre Nerv der ganzen Theorie, welche fällt, sobald jener nicht streng bewiesen werden kann. Wir führen daher zuvörderst diesen Lehrsatz hier auf; die dazu gehörige Figur wird jeder leicht selbst zeichnen können.

Wenn jeder Winkel an der Grundlinie \(ON\) eines gleichschenkligen Dreiecks grösser ist, als der Winkel an der Spitze \(A\), und man setzt in \(O\) an die Seite \(OA\) einen Winkel von der Grösse des Winkels \(A\), dessen anderer Schenkel \(OL\) die \(AN\) in dem Punkte \(L\) zwischen \(A\) und \(N\) trifft, schneidet alsdann
%
\SourceLeaf{374}%
von \(AO\) ein Stück \(OM=NL\) ab und zieht \(ML\); wenn man ferner in \(M\) an \(MA\) abermals einen Winkel von der Grösse des Winkels \(A\) setzt, dessen anderer Schenkel \(MC\) die \(AN\) in dem Punkte \(C\) zwischen \(A\) und \(L\) trifft, hierauf von \(AM\) ein Stück \(MB=LC\) abschneidet und \(BC\) zieht, und sodann diese Construction auf ähnliche Art fortsetzt, so dass auf der Linie \(OA\) die Punkte \(O,M,B,E,G,K\) u.\,s.\,w., auf der Linie \(NA\) hingegen die Punkte \(N,L,C,D,F,H\) u.\,s.\,w. liegen, so wird behauptet, dass die Stücke \(OM,MB,BE,EG,GK\) u.\,s.\,w. oder die ihnen resp. gleichen \(NL,LC,CD,DF,FH\) u.\,s.\,w. eine abweichende Progression bilden.

Den Beweis dieses Lehrsatzes sucht der Verf. apagogisch so zu führen, dass er die übrigen möglichen Fälle, wenn der Lehrsatz nicht wahr wäre, aufzählt, und die Unstatthaftigkeit eines jeden zu erweisen versucht. Der Verf. behauptet nemlich, dass unter jener Voraussetzung einer von folgenden fünf Fällen Statt finden müsste. Die auf einander folgenden Stücke, von \(OM\) an gerechnet, wären
\par\noindent\hspace*{\parindent}1) alle einander gleich, oder
\par\noindent\hspace*{\parindent}2) jedes nachfolgende grösser als das vorhergehende, oder
\par\noindent\hspace*{\parindent}3) einige einander gleich und das darauf folgende grösser oder kleiner, oder
\par\noindent\hspace*{\parindent}4) einige auf einander folgende nähmen fortschreitend ab, und die darauf folgenden fortschreitend zu oder
\par\noindent\hspace*{\parindent}5) sie würden abwechselnd grösser und kleiner.
\par\noindent In dieser Aufzählung ist der mögliche Fall übergangen, dass die Stücke anfangs fortschreitend zu und dann fortschreitend abnähmen, und nach Rec. eigener Überzeugung (deren tiefer liegende Gründe hier aber nicht angeführt werden können) wäre dessen Erledigung gerade die Hauptsache und die eigentliche Auflösung des Gordischen Knotens. Inzwischen kann man zugeben, dass diese Auslassung hier in so fern wenig auf sich hat, als die Beweisart des Verf. für die Unstatthaftigkeit des dritten Falles, wenn sie zulässig wäre, auch auf diesen Fall von selbst erstreckt werden könnte. Allein eben diesem angeblichen Beweise der Unstatthaftigkeit des dritten Falls können wir keine Gültigkeit zugestehen. Der Verf. stellt die Sache so vor. Wenn z.\,B. in dem dritten Falle angenommen wird, die beiden ersten Stücke seien gleich, das dritte aber grösser, so wäre \(DC\) also grösser als \(CL\). Da nun aber \(AML\) gleichfalls ein gleichschenkliges Dreieck ist, dem dieselbe Grundbedingung zukommt, wie dem ursprünglichen Dreieck \(AON\), so müsste, wenn jener dritte Fall mit seiner angenommenen Unterabthei%
%
\SourceLeaf{375}%
lung der gültige wäre, \(DC=CL\) sein, in Widerspruch mit dem vorher gefundenen. Wir haben, wie wir glauben, bei diesem Moment des Beweises, das worauf es ankommt, noch etwas klarer und bestimmter nach der Ansicht des Verf. angedeutet, als er es selbst gethan hat, wodurch dann aber auch die Schwäche desselben, wie uns scheint, leichter erkannt wird. Denn offenbar ist hier ganz willkürlich angenommen, dass bei allen gleichschenkligen Dreiecken mit dem Winkel \(A\) an der Spitze und grössern Winkel an der Basis, wenn mit ihnen die im Lehrsatz angezeigte Construction vorgenommen wird, die Folge der abgeschnittenen Stücke in Rücksicht auf ihr Gleichbleiben, Grösser oder Kleinerwerden, allemal, unabhängig von der Grösse der Seiten. nothwendig dieselbe sein müsse, eine Annahme, die doch unmöglich als von selbst evident betrachtet werden darf. Da sich nun aber hierauf allein der versuchte Beweis der Unstatthaftigkeit des dritten (wie auch vierten und fünften) Falls stützt, und der ganze Artikel auch keine andere Ressourcen zum Beweise der Unstatthaftigkeit des übergangenen Falls darbietet, so glauben wir hierdurch das oben ausgesprochene Urtheil hinlänglich gerechtfertigt zu haben, wobei wir aber gern der ganzen übrigen sinnreichen Durchführung in den folgenden Artikeln volle Gerechtigkeit wiederfahren lassen.

\Needspace{10\baselineskip}
\pdfbookmark[0]{Anzeigen. Opérations géodésiques et astronomiques. 1830.}{orig-anzeigen-operations-1830}\hypertarget{orig-anzeigen-operations-1830}{}\zlabel{orig-anzeigen-operations-1830}
\begin{center}
\rule{.85\textwidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad 1830 Februar 27.\par
\rule{.85\textwidth}{.3pt}
\end{center}
\hspace*{\parindent}\textit{Opérations géodésiques et astronomiques pour la mesure d’un arc du parallèle moyen, exécutées en Piémont et en Savoie par une commission composée d’officiers de l’état major général et d’astronomes Piémontais et Autrichiens en} 1821, 1822, 1823. \textit{Milan, de l’imprimerie impériale et royale: Tome premier} 1825. 238 S. \textit{Tome second} 1827. 412 S. in 4. Nebst einem Heft mit Figuren, Karten und sechs Rundsichten.

Die Idee der grossen Längengradmessung, von welcher die im vorliegenden Werke bekannt gemachten Operationen einen Hauptbestandtheil ausmachen, ist ursprünglich von \textsc{Laplace} ausgegangen. Seit dem Jahre 1802 waren in Oberitalien ausgedehnte Dreiecksmessungen, zunächst für topographisch-militärische
%
\SourceLeaf{376}%
Zwecke, durch französische Ingenieurs ausgeführt. Um das Jahr 1811 war ein Dreiecksnetz von Fiume bis Turin vollendet, welches mithin in der Richtung eines Parallelkreises des 45sten Breitengrades sich über sieben Längengrade erstreckte. Um diese Arbeiten auch in höherer wissenschaftlicher Beziehung für die Kenntniss der Gestalt der Erde nützlich zu machen, beschloss das damalige französische Gouvernement, auf \textsc{Laplace}’s Antrag, dieses Dreiecksnetz im Westen bis zum atlantischen Meere erweitern und die zu einer Längengradmessung erforderlichen Operationen damit verbinden zu lassen. Die sofort mit Eifer angefangene, nachher durch die Zeitereignisse eine Zeitlang unterbrochene, bald aber wieder mit gleicher Thätigkeit fortgesetzte Arbeit war im J. 1818 so weit gediehen, dass das Dreiecksnetz über das französische Gebiet vom atlantischen Meere bei Bordeaux bis an die Grenze von Savoyen gemessen war. Es fehlte also, zur Vollendung des geodaetischen Theils, nur noch das in den Staaten des Königs von Sardinien liegende Stück. Das dortige und das Oesterreichische Gouvernement, beide die wissenschaftliche Wichtigkeit dieser grossartigen Unternehmung lebhaft anerkennend, beschlossen, durch eine aus Astronomen und Officieren beider Staaten zusammengesetzte Commission sowohl die noch fehlenden geodaetischen, als die in Italien erforderlichen astronomischen Operationen ausführen zu lassen. Diese Arbeiten machen den Inhalt des vorliegenden, wie es scheint von den Astronomen \textsc{Carlini} und \textsc{Plana} gemeinschaftlich redigirten Werks aus.

Der erste Theil ist ausschliesslich den geodaetischen Operationen gewidmet. Die beiden östlichen Endpunkte des Dreiecksnetzes in Frankreich, der Mont Colombier und der Mont Granier (unweit Chambery) bilden die Seite, von welcher die neue Messung ausgehen und bis zur westlichsten Seite des Netzes in der Lombardei, Massé --- Superga (bei Turin) fortgeführt werden musste. Man hätte erwarten sollen, dass in diesem Terrain, wo sich die höchsten Gebirge von Europa befinden, die Bildung grossartiger Dreiecke leicht, und eine sehr kleine Anzahl von Zwischenpunkten --- die Entfernung des Mont Granier von Superga beträgt nur 150000 Meter --- zur Verbindung hinreichend gewesen wäre. Allein gerade umgekehrt hatte man auf dieser mässigen Strecke mit den grössten Schwierigkeiten zu kämpfen, insofern die Spitzen der höheren Berge gar nicht oder schwer zugänglich sind, die Baumaterialien für die Signale nur mit grösster Anstrengung hinaufgeschafft werden können, und die heftigen Stürme sowohl diese Sig%
%
\SourceLeaf{377}%
nale bedrohen, als die Beobachtungen selbst in hohem Grade erschweren. Man fand sich durch diese Umstände bewogen, eine verhältnissmässig grosse Anzahl ziemlich kleiner Dreiecke zu bilden: es sind sechszehn, und die kleinste Verbindungsseite ist nur 18671 Meter lang. Wir dürfen jedoch nicht unbemerkt lassen, dass die Heliotrope, welche alle Signale ganz entbehrlich, und die Messung der Winkel in den allergrössten Dreiecken eben so leicht und scharf, wie bei dem kleinsten, machen, damals in Italien noch nicht bekannt waren.

Zur Messung der Winkel dienten achtzollige Theodolithen von \textsc{Reichenbach}. Die Piemontesischen und Oesterreichischen Officiere theilten sich nicht in die Arbeit, sondern jene und diese bestimmten sämmtliche Winkel des Systems unabhängig für sich. Man erhielt also von jedem einzelnen Winkel zwei Bestimmungen, aus denen nach Massgabe der Anzahl der Serien, die dazu concurrirt hatten, das Mittel als Definitivwerth angenommen wurde. Meistens beruhen die Resultate der Piemontesischen Officiere auf sechs Serien, jede zu 10 Repetitionen; die der Oesterreichischen grösstentheils auf zwei, einige auf drei oder vier Serien. Alle Messungen sind im grössten Detail abgedruckt, doch ohne Nennung der Beobachter, von denen jede einzeln herrührt.

Bei einer so ausgedehnten Operation hat die Kenntniss der bei den Winkelbestimmungen erreichten Genauigkeit ein grosses Interesse. Die Winkelsummen in den einzelnen Dreiecken bieten ein Mittel dazu dar, welches freilich nach Umständen etwas trüglich sein kann. Darf man die vorliegenden danach beurtheilen, so haben sie allerdings eine bewunderungswürdige Genauigkeit. Der grösste Fehler der Winkelsumme bei den 16 Dreiecken ist nur \(1^{\prime\prime}16\); der mittlere Fehler findet sich \(0^{\prime\prime}70\), und der mittlere Fehler einzelner Winkel würde folglich nur \(0^{\prime\prime}40\) sein. Prüfungsmittel durch Diagonalrichtungen oder Polygonbildungen sind gar nicht vorhanden. Allein die Vergleichung der doppelten Bestimmungen der 48 Winkel unter sich deutet ganz entschieden auf eine bei weitem grössere Ungenauigkeit der Resultate hin; wir finden hier 13 wo der Unterschied über \(3^{\prime\prime}\), und darunter 5 wo er über \(5^{\prime\prime}\) steigt, ja bei einer, gleich in dem ersten Dreiecke, weicht die auf 80 Repetitionen gegründete Bestimmung der Piemontesischen Officiere von der auf 48 Repetitionen beruhenden der Oesterreichischen um \(9^{\prime\prime}2\) ab. Bei so grossen Differenzen kann man sich der Vermuthung nicht erwehren, dass die richtige Würdigung der eigentlichen Genauigkeit der Messungen noch von Nebenumständen abhängt, von welchen das Werk uns keine Kenntniss gibt.
%
\par
\SourceLeaf{378}%
Noch ein paar Bemerkungen glauben wir beifügen zu müssen. Wir finden bei sämmtlichen Messungen, dass man beim Anfange jeder Serie immer den Index auf 0 zurückbrachte, ein Verfahren, welches wir nicht billigen können, weil dadurch, wie sehr man auch die Anzahl der Serien vervielfältigt, immer derselbe vom Theilungsfehler abhängige constante Fehler im Resultate zurückbleiben muss. --- Bei den Messungen der Piemontesischen Officiere ist jedesmal der Zustand der Luft angezeigt. Unter 414 Messungsreihen zählen wir 320, wo Windstille, und 94, wo Wind angezeigt ist: ein so günstiges Verhältniss hätte man an so hochliegenden Standpunkten (die Höhe des höchsten über der Meeresfläche beträgt 3534 Meter) kaum erwartet.

Der zweite Band enthält in zehn Abschnitten die Arbeiten der Astronomen. In den beiden ersten Abschnitten finden wir die auf die Längengradmessung Beziehung habenden Bestimmungen von Längenunterschieden durch Pulversignale. Die ersten Versuche dieser Art wurden im September 1821 gemacht; die Pulversignale wurden auf der Rocca Melone gegeben, und auf der 170,000 Meter entfernten Sternwarte von Mailand und auf dem nahen Mont Cenis beobachtet. Für die Zeitbestimmung an letzterm Platze war in dem Garten des Hospizes eine kleine Sternwarte errichtet und ein Mittagsfernrohr von \textsc{Fortin} darin aufgestellt, welches jedoch nicht von ausgezeichneter Güte gewesen zu sein scheint, wie in Beziehung auf die Zapfen, einen wesentlichen Theil, ausdrücklich bemerkt wird. Die Rocca Melone war hier nicht sichtbar; man musste sich, um die Signale zu sehen, an eine etwas entfernte Stelle begeben, wohin man die Zeit mit einem Chronometer von \textsc{Earnshaw} übertrug. Auch die Beobachtungen am Mittagsfernrohre wurden meistens an diesem Chronometer notirt, aber nicht vom Beobachter selbst, sondern nach einem von diesem gegebenen Zeichen, durch einen Gehülfen. Alle diese Umstände vereinigen sich freilich, das Zutrauen zu der. Genauigkeit des Endresultats zu verringern, wenn gleich die drei partiellen Resultate von den drei Beobachtungstagen sehr gut übereinstimmen. Es kommt dazu, dass man hier die Zeitbestimmung aus Sternen, in Mailand aus Sonnendurchgängen erhielt, und endlich, dass, wie es scheint, die Rechtwinkligkeit der optischen Axe des \textsc{Fortin}schen Mittagsfernrohrs zu dessen Drehungsaxe gar nicht berichtigt wurde, wenigstens wird dieses wichtigen Umstandes bei diesen Beobachtungen gar nicht erwähnt.

Bei den Operationen ähnlicher Art im Jahr 1822 ging man in jeder Bezie%
%
\SourceLeaf{379}%
hung mit mehr Vorsicht zu Werke. Sie dienten, durch Pulversignale auf dem Mont Tabor den Mont Cenis mit dem Mont Colombier, und durch Pulversignale auf dem Berge Pierre sur autre den Mont Colombier mit dem französischen Dreieckspunkte Puy d’Usson zu verbinden; zugleich wurden noch auf dem Mont Colombier selbst Signale gegeben, die zur Verknüpfung dieses Platzes mit der Sternwarte von Genf dienten. Die Zeitbestimmung auf dem Mont Cenis und dem Mont-Colombier war auf Beobachtungen an Mittagsfernröhren von \textsc{Lenoir}\footnote{Nach einigen Umständen zu schliessen, scheint 1821 und 1822 dasselbe Mittagsfernrohr auf dem Mont Cenis gebraucht zu sein, obgleich hier ein anderer Verfertiger genannt ist.} und \textsc{Grindel}, die für den französischen Standpunkt auf absolute mit einem Repetitionskreise gemessene Sternhöhen gegründet (vgl. \textit{Conn. des tems} 1829 und unsere Anz. 1828 Jan. 10). Auf dem Mont Cenis war man genöthigt, sich drei Stunden Weges von dem Hospiz jedesmal zu entfernen, um die Signale sehen zu können. Endlich finden wir hier noch die Bestimmung des Längenunterschiedes zwischen den Sternwarten von Turin und Mailand durch Pulversignale auf dem S. Bernardo di Fenera zu drei verschiedenen Zeiten \(1823\mathpunct{.}\mathpunct{.}\mathpunct{.}1824\), wobei alle Umstände so günstig waren, wie sie nur bei Operationen dieser Art sein können.

Der dritte Abschnitt enthält die Breitenbestimmungen der Sternwarten auf dem Mont Cenis, dem Mont Colombier und in Turin, die beiden ersteren mit Repetitionskreisen von \textsc{Troughton} und \textsc{Reichenbach}, die letzte mit dem \textsc{Reichenbach}schen Meridiankreise. Die letztern Beobachtungen zeigen nicht ganz den Grad von Übereinstimmung, an welchen man sonst bei diesen Instrumenten gewöhnt ist. Die Verf. haben dies selbst bemerklich gemacht. und lassen es auf sich beruhen, ob solche Anomalien Realität haben, oder von irgend einem Fehler in der Behandlung des Instruments abhängen, der sich in Zukunft aufklären lassen werde. Ref. bescheidet sich, dass bei der Mannigfaltigkeit der Aufmerksamkeiten, welche dieses Instrument erfordert, niemand, ohne an Ort und Stelle zu sein, auch nur eine plausible Vermuthung darüber aufstellen könne, findet aber in der Art, wie die Verf. sich über jene Anomalien geäussert haben, eine Aufforderung, aus seiner eigenen Erfahrung ein Beispiel anzuführen, wie geringfügige Umstände zuweilen den Beobachtungen nachtheilig werden können. Während einer Reihe von Jahren war die schöne Harmonie in den Beobachtungen an einem dem Turiner ganz gleichen Meridiankreise nur ein einzigesmal eine Zeit%
%
\SourceLeaf{380}%
lang gestört, und eine vorher \textit{nie} vorgekommene bedeutende Wandelbarkeit des Collimationsfehlers bemerklich. Die Quelle davon fand sich, nachdem sie vorher vergeblich in mancherlei andern Umständen gesucht war, in einem Knötchen des Fadens, welcher um die den Verschluss der Libelle sichernde Blasenhaut gebunden war, und, ein klein wenig zu dick, die innere Fläche der Hülse berührte: nachdem dieses Knötchen weggeschnitten war, so dass die Glasröhre bloss die nur wenig vortretenden Schraubenspitzen berührte, war die Beständigkeit des Collimationsfehlers, und die frühere schöne Harmonie aller Beobachtungen sogleich wieder hergestellt. Auch bei den in Frage stehenden Turiner Beobachtungen bemerken wir bedeutende Wandelbarkeit in dem Collimationsfehler, wir meinen nicht die grösseren Veränderungen von mehreren Minuten, die ohne Zweifel ihren guten dem Astronomen bekannten, obwohl bei den Beobachtungen nicht angeführten Grund gehabt haben, sondern die kleinern, welche zufällig scheinen. Gegenwärtig, wo man ein so vortreffliches Mittel hat, den Collimationsfehler jeden Augenblick ohne Umlegen zu bestimmen, wird die Auffindung der Ursache von ähnlichen Anomalien um so mehr erleichtert.

\begingroup\rightskip=0pt plus 1em
Im vierten Abschnitt wird der Anschluss des Mont Cenis an das Dreieckssystem vermittelst einer besondern Triangulirung und einer kleinen auf dem Plateau des Berges gemessenen Grundlinie, wie auch die astronomische Bestimmung des Azimuths der Verbindungslinie Mont Cenis --- Bellecombe mitgetheilt. Letztere ist zweimal gemacht; die Resultate der Jahre 1821, 1822, mit Repetitionskreisen von \textsc{Throughton} und \textsc{Reichenbach}, weichen \(8^{\prime\prime}6\) von einander ab, und man nahm, obgleich die spätere Bestimmung bei weitem zuverlässiger scheint, aus beiden das Mittel.\par
\endgroup

Eben so enthalten die beiden folgenden Abschnitte die astronomischen Bestimmungen der Azimuthe der Richtungslinien Mont Colombier --- Mont Granier und Turin neue Sternwarte --- Superga. In allen drei Fällen dienten die Meridianzeichen der resp. Mittagsfernröhre zur Grundlage dieser Bestimmungen. Endlich finden sich noch im sechsten Abschnitt die Operationen, durch welche eine früher von \textsc{Oriani} auf der Mailänder Sternwarte gemachte astronomische Azimuthalbestimmung auf die Orientirung der Seite in dem französischen Dreieckssystem Mailand Domthurm --- Busto übertragen wurde.

Im siebenten Abschnitte werden nun aus diesen ausgedehnten Operationen die Resultate für die Längengradmessung abgeleitet. Man bezog die Messungen
%
\SourceLeaf{381}%
auf den Parallelkreis, in welchem der Krümmungshalbmesser des Meridians dem Halbmesser eines Kreises gleich ist, dessen Umfang dem ganzen elliptischen Meridian gleich wird: die Breite dieses Parallelkreises findet sich, für die zum Grunde gelegte Abplattung 0,00324, \(45^{0}\,3^{\prime}\,29^{\prime\prime}2\). Die geodaetischen Messungen ergeben den ganzen Bogen dieses Parallelkreises zwischen den Meridianen von Mailand (Sternwarte) und von Usson zu 475121,06 Meter, während die Beobachtungen der Pulversignale für den Längenunterschied \(6^{0}\,1^{\prime}\,41^{\prime\prime}7\) gegeben haben. Man kann diese Zahlen als das Hauptresultat der Messungen betrachten. Die Vergleichung eines solchen Längengradbogens mit dem Resultat einer Breitengradmessung kann, theoretisch genommen, die Bestimmung der Erdabplattung geben: die Verf. finden aus einer solchen Vergleichung ihres Resultats mit dem Bogen von Greenwich bis Formentera die Abplattung \(\frac{1}{241}\). Wie wenig Zuverlässigkeit aber auf diese Weise erreicht werden kann, zeigt sich am auffallendsten, wenn man anstatt des ganzen Bogens die einzelnen Stücke auf ähnliche Art behandelt. Ref. findet so aus der Vergleichung desselben Meridianbogens mit dem Stück d’Usson --- Colombier die Abplattung \(\frac{1}{169}\), mit dem zweiten Stück Colombier --- Mont Cenis \(\frac{1}{226}\), mit dem vierten Turin --- Mailand \(\frac{1}{110}\), mit dem dritten Stück Mont Cenis --- Turin hingegen eine Allongation \(\frac{1}{82}\). In dieser Beziehung ist also hiervon für die schärfere Bestimmung der Erddimensionen wenig zu erwarten: allein desto wichtiger sind die Resultate, indem sie eine neue Bestätigung der Unregelmässigkeit der Erdfigur liefern, die sich gerade in Oberitalien im grössten Massstabe zeigt. Am deutlichsten treten diese Unregelmässigkeiten hervor, wenn man die astronomisch bestimmten Längenunterschiede mit den aus den geodaetischen Messungen, nach einer plausibeln Hypothese über die Erdfigur im Grossen, berechneten vergleicht. Die Verf. haben diese Rechnung mit der Abplattung 0,00324 und dem Aequatorshalbmesser 6376986 Meter geführt: auf diese Weise ergeben sich die westlichen Längenunterschiede mit Mailand in Zeit
\begin{center}
\begin{tabular}{l|r@{\quad}l|r@{\quad}l|r}
&\multicolumn{2}{c|}{astronomisch}&\multicolumn{2}{c|}{geodaetisch}&Unterschied\\
Turin & \(5^{\prime}\) & \(58^{\prime\prime}85\) & \(6^{\prime}\) & \(0^{\prime\prime}93\) & \(-2^{\prime\prime}08\)\\
Mont Cenis & \(9\) & \(0,20\) & \(8\) & \(59,49\) & \(+0,71\)\\
Colombier & \(13\) & \(44,23\) & \(13\) & \(43,84\) & \(+0,39\)\\
D’Usson & \(24\) & \(6,78\) & \(24\) & \(8,02\) & \(-1,24\)
\end{tabular}
\end{center}
%
\SourceLeaf{382}%
\hspace*{\parindent}Je weniger sich hier der anomalische Gang verkennen lässt, desto interessanter wird die Frage, ob die astronomisch bestimmten Azimuthe der Dreiecksseiten ähnliche Anomalien zeigen. In der That steht, nach einem von \textsc{Laplace} zwar unter speciellen Beschränkungen aufgestellten, aber einer grossen Generalisirung fähigen Theorem, die Convergenz der Meridiane in einem nothwendigen und von der Gestalt der Erde unabhängigen Zusammenhange mit dem Längenunterschiede. so dass die Ungleichförmigkeiten der einen sich aus denen der andern, beim Fortschreiten in einer Kette von geodaetischen Linien, \textit{a priori} berechnen lassen. Da, wie wir berichtet haben, die astronomischen Azimuthalbestimmungen an den vier Hauptplätzen, Mailand, Turin, Mont Cenis und Colombier mit vieler Sorgfalt gemacht waren, so haben die Verf. mit diesen Orientirungen an den drei letzten Plätzen diejenigen verglichen, welche die Übertragung der Orientirung in Mailand vermittelst der geodaetischen Messungen ergibt, und dabei dieselben vorhin angezeigten Dimensionen des Erdsphäroids zum Grunde gelegt. Die Differenzen sind
\begin{center}\begin{tabular}{lr}
für Turin & \(-5^{\prime\prime}5\)\\
Mont Cenis & \(-51,2\)\\
Colombier & \(-25,2\)
\end{tabular}\end{center}
Auch hier erkennt man also ungemein grosse Anomalien. Allein wenn man nach dem erwähnten Theorem daraus die Anomalien der Längenunterschiede berechnet (was durch Division mit dem funfzehnfachen Sinus der Breite von Mailand und Veränderung des Zeichens geschieht), so ergeben sich Werthe, die von den unmittelbar gefundenen ganz verschieden sind, nemlich
\begin{center}\begin{tabular}{l|r|r}
& \multicolumn{1}{c|}{berechnete} & \multicolumn{1}{c}{Unterschied von der}\\
& \multicolumn{1}{c|}{Anomalie} & \multicolumn{1}{c}{beobacht. Anomalie}\\
Turin & \(+0^{\prime\prime}52\) & \(+2^{\prime\prime}60\)\\
Mont Cenis & \(+4,81\) & \(+4,11\)\\
Colombier & \(+2,34\) & \(+1,95\)
\end{tabular}\end{center}
Die Verf. bemerken über \textit{diese} Unterschiede bloss, dass sie zu gross seien, um der Anhäufung der Fehler bei den Winkelmessungen zur Last gelegt werden zu können, und lassen uns also im Dunkeln darüber, was wir von ihnen denken sollen. Nach unserer Ansicht sind diese drei Zahlen insofern von grösster Wich%
%
\SourceLeaf{383}%
tigkeit, als sie uns einen nicht zurückweisbaren Maasstab für die Genauigkeit der Operationen selbst geben, da sie (Rechnungsfehler bei Seite gesetzt) bis auf unmerkliche Kleinigkeiten nichts anderes sein können, als die Aggregate der Fehler, die bei den astronomischen Längenbestimmungen, den Azimuthalbestimmungen, und den Messungen der Winkel im Dreiecksnetze begangen sind. Man kann freilich diese Einflüsse nicht trennen, allein das Dasein des Gesammtfehlers, unabhängig von den Irregularitäten der Erdfigur, ist eine unleugbare Thatsache, wenn auch die Meinung, die man sonst wohl von der \textit{absoluten}, bei allen drei Geschäften erreichten Genauigkeit gehabt hat, merklich herabgestimmt werden muss. Vermuthlich hat jedes seinen Antheil beigetragen. obwohl wir geneigt sind, die grössere Hälfte den gemessenen Dreieckswinkeln zuzuschreiben. Die meisten Operationen, welche Bestandtheile dieser Vergleichungen sind, finden wir zwar in diesem Werke, aber die Winkelmessungen zwischen Mailand und Superga, die in frühern Jahren von französischen Ingenieurs ausgeführt waren, nur in abgekürzter Form, und schon ausgeglichen, so dass man über den Grad ihrer Genauigkeit gar nicht urtheilen kann; inzwischen finden wir in der \textit{Connaissance des tems} 1829 S.\,288, dass Fehler in den Winkelsummen bis zu \(6^{\prime\prime}8\) dabei vorkommen. Auch das bei Verbindung der Sternwarten von Mailand nach Turin, in Beziehung auf die Übertragung der Orientirung sehr wesentliche Dreieck, Superga, alte und neue Sternwarte von Turin (S.\,254) scheint nicht ganz mit der erforderlichen Genauigkeit gemessen zu sein. Es wäre sehr zu wünschen, dass zur Aufklärung dieses so wichtigen Gegenstandes, wenigstens so weit von den beiden Sternwarten die Rede ist, eine neue geodaetische Verbindung derselben von den dortigen Astronomen ausgeführt werden möchte, was unter Anwendung von zwei Heliotropen und Benutzung des von beiden Sternwarten sichtbaren Platzes S.\,Bernardo di Fenera äusserst leicht sein würde; insofern dort, wie wohl nicht zu zweifeln ist, auch nur einer der übrigen frühern Zwischenpunkte sichtbar ist, würde die ganze Arbeit bloss die Messung von vier Winkeln nöthig machen.

Eine sehr interessante und verdienstliche Arbeit erhalten wir im achten Abschnitt, eine vollständige Wiederholung der von \textsc{Beccaria} 1762\,.\,.\,.\,1764 ausgeführten Breitengradmessung. Bekanntlich liess sich das Resultat dieser Messung mit den in andern Ländern gemessenen Graden gar nicht in Übereinstimmung bringen; die Krümmung des Bogens zwischen den Endpunkten Mondovi und An%
%
\SourceLeaf{384}%
drate war viel geringer, als sie bei regelmässig vorausgesetzter Erdfigur sein sollte. Die neue Messung hat gezeigt, dass \textsc{Beccaria} bei der astronomischen Bestimmung dieser Krümmung allerdings einen Fehler von \(13^{\prime\prime}41\) begangen hat (der bei der Unvollkommenheit seiner Instrumente sehr verzeihlich ist); allein das Zeichen dieses Fehlers ist das entgegengesetzte von dem vermutheten, und die Anomalie wird also noch um so viel vergrössert. Die nach obigen Elementen aus den geodaetischen Messungen berechnete Amplitudo ist nemlich (auf \textsc{Beccarias} Endpunkte reducirt) \(1^{0}\,8^{\prime}\,18^{\prime\prime}91\); die aus \textsc{Beccarias} astronomischen Beobachtungen sich ergebende \(1^{0}\,7^{\prime}\,44^{\prime\prime}30\), und die neue Bestimmung \(1^{0}\,7^{\prime}\,31^{\prime\prime}07\). Die neue Messung ist mit so guten Hülfsmitteln und mit so ausgezeichneter Sorgfalt ausgeführt, dass man gezwungen ist, diesen grossen Unterschied von \(47^{\prime\prime}84\) fast ganz als eine Unregelmässigkeit der Erdfigur zu betrachten, die merkwürdigste Thatsache dieser Art, die bisher in den Annalen der höhern Geodaesie vorgekommen ist. Höchst wahrscheinlich ist die Attraction der diese Messung in Norden und Süden begrenzenden Alpenketten eine Hauptursache dieses Phänomens, allein eben so wahrscheinlich hat die ungleiche Dichtigkeit der untern Erdschichten, vielleicht bis zu grosser Tiefe hinab, nicht minder Antheil daran. Wenigstens lassen sich ähnliche bei ganz in der Ebene liegenden Punkten vorgekommene Unterschiede von sehr bedeutender Grösse (z.\,B. eine Anomalie von \(21^{\prime\prime}9\) zwischen Mailand und Parma) nicht wohl anders erklären. Wir setzen hinzu, dass je mehr die sorgfältig ausgeführten Gradmessungen vervielfältigt werden, desto mehr die Ueberzeugung Platz gewinnt, dass solche Abweichungen nur in Rücksicht auf ihre Grösse, aber nicht an sich als Ausnahmen betrachtet werden dürfen, und dass sich solche nach grösserm oder kleinerm Massstabe überall zeigen. Die Verf. haben eine interessante vergleichende Übersicht der durch astronomische Beobachtungen bestimmten und der durch geodaetische Messungen berechneten Polhöhen von 34 über halb Europa zerstreuten und durch Dreiecke unter sich verbundenen Punkten gegeben. Freilich hat man dieselbe nur wie einen unvollkommenen Versuch zu betrachten, da sie grossentheils nur auf unbeglaubigten fragmentarischen Notizen von den Resultaten der geodaetischen Messungen beruht: denn leider sind die meisten dieser Messungen in Frankreich, Italien, Oesterreich und Baiern noch immer nicht bekannt gemacht.

Derselbe Abschnitt enthält ausserdem noch die neue Messung einer kleinen Grundlinie bei Turin, wodurch einige Umstände, welche die von Hrn.\ \textsc{von}
%
\SourceLeaf{385}%
\textsc{Zach} im Jahre 1809 dort ausgeführte Triangulirung betreffen, noch mehr ins Licht gesetzt werden.

Im folgenden Abschnitt findet man verschiedene mit dem Zustande der Atmosphäre im Zusammenhange stehende interessante Beobachtungen und Untersuchungen, nemlich gleichzeitige meteorologische Beobachtungen im Hospiz des Mont Cenis und in Mailand; barometrische Höhenbestimmung des ersteren Punktes und des Mont Colombier; trigonometrische Höhenbestimmung des Mont-blanc (4802,7 Meter) und des Monte Rosa (4619,6 Meter); endlich Untersuchungen über die terrestrische Refraction. Letztere wird aus den an drei Punkten (Mailand, Turin, Mondovi) beobachteten Elevationen dreier Berge Rocca Melone, Monte Viso und Monte Rosa bestimmt, wobei die absoluten Höhen der drei Standpunkte vorausgesetzt, und die Höhen der beobachteten Punkte eliminirt werden, ein Verfahren, welches wenig Sicherheit geben kann, und wie eine genauere Prüfung zeigt, auch wenig Übereinstimmung gegeben hat. Wir möchten also auf das Endresultat für das Verhältniss der Erdkrümmung zur \textit{ganzen} Refraction (5,28 zu 1) wenig Gewicht legen: die Berechnung von sechs Paaren reciproker Zenithdistanzen zwischen Hauptdreieckspunkten gibt uns dieses Verhältniss im Mittel weit kleiner, nemlich 1 zu 0,1235, sehr nahe übereinstimmend mit den bei der Hannoverschen und Liefländischen Gradmessung gefundenen Resultaten.

Der zehnte Abschnitt beschäftigt sich mit der vielbehandelten Aufgabe, aus der Breite eines Endpunktes einer gegebenen Dreiecksseite und deren Azimuth in jenem Endpunkte, dieselben Dinge für den andern Endpunkt, und den Längenunterschied auf dem elliptischen Sphäroid zu finden. Die Entwickelung enthält nur eine Umformung der \textsc{Legendre}schen Formeln, um anstatt der sogenannten reducirten Breite die wahre einzuführen. Die Formeln sind bis zu den Grössen der dritten Ordnung genau, insofern man die Abplattung und die Dreiecksseite (den Erdradius als Einheit angenommen) wie Grössen der ersten Ordnung betrachtet. Bei der Anwendung auf die gegenwärtigen Messungen hat man die Grössen der dritten Ordnung weggelassen, weil diess für die Ausübung genau genug sei. Diess ist jedoch nur insofern zuzugeben, als man die Resultate bloss zur Vergleichung mit den astonomischen Bestimmungen gebrauchen will, wo es allerdings unnöthig ist, in die Berechnung von jenen eine viel grössere Schärfe zu legen, als diese zulassen. Geht man aber von einem andern Gesichtspunkte aus, nemlich die geodaetischen Resultate so genau zu berechnen, wie es die Mes%
%
\SourceLeaf{386}%
sungen selbst verstatten, so dass man rückwärts aus jenen (den geodaetischen Längen und Breiten) die Winkelmessungen wieder wenigstens mit derselben Genauigkeit soll berechnen können, mit der sie angestellt sind, so sind jene abgekürzten Formeln bei weitem nicht zureichend, und bei sehr grossen Dreiecken muss man dann sogar wünschen, auch noch die Glieder der vierten Ordnung berücksichtigen zu können. Bei einer andern Form der Rechnung lässt sich diess durch sehr geschmeidige Methoden erreichen: es kann hier aber nicht der Ort sein, diess weiter zu entwickeln, und wir begnügen uns, diess Bedürfniss der höhern Geodaesie hier angedeutet zu haben. Das Werk selbst bietet verschiedene Fälle dar, wo die grossen Vortheile einer solchen Behandlungsweise fühlbar werden: so sind z.\,B. die auf der Turiner Sternwarte bei Gelegenheit der Azimuthalbestimmungen gemachten Einschneidungen der Dreieckspunkte Masse, Monte Soglio und Rocca Melone gar nicht benutzt, die unter jener Voraussetzung eine sehr schätzbare Controlle und Vergrösserung der Genauigkeit mit Leichtigkeit gegeben haben würden.

\Needspace{10\baselineskip}
\pdfbookmark[0]{Anzeigen. Mémorial du dépôt général de la guerre. 1830.}{orig-anzeigen-memorial-1830}\hypertarget{orig-anzeigen-memorial-1830}{}\zlabel{orig-anzeigen-memorial-1830}
\begin{center}
\rule{.85\textwidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad 1830 April 29.\par
\rule{.85\textwidth}{.3pt}
\end{center}
\hspace*{\parindent}\textit{Mémorial du dépôt général de la guerre, imprimé par ordre du ministre.} T.\,I, 1829 (für 1802---1803), 696 S. T.\,III, 1826 (für 1825), 466 S. T.\,IV, 1828 (für 1826), 494 S. T.\,V, 1829 (für 1827---1828), 490 S. in 4. Nebst vielen Karten und Planen. Paris bei \textsc{Picquet}.

Die militärische Zeitschrift unter obigem Titel nahm im Jahre 1802, auf Veranlassung des Generals \textsc{Andreossy}, damaligen Directors des Depot, ihren Anfang. Man wollte nach und nach einen Theil der Schätze dieses grossartigen, während der Revolutionskriege ins unermessliche bereicherten Instituts, für die Kriegswissenschaft und die Hülfskenntnisse, Geschichte, Topographie, Geodaesie, Statistik u.\,s.\,w. gemeinnützig machen, und dazu die Musse des damals eingetretenen Friedens benutzen. So erschienen rasch nach einander die ersten Nummern dieser Zeitschrift; als jedoch der Krieg bald wieder ausbrach, gerieth der Fortgang derselben allmählich wieder ins Stocken, und mit der siebenten
%
\SourceLeaf{387}%
Nummer (1810) hörte sie ganz auf. Von dem General \textsc{Guilleminot}, welcher im Jahr 1822 die Direction des Depot übernahm, wurde zuerst die Idee einer regelmässigen Fortsetzung der Zeitschrift gefasst, und von dessen interimistischem Stellvertreter, dem General \textsc{Delachasse de Verigny} zur Reife gebracht. Man beschloss zugleich einige Abänderung in der Form eintreten, und in dem für die Fortsetzung gewählten Quartformat auch die sieben ältern Stücke. wovon die Exemplare vergriffen waren, von neuem abdrucken zu lassen. Zu diesem neuen Abdruck der früheren Stücke sind die beiden ersten Bände der neuen Ausgabe bestimmt, wovon der erste nebst drei Bänden der Fortsetzung vor uns liegt; der zweite soll nächstens nachgeliefert werden.

Das \textit{Dépôt de la guerre} wurde zuerst 1688 unter \textsc{Ludwig} XIV. Regierung durch den Minister \textsc{Louvois} gestiftet: es war jedoch Anfangs nur ein Archiv, in welchem die gesammte officielle Armee-Correspondenz hinterlegt wurde. Zu seiner gegenwärtigen Einrichtung ist es erst nach und nach durch Erweiterung seines Umfangs und Consolidirung seiner Organisation gelangt, und seinen eigenthümlich grossartigen Character hat es erst erhalten, seitdem es der Mittelpunkt geworden ist, wo sich alle Früchte der Arbeiten eines selbstständigen Corps, der Ingenieurs-Geographen, vereinigen. Einen Begriff von dem Umfange der Thätigkeit des Instituts gibt der Umstand, dass die jährlichen Kosten im Jahr 1801 auf 110000 Franken angeschlagen wurden, worin die Gehalte des Personals nicht mit begriffen waren; letztere betrugen 1793 die Summe von 231100 Franken.

An eine Zeitschrift, welche aus einer so überschwenglich reichen Quelle schöpfen kann, darf man grosse Ansprüche machen, und diese werden um so vollkommner befriedigt werden, je mehr die Herausgeber ihr Hauptaugenmerk auf die Bekanntmachung wichtiger, dem Publicum bisher verschlossener Materialien richten, und dasjenige, wodurch die Wissenschaft nicht weiter gebracht wird, ausschliessen werden.

Von diesem Ideal finden wir die ältern Artikel viel weiter entfernt, als die neuere Fortsetzung. In der That sind die Artikel des ersten Bandes, wenn wir einen Aufsatz über die Hydrographie eines Theils von Frankreich und eine Notiz über die Geschichte des \textit{Dépôt de la guerre} ausnehmen, von der Art, dass sie eben so gut hätten geschrieben werden können, wenn auch das \textit{Dépôt} gar nicht vorhanden gewesen wäre, und ohne das Interesse zu leugnen, welches mehrere Aufsätze vor dreissig Jahren haben konnten und zum Theil noch jetzt haben, kann
%
\SourceLeaf{388}%
man doch einen grossen Theil des Inhalts nur für Dissertationen erkennen, in denen elementarische Gegenstände mit mehr Breite als Tiefe abgehandelt werden. Es würde jedoch unpassend sein, diese Arbeiten. die einer längst vergangenen Zeit angehören, jetzt noch einer speciellen Kritik zu unterwerfen.

Weit gehaltvoller erscheint dagegen die neue Fortsetzung, worin der Militär, der Geschichtsforscher, der Geograph reichen Stoff zur Belehrung antreffen. Wir nennen hier nur die Darstellung der Schlacht bei Marengo, die Geschichte des Feldzugs in Deutschland im Jahre 1800 (welche beinahe den ganzen fünften Band ausfüllt), die militärische Beschreibung des Flussgebiets der Donau, alles durch eine grosse Menge von Karten und Planen erläutert; die Verhandlungen einer besonders dazu niedergesetzten Commission über die zweckmässigste Art der Terraindarstellung, worin dieser Gegenstand vielseitig erwogen und durch eine beträchtliche Anzahl von Probezeichnungen nach verschiedenen Methoden versinnlicht wird. Nicht ohne Interesse wird man in der Correspondenz des Grafen \textsc{de Gisors} mit seinem Vater dem Herzog \textsc{de Belle-Isle} die Unterredungen lesen, welche ersterer mit \textsc{Friedrich} dem Zweiten ein Jahr vor dem Ausbruche des siebenjährigen Krieges über militärische Gegenstände hatte; imgleichen eine Reihe von bisher ungedruckten zum Theil eigenhändigen, auch mit einem Facsimile begleiteten Briefen \textsc{Ludwig} XIV., wenn gleich nicht alle Leser sie von dem Standpunkt betrachten können, auf welchen die Herausgeber die französischen Leser stellen wollen, indem sie in der Einleitung dazu bemerken: \textsc{Montesquieu} \textit{regarde comme le devoir de tout écrivain homme de bien de contribuer, autant qu’il est en lui, à donner à ses concitoyens des raisons d’aimer ceux à qui ils doivent obéir. Rien n’entre mieux dans cette noble pensée de} \textsc{Montesquieu}, \textit{que la publication de ces lettres et de celles qui pourront les suivre, et tout le monde reconnaîtra dans les successeurs du grand roi tout ce que son coeur avait de paternel et son âme d’héroïque.} Endlich dürfen wir nicht mit Stillschweigen übergehen die Nachrichten, welche im 3. und 4. Bande über die neue grosse Karte von Frankreich gegeben werden, deren Ausführung durch eine königliche Ordonnanz vom 6. August 1817 befohlen wurde. Man wollte Anfangs die Aufnahme in dem Maassstabe von 1 zu 10000 und den Stich in dem Maassstabe von 1 zu 50000 ausführen, wobei die Anzahl aller Blätter auf 611, jedes 800 Millimeter breit und 500 Millimeter hoch, angeschlagen wurde, und glaubte die ganze Arbeit in 20 Jahren vollenden zu können. Man liess jedoch diesen Plan bald fahren, und beschränkte den Maassstab für die Auf%
%
\SourceLeaf{389}%
nahme auf das Verhältniss 1 zu 40000, und für den Stich auf das Verhältniss 1 zu 80000, wonach die Anzahl der Blätter (von derselben Grösse wie oben) auf 208, die erforderliche Zeit auf 15 Jahr, die Kosten für die Arbeit, den Stich und den Abdruck von 3000 Exemplaren auf 4232000 Franken, endlich der Verkaufspreis jedes Blattes auf 7 Franken 50 Centimen, oder der ganzen Karte auf 1560 Franken veranschlagt werden. Die ganze Arbeit gehört zum Ressort des Depot, allein es ist dabei auf die Mitwirkung des Katasters gerechnet, obwohl aus dem Bericht nicht recht klar ist, in welchem Maasse: wie es scheint wird von dieser (von einem andern Ministerium abhängigen) Behörde das ganze Detail erwartet, so dass den Ingenieurs-Geographen bei der Aufnahme nur die trigonometrischen Arbeiten und die Höhenbestimmungen anheim fallen. Diese Abhängigkeit von einer andern Behörde, mit welcher kein recht harmonisches Zusammenwirken Statt zu finden scheint, (der nicht hinlänglichen Unterstützung von Seiten des Katasters wird das Fehlschlagen des ersten Plans beigemessen), könnte vielleicht dem gehofften raschen Fortgange dieser grossartigen Unternehmung sehr nachtheilig werden. Nach Vollendung der Arbeit soll noch ein grosses Repertorium geliefert werden, worin nicht bloss die numerischen Resultate für die Lage und Höhe der trigonometrischen Punkte, sondern auch alle Messungen auf welchen jene beruhen, bekannt gemacht werden sollen. Dadurch werden dann freilich alle Wünsche erfüllt werden. Allein so wie theils zu besorgen ist, dass dieser Zeitpunkt noch sehr weit entfernt sein möchte, theils auch in höhern wissenschaftlichen Beziehungen hauptsächlich nur die Dreiecke und Dreieckspunkte erster Ordnung das grösste Interesse darbieten, so können wir den lebhaften Wunsch nicht unterdrücken, dass man mit der vollständigen Bekanntmachung der Dreiecke erster Ordnung (welche bereits jetzt alle gemessen sind) nicht so lange zögern, sondern diese zum Besten der Wissenschaft sogleich liefern möchte. Die Freunde der höhern Geodaesie würden es um so dankbarer erkennen, wenn die künftigen Bände des Memorial diese Wünsche erfüllten. als sie, bei den bisher erschienenen Bänden, die in anderer Beziehung so gehaltreich sind, am wenigsten berücksichtigt worden sind, und in den wenigen theoretischen Dissertationen und Hülfstabellen keine Entschädigung für den Mangel an \textit{Thatsachen} finden, welche doch das Depot in so reichem Maasse zu geben im Stande wäre.
\begin{center}\rule{.3\textwidth}{.3pt}\end{center}
%
\clearpage
\SourceLeaf{390}
\fancyhead[L]{\small VERSCHIEDENE AUFSÄTZE.}
\pdfbookmark[0]{Verschiedene Aufsätze.}{orig-verschiedene-aufsaetze}\hypertarget{orig-verschiedene-aufsaetze}{}\zlabel{orig-verschiedene-aufsaetze}
\pdfbookmark[1]{Bestimmung der grössten Ellipse. 1810.}{orig-groesste-ellipse-1810}
\begin{center}
{\Large VERSCHIEDENE AUFSÄTZE.}\par\bigskip
\rule{.85\textwidth}{.3pt}\par
v.\ \textsc{Zach}. Monatliche Correspondenz für Erd- und Himmelskunde. 1810 August.\par
\rule{.85\textwidth}{.3pt}\par\bigskip
BESTIMMUNG DER GRÖSSTEN ELLIPSE\par\medskip
WELCHE DIE VIER SEITEN EINES GEGEBNEN VIERECKS BERÜHRT.\par\bigskip
\rule{.15\textwidth}{.3pt}
\end{center}
\hspace*{\parindent}Die Lage aller Punkte in der Ebene, in welcher das Viereck liegt, bestimme ich durch Abscissen und Ordinaten, indem ich vorerst die Abscissen-Linie und den Anfangspunkt der Abscissen ganz nach Willkür annehme. Das Viereck bestimme ich nicht durch die Winkelpunkte, sondern durch die Punkte, wo jenes Seiten von den aus dem Anfangspunkte der Abscissen auf diese gefällten Perpendikeln geschnitten werden. Diese Perpendikel seien \(a,a^{\prime},a^{\prime\prime},a^{\prime\prime\prime}\), und ihre Neigungen gegen die Abscissen-Linie \(A,A^{\prime},A^{\prime\prime},A^{\prime\prime\prime}\), folglich die Coordinaten der erwähnten vier Durchschnittspunkte
\[
\begin{array}{ll}
a\cos A,&a\sin A\\
a^{\prime}\cos A^{\prime},&a^{\prime}\sin A^{\prime}\\
a^{\prime\prime}\cos A^{\prime\prime},&a^{\prime\prime}\sin A^{\prime\prime}\\
a^{\prime\prime\prime}\cos A^{\prime\prime\prime},&a^{\prime\prime\prime}\sin A^{\prime\prime\prime}
\end{array}
\]
%
\par
\SourceLeaf{391}%
Es sei ferner \(r\). der Abstand des Mittelpunkts der gesuchten Ellipse von dem Anfangspunkte der Abscissen, und \(\varphi\) die Neigung der von letzterm zu ersterm gezogenen geraden Linie gegen die Abscissen-Linie, oder \(r\cos\varphi,r\sin\varphi\) die Coordinaten des Mittelpunkts der Ellipse. Man findet hieraus leicht, dass das Perpendikel von diesem Mittelpunkte auf die erste Seite des Vierecks
\[
=a-r\cos(A-\varphi)
\]
sein werde; auf ähnliche Art werden die Perpendikel auf die drei andern Seiten ausgedrückt.

Bezeichnet man die halbe grosse Axe der Ellipse mit \(\alpha\), die halbe kleine Axe mit \(\beta\), die Neigung der letztern gegen die Abscissen-Linie mit \(\psi\), so ist offenbar \(A-\psi\) die Neigung des Perpendikels aus dem Mittelpunkte auf die erste Seite des Vierecks gegen die kleine Axe, welches, wenn jene die Ellipse berühren soll, nach bekannten Gründen durch
\[
\BareRoot{[\alpha\alpha\sin(A-\psi)^2+\beta\beta\cos(A-\psi)^2]}
\]
ausgedrückt wird. Man hat also die Gleichung
\[
a-r\cos(A-\varphi)=\BareRoot{[\alpha\alpha\sin(A-\psi)^2+\beta\beta\cos(A-\psi)^2]}
\]
und eben so drei andere ganz ähnliche, wenn man statt \(a\) und \(A\) die sich auf die andern Seiten beziehenden Zeichen substituirt. Schafft man also die Irrationalität weg, und setzt Kürze halber
\[
\begin{aligned}
rr-\alpha\alpha-\beta\beta&=t\\
\alpha\alpha-\beta\beta&=u
\end{aligned}
\]
so sind unsere vier Gleichungen
\begingroup\fontsize{10}{12}\selectfont
\[
\begin{array}{rl}
\mathrm{I.}&2aa+t-4ar\cos(A-\varphi)+rr\cos2(A-\varphi)-u\cos2(A-\psi)=0\\
\mathrm{II.}&2a^{\prime}a^{\prime}+t-4a^{\prime}r\cos(A^{\prime}-\varphi)+rr\cos2(A^{\prime}-\varphi)-u\cos2(A^{\prime}-\psi)=0\\
\mathrm{III.}&2a^{\prime\prime}a^{\prime\prime}+t-4a^{\prime\prime}r\cos(A^{\prime\prime}-\varphi)+rr\cos2(A^{\prime\prime}-\varphi)-u\cos2(A^{\prime\prime}-\psi)=0\\
\mathrm{IV.}&2a^{\prime\prime\prime}a^{\prime\prime\prime}+t-4a^{\prime\prime\prime}r\cos(A^{\prime\prime\prime}-\varphi)+rr\cos2(A^{\prime\prime\prime}-\varphi)-u\cos2(A^{\prime\prime\prime}-\psi)=0
\end{array}
\]
\endgroup
Multiplicirt man die erste Gleichung mit \(\sin2(A^{\prime\prime}-A^{\prime})\), die zweite mit \(\sin2(A-A^{\prime\prime})\), die dritte mit \(\sin2(A^{\prime}-A)\), und addirt die Producte, so wird (m.\,s.\ Art.\,78 meiner \textit{Theoria motus corporum coelestium})
%
\SourceLeaf{392}%
\[
\begin{aligned}
\mathrm{V.}\quad&2aa\sin2(A^{\prime\prime}-A^{\prime})+2a^{\prime}a^{\prime}\sin2(A-A^{\prime\prime})+2a^{\prime\prime}a^{\prime\prime}\sin2(A^{\prime}-A)\\
&\quad+t[\sin2(A^{\prime\prime}-A^{\prime})+\sin2(A-A^{\prime\prime})+\sin2(A^{\prime}-A)]\\
&\quad-4ar\cos(A-\varphi)\sin2(A^{\prime\prime}-A^{\prime})\\
&\quad-4a^{\prime}r\cos(A^{\prime}-\varphi)\sin2(A-A^{\prime\prime})\\
&\quad-4a^{\prime\prime}r\cos(A^{\prime\prime}-\varphi)\sin2(A^{\prime}-A)=0
\end{aligned}
\]
\par
Das Aggregat, worin hier \(t\) multiplicirt erscheint, kann auch durch
\[
4\sin(A^{\prime\prime}-A^{\prime})\sin(A^{\prime\prime}-A)\sin(A^{\prime}-A)
\]
ausgedrückt werden.

Behandelt man auf eine ähnliche Art die Gleichungen I, II, IV, so bekommt man eine ähnliche Gleichung VI, die sich von V nur durch die Vertauschung der Buchstaben \(a^{\prime\prime},A^{\prime\prime}\) gegen \(a^{\prime\prime\prime},A^{\prime\prime\prime}\) unterscheidet. Eliminirt man aus den beiden Gleichungen V und VI die Grösse \(t\), so sieht man leicht, dass daraus eine Gleichung von der Form
\[
\mathrm{VII.}\qquad B+Cr\cos\varphi+Dr\sin\varphi=0
\]
hervorgehen wird, wo \(B,C,D\) bekannte Grössen bedeuten. Man kann ihre Werthe leicht darstellen, wir werden indess bald zeigen, wie man dieser Entwickelung überhoben sein kann. Aus der Gleichung VII ist klar, dass der Mittelpunkt jeder die vier Seiten unsers Vierecks berührenden Ellipse in einer geraden Linie liegt, welche gegen die Abscissen-Linie unter einem Winkel, dessen Tangente \(=-\frac{C}{D}\), geneigt ist, und dass der Durchschnitts-Punkt die Abscisse \(-\frac{B}{C}\) hat. Die Lage dieser geraden Linie kann man aber viel leichter durch folgende Betrachtungen bestimmen. Eine Diagonale des Vierecks kann als eine verschwindende, die Seiten des Vierecks berührende Ellipse betrachtet werden, deren Mittelpunkt dann offenbar in der Mitte der Diagonale liegt. Hieraus folgt leicht, dass die obige gerade Linie, welche der geometrische Ort der Mittelpunkte aller die vier Seiten des Vierecks berührenden Ellipsen ist, keine andere sein könne, als die, welche die Halbirungspunkte der beiden Diagonalen verbindet, und welche demnach leicht gefunden werden kann. Hierüber füge ich noch zwei Bemerkungen hinzu:

1) Fielen beide Halbirungs-Punkte in Einen zusammen (in welchem Falle das Viereck ein Parallelogramm sein wird), so fällt freilich diese Bestimmung der
%
\SourceLeaf{393}%
geraden Linie weg; allein in diesem Fall ist leicht zu zeigen, dass nothwendig dieser gemeinschaftliche Halbirungspunkt zugleich der Mittelpunkt der Ellipse selbst sein wird.

2) Verlängert man zwei einander gegenüber liegende Seiten des Vierecks bis zu ihrem Durchschnitt und eben so die beiden andern, so darf man auch die zwischen diesen beiden Durchschnitts-Punkten enthaltene gerade Linie, als eine verschwindende die vier Seiten des Vierecks berührende Ellipse ansehen. Der Halbirungspunkt derselben muss also in eben der geraden Linie liegen, welche die Halbirungspunkte der beiden Diagonalen verbindet. Diese allgemeine Eigenschaft eines jeden Vierecks ist meines Wissens bisher noch nicht bemerkt; ich werde davon unten einen einfachen directen Beweis geben.

Um die Rechnungen noch mehr abzukürzen, will ich jetzt annehmen, dass man diese gerade Linie selbst zur Abscissen-Linie gewählt habe, und folglich \(\varphi=0\) sei. Der Anfangspunkt der Abscissen bleibt wie vorher willkürlich. Eben diese Bestimmung \(\varphi=0\) macht nun eine der vier Fundamental-Gleichungen entbehrlich, und wir haben also zur Bestimmung der vier unbekannten Grössen \(t,u,r,\psi\) theils die drei Gleichungen
\[
\begin{aligned}
2aa+t-4ar\cos A+rr\cos2A-u\cos2(A-\psi)&=0\\
2a^{\prime}a^{\prime}+t-4a^{\prime}r\cos A^{\prime}+rr\cos2A^{\prime}-u\cos2(A^{\prime}-\psi)&=0\\
2a^{\prime\prime}a^{\prime\prime}+t-4a^{\prime\prime}r\cos A^{\prime\prime}+rr\cos2A^{\prime\prime}-u\cos2(A^{\prime\prime}-\psi)&=0
\end{aligned}
\]
theils die Bedingung, dass der Inhalt der Ellipse, welchem offenbar das Product \(\alpha\beta\) proportional ist. und folglich auch \(4\alpha\alpha\beta\beta\) oder \((rr-t)^2-uu\) ein Maximum sein soll.

Setzt man Kürze halber \(rr-t=\theta\) und
\[
\begin{aligned}
b&=2(a-r\cos A)^2\\
b^{\prime}&=2(a^{\prime}-r\cos A^{\prime})^2\\
b^{\prime\prime}&=2(a^{\prime\prime}-r\cos A^{\prime\prime})^2
\end{aligned}
\]
so werden obige Gleichungen
\[
\begin{aligned}
\theta+u\cos2(A-\psi)&=b\\
\theta+u\cos2(A^{\prime}-\psi)&=b^{\prime}\\
\theta+u\cos2(A^{\prime\prime}-\psi)&=b^{\prime\prime}
\end{aligned}
\]
%
\SourceLeaf{394}%
woraus nach den gehörigen Entwickelungen leicht folgt
\[
\begin{aligned}
&4\theta\sin(A^{\prime\prime}-A^{\prime})\sin(A-A^{\prime\prime})\sin(A^{\prime}-A)\\
&\qquad=b\sin2(A^{\prime\prime}-A^{\prime})+b^{\prime}\sin2(A-A^{\prime\prime})+b^{\prime\prime}\sin2(A^{\prime}-A)
\end{aligned}
\]
\[
\begin{aligned}
&4uu\sin(A^{\prime\prime}-A^{\prime})^2\sin(A-A^{\prime\prime})^2\sin(A^{\prime}-A)^2\\
&\qquad=bb\sin(A^{\prime\prime}-A^{\prime})^2\\
&\qquad\quad+b^{\prime}b^{\prime}\sin(A-A^{\prime\prime})^2\\
&\qquad\quad+b^{\prime\prime}b^{\prime\prime}\sin(A^{\prime}-A)^2\\
&\qquad\quad+2b^{\prime}b^{\prime\prime}\cos(A^{\prime\prime}-A^{\prime})\sin(A-A^{\prime\prime})\sin(A^{\prime}-A)\\
&\qquad\quad+2bb^{\prime\prime}\sin(A^{\prime\prime}-A^{\prime})\cos(A-A^{\prime\prime})\sin(A^{\prime}-A)\\
&\qquad\quad+2bb^{\prime}\sin(A^{\prime\prime}-A^{\prime})\sin(A-A^{\prime\prime})\cos(A^{\prime}-A)
\end{aligned}
\]
und hieraus
\[
\begin{aligned}
&4(\theta\theta-uu)\sin(A^{\prime\prime}-A^{\prime})^2\sin(A-A^{\prime\prime})^2\sin(A^{\prime}-A)^2\\
&\qquad=-bb\sin(A^{\prime\prime}-A^{\prime})^4\\
&\qquad\quad-b^{\prime}b^{\prime}\sin(A-A^{\prime\prime})^4\\
&\qquad\quad-b^{\prime\prime}b^{\prime\prime}\sin(A^{\prime}-A)^4\\
&\qquad\quad+2b^{\prime}b^{\prime\prime}\sin(A-A^{\prime\prime})^2\sin(A^{\prime}-A)^2\\
&\qquad\quad+2bb^{\prime\prime}\sin(A^{\prime\prime}-A^{\prime})^2\sin(A^{\prime}-A)^2\\
&\qquad\quad+2bb^{\prime}\sin(A^{\prime\prime}-A^{\prime})^2\sin(A^{\prime\prime}-A)^2
\end{aligned}
\]
\par
Ich habe diese Formeln hierher gesetzt, weil sie auch in andern Fällen zuweilen mit Nutzen zu gebrauchen sind. Man sieht leicht, dass das, was auf der rechten Seite steht, das Product aus dem vier Factoren sei.
\[
\begin{array}{l}
+\BareRoot{b}.\sin(A^{\prime\prime}-A^{\prime})+\BareRoot{b^{\prime}}.\sin(A-A^{\prime\prime})+\BareRoot{b^{\prime\prime}}.\sin(A^{\prime}-A)\\
-\BareRoot{b}.\sin(A^{\prime\prime}-A^{\prime})+\BareRoot{b^{\prime}}.\sin(A-A^{\prime\prime})+\BareRoot{b^{\prime\prime}}.\sin(A^{\prime}-A)\\
+\BareRoot{b}.\sin(A^{\prime\prime}-A^{\prime})-\BareRoot{b^{\prime}}.\sin(A-A^{\prime\prime})+\BareRoot{b^{\prime\prime}}.\sin(A^{\prime}-A)\\
+\BareRoot{b}.\sin(A^{\prime\prime}-A^{\prime})+\BareRoot{b^{\prime}}.\sin(A-A^{\prime\prime})-\BareRoot{b^{\prime\prime}}.\sin(A^{\prime}-A)
\end{array}
\]
\par
Substituirt man hier für \(b,b^{\prime},b^{\prime\prime}\) ihre Werthe und setzt Kürze halber
\[
a\sin(A^{\prime\prime}-A^{\prime})+a^{\prime}\sin(A-A^{\prime\prime})+a^{\prime\prime}\sin(A^{\prime}-A)=M
\]
so wird
\[
(\theta\theta-uu)\sin(A^{\prime\prime}-A^{\prime})^2\sin(A-A^{\prime\prime})^2\sin(A^{\prime}-A)^2
\]
gleich dem Producte aus den vier Factoren
%
\SourceLeaf{395}%
\[
\begin{array}{l}
M\\
M-2(a-r\cos A)\sin(A^{\prime\prime}-A^{\prime})\\
M-2(a^{\prime}-r\cos A^{\prime})\sin(A-A^{\prime\prime})\\
M-2(a^{\prime\prime}-r\cos A^{\prime\prime})\sin(A^{\prime}-A)
\end{array}
\]
Man hat also offenbar eine Gleichung von der Form
\[
\gamma+\delta r+\varepsilon rr+\zeta r^3=\theta\theta-uu=4\alpha\alpha\beta\beta
\]
wo \(\gamma,\delta,\varepsilon,\zeta\) gegebene Grössen sind, und dann wird \(r\) durch die Bedingung des Maximums offenbar aus folgender quadratischen Gleichung zu bestimmen sein
\[
\delta+2\varepsilon r+3\zeta rr=0
\]
\par
Noch leichter findet man die Coëfficienten dieser Gleichung durch folgende Betrachtung. Da das vierfache Product aus den Quadraten der halben grossen und der halben kleinen Axe einer jeden Ellipse, welche die vier Seiten des Vierecks berührt und deren Mittelpunkt zur Abscisse \(r\) hat, allgemein
\[
=\gamma+\delta r+\varepsilon rr+\zeta r^3
\]
wird, so muss dieser Ausdruck nothwendig \(=0\) werden, wenn man für \(r\) einen Werth substituirt, welcher einer der drei oben betrachteten verschwindenden Ellipsen entspricht. Diese drei Werthe sind die Abstände der beiden Halbirungspunkte der Diagonalen des Vierecks und des Halbirungspunktes der geraden Linie, welche die Durchschnitte der beiden Seiten-Paare des Vierecks verbinden, von dem Anfangspunkte der Abscissen. Ich bezeichne diese drei Punkte durch \(C,D,E\), und ihre Abscissen durch \(c,d,e\), so muss offenbar
\[
r^3+\tfrac{\varepsilon}{\zeta}rr+\tfrac{\delta}{\zeta}r+\tfrac{\gamma}{\zeta}
\]
mit dem Producte \((r-c)(r-d)(r-e)\) identisch sein; folglich ist die obige quadratische Gleichung
\[
3rr-2r(c+d+e)+cd+ce+de=0
\]
deren Wurzeln
\[
\tfrac{c+d+e}{3}+\tfrac13\BareRoot{(cc+dd+ee+cd+ce+de)}
\]
%
\SourceLeaf{396}%
und
\[
\tfrac{c+d+e}{3}-\tfrac13\BareRoot{(cc+dd+ee+cd+ce+de)}
\]
sind.

Die Wurzelgrösse \(\BareRoot{(cc+dd+ee+cd+ce+de)}\) lässt sich auch in die Form setzen
\[
\BareRoot{[(d-c)^2+(d-c)(e-d)+(e-d)^2]}
\]
sie ist folglich die dritte Seite eines Dreiecks, in welchem zwei Seiten \(d-c\) und \(e-d\) sind, und der eingeschlossene Winkel \(=120^{0}\). Beschreibt man also über \(CD\) ein gleichseitiges Dreieck, dessen Spitze \(F\), so ist \(EF\) jener Wurzelgrösse gleich, wonach sich also die beiden Werthe von \(r\) leicht construiren lassen. Man kann leicht zeigen, dass der eine dieser Werthe zwischen \(c\) und \(d\), der andere zwischen \(d\) und \(e\) fallen muss, und dass nur dem erstern der Mittelpunkt der grössten Ellipse wirklich entspricht; für den andern wird nemlich
\[
\gamma+\delta r+\varepsilon rr+\zeta r^3
\]
nicht ein grösstes, sondern ein kleinstes werden, oder vielmehr den grössten \textit{negativen} Werth erhalten, dem also nur ein imaginärer Werth von \(\alpha\beta\) entsprechen kann. Man sieht leicht, dass dieser sich auf eine Hyperbel beziehen muss.

Sobald übrigens der Mittelpunkt der verlangten Ellipse gefunden ist, hat die Bestimmung der übrigen unbekannten Grössen keine Schwierigkeit. Aus \(\theta\) und \(r\) findet man \(t\); aus \(t\) und \(u\) dann ferner \(\alpha\) und \(\beta\), und dann aus einer oder einigen der obigen Gleichungen \(\psi\). Dadurch sind also sowohl die Dimensionen der Ellipse, als ihre Lage vollkommen bestimmt.

Ich muss übrigens noch bemerken, dass das hier aufgelöste Problem mit dem neulich in der \textit{Monatl. Corresp.} aufgegebenen nicht ganz einerlei ist. Es gibt nemlich Fälle, wo die grösste \textit{innerhalb} eines Vierecks zu beschreibende Ellipse eine der vier Seiten des Vierecks nicht berührt. Die nähere Betrachtung dieser Fälle gehört aber hier nicht zu meiner Absicht.

\par\medskip\Needspace{4\baselineskip}
\pdfbookmark[2]{Directer Beweis des obigen Theorems die Vierecke betreffend.}{orig-ellipse-directer-beweis}
\begin{center}\textit{Directer Beweis des obigen Theorems die Vierecke betreffend.}\end{center}
\hspace*{\parindent}Es seien \(A,B,C,D\) die vier Winkelpunkte des Vierecks; \(E\) der Durchschnitt von \(AB\) und \(DC\); \(F\) der Durchschnitt von \(BC\) und \(AD\); \(G,H\) und \(I\)
%
\SourceLeaf{397}%
in der Mitte von \(AC,BD\) und \(EF\). Die Coordinaten dieser neun Punkte, Abscissen-Linie und Anfangspunkt ganz willkürlich gewählt, bezeichne ich mit \(a,a^{\prime}\quad b,b^{\prime}\quad c,c^{\prime}\quad d,d^{\prime}\) u.\,s.\,w. Da nun die drei Punkte \(A,B,E\) in einer geraden Linie liegen, so findet zwischen ihren Coordinaten folgende Bedingungsgleichung statt:
\[
a(e^{\prime}-b^{\prime})+b(a^{\prime}-e^{\prime})+e(b^{\prime}-a^{\prime})=0
\]
und eben so hat man, da \(ADF,BCF,DCE\) gerade Linien sind
\[
\begin{aligned}
a(f^{\prime}-d^{\prime})+d(a^{\prime}-f^{\prime})+f(d^{\prime}-a^{\prime})&=0\\
b(c^{\prime}-f^{\prime})+c(f^{\prime}-b^{\prime})+f(b^{\prime}-c^{\prime})&=0\\
c(e^{\prime}-d^{\prime})+d(c^{\prime}-e^{\prime})+e(d^{\prime}-e^{\prime})&=0
\end{aligned}
\]
Addirt man diese vier Gleichungen zusammen, so erhält man
\[
(a+c)(e^{\prime}+f^{\prime}-b^{\prime}-d^{\prime})+(b+d)(a^{\prime}+c^{\prime}-e^{\prime}-f^{\prime})+(e+f)(b^{\prime}+d^{\prime}-a^{\prime}-c^{\prime})=0
\]
oder da offenbar
\[
\begin{array}{lll}
\tfrac12(a+c)=g,&\tfrac12(b+d)=h,&\tfrac12(e+f)=i\\
\tfrac12(a^{\prime}+c^{\prime})=g^{\prime},&\tfrac12(b^{\prime}+d^{\prime})=h^{\prime},&\tfrac12(e^{\prime}+f^{\prime})=i^{\prime}
\end{array}
\]
ist,
\[
g(i^{\prime}-h^{\prime})+h(g^{\prime}-i^{\prime})+i(h^{\prime}-g^{\prime})=0
\]
welches die Bedingungs-Gleichung ist, dass \(G,H,I\) in Einer geraden Linie liegen.
\par\bigskip\centerline{\rule{.25\textwidth}{.3pt}}
%
\clearpage
\SourceLeaf{398}
\fancyhead[L]{\small ZUSÄTZE ZUR GEOMETRIE DER STELLUNG.}
\pdfbookmark[1]{Zusätze zur Geometrie der Stellung von Carnot. 1810.}{orig-carnot-zusaetze}
\begin{center}
{\Large ZUSÄTZE.}\par\bigskip
ZUR GEOMETRIE DER STELLUNG VON CARNOT\par\bigskip
ÜBERSETZT VON SCHUMACHER.\quad 1810.\par\bigskip
\rule{.1\textwidth}{.3pt}
\end{center}
\par\medskip\Needspace{5\baselineskip}
\pdfbookmark[2]{I.}{orig-carnot-zusatz-i}
\centerline{\textbf{I.}}\nobreak\smallskip
\{Folgende analytische Behandlung der merkwürdigen Punkte eines Dreiecks verdanke ich der Güte des Herrn Professor \textsc{Gauss}. \textsc{Schumacher}.\}

Es seien \(A,A^{\prime},A^{\prime\prime}\) die drei Winkelpunkte eines Dreiecks und deren Coordinaten respective
\[
\begin{array}{ll}
x,&y\\x^{\prime},&y^{\prime}\\x^{\prime\prime},&y^{\prime\prime}
\end{array}
\]
\par
Die Coordinaten der Punkte \(B,B^{\prime},B^{\prime\prime}\), welche die Seiten \(A^{\prime}A^{\prime\prime},A^{\prime\prime}A,AA^{\prime}\) halbiren, werden offenbar sein
\[
\begin{array}{ll}
\tfrac12(x^{\prime}+x^{\prime\prime}),&\tfrac12(y^{\prime}+y^{\prime\prime})\\
\tfrac12(x^{\prime\prime}+x),&\tfrac12(y^{\prime\prime}+y)\\
\tfrac12(x+x^{\prime}),&\tfrac12(y+y^{\prime})
\end{array}
\]
\par
Man nehme auf den Linien \(AB,A^{\prime}B^{\prime},A^{\prime\prime}B^{\prime\prime}\) (vorwärts oder rückwärts verlängert, wenn es nöthig ist), von \(A,A^{\prime},A^{\prime\prime}\) ab gezählt, Stücke, welche jenen respective proportional sind, und sich dazu wie \(n:1\) verhalten. Falls man die Stücke rückwärts nimmt, hat man \(n\) als negativ anzusehen. Dieser Stücke Endpunkte heissen \(C,C^{\prime},C^{\prime\prime}\), so sind ihre Coordinaten
%
\SourceLeaf{399}%
\[
\begin{array}{ll}
x+n\tfrac12(x^{\prime}+x^{\prime\prime}-2x),&y+n\tfrac12(y^{\prime}+y^{\prime\prime}-2y)\\
x^{\prime}+n\tfrac12(x^{\prime\prime}+x-2x^{\prime}),&y^{\prime}+n\tfrac12(y^{\prime\prime}+y-2y^{\prime})\\
x^{\prime\prime}+n\tfrac12(x+x^{\prime}-2x^{\prime\prime}),&y^{\prime\prime}+n\tfrac12(y+y^{\prime}-2y^{\prime\prime})
\end{array}
\]
oder wenn man
\[
\begin{aligned}1-n&=\alpha\\\tfrac12n&=\beta\end{aligned}
\]
setzt
\[
\begin{array}{ll}
\alpha x+\beta(x^{\prime}+x^{\prime\prime}),&\alpha y+\beta(y^{\prime}+y^{\prime\prime})\\
\alpha x^{\prime}+\beta(x^{\prime\prime}+x),&\alpha y^{\prime}+\beta(y^{\prime\prime}+y)\\
\alpha x^{\prime\prime}+\beta(x+x^{\prime}),&\alpha y^{\prime\prime}+\beta(y+y^{\prime})
\end{array}
\]
\par
Von den Punkten \(C,C^{\prime},C^{\prime\prime}\) werden Perpendikel auf \(A^{\prime}A^{\prime\prime},A^{\prime\prime}A,AA^{\prime}\), gefällt, man sucht die Lage der drei Durchschnittspunkte dieser Perpendikel. Es seien die Coordinaten des Durchschnittspunktes der beiden letzten Perpendikel
\[
\xi,\quad\eta
\]
welche man mit Hülfe des folgenden Lehrsatzes bestimmen wird.

Wenn
\[
\begin{array}{ll}
a,&b\\a^{\prime},&b^{\prime}\\a^{\prime\prime},&b^{\prime\prime}\\a^{\prime\prime\prime},&b^{\prime\prime\prime}
\end{array}
\]
die Coordinaten von vier Punkten sind, und die geraden Linien durch den ersten und zweiten Punkt auf der Linie durch den dritten und vierten senkrecht sind, so hat man
\[
\begin{aligned}
\tfrac{b^{\prime}-b}{a^{\prime}-a}&=\text{tang. der Neigung der ersten Linie gegen die Abscissenlinie}\\
\tfrac{b^{\prime\prime\prime}-b^{\prime\prime}}{a^{\prime\prime\prime}-a^{\prime\prime}}&=\text{tang. der Neigung der zweiten Linie gegen die Abscissenlinie}
\end{aligned}
\]
und folglich, da die eine Neigung um \(90^{0}\) grösser ist als die andere, das Product der beiden Tangenten \(=-1\), also
\[
\tfrac{b^{\prime}-b}{a^{\prime}-a}.\tfrac{b^{\prime\prime\prime}-b^{\prime\prime}}{a^{\prime\prime\prime}-a^{\prime\prime}}=-1
\]
In unserm Falle hat man also
%
\SourceLeaf{400}%
\[
\begin{aligned}
\tfrac{\alpha y^{\prime}+\beta(y^{\prime\prime}+y)-\eta}{\alpha x^{\prime}+\beta(x^{\prime\prime}+x)-\xi}.\tfrac{y^{\prime\prime}-y}{x^{\prime\prime}-x}&=-1\\
\tfrac{\alpha y^{\prime\prime}+\beta(y+y^{\prime})-\eta}{\alpha x^{\prime\prime}+\beta(x+x^{\prime})-\xi}.\tfrac{y-y^{\prime}}{x-x^{\prime}}&=-1
\end{aligned}
\]
Hieraus folgt leicht durch Elimination
\[
\begin{aligned}
\xi&=\tfrac{(y-y^{\prime})(y^{\prime}-y^{\prime\prime})(y^{\prime\prime}-y)(\alpha-\beta)}{y(x^{\prime\prime}-x^{\prime})+y^{\prime}(x-x^{\prime\prime})+y^{\prime\prime}(x^{\prime}-x)}\\
&\quad+\alpha.\tfrac{xy(x^{\prime\prime}-x^{\prime})+x^{\prime}y^{\prime}(x-x^{\prime\prime})+x^{\prime\prime}y^{\prime\prime}(x^{\prime}-x)}{y(x^{\prime\prime}-x^{\prime})+y^{\prime}(x-x^{\prime\prime})+y^{\prime\prime}(x^{\prime}-x)}\\
&\quad+\beta.\tfrac{y(x^{\prime\prime}x^{\prime\prime}-x^{\prime}x^{\prime})+y^{\prime}(xx-x^{\prime\prime}x^{\prime\prime})+y^{\prime\prime}(x^{\prime}x^{\prime}-xx)}{y(x^{\prime\prime}-x^{\prime})+y^{\prime}(x-x^{\prime\prime})+y^{\prime\prime}(x^{\prime}-x)}
\end{aligned}
\]
\par
Der Werth von \(\eta\) folgt aus dem Werthe von \(\xi\), wenn man in diesem alle \(x,x^{\prime},x^{\prime\prime}\) mit den entsprechenden \(y,y^{\prime},y^{\prime\prime}\) vertauscht, wie man auch a priori leicht voraus sehen kann.

Die Coordinaten des Durchschnitts des ersten und letzten Perpendikels folgen, wie man leicht sieht, aus \(\xi\) und \(\eta\), wenn man \(x\) mit \(x^{\prime}\), und \(y\) mit \(y^{\prime}\) vertauscht, da aber dadurch \(\xi\) und \(\eta\) ihre Werthe nicht ändern, indem in beiden offenbar die Coordinaten der Punkte \(A,A^{\prime},A^{\prime\prime}\) auf gleiche Art entriren, so ist klar, dass dieser zweite Durchschnittspunkt mit dem ersten zusammenfällt, und eben deshalb fällt der dritte Durchschnittspunkt mit den beiden ersten von selbst gleichfalls zusammen.

Für den Schwerpunkt ist übrigens offenbar
\[
n=\tfrac23
\]
also
\[
\alpha=\beta=\tfrac13
\]
und daher
\[
\begin{aligned}\xi&=\tfrac13(x+x^{\prime}+x^{\prime\prime})\\\eta&=\tfrac13(y+y^{\prime}+y^{\prime\prime})\end{aligned}
\]
\par
Für den Mittelpunkt des umschriebenen Kreises ist
\[
n=1
\]
also
\[
\alpha=0,\quad\beta=\tfrac12
\]
\par
Für den Durchschnittspunkt des Perpendikels aus \(A\) u.\,s.\,w. selbst ist
\[
n=0
\]
%
\SourceLeaf{401}%
oder
\[
\alpha=1,\quad\beta=0
\]
\par
Der Nenner in dem Werthe von \(\xi,\eta\) ist der doppelte Inhalt des Dreiecks.

\par\medskip\Needspace{5\baselineskip}
\pdfbookmark[2]{II.}{orig-carnot-zusatz-ii}
\centerline{\textbf{II.}}\nobreak\smallskip
Dass die Perpendikel in einem Dreiecke, aus den Spitzen auf die gegenüberstehenden Seiten sich in einem Punkte schneiden, kann man sehr einfach so zeigen.

\begingroup\rightskip=0pt plus 1em
Das gegebene Dreieck sei \(BDF\), und die erwähnten Perpendikel \(\overline{BI},\overline{DG},\overline{FH}\).\par
\endgroup

Man ziehe durch jedem Scheitelpunkt des Dreiecks Parallelen mit der gegenüberstehenden Seite, die sich in den Punkten \(A,C,E\), schneiden, es steht folglich \(\overline{FH}\) auch auf \(\overline{AE}\), \(\overline{GD}\) auf \(\overline{CE}\), \(\overline{BI}\) auf \(\overline{AC}\) senkrecht, und zwar ist
\[
\begin{aligned}\overline{AB}&=\overline{BC}\\\overline{ED}&=\overline{DC}\\\overline{AF}&=\overline{FE}\end{aligned}
\]
Beschreibt man nun um das Dreieck \(ACE\) einen Kreis, so liegt sein Mittelpunkt sowohl in \(\overline{BI}\), als in \(\overline{DG}\), als in \(\overline{FH}\), diese drei Linien müssen sich also in einem Punkte schneiden.

\textsc{Puissant} gibt in seinem Recueil des propositions de Géométrie einen zierlichen analytischen Beweis, und fügt einen geometrischen bei, der nicht dasselbe Verdienst hat.

\par\medskip\Needspace{5\baselineskip}
\pdfbookmark[2]{Erste handschriftliche Bemerkung.}{orig-carnot-handschriftlich-i}
\begin{center}[\textit{Erste handschriftliche Bemerkung.}]\end{center}
\hspace*{\parindent}Sind \(\alpha,\beta,\gamma\) die complexen Zahlen, die sich in natürlicher Ordnung auf die drei Winkelpunkte eines Dreiecks beziehen; \(A,B,C\) die drei Winkel, \(u\) die complexe Zahl für den Mittelpunkt des [umschriebenen] Kreises, so hat man
\[
\begin{aligned}
2u&=\alpha+\beta+(\beta-\alpha)\operatorname{cotg}C.i=\alpha(1-i\operatorname{cotg}C)+\beta(1+i\operatorname{cotg}C)\\
&\hphantom{=\alpha+\beta+(\beta-\alpha)\operatorname{cotg}C.i}=\beta(1-i\operatorname{cotg}A)+\gamma(1+i\operatorname{cotg}A)\\
&\hphantom{=\alpha+\beta+(\beta-\alpha)\operatorname{cotg}C.i}=\gamma(1-i\operatorname{cotg}B)+\alpha(1+i\operatorname{cotg}B)
\end{aligned}
\]
%
\SourceLeaf{402}%
\par
Ist \(t\) die complexe Zahl für den Schwerpunkt, so ist \(3t=\alpha+\beta+\gamma\), also
\[
\begin{aligned}
3t-2u&=\alpha+(\beta-\gamma)\operatorname{cotg}A.i\\
&=\beta+(\gamma-\alpha)\operatorname{cotg}B.i\\
&=\gamma+(\alpha-\beta)\operatorname{cotg}C.i
\end{aligned}
\]
\par
Dies \(3t-2u\) ist die complexe Zahl für den Punkt, wo die drei Perpendikel aus den Winkelpunkten auf die gegenüber liegenden Seiten einander schneiden.

Daraus also durch Subtraction
\[
\begin{aligned}
0&=\alpha-\beta+\{\alpha\operatorname{cotg}B+\beta\operatorname{cotg}A-\gamma(\operatorname{cotg}A+\operatorname{cotg}B)\}.i\\
0&=\beta-\gamma+\{\beta\operatorname{cotg}C+\gamma\operatorname{cotg}B-\alpha(\operatorname{cotg}B+\operatorname{cotg}C)\}.i\\
0&=\gamma-\alpha+\{\gamma\operatorname{cotg}A+\alpha\operatorname{cotg}C-\beta(\operatorname{cotg}C+\operatorname{cotg}A)\}.i
\end{aligned}
\]
\par\medskip\Needspace{5\baselineskip}
\pdfbookmark[2]{Zweite handschriftliche Bemerkung.}{orig-carnot-handschriftlich-ii}
\begin{center}[\textit{Zweite handschriftliche Bemerkung.}]\end{center}
\hspace*{\parindent}Sind \(a,b,c,d\) vier Punkte im Umfange eines Kreises vom Halbmesser \(1\), und zugleich die complexen Zahlen, die diesen Punkten entsprechen [wobei die dem Mittelpunkte entsprechende complexe Zahl gleich \(0\) angenommen wird], \(p,q,r\) die Durchschnittspunkte der Geraden \(\tfrac{ab}{cd},\tfrac{ac}{bd},\tfrac{ad}{bc}\), endlich \(p^*\) die Mitte der Kreissehne, an deren Endpunkten Tangenten sich in \(p\) schneiden, und ebenso \(q^*,r^*\), so hat man, indem accentuirte Buchstaben sich immer auf die resp. Adjuncten beziehen,
\[
\begin{aligned}
p&=\frac{abc+abd-acd-bcd}{ab-cd}=a-\frac{b(a-c)(a-d)}{ab-cd}\\
q&=\frac{abc+acd-abd-bcd}{ac-bd}=a-\frac{c(a-b)(a-d)}{ac-bd}\\
r&=\frac{acd+abd-abc-bcd}{ad-bc}=a-\frac{d(a-b)(a-c)}{ad-bc}
\end{aligned}
\]
\[
p-q=(a-d)(b-c)\frac{abd+acd-abc-bcd}{(ab-cd)(ac-bd)}=\frac{(a-d)(b-c)(ad-bc)r}{(ab-cd)(ac-bd}
\]
\[
p^*=\frac1{p^{\prime}}=\frac{ab-cd}{a+b-c-d}=a-\frac{(a-c)(a-d)}{a+b-c-d}
\]
\[
p^*-q=\frac{(a-d)(b-c)(ad-bc)}{(ac-bd)(a+b-c-d)}=p^*.\frac{(a-d)(b-c)(ad-bc)}{(ab-cd)(ac-bd)}=p^*\frac{p-q}{r}
\]
oder \(p^*(q+r-p)=qr\), ebenso \(q^*(p+r-q)=pr\), und \(r^*(p+q-r)=pq\)
%
\SourceLeaf{403}%
\[
\left.\begin{aligned}
\frac{r-q}{p^*-q}&=\frac{(a-b)(d-c)(ab-cd)^2}{(a-d)(b-c)(ad-bc)^2}.pp^{\prime}\\
\frac{r-q}{p^*-r}&=\frac{(a-b)(d-c)(ab-cd)^2}{(a-c)(b-d)(ac-bd)^2}.pp^{\prime}\\
\frac{p^*-r}{p^*-q}&=\frac{(a-c)(b-d)(ac-bd)^2}{(a-d)(b-c)(ad-bc)^2}
\end{aligned}\right\}\ \text{sind reelle Zahlen}
\]
oder \(p^*,q,r\) liegen in einer geraden Linie normal gegen \(0p^*p\)
\par\medskip\Needspace{5\baselineskip}
\pdfbookmark[2]{V.}{orig-carnot-zusatz-v}
\centerline{\textbf{V.}}\nobreak\smallskip
\{In einem gegebenen Kreise ein Vieleck zu beschreiben, dessen Seiten durch eben so viel gegebene Punkte gehen. \textsc{Schumacher}.\}

Es sei der Halbmesser des Kreises, \(r\), die Coordinaten der Winkelpunkte des Polygons
\[
\begin{array}{llll}
r\cos\varphi,&r\cos\varphi^{\prime},&r\cos\varphi^{\prime\prime}&\text{etc.}\\
r\sin\varphi,&r\sin\varphi^{\prime},&r\sin\varphi^{\prime\prime}&\text{etc.}
\end{array}
\]
endlich die Coordinaten der gegebenen Punkte, durch welche die verlängerten Seiten des Polygons gehn, (welche respective den ersten und zweiten Winkelpunkt, den zweiten und dritten u.\,s.\,w. verbinden)
\[
\begin{array}{llll}
a\cos A,&a^{\prime}\cos A^{\prime},&a^{\prime\prime}\cos A^{\prime\prime}&\text{etc.}\\
a\sin A,&a^{\prime}\sin A^{\prime},&a^{\prime\prime}\sin A^{\prime\prime}&\text{etc.}
\end{array}
\]
\par
Dann ist nach dem Grundsatze, dass, wenn drei Punkte, deren Coordinaten \(x,y;\ x^{\prime},y^{\prime};\ x^{\prime\prime},y^{\prime\prime}\) sind, in einer geraden Linie liegen, die Bedingungsgleichung
\[
xy^{\prime}+x^{\prime}y^{\prime\prime}+x^{\prime\prime}y-x^{\prime}y-x^{\prime\prime}y^{\prime}-xy^{\prime\prime}=0
\]
Statt hat,
\[
\left.\begin{aligned}
rr\cos\varphi\sin\varphi^{\prime}+ra\cos\varphi^{\prime}\sin A+ar\cos A\sin\varphi\\
-rr\cos\varphi^{\prime}\sin\varphi-ar\cos A\sin\varphi^{\prime}-ra\cos\varphi\sin A
\end{aligned}\right\}=0
\]
oder
\[
r\sin(\varphi^{\prime}-\varphi)-a\sin(\varphi^{\prime}-A)+a\sin(\varphi-A)=0
\]
oder
\[
r\cos\tfrac12(\varphi^{\prime}-\varphi)=a\cos\tfrac12(\varphi^{\prime}+\varphi-2A)
\]
%
\SourceLeaf{404}%
\par
Entwickelt man diese beiden Cosinus, dividirt dann mit \(\cos\tfrac12\varphi\cos\tfrac12\varphi^{\prime}\), und bezeichnet \(\operatorname{tang}\tfrac12\varphi\) .mit \(t\), \(\operatorname{tang}\tfrac12\varphi^{\prime}\) mit \(t^{\prime}\),
\[
\text{und}\quad\frac{a\sin A}{r-a\cos A}=\alpha,\quad\frac{r+a\cos A}{r-a\cos A}=\beta,\quad\text{so wird}
\]
\[
\text{I.}\qquad t=\tfrac{1-\alpha t^{\prime}}{\alpha-\beta t^{\prime}}
\]
\par
Ganz auf ähnliche Art wird, wenn man
\[
\operatorname{tang}\tfrac12\varphi^{\prime\prime}=t^{\prime\prime}\quad\frac{a^{\prime}\sin A^{\prime}}{r^{\prime}-a^{\prime}\cos A^{\prime}}=\alpha^{\prime},\quad\frac{r+a^{\prime}\cos A^{\prime}}{r-a^{\prime}\cos A^{\prime}}=\beta^{\prime}
\]
setzt,
\[
\text{II.}\qquad t^{\prime}=\tfrac{1-\alpha^{\prime}t^{\prime\prime}}{\alpha^{\prime}-\beta^{\prime}t^{\prime\prime}}\ \text{u.\,s.\,w.}
\]
\par
Man sieht hieraus, dass man so viele Gleichungen erhält, als das Polygon Seiten hat, und dass man durch Verbindung derselben zuletzt auf eine quadratische Gleichung für \(t\) kommt.
\par\medskip\Needspace{5\baselineskip}
\pdfbookmark[2]{VI.}{orig-carnot-zusatz-vi}
\centerline{\textbf{VI.}}\nobreak\smallskip
\textsc{Aufgabe}. Es sind drei Kreise der Lage und Grösse nach gegeben, man soll einen vierten beschreiben, der sie alle berührt.

\textit{Auflösung}. Man lege durch den Mittelpunkt des einen Kreises die senkrechten Axen, und nenne die Abstände von diesen Linien
\[
\begin{array}{rl}
\text{des Mittelpunkts des zweiten Kreises}\quad .\ .\ .\ .\ .&a,\quad b\\
\text{des dritten Kreises}\quad .\ .\ .\ .\ .&a^{\prime},\quad b^{\prime}\\
\text{des gesuchten}\quad .\ .\ .\ .\ .&x,\quad y
\end{array}
\]
\par
Die Entfernung des Mittelpunkts des ersten Kreises, vom Mittelpunkte des gesuchten heisse \(=z\), so ist
\begin{list}{}{\setlength{\leftmargin}{3em}\setlength{\labelwidth}{2.5em}\setlength{\labelsep}{.5em}}
\item[\(z-c\)] die Entfernung des Mittelpunkts des zweiten vom Mittelpunkte des gesuchten,
\item[\(z-c^{\prime}\)] die Entfernung des Mittelpunkts des dritten vom Mittelpunkte des gesuchten;
\end{list}
%
\SourceLeaf{405}%
wo \(c\) den Unterschied der Halbmesser des ersten und zweiten, und \(c^{\prime}\) den Unterschied der Halbmesser des ersten und dritten Kreises bedeutet.

Wir haben folgende Gleichungen:
\[
\begin{aligned}
xx+yy&=zz\\
(x-a)^2+(y-b)^2&=(z-c)^2\\
(x-a^{\prime})^2+(y-b^{\prime})^2&=(z-c^{\prime})^2
\end{aligned}
\]
Setzt man
\[
\begin{aligned}x&=z\cos\varphi\\y&=z\sin\varphi\end{aligned}
\]
so erhält man aus den vorigen Gleichungen
\[
\begin{aligned}
aa+bb-cc&=2az\cos\varphi+2bz\sin\varphi-2cz\\
a^{\prime}a^{\prime}+b^{\prime}b^{\prime}-c^{\prime}c^{\prime}&=2a^{\prime}z\cos\varphi+2b^{\prime}z\sin\varphi-2c^{\prime}z
\end{aligned}
\]
Dividirt man die erste Gleichung mit \(a\cos\varphi+b\sin\varphi-c\), die zweite mit \(a^{\prime}\cos\varphi+b^{\prime}\sin\varphi-c^{\prime}\), und zieht sie dann von einander ab, so erhält man
\[
\frac{a^{\prime}a^{\prime}+b^{\prime}b^{\prime}-c^{\prime}c^{\prime}}{a^{\prime}\cos\varphi+b^{\prime}\sin\varphi-c^{\prime}}-\frac{aa+bb-cc}{a\cos\varphi+b\sin\varphi-c}=0
\]
oder wenn wir bezeichnen
\[
\begin{aligned}a^{\prime}a^{\prime}+b^{\prime}b^{\prime}-c^{\prime}c^{\prime}&=A^{\prime}\\aa+bb-cc&=A\end{aligned}
\]
\[
(A^{\prime}a-Aa^{\prime})\cos\varphi+(A^{\prime}b-Ab^{\prime})\sin\varphi=A^{\prime}c-Ac^{\prime}
\]
Setzen wir nun
\[
\begin{aligned}A^{\prime}a-Aa^{\prime}&=R\cos M\\A^{\prime}b-Ab^{\prime}&=R\sin M\\A^{\prime}c-Ac^{\prime}&=N\end{aligned}
\]
so verwandelt sich unsere Gleichung in
\[
R\cos(\varphi-M)=N
\]
worin ausser \(\varphi\) alles gegeben ist. Man erhält daraus zwei Werthe für \(\varphi\), unter denen man nach der Art, wie der gesuchte Kreis berühren soll, zu wählen hat.
%
\SourceLeaf{406}%
\par\medskip\Needspace{6\baselineskip}
\pdfbookmark[2]{VII.}{orig-carnot-zusatz-vii}
\centerline{\textbf{VII.}}\nobreak\smallskip
\begin{center}\textit{Entwickelung der Grundformeln der sphärischen Trigonometrie.}\end{center}
\hspace*{\parindent}Sind \(a,b,c\) die Seiten: \(A,B,C\) die gegenüberstehenden Winkel eines sphärischen Dreiecks, so ist
\[
\cos a=\cos b.\cos c+\sin b.\sin c.\cos A
\]
wie \textsc{Lagrange} für den Fall, dass sowohl \(b\) als \(c\) kleiner wie \(90^{0}\), elegant bewiesen hat. Indessen lässt sich der Beweis leicht auf alle andere Fälle ausdehnen.

Es können folgende Fälle eintreten:
\[
\text{I.}\quad .\ .\ .\ .\ .\ .\qquad b<90^{0},\quad c<90^{0}
\]
\par
Hier gilt der Beweis unmittelbar.
\[
\text{II.}\quad .\ .\ .\ .\ .\ .\qquad b>90^{0},\quad c>90^{0}
\]
\par
Man verlängere die Seiten \(b\) und \(c\) über die Punkte \(B\) und \(C\) hinaus bis zum Durchschnitte \(A^{\prime}\), und bestimme den Werth von \(a\) aus der Betrachtung des Dreiecks \(A^{\prime}BC\).
\[
\text{III.}\quad .\ .\ .\ .\ .\ .\qquad b>90^{0},\quad c<90^{0}
\]
\par
Man verlängere die Seiten \(b\) und \(a\) über die Punkte \(A\) und \(B\) hinaus bis zum Durchschnitte \(C^{\prime}\), in dem Dreieck \(C^{\prime}AB\) ist sodann aus Fall I
\[
\cos(180^{0}-a)=\cos c.\cos(180^{0}-b)+\sin c.\sin(180^{0}-b).\cos(180^{0}-A)
\]
welches mit der Grundformel identisch ist.

Mit diesem Falle ist \(b<90^{0}\) und \(c>90^{0}\) wesentlich einerlei.
\[
\text{IV.}\quad .\ .\ .\ .\ .\ .\qquad b=90^{0},\quad A=90^{0}
\]
\par
Hier ist \(C\) der Pol von \(AB\), also nothwendig auch \(a=90^{0}\). Folglich ist die Formel
\[
\cos a=\cos b.\cos c+\sin b.\sin c.\cos A
\]
von selbst evident. Mit diesem Falle ist \(c=90^{0},\ A=90^{0}\) wesentlich einerlei.
%
\SourceLeaf{407}%
\[
\text{V.}\quad .\ .\ .\ .\ .\ .\ .\qquad b=90^{0},\quad A\gtrless90^{0}
\]
\par
1) \(c=90^{0}\). Dann wird \(A\) der Pol von \(c\), also \(b=90^{0}\), und \(a=A\). Die Gleichung
\[
\cos a=\cos b.\cos c+\sin b.\sin c.\cos A
\]
ist von selbst evident.

2) \(c<90^{0}\). Hier wird \(c\) über \(B\) hinaus bis zur Länge von \(90^{0}\) fortgesetzt. Aus der Betrachtung des Dreiecks folgt dann
\[
\cos a=\cos(90^{0}-c).\cos A+\sin(90^{0}-c).\sin A.\cos90^{0}
\]
oder
\[
\cos a=\sin c.\cos A
\]
daher die Formel auch in diesem Falle richtig ist.

3) \(c>90^{0}\). Hier wird von \(c\) der Bogen \(90^{0}\) in dem Punkte \(R\) abgeschnitten, dann folgt aus Betrachtung des Dreiecks \(BRC\)
\[
\cos a=\cos(c-90^{0}).\cos A+\sin(c-90^{0}).\sin A.\cos90^{0}
\]
oder
\[
\cos a=\sin c.\cos A
\]
wie im vorigen Fall.

Die Fälle, wo \(b<90^{0}\) oder \(b>90^{0}\), und zugleich \(c=90^{0}\), sind mit den beiden vorigen wesentlich einerlei.

Zählt man also alle möglichen Fälle auf, so folgt der Beweis, wenn
\begin{center}
\begin{tabular}{ll}
Beide Seiten kleiner als \(90^{0}\)&aus I\\
Beide Seiten grösser als \(90^{0}\)&aus II\\
Eine grösser, die andere kleiner als \(90^{0}\)&aus III\\
Beide \(=90^{0}\)&aus IV und V.\,1.\\
Eine \(=90^{0}\), die andere kleiner&aus IV und V.\,2.\\
Eine \(=90^{0}\), die andere grösser&aus IV und V.\,3.
\end{tabular}
\end{center}
\hspace*{\parindent}Wir können also allgemein annehmen:
\[
\text{(A)}\quad .\ .\ .\ .\ .\quad\cos a=\cos b.\cos c+\sin b.\sin c.\cos A
\]
und ebenso
%
\SourceLeaf{408}%
\[
\text{(2)}\quad .\ .\ .\ .\ .\quad\cos b=\cos a.\cos c+\sin a.\sin c.\cos B
\]
dividirt man (A) mit \(\sin c\), und multiplicirt (2) mit \(\operatorname{cotg}c\), und addirt, so erhält man
\[
\frac{\cos a}{\sin c}=\frac{\cos a\cos c^2}{\sin c}+\sin b.\cos A+\sin a.\cos c.\cos B
\]
also
\[
\text{(3)}\quad .\ .\ .\quad\cos a.\sin c=\sin b.\cos A+\sin a.\cos c.\cos B
\]
ebenso
\[
\text{(4)}\quad .\ .\ .\quad\cos c.\sin a=\sin b.\cos C+\sin c.\cos a.\cos B
\]
\par
Multiplicirt man (4) mit \(\cos B\), und addirt (3)
\[
\text{(5)}\quad .\ .\quad\cos a.\sin c.\sin B^2=\sin b.\cos A+\sin b.\cos B.\cos C
\]
ebenso
\[
\text{(6)}\quad .\ .\quad\cos a.\sin b.\sin C^2=\sin c.\cos A+\sin c.\cos B.\cos C
\]
\par
Multiplicirt man (5) mit \(\frac{\sin c}{\cos a}\) und zieht davon (6) mit \(\frac{\sin b}{\cos a}\) multiplicirt ab, so erhalten wir
\[
\text{(7)}\quad .\ .\ .\ .\ .\quad\sin c^2.\sin B^2-\sin b^2.\sin C^2=0
\]
oder
\[
\text{(B)}\quad .\ .\ .\ .\ .\ .\quad\sin c.\sin B=\sin b.\sin C
\]
und wenn man (A,\,5) mit \(\sin b\) dividirt, und davon (B) mit \(\frac{\cos a\sin B}{\sin b}\) multiplicirt abzieht
\[
\text{(C)}\quad .\ .\ .\ .\quad\cos A=-\cos B.\cos C+\sin B.\sin C.\cos a
\]
endlich wenn man (A,\,4) mit \(\sin c\) dividirt, und (B) mit \(\frac{\operatorname{cotg}C}{\sin c}\) multiplicirt davon abzieht
\[
\text{(D)}\quad .\ .\ .\ .\quad\operatorname{cotg}c.\sin a-\operatorname{cotg}C.\sin B=\cos a.\cos B
\]
\par
Aus diesen vier Grundformeln folgen die sogenannten \textsc{Neper}schen Analogien, und die Abkürzungen, welche durch die Bedingung, dass das sphärische Dreieck rechtwinklig sein soll, angebracht werden können, von selbst.

\{Man vergleiche mit dieser Entwickelung die von \textsc{Lagrange} im sechsten Heft des \textit{Journal de l’Ecole Polytechnique}.\}
%
\SourceLeaf{409}%
\par\medskip\Needspace{6\baselineskip}
\pdfbookmark[2]{Handschriftliche Bemerkung über sphärische und ebene Dreiecke}{orig-carnot-handschriftlich-sphaerisch}
[Handschriftliche Bemerkung über die Zurückführung der Relationen zwischen den Elementen eines sphärischen Dreieckes auf die Relationen zwischen den Elementen ebener Dreiecke:]
\begin{center}\textit{Sphärisches Dreieck}\end{center}
\[
\begin{array}{cc}\text{Winkel}&\text{Seiten}\\ A&a\\B&b\\C&c\end{array}
\]
\Needspace{7\baselineskip}
\begin{center}\textit{Ebene Dreiecke}\end{center}
\[
\begin{array}{ll}
A&\sin\tfrac12a\\
90^{0}-\tfrac12A+\tfrac12B-\tfrac12C&\sin\tfrac12b\cos\tfrac12c\\
90^{0}-\tfrac12A-\tfrac12B+\tfrac12C&\sin\tfrac12c\cos\tfrac12b
\end{array}
\]
\[
\begin{array}{ll}
180^{0}-A&\cos\tfrac12a\\
\tfrac12A+\tfrac12B+\tfrac12C-90^{0}&\sin\tfrac12b\sin\tfrac12c\\
90^{0}+\tfrac12A-\tfrac12B-\tfrac12C&\cos\tfrac12b\cos\tfrac12c
\end{array}
\]
\[
\begin{array}{ll}
B&\sin\tfrac12b\\
90^{0}-\tfrac12A-\tfrac12B+\tfrac12C&\sin\tfrac12c\cos\tfrac12a\\
90^{0}+\tfrac12A-\tfrac12B-\tfrac12C&\sin\tfrac12a\cos\tfrac12c
\end{array}
\]
\[
\begin{array}{ll}
180^{0}-B&\cos\tfrac12b\\
\tfrac12A+\tfrac12B+\tfrac12C-90^{0}&\sin\tfrac12a\sin\tfrac12c\\
90^{0}-\tfrac12A+\tfrac12B-\tfrac12C&\cos\tfrac12a\cos\tfrac12c
\end{array}
\]
\[
\begin{array}{ll}
C&\sin\tfrac12c\\
90^{0}-\tfrac12A+\tfrac12B-\tfrac12C&\sin\tfrac12b\cos\tfrac12a\\
90^{0}+\tfrac12A-\tfrac12B-\tfrac12C&\sin\tfrac12a\cos\tfrac12b
\end{array}
\]
\[
\begin{array}{ll}
180^{0}-C&\cos\tfrac12c\\
\tfrac12A+\tfrac12B+\tfrac12C-90^{0}&\sin\tfrac12a\sin\tfrac12b\\
90^{0}-\tfrac12A-\tfrac12B+\tfrac12C&\cos\tfrac12a\cos\tfrac12b
\end{array}
\]
%
\SourceLeaf{410}%
\par
Man kann dieses auch durch folgende sechs Gleichungen ausdrücken:
\[
\begin{aligned}
\frac{\sin A}{\sin a}=\frac{\sin B}{\sin b}=\frac{\sin C}{\sin c}&=-\frac{\cos\tfrac12(A+B+C)}{2\sin\tfrac12a.\sin\tfrac12b.\sin\tfrac12c}\\
=\frac{\cos\tfrac12(-A+B+C)}{2\sin\tfrac12a.\cos\tfrac12b.\cos\tfrac12c}&=\frac{\cos\tfrac12(A-B+C)}{2\cos\tfrac12a.\sin\tfrac12b.\cos\tfrac12c}=\frac{\cos\tfrac12(A+B-C)}{2\cos\tfrac12a.\cos\tfrac12b.\sin\tfrac12c}
\end{aligned}
\]
oder durch folgende
\[
\begin{aligned}
\sin A\sin b\sin c&=\sin B\sin a\sin c=\sin C\sin a\sin b\\
&=-4\cos\tfrac12(+A+B+C).\cos\tfrac12a.\cos\tfrac12b.\cos\tfrac12c\\
&=4\cos\tfrac12(-A+B+C).\cos\tfrac12a.\sin\tfrac12b.\sin\tfrac12c\\
&=4\cos\tfrac12(+A-B+C).\sin\tfrac12a.\cos\tfrac12b.\sin\tfrac12c\\
&=4\cos\tfrac12(+A+B-C).\sin\tfrac12a.\sin\tfrac12b.\cos\tfrac12c
\end{aligned}
\]
Diese Grösse bedeutet den sechsfachen Inhalt der Pyramide, deren Ecken die drei Winkelpunkte des sphärischen Dreiecks und der Mittelpunkt der Kugel bilden, Halbmesser der Kugel \(=1\) gesetzt. Ferner ist diese Grösse
\[
=4\operatorname{cotang}r.\sin\tfrac12a.\sin\tfrac12b.\sin\tfrac12c
\]
wo \(r\) den sphärischen Halbmesser des um das Dreieck beschriebenen Kreises bedeutet. Auch ist dieselbe
\[
=4\cos r.\sin\alpha.\sin\tfrac12b.\sin\tfrac12c
\]
wo [\(2\alpha,2\beta,2\gamma\) die Winkel bedeuten, welche zwischen je zwei der nach den Eckpunkten \(A,B,C\) gezogenen sphärischen Halbmesser und gegenüber den Seiten \(a,b,c\) liegen, oder] \(\alpha,\beta,\gamma\) die Winkel des ebenen Dreiecks \(ABC\) sind, weil \(2\sin\tfrac12a,\ 2\sin\tfrac12b,\ 2\sin\tfrac12c\) dessen Seiten, mithin \(4\sin\alpha.\sin\tfrac12b.\sin\tfrac12c\) dessen doppelter Inhalt; während dasselbe zugleich als Grundfläche obiger Pyramide mit Höhe \(\cos r\) betrachtet werden kann, woraus die Richtigkeit von selbst erhellt. [Aus der obigen sechsfachen Gleichung leitet \textsc{Gauss} an einer andern Stelle die von ihm so vielfach angewandten Formeln her:]
\[
\begin{aligned}
\cos\tfrac12A.\sin\tfrac12(b-c)&=\sin\tfrac12(B-C).\sin\tfrac12a\\
\sin\tfrac12A.\sin\tfrac12(b+c)&=\cos\tfrac12(B-C).\sin\tfrac12a\\
\cos\tfrac12A.\cos\tfrac12(b-c)&=\sin\tfrac12(B+C).\cos\tfrac12a\\
\sin\tfrac12A.\cos\tfrac12(b+c)&=\cos\tfrac12(B+C).\cos\tfrac12a
\end{aligned}
\]
%
\clearpage
\SourceLeaf{411}%
\fancyhead[L]{\small VERSCHIEDENE AUFSÄTZE.}
\pdfbookmark[1]{Auflösung einer geometrischen Aufgabe.}{orig-aufloesung-geometrische-1823}
\begin{center}
\rule{.8\textwidth}{.4pt}\\[4pt]
Astronomische Nachrichten. Nr. 42. 1823 November.\\[4pt]
\rule{.8\textwidth}{.4pt}\\[12pt]
\textit{Auflösung einer geometrischen Aufgabe.}
\end{center}
\hspace*{\parindent}\{In des Herrn Professors \textsc{Möbius} Beschreibung der Leipziger Sternwarte kommt S.\,61 eine kleine geometrische Aufgabe vor, nemlich:
\begin{quote}
Beliebige 5 Punkte \(A,B,C,D,E\) einer Ebene sind, je zwei, durch gerade Linien verbunden. Man kennt die somit entstehenden 5 Dreiecke \(EAB,ABC,BCD,CDE,DEA\) ihrem Inhalte nach, und verlangt daraus den Inhalt des Fünfecks \(ABCDE\).
\end{quote}
Herr Hofrath \textsc{Gauss}, der einige Wochen diesen Sommer bei mir verlebte, schrieb, wie er das Buch sah, folgende Auflösung hinein:

Man bezeichne die 5 Punkte mit \(1,2\ 3,4,5\), die
\begin{center}
\begin{tabular}{lrl}
Winkel&\(213\)&mit \(p\)\\
&\(214\)&— \(q\)\\
&\(215\)&— \(r\)\\\hline
Seiten&\(12\)&— \(t\)\\
&\(13\)&— \(u\)\\
&\(14\)&— \(v\)\\
&\(15\)&— \(w\)\\\hline
Dreiecke&\(123\)&— \(a\)\\
&\(234\)&— \(b\)\\
&\(345\)&— \(c\)\\
&\(451\)&— \(d\)\\
&\(512\)&— \(e\)\\
&\(124\)&— \(x\)\\
&\(134\)&— \(y\)\\
&\(135\)&— \(z\)\\\hline
Fünfeck&\(12345\)&— \(\omega\)
\end{tabular}
\end{center}
%
\SourceLeaf{412}%
\par
So hat man folgende Relationen
\[
\left.\begin{aligned}
tu.\sin p&=2a\\ tv.\sin q&=2x\\ tw.\sin r&=2e\\
vw.\sin(r-q)&=2d\\ uw.\sin(r-p)&=2z\\ uv.\sin(q-p)&=2y
\end{aligned}\right\}\quad
\begin{gathered}\text{daraus vermittelst des Lemma der}\\
\textit{Th. M. C. C.}\\ ad-xz+ey=0\qquad\text{(I)}\end{gathered}
\]
\[
\left.\begin{aligned}b+d+x&=\omega\\a+d+y&=\omega\\a+c+z&=\omega\end{aligned}\right\}\quad
\begin{gathered}\text{die Werthe von }x,y,z\text{ hieraus in (I)}\\\text{substituirt geben}\end{gathered}
\]
\[ad-(\omega-b-d)(\omega-a-c)+e(\omega-a-d)=0\]
oder entwickelt
\[\omega\omega-(a+b+c+d+e)\omega+(ab+bc+cd+de+ea)=0\]
\begin{flushright}\textsc{Schumacher}.\}\end{flushright}
\par\bigskip\Needspace{7\baselineskip}
\pdfbookmark[1]{Handbuch der Schiffahrtskunde. 1850.}{orig-schiffahrtskunde-1850}
\begin{center}Handbuch der Schiffahrtskunde von C. \textsc{Rümker}. 1850. Seite 76.\par\medskip
\textit{Auflösung einer geometrischen Aufgabe.}\end{center}
\hspace*{\parindent}An drei Punkten \((1),(2),(3)\), welche in einer geraden Linie \(\mathrm{(I)}\) und in bekannten Abständen von einander, \(A\) von \((1)\) nach \((2)\), \(B\) von \((2)\) nach \((3)\) liegen, sind die Winkel \(\vartheta,\vartheta^{\prime},\vartheta^{\prime\prime}\) zwischen zwei andern Punkten \((4),(5)\), deren gegenseitiger Abstand \(=2c\) ebenfalls bekannt ist, gemessen; man verlangt die Lage der drei erstern Punkte gegen die beiden letztern. Um nichts unbestimmt zu lassen, setze ich voraus, dass die drei Winkel alle von \((4)\) nach \((5)\) in einerlei Sinn wachsend gemessen sind, dass auf der Linie \(\mathrm{(I)}\) die Abstände in einem bestimmten Sinne positiv gezählt werden (so dass, wenn man aus irgend welchem Grunde nicht den zwischen den beiden andern liegenden Punkt mit \((2)\) bezeichnete, \(A\) und \(B\) ungleiche Zeichen erhalten würden) und \(c\) positiv genommen werden soll.
%
\SourceLeaf{413}%
\par
Ich wähle zur Abscissen-Linie die Gerade \(\mathrm{(II)}\), welche \((4),(5)\) in ihrer Mitte \((6)\) unter rechten Winkeln schneidet, und zähle die Abscissen von \((6)\) an positiv auf der Seite von \((4),(5)\), wo der Winkel von \((4)\) nach \((5)\) unter \(180^{0}\) erscheint, d.\,i. auf der rechten, wenn man die Winkel von der Linken nach der Rechten wachsen lässt; die Ordinaten mögen in dem Sinne von \((6)\) nach \((5)\) positiv gezählt werden. Auf \(\mathrm{(II)}\) bezeichne ich die Punkte, deren Abscissen
\[c.\operatorname{cotang}\vartheta=n-a,\quad c.\operatorname{cotang}\vartheta^{\prime}=n,\quad c.\operatorname{cotang}\vartheta^{\prime\prime}=n+b\]
sind, mit \((1^*),(2^*),(3^*)\); sie sind die Mittelpunkte der drei Kreise, welche beziehungsweise durch \((1),(2),(3)\) und zugleich alle durch \((4)\) und \((5)\) gehen. Die Halbmesser dieser Kreise sind
\[\frac c{\sin\vartheta}=\BareRoot{(cc+(n-a)^2)},\quad\frac c{\sin\vartheta^{\prime}}=\BareRoot{(cc+nn)},\quad\frac c{\sin\vartheta^{\prime\prime}}=\BareRoot{(cc+(n+b)^2)}\]
oder wenn man \(\frac c{\sin\vartheta^{\prime}}=r\) setzt, so werden die beiden andern \(\BareRoot{(rr-2an+aa)},\BareRoot{(rr+2bn+bb)}\). Endlich sei \((7)\) der Durchschnittspunkt von \(\mathrm{(I)}\) und \(\mathrm{(II)}\), \(T\) und \(t\) die Abstände der Punkte \((2)\) und \((2^*)\) von \((7)\), \(\varphi\) der Winkel zwischen gleichnamigen Armen jener Linien, und zwar von \(\mathrm{(I)}\) nach \(\mathrm{(II)}\) in dem gewählten Sinn positiv gemessen. Es ist also die Abscisse von \((7)=n-t\), und folglich sind die Coordinaten der drei Beobachtungsplätze
\[\begin{array}{rcll}(1)&.\ .\ .\ .\ .&n-t+(T-A).\cos\varphi,&(T-A).\sin\varphi\\
(2)&.\ .\ .\ .\ .&n-t+T.\cos\varphi,&T.\sin\varphi\\
(3)&.\ .\ .\ .\ .&n-t+(T+B)\cos\varphi,&(T+B).\sin\varphi\end{array}\]
\par
Die drei unbekannten Grössen \(t,T,\varphi\) werden aber aus folgenden Gleichungen zu bestimmen sein, wenn zur Abkürzung \(x\) für \(\cos\varphi\) geschrieben ist:
\[\begin{aligned}tt+TT-2tTx&=rr\quad.\ .\ .\ .\ .\ .\ [1]\\
(t-a)^2+(T-A)^2-2(t-a)(T-A)x&=rr-2an+aa\\
(t+b)^2+(T+B)^2-2(t+b)(T+B)x&=rr+2bn+bb\end{aligned}\]
\par
Anstatt der beiden letztern gebrauche ich die folgenden, die aus ihrer Subtraction von der ersten hervorgehen
\[\begin{aligned}2at+2AT-2an-AA&=(2At+2aT-2aA)x\quad.\ .\ .\ [2]\\
2bt+2BT-2bn+BB&=(2Bt+2bT+2bB)x\quad.\ .\ .\ [3]\end{aligned}\]
%
\SourceLeaf{414}%
aus \(-\frac12b[2]+\frac12a[3]\) und \(\frac12B[2]-\frac12A[3]\) folgt, wenn man zur Abkürzung
\[\begin{gathered}aB-bA=\lambda,\quad ab(A+B)=f,\quad\tfrac12AB(A+B)+\lambda n=g\\
AB(a+b)=F,\quad\tfrac12aBB+\tfrac12bAA=G\end{gathered}\]
schreibt
\[\begin{gathered}\lambda T+G=\lambda(t+f)x,\quad\lambda t-g=(\lambda T-F)x\quad\text{oder}\quad\lambda(t-Tx)=g-Fx\end{gathered}\]
und folglich
\[\begin{aligned}\lambda t&=\frac{+g-(F+G)x+fxx}{1-xx}\quad.\ .\ .\ .\ .\ .\ .\ .\ [4]\\
\lambda T&=\frac{-G+(f+g)x-Fxx}{1-xx}\quad.\ .\ .\ .\ .\ .\ .\ .\ [5]\end{aligned}\]
\par
Die Gleichung \([1]\) in der Form \((t-Tx)^2+TT(1-xx)=rr\) gibt
\[\lambda\lambda rr-(g-Fx)^2=\lambda\lambda TT(1-xx)\quad.\ .\ .\ .\ .\ .\ [6]\]
\par
Substituirt man darin den Werth von \(\lambda T\) aus \([5]\), so erhält man die cubische Gleichung
\[\begin{aligned}&2fFx^3-(ff+2fg+FF+2FG+\lambda\lambda rr)xx\\
&\quad+(2fG+2gF+2gG)x+\lambda\lambda rr-gg-GG=0\quad.\ .\ [7]\end{aligned}\]
\par
Nachdem dadurch \(x\) bestimmt ist, findet man die Coordinaten des Punktes \((2)\) aus obigen Ausdrücken, die, wenn man darin für \(t-Tx\) und \(T\) die vorhin gegebenen Werthe substituirt, folgende Gestalt annehmen
\[n-\frac{g-Fx}{\lambda},\qquad\frac{-G+(f+g)x-Fxx}{\lambda\BareRoot{(1-xx)}}\]
und die beiden andern Punkte \((1)\) und \((3)\), indem man zu diesen Werthen \(-Ax,-A\BareRoot{(1-xx)}\) und \(+Bx,+B\BareRoot{(1-xx)}\) beziehungsweise hinzufügt.

Da jedem Cosinus zwei Werthe des Winkels angehören, oder was dasselbe ist, da die Radical-Grösse \(\BareRoot{(1-xx)}\) sowol positiv wie negativ genommen werden kann, so gibt jede zulässige Wurzel der Gleichung zwei Auflösungen; nemlich zwei gegen die Linie \(\mathrm{(II)}\) symmetrische Lagen der Punkte \((1),(2),(3)\), was auch schon für sich klar ist. Für den Fall, dass \(+1\) oder \(-1\) eine Wurzel der Gleichung \([7]\) wird, ist übrigens die obige Formel für die Ordinate nicht brauchbar, weil dann Zähler und Nenner null werden, und man muss anstatt
%
\SourceLeaf{415}%
derselben folgende anwenden nach \([6]\)
\[\BareRoot{\left\{rr-\left(\frac{g\mp F}{\lambda}\right)^2\right\}}\]
\par
Wir haben also auch hier zu einer Wurzel zwei Auflösungen, nemlich durch die symmetrischen Lagen der Punkte \((1),(2),(3)\) von \(\mathrm{(II)}\) auf entgegengesetzten Seiten gleich weit abstehend; für \(x=+1\) ist der Sinn der positiven Richtung in \(\mathrm{(I)}\) derselbe wie in \(\mathrm{(II)}\), für \(x=-1\) verkehrt. Nur der einzige Fall, wo ohne Rücksicht auf das Zeichen \(\lambda r=g-F\) (für \(x=+1\)) oder \(=g+F\) (für \(x=-1\)) ist, muss ausgenommen werden, indem dann beide symmetrische Lagen von \(\mathrm{(I)}\) in Eine, nemlich mit der Linie \(\mathrm{(II)}\) selbst, zusammenfallen.

Auszuschliessen sind offenbar von den Wurzeln der Gleichung \([7]\) nicht blos die imaginären, sondern auch die ausserhalb der Grenzen \(-1\) und \(+1\) liegenden reellen, und die Wurzel \(+1\) oder \(-1\) selbst, wenn \(\lambda r\) ohne Rücksicht auf das Zeichen beziehungsweise kleiner ist als \(g-F\) oder \(g+F\). Es lässt sich übrigens beweisen, dass allemal wenigstens eine der drei Wurzeln in die Kategorie der auszuschliessenden gehört, und also überhaupt niemals mehr als vier verschiedene Auflösungen durch reelle Coordinaten statt haben können. Genau genommen, bildet zwar \textit{ein ganz singulärer} Fall in so fern eine Ausnahme des erstern Satzes, als dabei keine Wurzel ausgeschlossen wird. Der singuläre Fall ist nemlich der schon oben erwähnte, wo für \(x=\pm1\) die Ordinate \(=0\) wird, und wo (wie sich leicht beweisen lässt) die betreffende Wurzel zweimal gilt, d.\,i. wo das Glied linkerseits des Gleichheitszeichens in der Gleichung \([7]\) den Factor \((x\mp1)^2\) enthält; die Gleichung hat dann also nur zwei ungleiche Wurzeln, von denen die zweite allerdings auch eine zulässige sein kann. Der Schlussfolge selbst thut demnach dieser Ausnahmefall keinen Eintrag.

Endlich muss noch bemerkt werden, dass auch unter den Auflösungen in reellen Zahlen physisch unzulässige sein können. Es ist nemlich nicht der ganze Kreis, welcher aus dem Mittelpunkte \((1)\) durch \((4)\) und \((5)\) beschrieben ist, der geometrische Ort des Punktes \((1)\), sondern nur der auf der positiven Seite von \((4),(5)\) liegende Bogen, wenn \(\vartheta\) unter \(180^{0}\), und der auf der negativen Seite liegende, wenn \(\vartheta\) überstumpf ist; dasselbe gilt von den beiden andern Kreisen. Diese physische Bedingung ist aber in unserer Auflösung noch nicht berücksichtigt. Unter den verschiedenen, in reellen Zahlen gefundenen Auflösungen sind also nur diejenigen zulässig, wo die für die Abscissen der drei Punkte \((1),(2),(3)\)
%
\SourceLeaf{416}%
sich ergebenden Werthe alle dieselben Zeichen haben, wie respective die Sinus von \(\vartheta,\vartheta^{\prime},\vartheta^{\prime\prime}\).

Mit Stillschweigen darf ich auch nicht übergehen, dass die gegebene allgemeine Auflösung der Aufgabe in singulären Fällen entweder ihre Anwendbarkeit ganz verliert, oder doch einiger Modification bedarf, beschränke mich hier aber nur auf eine Andeutung der erheblichsten Punkte:

I. Ist einer der beobachteten Winkel gleich \(=0\) oder \(=180^{0}\), so ist vortheilhaft, den betreffenden Beobachtungsplatz, auch wenn er zwischen den beiden andern liegen sollte, als \((1)\) oder \((3)\) anzunehmen. Wählet man das Letztere, so bleiben alle Theile der allgemeinen Auflösung gültig, indem man nur \(b\) als unendlich gross betrachtet, und als Zeichen in den Rechnungen beibehält, welches hernach in allen Resultaten aber von selbst wegfällt. An mehr als Einem Punkte darf aber offenbar der Winkel nicht \(0\) oder \(180^{0}\) sein, weil dies nur stattfindet, wenn alle drei in der Linie \((4),(5)\) liegen, wo die Aufgabe unbestimmt wäre.

II. Sind unter den beobachteten Winkeln zwei gleiche, so fallen von den Punkten \((1^*),(2^*),(3^*)\) zwei zusammen, oder eine der Grössen \(a,b,a+b\) wird \(=0\), daher auch \(fF=0\); in diesem Falle geht demnach die cubische Gleichung in eine quadratische über. Übrigens sieht man leicht, dass das Verschwinden des ersten Coëfficienten der cubischen Gleichung \textit{nur} in dem Falle der Gleichheit zweier Winkel eintritt.

III. Die gegebene Auflösung ist nicht anzuwenden, wenn die Grössen \(A,B\) den \(a,b\) proportional sind, also \(\lambda=0\) wird. In diesem Falle ist die cubische Gleichung mit Unrecht herangezogen und enthält eine der Sache fremde Wurzel, die richtige aber zweimal. Es ist nemlich klar, dass dann die beiden Combinationen, durch welche aus \([2]\) und \([3]\) die Gleichungen \([4]\) und \([5]\) abgeleitet wurden, \textit{nicht verschieden} sind; diese Gleichungen werden daher identisch, und jede für sich gibt \(x=\frac A{2a}=\frac B{2b}\). Offenbar muss dann aber eine der beiden Gleichungen \([2],[3]\) noch ferner gebraucht werden, aus deren Combination mit \([1]\) sich leicht ergibt: \(cx=(t-n)\BareRoot{(1-xx)}\). Es erhellt daraus, dass die Linie \(\mathrm{(I)}\) entweder durch den Punkt \((4)\) oder durch \((5)\) geht, und es gibt
%
\SourceLeaf{417}%
in der That für den in Rede stehenden singulären Fall immer vier Auflösungen, indem man entweder durch \((4)\) oder durch \((5)\) eine der beiden geraden Linien legt, deren Winkel mit der Abscissen-Linie die Grösse \(\frac A{2a}=\frac B{2b}\) zum Cosinus hat. Die Realität dieser Auflösungen hängt davon ab, dass diese Grösse nicht grösser als \(1\) ist, für welchen Werth selbst die vier Auflösungen sich auf zwei reduciren.
\par\bigskip\begin{center}\rule{.16\textwidth}{.3pt}\end{center}
%
\clearpage\SourceLeaf{418}%
\thispagestyle{empty}
\pdfbookmark[0]{Allgemeines Coordinaten-Verzeichniss.}{orig-coordinaten-verzeichniss}\hypertarget{orig-coordinaten-verzeichniss}{}\zlabel{orig-coordinaten-verzeichniss}
\begin{center}\Large ALLGEMEINES\par\medskip COORDINATEN-VERZEICHNISS\par\bigskip
\normalsize ZUSAMMENGETRAGEN\par\medskip AUS FOLGENDEN PARTIELLEN VERZEICHNISSEN\end{center}
\smallskip
\begin{list}{}{\setlength{\leftmargin}{2.5em}\setlength{\labelwidth}{2.3em}\setlength{\labelsep}{.2em}\setlength{\itemsep}{3pt}\setlength{\parsep}{0pt}}
\item[Nr. 1)] Generalverzeichniss von 1828. [Gradmessung 1821. 1822. 1823 und deren Fortsetzung bis Jever 1824. 1825 ausgeführt von C. F. \textsc{Gauss}.]
\item[2)] Eichsfeld 1828. [Messungen des Hauptmann \textsc{Müller} und des Lieutenant \textsc{Gauss}.]
\item[3)] Hildesheim 1828. [Messungen des Lieutenant \textsc{Hartmann}.]
\item[4)] Hildesheim 1829. [Messungen des Lieutenant \textsc{Hartmann}.]
\item[5)] Westphalen 1829. Messungen des Lieutenant \textsc{Gauss} und Lieutenant \textsc{Hartmann}.]
\item[6)] Westphalen 1830. [Messungen des Lieutenant \textsc{Hartmann}.]
\item[6*)] \textsc{Hartmanns} Messungen von 1831, so weit sie nicht durch 12 ersetzt werden.
\item[7)] Lüneburg. [Messungen des Hauptmann \textsc{Müller} im Jahre 1830 und des Lieutenant \textsc{Gauss} in den Jahren 1830 und 1831.]
\item[8)] Harz 1833. [Messungen des Lieutenant \textsc{Hartmann}.]
\item[9)] Mittelweser 1833. 1834. [Messungen des Hauptmann \textsc{Müller} und des Lieutenant \textsc{Gauss}.]
\item[10)] Oberweser (Göttingen) 1836. Messungen des Hauptmann \textsc{Müller}.]
\item[11)] Aller 1838. Messungen des Hauptmann \textsc{Müller}.]
\item[12)] Ostfriesland 1841. [Messungen des Hauptmann \textsc{Müller}.]
\item[13)] Bremen 1839. [Messungen des Hauptmann \textsc{Müller}.]
\item[14)] Bremen 1843. 1844. [Messungen des Lieutenant \textsc{Gauss}.]
\end{list}
\begin{center}1844. Dec. 13.\end{center}
%
\clearpage\SourceLeaf{420}%
\fancyhead[L]{\small COORDINATEN-VERZEICHNISS.}
\begin{center}[NACHLASS.]\par\bigskip COORDINATEN-VERZEICHNISS.\end{center}
\begin{center}\begingroup\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|p{170pt}|r}\hline
\(+\) südlich&\(+\) westlich&&Nr.\\\hline
\(+75241.297\)&\(-36876.103\)&Inselsberg Haus&\(1\)\\
\(+75233.714\)&\(-36849.867\)&\textit{Inselsberg hessischer Dreieckspunkt}&\(1\)\\
\(+65882.780\)&\(-55230.212\)&Seeberg, Passageinstrument&\(1\)\\
\(+56432.370\)&\(-92153.140\)&Ettersberg&\(1\)\\
\(+34030.275\)&\(-25362.271\)&Struth&\(1\)\\
\(+33664.655\)&\(+6065.145\)&\textit{Meisner}&\(1\)\\
\(+22702.9\)&\(+46588.2\)&Burghasungen&\(10\)\\
\(+21058.1\)&\(+182.1\)&Hanstein&\(10(2)\)\\
\(+20806.6\)&\(+5987.8\)&Witzenhausen Rathhaus&\(10\)\\
\(+20730.1\)&\(-63790.8\)&Posse&\(2\)\\
\(+20708.0\)&\(-63788.8\)&Posse&\(8\)\\
\(+20708.0\)&\(+5903.4\)&Witzenhausen Kirchthurm&\(10\)\\
\(+19447.5\)&\(+24390.4\)&Landwehrhagen&\(10\)\\
\(+18580.578\)&\(-169314.554\)&Leipzig Sternwarte&\(1\)\\
\(+17783.447\)&\(+17094.498\)&Steinberg, Signal&\(10\)\\
\(+17782.597\)&\(+17095.067\)&\textit{Steinberg Postam.}&\(10\)\\
\(+17414.8\)&\(+22655.4\)&Luttenberg Thurm&\(10\)\\
\(+16676.9\)&\(-15519.4\)&Dünwarte&\(2\)\\
\(+16609.262\)&\(+22268.678\)&\textit{Luttenberg}&\(10\)\\
\(+16108.813\)&\(+23881.506\)&Luttenberg Nebenplatz&\(10\)\\
\(+15842.6\)&\(-4326.7\)&Rusteberg&\(10(2)\)\\
\(+15550.9\)&\(+12308.9\)&Hedemünden&\(10\)\\
\(+15180.2\)&\(-59183.8\)&Gross Furra&\(8\)\\
\(+15062.887\)&\(+17995.559\)&\textit{Cattenbühl} 1.&\(10\)\\
\(+15061.0\)&\(-1120.1\)&Brennerei, Schorstein&\(10\)\\
\(+14871.104\)&\(+18863.402\)&\textit{Cattenbühl} 2.&\(10\)\\
\(+14744.0\)&\(+7691.2\)&Berlepsch&\(10\)\\
\(+13800.5\)&\(+5748.8\)&Hermannrode&\(10\)\\
\(+13324.4\)&\(+6941.7\)&Mollenfelde&\(10\)\\
\(+12713.539\)&\(+5002.747\)&Gieseberg Signal&\(10\)\\
\(+12712.662\)&\(+5002.234\)&\textit{Gieseberg Postam.}&\(10\)\\
\(+12398.0\)&\(+14962.4\)&Lippoldshausen&\(10\)\\
\(+12396.1\)&\(+20306.9\)&Münden&\(10\)\\
\hline\end{tabular}\endgroup\end{center}
\clearpage
\begin{center}\begingroup\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|p{170pt}|r}\hline
\(+\) südlich&\(+\) westlich&&Nr.\\\hline
\(+12134.6\)&\(+8961.05\)&Atzenhausen&\(10\)\\
\(+12103.347\)&\(+16773.704\)&\textit{Wiershausen} 1.&\(10\)\\
\(+12068.459\)&\(+16758.233\)&\textit{Wiershausen} 3&\(10\)\\
\(+11821.6\)&\(-15595.1\)&Günderode&\(2\)\\
\(+11820.9\)&\(+5521.9\)&Deiderode&\(10\)\\
\(+11590.2\)&\(+15845.9\)&Wiershausen Thurm&\(10\)\\
\(+11413.4\)&\(-10545.5\)&Bischhagen&\(2\)\\
\(+10799.4\)&\(-20605.6\)&Mittlerer Baum&\(2\)\\
\(+10678.2\)&\(-9297.0\)&Vogelsang&\(2\)\\
\(+10622.194\)&\(+16288.698\)&Wiershausen Signal&\(10\)\\
\(+10621.837\)&\(+16288.015\)&\textit{Wiershausen 2. Theodolithplatz}&\(10\)\\
\(+10104.7\)&\(+1077.3\)&Gross Schneen&\(10(2)\)\\
\(+10009.2\)&\(-12965.2\)&Weissenborn&\(2\)\\
\(+9737.9\)&\(-43660.25\)&Bleicherode&\(8\)\\
\(+9709.8\)&\(+12690.1\)&Meensen&\(10\)\\
\(+9382.441\)&\(+13339.153\)&\textit{Meenserberg}&\(10\)\\
\(+9127.086\)&\(-31527.867\)&Kälberberg Pfahl&\(2\)\\
\(+9126.7\)&\(-31527.0\)&\textit{Kälberberg Theodolithplatz}&\(2\)\\
\(+9081{,}9\)&\(-9731.4\)&Bischhausen&\(2\)\\
\(+8761.9\)&\(-17298.7\)&Neuendorf Windmühle&\(2\)\\
\(+8524.6\)&\(-64937.3\)&Hospital beiHeringen&\(8\)\\
\(+8195.3\)&\(-475.7\)&Ballenhausen&\(10\)\\
\(+8180.3\)&\(-27784.2\)&Schloss Bodenstein&\(2\)\\
\(+8135.6\)&\(+4189.4\)&Dransfeld&\(10\)\\
\(+7661.8\)&\(-7491.9\)&\textit{Eschenberg Theodolithplatz}&\(2\)\\
\(+7661.406\)&\(-7492.385\)&Eschenberg Pfahl&\(2\)\\
\(+7635.8\)&\(+767.7\)&Stockhausen&\(10\)\\
\(+7602.2\)&\(-9112.4\)&Sennikerode Südl. Schorstein&\(2\)\\
\(+7439.1\)&\(+1937.1\)&Oberjesa&\(10(3)\)\\
\(+7247.0\)&\(+9924.8\)&Jühnde&\(10\)\\
\(+7242.3\)&\(+15746.3\)&Dankelhausen&\(10\)\\
\(+7213.7\)&\(-28707.3\)&\textit{Bornberg Theodolithplatz}&\(2\)\\
\hline\end{tabular}\endgroup\end{center}
%
\clearpage\SourceLeaf{421}%
\begin{center}\begingroup\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|p{170pt}|r}\hline
\(+\) südlich&\(+\) westlich&&Nr.\\\hline
\(+7213.2\)&\(-28706.8\)&Bornberg Pfahl&\(2\)\\
\(+6851.3\)&\(-12087.0\)&Beinrode&\(2\)\\
\(+6770.2\)&\(-2812.9\)&Reinhausen&\(10\)\\
\(+6769.4\)&\(+6054.2\)&Volkerode&\(10\)\\
\(+6484.7\)&\(-6756.1\)&\textit{Nordl. Gleiche Theodolithplatz von} 1828&\(2\)\\
\(+6475.621\)&\(-6768.874\)&Nordl. Gleiche Pfahl&\(2\)\\
\(+6475.564\)&\(-6770.088\)&\textit{Nordl. Gleiche Theodolithplatz von} 1829&\(2\)\\
\hline\end{tabular}\endgroup\end{center}
\clearpage
\begin{center}\begingroup\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|p{170pt}|r}\hline
\(+\) südlich&\(+\) westlich&&Nr.\\\hline
\(+2585.7\)&\(-19036.8\)&\textit{Euzenberg Theodolithplatz}&\(2\)\\
\(+2287.0\)&\(-59387.6\)&Nordhausen Doppelthurm&\(2\)\\
\(+2208.65\)&\(-42014.98\)&Trebra&\(8\)\\
\(+2150.7\)&\(-13816.3\)&Himmigerode Giebel&\(2\)\\
\(+1986.5\)&\(-933.4\)&Geismar&\(10\)\\
\(+1811.6\)&\(-6268.5\)&Gross Lengden&\(2\)\\
\(+1771.9\)&\(-21830.3\)&Duderstadt Untere Kirche&\(2\)\\
\hline\end{tabular}\endgroup\end{center}
%
\clearpage\SourceLeaf{422}%
\begin{center}\begingroup\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|p{170pt}|r}\hline
\(+\) südlich&\(+\) westlich&&Nr.\\\hline
\(-1173.3\)&\(-11317.5\)&Landolfshausen&\(2\)\\
\(-1198.9\)&\(-26411.9\)&Langenhagen Schorstein&\(2\)\\
\(-1483.1\)&\(-13249.8\)&Seulingerwarte&\(2\)\\
\(-1503.6\)&\(-15101.7\)&Seulingen&\(2\)\\
\(-1550.8\)&\(-45839.7\)&Holbach&\(8\)\\
\(-1621.8\)&\(-27467.7\)&\textit{Apfelbaum Theodolithplatz}&\(2\)\\
\(-1622.846\)&\(-27469.008\)&Apfelbaum bei Langenhagen&\(2\)\\
\hline\end{tabular}\endgroup\end{center}
\clearpage
\begin{center}\begingroup\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|p{170pt}|r}\hline
\(+\) südlich&\(+\) westlich&&Nr.\\\hline
\(-6335.1\)&\(-9699.0\)&\textit{Lauseberg Theodolithplatz}&\(2\)\\
\(-6418.7\)&\(-15025.4\)&Wollbrandshausen&\(2\)\\
\(-6551.6\)&\(-7374.4\)&Mäusethurm&\(2\)\\
\(-6610.8\)&\(-12471.1\)&Krebeck&\(2\)\\
\(-6753.8\)&\(+1541.0\)&Bovenden&\(10 (2)\)\\
\(-6982.3\)&\(-61156.9\)&Poppenberg&\(8\)\\
\(-7052.9\)&\(-20631.6\)&Nebenplatz bei Hellberg&\(2\)\\
\hline\end{tabular}\endgroup\end{center}
%
\clearpage\SourceLeaf{423}%
\begin{center}\begingroup\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|p{170pt}|r}\hline
\(+\) südlich&\(+\) westlich&&Nr.\\\hline
\(-11765.0\)&\(+440.2\)&Nörten&\(10 (2)\)\\
\(-11977.187\)&\(-41915.437\)&Stephansecke&\(8\)\\
\(-12107.5\)&\(-13210.7\)&Nebenplatz 2 bei Bilshausen&\(2\)\\
\(-12183.213\)&\(+7792.143\)&\textit{Gladeberg Theodolithplatz}&\(10\)\\
\(-12183.453\)&\(+7792.303\)&Gladeberg Signal&\(10\)\\
\(-12233.8\)&\(-13196.8\)&Nebenplatz 1 bei Bilshausen&\(2\)\\
\(-12241.1\)&\(-82626.5\)&Dampfmaschine Albertine&\(8\)\\
\hline\end{tabular}\endgroup\end{center}
\clearpage
\begin{center}\begingroup\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|p{170pt}|r}\hline
\(+\) südlich&\(+\) westlich&&Nr.\\\hline
\(-16187.933\)&\(+19596.646\)&Fahle&\(10\)\\
\(-16284.1\)&\(+48876.2\)&Bruchhausen&\(9\)\\
\(-16338.1\)&\(+22516.0\)&Forsthaus am Knobben&\(10\)\\
\(-16442.670\)&\(-46910.145\)&\textit{Eversberg}&\(8\)\\
\(-16530.3\)&\(+21220.4\)&Eschershausen&\(10\)\\
\(-16553.8\)&\(-10882.7\)&Catlenburg&\(2\)\\
\(-16714.5\)&\(+8914.2\)&Trögen&\(10\)\\
\hline\end{tabular}\endgroup\end{center}
%
\clearpage\SourceLeaf{424}%
\begin{center}\begingroup\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|p{170pt}|r}\hline
\(+\) südlich&\(+\) westlich&&Nr.\\\hline
\(-21436.6\)&\(-12958.9\)&Nebenplatz beiMarke&\(2\)\\
\(-21446.2\)&\(-27159.5\)&Schindelnkopf&\(8\)\\
\(-21467.0\)&\(-30088.7\)&bei dem Haspelkopf&\(8\)\\
\(-21487.255\)&\(-29438.938\)&Haspelkopf&\(8\)\\
\(-21534.8\)&\(-20728.9\)&Warte bei Osterode&\(2\)\\
\(-21537.2\)&\(-20720.6\)&Nebenplatz 1 bei Osterode&\(2\)\\
\(-21538.6\)&\(-20743.6\)&Nebenplatz bei der Warte 1833&\(8\)\\
\hline\end{tabular}\endgroup\end{center}
\clearpage
\begin{center}\begingroup\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|p{170pt}|r}\hline
\(+\) südlich&\(+\) westlich&&Nr.\\\hline
\(-25131.8\)&\(-25230.0\)&Schörenberg&\(8\)\\
\(-25141.1\)&\(-28710.4\)&Steinberg&\(8\)\\
\(-25237.9\)&\(-27192.9\)&Blockköthenkopf&\(8\)\\
\(-25293.9\)&\(-50288.8\)&Bahrenberg&\(8\)\\
\(-25315.1\)&\(-51071.3\)&Feuersteine bei Elend&\(8\)\\
\(-25406.0\)&\(-39497.3\)&Sonnenberg Pfahl&\(8\)\\
\(-25497.0\)&\(-34422.8\)&Allerberg&\(8\)\\
\hline\end{tabular}\endgroup\end{center}
%
\clearpage\SourceLeaf{425}%
\begin{center}\begingroup\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|p{170pt}|r}\hline
\(+\) südlich&\(+\) westlich&&Nr.\\\hline
\(-27568.1\)&\(+38760.7\)&Höxter katholische Kirche&\(9\)\\
\(-27609.1\)&\(-60324.4\)&Galgenberg&\(8\)\\
\(-27636.3\)&\(-56840.4\)&Prinzenhay&\(8\)\\
\(-27784.3\)&\(-43350.1\)&Düstern Tannen&\(8\)\\
\(-27874.3\)&\(+43094.4\)&Obenhausen Capelle&\(9\)\\
\(-27943.6\)&\(-33069.9\)&Sperberdamm&\(8\)\\
\(-27978.34\)&\(-58850.1\)&Ortberg Signal&\(8\)\\
\hline\end{tabular}\endgroup\end{center}
\clearpage
\begin{center}\begingroup\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|p{170pt}|r}\hline
\(+\) südlich&\(+\) westlich&&Nr.\\\hline
\(-30737.4\)&\(+16561.1\)&Bierberg&\(3\)\\
\(-30836.54\)&\(-45248.0\)&Signal zwischen Steinen&\(8\)\\
\(-30872.0\)&\(-27169.6\)&Clausthal Gottesackerkirche&\(8\)\\
\(-31079.692\)&\(-26761.621\)&Clausthal&\(8\)\\
\(-31235.6\)&\(-18838.3\)&Signal nahe bei Grund&\(8\)\\
\(-31283.0\)&\(-40839.0\)&Lerchenköpfe&\(8\)\\
\(-31326.2\)&\(+11840.2\)&Markoldendorf kleine Spitze&\(3\)\\
\hline\end{tabular}\endgroup\end{center}
%
\clearpage\SourceLeaf{426}%
\begin{center}\begingroup\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|p{170pt}|r}\hline
\(+\) südlich&\(+\) westlich&&Nr.\\\hline
\(-36173.4\)&\(-31157.4\)&Riesenbachskopf&\(8\)\\
\(-36182.0\)&\(+10275.4\)&Stukenberg&\(3\)\\
\(-36450.0\)&\(-14412.4\)&Kirchberg&\(4\)\\
\(-36529.559\)&\(+42629.094\)&\textit{Kötersberg}&\(9\)\\
\(-36612.665\)&\(-28544.522\)&Bocksberg&\(8\)\\
\(-36669.0\)&\(+30947.5\)&Bevern&\(9\)\\
\(-36750.1\)&\(+20434.226\)&Telegraph 27&\(9\)\\
\hline\end{tabular}\endgroup\end{center}
\clearpage
\begin{center}\begingroup\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|p{170pt}|r}\hline
\(+\) südlich&\(+\) westlich&&Nr.\\\hline
\(-42333.8\)&\(-33274.9\)&Goslar Jacobi südl. Thurm&\(4 (3)\)\\
\(-42344.8\)&\(-33275.3\)&Goslar Jacobi nordl. Thurm&\(4 (3)\)\\
\(-42433.4\)&\(-25894.0\)&Wolfshagen&\(8\)\\
\(-42445.890\)&\(+37150.338\)&\textit{Eckberg}&\(9\)\\
\(-42476.2\)&\(-33194.2\)&Goslar Neuwerk südl-Thurm&\(4 (3)\)\\
\(-42487.8\)&\(-33188.0\)&Goslar Neuwerk nordl. Thurm&\(4 (3)\)\\
\(-42538.2\)&\(-33509.2\)&Goslar Hagelthurm&\(4 (3)\)\\
\hline\end{tabular}\endgroup\end{center}

\clearpage\SourceLeaf{427}%
\begin{center}\begingroup\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|p{170pt}|r}\hline
\(+\) südlich&\(+\) westlich&&Nr.\\\hline
\(-47769.2\)&\(+42689.4\)&Neersen Windmühle&\(9\)\\
\(-47826.5\)&\(-33624.9\)&Hahndorf&\(4\)\\
\(-48016.7\)&\(-1626.2\)&Hornsen&\(4\)\\
\(-48067.7\)&\(-44430.4\)&Wiedelah Kirche&\(4\)\\
\(-48095.5\)&\(-44646.1\)&Wiedelah Amt&\(4\)\\
\(-48103.8\)&\(-40955.5\)&Wöltingerode&\(4 (3)\)\\
\(-48128.6\)&\(-37208.8\)&Immenrode&\(4 (3)\)\\
\hline\end{tabular}\endgroup\end{center}
\clearpage
\begin{center}\begingroup\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|p{170pt}|r}\hline
\(+\) südlich&\(+\) westlich&&Nr.\\\hline
\(-51158.2\)&\(+32206.4\)&Hehlen westlicher Schlossthurm&\(9\)\\
\(-51173.3\)&\(-13141.8\)&Königsthurm&\(4\)\\
\(-51229.7\)&\(+5857.6\)&\textit{Menieberg}&\(4\)\\
\(-51503.2\)&\(+123649.4\)&Greffen&\(5\)\\
\(-51553.3\)&\(-1177.8\)&Harbarnsen&\(4(3)\)\\
\(-51769.1\)&\(+6445.3\)&Langenholzen&\(4\)\\
\(-51960.2\)&\(-34878.3\)&Klein Dören&\(4\)\\
\hline\end{tabular}\endgroup\end{center}

\clearpage\SourceLeaf{428}%
\begin{center}\begingroup\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|p{170pt}|r}\hline
\(+\) südlich&\(+\) westlich&&Nr.\\\hline
\(-55694.2\)&\(-4561.0\)&Bodenburg Kirche zum Schattenberg&\(4\)\\
\(-55731.6\)&\(+96851.0\)&Bielefeld&\(5\)\\
\(-55758.9\)&\(+41102.1\)&Hämelscheburg&\(9\)\\
\(-55819.2\)&\(+33319.4\)&Niederbörrie&\(9\)\\
\(-55883.5\)&\(-2989.7\)&Breinum&\(4 (3)\)\\
\(-56063.4\)&\(-45480.9\)&Horneburg&\(4 (3)\)\\
\(-56068.4\)&\(-4030.6\)&Ostrum&\(4 (3)\)\\
\hline\end{tabular}\endgroup\end{center}
\clearpage
\begin{center}\begingroup\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|p{170pt}|r}\hline
\(+\) südlich&\(+\) westlich&&Nr.\\\hline
\(-59708.0\)&\(+38678.4\)&Tündern&\(9\)\\
\(-59753.9\)&\(+15672.5\)&Külf zweiter Nebenplatz&\(1\)\\
\(-59808.1\)&\(+24123.8\)&Salzhemmendorf&\(9\)\\
\(-59831.9\)&\(+12802.1\)&Banteln&\(1\)\\
\(-59847.8\)&\(+8110.9\)&Heinen&\(1\)\\
\(-59862.6\)&\(-20977.6\)&Gross Heerte&\(4 (3)\)\\
\(-59877.6\)&\(+43380.1\)&Gross Berkel&\(9\)\\
\hline\end{tabular}\endgroup\end{center}

\clearpage\SourceLeaf{429}%
\begin{center}\begingroup\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|p{170pt}|r}\hline
\(+\) südlich&\(+\) westlich&&Nr.\\\hline
\(-62658.220\)&\(+28828.762\)&\textit{Ith Nordlicher Platz}&\(9\)\\
\(-62755.7\)&\(+19998.3\)&Bentsdorf&\(1\)\\
\(-62840.320\)&\(-47391.248\)&\textit{Vorberg}&\(4\)\\
\(-62893.6\)&\(-17160.7\)&Binder spitzer Thurm&\(3 (1)\)\\
\(-62946.7\)&\(-42560.1\)&Dorstedt Dorf&\(4\)\\
\(-62960.0\)&\(+112787.1\)&Ravensberg&\(5\)\\
\(-63012.9\)&\(-17264.2\)&Binder kleinerThurm&\(4 (3)\)\\
\hline\end{tabular}\endgroup\end{center}
\clearpage
\begin{center}\begingroup\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|p{170pt}|r}\hline
\(+\) südlich&\(+\) westlich&&Nr.\\\hline
\(-65480.191\)&\(+127023.635\)&Laer&\(5\)\\
\(-65697.0\)&\(+14113.3\)&Elze&\(1\)\\
\(-65920.3\)&\(+27054.3\)&Coppenbrügge 1833&\(9\)\\
\(-65925.2\)&\(-42597.1\)&Ohrum&\(4\)\\
\(-65936.0\)&\(+27080.0\)&Coppenbrügge 1827&\(1\)\\
\(-66001.353\)&\(-23458.424\)&\textit{Lichtenberg}&\(1\)\\
\(-66018.2\)&\(-32659.0\)&Bahrum Windfahne&\(4 (3)\)\\
\hline\end{tabular}\endgroup\end{center}

\clearpage\SourceLeaf{430}%
\begin{center}\begingroup\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|p{170pt}|r}\hline
\(+\) südlich&\(+\) westlich&&Nr.\\\hline
\(-68644.0\)&\(-494.6\)&Hildesheim Godehard 2&\(1\)\\
\(-68648.5\)&\(-448.2\)&Hildesheim Godehard 3&\(1\)\\
\(-68662.5\)&\(+33900.6\)&Quatrebras&\(9\)\\
\(-68764.2\)&\(-12674.6\)&Wohle&\(1\)\\
\(-68818.7\)&\(+1112.5\)&Moritzberg&\(1\)\\
\(-68825.9\)&\(+4268.8\)&Sorsum&\(1\)\\
\(-68864.5\)&\(-787.1\)&Hildesheim Lamberti&\(1\)\\
\hline\end{tabular}\endgroup\end{center}
\clearpage
\begin{center}\begingroup\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|p{170pt}|r}\hline
\(+\) südlich&\(+\) westlich&&Nr.\\\hline
\(-71279.6\)&\(+1032.7\)&Steuerwald grosser Thurm&\(1\)\\
\(-71364.9\)&\(+45842.4\)&Krückeberg&\(9\)\\
\(-71399.9\)&\(+47510.5\)&Oldendorf&\(9\)\\
\(-71450.4\)&\(+114740.7\)&Wellingholthausen&\(5\)\\
\(-71490.4\)&\(+19358.6\)&Eldagsen&\(1\)\\
\(-71527.4\)&\(+62146.3\)&Möllenbeck südl.&\(9\)\\
\(-71533.6\)&\(-28339.2\)&Engelnstedt&\(3 (1)\)\\
\hline\end{tabular}\endgroup\end{center}

\clearpage\SourceLeaf{431}%
\begin{center}\begingroup\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|p{170pt}|r}\hline
\(+\) südlich&\(+\) westlich&&Nr.\\\hline
\(-74122.9\)&\(-36281.0\)&Steterburg&\(3\)\\
\(-74290.8\)&\(+2584.3\)&Klein Giesen&\(1\)\\
\(-74309.5\)&\(+1716.4\)&Hasede&\(1\)\\
\(-74521.8\)&\(+32780.3\)&Münder&\(9\)\\
\(-74544.2\)&\(+3330.0\)&Gross Giesen&\(1\)\\
\(-74665.8\)&\(-13855.2\)&Feldbergen&\(1\)\\
\(-74984.3\)&\(-37993.5\)&Ufingen&\(3 (1)\)\\
\hline\end{tabular}\endgroup\end{center}
\clearpage
\begin{center}\begingroup\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|p{170pt}|r}\hline
\(+\) südlich&\(+\) westlich&&Nr.\\\hline
\(-78080.8\)&\(-52065.0\)&Heinkenrode&\(3\)\\
\(-78237.8\)&\(+101244.2\)&Westkilver&\(5\)\\
\(-78374.7\)&\(+6059.1\)&Sarstedt&\(1\)\\
\(-78478.377\)&\(+23444.173\)&\textit{Deister} 1822&\(1\)\\
\(-78519.4\)&\(+35493.5\)&Einbeckhausen&\(9\)\\
\(-78594.4\)&\(+120057.5\)&Holte&\(5\)\\
\(-78688.3\)&\(-36631.0\)&Broizen&\(3 (1)\)\\
\hline\end{tabular}\endgroup\end{center}

\clearpage\SourceLeaf{432}%
\begin{center}\begingroup\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|p{170pt}|r}\hline
\(+\) südlich&\(+\) westlich&&Nr.\\\hline
\(-81803.1\)&\(+60752.0\)&Bückeburg&\(9\)\\
\(-81812.0\)&\(-39145.0\)&Braunschweig Martini 1&\(1\)\\
\(-81824.8\)&\(-39143.0\)&Braunschweig Martini 2&\(1\)\\
\(-81825.4\)&\(+12533.0\)&Pattensen&\(1\)\\
\(-81832.8\)&\(+100040.9\)&Rödingshausen&\(5\)\\
\(-81851.4\)&\(-16840.6\)&Gross Bülten&\(3\)\\
\(-81870.8\)&\(-21510.1\)&Lohberg&\(3\)\\
\hline\end{tabular}\endgroup\end{center}
\clearpage
\begin{center}\begingroup\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|p{170pt}|r}\hline
\(+\) südlich&\(+\) westlich&&Nr.\\\hline
\(-85503.8\)&\(-22421.1\)&Dungelbeck&\(1\)\\
\(-85525.1\)&\(+70103.9\)&Minden&\(5\)\\
\(-85564.5\)&\(+556.7\)&Wehmingen&\(1\)\\
\(-85567.9\)&\(+1777.3\)&Wirringen&\(1\)\\
\(-85621.5\)&\(+144720.3\)&Schorstein einer Dampfmaschine&\(5\)\\
\(-85687.0\)&\(+129343.8\)&Gertrudenberg&\(5\)\\
\(-85880.6\)&\(+9721.0\)&Grasdorf&\(1\)\\
\hline\end{tabular}\endgroup\end{center}

\clearpage\SourceLeaf{433}%
\begin{center}\begingroup\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|p{170pt}|r}\hline
\(+\) südlich&\(+\) westlich&&Nr.\\\hline
\(-89560.728\)&\(+131365.875\)&\textit{Piesberg Pfahl}&\(5\)\\
\(-89560.758\)&\(+131366.444\)&Piesberg Theodolithplatz&\(5\)\\
\(-89573.9\)&\(+189980.8\)&Bentheim Kirche&\(5\)\\
\(-89583.9\)&\(-25303.0\)&Platz bei Meerdorf&\(3\)\\
\(-89734.722\)&\(+190107.058\)&Bentheim südlicher Schlossthurm&\(6 (5)\)\\
\(-89755.454\)&\(+190018.902\)&Bentheim Theodolithplatz 2&\(6 (5)\)\\
\(-89755.621\)&\(+190021.633\)&Bentheim Theodolithplatz 3&\(6 (5)\)\\
\hline\end{tabular}\endgroup\end{center}
\clearpage
\begin{center}\begingroup\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|p{170pt}|r}\hline
\(+\) südlich&\(+\) westlich&&Nr.\\\hline
\(-93762.8\)&\(+131269.9\)&Wallenhorst Kirche&\(6\)\\
\(-93770.025\)&\(+14616.897\)&Hannover Neustädter Thurm&\(1\)\\
\(-93783.9\)&\(+38874.1\)&Hohenhorst&\(9\)\\
\(-93838.358\)&\(+14154.248\)&Hannover Marktthurm&\(1\)\\
\(-93898.7\)&\(+121129.9\)&Vennerberg&\(6\)\\
\(-94018.633\)&\(+14332.268\)&Hannover Kreuzthurm&\(1\)\\
\(-94120.8\)&\(-12790.4\)&Sievershausen&\(3\)\\
\hline\end{tabular}\endgroup\end{center}

\clearpage\SourceLeaf{434}%
\begin{center}\begingroup\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|p{170pt}|r}\hline
\(+\) südlich&\(+\) westlich&&Nr.\\\hline
\(-99062.546\)&\(+47441.676\)&\textit{Bergkirchen Signal}&\(9\)\\
\(-99127.7\)&\(+46129.0\)&?&\(1\)\\
\(-99166.3\)&\(-39800.9\)&Rötgersbüttel&\(7\)\\
\(-99203.760\)&\(-52682.662\)&Fallersleben&\(7\)\\
\(-99272.1\)&\(+63557.7\)&Windheim&\(9\)\\
\(-99336.399\)&\(+39355.304\)&Tienberg&\(9\)\\
\(-99656.6\)&\(+162281.3\)&Schapen katholische Kirche&\(5\)\\
\hline\end{tabular}\endgroup\end{center}
\clearpage
\begin{center}\begingroup\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|p{170pt}|r}\hline
\(+\) südlich&\(+\) westlich&&Nr.\\\hline
\(-106282.5\)&\(+70773.9\)&Uchterhöfen Pfahl&\(5\)\\
\(-106335.1\)&\(+175209.6\)&Bramsche bei Freren&\(5\)\\
\(-106517.9\)&\(+125871.9\)&Vörden Windmühle&\(6\)\\
\(-106620.6\)&\(+71759.2\)&Helsinghausen Pfahl&\(5\)\\
\(-106929.212\)&\(-234192.162\)&Mariendorf&\(1\)\\
\(-106956.534\)&\(-40946.784\)&Gifhorn Kirchthurm Centrum&\(7\)\\
\(-107044.0\)&\(+197350.3\)&Frenswegen&\(5\)\\
\hline\end{tabular}\endgroup\end{center}

\clearpage\SourceLeaf{435}%
\begin{center}\begingroup\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|p{170pt}|r}\hline
\(+\) südlich&\(+\) westlich&&Nr.\\\hline
\(-112944.658\)&\(+165497.349\)&\textit{Windmühlenberg Theodolithplatz}&\(5\)\\
\(-113202.8\)&\(+14277.4\)&Mellendorf&\(11\)\\
\(-113371.593\)&\(+72293.738\)&Rauhbuschberg&\(5\)\\
\(-113697.2\)&\(+200133.9\)&Velthausen&\(5\)\\
\(-113738.3\)&\(+190625.1\)&Wietmarschen&\(5\)\\
\(-113758.1\)&\(+29750.8\)&Basse&\(11(1?)\)\\
\(-113844.2\)&\(+178279.1\)&Lingen Rathhaus&\(5\)\\
\hline\end{tabular}\endgroup\end{center}
\clearpage
\begin{center}\begingroup\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|p{170pt}|r}\hline
\(+\) südlich&\(+\) westlich&&Nr.\\\hline
\(-119462.0\)&\(+75173.1\)&Kirchdorf&\(5\)\\
\(-119785.5\)&\(+57340.1\)&Liebenau&\(5\)\\
\(-120088.8\)&\(+76790.4\)&Hollenberg&\(5\)\\
\(-120451.184\)&\(+63256.754\)&Heidenberg&\(5\)\\
\(-120809.4\)&\(+106406.6\)&Diepholz Schlossthurm&\(5\)\\
\(-120952.7\)&\(+106484.9\)&Diepholz Laternenthurm&\(5\)\\
\(-121643.4\)&\(+54685.5\)&Bünnen&\(5\)\\
\hline\end{tabular}\endgroup\end{center}

\clearpage\SourceLeaf{436}%
\begin{center}\begingroup\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|p{170pt}|r}\hline
\(+\) südlich&\(+\) westlich&&Nr.\\\hline
\(-127527.9\)&\(+123102.8\)&Dinklage&\(5\)\\
\(-127862.5\)&\(+115390.8\)&Lohne&\(5\)\\
\(-127886.8\)&\(+48387.5\)&Holtorf&\(9\)\\
\(-128072.979\)&\(+22156.433\)&Schwarmstedt&\(11\)\\
\(-128078.6\)&\(+28439.9\)&Süderbruch&\(11\)\\
\(-128135.0\)&\(+2493.4\)&Winsen&\(11 (1)\)\\
\(-128258.6\)&\(-51494.0\)&Knesebeck Kirche&\(7\)\\
\hline\end{tabular}\endgroup\end{center}
\clearpage
\begin{center}\begingroup\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|p{170pt}|r}\hline
\(+\) südlich&\(+\) westlich&&Nr.\\\hline
\(-136653.613\)&\(+5682.298\)&Hingstberg&\(11\)\\
\(-136749.2\)&\(+23814.3\)&Hudemühlen&\(11\)\\
\(-137062.062\)&\(+26133.232\)&Ahlden&\(11\)\\
\(-137124.2\)&\(-92783.1\)&Zierau&\(7\)\\
\(-137743.9\)&\(-91493.6\)&Jeggeleben&\(7\)\\
\(-137821.1\)&\(-37030.6\)&Sprakensehl&\(7\)\\
\(-138455.3\)&\(-97085.1\)&Kleiner Laternenthurm (Luge?)&\(7\)\\
\hline\end{tabular}\endgroup\end{center}

\clearpage\SourceLeaf{437}%
\begin{center}\begingroup\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|p{170pt}|r}\hline
\(+\) südlich&\(+\) westlich&&Nr.\\\hline
\(-146621.055\)&\(+5142.634\)&Falkenberg Theodolithplatz von 1838&\(11\)\\
\(-146621.421\)&\(+5141.523\)&Falkenberg Signal von 1838&\(11\)\\
\(-146633.3\)&\(+84126.3\)&Hafte&\(5\)\\
\(-146706.1\)&\(+55229.2\)&Wechold&\(1\)\\
\(-146795.5\)&\(+110046.3\)&Visbeck&\(5\)\\
\(-147170.3\)&\(+82144.8\)&Bassum&\(5\)\\
\(-147226.7\)&\(-113724.4\)&Bretsche&\(7\)\\
\hline\end{tabular}\endgroup\end{center}
\clearpage
\begin{center}\begingroup\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|p{170pt}|r}\hline
\(+\) südlich&\(+\) westlich&&Nr.\\\hline
\(-152120.7\)&\(-64019.0\)&Schnega kleiner Laternenthurm&\(7\)\\
\(-152137.5\)&\(-63940.7\)&Schnega Kirchthurm&\(7\)\\
\(-152971.4\)&\(-42221.1\)&Wrestedt&\(7\)\\
\(-153023.0\)&\(-121879.0\)&Seehausen&\(7\)\\
\(-153045.029\)&\(+162445.515\)&\textit{Windberg} 1830&\(6 (5)\)\\
\(-153182.0\)&\(-33859.3\)&bei Suderburg&\(7\)\\
\(-153182.2\)&\(+146170.3\)&Vrees&\(6\)\\
\hline\end{tabular}\endgroup\end{center}

\clearpage\SourceLeaf{438}%
\begin{center}\begingroup\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|p{170pt}|r}\hline
\(+\) südlich&\(+\) westlich&&Nr.\\\hline
\(-162237.2\)&\(-80222.3\)&Plate&\(7\)\\
\(-162474.5\)&\(-54415.7\)&Rosche&\(7\)\\
\(-163054.915\)&\(+20595.877\)&\textit{Elmhorst}&\(1\)\\
\(-163482.0\)&\(-71534.2\)&Zebelin&\(7\)\\
\(-163542\,9\)&\(-67123.1\)&DommatzWindmühle&\(7\)\\
\(-163594.034\)&\(+44884.912\)&\textit{Steinberg}&\(1\)\\
\(-163595.7\)&\(+71527.7\)&Kirchweihe&\(1\)\\
\hline\end{tabular}\endgroup\end{center}
\clearpage
\begin{center}\begingroup\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|p{170pt}|r}\hline
\(+\) südlich&\(+\) westlich&&Nr.\\\hline
\(-172704.0\)&\(+175090.0\)&Aschendorf Pfarrkirche&\(6 (5)\)\\
\(-172708.766\)&\(+76313.195\)&Bremen Martini&\(1\)\\
\(-172752.009\)&\(+76017.343\)&Bremen Domkirche Thurm&\(1\)\\
\(-172815.860\)&\(+75931.494\)&Bremen Domshof&\(1\)\\
\(-172855.1\)&\(-42776.2\)&Bevensen&\(7\)\\
\(-172863.7\)&\(-35028.6\)&Natendorf&\(7\)\\
\(-172867.813\)&\(+76090.644\)&Bremen, Unsrer lieben Frauen&\(1\)\\
\hline\end{tabular}\endgroup\end{center}

\clearpage\SourceLeaf{439}%
\begin{center}\begingroup\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|p{170pt}|r}\hline
\(+\) südlich&\(+\) westlich&&Nr.\\\hline
\(-178756.4\)&\(-120322.1\)&Nebelin&\(7\)\\
\(-178917.9\)&\(+171303.2\)&Völlen&\(6\)\\
\(-179141.3\)&\(-24772.1\)&Bäzendorf&\(1\)\\
\(-179967.9\)&\(-36683.8\)&Bienenbüttel&\(7\)\\
\(-179971.2\)&\(+69027.4\)&Lilienthal&\(1\)\\
\(-180028.8\)&\(+152321.4\)&Strucklingen&\(6\)\\
\(-180162.361\)&\(-22894.019\)&\textit{Nindorf}&\(1\)\\
\hline\end{tabular}\endgroup\end{center}
\clearpage
\begin{center}\begingroup\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|p{170pt}|r}\hline
\(+\) südlich&\(+\) westlich&&Nr.\\\hline
\(-190821.497\)&\(+95395.259\)&Neuenkirchen&\(1\)\\
\(-191086.7\)&\(-56225.6\)&Barskamp&\(7\)\\
\(-191173.034\)&\(-30682.457\)&Lüneburg Lamberti&\(1\)\\
\(-191229.471\)&\(-30851.899\)&Luneburg Heiliger Geist&\(1\)\\
\(-191379.0\)&\(-49592.7\)&Bargmoor&\(7\)\\
\(-191406.221\)&\(-31356.505\)&Luneburg Johannis&\(1\)\\
\(-191498.1\)&\(+168950.8\)&Bingum&\(6\)\\
\hline\end{tabular}\endgroup\end{center}

\clearpage\SourceLeaf{440}%
\begin{center}\begingroup\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|p{170pt}|r}\hline
\(+\) südlich&\(+\) westlich&&Nr.\\\hline
\(-197218.0\)&\(-29765.92\)&Bardewyk Nördlicher Thurm&\(1\)\\
\(-197359.5\)&\(-60720.1\)&Krusendorf&\(7\)\\
\(-197989.7\)&\(-76044.5\)&Lübtheene&\(7\)\\
\(-198168.2\)&\(+194521.8\)&Nierwolde&\(6\)\\
\(-198179.4\)&\(+166095.6\)&Thedinga Pavillon&\(6\)\\
\(-198500.6\)&\(+171409.0\)&KleinMidlumGrosser Thurm&\(6^{*}\)\\
\(-198522.0\)&\(+171416.1\)&KleinMidlum kleiner spitzer Thurm&\(6^{*}\)\\
\hline\end{tabular}\endgroup\end{center}
\clearpage
\begin{center}\begingroup\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|p{170pt}|r}\hline
\(+\) südlich&\(+\) westlich&&Nr.\\\hline
\(-207814.1\)&\(-57538.8\)&Brezien&\(7\)\\
\(-207905.712\)&\(+204521.436\)&Holwierda&\(12 (6)\)\\
\(-207926.4\)&\(+182424.4\)&Emden reformirte Kirche&\(6\)\\
\(-207983.1\)&\(+185911.0\)&Larrelt&\(6^{*}\)\\
\(-208039.9\)&\(+182054.9\)&Emden Gasthauskirche&\(6\)\\
\(-208050.292\)&\(+182119.813\)&\textit{Emden Rathhausthurm (Dreieckspunkt}&\(6\)\\
\(-208096.3\)&\(+169299.6\)&Simonswolde II.&\(6\)\\
\hline\end{tabular}\endgroup\end{center}

\clearpage\SourceLeaf{441}%
\begin{center}\begingroup\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|p{170pt}|r}\hline
\(+\) südlich&\(+\) westlich&&Nr.\\\hline
\(-213494.8\)&\(+169667.8\)&Ochtelbuhr&\(6^{*}\)\\
\(-213579.6\)&\(+182700.5\)&Hinte&\(6\)\\
\(-213693.339\)&\(+61201.936\)&Oese&\(13\)\\
\(-213721.8\)&\(-74448.8\)&Körchow&\(7\)\\
\(-213737.237\)&\(-18911.784\)&Kurslak&\(1\)\\
\(-214043.583\)&\(+214980.396\)&Uithuizer Medem&\(12\)\\
\(-214170.1\)&\(-31847.3\)&Johannwarden&\(1\)\\
\hline\end{tabular}\endgroup\end{center}
\clearpage
\begin{center}\begingroup\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|p{170pt}|r}\hline
\(+\) südlich&\(+\) westlich&&Nr.\\\hline
\(-218611.4\)&\(+191337.6\)&Manschlagt (spitzer?) Thurm&\(6\)\\
\(-218660.449\)&\(+163683.325\)&Aurich Schlossthurm&\(12 (6)\)\\
\(-218682.8\)&\(+100057.6\)&Abbehausen&\(1\)\\
\(-218704.1\)&\(+129798.1\)&Neustadt Godens Laternenthurm&\(1\)\\
\(-218740.7\)&\(+129682.7\)&LutherischeKirchein Neustadt Gödens&\(1\)\\
\(-218810.520\)&\(+163544.715\)&\textit{Aurich}&\(6^{*}\)\\
\(-218831.616\)&\(+29712.362\)&Grefenkreuz&\(14\)\\
\hline\end{tabular}\endgroup\end{center}

\clearpage\SourceLeaf{442}%
\begin{center}\begingroup\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|p{170pt}|r}\hline
\(+\) südlich&\(+\) westlich&&Nr.\\\hline
\(-224462.4\)&\(+110939.0\)&Eckwarden&\(1\)\\
\(-224495.328\)&\(+16.354\)&\textit{Altona Brett}&\(1\)\\
\(-224498.476\)&\(-3397.338\)&Hamburg Catharinenthurm&\(1\)\\
\(-224512.1\)&\(+122832.8\)&Niende&\(1\)\\
\(-224608.634\)&\(+670.322\)&Ottensen&\(1\)\\
\(-224643.8\)&\(-17.8\)&Altona Armenkirche&\(1\)\\
\(-224709.6\)&\(-3090.6\)&Hamburg Nicolaikirche&\(1\)\\
\hline\end{tabular}\endgroup\end{center}
\clearpage
\begin{center}\begingroup\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|p{170pt}|r}\hline
\(+\) südlich&\(+\) westlich&&Nr.\\\hline
\(-228839.250\)&\(+67813.678\)&Wüstewohlde&\(14(13)\)\\
\(-228893.4\)&\(+78683.7\)&Hartmanns Platz 1 bei Elmloh 1825&\(1\)\\
\(-228909.0\)&\(+29456.7\)&Camper Kirchhof&\(13\)\\
\(-228928.2\)&\(+78380.6\)&Hartmanns Platz 2 bei Elmloh 1825&\(1\)\\
\(-228940.921\)&\(+135590.623\)&Platz auf dem Felde bei Jever 1825&\(1\)\\
\(-229055.6\)&\(+104710.2\)&Burhave&\(13(1)\)\\
\(-229064.0\)&\(+24462.7\)&Bachenbruch&\(13\)\\
\hline\end{tabular}\endgroup\end{center}

\clearpage\SourceLeaf{443}%
\begin{center}\begingroup\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|p{170pt}|r}\hline
\(+\) südlich&\(+\) westlich&&Nr.\\\hline
\(-232386.0\)&\(+164529.0\)&Westerholt Kirche westlicher Giebel&\(12\)\\
\(-232389.0\)&\(+164501.5\)&Westerholt Kirche östlicher Giebel&\(12\)\\
\(-232396.9\)&\(+164530.5\)&WesterholtGlockenthurm&\(12\)\\
\(-232425.941\)&\(-432.587\)&Niendorf&\(1\)\\
\(-232443.6\)&\(+93122.4\)&W. M. bei Düngen&\(13\)\\
\(-232500.879\)&\(+152082.613\)&Norddunum&\(12\)\\
\(-232546.3\)&\(+88348.1\)&Hartmann’s Platz bei Langen&\(1\)\\
\hline\end{tabular}\endgroup\end{center}
\clearpage
\begin{center}\begingroup\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|p{170pt}|r}\hline
\(+\) südlich&\(+\) westlich&&Nr.\\\hline
\(-234288.3\)&\(+161116.6\)&Ochtersum Kirche östlicher Giebel&\(12\)\\
\(-234294.7\)&\(+161152.5\)&Ochtersum Kirche westlicher Giebel&\(12\)\\
\(-234367.057\)&\(-23454.204\)&\textit{Syk}&\(1\)\\
\(-234495.2\)&\(+37263.3\)&Gross Villah&\(13\)\\
\(-234514.029\)&\(+49518.027\)&Telegraph 4&\(13\)\\
\(-234520.543\)&\(+49520.888\)&\textit{Bülteberg}&\(14(13)\)\\
\(-234575.767\)&\(+168839.877\)&Arle&\(12(6)\)\\
\hline\end{tabular}%
\endgroup\end{center}
\clearpage
\pdfbookmark[1]{COORDINATEN IN DEN PARTIELLEN VERZEICHNISSEN.}{orig-coordinaten-partiell}
\begin{center}\textbf{[COORDINATEN IN DEN PARTIELLEN VERZEICHNISSEN.]}\end{center}
\begin{center}\begingroup\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{4pt}
%
\endgroup\end{center}

Zur Erläuterung der Bedeutung der Coordinaten ist folgendes zu bemerken.

Will man sich nur im Allgemeinen einen Begriff davon machen, so kann man dieselben so ansehen, dass die erste Zahl anzeigt, wie viel der betreffende Ort südlich (beim \(+\) Zeichen), oder nördlich (beim \(-\) Zeichen) von der Göttinger Sternwarte liegt, die zweite Zahl hingegen, wie viel westlich (bei \(+\)) oder östlich (bei \(-\)).

Es ist aber dabei schon die Krummung der Erdoberfläche dergestalt berücksichtigt, dass bei Auftragung dieser Coordinaten auf eine ebene Fläche das Bild ein \textit{conformes}, d. i. in den kleinsten Theilen ähnliches wird. Das Nähere darüber enthalten meine geodätischen Abhandlungen zum Theil schon jetzt, und spätere Abhandlungen werden dies noch ausführlicher entwickeln.

Der genaue Anfangspunkt der Coordinaten in der Sternwarte ist übrigens der Mittelpunkt der Achse des Reichenbachschen Meridiankreises.

Als Einheit der Coordinaten ist diejenige Lineargrösse gewählt, die nach der besten im Jahr 1821 vorhandenen Kenntniss als der zehnmillionste Theil des Quadranten des Erdmeridians gelten konnte, nemlich die Länge von 443,307885 pariser Linien, was etwas, obwohl nur sehr wenig, von dem sogenannten legalen französischen Meter verschieden ist. Dies letztere war nemlich bekanntlich festgesetzt zu 443,296 pariser Linien. Obgleich in späterer Zeit (seit 1821) noch neuere Bestimmungen des zehnmillionten Theils des Erdmeridianquadranten gewonnen sind und zwar immer entschieden grösser als das eben angeführte gesetzliche Meter), so habe ich doch vorgezogen, bei der einmal von mir gewählten Einheit zu bleiben, da man jede einzelne Zahl leicht in jede beliebige andre Einheit umsetzen kann, zu welcher das Verhältniss einmal bekannt ist.

\clearpage\SourceLeaf{451}%
\fancyhead[L]{\scriptsize BEMERKUNGEN.}
\pdfbookmark[1]{BEMERKUNGEN.}{orig-bemerkungen-coordinaten}
\begin{center}\textbf{BEMERKUNGEN.}\end{center}

\indent Der Einheit der Coordinaten so wie den verschiedenen Reductionen der Messung sollten vermuthlich die von \textsc{Walbeck} gefundenen Erddimensionen zu Grunde gelegt werden.

\textsc{Walbeck} et \textsc{Brummer}. De forma et magnitudine telluris. Aboae 1819 pag. 16: ‘Gradus medius seu \(\frac{1}{90}\) pars Quadrantis Meridiani \(=57009^{t}{,}76\). Ellipticitas \(=\frac{1}{302{,}78}\)’ [Handschriftliche Bemerkung von \textsc{Gauss}: mittlere Meridiangrad] \(=\) ‘\(57009^{t}{,}7584\). Der Meter also \(=443^{l}{,}307885\), Verhältniss \(=37299:37300\) Logarithm \(=0{,}00001164\).’

\textsc{Gauss}. Bestimmung des Breitenunterschiedes zwischen den Sternwarten von Göttingen und Altona. Göttingen 1828. Art. 20. — ‘Wenn man meine Dreiecke als auf der Oberfläche eines elliptischen Sphaeroids liegend, dessen Dimensionen die von \textsc{Walbeck} aus der Gesammtheit der bisherigen Gradmessungen abgeleiteten sind, und welches nach unsrer besten gegenwärtigen Kenntniss sich am vollkommensten an die wirkliche Gestalt \textit{im Ganzen} anschliesst (Abplattung \(\frac{1}{302{,}76}\), der dreihundertsechzigste Theil des Erdmeridians \(=57009{,}746\) Toisen) berechnet, und dabei von der Polhöhe von Göttingen \(=51^{\circ}\ 31^{\prime}\ 37^{\prime\prime}85\) ausgeht’..

Hienach scheint \textsc{Gauss} mehrfach mit der Abplattung \(\frac{1}{302{,}76}\) statt mit der \textsc{Walbeck}schen \(\frac{1}{302{,}78}\) gerechnet zu haben und in der That liegt auch mehren der noch im handschriftlichen Nachlass vorhandenen Hülfstafeln die erstere Zahl zu Grunde.

\textsc{Gauss} an \textsc{Schumacher}. Göttingen 1830 April 18 ‘Zweite Hülfstafel, Anmerkung: ‘Bei früher von mir mitgetheilten Coordinaten ist die Einheit \(\frac{1}{10000000}\) des Erdquadranten nach \textsc{Walbeck}’s Dimensionen; um jene also in solche zu verwandeln, bei denen die Einheit \(\frac{1}{10000000}\) des Erdquadranten nach \textsc{Schmidt}’s neuesten zum Grunde liegt, müssen jene erst mit \(\frac{57009758}{57008551}\) oder mit \(1+\frac{1}{47245}\) multiplicirt werden.’

\textsc{Gauss}. Bestimmung des Breitenunterschiedes zwischen Göttingen und Altona. Art. 19. ‘Nach der trigonometrischen Verbindung der Sternwarten von Göttingen und Altona liegt letztere 115163,725 Toisen nördlich, 7,211 Toisen westlich von jener. Diese Zahlen beziehen sich auf die Plätze der Meridiankreise; sie gründen sich auf den Werth der Dreiecksseite Hamburg-Hohenhorn 13841,815 Toisen, und diese auf die von Hrn. Prof. \textsc{Schumacher} in Holstein im Jahre 1820 gemessenen Basis. Da jedoch die Vergleichung der dabei gebrauchten Messstangen mit der Normaltoise noch nicht \textit{definitiv} vollendet ist, so wird obige Entfernung in Zukunft noch in demselben Verhältniss abzuändern sein, wie die Basis selbst, welche Veränderung aber jedenfalls nur sehr gering sein kann.’

Herr Geheimer Etatsrath \textsc{Andrae} in Copenhagen bemerkt über die Revision der Basis in einem Schreiben vom 5 März 1865 abgedruckt im Generalbericht über die mitteleuropäische Gradmessung für das Jahr 1864 Seite 6. 7. ‘Die von \textsc{Schumacher} angegebene Länge der \textit{Braacker Basis}: 3014,5799 Toisen, welche bei den früheren Berechnungen sowohl der Dänischen als auch der Hannöverschen unter der Leitung von \textsc{Gauss} ausgeführten Triangulationen angewendet wurde, konnte nur als ein vorläufiges Resultat der Basismessung angesehen werden, da die Reduction auf den Meeresspiegel und mehrere andere Correctionen noch nicht berücksichtigt waren. Da diese Reductionen an Grösse beträchtlich die Unsicherheiten der Messungen selbst, die mit grosser Sorgfalt ausgeführt sind, übersteigen, war eine neue Bestimmung nothwendig und Herr Professor Dr. \textsc{Peters} in Altona hat auch die Güte gehabt, eine ausführliche, mit der grössten Genauigkeit durchgeführte Berechnung sämmtlicher Correctionen vorzunehmen, durch welche die Länge der Basis sich nun stellt wie folgt:

\SourceLeaf{452}%
\begin{center}
\begin{tabular}{@{}l p{.54\linewidth} r@{}}
\(a.\)&Die Länge von 1505 Messstangen ohne Correction \(.\ .\ .\ .\ .\ .\ .\ .\ .\)&\(3010{,}00000\) Toisen\\
\(b.\)&Summe der mit den Glaskeilen gemessenen Intervalle und der in Betracht kommenden ganzen und halben Durchmesser der Ablöthungs-Cylinder \(.\)&\(+3{,}58389\) T.\\
\(c.\)&Länge der Ergänzungsstange \(.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\)&\(+1{,}22106\) T.\\
\(d.\)&Correction wegen Neigung der Ablöthungs-Cylinder gegen die Lothlinie \(.\)&\(-0{,}00008\) T.\\
\(e.\)&Correction wegen Abweichung der Stangen vom Alignement \(.\ .\ .\ .\ .\)&\(-0{,}00051\) T.\\
\(f.\)&Correction wegen fehlerhafter Längen der Messstangen \(.\ .\ .\ .\ .\ .\ .\)&\(-0{,}10245\) T.\\
\(g.\)&Correction wegen Abweichung der Temperatur der Messstangen von \(13^{\circ}\) R.&\(-0{,}19906\) T.\\
\(h.\)&Reduction auf die Oberfläche des Meeres \(.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\)&\(-0{,}02264\) T.\\\cline{3-3}
&Länge der Braacker-Basis nach der neuen Berechnung \(.\ .\ .\ .\ .\)&\(=3014{,}48021\) Toisen
\end{tabular}
\end{center}

Es findet sich aber auch in dieser Berechnung ein schwacher Punkt, nämlich die sub \(g\) angeführte Correction wegen der Temperatur der Messstangen. Eine mit Abbildungen versehene Beschreibung des bei der Basismessung angewandten Apparats hat \textsc{Schumacher} in der Schrift: ‘Schreiben an Dr. \textsc{Olbers} in Bremen etc. etc.’, Altona 1821’ veröffentlicht, und man wird daraus ersehen, dass die Temperaturen nicht durch Metallthermometer, sondern durch gewöhnliche, eingelegte Thermometer bestimmt sind. Dies ist nun an und für sich ein misslicher Umstand, aber viel schlimmer stellt sich die Sache, da die Ausdehnbarkeit der Stangen nur aus einigen im Felde vorgenommenen Messungen der Stangenlängen am Abend und am Morgen abgeleitet wird. Es kann aber diesem Uebel abgeholfen werden. Im Jahre 1853 wurde nemlich die Stange No. IV. des \textsc{Schumacher}schen Basisapparats nach Pulkowa gebracht, um direct mit den dort gesammelten Etalons verglichen zu werden. Bei dieser Gelegenheit wurde nun auch die Ausdehnung dieser Stange für \(100^{\circ}\) erhalten, und wenn man den von \textsc{Struve} (Siehe ‘Arc du méridien entre le Danube et la mer glaciale’ pag. 51) angegebenen Werth der Ausdehnungscoefficienten berechnet, dann erhält man für die Correction sub \(g\): \(-0{,}22812\) statt \(-0{,}19906\).

Mit dieser Berichtigung, welche auch von Professor \textsc{Peters} adoptirt wird, findet man dann die Länge der \textit{Braacker Basis}:
\[
=3014{,}451\ \text{Toisen},
\]
und dieser Werth muss als der \textit{definitive} betrachtet werden. Ich füge nun hinzu, dass die Angabe dieser Toisen auf der Vergleichung mit der Pulkowaer \textsc{Fortin} beruhe; da diese aber mit der \textsc{Bessel}’schen Toise bis auf eine verschwindende Kleinigkeit übereinstimmt, kann die Länge auch füglich als in \textsc{Bessel}schen Toisen ausgedrückt angesehen werden.’

Obiges Coordinaten-Verzeichniss ergiebt für die Länge der Basis \(5875{,}3614\) der dort angewandten Einheiten oder \(3014{,}5757\) Toisen bei einem Erdmeridian von \(360\times57009{,}746\) Toisen.

\textsc{Eduard Schmidt. Gauss} an \textsc{Schumacher}: Göttingen 1830 April 30. ‘Um Ihr Vertrauen zu \textsc{Schmidt}’s Rechnung zu vergrössern, bemerke ich, dass er die zwei Hauptelemente der Erddimensionen viermal berechnet hat. — — Das Resultat (IV) ist mir von ihm handschriftlich mitgetheilt und dasselbe was meinen neuen Hülfstafeln zum Grunde liegt, nemlich Abplattung \(\frac{1}{297{,}732}\); \(\frac{\text{Erd-Quadrant}}{90}=57008^{\mathrm{T}}551\).’

\textsc{Bessel}. ‘Ueber einen Fehler in der Berechnung der französischen Gradmessung und seinen Einfluss auf die Bestimmung der Figur der Erde.’ Astronomische Nachrichten Nr. 438 Band 19. Seite 116. 1841 December 2. ‘Mittlere Grad des Meridians \(=57013{,}109\) Toisen, halbe grosse Axe \(a=3272077{,}14\) Toisen, halbe kleine Axe \(b=3261139{,}33\) Toisen, \(a:b=299{,}1528:298{,}1528\)’

Bei der Anwendung der in obigen Verzeichnissen angegebenen Coordinaten hat man diese also vorläufig, ehe die Basis und die Verbindungsdreiecke bis \textit{Hamburg — Hohenhorn} von Neuem gemessen sind, mit folgendem Correctionsfactor zu multipliciren:

\SourceLeaf{453}%
\Needspace{6\baselineskip}
\[
\dfrac{3014{,}48021}{3014{,}5757}=\operatorname{num}(\log=-0{,}00001376)
\]
\noindent für die Basislänge nach \textsc{Peters} und für die von \textsc{Gauss} in der ‘Breitenbestimmung’ wie oben angegebenen Erddimensionen,
\par

\Needspace{6\baselineskip}
\[
\dfrac{3014{,}451}{3014{,}5757}=\operatorname{num}(\log=-0{,}00001797)
\]
\noindent für die Basislänge nach \textsc{Peters} und \textsc{Andrae} und für die von \textsc{Gauss} in der ‘Breitenbestimmung’ wie oben angegebenen Erddimensionen,
\par

\Needspace{6\baselineskip}
\[
\dfrac{3014{,}48021}{3014{,}5757}.\dfrac{57009{,}746}{57009{,}7584}=\operatorname{num}(\log=-0{,}00001386)
\]
\noindent für die Basislänge nach \textsc{Peters} und für \textsc{Walbeck}’s Erd dimensionen,
\par

\Needspace{6\baselineskip}
\[
\dfrac{3014{,}451}{3014{,}5757}.\dfrac{57009{,}746}{57009{,}7584}=\operatorname{num}(\log=-0{,}00001806)
\]
\noindent für die Basislänge nach \textsc{Peters} und \textsc{Andrae} und für \textsc{Walbeck}’s Erddimensionen,
\par

\Needspace{6\baselineskip}
\[
\dfrac{3014{,}48021}{3014{,}5757}.\dfrac{57009{,}746}{57008{,}551}=\operatorname{num}(\log=-0{,}00000466)
\]
\noindent für die Basislänge nach \textsc{Peters} und für \textsc{Schmidt}’s IV. Erddimensionen,
\par

\Needspace{6\baselineskip}
\[
\dfrac{3014{,}451}{3014{,}5757}.\dfrac{57009{,}746}{57008{,}551}=\operatorname{num}(\log=-0{,}00000887)
\]
\noindent für die Basislänge nach \textsc{Peters} und \textsc{Andrae} und für \textsc{Schmidt}’s IV. Erddimensionen
\par

\Needspace{6\baselineskip}
\[
\dfrac{3014{,}48021}{3014{,}5757}.\dfrac{57009{,}746}{57013{,}109}=\operatorname{num}(\log=-0{,}00003938)
\]
\noindent für die Basislänge nach \textsc{Peters} und für \textsc{Bessel}’s Erddimensionen,
\par

\Needspace{6\baselineskip}
\[
\dfrac{3014{,}451}{3014{,}5757}.\dfrac{57009{,}746}{57013{,}109}=\operatorname{num}(\log=-0{,}00004359)
\]
\noindent für die Basislänge nach \textsc{Peters} und \textsc{Andrae} und für \textsc{Bessel}’s Erddimensionen.
\par

Die von \textsc{Schmidt} und die von \textsc{Bessel} berechneten Erddimensionen setzen die Längenangabe von \textsc{Schumacher} über dessen Braacker Basis voraus, eine neue Berechnung der von ihnen in Betracht gezogenen Gradmessungen würde bei dieser berichtigten Basislänge etwas abweichende Zahlen für die Erddimensionen ergeben, die aber durch die bald zu erwartende Beendigung mehrer neuen Gradmessungen auch in kurzer Zeit durch bessere Bestimmungen ersetzt werden müssen.

Die hier im Abdruck aus den Partial-Verzeichnissen noch besonders aufgenommenen Coordinaten, sind entweder dieselben wie im General-Verzeichniss oder beruhen auf weniger genauen Bestimmungen. können aber zur Erläuterung der nachfolgenden ‘Abrisse’ dienen. In \textsc{Gauss} Nachlass befinden sich von den Partial-Verzeichnissen nur Nro. 1 bis 11. Eine neue Vergleichung ergab mir die Berichtigungen:
\begin{center}\small\begin{tabular}{@{}p{.39\linewidth}rrp{.16\linewidth}@{}}
im General-Verzeichniss steht:&\(-26619{,}9\)&\(-12689{,}5\)&Lauenberge\\
im Partial-Verzeichniss (3) steht:&\(-26619{,}9\)&\(+12689{,}5\)&Lauenberge
\end{tabular}\end{center}
\begin{center}\begin{tabular}{@{}rrp{.55\linewidth}@{}}
\(-233491{,}171\)&\(+181317{,}782\)&Norden Thürmchen auf hoher Kirche. Nr. 12.\\
\(-249451{,}172\)&\(+162280{,}007\)&Langeoog F. J. \textsc{Pauls} Haus östlicher Giebelstock. Nr. 12.
\end{tabular}\end{center}

Zur leichtern Wiedererkennung der in dem Coordinaten-Verzeichniss angegebenen Punkte kann man die auf diese Vermessung gegründete ‘\textsc{Papen}’sche Karte vom Königreich Hannover’ mit Vortheil benutzen.

Die Überschriften \(+\) südlich und \(+\) westlich habe ich, um dem Rechner ein Missverstehen der Zeichen sicherer vermeiden zu lassen, hinzugefügt.
\begin{flushright}\textsc{Schering.}\end{flushright}
\begin{center}\rule{.23\linewidth}{.3pt}\end{center}

\clearpage
\SourceLeaf{454}%
\pdfbookmark[0]{Abrisse}{orig-abrisse}\hypertarget{orig-abrisse}{}\zlabel{orig-abrisse}
\fancyhead[LO]{ABRISSE}
\fancyhead[RE]{ABRISSE}
\begingroup
\fontsize{10.5}{13}\selectfont
\setlength{\tabcolsep}{3pt}
\setlength{\LTpre}{2pt}
\setlength{\LTpost}{2pt}

\endgroup

\clearpage
\SourceLeaf{486}%
\fancyhead[L]{\small BERICHTE ÜBER DIE GRADMESSUNG.}
\pdfbookmark[0]{Bericht über die Resultate der trigonometrischen Messungen.}{orig-bericht-resultate-1848}\hypertarget{orig-bericht-resultate-1848}{}\zlabel{orig-bericht-resultate-1848}
\begin{center}\large [BERICHT ÜBER DIE RESULTATE DER TRIGONOMETRISCHEN MESSUNGEN.]\end{center}
\par
— — —

Von den Rechnungen, durch die der Übergang von dem rohen Messungs-Material [in den Journalen, welche 35 Hefte in der Reinschrift füllen] zu den Endresultaten [im Coordinaten-Verzeichniss] gemacht ist, habe ich nur einen dem Umfange nach sehr kleinen Theil unter meine jetzigen Vorlagen aufnehmen können.

In der That, wenn es möglich wäre, alle jene Rechnungen in extenso vollständig wieder aufzustellen, so möchten solche leicht vier oder sechsmal so viele Bände füllen [als jetzt die Journale binden]. Allein theils der Umstand, dass der grössere Theil der Details jener Rechnungen gar nicht aufbewahrt ist, theils die Form, in der sich die noch immer sehr voluminösen Fascikel der aufbewahrten Papiere befinden, haben zur Folge, dass eine vollständige und geordnete Wiederherstellung \textit{aller} Rechnungen fast dasselbe bedeuten würde, wie eine nochmalige Wiederholung meiner ganzen Arbeit. Ich habe mich demnach auf die geordnete Extrahirung desjenigen Theils der Zwischenrechnungen beschränkt, der als der prägnanteste und nützlichste betrachtet werden muss, nemlich auf die tabellarische Zusammenstellung aller an den verschiedenen Beobachtungsplätzen festgelegten und orientirten Richtungswinkel, wobei eine Parallele mit dem Göttinger Meridian den Nullpunkt oder Ausgangspunkt bildet. Diese tabellarischen Darstellungen sind unter der Benennung von \textit{Abrissen}\footnote{Die ganze Anzahl wird etwas über fünftehalbhundert betragen.} in sechs Heften zusammengeordnet, wobei ich von dem.Professor \textsc{Goldschmidt} mehrfache Beihülfe erhalten habe, welcher zugleich die Reinschriften grösstentheils selbst gemacht hat. — — —

Zur Entschuldigung der so sehr verspäteten Beendigung dieses Geschäfts muss ich noch bemerken, dass die Verspätung hauptsächlich daher entstanden ist, dass zur Erledigung der sowohl bei den Abschriften als noch mehr bei der Anfertigung der Abrisse aufstossenden zahlreichen Zweifel nicht selten erst langwierige Nachforschungen gemacht werden mussten. — — —

Sowie Zeit, Gesundheit und Kräfte es verstatten, werden meinen beiden ersten auf die geodätischen Probleme bezüglichen Abhandlungen noch ein Paar andere den speciellen Gegenständen noch näher tretend nachfolgen.

Göttingen den 15. März 1848.
\begin{flushright}C. F. \textsc{Gauss}.\end{flushright}

\par\Needspace{8\baselineskip}\bigskip
\SourceLeaf{487}%
\pdfbookmark[0]{Entwurf zur Gradmessung. 30. Mai 1819.}{orig-entwurf-gradmessung-mai1819}\hypertarget{orig-entwurf-gradmessung-mai1819}{}\zlabel{orig-entwurf-gradmessung-mai1819}
\begin{center}\large [ENTWURF ZUR GRADMESSUNG.]\end{center}
\par
— — — Über Gradmessungen überhaupt, und in wie fern sie einen der interessantesten Gegenstände des menschlichen Wissens begründen, darf ich in einem Schreiben an Ew. — — nichts sagen. Allein die grossen Vortheile und neuen Aufklärungen noch dunkler Punkte, welche von der Vervielfältigung solcher Operationen zu erwarten sind, beruhen doch mit auf der Bedingung, dass diese so viel als möglich ins Grosse gehen. Isolirte Gradmessungen in Europa, die nur einen kleinen Umfang umfassen, könnten jetzt, nach den grossen Arbeiten in Frankreich und England, nur einen sehr untergeordneten Werth haben: wogegen noch eine oder ein Paar andere ähnliche Messungen in Europa, von einer bedeutenden Ausdehnung, gewiss für die Kenntniss der Gestalt der Erde ungemein wichtig sein würden.

Ein Blick auf die Karte von Europa, und auf den Culturzustand der verschiedenen Nationen, zeigt dass ausser der grossen Linie von den Balearischen bis zu den Orkneys Inseln, nur noch in zwei Richtungen ähnliche Operationen ausführbar sein werden 1) im Russischen Reiche und 2) durch die Jütische Halbinsel und ganz Deutschland bis zum Mittelländischen Meere. Zur Ausführung einer Messung in ersterm Reiche scheinen, mir zugekommenen Nachrichten zufolge, einige Aussichten zu sein. Allein für die andern ist mehr als Aussicht: der erste Hauptschritt ist bereits wirklich geschehen. Die von dem Könige von Dänemark befohlene Gradmessung, von der Nordspitze Jütlands bis Lauenburg ist bereits seit zwei Jahren im Gange; dass dieselbe ganz so wird ausgeführt werden, wie es der heutige Zustand der Wissenschaften und Künste möglich und nothwendig macht, dafür bürgt die Geschicklichkeit und Einsicht des dänischen Astronomen, die Vortrefflichkeit seiner Instrumente, und die Liberalität, womit der König von Dänemark alles, was zur Vollkommenheit der Messung nothwendig oder wünschenswerth gefunden wird, genehmigt.

Die dänische Gradmessung soll, ausser dem erwähnten Meridianbogen, auch noch die Messung des Bogens eines Parallelkreises von der Westküste Jütlands bis Koppenhagen umfassen. Natürlich kann hier nur von dem erstern Theile des Planes die Rede sein. Jener Bogen umfasst für sich schon \(4\frac12\) Grad, und die Messung ist daher, schon isolirt betrachtet, von einer respectabeln Ausdehnung. Allein ohne Vergleich wichtiger erscheint dieselbe, wenn sie als der Anfang jener grossen Messung betrachtet wird, die einer Ausdehnung bis zur Insel Elba, also bis auf \(16^{\circ}\), fähig ist. Dass, früh oder spät, diese Operation in einer solchen Ausdehnung einmal werde ausgeführt werden, ist wohl mehr als eine chimärische Hoffnung, besonders da in einigen dazwischen liegenden Ländern, namentlich in Thüringen und Bayern, bereits manche Vorarbeiten wirklich geschehen sind. Die Fortsetzung der dänischen Messung durch das Königreich Hannover ist aber die erste und wesentlichste Bedingung zur dereinstigen Realisirung jenes Planes. Durch diese Fortsetzung allein würde der Bogen schon um 2 Grad vergrössert werden. Würde dann auch noch die Gothaische Sternwarte durch ein Dreiecksnetz mit der Göttingischen in Verbindung gebracht, was auch in mancher andern Rücksicht sehr wünschenswerth und leicht ausführbar sein würde, so wäre dadurch schon ein Bogen von 7 Graden realisirt.

Nur kurz brauche ich zu berühren, dass die Messung eines Meridianbogens von Hamburg bis Göttingen auch noch in andern Beziehungen, als der reinwissenschaftlichen, von grosser Wichtigkeit sein würde. Das zu diesem Zweck geführte Dreiecksnetz würde, wenn über kurz oder lang eine den heutigen Forderungen entsprechende Vermessung des ganzen Königreichs Hannover beschlossen werden sollte, die sicherste Grundlage abgeben, um die weitern Triangulationen östlich und westlich an dasselbe anzuschliessen. Und falls zu einer solchen Generalvermessung nahe Aussicht sein sollte, könnte durch die Gradmessung noch der Nebenzweck erreicht werden, dass diese mit zur Vorbereitung tauglicher Personen für jenes Geschäft benutzt werden könnte.

\par
\SourceLeaf{488}%
Ich habe noch hinzuzufügen, dass ich über diesen Gegenstand bereits vor einem Jahre Sr. — — — ein ausführliches Memoire vorgelegt habe, und dass dieser, die Wichtigkeit der Fortsetzung der dänischen Messungen nicht verkennend, wenigstens sofort die Möglichkeit derselben sicherte, indem er mir den Befehl ertheilte, Lüneburg an die zum Theil in vergänglichen Signalpunkten bestehenden südlichen Punkte jener Messung anzuschliessen. Dies ist im vorigen Herbst geschehen, und dadurch die künftige Fortsetzung von dem Untergang der precären Punkte unabhängig gemacht.

Wenn Ew. — — diesen Ideen Ihren Beifall schenken, und sie würdig halten, für ihre Realisirung zu wirken, so muss ich schon die Beabsichtigung einer möglichst vollkommenen und neben jeder andern ehrenvoll bestehenden Ausführung voraussetzen, und in dieser Hinsicht würde ich mich der Ausführung, wenn sie mir anvertrauet würde, mit Vergnügen unterziehen, und eine vielleicht länger als Einen Sommer dauernde Unterbrechung meiner rein astronomischen Arbeiten für kein Opfer halten.

Was den zur Verlängerung der dänischen Gradmessung durch das Königreich Hannover erforderlichen Kostenaufwand betrifft, so ist es wegen seiner Abhängigkeit von mancherlei nicht vorherzusehenden Umständen freilich unmöglich, denselben mit einiger Genauigkeit im Voraus anzugeben. So hat die Witterung auf die Zeitdauer, und dadurch auf die Kosten einen wesentlichen Einfluss. Ich wüsste nicht, dass von irgend einer Gradmessung die Kosten öffentlich bekannt gemacht wären, und wenn ich gleich von dem Dänischen Astronomen über die bisherigen Kosten seiner Gradmessung Mittheilung erhalten könnte, so würden sich doch daraus die Kosten ähnlicher Operationen im Königreich Hannover, wegen der grossen Verschiedenheit der Localverhältnisse, nur sehr unsicher schätzen lassen. So werden z. B. im Hannöverschen die Kosten für Fuhren Behuf Transports der Personen und Instrumente einen sehr bedeutenden Theil der Gesammtkosten austragen, da jene im Dänischen, wo die Fuhren ex officio in natura geleistet werden, fast ganz aus der Rechnung wegfallen. Doch glaube ich, alles wohl erwogen, dass die Summe von 1500 Pfund Sterling zur Bestreitung aller Kosten hinreichen würde, und versteht sich von selbst, dass darüber demnächst Rechnung abgelegt werden würde.

Der Professor \textsc{Schumacher} hat bei seiner Gradmessung ausser ein Paar Amanuensen, zwei Officiere von Capitains Rang zu Gehülfen, deren Geschäft es ist, die Gegend vorher zu bereisen, schickliche Punkte für Dreiecksstationen auszusuchen, um sie, nach vorläufig daselbst gemachten Messungen dem Prof. S. zur Auswahl vorzuschlagen, hernach auf den ausgewählten Punkten die Errichtung von Signalen, wo es nöthig ist, und andere nöthige Vorkehrungen zu betreiben, mit einem Wort, alle Vorbereitungen zu machen, dass der Astronom überall ohne vielen Zeitverlust zum Beobachten schreiten kann; endlich da, wo es nöthig ist, bei den Beobachtungen die Nebenoperationen zu übernehmen. Die erforderlichen Eigenschaften für solche Gehülfen sind daher, nicht sowohl besonders tiefe mathematische oder astronomische Einsichten, als vielmehr reger Eifer für die Sache, die grösste Pünktlichkeit und Sinn für die grösste Genauigkeit, eine gewisse praktische Anstelligkeit, einige Kenntnisse vom Bauwesen, einige Bekanntschaft mit dem Geschäftsgange in unserm Lande bei denjenigen Behörden, mit welchen in solchen Angelegenheiten Berührungen vorkommen. Ein grösseres Personal als bei der Dänischen Gradmessung würde auch bei der Hannöverschen nicht nöthig sein, und ich würde mir sogleich, sobald eine Resolution gefällt ist, angelegen sein lassen, taugliche Gehülfen selbst auszusuchen. Natürlich würde es aber von Ew. — — Ermessen abhängen, ob vielleicht rathsam erachtet würde, in \textit{der oben erwähnten} Beziehung noch mehrere Personen als Volontairs den Messungen beiwohnen zu lassen, um sich zu feinern geodätischen Arbeiten vorzubereiten. — —

Göttingen den 30. Mai 1819.
\begin{flushright}\textsc{Carl Friedrich Gauss}.\end{flushright}

\par\bigskip
\SourceLeaf{489}%
\pdfbookmark[0]{Entwurf zur Gradmessung. 1819.}{orig-entwurf-gradmessung-1819}\hypertarget{orig-entwurf-gradmessung-1819}{}\zlabel{orig-entwurf-gradmessung-1819}
\begin{center}\large [ENTWURF ZUR GRADMESSUNG.]\end{center}
\par
— — —

Durch ein Schreiben des Professors \textsc{Schumacher} bin ich benachrichtigt, dass der Dänische Gesandte in London Graf \textsc{Bourke}, bei Gelegenheit von des erstern Aufenthalt daselbst, mit dem Grafen \textsc{Münster} über den Nutzen der Fortsetzung der Dänischen Gradmessung durch das Königreich Hannover gesprochen, und dass letzterer verlangt habe, dass ich über diesen Gegenstand an ihn schreiben möchte. Wenn ich diese Anzeige wie einen Befehl habe betrachten müssen, so verpflichtet mich das warme Interesse, welches Ew. — — an dieser wissenschaftlichen Angelegenheit genommen, und bereits im vorigen Jahre, durch die die Möglichkeit einer solchen Fortsetzung sichernden Maassregeln bethätigt haben, Ew. — — sofort von diesem Umstande zu benachrichtigen, und bürgt mir für die gütige Aufnahme meiner Bitte, die Sache nach Möglichkeit in London zu unterstützen. Ich darf mich um so weniger scheuen, diese Bitte zu thun, da ich dabei bloss aus reiner Liebe zur Wissenschaft handle, und ohne diese und ohne die lebhafte Überzeugung von der hohen Wichtigkeit einer solchen Operation, nach meiner individuellen Neigung, eine längere Entfernung von den rein astronomischen Arbeiten eher als ein Opfer betrachten würde. Auch der ehrwürdige Sir \textsc{Joseph Banks} hat, wie mir Professor \textsc{Schumacher} schreibt, die Idee der weitern Fortsetzung dieser Gradmessung auf dem Continent, mit grosser Wärme ergriffen, und alle Mitwirkung versprochen.

Der Professor \textsc{Schumacher} wird bei seiner Durchreise durch Hannover Ew. — — selbst gesagt haben, dass der Zweck seiner Reise nach England die Empfangnahme des berühmten grossen Zenithsectors war, welcher bei der englischen Gradmessung gebraucht ist, und ihm für seine astronomischen Beobachtungen geliehen wird. Er wird sogleich nach seiner Zurückkunft, diese Beobachtungen am südlichen Endpunkte seiner Messungen in Lauenburg anfangen. Bei der Aussicht zu einer Fortsetzung der Dänischen Gradmessung durch das Königreich Hannover würde es ohne Zweifel in vielfacher Hinsicht für beide Gradmessungen sehr wünschenswerth sein, wenn ich \textit{diese} Beobachtungen mit ihm gemeinschaftlich machte. \textit{Ohne} diese Vereinigung ist der Fall leicht denkbar, dass in Zukunft diese oder jene Discordanzen oder Zweifel eintreten könnten, die sich dann nur schwer würden aufklären lassen, und denen \textit{durch} dieselbe vorgebeugt werden würde. So sind ja gerade über die astronomischen Beobachtungen, welche am nordlichen Endpunkte der französischen Gradmessung in Dünkirchen angestellt waren, späterhin Bedenklichkeiten entstanden, derentwegen es nöthig gefunden wurde, dass im vorigen Herbst mit dem gedachten Zenithsector neue Beobachtungen durch englische und französische Commissarien gemeinschaftlich, angestellt wurden; und wie ich höre, soll eben dieser Zenithsector, sobald ihn Professor \textsc{Schumacher} wieder abgegeben haben wird, zu einer nochmaligen Wiederholung der Beobachtungen auf den Balearischen Inseln, dahin eingeschifft werden. Nur durch eignes Beobachten an diesem Instrumente, und durch Vergleichung mit den Erfahrungen, die ich an dem \textsc{Repsold}schen Meridiankreise gemacht habe, und noch mehr mit denen, welche ich mit dem \textsc{Reichenbach}schen Kreise in Zukunft machen werde, würde ich im Stande sein, zu beurtheilen, ob eine künftige Zuziehung eben jenes Zenithsectors für die Beobachtungen im Königreich Hannover nöthig oder vorzüglich wünschenswerth sein wird. Und selbst den Fall angenommen, dass die Fortsetzung der Gradmessung nicht zur Ausführung käme, würden die von mir an dem Zenithsector, einem in seiner Art einzigen Instrumente, gemachten Erfahrungen für meine künftigen Beobachtungen an den Meridian-Instrumenten der hiesigen Sternwarte nicht ohne wesentlichen Nutzen sein. Als einen Beweis, wie wichtig die Beobachtungen in Lauenburg geachtet werden, darf ich noch anführen, dass der Doctor \textsc{Olbers} mir von seiner Absicht geschrieben hat, nach Lauenburg kommen zu wollen, um das Instrument kennen zu lernen und den Beobachtungen beizuwohnen.

\par
\SourceLeaf{490}%
Ich gebe Ew. — — unterthänigst anheim, diese Gründe zu prüfen und darüber zu entscheiden, und füge nur noch hinzu, dass freilich diese Abwesenheit mich in Beziehung auf die zwei Collegia, welche ich in diesem Sommer zu halten habe, mich etwas beengen würde, dass ich jedoch bei der kleinen Anzahl der Zuhörer mit diesen ein Arrangement treffen könnte, die ausfallenden Stunden theils vorher theils nachher einzubringen. Und um die Zeit der Abwesenheit nach Möglichkeit zu beschränken, würde ich mit dem Prof. \textsc{Schumacher} (welchen ich jeden Tag hier zurückerwarte) vorläufig mündliche Abrede nehmen, damit er in Lauenburg vorher alle Vorbereitungen treffen und die Beobachtungen unmittelbar nach meiner Ankunft ihren Anfang nehmen könnten. Da in dieser Jahreszeit das Wetter den Beobachtungen nicht ungünstig zu sein pflegt, so wäre zu erwarten, dass die Zeit meiner Abwesenheit nicht länger zu sein brauchte, als etwa die Badereisen, welche manche meiner Collegen um dieselbe Zeit wohl machen.

Ich benutze diese Gelegenheit, um Ew. — — noch anzuzeigen, dass ich von dem Mechanikus \textsc{Rumpf} verfertigte Maschine zur Umlegung des \textsc{Reichenbach}schen Mittagsfernrohrs nunmehr in diesen Tagen angeschlagen wird, und dass dann sofort auch an diesem Instrumente die regelmässigen Beobachtungen ihren Anfang nehmen werden.

— — —

Göttingen den\hspace{3em}1819.
\begin{flushright}C. F. \textsc{Gauss}.\end{flushright}

\par\bigskip
\pdfbookmark[0]{Anzeige betreffend die Fortsetzung der Dänischen Gradmessungen. 1820.}{orig-anzeige-gradmessung-1820}\hypertarget{orig-anzeige-gradmessung-1820}{}\zlabel{orig-anzeige-gradmessung-1820}
\begin{center}\large ANZEIGE DES HOFR. GAUSS, BETREFFEND DIE FORTSETZUNG DER DÄNISCHEN GRADMESSUNGEN DURCH DAS KÖNIGREICH HANNOVER.\end{center}
\par
— — —

Zenithsectoren wurden bisher auch für die ersten Sternwarten als ein wesentliches Bedürfniss angesehen. Allein gegenwärtig machen die neuconstruirten Meridiankreise, namentlich die \textsc{Reichenbach}schen, jene Instrumente gewissermassen entbehrlich. Wenigstens leistet, nach meinen bisherigen Erfahrungen der hiesige seit Februar d. J. im Gebrauch befindliche Meridiankreis alles was ein Zenithsector leisten könnte, ebenso vollkommen. Es könnte daher überflüssig scheinen, bei der Gradmessung noch an einen Zenithsector zu denken, wenn nicht folgende zwei wichtige Umstände noch zu berücksichtigen wären.

1) Der Meridiankreis erfordert eine sehr solide Aufstellung, die ihm nur auf einer eigentlichen Sternwarte gegeben werden kann, und ist überhaupt als ein fixes, nicht als ein transportables Instrument zu betrachten. Obgleich nun aber die \textit{wichtigsten} Beobachtungen, wozu ein Zenithsector oder der Meridiankreis im Bezug auf die Gradmessung verwandt werden, die auf der hiesigen Sternwarte anzustellenden sein werden, die in sofern als südlicher Endpunkt betrachtet werden muss, und obgleich diesseitige Beobachtungen der Art am nordlichen Ende deswegen überflüssig sind, oder scheinen können, weil dazu schon die Dänischer Seits in Lauenburg gemachten dienen können, so könnte sich doch beim Verfolg der Arbeit die Nothwendigkeit zeigen, und auf alle Fälle wird es wissenschaftlich interessant sein, dass ähnliche Beobachtungen auf einem Zwischenpunkte des Königreichs Hannover, z. B. in Celle oder Hannover, angestellt würden, was nur mit Hülfe eines transportabeln Zenithsectors geschehen könnte.

2) Da der Gebrauch, der bei einer Gradmessung von den hier in Rede stehenden Beobachtungen gemacht wird, ganz auf der \textit{Vergleichung} der an den verschiedenen Hauptpunkten gemachten Beobachtungen unter \textit{einander} beruht, und also demnächst die Göttinger und vielleicht Celler oder andere diesseitige Beobachtungen mit denen, die Dänischer Seits in Lauenburg, Lysabbel (auf der Insel Alsen) und

\SourceLeaf{491}%
Skagen angestellt sind, werden verglichen werden müssen, so könnte es dem Zutrauen, welches die Resultate für sich fordern sollen, nachtheilig werden, wenn jene Beobachtungen nicht bloss mit verschiedenen, sondern sogar mit ganz verschiedenartigen Instrumenten gewonnen wären. Am besten wird es daher sein, wenn die hiesigen Beobachtungen nicht bloss am Meridiankreise, sondern überdiess noch am Zenithsector, und zwar an dem \textit{nämlichen} Zenithsector, womit an allen andern Orten observirt wurde, angestellt werden.

Der Zenithsector womit die Dänischen Bestimmungen in Lauenburg, Lysabbel und Skagen, auch in Kopenhagen, in den Jahren 1819 und 1820 gemacht sind, ist eben derselbe, womit bei der englischen Gradmessung im Jahre 1802 vom verst. General \textsc{Mudge} beobachtet ist. Mit eben dem Instrumente wurde im Jahre 1818 gemeinschaftlich von englischen und französischen Gelehrten in Dünkirchen als dem nordlichsten Endpunkt der französischen Gradmessung eine Reihe von Beobachtungen gemacht, und nachher dasselbe vom engl. Gouvernement zu der Dänischen Gradmessung auf 2 Jahre geliehen. Alle diese Umstände machen es um so wünschenswerther, dass dieses Instrument auch bei der Hannoverschen Gradmessung gebraucht werde, und es wird dabei besonders wichtig und lehrreich sein, dasselbe mit dem hiesigen Reichenbachschen Meridiankreise vermittelst gleichzeitiger und in Einem Ort gemachten Beobachtungen zu vergleichen.

Es ist nicht zu zweifeln, dass für die Hannoversche Gradmessung dieses Instrument mit derselben Bereitwilligkeit werde hergeliehen werden, wie für die Dänische. — — — Ich füge noch folgende Umstände bei. Dieser von \textsc{Ramsdon} verfertigte Zenithsector gehört dem Board of Ordnance, und steht in letzter Instanz unter dem Herzog von \textsc{Wellington}, mittelbar aber, nach dem vor kurzem erfolgten Tode des General \textsc{Mudge}, unter dem Oberstlieutenant \textsc{Colby}.

Aus vorstehender Darstellung geht hervor, dass die Zeit des Anfangs der grössern zur Gradmessung gehörigen Operationen, die besondere Vorkehrungen erfordern, in diesem Augenblick sich noch nicht bestimmt angeben lässt. Auf alle Fälle aber wird im Laufe des gegenwärtigen Jahres nichts weiter geschehen können, als ein Theil der astronomischen Beobachtungen auf hiesiger Sternwarte (womit ich auch bereits einen Anfang gemacht habe) und höchstens einige Vorarbeiten in hiesiger Umgegend.

Göttingen den 11. August 1820.
\begin{flushright}C. F. \textsc{Gauss}.\end{flushright}

\par\bigskip
\pdfbookmark[0]{P. M. betreffend die Gegenwart des Hofr. Gauss bei einem Theil der Dänischen Gradmessung.}{orig-pm-gradmessung}\hypertarget{orig-pm-gradmessung}{}\zlabel{orig-pm-gradmessung}
\begin{center}\large P. M. BETREFFEND DIE GEGENWART DES HOFR. GAUSS, BEI EINEM THEIL DER OPERATION DER DÄNISCHEN GRADMESSUNG.\end{center}
\par
Über die in dem königl. Dänischen Gebiete angeordnete und dem Dänischen Astronomen \textsc{Schumacher} übertragene Gradmessung, ihren Zweck, die Vortheile, die man für die Wissenschaften davon zu erwarten berechtigt ist, so wie über die dabei angewandten Hülfsmittel habe ich schon früher die Ehre gehabt, Ew. — — einen unterthänigsten Bericht abzustatten. Es gereicht mir um so mehr zum Vergnügen, dass eben jetzt ein anderer Astronom, der Doctor \textsc{Olbers}. der auch im vorigen Jahre von den Operationen in Lauenburg Augenzeuge gewesen, in der Zeitschrift Allgemeine Geographische Ephemeriden (Bd. 17 Stück 3) mit den meinigen ganz übereinstimmende Ansichten dieser Unternehmung bekannt gemacht hat, da mein eignes Urtheil über die Persönlichkeit des Dänischen Astronomen insofern vielleicht befangen scheinen könnte, weil dieser früher (1809) seine letzte Ausbildung auf hiesiger Universität erhalten hatte.

\par\SourceLeaf{492}%
Im bevorstehenden Sommer wird derselbe zuerst auf der Nordspitze von Jütland die astronomischen Beobachtungen anstellen, und nachher theils in Lauenburg mit neuen Instrumenten die vorjährigen Messungen wiederholen und die Azimuthalbestimmungen machen, theils bei Hamburg eine Grundlinie, einige Meilen lang, messen. Nur für einen Theil der Operationen in Lauenburg und die Basismessung, nicht aber für die Operationen auf der Nordspitze von Jütland, wird meine Gegenwart gewünscht. Das Dänische Gouvernement, indem es meine Anwesenheit bei diesen delicaten Operationen gewünscht hat, scheint mir von der Ansicht ausgegangen zu sein, dass vereinte Berathung bei diesem lediglich zum Besten der Wissenschaft unternommenen Geschäft, förderlich sein werde, was durch blossen Briefwechsel der Natur der Sache nach nur unvollkommen oder gar nicht erreicht werden könne. Zweitens, da in Zukunft die ganze Gradmessung in extenso in einem eignen Werke der gelehrten Welt bekannt gemacht werden soll, wird die Anwesenheit eines Zeugen bei einigen der wichtigsten Operationen dazu dienen, die Authenticität zu verstärken. So wurden im Jahre 1798 zu der Basismessung bei Paris alle damals mit Frankreich nicht im Krieg begriffene Staaten von Frankreich eingeladen, qualificirte Astronomen abzuschicken, was auch von Dänemark, der Schweiz, Holland, Spanien und andern Staaten geschah. Diese beiden Rücksichten beziehen sich zunächst nur auf die Dänischen Gradmessungen für sich allein genommen. In der Voraussetzung, dass früh oder spät eine weitere Fortsetzung durch das Hannöversche angeordnet werden könnte, scheint es aber noch besonders wichtig zu sein, dass durch einen diesseitigen Astronomen das Vertrauen gehörig gewürdigt werden könne, welches diejenigen Operationen besonders verdienen, an welche eine solche Fortsetzung unmittelbar sich anschliessen müsste.

Nach diesen Betrachtungen bin ich sehr gern bereit, der mir schmeichelhaften Aufforderung Folge zu leisten, und werde ich den Dänischen Astronomen ersuchen, mich von der Zeit, wo jene Operationen werden vorgenommen werden, so früh als möglich zu benachrichtigen, damit ich mich bei meinen anderweitigen Geschäften danach einrichten könne. Mit den Vorlesungen wird dies wol keine Schwierigkeiten haben, da doch jene Operationen erst im Spätsommer anfangen werden. Leid wird es mir zwar thun, aller Wahrscheinlichkeit nach die in ihrer Art einzige am 7. Sept. eintreffende grosse ringförmige Sonnenfinsterniss hier nicht mehr beobachten zu können; allein ich werde mich damit beruhigen, dass theils dieselbe hier doch durch den Prof. \textsc{Harding} wird beobachtet werden können, theils, dass dieselbe auch im Holsteinischen gleichfalls ringförmig erscheinen und es leicht thunlich sein wird, dort gute, wenn auch den hiesigen nicht ganz gleich kommende Hülfsmittel zur Beobachtung dieses merkwürdigen Phänomens herbeizuschaffen. — — —

Göttingen den 27. Februar 1820.
\begin{flushright}C. F. \textsc{Gauss}.\end{flushright}

\par\bigskip\Needspace{8\baselineskip}
\pdfbookmark[0]{P. M. betreffend die Hannoversche Gradmessung.}{orig-pm-hannoversche-gradmessung}\hypertarget{orig-pm-hannoversche-gradmessung}{}\zlabel{orig-pm-hannoversche-gradmessung}
\begin{center}\large P. M. BETREFFEND DIE HANNOVERSCHE GRADMESSUNG.\end{center}
\par
— — — Ich habe bereits in meinem frühern Bericht das für dieses Geschäft unentbehrliche Bedürfniss mehrerer Hauptinstrumente auseinandergesetzt. Solange es sogar noch ungewiss war, woher dieselben zu erhalten stehen würden, konnte natürlich mit den Operationen selbst noch kein Anfang gemacht werden, einige astronomische Vorarbeiten auf hiesiger Sternwarte, womit ich schon im vorigen Sommer angefangen, abgerechnet. Inzwischen habe ich jene Hauptbedürfnisse, namentlich einen grössern möglichst vollkommenen Theodolithen und ein sogenanntes Universalinstrument bei dem ersten jetzt lebenden Künstler, von \textsc{Reichenbach} in München, bestellt, welcher nicht nur diese Bestellung angenommen, sondern auch diese Instrumente resp. Anfang Mai und im Juli d. J. zu liefern versprochen hat.

\par\SourceLeaf{493}%
Ich habe inzwischen auf mehrern Wegen solche Nachrichten einzuziehen gesucht, die in mehrfacher Beziehung für die Hannoversche Gradmessung wichtig sein werden. So wie diese ihre grössere Wichtigkeit dadurch erhält, dass sie einerseits die Fortsetzung der ausgedehnten Dänischen Messung ist, und andererseits einer noch viel ausgedehntern Fortsetzung nach Süden fähig ist, gereicht es mir zur Freude, jetzt anführen zu können, dass ein bedeutender Theil der letztern Operationen, die früher nur als möglich und wünschenswerth dargestellt werden konnten, bereits wirklich gemacht ist. Das Königl. Preussische Gouvernement nemlich, welches mehrere Hauptprovinzen der preussischen Monarchie vermessen zu lassen beabsichtigt, und dieser Vermessung, nach den gegenwärtig als allein zulässig anerkannten Grundsätzen zuvörderst eine grosse Triangulation zur Grundlage dienen lässt, hat bereits diejenige Triangulation \textit{wirklich} ausführen lassen, wodurch die preussischen Rheinprovinzen mit den ältern verbunden werden, und die sich durch das Nassau'sche, Kurhessen, Thüringen u.\,s.\,w. bis Halle erstreckt. Durch den K. Pr. Generallieutenant von \textsc{Müffling} habe ich diese Triangulation vollständig mitgetheilt erhalten, und mich, nach eigner sorgfältiger Prüfung überzeugt, dass sie mit grosser Sorgfalt und Genauigkeit ausgeführt ist, so dass sie den Triangulationen bei den besten Gradmessungen nicht nur beigesellt werden kann, sondern einige selbst noch übertrifft. Diese Dreiecke gehen nun zum Theil ganz nahe an den südlichen Grenzen des Königr. Hannover vorbei, und wenn daher meine eignen künftigen Messungen gehörig an jene angeschlossen werden, wozu der General-Lieut. von \textsc{Müffling} mir bereits die nöthigsten Renseignements ertheilt hat, so wird die Dänisch-Hannoversche Gradmessung bereits von selbst bis zur Sternwarte Seeberg bei Gotha und bis zum Inselsberge fortgesetzt sein, so wie in S. W. dadurch und durch die Darmstädtschen und Französischen Messungen die Verbindung mit den Sternwarten von Mannheim und Paris erzielt sein wird.

Auch über die während der französischen Occupation in den Jahren 1803—1805 durch den franz. Obersten \textsc{Epailly} im Kurfürstenthum Hannover ausgeführten Messungen, deren vollständige Mittheilung auf diplomatischem Wege zu erhalten, früher vergeblich versucht ist, habe ich auf mehrern Wegen und zum Theil direct von dem Dépot de la guerre, mehrere wichtige wenn gleich unvollständige Nachrichten erhalten, und ich habe noch einige Hoffnung, die \textit{sämmtlichen} Dreiecke mitgetheilt zu bekommen. Sollte in Zukunft einmal eine allgemeine Triangulirung des ganzen Königreichs Hannover beschlossen werden, wozu die Gradmessung von Hamburg bis zur südlichen Grenze des Königreichs die solideste Grundlage liefern wird, so würde unstreitig der Besitz jener \textsc{Epailly}'schen Messungen überaus nützlich werden können: das, was ich davon mitgetheilt erhalten habe, setzt mich zum wenigsten in den Stand, auf eine solche eventuelle Benutzung bei der Anordnung meiner eignen Dreiecke in Voraus Rücksicht zu nehmen, und solche gewissermassen vorzubereiten. — Unter den Actenstücken, die \textsc{Epailly}'sche Messung betreffend, die mir zu Händen gekommen sind, befindet sich übrigens auch ein Rapport des Obersten \textsc{Epailly} selbst, an den General \textsc{Samson} gerichtet, wodurch ich freilich schon im Voraus mit den grossen durch mancherlei Localumstände besonders im Lüneburgischen entstehenden \textit{Schwierigkeiten} der Triangulationen bekannt geworden bin; Schwierigkeiten, die der Französische Geodät selbst im ‘pays conquis’ fast unüberwindlich fand, und die ich nur unter kräftiger Unterstützung des Gouvernements und der betreffenden Behörden, zu besiegen hoffen darf.

Auch wegen mannigfaltiger anderer Bedürfnisse für die bevorstehenden Messungen habe ich im Laufe dieses Winters angemessene Vorkehrungen getroffen. Der erwartete grosse \textsc{Reichenbach}'sche Theodolith ist für die definitive allerschärfste Messung der Winkel bestimmt. Allein für die Aufsuchung der Standpunkte, die Recognoscirung der von jedem sichtbaren Punkte und die vorläufigen Messungen ist ein anderer Theodolith erforderlich, der leicht zu transportiren, schnell aufzustellen und zu handhaben ist, nicht zu gedenken, dass das Hauptinstrument auch die grösste Schonung erfordert. Zu jenem Zwecke

\SourceLeaf{494}%
sind die Theodolithen, wie sie der englische Künstler \textsc{Troughton} verfertigt, am bequemsten und brauchbarsten. Der Prof. \textsc{Schumacher} hat die Gefälligkeit gehabt, mir den seinigen zu diesem Behuf für den Einkaufspreis wieder abzutreten, indem er bis zu der Zeit, wo er selbst wieder in diesem Jahre einen solchen nöthig hat, einen andern aus England zu erhalten hofft. — Manche Winkelmessungen werden sich nicht gut anders, als bei Nacht durch Argandsche Lampen mit parabolischem Reverberes, die auf sehr grosse Weiten sichtbar gemacht werden können, anstellen lassen. Damit es in vorkommenden Fällen daran nicht fehle, habe ich mehrere solche Reverberes bei einem sehr geschickten Künstler, der auch ähnliche Arbeiten für die preussischen Messungen geliefert hat, dem Hof-Mechanikus \textsc{Körner} in Jena, bestellt, der solche auf Ostern zu vollenden versprochen hat. Mehrerer anderer in Voraus besprochener Apparate hier nicht zu gedenken.

Nach allen diesen Vorkehrungen glaube ich nun die Arbeiten im bevorstehenden Frühjahr anfangen zu können. Wenn die Künstler alle ihre Versprechungen gehörig inne halten, wird das Werk dann immer rasch fortschreiten können. Auf alle Fälle aber werden die mannigfaltigen Vorarbeiten, Bereisungen der Gegenden, Aussuchung der Stationen, Erbauungen von Signalthürmen, vorläufige Messungen u. dergl. — (der vorhinerwähnte Theodolith von \textsc{Troughton} ist bereits in meinen Händen) — erst mehrere Monate ausfüllen, und selbst den widrigen Fall angenommen, dass, nachdem die Vorarbeiten so weit vorgeschritten wären, dass die Messungen selbst beginnen könnten, doch der erwartete grössere \textsc{Reichenbach}'sche Theodolith noch nicht abgeliefert wäre, würde die Arbeit nicht still zu stehen brauchen, da ich im Nothfall mit denjenigen Winkelmessungen anfangen könnte, wozu die anderweitigen Hülfsmittel der Sternwarte zureichen. Ja im allerschlimmsten Fall, der hoffentlich nicht eintreten wird, dass die Ablieferung des Theodolithen noch länger verzögert würde, würde ich nur in der Ordnung der Arbeiten die Abänderung eintreten lassen, dass ich den Rest des Sommers zu den astronomischen Arbeiten mit dem Zenithsector hier in Göttingen verwende, die sonst, wenn der ganze Sommer dem Triangulationsgeschäft gewidmet werden kann, einer spätern Zeit vorbehalten bleiben.

Göttingen, den 20. März 1821.
\begin{flushright}C. F. \textsc{Gauss}.\end{flushright}

\par\bigskip\Needspace{13\baselineskip}
\pdfbookmark[0]{Druckfehler.}{orig-druckfehler}\hypertarget{orig-druckfehler}{}\zlabel{orig-druckfehler}
\begin{center}\large DRUCKFEHLER.\end{center}
\par\noindent Seite 296 statt:
\begin{center}
\begin{tabular}{c|c|c|c}
\(Q+q\)&\(P+p\)&\(\log m\)&\(k\)\\
&&\(+\)&\\
\(52^{\circ}\ 30^{\prime}\)&\(52^{\circ}\ 32^{\prime}\ 1^{\prime\prime}78428\)&&\(0^{\prime\prime}006\)
\end{tabular}
\end{center}
\noindent lies:
\begin{center}
\begin{tabular}{c|c|c|c}
\(Q+q\)&\(P+p\)&\(\log m\)&\(k\)\\
&&\(-\)&\\
\(52^{\circ}\ 30^{\prime}\)&\(52^{\circ}\ 32^{\prime}\ 1^{\prime\prime}78428\)&&\(0^{\prime\prime}006\)
\end{tabular}
\end{center}

\clearpage
\SourceLeaf{495}%
\fancyhead[L]{\small INHALT.}
\pdfbookmark[0]{Inhalt.}{orig-inhalt}\hypertarget{orig-inhalt}{}\zlabel{orig-inhalt}
\begin{center}\Large INHALT.\par\bigskip GAUSS WERKE BAND IV.\par\medskip\large WAHRSCHEINLICHKEITSRECHNUNG UND GEOMETRIE.\end{center}
\begingroup\fontsize{10.5}{13}\selectfont\interlinepenalty=10000
\par\medskip\Needspace{5\baselineskip}
\begin{center}WAHRSCHEINLICHKEITSRECHNUNG.\end{center}
\par\medskip\Needspace{5\baselineskip}
\noindent\textit{Abhandlungen.}\par
\par\noindent\hangindent=1em Theoria combinationis observationum erroribus minimis obnoxiae. Pars prior \hfill\penalty0\hbox{}\nobreak\hfill\mbox{1821 Febr. 15 Seite 1}\par
\par\noindent\hangindent=1em Pars posterior . . . . . . . . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1823 Febr. 2 — 27}\par
\par\noindent\hangindent=1em Supplementum theoriae combinationis observationum erroribus minimis obnoxiae . . . . . . . . . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1826 Sept. 16 — 55}\par
\par\medskip\Needspace{5\baselineskip}
\noindent\textit{Anzeigen eigner Abhandlungen.}\par
\par\noindent\hangindent=1em Theoria combinationis observationum erroribus minimis obnoxiae. Pars prior \hfill\penalty0\hbox{}\nobreak\hfill\mbox{1821 Febr. 26 — 95}\par
\par\noindent\hangindent=1em Pars posterior . . . . . . . . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1823 Febr. 24 — 100}\par
\par\noindent\hangindent=1em Supplementum theoriae combinationis observationum etc. . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1826 Sept. 25 — 104}\par
\par\medskip\Needspace{5\baselineskip}
\noindent\textit{Aufsatz.}\par
\par\noindent\hangindent=1em Bestimmung der Genauigkeit der Beobachtungen . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1816 März . . — 109}\par
\par\medskip\Needspace{5\baselineskip}
\noindent\textit{Nachlass.}\par
\par\noindent\hangindent=1em Anwendung der Wahrscheinlichkeitsrechnung auf die Bestimmung der Bilanz für Witwenkassen . . . . . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1845 Jan. 9 — 119}\par
\par\noindent\hangindent=1em Tafeln zur Bestimmung von Leibrenten . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{— 174}\par
\par\noindent\hangindent=1em Einrichtung und Gebrauch dieser Tafeln . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{— 184}\par
\par\medskip\Needspace{5\baselineskip}
\begin{center}GEOMETRIE.\end{center}
\par\medskip\Needspace{5\baselineskip}
\noindent\textit{Abhandlungen.}\par
\par\noindent\hangindent=1em Allgemeine Auflösung der Aufgabe die Theile einer gegebenen Fläche auf einer andern gegebenen Fläche so abzubilden, dass die Abbildung dem Abgebildeten in den kleinsten Theilen ähnlich wird . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1822 Dec. . . — 189}\par
\par\noindent\hangindent=1em Disquisitiones generales circa superficies curvas . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1827 Oct. 8 — 217}\par
\par\noindent\hangindent=1em Untersuchungen über Gegenstände der höhern Geodaesie. Erste Abhandlung \hfill\penalty0\hbox{}\nobreak\hfill\mbox{1843 Oct. 23 — 259}\par
\par\noindent\hangindent=1em Zweite Abhandlung . . . . . . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1846 Sept. 1 — 301}\par
\endgroup

\par\SourceLeaf{496}%
\begingroup\fontsize{10.5}{13}\selectfont\interlinepenalty=10000
\par\medskip\Needspace{5\baselineskip}
\noindent\textit{Anzeigen eigner Abhandlungen.}\par
\par\noindent\hangindent=1em Disquisitiones generales circa superficies curvas . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1827 Nov. 5 Seite 341}\par
\par\noindent\hangindent=1em Untersuchungen über Gegenstände der höhern Geodaesie. Erste Abhandlung \hfill\penalty0\hbox{}\nobreak\hfill\mbox{1843 Nov. 6 — 347}\par
\par\noindent\hangindent=1em Zweite Abhandlung . . . . . . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1846 Sept. 28 — 352}\par
\par\medskip\Needspace{5\baselineskip}
\noindent\textit{Anzeigen nichteigner Schriften.}\par
\par\noindent\hangindent=1em \textsc{Mollweide}. De methodo ab Archimede adhibita ad rationem, in qua inter se sunt latus trianguli et radius circuli circumscripti, numeris veritati proxime exprimendam . . . . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1808 Januar 9 — 357}\par
\par\noindent\hangindent=1em \textsc{Monge}. Géométrie descriptive . . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1813 Juli 31 — 359}\par
\par\noindent\hangindent=1em J. \textsc{Herschel}. Über eine merkwürdige Anwendung des \textsc{Cotes}ischen Lehrsatzes \hfill\penalty0\hbox{}\nobreak\hfill\mbox{1814 Febr. 14 — 361}\par
\par\noindent\hangindent=1em \textsc{Mollweide}. Über eine dunkle Stelle in \textsc{Plato}’s Menon . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1814 Mai 2 — 361}\par
\par\noindent\hangindent=1em \textsc{Kries}. Lehrbuch der mathematischen Geographie . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1814 Juni 13 — 363}\par
\par\noindent\hangindent=1em \textsc{Schwab}. Commentatio in primum elementorum \textsc{Euclidis} librum, qua veritatem geometriae principiis ontologicis niti evincitur, omnesque propositiones, axiomatum geometricorum loco habitae, demonstrantur . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1816 April 20 — 364}\par
\par\noindent\hangindent=1em \textsc{Metternich}. Vollständige Theorie der Parallel-Linien . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1816 April 20 — 364}\par
\par\noindent\hangindent=1em \textsc{Müller}. Theorie der Parallelen . . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1822 Oct. 28 — 368}\par
\par\noindent\hangindent=1em Opérations géodésique et astronomiques pour la mesure d’un arc du parallèle moyen, exécutées en Piemont et Savoie en 1821, 1822, 1823 . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1830 Febr. 27 — 370}\par
\par\noindent\hangindent=1em Mémorial du dépôt général de la guerre, imprimé par ordre du ministre. Paris 1826 . . . 1829 . . . . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1830 April 29 — 381}\par
\par\medskip\Needspace{5\baselineskip}
\noindent\textit{Verschiedene Aufsätze.}\par
\par\noindent\hangindent=1em Bestimmung der grössten Ellipse welche die vier Seiten eines gegebenen Vierecks berührt . . . . . . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1810 August — 385}\par
\par\noindent\hangindent=1em Die merkwürdigen Punkte eines Dreieckes . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1810 — 393}\par
\par\noindent\hangindent=1em Das Viereck im Kreise . . . . . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1810 — 397}\par
\par\noindent\hangindent=1em Ein Kreis welcher drei gegebene Kreise berührt . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1810 — 399}\par
\par\noindent\hangindent=1em Grundformeln der sphaerischen Trigonometrie . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1810 — 401}\par
\par\noindent\hangindent=1em Das vollständige Fünfeck und seine Dreiecke . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1823 Novemb. — 406}\par
\par\noindent\hangindent=1em Geometrische Aufgabe aus der Schiffahrtskunde . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1850 — 407}\par
\par\medskip\Needspace{5\baselineskip}
\noindent\textit{Gradmessung und Landesvermessung.}\par
\par\noindent\hangindent=1em Allgemeines Coordinaten-Verzeichniss . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1844 Dec. 13 — 413}\par
\par\noindent\hangindent=1em \textsc{Schering}. Bemerkungen . . . . . . . . . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{— 446}\par
\par\noindent\hangindent=1em Abrisse der auf den verschiedenen Stationen der Gradmessung 1821, 1822, 1823, und deren Fortsetzung bis Jever 1824, 1825 festgesetzten Richtungen . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{— 449}\par
\par\noindent\hangindent=1em Abrisse der Messungen im Eichsfelde 1828 . . . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{— 465}\par
\par\noindent\hangindent=1em Abrisse der Messungen in Westfalen 1829 . . . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{— 466}\par
\par\noindent\hangindent=1em Abrisse der Messungen in Ostfriesland 1830. 1881 . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{— 467}\par
\par\noindent\hangindent=1em Abrisse der Messungen im Lüneburgschen 1831. 1832 . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{— 470}\par
\par\noindent\hangindent=1em Abrisse der Messungen im Harze 1833 . . . . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{— 472}\par
\par\noindent\hangindent=1em Abrisse der Messungen an der Mittelweser 1833 . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{— 483}\par
\par\noindent\hangindent=1em Abrisse der Messungen an der Oberweser 1836 . . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{— 473}\par
\par\noindent\hangindent=1em Abrisse der Messungen in der Allergegend 1838 . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{— 475}\par
\par\noindent\hangindent=1em Abrisse der Messungen in Ostfriesland 1841 . . . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{— 476}\par
\endgroup

\par\SourceLeaf{497}%
\begingroup\fontsize{10.5}{13}\selectfont\interlinepenalty=10000
\par\noindent\hangindent=1em Abrisse der Messungen im Bremischen 1839. 1843. 1844 . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{Seite 478}\par
\par\noindent\hangindent=1em Abrisse aus der Vereinigung der Messungen vom Jahre 1843. 1844 . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{— 480}\par
\par\noindent\hangindent=1em Bericht über die Resultate der trigonometrischen Messungen . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1848 März 15 — 481}\par
\par\noindent\hangindent=1em Entwurf zur Gradmessung . . . . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1819 Mai 30 — 484}\par
\par\noindent\hangindent=1em Über die Fortsetzung der Dänischen Gradmessung durch Hannover . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1820 Aug. 11 — 485}\par
\par\noindent\hangindent=1em Über \textsc{Gauss} Gegenwart an einem Theil der Operationen der Dänischen Gradmessung . . . . . . . . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1820 Febr. 27 — 486}\par
\par\noindent\hangindent=1em Promemoria betreffend die Hannoversche Gradmessung . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1821 März 20 — 487}\par
\endgroup
\par\bigskip\Needspace{7\baselineskip}\begin{center}GÖTTINGEN,\par\medskip GEDRUCKT IN DER DIETERICHSCHEN UNIVERSITÄTS-DRUCKEREI\par\medskip\textsc{W. Fr. Kaestner.}\end{center}

\clearpage
\endgroup
\clearpage
\markboth{}{}
\renewcommand{\EdPrefix}{en-}
\pdfbookmark[-1]{Part II. English translation}{en-edition}
\hypertarget{part-en}{}\zlabel{part-en}
\begingroup
\providecommand{\GaussBetaFont}{}
\GaussNewcommand{\varbeta}{\mathord{\text{\GaussGlyph{03D0}{GaussBetaSymbol.pdf}}}}
\setlength{\parindent}{1.2em}\setlength{\parskip}{0pt plus .3pt}
\setlength{\emergencystretch}{1.4em}
\pagestyle{fancy}\fancyhf{}
\fancyhead[L]{\small COMBINATION OF OBSERVATIONS}
\fancyfoot[C]{\thepage}\GaussNewcommand{\headrulewidth}{.25pt}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{native-#1}{}\label{native-#1}}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{theoria-prior-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\GaussNewcommand{\thefootnote}{*)}
\GaussNewcommand{\HistoricalNote}[1]{\footnote{\csname HistoricalNoteText#1\endcsname}}
\widowpenalty=10000\clubpenalty=10000\displaywidowpenalty=10000
\raggedbottom
\GaussNewcommand{\BareRoot}[2][]{\mathord{{}^{#1}\!\surd}#2}
\ifdefined\ReaderWideBox\else\newsavebox{\ReaderWideBox}\fi
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}}


\frontmatter
\thispagestyle{empty}\begin{center}\vspace*{-.65in}{\Large\bfseries Carl Friedrich Gauss\par}\bigskip{\Large Works, Volume IV\par}\bigskip{\large Theory of the Combination of Observations Subject to the Smallest Errors\par}\medskip{\large First Part, Second Part and Supplement\par}\end{center}\smallskip\begingroup\small\setlength{\baselineskip}{11.0pt}\noindent AI-translated into English from the historical Latin and German. The German volume titles are AI-translated into English. This reader contains the historical volume titles, the formal First Part title and the complete First Part, Articles 1--22, including both author footnotes, and the formal and repeated titles of the complete Second Part, Articles 23--40, including the author footnote. The complete Supplement follows, with its formal and repeated titles, Articles 1--25 and all four author footnotes. The complete notices of 26 February 1821, 24 February 1823 and 25 September 1826 from the Göttingische gelehrte Anzeigen are also included, followed by the complete Determination of the Accuracy of Observations of 1816, Articles 1--8, with its handwritten note and numerical tables. The complete posthumous Section I, \textit{General overview of the method}, on the balance sheet of widows\textquotesingle\ funds, signed 9 January 1845 and including its author footnote, follows. The complete Section II, \textit{Investigation of the present condition of the professors\textquotesingle\ widows\textquotesingle\ fund at Göttingen}, follows, with its preface, both divisions, all author notes and the closing balance signed 2 November 1845. The complete Section III, the commission report with all four author footnotes and its accompanying note, follows. The complete balance report signed 19 October 1851 follows, including the nine balance items and the closing recommendations. The accompanying editorial introduction and all 134 entries of the membership table follow. The complete annuity work follows, including its title, all ten tables, explanatory notes, worked examples and Schering's closing remarks. The complete mapping paper follows, with both titles, its preface, Articles 1--14, the author footnote and the marginal remarks. The complete 1827 paper on curved surfaces follows, with both titles, all 29 articles and its author footnote. The complete first higher-geodesy memoir follows, with both titles, the preface, all 17 articles, both author footnotes, and the appended tables. The complete second higher-geodesy memoir follows, with both titles, the introduction, Articles 18--35 and the appended table. Complete notices cover curved surfaces (1827), higher geodesy (1830, 1843, 1846), Mollweide on Archimedes (1808), Monge and Hachette (1813), Herschel, Mollweide and Kries (1814), parallel lines (1816, 1822), and the French military journal (1830). Also included are the 1810 ellipse paper, the Carnot additions from \textit{Werke} and the geometrical solutions of 1823 and 1850, and the complete general register of coordinates with Schering’s remarks. The survey outlines (pp.~449--480), including the Danish tables, are followed by the degree-survey reports, plans and memoranda, the errata, contents and printer’s imprint. The contents retain the original page references.\par\medskip\noindent Historical author: Carl Friedrich Gauss. Volume issued by the Royal Society of Sciences at Göttingen, 1873. The First Part was presented on 15 February 1821 and published in 1823. Historical source text and portrait are public domain; translation and typesetting are AI-produced. The historical original is retained separately.\par\endgroup\clearpage

\thispagestyle{empty}\begingroup\fontsize{9}{11}\selectfont\raggedright\noindent{\Large\bfseries Translation sources and terminology\par}\medskip\noindent The Latin text is from Carl Friedrich Gauss, \textit{Werke}, Band IV (Göttingen, 1873), issued by the Royal Society of Sciences at Göttingen. The original-language editable transcription and its historical portrait are available in the \href{https://github.com/KokunoYumeto/gauss-collected-works/releases/tag/gauss-original-language-2026-10-24}{original-language edition}. The modern source encoding and typesetting are credited to OpenAI GPT-6 Astra, max; this English translation and its typesetting are AI-produced.\par\medskip\noindent Related English mathematical-argument usage was consulted in James Caddall Morehead and Adam Miller Hiltebeitel’s \textit{General Investigations of Curved Surfaces of 1827 and 1825} (1902), \href{https://www.gutenberg.org/ebooks/36856}{Project Gutenberg 36856, TeX edition}. Related German quantity and mathematical-argument usage was consulted in H. Maser’s translation and edition, \textit{Carl Friedrich Gauss’ Untersuchungen über höhere Arithmetik} (1889), \href{https://archive.org/details/carlfriedrichga00gausgoog}{historical digitized edition}. These works are not parallel translations of the observation theory. The German notice of 26 February 1821 (pp. 100--105) is translated here in full; it also supplied related error and probability terminology for the First Part. No human translation prose or formulas are taken from Morehead--Hiltebeitel or Maser. Historical publication titles remain in the original. Exact versions and URLs are retained in \texttt{CITATIONS.bib}.\par\medskip\noindent For the Second Part, related English expression, substitution and mathematical-argument usage in Morehead and Hiltebeitel and related German quantity, substitution and equation usage in Maser were consulted. These are not parallel translations, attestations of the historical wording or authority for the formulas or proof. No human running prose or modern formulas are adopted. The German notice of 1821 was consulted for the First Part only. The Second Part was presented on 2 February 1823 and published in 1823.\par\medskip\noindent For the Supplement, related English derivative, expression, substitution and mathematical-argument usage in Morehead and Hiltebeitel and related German quantity, substitution and equation usage in Maser were consulted. These are not parallel translations or attestations of the historical wording, and are not authority for the formulas or proof. No human running prose or modern formulas are adopted. The German notice of 1821 was consulted for the First Part only. The Supplement was presented on 16 September 1826 and published in 1828.\par\medskip\noindent The complete German notices of 24 February 1823 and 25 September 1826, and the complete \textit{Bestimmung der Genauigkeit der Beobachtungen} from the March--April 1816 issue of \textit{Zeitschrift für Astronomie}, are translated directly from the historical German reprinted in \textit{Werke}, Band IV. The journal editors B. von Lindenau and J. G. F. Bohnenberger and the handwritten note retain their source credits. The reviewer’s voice in the notices remains distinct from Gauss’s voice in the accuracy paper. The original German texts are supplied separately.\par\medskip\noindent The posthumous \textit{General overview of the method} is translated directly from the German in \textit{Werke}, Band IV; the German original is supplied separately. Related actuarial terminology was consulted in the \href{https://afc.soa.org/}{Society of Actuaries\textquotesingle\ AFC glossary} and the \href{https://service.destatis.de/DE/leibrentenrechner/}{Statistisches Bundesamt\textquotesingle s Leibrentenrechner}; \textit{Versur} was consulted in \href{https://www.duden.de/rechtschreibung/Versur}{Duden online}. These are terminology references, not parallel translations or sources for Gauss\textquotesingle s formulas.\par\medskip\noindent Section II is also translated directly from the German in \textit{Werke}, Band IV; the original is retained separately. Gauss\textquotesingle s quotations and notes retain their source attributions to Brandes, University Councillor O., Meiners, Quetelet, Price and J. A. Kritter, whose complete opinion is dated 19 July 1794. Gauss also attributes mortality tables to Brune and Deparcieux. The same modern actuarial references serve terminology only.\Needspace{8\baselineskip}
\par\medskip\noindent The complete Section III, \textit{Commissionsbericht}, and its accompanying \textit{Note zum Commissionsberichte} are translated directly from the German in \textit{Werke}, Band IV. The commission's voice, its quotation from Minister Nebenius's \textit{Über die Herabsetzung der Zinsen der öffentlichen Schulden} (pp. 129 and 21), and its references to the three other widows' funds retain their historical attributions.\par\medskip\noindent Historical spouse-title usage was consulted in Johann Christoph Gottsched's \textit{Grundlegung der deutschen Sprachkunst}, Section 30, in \textit{Ausgewählte Werke}, edited by Joachim Birke and P. M. Mitchell, vol. 8 (Walter de Gruyter, Berlin and New York, 1968--1987), \href{https://www.textgridrep.org/browse/nkxb.0}{TextGrid Digitale Bibliothek, 2012}, \texttt{textgrid:nkxd.0}, revision 0; and in Sabine Krome's \href{https://grammis.ids-mannheim.de/fragen/3050}{\textit{Frau Professor oder Frau Professorin? --- Kongruenz bei Anreden und Titeln}}, IDS grammis, last modified 2 May 2024. These are lexical references; widowhood is identified from the fund's pension context. TextGrid credits its annotations and metadata under CC BY 3.0 DE and identifies the underlying historical text as public domain.
\par\medskip\noindent The complete balance report signed 19 October 1851, with its balance table for 1 October 1851, is translated directly from the German in \textit{Werke}, Band IV. The entry \textit{Punktation} in \href{https://www.duden.de/rechtschreibung/Punktation}{Duden online}, Cornelsen Verlag GmbH, was consulted for lexical usage; it is not a source for the fund's legal history or Gauss's calculations. The entry \textit{Kopialien} in \href{https://www.duden.de/rechtschreibung/Kopialien}{Duden online}, Cornelsen Verlag GmbH, was consulted for the historical term for copying fees; this is lexical usage only. Related English financial usage was consulted in the \href{https://de.pons.com/\%C3\%BCbersetzung/englisch-deutsch/redeemable}{PONS English--German entry \textit{redeemable / non-redeemable}}, PONS Langenscheidt GmbH, Stuttgart. This is a terminology reference, not a source for the fund's particular securities terms or calculations.
\par\medskip\noindent The accompanying historical editorial introduction and its table of 134 former members are translated from the German printed in \textit{Werke}, Band IV. The editor\textquotesingle s statements and attribution of mortality tables to Brune remain distinct from Gauss\textquotesingle s signed report. The German original is retained separately.
\par\medskip\noindent The complete annuity work, including its formal title, all ten tables, explanations, worked examples and Schering's closing remarks, is translated directly from the German in \textit{Werke}, Band IV. The historical editorial explanations remain marked by brackets, and Schering's closing remarks retain his first-person voice, distinct from Gauss's notes. Related English usage for single life and joint life annuities was consulted in the \href{https://afc.soa.org/}{Society of Actuaries\textquotesingle\ AFC Technical Terms}. These are terminology references; the historical text supplies the payment conditions. No modern formula or numerical value is adopted.
\par\medskip\noindent The complete mapping paper by Gauss, with both titles, its preface, Articles 1--14, the author footnote and the marginal remarks, is translated from the German in \textit{Werke}, Band IV. Its historical English translation in the \href{https://archive.org/details/philosophicalmax04lond}{\textit{Philosophical Magazine and Annals of Philosophy}}, New Series, vol. 4 (1828), was consulted in machine-readable OCR on pp. 104--113 and 206--215. Several short English formulations in the surface definition and Articles 4--6, 8--10 and 12--14 follow that translation. Its translator is not identified in the opening. The formulas retain the German source's notation.
\par\medskip\noindent German terminology for complex quantities was compared with Ulrich Görtz's \textit{Lineare Algebra I, WS 2020/21}, version of 21 February 2025, \href{https://math.ug/la1-ws2021/sect0017.html}{section 4.1, Die komplexen Zahlen}.
\par\medskip\noindent The corresponding English translation by James Caddall Morehead and Adam Miller Hiltebeitel was consulted for the complete 1827 paper on curved surfaces, Articles 1--29, in the \href{https://www.gutenberg.org/ebooks/36856}{Project Gutenberg 36856 TeX edition}. The 1873 Latin text governs the formulas and the title matter. The \href{https://www.didaktik.mathematik.uni-wuerzburg.de/projekt/mathei/kugelgeo/einfuehr.html}{University of Würzburg introduction to spherical geometry} supplied related German terminology.
\par\medskip\noindent The unsigned title vignette is from the \href{https://commons.wikimedia.org/w/index.php?oldid=1179960952}{1870 second printing of \textit{Werke} I}, digitized from the University of California Libraries copy. The same design appears on the \href{https://gdz.sub.uni-goettingen.de/id/PPN236005081}{1873 Göttingen title leaf}. \href{https://creativecommons.org/publicdomain/mark/1.0/}{Public Domain Mark 1.0}.
\par\endgroup\clearpage

\mainmatter
\thispagestyle{empty}\SourceLeaf{002}
\vspace*{1in}
\begin{center}
{\Large\bfseries CARL FRIEDRICH GAUSS WORKS\par}
\vspace{.45in}
{\large\bfseries VOLUME IV.\par}
\end{center}
\clearpage
\thispagestyle{empty}\SourceLeaf{004}
\begin{center}
{\Large\bfseries CARL FRIEDRICH GAUSS\par}
\vspace{.25in}
{\Huge\bfseries WORKS\par}
\vspace{.3in}
{\large\bfseries FOURTH VOLUME.\par}
\vspace{.4in}
\includegraphics[height=2.45in]{en_gauss_title_vignette_1870.jpg}
\vspace{.4in}

{\small EDITED\par}
\medskip
{\small BY THE\par}
\medskip
{\normalsize ROYAL SOCIETY OF SCIENCES\par}
\smallskip
{\small AT\par}
\medskip
{\large GÖTTINGEN\par}
\smallskip
1873.
\end{center}
\clearpage
\thispagestyle{empty}\SourceLeaf{006}
\begin{center}
\vspace*{.25in}
{\Large THEORY\par}
\vspace{.3in}
{\Large\bfseries OF THE COMBINATION OF OBSERVATIONS\par}
\vspace{.2in}
{\large SUBJECT TO THE SMALLEST ERRORS\par}
\vspace{.4in}
{\large FIRST PART\par}
\vspace{.45in}
{\small BY\par}
\vspace{.3in}
{\large CARL FRIEDRICH GAUSS\par}
\vspace{.45in}
{\small PRESENTED TO THE ROYAL SOCIETY OF SCIENCES 1821. FEBR. 15.\par}
\vspace{.4in}
\rule{.9\linewidth}{.3pt}\par
\smallskip
{\small Commentationes societatis regiae scientiarum Gottingensis recentiores. Vol.\,v.\par}
\smallskip
{\small Göttingen \textsc{mdcccxxiii}.\par}
\smallskip
\rule{.9\linewidth}{.3pt}
\end{center}
\clearpage
\SourceLeaf{008}
\begin{center}
{\large THEORY\par}
\medskip
{\Large\bfseries OF THE COMBINATION OF OBSERVATIONS\par}
\medskip
{\large SUBJECT TO THE SMALLEST ERRORS.\par}
\medskip
{\large\textsc{First Part.}\par}
\medskip
\rule{.22\linewidth}{.3pt}
\end{center}
\Article{1}
However much care is taken in making observations concerned with the magnitudes of natural things, they nevertheless always remain subject to larger or smaller errors. Errors of observation are usually not simple, but arise from several sources at once: two kinds of these sources must be carefully distinguished. Some causes of error are such that their effect in any observation depends on variable circumstances between which and the observation itself no essential connection is understood: the errors arising from these causes are called irregular or random, and insofar as those circumstances cannot be subjected to calculation, the same holds for the errors themselves. Such are the errors arising from the imperfection of the senses, and also from irregular external causes, e.g. the quivering motion of the air, which slightly disturbs vision: several defects of even the best instruments must also be included here, e.g. roughness of the inside of spirit levels, lack of absolute stability, etc. Other causes of error, by contrast, by their nature produce in all observations of the same kind an effect that is either absolutely constant, or at least one whose magnitude depends, according to a definite law, solely on circumstances regarded as essentially connected with the observation. Errors of this kind are called constant or regular.

It is evident, moreover, that this distinction is relative to some extent, and depends on the wider or narrower sense in which the notion of observations belonging to the same kind is taken. For example, irregular defects in the graduation of instruments for measuring \SourceLeaf{009}angles produce a constant error whenever the question is merely one of repeating the observation of a particular angle indefinitely, since the same faulty divisions are always used in this case: on the other hand, the error arising from this source can be regarded as random whenever the question is indefinitely one of measuring angles of any magnitude, provided there is no table showing the amount of error in the individual divisions.

\Article{2}
Strictly speaking, the consideration of regular errors is excluded from our purpose. It is the observer's task to investigate diligently all causes capable of producing constant errors, and either to remove them, or at least to examine their nature and magnitude with the utmost care, so that their effect can be determined in any particular observation. The observation can thus be freed from that effect, which amounts to the same thing as if the error had not been present at all. The situation is very different, however, with irregular errors, which by their nature cannot be subjected to calculation. These must therefore be tolerated in the observations, but their effect on the quantities to be derived from the observations must be reduced as much as possible by a skilful combination of the latter. The following investigations are devoted to this most important subject.

\Article{3}
Errors in observations belonging to the same kind that arise from a particular simple cause are, by the nature of the matter, confined within certain \textit{limits}, which could undoubtedly be assigned exactly if the nature of the cause itself were \textit{fully} understood. Most causes of random errors are such that, according to the law of continuity, all errors contained within those limits must be regarded as possible, and perfect knowledge of the cause would also teach us whether all these errors are equally likely or not equally likely. In the latter case it would also teach us what relative probability is to be assigned to each error. The same will hold for the total error, compounded from several simple errors: namely, it will be enclosed within certain limits, (one of which will be equal to the sum of all the partial upper limits, the other to the sum of all the lower limits); all errors within these limits will indeed be possible, but since each can be composed in infinitely many different ways from partial errors that are themselves more or less probable, we shall have to assign a greater chance to one and a smaller chance to another, and the law of rela\SourceLeaf{010}%
tive probability can be found if the laws of the simple errors are assumed known, subject to the analytical difficulties of collecting all the combinations.

There are, indeed, some causes of error that can produce only discrete errors, rather than errors proceeding according to the law of continuity, such as errors in the graduation of instruments, (if one chooses to count these among random errors): for the number of divisions in any particular instrument is finite. It is evident, however, that notwithstanding this, provided that not all the causes of error produce discrete errors, the collection of all possible total errors will constitute a series proceeding according to the law of continuity, or several such interrupted series if, when all possible discrete errors are arranged in order of magnitude, one or another difference between two adjacent terms happens to be greater than the difference between the limits of the total errors insofar as they arise from continuous errors alone. But in practice the latter case will hardly ever occur, unless the graduation suffers from rather gross defects.

\clearpage

\Article{4}
If we denote the relative likelihood of the total error \(x\), in a particular kind of observation, by the characteristic \(\varphi x\), then, because of the continuity of the errors, this is to be understood as meaning that the probability of an error between the infinitely close limits \(x\) and \(x+\mathrm{d}x\) is \(=\varphi x.\mathrm{d}x\). In practice it will hardly ever, indeed scarcely ever at all, be possible to assign this function a priori: nevertheless several general results concerning it can be established, which we shall present below. The following is evident. The function \(\varphi x\) must be classed among discontinuous functions insofar as, for all values of \(x\) lying outside the limits of the possible errors, it must be \(=0\); within these limits, however, it will take a positive value everywhere (leaving aside the case of which we spoke at the end of the preceding article). In most cases it will be permissible to suppose positive and negative errors of the same magnitude equally likely, in which case \(\varphi(-x)=\varphi x\). Further, since smaller errors are more readily committed than larger ones, the value of \(\varphi x\) will usually be greatest for \(x=0\), and will decrease continuously as \(x\) increases.

In general, however, the value of the integral \(\int\varphi x.\mathrm{d}x\), extended from \(x=a\) to \(x=b\), will express the probability that an error not yet known lies between the limits \(a\) and \(b\). The value of this integral from the lower limit of all possible errors to the upper limit will therefore always be \(=1\). And since \(\varphi x\)
\SourceLeaf{011}is, for all values of \(x\) outside these limits, always \(=0\), it is evident also that

\textit{the value of the integral \(\int\varphi x.\mathrm{d}x\) extended from \(x=-\infty\) to \(x=+\infty\) is always \(=1\).}

\Article{5}
Let us further consider the integral \(\int x\varphi x.\mathrm{d}x\) between the same limits, whose value we shall put \(=k\). If all the simple causes of error are such that there is no reason why one of two errors equal in magnitude but opposite in sign should be produced more readily than the other, this will also hold for the total error, or we shall have \(\varphi(-x)=\varphi x\), and consequently, necessarily, \(k=0\). From this we conclude that whenever \(k\) does not vanish, but is, for example, a positive quantity, there must necessarily be one or another cause of error that can either produce positive errors only, or at least produce positive errors more readily than negative ones. This quantity \(k\), which is in fact the mean of all possible errors, or the mean value of \(x\), can conveniently be called the constant part of the error. Moreover, it can easily be proved that the constant part of the total error is equal to the sum of the constant parts contained in the errors arising from the individual simple causes. If the quantity \(k\) is supposed known and is subtracted from every observation, and if the error of the observation thus corrected is denoted by \(x^{\prime}\), and its probability by \(\varphi^{\prime} x^{\prime}\), we shall have \(x^{\prime}=x-k\), \(\varphi^{\prime} x^{\prime}=\varphi x\) and consequently \(\int x^{\prime}\varphi^{\prime} x^{\prime}.\mathrm{d}x^{\prime}=\int x\varphi x.\mathrm{d}x-\int k\varphi x.\mathrm{d}x=k-k=0\), i.e. the errors of the corrected observations will have no constant part, which is also evident in itself.

\Article{6}
Just as the integral \(\int x\varphi x.\mathrm{d}x\), or the mean value of \(x\), tells us either the absence of a constant error or its presence and magnitude, the integral
\[
\int xx\varphi x.\mathrm{d}x
\]
extended from \(x=-\infty\) to \(x=+\infty\) (or the mean value of the square \(xx\)) seems best suited to defining and measuring the uncertainty of observations in general, so that, of two systems of observations differing in the likelihood of their errors, those in which the integral \(\int xx\varphi x.\mathrm{d}x\) has the smaller value are to be judged superior in precision. If anyone objects that this way has been chosen arbitrarily, without any compelling necessity, we shall readily agree.
\SourceLeaf{012}For this question, by its nature, involves something indefinite that cannot be confined within bounds except by a principle that is to some extent arbitrary. The determination of a quantity by an observation subject to a larger or smaller error may aptly be compared to a game in which there are losses only and no gains, since every error to be feared is akin to a loss. The cost of such a game is assessed by the probable loss, namely by the sum of the products of the individual possible losses and their respective probabilities. But what loss should be taken as equivalent to each error of observation is by no means evident in itself; rather, this determination depends to some extent on our choice. It is evidently not permissible to put the loss equal to the error itself; for if positive errors were taken as losses, negative ones would have to represent gains. The magnitude of the loss must instead be expressed by a function of the error that by its nature is always positive. Since the variety of such functions is infinite, the simplest that has this property seems to be preferred to the others, and this is indisputably the square: in this way the principle stated above emerges.

The illustrious \textsc{Laplace} did indeed consider the matter in a similar way, but adopted the error itself, always taken positively, as the measure of loss. But unless we are mistaken, this way is at least no less arbitrary than ours: for whether a double error is considered as tolerable as a single one repeated twice, or less tolerable, and consequently whether it is more appropriate to assign to a double error a weight only twice as great or a greater one, is a question neither evident in itself nor to be decided by mathematical demonstrations, but one to be left solely to free choice. Furthermore, it cannot be denied that continuity is violated in that way: and for this very reason that method is less amenable to analytical treatment, whereas the results to which our principle leads commend themselves by their remarkable simplicity as well as generality.

\clearpage

\Article{7}
Putting the value of the integral \(\int xx\varphi x.\mathrm{d}x\) extended from \(x=-\infty\) to \(x=+\infty\) \(=mm\), we shall call the quantity \(m\) the \textit{mean error to be feared}, or simply the \textit{mean error}, of observations whose indeterminate errors \(x\) have the relative probability \(\varphi x\). We shall not restrict this name to direct observations, but shall also extend it to any determinations derived from observations. Care must be taken, however, not to confuse the mean error with the arithmetic mean of all the errors, of which we spoke in art. 5.

\SourceLeaf{013}Suppose several kinds of observations, or several determinations obtained from observations, to which the same precision cannot be assigned, are being compared. Their relative \textit{weight} for us will be a quantity inversely proportional to \(mm\), while their \textit{precision} is taken as simply inversely proportional to \(m\). In order, therefore, that a weight may be expressed by a number, the weight of a particular kind of observation must have been taken as the unit.

\Article{8}
If the errors of observations contain a constant part, removing it diminishes the mean error and increases the weight and precision. Retaining the notation of art. 5, and denoting the mean error of the corrected observations by \(m^{\prime}\), we shall have
\[
\begin{aligned}
m^{\prime}m^{\prime}&=\int x^{\prime}x^{\prime}\varphi^{\prime}x^{\prime}.\mathrm{d}x^{\prime}=\int(x-k)^2\varphi x.\mathrm{d}x\\
&=\int xx\varphi x.\mathrm{d}x-2k\int x\varphi x.\mathrm{d}x+kk\int\varphi x.\mathrm{d}x\\
&=mm-2kk+kk=mm-kk.
\end{aligned}
\]
If, however, instead of the true constant part \(k\), another quantity \(l\) had been subtracted from the observations, the square of the new mean error would become \(=mm-2kl+ll=m^{\prime}m^{\prime}+(l-k)^2\).

\Article{9}
If \(\lambda\) denotes a definite coefficient, and \(\mu\) the value of the integral \(\int\varphi x.\mathrm{d}x\) from \(x=-\lambda m\) to \(x=+\lambda m\), then \(\mu\) will be the probability that the error of an observation is less than \(\lambda m\) (without regard to sign), and \(1-\mu\) the probability of an error greater than \(\lambda m\). If, therefore, the value \(\mu=\tfrac12\) corresponds to the value \(\lambda m=\rho\), the error can fall below \(\rho\) just as readily as above \(\rho\), so that \(\rho\) can conveniently be called the \textit{probable} error. The relation between the quantities \(\lambda\), \(\mu\) evidently depends on the nature of the function \(\varphi x\), which is usually unknown. It will therefore be worthwhile to consider this relation more closely in certain special cases.

I. If the limits of all possible errors are \(-a\) and \(+a\), and all errors within these limits are equally probable, \(\varphi x\) will be constant between the limits \(x=-a\) and \(x=+a\), and consequently \(=\tfrac{1}{2a}\). Hence \(m=a\BareRoot{\tfrac13}\), and also \(\mu=\lambda\BareRoot{\tfrac13}\), as long as \(\lambda\) is not greater than \(\BareRoot{3}\); finally, \(\rho=m\BareRoot{\tfrac34}=0{,}8660254m\), and the probability that an error no greater than the mean error occurs will be \(=\BareRoot{\tfrac13}=0{,}5773503\).

II. If, as before, \(-a\) and \(+a\) are the limits of the possible errors, and the probability of the errors themselves is supposed to decrease on both sides from the error \(0\) in arithmetic progression, we shall have
\SourceLeaf{014}
\[
\begin{aligned}
\varphi x&=\frac{a-x}{aa},\quad\text{for values of }x\text{ between }0\text{ and }+a\\[3pt]
\varphi x&=\frac{a+x}{aa},\quad\text{for values of }x\text{ between }0\text{ and }-a
\end{aligned}
\]
From this we deduce \(m=a\BareRoot{\tfrac16}\), \(\mu=\lambda\BareRoot{\tfrac23}-\tfrac16\lambda\lambda\), as long as \(\lambda\) is between \(0\) and \(\BareRoot{6}\); finally, \(\lambda=\BareRoot{6}-\BareRoot{(6-6\mu)}\), as long as \(\mu\) is between \(0\) and \(1\), and consequently
\[
\rho=m(\BareRoot{6}-\BareRoot{3})=0{,}7174389m
\]
The probability of an error not exceeding the mean error will in this case be
\[
=\BareRoot{\tfrac32}-\tfrac16=0{,}6498299
\]
III. If we put the function \(\varphi x\) proportional to \(e^{-\frac{xx}{hh}}\) (which can indeed be only approximately true in nature), we must have
\[
\varphi x=\frac{e^{-\frac{xx}{hh}}}{h\BareRoot{\pi}}
\]
where \(\pi\) denotes the semicircumference of a circle of radius \(1\), whence we further deduce
\[
m=h\BareRoot{\tfrac12}
\]
(See \textit{Disquis. generales circa seriem infinitam} etc. art. 28). Further, if the value of the integral
\[
\frac{2}{\BareRoot{\pi}}\int e^{-zz}\mathrm{d}z
\]
beginning at \(z=0\) is denoted by \(\Theta z\), we shall have
\[
\mu=\Theta(\lambda\BareRoot{\tfrac12})
\]
\Needspace{14\baselineskip}
The following table gives some values of this quantity:
\begin{center}
\begin{tabular}{r|l}
\multicolumn{1}{c|}{\(\lambda\)}&\multicolumn{1}{c}{\(\mu\)}\\\hline
\(0{,}6744897\)&\(0{,}5\)\\
\(0{,}8416213\)&\(0{,}6\)\\
\(1{,}0000000\)&\(0{,}68268\mathord{\cdot}95\)\\
\(1{,}0364334\)&\(0{,}7\)\\
\(1{,}2815517\)&\(0{,}8\)\\
\(1{,}6448537\)&\(0{,}9\)\\
\(2{,}5758293\)&\(0{,}99\)\\
\(3{,}2918301\)&\(0{,}999\)\\
\(3{,}8905940\)&\(0{,}9999\)\\
\(\infty\)&\(1\)
\end{tabular}
\end{center}

\clearpage

\SourceLeaf{015}\Article{10}
Although the relation between \(\lambda\) and \(\mu\) depends on the nature of the function \(\varphi x\), some general results can nevertheless be established. Namely, whatever this function may be, provided it is such that its value always decreases, or at least does not increase, as the absolute value of \(x\) increases, we shall certainly have
\begin{quote}
\(\lambda\) less than, or at least not greater than, \(\mu\BareRoot{3}\), whenever \(\mu\) is less than \(\tfrac23\);

\(\lambda\) not greater than \(\frac{2}{3\BareRoot{(1-\mu)}}\), whenever \(\mu\) is greater than \(\tfrac23\).
\end{quote}
For \(\mu=\tfrac23\) the two limits coincide: namely, \(\lambda\) cannot be greater than \(\BareRoot{\tfrac43}\).

To prove this remarkable theorem, let us denote by \(y\) the value of the integral \(\int\varphi z.\mathrm{d}z\) extended from \(z=-x\) to \(z=+x\), so that \(y\) will be the probability that an error is contained within the limits \(-x\) and \(+x\). Further, let us put
\[
x=\psi y,\quad \mathrm{d}\psi y=\psi^{\prime}y.\mathrm{d}y,\quad \mathrm{d}\psi^{\prime}y=\psi^{\prime\prime}y.\mathrm{d}y
\]
We shall therefore have \(\psi0=0\), and also
\[
\psi^{\prime}y=\frac{1}{\varphi x+\varphi(-x)}
\]
so that, by hypothesis, \(\psi^{\prime}y\) will always increase from \(y=0\) to \(y=1\), or at least will nowhere decrease; or, what is the same, the value of \(\psi^{\prime\prime}y\) will always be positive, or at least not negative. Further, we have \(\mathrm{d}.y\psi^{\prime}y=\psi^{\prime}y.\mathrm{d}y+y\psi^{\prime\prime}y.\mathrm{d}y\), and consequently
\[
y\psi^{\prime}y-\psi y=\int y\psi^{\prime\prime}y.\mathrm{d}y
\]
the integration beginning at \(y=0\). The value of the expression \(y\psi^{\prime}y-\psi y\) will therefore always be a positive quantity, or at least not a negative one, and consequently
\[
1-\frac{\psi y}{y\psi^{\prime}y}
\]
will be a positive quantity less than unity. Let \(f\) be its value for \(y=\mu\), i.e. since we have \(\psi\mu=\lambda m\), let
\[
f=1-\frac{\lambda m}{\mu\psi^{\prime}\mu}\quad\text{or}\quad\psi^{\prime}\mu=\frac{\lambda m}{(1-f)\mu}
\]
With these preparations, let us consider the following function of \(y\)
\[
\frac{\lambda m}{(1-f)\mu}(y-\mu f)
\]
which we shall put \(=Fy\), and also \(\mathrm{d}Fy=F^{\prime}y.\mathrm{d}y\). It is evident that
\SourceLeaf{016}
\[
\begin{aligned}
F\mu&=\lambda m=\psi\mu\\[3pt]
F^{\prime}\mu&=\frac{\lambda m}{(1-f)\mu}=\psi^{\prime}\mu
\end{aligned}
\]
Since, therefore, \(\psi^{\prime}y\) increases continuously as \(y\) increases (or at least does not decrease, which is always to be understood), while \(F^{\prime}y\) is constant, the difference \(\psi^{\prime}y-F^{\prime}y=\frac{\mathrm{d}(\psi y-Fy)}{\mathrm{d}y}\) will be positive for values of \(y\) greater than \(\mu\), and negative for smaller ones. From this it is easily concluded that \(\psi y-Fy\) is always a positive quantity, and consequently \(\psi y\) will always be absolutely greater, or at least not smaller, than \(Fy\), certainly as long as the value of \(Fy\) is positive, i.e. from \(y=\mu f\) to \(y=1\). Hence the value of the integral \(\int(Fy)^2\mathrm{d}y\) from \(y=\mu f\) to \(y=1\) will be smaller than the value of the integral \(\int(\psi y)^2\mathrm{d}y\) between the same limits, and therefore still more certainly smaller than the value of this integral from \(y=0\) to \(y=1\), which is \(=mm\). But the value of the former integral is found to be
\[
=\frac{\lambda\lambda mm(1-\mu f)^3}{3\mu\mu(1-f)^2}
\]
whence we conclude that \(\lambda\lambda\) is less than \(\frac{3\mu\mu(1-f)^2}{(1-\mu f)^3}\), where \(f\) is a quantity lying between \(0\) and \(1\). Now the value of the fraction \(\frac{3\mu\mu(1-f)^2}{(1-\mu f)^3}\), whose differential, if \(f\) is regarded as a variable quantity, is \(=\)
\[
-\frac{3\mu\mu(1-f)}{(1-\mu f)^4}.(2-3\mu+\mu f)\mathrm{d}f
\]
decreases continuously as \(f\) passes from the value \(0\) to the value \(1\), whenever \(\mu\) is less than \(\tfrac23\); consequently the greatest possible value will be that corresponding to \(f=0\), namely \(=3\mu\mu\), so that in this case \(\lambda\) is certainly less than or not greater than \(\mu\BareRoot{3}\). Q.~E.~P. On the other hand, whenever \(\mu\) is greater than \(\tfrac23\), the value of that fraction will be greatest for \(2-3\mu+\mu f=0\), i.e. for \(f=3-\tfrac2\mu\), whence it becomes \(=\frac4{9(1-\mu)}\), and therefore in this case \(\lambda\) is not greater than \(\frac2{3\BareRoot{(1-\mu)}}\). Q~E.~S.

Thus, for example, for \(\mu=\tfrac12\), \(\lambda\) certainly cannot be greater than \(\BareRoot{\tfrac34}\), i.e. the probable error cannot exceed the limit \(0{,}8660254m\), to which it was found equal in the first example of art. 9. Further, it is easily concluded from our theorem that \(\mu\) is not less than \(\lambda\BareRoot{\tfrac13}\) as long as \(\lambda\) is less than \(\BareRoot{\tfrac43}\); on the other hand, \(\mu\) is not less than \(1-\frac4{9\lambda\lambda}\) for a value of \(\lambda\) greater than \(\BareRoot{\tfrac43}\).

\Article{11}
Since several problems to be treated below are also connected with the value of the integral \(\int x^4\varphi x.\mathrm{d}x\), it will be worthwhile to develop it for certain spe\SourceLeaf{017}cial cases. We shall denote the value of this integral extended from \(x=-\infty\) to \(x=+\infty\) by \(n^4\).

I. For \(\varphi x=\tfrac1{2a}\), insofar as \(x\) is contained between \(-a\) and \(+a\), we have \(n^4=\tfrac15a^4=\tfrac95m^4\).

II. In the second case of art. 6, where \(\varphi x=\frac{a\mp x}{aa}\), for values of \(x\) between \(0\) and \(\pm a\), we obtain \(n^4=\tfrac1{15}a^4=\tfrac{12}{5}m^4\).

III. In the third case, where
\[
\varphi x=\frac{e^{-\frac{xx}{hh}}}{a\BareRoot{\pi}}
\]
we find, by what is set out in the memoir cited above, \(n^4=\tfrac34h^4=3m^4\).

Moreover, it can be proved that the value of \(\frac{n^4}{m^4}\) is certainly not less than \(\tfrac95\), provided that the hypothesis of the preceding article holds.

\clearpage

\Article{12}
Let \(x,x^{\prime},x^{\prime\prime}\) etc. denote indefinitely the mutually independent errors of observations of the same kind, whose relative probabilities are expressed by the prefixed characteristic \(\varphi\); and let \(y\) denote a given rational function of the indeterminates \(x,x^{\prime},x^{\prime\prime}\) etc.: the multiple integral (I)
\[
\int\varphi x.\varphi x^{\prime}.\varphi x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathrm{d}x.\mathrm{d}x^{\prime}.\mathrm{d}x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}
\]
extended over all values of the indeterminates \(x,x^{\prime},x^{\prime\prime}\) for which the value of \(y\) falls within the given limits \(0\) and \(\eta\) will express the probability of a value of \(y\) lying indefinitely within \(0\) and \(\eta\). Evidently this integral will be a function of \(\eta\), whose differential we shall put \(=\psi\eta.\mathrm{d}\eta\), so that the integral itself becomes equal to the integral \(\int\psi\eta.\mathrm{d}\eta\) beginning at \(\eta=0\). In this way the characteristic \(\psi\eta\) must at the same time be regarded as expressing the relative probability of any value of \(y\). Since \(x\) can be regarded as a function of the indeterminates \(y,x^{\prime},x^{\prime\prime}\) etc., which we shall put
\[
=f(y,x^{\prime},x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.})
\]
the integral (I) will become
\[
\begin{aligned}
=\int\varphi.f(y,x^{\prime},x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}).\frac{\mathrm{d}f(y,x^{\prime},x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.})}{\mathrm{d}y}.{}\\
\varphi x^{\prime}.\varphi x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathrm{d}y.\mathrm{d}x^{\prime}.\mathrm{d}x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}
\end{aligned}
\]
where \(y\) must be extended from \(y=0\) to \(y=\eta\), while the remaining indeterminates must range over all values to which a real value of \(f(y,x^{\prime},x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.})\) corresponds. From this \SourceLeaf{018}it follows that
\[
\begin{aligned}
\psi y=\int\varphi.f(y,x^{\prime},x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}).\frac{\mathrm{d}f(y,x^{\prime},x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.})}{\mathrm{d}y}.{}\\
\varphi x^{\prime}.\varphi x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathrm{d}x^{\prime}.\mathrm{d}x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}
\end{aligned}
\]
the integration, in which \(y\) must be regarded as constant, extending over all values of the indeterminates \(x^{\prime},x^{\prime\prime}\) etc. that give \(f(y,x^{\prime},x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.})\) a real value.

\Article{13}
To carry out this integration in practice, knowledge of the function \(\varphi\), which is usually unknown, would be required: indeed, even if this function were known, in most cases the integration would exceed the powers of analysis. This being so, we shall be unable to assign the probability of the individual values of \(y\): but the case will be different if only the mean value of \(y\) is wanted, which arises from the integration of \(\int y\psi y.\mathrm{d}y\) extended over all values of \(y\) that it can attain. And since, evidently, for all values that \(y\) cannot attain, either because of the nature of the function it expresses (e.g. for negative values, if we had \(y=xx+x^{\prime}x^{\prime}+x^{\prime\prime}x^{\prime\prime}+\text{etc.}\)), or because certain limits are set to the errors \(x,x^{\prime},x^{\prime\prime}\) etc. themselves, we must put \(\psi y=0\), the result will evidently be the same if that integration is extended over all real values of \(y\), namely from \(y=-\infty\) to \(y=+\infty\). Now the integral \(\int y\psi y.\mathrm{d}y\) taken between definite limits, namely from \(y=\eta\) to \(y=\eta^{\prime}\), is equal to the integral
\[
\begin{aligned}
\int y\varphi.f(y,x^{\prime},x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.})\frac{\mathrm{d}f(y,x^{\prime},x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.})}{\mathrm{d}y}.{}\\
\varphi x^{\prime}.\varphi x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathrm{d}y.\mathrm{d}x^{\prime}.\mathrm{d}x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}
\end{aligned}
\]
the integration extending from \(y=\eta\) to \(y=\eta^{\prime}\) and over all values of the indeterminates \(x^{\prime},x^{\prime\prime}\) etc. to which a real value of \(f(y,x^{\prime},x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.})\) corresponds; or, what is the same, to the value of the integral
\[
\int y\varphi x.\varphi x^{\prime}.\varphi x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathrm{d}x.\mathrm{d}x^{\prime}.\mathrm{d}x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}
\]
using in this integration for \(y\) its value expressed in terms of \(x,x^{\prime},x^{\prime\prime}\) etc., and extending the integration over all values of these indeterminates to which a value of \(y\) lying between \(\eta\) and \(\eta^{\prime}\) corresponds. From this we conclude that the integral \(\int y\psi y.\mathrm{d}y\) extended over all values of \(y\), from \(y=-\infty\) to \(y=+\infty\), is obtained from the integration of
\[
\int y\varphi x.\varphi x^{\prime}.\varphi x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathrm{d}x.\mathrm{d}x^{\prime}.\mathrm{d}x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}
\]
\SourceLeaf{019}extended over all real values of \(x,x^{\prime},x^{\prime\prime}\) etc., namely from \(x=-\infty\) to \(x=+\infty\), from \(x^{\prime}=-\infty\) to \(x^{\prime}=+\infty\) etc.

\clearpage

\Article{14}
Thus, when the function \(y\) has been reduced to the form of a sum of terms such as
\[
Ax^\alpha x^{\prime}{}^\beta x^{\prime\prime}{}^\gamma\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}
\]
the value of the integral \(\int y\psi y.\mathrm{d}y\) extended over all values of \(y\), or the mean value of \(y\), will be equal to the sum of terms
\[
A\times\int x^\alpha\varphi x.\mathrm{d}x\times\int x^{\prime}{}^\beta\varphi x^{\prime}.\mathrm{d}x^{\prime}\times\int x^{\prime\prime}{}^\gamma\varphi x^{\prime\prime}.\mathrm{d}x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}
\]
where the integrations must be extended from \(x=-\infty\) to \(x=+\infty\), from \(x^{\prime}=-\infty\) to \(x^{\prime}=+\infty\) etc.; or, what amounts to the same thing, to the sum of the terms that arise when the individual powers \(x^\alpha,x^{\prime}{}^\beta,x^{\prime\prime}{}^\gamma\) etc. are replaced by their mean values. The truth of this very important theorem could also easily have been derived from other considerations.

\Article{15}
Let us apply what we set out in the preceding article to the special case in which
\[
y=\frac{xx+x^{\prime}x^{\prime}+x^{\prime\prime}x^{\prime\prime}+\text{etc.}}{\sigma}
\]
where \(\sigma\) denotes the number of terms in the numerator. The mean value of \(y\) is immediately found here \(=mm\), taking the symbol \(m\) in the same sense as above. The actual value of \(y\) in a definite case may indeed turn out greater or less than the mean, just as may the actual value of the single term \(xx\): but the probability that the random value of \(y\) will not differ appreciably from the mean \(mm\) will approach certainty more and more as the number \(\sigma\) increases. To make this clearer, since it is not in our power to determine the probability itself exactly, let us investigate the mean error to be feared when we suppose \(y=mm\). Evidently, by the principles of art. 6, this error will be the square root of the mean value of the function
\[
\left(\frac{xx+x^{\prime}x^{\prime}+x^{\prime\prime}x^{\prime\prime}+\text{etc.}}{\sigma}-mm\right)^2
\]
to find which it is enough to observe that the mean value of a term such as \(\frac{x^4}{\sigma\sigma}\) is \(=\frac{n^4}{\sigma\sigma}\) (using the symbol \(n\) in the sense of art. 11), while the mean value of a term \SourceLeaf{020}such as \(\frac{2xxx^{\prime}x^{\prime}}{\sigma\sigma}\) becomes \(=\frac{2m^4}{\sigma\sigma}\), whence the mean value of that function is very easily deduced
\[
=\frac{n^4-m^4}{\sigma}
\]

From this we learn that, if a sufficiently large supply of mutually independent random errors \(x,x^{\prime},x^{\prime\prime}\) etc. is available, an approximate value of \(m\) can be obtained from them with great certainty by the formula
\[
m=\BareRoot{\frac{(xx+x^{\prime}x^{\prime}+x^{\prime\prime}x^{\prime\prime}+\text{etc.})}{\sigma}}
\]
and that the mean error to be feared in this determination, with regard to the square \(mm\), is
\[
=\BareRoot{\frac{n^4-m^4}{\sigma}}
\]
Moreover, since the latter formula involves the quantity \(n\), if the only aim is to form some idea of the degree of precision of this determination, it will be enough to adopt some hypothesis concerning the function \(\varphi\). For example, under the third hypothesis of artt. 9, 11, that error becomes \(=mm\BareRoot{\frac2\sigma}\). If this is less appealing, an approximate value of \(n^4\) can be obtained from the errors themselves with the aid of the formula
\[
\frac{x^4+x^{\prime}{}^4+x^{\prime\prime}{}^4+\text{etc.}}{\sigma}
\]
In general, however, we can assert that doubling the precision in this determination requires a fourfold supply of errors, or that the weight of the determination is proportional to the number \(\sigma\).

In exactly the same way, if the errors of observations involve a constant part, an approximate value of this part can be inferred from the arithmetic mean of many errors with greater confidence the greater their number. And the mean error to be feared in this determination will be expressed by
\[
\BareRoot{\frac{mm-kk}{\sigma}}
\]
if \(k\) denotes the constant part itself and \(m\) the mean error of the observations not yet freed of the constant part, or simply by \(\frac{m}{\BareRoot{\sigma}}\) if \(m\) denotes the mean error of the observations freed of the constant part (see art. 8).

\clearpage

\Article{16}
In artt. 12---15 we supposed that the errors \(x,x^{\prime},x^{\prime\prime}\) etc. belonged to the same kind of observations, so that their individual probabilities were expre\SourceLeaf{021}ssed by the same function. But it is evident of itself that the general investigation of artt. 12---14 extends just as easily to the more general case in which the probabilities of the errors \(x,x^{\prime},x^{\prime\prime}\) etc. are expressed by different functions \(\varphi x,\varphi^{\prime}x^{\prime},\varphi^{\prime\prime}x^{\prime\prime}\) etc., i.e. in which those errors belong to observations of different precision or uncertainty. Let us suppose that \(x\) is the error of an observation whose mean error to be feared is \(=m\); and that \(x^{\prime},x^{\prime\prime}\) etc. are the errors of other observations whose mean errors to be feared are respectively \(m^{\prime},m^{\prime\prime}\) etc. Then the mean value of the sum \(xx+x^{\prime}x^{\prime}+x^{\prime\prime}x^{\prime\prime}+\text{etc.}\) will be \(mm+m^{\prime}m^{\prime}+m^{\prime\prime}m^{\prime\prime}+\text{etc.}\). Now if it is known from elsewhere that the quantities \(m,m^{\prime},m^{\prime\prime}\) etc. are in a given ratio, say respectively proportional to the numbers \(1,\mu^{\prime},\mu^{\prime\prime}\) etc., the mean value of the expression
\[
\frac{xx+x^{\prime}x^{\prime}+x^{\prime\prime}x^{\prime\prime}+\text{etc.}}{1+\mu^{\prime}\mu^{\prime}+\mu^{\prime\prime}\mu^{\prime\prime}+\text{etc.}}
\]
will be \(=mm\). But if we put a definite value of the same expression, according as chance supplies the errors \(x,x^{\prime},x^{\prime\prime}\) etc., equal to \(mm\), the mean error to which this determination remains subject is found in a similar way to that in the preceding article
\[
=\frac{\BareRoot{(n^4+n^{\prime}{}^4+n^{\prime\prime}{}^4+\text{etc.}-m^4-m^{\prime}{}^4-m^{\prime\prime}{}^4-\text{etc.})}}{1+\mu^{\prime}\mu^{\prime}+\mu^{\prime\prime}\mu^{\prime\prime}+\text{etc.}}
\]
where \(n^{\prime},n^{\prime\prime}\) etc. are supposed to signify, with regard to the observations to which the errors \(x^{\prime},x^{\prime\prime}\) etc. belong, the same thing as \(n\) with regard to the first observation. If, therefore, it is permissible to suppose the numbers \(n,n^{\prime},n^{\prime\prime}\) etc. proportional to \(m,m^{\prime},m^{\prime\prime}\) etc., that mean error to be feared becomes
\[
=\frac{\BareRoot{(n^4-m^4)}.\BareRoot{(1+\mu^{\prime}{}^4+\mu^{\prime\prime}{}^4+\text{etc.})}}{1+\mu^{\prime}\mu^{\prime}+\mu^{\prime\prime}\mu^{\prime\prime}+\text{etc.}}
\]

But this way of determining an approximate value of \(m\) is not the most suitable. To show this more clearly, let us consider the more general expression
\[
y=\frac{xx+\alpha^{\prime}x^{\prime}x^{\prime}+\alpha^{\prime\prime}x^{\prime\prime}x^{\prime\prime}+\text{etc.}}{1+\alpha^{\prime}\mu^{\prime}\mu^{\prime}+\alpha^{\prime\prime}\mu^{\prime\prime}\mu^{\prime\prime}+\text{etc.}}
\]
whose mean value will likewise be \(=mm\), however the coefficients \(\alpha^{\prime},\alpha^{\prime\prime}\) etc. are chosen. The mean error to be feared when we suppose a definite value of \(y\), according as chance supplies the errors \(x,x^{\prime},x^{\prime\prime}\) etc., equal to \(mm\) is found by the principles given above
\[
=\frac{\BareRoot{(n^4-m^4+\alpha^{\prime}\alpha^{\prime}(n^{\prime}{}^4-m^{\prime}{}^4)+\alpha^{\prime\prime}\alpha^{\prime\prime}(n^{\prime\prime}{}^4-m^{\prime\prime}{}^4)+\text{etc.})}}{1+\alpha^{\prime}\mu^{\prime}\mu^{\prime}+\alpha^{\prime\prime}\mu^{\prime\prime}\mu^{\prime\prime}+\text{etc.}}
\]
\SourceLeaf{022}To make this mean error as small as possible, we shall have to put
\[
\begin{aligned}
\alpha^{\prime}&=\frac{n^4-m^4}{n^{\prime}{}^4-m^{\prime}{}^4}.\mu^{\prime}\mu^{\prime}\\[4pt]
\alpha^{\prime\prime}&=\frac{n^4-m^4}{n^{\prime\prime}{}^4-m^{\prime\prime}{}^4}.\mu^{\prime\prime}\mu^{\prime\prime}\text{ etc.}
\end{aligned}
\]
Evidently these values cannot be worked out unless the ratio of the quantities \(n,n^{\prime},n^{\prime\prime}\) etc. to \(m,m^{\prime},m^{\prime\prime}\) etc. is also known from elsewhere: in the absence of this exact knowledge, it at least seems safest\footnote{Namely, we conceive that knowledge of the quantities \(\mu^{\prime},\mu^{\prime\prime}\) etc. is within our power only in the case where, by the nature of the matter, the errors \(x,x^{\prime},x^{\prime\prime}\) etc. proportional to \(1,\mu^{\prime},\mu^{\prime\prime}\) etc. must be regarded as equally probable, or rather where
\[
\varphi x=\mu^{\prime}\varphi^{\prime}(\mu^{\prime}x)=\mu^{\prime\prime}\varphi^{\prime\prime}(\mu^{\prime\prime}x)\text{ etc.}
\]
} to suppose the former proportional to the latter (see art. 11), whence the values result
\[
\alpha^{\prime}=\frac1{\mu^{\prime}\mu^{\prime}},\quad\alpha^{\prime\prime}=\frac1{\mu^{\prime\prime}\mu^{\prime\prime}}\text{ etc.}
\]
i.e. the coefficients \(\alpha^{\prime},\alpha^{\prime\prime}\) etc. must be put equal to the relative weights of the observations to which the errors \(x^{\prime},x^{\prime\prime}\) etc. belong, taking the weight of the observation to which the error \(x\) belongs as the unit. In this way, with \(\sigma\) denoting as above the number of the given errors, we shall have the mean value of the expression
\[
\frac{xx+\alpha^{\prime}x^{\prime}x^{\prime}+\alpha^{\prime\prime}x^{\prime\prime}x^{\prime\prime}+\text{etc.}}{\sigma}
\]
\(=mm\), and the mean error to be feared when we adopt a value of this expression determined by chance as the true value of \(mm\)
\[
\frac{\BareRoot{(n^4+\alpha^{\prime}\alpha^{\prime}n^{\prime}{}^4+\alpha^{\prime\prime}\alpha^{\prime\prime}n^{\prime\prime}{}^4+\text{etc.}-\sigma m^4)}}{\sigma}
\]
and hence, if indeed it is permissible to suppose \(n,n^{\prime},n^{\prime\prime}\) etc. proportional to \(m,m^{\prime},m^{\prime\prime}\),
\[
\mathord{\cdot}=\BareRoot{\frac{n^4-m^4}{\sigma}}
\]
which formula is identical with the one we found above for the case of observations of the same kind.

\Article{17}
If the value of a quantity that depends on another unknown quantity has been determined by an obser\SourceLeaf{023}vation that does not have absolute precision, the value of the unknown calculated from it will also be subject to error, but nothing in this determination is left to arbitrary choice. But if \textit{several} quantities depending on the same unknown have become known through observations that are not absolutely exact, we can obtain the value of the unknown either from any one of these observations or from some combination of several observations, which can be done in infinitely many different ways. Although the value of the unknown arising in this way always remains subject to error, a greater error will be feared in one combination, a smaller in another. The case will be similar if several quantities depending simultaneously on several unknowns have been observed: according as the number of observations is equal to, less than or greater than the number of unknowns, the problem will be determined, undetermined or more than determined (at least generally speaking), and in the third case the observations can be combined in infinitely many different ways to determine the unknowns. To select from such a variety of combinations those most suited to the purpose, i.e. those giving values of the unknowns subject to the smallest errors, is certainly by far the most important problem in the application of mathematics to natural philosophy.

In Theoria motus corporum coelestium we showed how the \textit{most probable} values of the unknowns are to be obtained if the law of probability of the errors of observations is known; and since this law by its nature remains hypothetical in almost all cases, we applied that theory to the most plausible law, where the probability of the error \(x\) is supposed proportional to the exponential quantity \(e^{-hhxx}\). From this arose the method long used by us in calculations, especially astronomical ones, and now indeed used by most people doing calculations under the name of the method of least squares.

Later the illustrious \textsc{Laplace}, approaching the matter in another way, showed that the same principle must still be preferred to all others, whatever the law of probability of the errors, provided only that the number of observations is very large. But for a moderate number of observations the matter remained untouched, so that, if our hypothetical law is rejected, the method of least squares must be considered preferable to others only on the ground that it is particularly suited to convenient calculation.

We therefore hope that geometers will welcome our showing, in this new treatment of the subject, that the method of least squares gives the best combination of all. Not approximately, but absolutely, whatever the law of probability of the errors, whatever the number of observations, provided only that we establish the notion of \SourceLeaf{024}mean error according to our treatment in artt. 5 and 6, rather than according to the view of the illustrious \textsc{Laplace}.

Moreover, it is appropriate to warn here in express words that all the following investigations concern only irregular errors free of a constant part, since the complete art of observation properly requires removing all causes of constant errors with the greatest care. What aids the calculus of probabilities itself can offer to someone undertaking the treatment of observations that there is good reason to suspect are not free of constant errors, we reserve for a separate investigation to be published on another occasion.

\clearpage

\Article{18}
\textsc{Problem.} \textit{Let \(U\) denote a given function of the unknown quantities \(V,V^{\prime},V^{\prime\prime}\) etc.; the mean error \(M\) to be feared in determining the value of \(U\) is required, if for \(V,V^{\prime},V^{\prime\prime}\) etc. we adopt their observed values rather than their true values, the observations being mutually independent and subject respectively to the mean errors \(m,m^{\prime},m^{\prime\prime}\) etc.}

\textit{Solution.} Denoting the errors in the observed values of \(V,V^{\prime},V^{\prime\prime}\) etc. by \(e,e^{\prime},e^{\prime\prime}\) etc., the error thereby arising in the value of \(U\) can be expressed by the linear function
\[
\lambda e+\lambda^{\prime}e^{\prime}+\lambda^{\prime\prime}e^{\prime\prime}+\text{etc.}=E
\]
where \(\lambda,\lambda^{\prime},\lambda^{\prime\prime}\) etc. are the values of the differential quotients \(\frac{\mathrm{d}U}{\mathrm{d}V},\frac{\mathrm{d}U}{\mathrm{d}V^{\prime}},\frac{\mathrm{d}U}{\mathrm{d}V^{\prime\prime}}\) etc. for the true values of \(V,V^{\prime},V^{\prime\prime}\) etc., provided the observations are sufficiently exact to allow the squares and products of the errors to be neglected. From this it follows first, since the errors of the observations are supposed free of constant parts, that the mean value of \(E\) is \(=0\). Further, the mean error to be feared in the value of \(U\) will be the square root of the mean value of \(EE\), or \(MM\) will be the mean value of the sum
\[
\begin{aligned}
\lambda\lambda ee+\lambda^{\prime}\lambda^{\prime}e^{\prime}e^{\prime}+\lambda^{\prime\prime}\lambda^{\prime\prime}e^{\prime\prime}e^{\prime\prime}+\text{etc.}{}\\
{}+2\lambda\lambda^{\prime}ee^{\prime}+2\lambda\lambda^{\prime\prime}ee^{\prime\prime}+2\lambda^{\prime}\lambda^{\prime\prime}e^{\prime}e^{\prime\prime}+\text{etc.}
\end{aligned}
\]
But the mean value of \(\lambda\lambda ee\) becomes \(\lambda\lambda mm\), the mean value of \(\lambda^{\prime}\lambda^{\prime}e^{\prime}e^{\prime}\) becomes \(=\lambda^{\prime}\lambda^{\prime}m^{\prime}m^{\prime}\) etc.; finally, the mean values of the products \(2\lambda\lambda^{\prime}ee^{\prime}\) etc. all become \(=0\). Hence we conclude
\[
M=\BareRoot{(\lambda\lambda mm+\lambda^{\prime}\lambda^{\prime}m^{\prime}m^{\prime}+\lambda^{\prime\prime}\lambda^{\prime\prime}m^{\prime\prime}m^{\prime\prime}+\text{etc.})}
\]
\SourceLeaf{025}\par
It will be appropriate to add some remarks to this solution.

I. Insofar as, by regarding the errors of observations as quantities of the first order, quantities of higher orders are neglected, we may also adopt in our formula for \(\lambda,\lambda^{\prime},\lambda^{\prime\prime}\) etc. those values of the quotients \(\frac{\mathrm{d}U}{\mathrm{d}V}\) etc. that arise from the observed values of the quantities \(V,V^{\prime},V^{\prime\prime}\) etc. Whenever \(U\) is a linear function, there will evidently be no difference at all.

II. If we prefer to introduce the weights of the observations instead of their mean errors, let these, according to an arbitrary unit, be respectively \(p,p^{\prime},p^{\prime\prime}\) etc., and let \(P\) be the weight of the determination of the value of \(U\) arising from the observed values of the quantities \(V,V^{\prime},V^{\prime\prime}\) etc. We shall thus have
\[
P=\frac{1}{\dfrac{\lambda\lambda}{p}+\dfrac{\lambda^{\prime}\lambda^{\prime}}{p^{\prime}}+\dfrac{\lambda^{\prime\prime}\lambda^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}}
\]

III. If \(T\) is another given function of the quantities \(V,V^{\prime},V^{\prime\prime}\) etc., and if, for their true values,
\[
\frac{\mathrm{d}T}{\mathrm{d}V}=\kappa,\quad\frac{\mathrm{d}T}{\mathrm{d}V^{\prime}}=\kappa^{\prime},\quad\frac{\mathrm{d}T}{\mathrm{d}V^{\prime\prime}}=\kappa^{\prime\prime}\text{ etc.}
\]
the error in the determination of the value of \(T\) obtained from the observed values of \(V,V^{\prime},V^{\prime\prime}\) etc. will be \(=\kappa e+\kappa^{\prime}e^{\prime}+\kappa^{\prime\prime}e^{\prime\prime}+\text{etc.},\ =E^{\prime}\), and the mean error to be feared in this determination \(=\BareRoot{(\kappa\kappa mm+\kappa^{\prime}\kappa^{\prime}m^{\prime}m^{\prime}+\kappa^{\prime\prime}\kappa^{\prime\prime}m^{\prime\prime}m^{\prime\prime}+\text{etc.})}\). But the errors \(E,E^{\prime}\) will evidently no longer be independent of one another. The mean value at issue is that of the product \(EE^{\prime}\). Unlike the mean value of the product \(ee^{\prime}\), it will not be \(=0\), but \(=\kappa\lambda mm+\kappa^{\prime}\lambda^{\prime}m^{\prime}m^{\prime}+\kappa^{\prime\prime}\lambda^{\prime\prime}m^{\prime\prime}m^{\prime\prime}+\text{etc.}\)

IV. Our problem can also be extended to the case where the values of the quantities \(V,V^{\prime},V^{\prime\prime}\) etc. are not found directly by observations but are derived in any way from combinations of observations, provided only that their individual determinations are mutually independent, i.e. based on different observations: whenever this condition does not hold, the formula for \(M\) would become erroneous. For example, if one or another observation that served to determine the value of \(V\) had also been used to determine the value of \(V^{\prime}\), the errors \(e\) and \(e^{\prime}\) would no longer be mutually independent, nor therefore would the mean value of the product \(ee^{\prime}\) be \(=0\). But if in such a case the connection of the quantities \(V,V^{\prime}\) with the individual observations from which they have been derived is duly considered, the \SourceLeaf{026}mean value of the product \(ee^{\prime}\) can be assigned with the aid of remark III., and the formula for \(M\) can thus be made complete.

\Article{19}
Let \(V,V^{\prime},V^{\prime\prime}\) etc. be functions of the unknowns \(x,y,z\) etc., the number of the former \(=\pi\), the number of the unknowns \(=\rho\); and let us suppose that the values of the functions have been found by observations, either directly or indirectly, as \(V=L,V^{\prime}=L^{\prime},V^{\prime\prime}=L^{\prime\prime}\) etc., yet in such a way that these determinations were mutually independent. If \(\rho\) is greater than \(\pi\), finding the unknowns evidently becomes an undetermined problem; the next case is where \(\rho\) is equal to \(\pi\). Each of \(x,y,z\) etc. can be reduced, or conceived as reduced, to the form of functions of \(V,V^{\prime},V^{\prime\prime}\) etc., so that the values of the former can be found from the observed values of the latter, and at the same time, with the aid of the preceding article, the relative precision to be assigned to each of these determinations can be specified; finally, if \(\rho\) is less than \(\pi\), each of \(x,y,z\) etc. can be reduced in infinitely many different ways to the form of functions of \(V,V^{\prime},V^{\prime\prime}\) etc., and thus their values can be obtained in infinitely many different ways. These determinations should indeed agree exactly if the observations had absolute precision; since the case is otherwise, different methods will give different values, and likewise the determinations obtained from different combinations will have unequal precision.

Moreover, if in the second or third case the functions \(V,V^{\prime},V^{\prime\prime}\) etc. were such that \(\pi-\rho+1\) of them, or more, could be regarded as functions of the remaining ones, the problem would still be more than determined with regard to the latter functions, but undetermined with regard to the unknowns \(x,y,z\) etc.; their values could not be determined even if absolutely exact values of the functions \(V,V^{\prime},V^{\prime\prime}\) etc. were given: but we shall exclude this case from our investigation.

Whenever \(V,V^{\prime},V^{\prime\prime}\) etc. are not themselves \textit{linear} functions of their indeterminates, this will be achieved if, in place of the original unknowns, we introduce their differences from approximate values. These may be supposed known from elsewhere. We shall denote the mean errors to be feared in the determinations \(V=L,V^{\prime}=L^{\prime},V^{\prime\prime}=L^{\prime\prime}\) etc. respectively by \(m,m^{\prime},m^{\prime\prime}\) etc., and the weights of the determinations by \(p,p^{\prime},p^{\prime\prime}\) etc., so that \(pmm=p^{\prime}m^{\prime}m^{\prime}=p^{\prime\prime}m^{\prime\prime}m^{\prime\prime}\) etc. We shall suppose the ratio of the mean errors to one another known, so that the weights, one of which can be chosen at will, are known. Finally, we shall put
\SourceLeaf{027}
\[
\begin{aligned}
(V-L)\BareRoot{p}&=v,\quad(V^{\prime}-L^{\prime})\BareRoot{p^{\prime}}=v^{\prime},\\
(V^{\prime\prime}-L^{\prime\prime})\BareRoot{p^{\prime\prime}}&=v^{\prime\prime}\text{ etc.}
\end{aligned}
\]
Evidently, therefore, the case will be the same as if direct observations of equal precision, namely whose mean error is \(=m\BareRoot{p}=m^{\prime}\BareRoot{p^{\prime}}=m^{\prime\prime}\BareRoot{p^{\prime\prime}}\) etc., or to which the weight \(=1\) is assigned, had given
\[
v=0,\quad v^{\prime}=0,\quad v^{\prime\prime}=0\text{ etc.}
\]

\clearpage

\Article{20}
\textsc{Problem.} \textit{Let \(v,v^{\prime},v^{\prime\prime}\) etc. denote the following linear functions of the indeterminates \(x,y,z\) etc.}
\[
\left.\begin{aligned}
v&=ax+by+cz+\text{etc.}+l\\
v^{\prime}&=a^{\prime}x+b^{\prime}y+c^{\prime}z+\text{etc.}+l^{\prime}\\
v^{\prime\prime}&=a^{\prime\prime}x+b^{\prime\prime}y+c^{\prime\prime}z+\text{etc.}+l^{\prime\prime}\text{ etc.}
\end{aligned}\right\}\quad\text{(I)}
\]
\textit{From all systems of coefficients \(\kappa,\kappa^{\prime},\kappa^{\prime\prime}\) etc. that give identically}
\[
\kappa v+\kappa^{\prime}v^{\prime}+\kappa^{\prime\prime}v^{\prime\prime}+\text{etc.}=x-k
\]
\textit{with \(k\) a determinate quantity, i.e. independent of \(x,y,z\) etc., find the one for which \(\kappa\kappa+\kappa^{\prime}\kappa^{\prime}+\kappa^{\prime\prime}\kappa^{\prime\prime}+\text{etc.}\) attains its smallest value.}

\textit{Solution.} Let us put
\[
\left.\begin{aligned}
av+a^{\prime}v^{\prime}+a^{\prime\prime}v^{\prime\prime}+\text{etc.}&=\xi\\
bv+b^{\prime}v^{\prime}+b^{\prime\prime}v^{\prime\prime}+\text{etc.}&=\eta\\
cv+c^{\prime}v^{\prime}+c^{\prime\prime}v^{\prime\prime}+\text{etc.}&=\zeta
\end{aligned}\right\}\quad\text{(II)}
\]
etc.: then \(\xi,\eta,\zeta\) etc. will also be linear functions of \(x,y,z\) etc., namely
\[
\left.\begin{aligned}
\xi&=x\Sigma aa+y\Sigma ab+z\Sigma ac+\text{etc.}+\Sigma al\\
\eta&=x\Sigma ab+y\Sigma bb+z\Sigma bc+\text{etc.}+\Sigma bl\\
\zeta&=x\Sigma ac+y\Sigma bc+z\Sigma cc+\text{etc.}+\Sigma cl\text{ etc.}
\end{aligned}\right\}\quad\text{(III)}
\]
(where \(\Sigma aa\) denotes the sum \(aa+a^{\prime}a^{\prime}+a^{\prime\prime}a^{\prime\prime}+\text{etc.}\), and similarly for the others), and the number of \(\xi,\eta,\zeta\) etc. is equal to the number of the indeterminates \(x,y,z\) etc., namely \(=\rho\). By elimination, therefore, an equation of the following kind can be obtained\footnote{The reason why we chose precisely these characters to denote the coefficients arising from such an elimination will become clear below.}
\SourceLeaf{028}
\[
x=A+[\alpha\alpha]\xi+[\alpha\beta]\eta+[\alpha\gamma]\zeta+\text{etc.}
\]
in which, on substituting for \(\xi,\eta,\zeta\) etc. their values from III, an identical equation must result. Thus, putting
\[
\left.\begin{aligned}
a[\alpha\alpha]+b[\alpha\beta]+c[\alpha\gamma]+\text{etc.}&=\alpha\\
a^{\prime}[\alpha\alpha]+b^{\prime}[\alpha\beta]+c^{\prime}[\alpha\gamma]+\text{etc.}&=\alpha^{\prime}\\
a^{\prime\prime}[\alpha\alpha]+b^{\prime\prime}[\alpha\beta]+c^{\prime\prime}[\alpha\gamma]+\text{etc.}&=\alpha^{\prime\prime}\text{ etc.}
\end{aligned}\right\}\quad\text{(IV)}
\]
we shall necessarily have, identically,
\[
\alpha v+\alpha^{\prime}v^{\prime}+\alpha^{\prime\prime}v^{\prime\prime}+\text{etc.}=x-A\quad\text{(V)}
\]
This equation shows that the systems of values of the coefficients \(\kappa,\kappa^{\prime},\kappa^{\prime\prime}\) etc. must certainly also include \(\kappa=\alpha,\kappa^{\prime}=\alpha^{\prime},\kappa^{\prime\prime}=\alpha^{\prime\prime}\) etc., and that, for any system, we must have identically
\[
(\kappa-\alpha)v+(\kappa^{\prime}-\alpha^{\prime})v^{\prime}+(\kappa^{\prime\prime}-\alpha^{\prime\prime})v^{\prime\prime}+\text{etc.}=A-k
\]
which equation implies the following
\[
\begin{aligned}
(\kappa-\alpha)a+(\kappa^{\prime}-\alpha^{\prime})a^{\prime}+(\kappa^{\prime\prime}-\alpha^{\prime\prime})a^{\prime\prime}+\text{etc.}&=0\\
(\kappa-\alpha)b+(\kappa^{\prime}-\alpha^{\prime})b^{\prime}+(\kappa^{\prime\prime}-\alpha^{\prime\prime})b^{\prime\prime}+\text{etc.}&=0\\
(\kappa-\alpha)c+(\kappa^{\prime}-\alpha^{\prime})c^{\prime}+(\kappa^{\prime\prime}-\alpha^{\prime\prime})c^{\prime\prime}+\text{etc.}&=0\text{ etc.}
\end{aligned}
\]
Multiplying these equations respectively by \([\alpha\alpha],[\alpha\beta],[\alpha\gamma]\) etc., and adding, we obtain by (IV)
\[
(\kappa-\alpha)\alpha+(\kappa^{\prime}-\alpha^{\prime})\alpha^{\prime}+(\kappa^{\prime\prime}-\alpha^{\prime\prime})\alpha^{\prime\prime}+\text{etc.}=0
\]
or, what is the same,
\[
\begin{aligned}
&\kappa\kappa+\kappa^{\prime}\kappa^{\prime}+\kappa^{\prime\prime}\kappa^{\prime\prime}+\text{etc.}\\
&=\alpha\alpha+\alpha^{\prime}\alpha^{\prime}+\alpha^{\prime\prime}\alpha^{\prime\prime}+\text{etc.}{}\\
&\quad+(\kappa-\alpha)^2+(\kappa^{\prime}-\alpha^{\prime})^2+(\kappa^{\prime\prime}-\alpha^{\prime\prime})^2+\text{etc.}
\end{aligned}
\]
whence it is evident that the sum \(\kappa\kappa+\kappa^{\prime}\kappa^{\prime}+\kappa^{\prime\prime}\kappa^{\prime\prime}+\text{etc.}\) attains its smallest value if we put \(\kappa=\alpha,\kappa^{\prime}=\alpha^{\prime},\kappa^{\prime\prime}=\alpha^{\prime\prime}\) etc. Q.~E.~I.

Moreover, this smallest value itself is found in the following way. Equation (V) shows that
\SourceLeaf{029}
\[
\begin{aligned}
\alpha a+\alpha^{\prime}a^{\prime}+\alpha^{\prime\prime}a^{\prime\prime}+\text{etc.}&=1\\
\alpha b+\alpha^{\prime}b^{\prime}+\alpha^{\prime\prime}b^{\prime\prime}+\text{etc.}&=0\\
\alpha c+\alpha^{\prime}c^{\prime}+\alpha^{\prime\prime}c^{\prime\prime}+\text{etc.}&=0\text{ etc.}
\end{aligned}
\]
Multiplying these equations respectively by \([\alpha\alpha],[\alpha\beta],[\alpha\gamma]\) etc. and adding, we immediately obtain with the aid of equations (IV)
\[
\alpha\alpha+\alpha^{\prime}\alpha^{\prime}+\alpha^{\prime\prime}\alpha^{\prime\prime}+\text{etc.}=[\alpha\alpha]
\]

\clearpage

\Article{21}
Since the observations have supplied the equations (approximately true) \(v=0,v^{\prime}=0,v^{\prime\prime}=0\) etc., to derive the value of the unknown \(x\) from them we must use a combination of those equations of the form
\[
\kappa v+\kappa^{\prime}v^{\prime}+\kappa^{\prime\prime}v^{\prime\prime}+\text{etc.}=0
\]
which gives \(x\) the coefficient \(1\) and eliminates the remaining unknowns \(y,z\) etc.; by art. 18 this determination must be assigned the weight
\[
=\frac1{\kappa\kappa+\kappa^{\prime}\kappa^{\prime}+\kappa^{\prime\prime}\kappa^{\prime\prime}+\text{etc.}}
\]
It therefore follows from the preceding article that the most suitable determination will be the one in which we put \(\kappa=\alpha,\kappa^{\prime}=\alpha^{\prime},\kappa^{\prime\prime}=\alpha^{\prime\prime}\) etc. In this way \(x\) receives the value \(A\), and evidently the same value can also (without knowing the multipliers \(\alpha,\alpha^{\prime},\alpha^{\prime\prime}\) etc.) be derived directly by elimination from the equations \(\xi=0,\eta=0,\zeta=0\) etc. The weight to be assigned to this determination will be \(=\frac1{[\alpha\alpha]}\), or the mean error to be feared in it
\[
=m\BareRoot{p[\alpha\alpha]}=m^{\prime}\BareRoot{p^{\prime}[\alpha\alpha]}=m^{\prime\prime}\BareRoot{p^{\prime\prime}[\alpha\alpha]}\text{ etc.}
\]

In precisely the same way, the most suitable determination of the remaining unknowns \(y,z\) etc. will give them the same values as result from elimination from the same equations \(\xi=0,\eta=0,\zeta=0\) etc.

Denoting the indefinite sum \(vv+v^{\prime}v^{\prime}+v^{\prime\prime}v^{\prime\prime}\text{ etc.}\), or, what amounts to the same thing, this sum
\[
p(V-L)^2+p^{\prime}(V^{\prime}-L^{\prime})^2+p^{\prime\prime}(V^{\prime\prime}-L^{\prime\prime})^2+\text{etc.}
\]
\SourceLeaf{030}by \(\Omega\), we see that \(2\xi,2\eta,2\zeta\) etc. are the partial differential quotients of the function \(\Omega\), namely
\[
2\xi=\frac{\mathrm{d}\Omega}{\mathrm{d}x},\quad2\eta=\frac{\mathrm{d}\Omega}{\mathrm{d}y},\quad2\zeta=\frac{\mathrm{d}\Omega}{\mathrm{d}z}\text{ etc.}
\]
The values of the unknowns resulting from the most suitable combination of observations, which we may conveniently call the \textit{most plausible values}, will therefore be identical with those for which \(\Omega\) attains its minimum value. Now \(V-L\) expresses indefinitely the difference between the computed and observed value. Thus the most plausible values of the unknowns will be those which make the sum of the squares of the differences between the observed and computed values of the quantities \(V,V^{\prime},V^{\prime\prime}\) etc., multiplied by the weights of the observations, a minimum: a principle that we had established by a very different route in the \textit{Theoria Motus Corporum Coelestium}. And if the relative precision of the individual determinations is also to be assigned, we must, by indefinite elimination from equations (III), express \(x,y,z\) etc. themselves in the following form:
\[
\left.\begin{aligned}
x&=A+[\alpha\alpha]\xi+[\alpha\beta]\eta+[\alpha\gamma]\zeta+\text{etc.}\\
y&=B+[\beta\alpha]\xi+[\beta\beta]\eta+[\beta\gamma]\zeta+\text{etc.}\\
z&=C+[\gamma\alpha]\xi+[\gamma\beta]\eta+[\gamma\gamma]\zeta+\text{etc.}
\end{aligned}\right\}\quad\text{(VII)}
\]
\begin{center}etc.\end{center}
In this way the most plausible values of the unknowns \(x,y,z\) etc. will be respectively \(A,B,C\) etc., and the weights to be assigned to these determinations \(\frac1{[\alpha\alpha]},\frac1{[\beta\beta]},\frac1{[\gamma\gamma]}\) etc., or the mean errors to be feared in them
\[
\begin{aligned}
\text{for }x\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,&m\BareRoot{p[\alpha\alpha]}=m^{\prime}\BareRoot{p^{\prime}[\alpha\alpha]}=m^{\prime\prime}\BareRoot{p^{\prime\prime}[\alpha\alpha]}\text{ etc.}\\
\text{for }y\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,&m\BareRoot{p[\beta\beta]}=m^{\prime}\BareRoot{p^{\prime}[\beta\beta]}=m^{\prime\prime}\BareRoot{p^{\prime\prime}[\beta\beta]}\text{ etc.}\\
\text{for }z\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,&m\BareRoot{p[\gamma\gamma]}=m^{\prime}\BareRoot{p^{\prime}[\gamma\gamma]}=m^{\prime\prime}\BareRoot{p^{\prime\prime}[\gamma\gamma]}\text{ etc.}
\end{aligned}
\]
\begin{center}etc.\end{center}
in agreement with what we taught in the \textit{Theoria Motus Corporum Coelestium}.

\Article{22}
It will be useful to discuss separately, in a few words, the simplest and at the same time most frequent case, in which there is only one unknown and \(V=x,V^{\prime}=x,V^{\prime\prime}=x\) etc. We shall then have \(a=\BareRoot{p},a^{\prime}=\BareRoot{p^{\prime}},a^{\prime\prime}=\BareRoot{p^{\prime\prime}}\) etc., \(l=-L\BareRoot{p},l^{\prime}=-L^{\prime}\BareRoot{p^{\prime}},l^{\prime\prime}=-L^{\prime\prime}\BareRoot{p^{\prime\prime}}\) etc., and hence
\SourceLeaf{031}
\[
\xi=(p+p^{\prime}+p^{\prime\prime}+\text{etc.})x-(pL+p^{\prime}L^{\prime}+p^{\prime\prime}L^{\prime\prime}+\text{etc.})
\]
From this, further,
\[
\begin{aligned}
\relax[\alpha\alpha]&=\frac1{p+p^{\prime}+p^{\prime\prime}+\text{etc.}}\\[6pt]
A&=\frac{pL+p^{\prime}L^{\prime}+p^{\prime\prime}L^{\prime\prime}+\text{etc.}}{p+p^{\prime}+p^{\prime\prime}+\text{etc.}}
\end{aligned}
\]
If, therefore, several observations of unequal precision, whose weights are respectively \(p,p^{\prime},p^{\prime\prime}\) etc., have given the value of the same quantity from the first \(=L\), from the second \(=L^{\prime}\), from the third \(=L^{\prime\prime}\) etc., its most plausible value will be
\[
=\frac{pL+p^{\prime}L^{\prime}+p^{\prime\prime}L^{\prime\prime}+\text{etc.}}{p+p^{\prime}+p^{\prime\prime}+\text{etc.}}
\]
and the weight of this determination \(=p+p^{\prime}+p^{\prime\prime}\text{ etc.}\) If all observations have equal precision, the most plausible value will be
\[
=\frac{L+L^{\prime}+L^{\prime\prime}+\text{etc.}}{\pi}
\]
that is, equal to the arithmetic mean of the observed values, and the weight of this determination \(=\pi\), taking the weight of the observations as the unit.
\par\nobreak\medskip\centerline{\rule{.25\linewidth}{.3pt}}
\clearpage

\clearpage
\pdfbookmark[0]{Theory of the Combination of Observations. Second Part}{en-theoria-posterior}\hypertarget{en-theoria-posterior}{}\zlabel{en-theoria-posterior}
\thispagestyle{empty}
\SourceLeaf{032}
\begin{center}
\vspace*{2em}
{\Large THEORY\par}
\bigskip
{\Large\bfseries OF THE COMBINATION OF OBSERVATIONS\par}
\bigskip
{\large SUBJECT TO THE SMALLEST ERRORS\par}
\bigskip
{\large\textsc{Second Part}\par}
\bigskip
BY\par
\bigskip
{\large CARL FRIEDRICH GAUSS\par}
\bigskip
{\small PRESENTED TO THE ROYAL SOCIETY OF SCIENCES IN 1823, ON FEBRUARY 2.\par}
\bigskip
\rule{.22\linewidth}{.3pt}\par
\bigskip
Commentationes societatis regiae scientiarum Gottingensis recentiores.
\mbox{Vol.~\textsc{v}.}
\par\medskip
Göttingen MDCCCXXIII.
\par\bigskip
\rule{.22\linewidth}{.3pt}
\end{center}
\clearpage
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{en-theoria-posterior-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\SourceLeaf{034}
\begin{center}
{\large THEORY\par}
\medskip
{\Large\bfseries OF THE COMBINATION OF OBSERVATIONS\par}
\medskip
{\large SUBJECT TO THE SMALLEST ERRORS.\par}
\medskip
{\large\textsc{Second Part.}\par}
\medskip
\rule{.22\linewidth}{.3pt}
\end{center}
\Article{23}
Several investigations still remain by which the preceding theory will be both illustrated and extended.

First of all, we must investigate whether the elimination by means of which the indeterminates \(x,y,z\) etc. are to be expressed through \(\xi,\eta,\zeta\) etc. is always possible. Since the number of the former equals that of the latter, the theory of elimination in linear equations gives the following result about this elimination. If \(\xi,\eta,\zeta\) etc. are mutually independent, it will certainly be possible; otherwise, impossible. Let us suppose for the moment that \(\xi,\eta,\zeta\) etc. are not mutually independent. Suppose instead that an identity exists between them
\[
0=F\xi+G\eta+H\zeta+\text{etc.}+K
\]
We shall therefore have
\[
\begin{aligned}
F\Sigma aa+G\Sigma ab+H\Sigma ac+\text{etc.}&=0\\
F\Sigma ab+G\Sigma bb+H\Sigma bc+\text{etc.}&=0\\
F\Sigma ac+G\Sigma bc+H\Sigma cc+\text{etc.}&=0
\end{aligned}
\]
etc., and also
\[
F\Sigma al+G\Sigma bl+H\Sigma cl+\text{etc.}=-K
\]
\par\SourceLeaf{035}
Putting, further,
\[
\left.\begin{aligned}
aF+bG+cH+\text{etc.}&=\theta\\
a^{\prime}F+b^{\prime}G+c^{\prime}H+\text{etc.}&=\theta^{\prime}\\
a^{\prime\prime}F+b^{\prime\prime}G+c^{\prime\prime}H+\text{etc.}&=\theta^{\prime\prime}
\end{aligned}\right\}\quad\text{(I)}
\]
etc., we obtain
\[
\begin{aligned}
a\theta+a^{\prime}\theta^{\prime}+a^{\prime\prime}\theta^{\prime\prime}+\text{etc.}&=0\\
b\theta+b^{\prime}\theta^{\prime}+b^{\prime\prime}\theta^{\prime\prime}+\text{etc.}&=0\\
c\theta+c^{\prime}\theta^{\prime}+c^{\prime\prime}\theta^{\prime\prime}+\text{etc.}&=0
\end{aligned}
\]
etc., and also
\[
l\theta+l^{\prime}\theta^{\prime}+l^{\prime\prime}\theta^{\prime\prime}+\text{etc.}=-K
\]
Multiplying equations (I) respectively by \(\theta,\theta^{\prime},\theta^{\prime\prime}\) etc. and adding, we therefore obtain:
\[
0=\theta\theta+\theta^{\prime}\theta^{\prime}+\theta^{\prime\prime}\theta^{\prime\prime}+\text{etc.}
\]
This equation evidently cannot hold unless \(\theta=0,\allowbreak\theta^{\prime}=0,\allowbreak\theta^{\prime\prime}=0\) etc. hold simultaneously. From this we first conclude that necessarily \(K=0\). Equations (I) then show that the functions \(v,v^{\prime},v^{\prime\prime}\) etc. are such that their values do not change if the values of the quantities \(x,y,z\) etc. receive increments or decrements respectively proportional to \(F,G,H\) etc.; evidently the same will hold for the functions \(V,V^{\prime},V^{\prime\prime}\) etc. Our supposition can therefore hold only in a case in which even from the exact values of the quantities \(V,V^{\prime},V^{\prime\prime}\) etc. it would have been impossible to determine the values of the unknowns \(x,y,z\) etc., that is, in which the problem would by its nature have been indeterminate, a case we excluded from our investigation.
\Article{24}
Let \(\beta,\beta^{\prime},\beta^{\prime\prime}\) etc. denote multipliers which have the same relation to the indeterminate \(y\) as \(\alpha,\alpha^{\prime},\alpha^{\prime\prime}\) etc. have to \(x\); namely, let
\[
\begin{aligned}
a[\beta\alpha]+b[\beta\beta]+c[\beta\gamma]+\text{etc.}&=\beta\\
a^{\prime}[\beta\alpha]+b^{\prime}[\beta\beta]+c^{\prime}[\beta\gamma]+\text{etc.}&=\beta^{\prime}\\
a^{\prime\prime}[\beta\alpha]+b^{\prime\prime}[\beta\beta]+c^{\prime\prime}[\beta\gamma]+\text{etc.}&=\beta^{\prime\prime}
\end{aligned}
\]
etc., so that identically
\[
\beta v+\beta^{\prime}v^{\prime}+\beta^{\prime\prime}v^{\prime\prime}+\text{etc.}=y-B
\]
\par\SourceLeaf{036}
Similarly, let \(\gamma,\gamma^{\prime},\gamma^{\prime\prime}\) etc. be analogous multipliers with respect to the indeterminate \(z\), namely
\[
\begin{aligned}
a[\gamma\alpha]+b[\gamma\beta]+c[\gamma\gamma]+\text{etc.}&=\gamma\\
a^{\prime}[\gamma\alpha]+b^{\prime}[\gamma\beta]+c^{\prime}[\gamma\gamma]+\text{etc.}&=\gamma^{\prime}\\
a^{\prime\prime}[\gamma\alpha]+b^{\prime\prime}[\gamma\beta]+c^{\prime\prime}[\gamma\gamma]+\text{etc.}&=\gamma^{\prime\prime}
\end{aligned}
\]
etc., so that identically
\[
\gamma v+\gamma^{\prime}v^{\prime}+\gamma^{\prime\prime}v^{\prime\prime}+\text{etc.}=z-C
\]
and so on. In this way, just as we already found in art. 20 that
\[
\Sigma\alpha a=1,\quad\Sigma\alpha b=0,\quad\Sigma\alpha c=0,\quad\text{etc., and also}\quad\Sigma\alpha l=-A
\]
we shall also have
\[
\begin{aligned}
\Sigma\beta a&=0,\quad\Sigma\beta b=1,\quad\Sigma\beta c=0,\quad\text{etc., and}\quad\Sigma\beta l=-B\\
\Sigma\gamma a&=0,\quad\Sigma\gamma b=0,\quad\Sigma\gamma c=1,\quad\text{etc., and}\quad\Sigma\gamma l=-C
\end{aligned}
\]
and so on. Likewise, just as art. 20 gave \(\Sigma\alpha\alpha=[\alpha\alpha]\), we shall also have
\[
\Sigma\beta\beta=[\beta\beta],\quad\Sigma\gamma\gamma=[\gamma\gamma]\quad\text{etc.}
\]
Multiplying, further, the values of \(\alpha,\alpha^{\prime},\alpha^{\prime\prime}\) etc. (art. 20. IV) respectively by \(\beta,\beta^{\prime},\beta^{\prime\prime}\) etc. and adding, we obtain
\[
\alpha\beta+\alpha^{\prime}\beta^{\prime}+\alpha^{\prime\prime}\beta^{\prime\prime}\quad\text{etc.}=[\alpha\beta],\quad\text{or}\quad\Sigma\alpha\beta=[\alpha\beta]
\]
But multiplying the values of \(\beta,\beta^{\prime},\beta^{\prime\prime}\) etc. respectively by \(\alpha,\alpha^{\prime},\alpha^{\prime\prime}\) etc. and adding gives, in the same way,
\[
\alpha\beta+\alpha^{\prime}\beta^{\prime}+\alpha^{\prime\prime}\beta^{\prime\prime}+\text{etc.}=[\beta\alpha],\quad\text{hence}\quad[\alpha\beta]=[\beta\alpha]
\]
In precisely the same way we obtain
\[
[\alpha\gamma]=[\gamma\alpha]=\Sigma\alpha\gamma,\quad[\beta\gamma]=[\gamma\beta]=\Sigma\beta\gamma\quad\text{etc.}
\]
\clearpage

\Article{25}
Let \(\lambda,\lambda^{\prime},\lambda^{\prime\prime}\) etc. further denote the values of the functions \(v,v^{\prime},v^{\prime\prime}\) etc. obtained when for \(x,y,z\) etc. we substitute their most plausible values \(A,B,C\) etc., namely
\SourceLeaf{037}
\[
\begin{aligned}
aA+bB+cC+\text{etc.}+l&=\lambda\\
a^{\prime}A+b^{\prime}B+c^{\prime}C+\text{etc.}+l^{\prime}&=\lambda^{\prime}\\
a^{\prime\prime}A+b^{\prime\prime}B+c^{\prime\prime}C+\text{etc.}+l^{\prime\prime}&=\lambda^{\prime\prime}
\end{aligned}
\]
etc.; let us put, in addition,
\[
\lambda\lambda+\lambda^{\prime}\lambda^{\prime}+\lambda^{\prime\prime}\lambda^{\prime\prime}+\text{etc.}=M
\]
so that \(M\) is the value of the function \(\Omega\) corresponding to the most plausible values of the indeterminates, and hence, by what we proved in art. 20, the minimum value of this function. Then \(a\lambda+a^{\prime}\lambda^{\prime}+a^{\prime\prime}\lambda^{\prime\prime}+\text{etc.}\) will be the value of \(\xi\) corresponding to the values \(x=A,\allowbreak y=B,\allowbreak z=C\) etc., and therefore \(=0\), that is, we shall have
\[
\Sigma a\lambda=0
\]
and similarly
\[
\begin{aligned}
&\Sigma b\lambda=0,\quad\Sigma c\lambda=0\quad\text{etc.;}\\
&\text{and also}\quad\Sigma\alpha\lambda=0,\quad\Sigma\beta\lambda=0,\quad\Sigma\gamma\lambda=0\quad\text{etc.}
\end{aligned}
\]
Finally, multiplying the expressions for \(\lambda,\lambda^{\prime},\lambda^{\prime\prime}\) etc. respectively by \(\lambda,\lambda^{\prime},\lambda^{\prime\prime}\) etc. and adding, we obtain \(l\lambda+l^{\prime}\lambda^{\prime}+l^{\prime\prime}\lambda^{\prime\prime}+\text{etc.}=\lambda\lambda+\lambda^{\prime}\lambda^{\prime}+\lambda^{\prime\prime}\lambda^{\prime\prime}+\text{etc.}\), or
\[
\Sigma l\lambda=M
\]
\Article{26}
In the equation \(v=ax+by+cz+\text{etc.}+l\), substituting expressions VII of art. 21 for \(x,y,z\) etc. and applying the reductions evident from what precedes gives
\[
v=\alpha\xi+\beta\eta+\gamma\zeta+\text{etc.}+\lambda
\]
and in the same way we shall have identically
\[
\begin{aligned}
v^{\prime}&=\alpha^{\prime}\xi+\beta^{\prime}\eta+\gamma^{\prime}\zeta+\text{etc.}+\lambda^{\prime}\\
v^{\prime\prime}&=\alpha^{\prime\prime}\xi+\beta^{\prime\prime}\eta+\gamma^{\prime\prime}\zeta+\text{etc.}+\lambda^{\prime\prime}
\end{aligned}
\]
etc. Multiplying either these equations or equations I of art. 20 respectively by \(\lambda,\lambda^{\prime},\lambda^{\prime\prime}\) etc. and adding shows that identically
\[
\lambda v+\lambda^{\prime}v^{\prime}+\lambda^{\prime\prime}v^{\prime\prime}+\text{etc.}=M
\]
\clearpage

\SourceLeaf{038}
\Article{27}
The function \(\Omega\) can be expressed in indefinitely many forms, which it will be worth developing. First, by squaring equations I of art. 20 and adding, we obtain immediately
\[
\begin{aligned}
\Omega={}&xx\Sigma aa+yy\Sigma bb+zz\Sigma cc+\text{etc.}\\
&+2xy\Sigma ab+2xz\Sigma ac+2yz\Sigma bc+\text{etc.}\\
&+2x\Sigma al+2y\Sigma bl+2z\Sigma cl+\text{etc.}+\Sigma ll
\end{aligned}
\]
which is the \textit{first} form.

Multiplying the same equations respectively by \(v,v^{\prime},v^{\prime\prime}\) etc. and adding, we obtain:
\[
\Omega=\xi x+\eta y+\zeta z+\text{etc.}+lv+l^{\prime}v^{\prime}+l^{\prime\prime}v^{\prime\prime}+\text{etc.}
\]
and hence, substituting for \(v,v^{\prime},v^{\prime\prime}\) etc. the expressions given in the preceding article,
\[
\Omega=\xi x+\eta y+\zeta z+\text{etc.}-A\xi-B\eta-C\zeta-\text{etc.}+M
\]
or
\[
\Omega=\xi(x-A)+\eta(y-B)+\zeta(z-C)+\text{etc.}+M
\]
which is the \textit{second} form.

Substituting expressions VII of art. 21 for \(x-A,y-B,z-C\) etc. in the second form, we obtain the \textit{third} form:
\[
\begin{aligned}
\Omega={}&[\alpha\alpha]\xi\xi+[\beta\beta]\eta\eta+[\gamma\gamma]\zeta\zeta+\text{etc.}\\
&+2[\alpha\beta]\xi\eta+2[\alpha\gamma]\xi\zeta+2[\beta\gamma]\eta\zeta+\text{etc.}+M
\end{aligned}
\]
To these we may add the \textit{fourth} form, which follows of itself from the third form and the formulas of the preceding article:
\[
\Omega=(v-\lambda)^2+(v^{\prime}-\lambda^{\prime})^2+(v^{\prime\prime}-\lambda^{\prime\prime})^2+\text{etc.}+M,\quad\text{or}
\]
\[
\Omega=M+\Sigma(v-\lambda)^2
\]
This form puts the condition for a minimum directly before our eyes.
\Article{28}
Let \(e,e^{\prime},e^{\prime\prime}\) etc. be the errors committed in the observations that gave \(V=L,\allowbreak V^{\prime}=L^{\prime}\quad V^{\prime\prime}=L^{\prime\prime}\) etc.; that is, let the true values of the functions \(V,V^{\prime},V^{\prime\prime}\) etc. be respectively \(L-e,L^{\prime}-e^{\prime},L^{\prime\prime}-e^{\prime\prime}\) etc., and hence the true values of \(v,v^{\prime},v^{\prime\prime}\) etc. respectively \(-e\BareRoot{p},\allowbreak-e^{\prime}\BareRoot{p^{\prime}},\allowbreak-e^{\prime\prime}\BareRoot{p^{\prime\prime}}\) etc. The true value of \(x\) will therefore be
\SourceLeaf{039}
\[
=A-\alpha e\BareRoot{p}-\alpha^{\prime}e^{\prime}\BareRoot{p^{\prime}}-\alpha^{\prime\prime}e^{\prime\prime}\BareRoot{p^{\prime\prime}}-\text{etc.}
\]
or, for the error committed in the best determination of the value of \(x\), which it is convenient to denote by \(Ex\), we have
\[
=\alpha e\BareRoot{p}+\alpha^{\prime}e^{\prime}\BareRoot{p^{\prime}}+\alpha^{\prime\prime}e^{\prime\prime}\BareRoot{p^{\prime\prime}}+\text{etc.}
\]
Similarly, the error committed in the best determination of the value of \(y\), which we shall denote by \(Ey\), will be
\[
=\beta e\BareRoot{p}+\beta^{\prime}e^{\prime}\BareRoot{p^{\prime}}+\beta^{\prime\prime}e^{\prime\prime}\BareRoot{p^{\prime\prime}}+\text{etc.}
\]
The mean value of the square \((Ex)^2\) is found to be
\[
=mmp(\alpha\alpha+\alpha^{\prime}\alpha^{\prime}+\alpha^{\prime\prime}\alpha^{\prime\prime}+\text{etc.})=mmp[\alpha\alpha]
\]
and for the mean value of the square \((Ey)^2\) we similarly find \(=mmp[\beta\beta]\) etc., as we have already shown above. We may now also assign the mean value of the \textit{product} \(Ex.Ey\), which is found to be
\[
=mmp(\alpha\beta+\alpha^{\prime}\beta^{\prime}+\alpha^{\prime\prime}\beta^{\prime\prime}+\text{etc.})=mmp[\alpha\beta]
\]
These statements can also be expressed neatly as follows. The mean values of the squares \((Ex)^2,(Ey)^2\) etc. are respectively equal to the products of \(\frac12mmp\) and the second partial derivatives
\[
\frac{dd\Omega}{d\xi^2},\quad\frac{dd\Omega}{d\eta^2}\quad\text{etc.}
\]
and the mean value of a product such as \(Ex.Ey\) is equal to the product of \(\frac12mmp\) and the derivative \(\frac{dd\Omega}{d\xi.d\eta}\): provided, of course, that \(\Omega\) is considered as a function of the indeterminates \(\xi,\eta,\zeta\) etc.
\clearpage

\Article{29}
Let \(t\) denote a given linear function of the quantities \(x,y,z\) etc.; say,
\[
t=fx+gy+hz+\text{etc.}+k
\]
The value of \(t\) obtained from the most plausible values of \(x,y,z\) etc. will therefore be \(=fA+gB+hC+\text{etc.}+k\), which we shall denote by \(K\). If this is adopted as the true value of \(t\), an error is committed, which will be
\SourceLeaf{040}
\[
=fEx+gEy+hEz+\text{etc.}
\]
and will be denoted by \(Et\). Clearly, the mean value of this error is \(=0\), or the error will be free of a constant part. But the mean value of the square \((Et)^2\), or the mean value of the sum
\[
\begin{array}{llll}
ff(Ex)^2&+2fg\,Ex.Ey&+2fh\,Ex.Ez&+\text{etc.}\\
&+gg(Ey)^2&+2gh\,Ey.Ez&+\text{etc.}\\
&&+hh(Ez)^2&+\text{etc. etc.}
\end{array}
\]
is, by what we set out in the preceding article, equal to the product of \(mmp\) and the sum
\[
\begin{array}{llll}
ff[\alpha\alpha]&+2fg[\alpha\beta]&+2fh[\alpha\gamma]&+\text{etc.}\\
&+gg[\beta\beta]&+2gh[\beta\gamma]&+\text{etc.}\\
&&+hh[\gamma\gamma]&+\text{etc. etc.}
\end{array}
\]
or to the product of \(mmp\) and the value of the function \(\Omega-M\) obtained by the substitutions
\[
\xi=f,\quad\eta=g,\quad\zeta=h\quad\text{etc.}
\]
Thus, denoting this particular value of the function \(\Omega-M\) by \(\omega\), the mean error to be feared while we adhere to the determination \(t=K\) will be \(=m\BareRoot{p\omega}\), or the weight of this determination will be \(=\frac1\omega\).

Since we have identically
\[
\Omega-M=(x-A)\xi+(y-B)\eta+(z-C)\zeta+\text{etc.}
\]
it is clear that \(\omega\) is also equal to the particular value of the expression
\[
(x-A)f+(y-B)g+(z-C)h+\text{etc.}
\]
or to the particular value of \(t-K\) obtained when the indeterminates \(x,y,z\) etc. are assigned those values that correspond to the values \(\xi,\eta,\zeta\) etc. being \(f,g,h\) etc.

Finally, we observe that if \(t\) is expressed identically as a function of \(\xi,\eta,\zeta\) etc., its constant part must be \(=K\). Thus, if identically
\[
t=F\xi+G\eta+H\zeta+\text{etc.}+K,\quad\text{then}\quad\omega=fF+gG+hH+\text{etc.}
\]
\SourceLeaf{041}
\Article{30}
The function \(\Omega\) attains its \textit{absolute minimum} value \(M\), as we saw above, on putting \(x=A,\allowbreak y=B,\allowbreak z=C\) etc., or \(\xi=0,\allowbreak\eta=0,\allowbreak\zeta=0\) etc. But if one of these quantities has already been assigned a \textit{different} value, e.g. \(x=A+\Delta\), then, as the others vary, \(\Omega\) can attain a \textit{relative minimum} value, which is clearly obtained by means of the equations
\[
x=A+\Delta,\quad\frac{d\Omega}{dy}=0,\quad\frac{d\Omega}{dz}=0\quad\text{etc.}
\]
We must therefore have \(\eta=0,\zeta=0\) etc., and hence the relation gives
\[
x=A+[\alpha\alpha]\xi+[\alpha\beta]\eta+[\alpha\gamma]\zeta+\text{etc.},\quad\xi=\frac{\Delta}{[\alpha\alpha]}
\]
At the same time we shall have
\[
y=B+\frac{[\alpha\beta]\Delta}{[\alpha\alpha]},\quad z=C+\frac{[\alpha\gamma]\Delta}{[\alpha\alpha]}\quad\text{etc.}
\]
The relative minimum value of \(\Omega\) is then \(=[\alpha\alpha]\xi\xi+M=M+\frac{\Delta\Delta}{[\alpha\alpha]}\). Conversely, we conclude from this that if the value of \(\Omega\) must not exceed the prescribed bound \(M+\mu\mu\), the value of \(x\) must necessarily lie between the bounds \(A-\mu\BareRoot{[\alpha\alpha]}\) and \(A+\mu\BareRoot{[\alpha\alpha]}\). It deserves notice that \(\mu\BareRoot{[\alpha\alpha]}\) is equal to the mean error to be feared in the most plausible value of \(x\) if we put \(\mu=m\BareRoot{p}\), that is, if \(\mu\) is equal to the mean error of observations to which the weight \(=1\) is assigned.

Let us investigate more generally the minimum value of \(\Omega\) that can occur for a given value of \(t\), where, as in the preceding article, \(t\) denotes the linear function \(fx+gy+hz+\text{etc.}+k\) and its most plausible value is \(=K\): let the prescribed value of \(t\) be denoted by \(K+\kappa\). From the theory of maxima and minima, it is known that the solution of the problem is to be sought from the equations
\[
\begin{aligned}
\frac{d\Omega}{dx}&=\theta\frac{dt}{dx}\\[3pt]
\frac{d\Omega}{dy}&=\theta\frac{dt}{dy}\\[3pt]
\frac{d\Omega}{dz}&=\theta\frac{dt}{dz}\quad\text{etc.}
\end{aligned}
\]
or \(\xi=\theta f,\allowbreak\eta=\theta g,\allowbreak\zeta=\theta h\) etc., where \(\theta\) denotes a multiplier that is still undetermined. Thus, if, as in the preceding article, we put \textit{identically}
\[
t=F\xi+G\eta+H\zeta+\text{etc.}+K
\]
we shall have
\SourceLeaf{042}
\[
\begin{aligned}
K+\kappa&=\theta(fF+gG+hH+\text{etc.})+K,\quad\text{or}\\[3pt]
\theta&=\frac{\kappa}{\omega}
\end{aligned}
\]
taking \(\omega\) in the same sense as in the preceding article. And since \(\Omega-M\) is identically a homogeneous function of the second degree in the indeterminates \(\xi,\eta,\zeta\) etc., it follows of itself that its value for \(\xi=\theta f,\allowbreak\eta=\theta g,\allowbreak\zeta=\theta h\) etc. becomes \(=\theta\theta\omega\), and hence that the minimum value that \(\Omega\) can attain for \(t=K+\kappa\) becomes \(=M+\theta\theta\omega=M+\frac{\kappa\kappa}{\omega}\). Conversely, if \(\Omega\) must not exceed a prescribed value \(M+\mu\mu\), the value of \(t\) must necessarily lie between the bounds \(K-\mu\BareRoot{\omega}\) and \(K+\mu\BareRoot{\omega}\), where \(\mu\BareRoot{\omega}\) is equal to the mean error to be feared in the most plausible determination of \(t\) if for \(\mu\) we take the mean error of observations to which the weight \(=1\) is assigned.

\clearpage

\Article{31}
Whenever the number of quantities \(x,y,z\) etc. is somewhat larger, the numerical determination of the values \(A,B,C\) etc. from the equations \(\xi=0,\allowbreak\eta=0.\quad\zeta=0\) etc. by ordinary elimination becomes rather laborious. For this reason, in Theoria Motus Corporum Coelestium, art.\ 182, we indicated a special algorithm and explained it at length in the \textit{Disquisitione de elementis ellipticis Palladis} (Comm. recent. Soc. Gotting Vol.\ I), by which this labour is made as simple as the matter permits. Namely, the function \(\Omega\) is to be brought into a form such as:
\[
\frac{u^{0}u^{0}}{\mathfrak{A}^{0}}+\frac{u^{\prime}u^{\prime}}{\mathfrak{B}^{\prime}}+\frac{u^{\prime\prime}u^{\prime\prime}}{\mathfrak{C}^{\prime\prime}}+\frac{u^{\prime\prime\prime}u^{\prime\prime\prime}}{\mathfrak{D}^{\prime\prime\prime}}+\text{etc.}+M
\]
Here the divisors \(\mathfrak{A}^{0},\mathfrak{B}^{\prime},\mathfrak{C}^{\prime\prime},\mathfrak{D}^{\prime\prime\prime}\) etc. are determinate quantities, while \(u^{0},u^{\prime},u^{\prime\prime},u^{\prime\prime\prime}\) etc. are linear functions of \(x,y,z\) etc.; the second, \(u^{\prime}\), however, is free of \(x\), the third, \(u^{\prime\prime}\), free of \(x\) and \(y\), the fourth, \(u^{\prime\prime\prime}\), free of \(x,y\) and \(z\), and so on, so that the last, \(u^{(\pi-1)}\), involves only the last of the indeterminates \(x,y,z\) etc. Finally, the coefficients by which \(x,y,z\) etc. are respectively multiplied in \(u^{0},u^{\prime},u^{\prime\prime}\) etc. are respectively equal to \(\mathfrak{A}^{0},\mathfrak{B}^{\prime},\mathfrak{C}^{\prime\prime}\) etc. Once this has been done, we must put \(u^{0}=0,\allowbreak u^{\prime}=0,\allowbreak u^{\prime\prime}=0,\allowbreak u^{\prime\prime\prime}=0\) etc., from which the values of the unknowns \(x,y,z\) etc. will be obtained most conveniently in reverse order. It seems unnecessary to repeat here the algorithm itself by which this transformation of the function \(\Omega\) is carried out.

But the indeterminate elimination, by means of which the weights of these determinations must be found, requires a much more lengthy calculation still. Inde\SourceLeaf{043}%
ed, the weight of the determination of the last unknown (which alone enters the last \(u^{(\pi-1)}\)) is easily found, from what has been proved in Theoria Motus Corporum Coelestium, to be equal to the last term in the series of divisors \(\mathfrak{A}^{0},\mathfrak{B}^{\prime},\mathfrak{C}^{\prime\prime}\) etc. Hence several calculators, to avoid that laborious elimination when other means were lacking, resorted to repeating the algorithm of which we have spoken several times, changing the order of the quantities \(x,y,z\) etc. so that each in turn occupied the last place. We therefore hope that geometers will welcome our presenting here a new method of calculating the weights of the determinations, drawn from a deeper investigation of the subject, which seems to leave nothing further to be desired.

\Article{32}
Let us therefore put (I)
\[
\begin{array}{rclllll}
u^{0}&=&\mathfrak{A}^{0}x&+\mathfrak{B}^{0}y&+\mathfrak{C}^{0}z&+\text{etc.}&+\mathfrak{L}^{0}\\
u^{\prime}&=&&\mathfrak{B}^{\prime}y&+\mathfrak{C}^{\prime}z&+\text{etc.}&+\mathfrak{L}^{\prime}\\
u^{\prime\prime}&=&&&\mathfrak{C}^{\prime\prime}z&+\text{etc.}&+\mathfrak{L}^{\prime\prime}\\
\text{etc.}
\end{array}
\]
Then we shall have identically
\[
\begin{aligned}
\tfrac12d\Omega&=\xi\,dx+\eta\,dy+\zeta\,dz+\text{etc.}\\[3pt]
&=\frac{u^{0}du^{0}}{\mathfrak{A}^{0}}+\frac{u^{\prime}du^{\prime}}{\mathfrak{B}^{\prime}}+\frac{u^{\prime\prime}du^{\prime\prime}}{\mathfrak{C}^{\prime\prime}}+\text{etc.}\\[3pt]
&=u^{0}\left(dx+\frac{\mathfrak{B}^{0}}{\mathfrak{A}^{0}}dy+\frac{\mathfrak{C}^{0}}{\mathfrak{A}^{0}}dz+\text{etc.}\right)\\
&\qquad+u^{\prime}\left(dy+\frac{\mathfrak{C}^{\prime}}{\mathfrak{B}^{\prime}}dz+\text{etc.}\right)+u^{\prime\prime}(dz+\text{etc.})+\text{etc.}
\end{aligned}
\]
from which we conclude (II)
\[
\begin{aligned}
\xi&=u^{0}\\
\eta&=\frac{\mathfrak{B}^{0}}{\mathfrak{A}^{0}}u^{0}+u^{\prime}\\
\zeta&=\frac{\mathfrak{C}^{0}}{\mathfrak{A}^{0}}u^{0}+\frac{\mathfrak{C}^{\prime}}{\mathfrak{B}^{\prime}}u^{\prime}+u^{\prime\prime}\\
&\text{etc.}
\end{aligned}
\]
Suppose that from this the following formulas are derived (III)
\SourceLeaf{044}
\[
\begin{aligned}
u^{0}&=\xi\\
u^{\prime}&=A^{\prime}\xi+\eta\\
u^{\prime\prime}&=A^{\prime\prime}\xi+B^{\prime\prime}\eta+\zeta\\
&\text{etc.}
\end{aligned}
\]
Now, from the total differential of the equation
\[
\Omega=\xi(x-A)+\eta(y-B)+\zeta(z-C)+\text{etc.}+M
\]
subtracting the equation
\[
\tfrac12d\Omega=\xi\,dx+\eta\,dy+\zeta\,dz+\text{etc.}
\]
gives
\[
\tfrac12d\Omega=(x-A)d\xi+(y-B)d\eta+(z-C)d\zeta+\text{etc.}
\]
This expression must be identical with the following one derived from III:
\[
\begin{aligned}
&\frac{u^{0}}{\mathfrak{A}^{0}}.d\xi+\frac{u^{\prime}}{\mathfrak{B}^{\prime}}(A^{\prime}d\xi+d\eta)\\
&\qquad+\frac{u^{\prime\prime}}{\mathfrak{C}^{\prime\prime}}(A^{\prime\prime}d\xi+B^{\prime\prime}d\eta+d\zeta)+\text{etc.}
\end{aligned}
\]
From this we conclude (IV)
\[
\begin{array}{rcllll}
x&=&\dfrac{u^{0}}{\mathfrak{A}^{0}}&+A^{\prime}.\dfrac{u^{\prime}}{\mathfrak{B}^{\prime}}&+A^{\prime\prime}.\dfrac{u^{\prime\prime}}{\mathfrak{C}^{\prime\prime}}&+\text{etc.}+A\\[7pt]
y&=&&\dfrac{u^{\prime}}{\mathfrak{B}^{\prime}}&+B^{\prime\prime}.\dfrac{u^{\prime\prime}}{\mathfrak{C}^{\prime\prime}}&+\text{etc.}+B\\[7pt]
z&=&&&\dfrac{u^{\prime\prime}}{\mathfrak{C}^{\prime\prime}}&+\text{etc.}+C\\[4pt]
\text{etc.}
\end{array}
\]
Substituting in these expressions for \(u^{0},u^{\prime},u^{\prime\prime}\) etc. their values taken from III will complete the indeterminate elimination. In particular, to determine the weights we shall have (V)
\[
\begin{aligned}
\relax[\alpha\alpha]&=\frac1{\mathfrak{A}^{0}}+\frac{A^{\prime}A^{\prime}}{\mathfrak{B}^{\prime}}+\frac{A^{\prime\prime}A^{\prime\prime}}{\mathfrak{C}^{\prime\prime}}+\frac{A^{\prime\prime\prime}A^{\prime\prime\prime}}{\mathfrak{D}^{\prime\prime\prime}}+\text{etc.}\\[4pt]
[\varbeta\varbeta]&=\phantom{\frac1{\mathfrak{A}^{0}}+{}}\frac1{\mathfrak{B}^{\prime}}+\frac{B^{\prime\prime}B^{\prime\prime}}{\mathfrak{C}^{\prime\prime}}+\frac{B^{\prime\prime\prime}B^{\prime\prime\prime}}{\mathfrak{D}^{\prime\prime\prime}}+\text{etc.}\\[4pt]
[\gamma\gamma]&=\phantom{\frac1{\mathfrak{A}^{0}}+\frac1{\mathfrak{B}^{\prime}}+{}}\frac1{\mathfrak{C}^{\prime\prime}}+\frac{C^{\prime\prime\prime}C^{\prime\prime\prime}}{\mathfrak{D}^{\prime\prime\prime}}+\text{etc.}\\
&\text{etc.}
\end{aligned}
\]
The simplicity of these formulas leaves nothing to be desired. Equally simple formulas also result for the remaining
\SourceLeaf{045}%
coefficients \([\alpha\varbeta],[\alpha\gamma],[\varbeta\gamma]\) etc., but since their use is less frequent, we refrain from giving them here.

\clearpage

\Article{33}
Because of the importance of the matter, and so that everything may be ready for calculation, it seemed appropriate also to write down here explicit formulas for determining the coefficients \(A^{\prime},A^{\prime\prime},A^{\prime\prime\prime}\) etc., \(B^{\prime\prime},B^{\prime\prime\prime}\) etc. etc. This calculation can be carried out in two ways, since identities must result both when the values of \(u^{0},u^{\prime},u^{\prime\prime}\) etc. taken from III are substituted in II, and when the values of \(\xi,\eta,\zeta\) etc. from II are substituted in III. The first way supplies the following systems of formulas:
\[
\begin{aligned}
\frac{\mathfrak{B}^{0}}{\mathfrak{A}^{0}}+A^{\prime}&=0\\[4pt]
\frac{\mathfrak{C}^{0}}{\mathfrak{A}^{0}}+\frac{\mathfrak{C}^{\prime}}{\mathfrak{B}^{\prime}}.A^{\prime}+A^{\prime\prime}&=0\\[4pt]
\frac{\mathfrak{D}^{0}}{\mathfrak{A}^{0}}+\frac{\mathfrak{D}^{\prime}}{\mathfrak{B}^{\prime}}.A^{\prime}+\frac{\mathfrak{D}^{\prime\prime}}{\mathfrak{C}^{\prime\prime}}.A^{\prime\prime}+A^{\prime\prime\prime}&=0
\end{aligned}
\]
etc., from which \(A^{\prime},A^{\prime\prime},A^{\prime\prime\prime}\) etc. are found.
\[
\begin{aligned}
\frac{\mathfrak{C}^{\prime}}{\mathfrak{B}^{\prime}}+B^{\prime\prime}&=0\\[4pt]
\frac{\mathfrak{D}^{\prime}}{\mathfrak{B}^{\prime}}+\frac{\mathfrak{D}^{\prime\prime}}{\mathfrak{C}^{\prime\prime}}.B^{\prime\prime}+B^{\prime\prime\prime}&=0
\end{aligned}
\]
etc., from which \(B^{\prime\prime},B^{\prime\prime\prime}\) etc. are found.
\[
\frac{\mathfrak{D}^{\prime\prime}}{\mathfrak{C}^{\prime\prime}}+C^{\prime\prime\prime}=0
\]
etc., from which \(C^{\prime\prime\prime}\) etc. are found. And so on.

The other way gives these formulas:
\[
\mathfrak{A}^{0}A^{\prime}+\mathfrak{B}^{0}=0
\]
from which \(A^{\prime}\) is obtained.
\[
\begin{array}{rllll}
\mathfrak{A}^{0}A^{\prime\prime}&+\mathfrak{B}^{0}B^{\prime\prime}&+\mathfrak{C}^{0}&=0\\
&\mathfrak{B}^{\prime}B^{\prime\prime}&+\mathfrak{C}^{\prime}&=0
\end{array}
\]
from which \(B^{\prime\prime}\) and \(A^{\prime\prime}\) are found.
\SourceLeaf{046}
\[
\begin{array}{rlllll}
\mathfrak{A}^{0}A^{\prime\prime\prime}&+\mathfrak{B}^{0}B^{\prime\prime\prime}&+\mathfrak{C}^{0}C^{\prime\prime\prime}&+\mathfrak{D}^{0}&=0\\
&\mathfrak{B}^{\prime}B^{\prime\prime\prime}&+\mathfrak{C}^{\prime}C^{\prime\prime\prime}&+\mathfrak{D}^{\prime}&=0\\
&&\mathfrak{C}^{\prime\prime}C^{\prime\prime\prime}&+\mathfrak{D}^{\prime\prime}&=0
\end{array}
\]
from which \(C^{\prime\prime\prime},B^{\prime\prime\prime},A^{\prime\prime\prime}\) are found. And so on.

The two ways are almost equally convenient if the weights of the determinations of all the quantities \(x,y,z\) etc. are wanted; but whenever only one or two of the quantities \([\alpha\alpha],\allowbreak[\varbeta\varbeta],\allowbreak[\gamma\gamma]\) etc. are required, the first system will clearly be far preferable.

Moreover, combining equations I with IV leads to the same formulas and also supplies two ways of calculating the most plausible values \(A,B,C\) etc. themselves; namely, \textit{first},
\[
\begin{aligned}
A&=-\frac{\mathfrak{L}^{0}}{\mathfrak{A}^{0}}-A^{\prime}\frac{\mathfrak{L}^{\prime}}{\mathfrak{B}^{\prime}}-A^{\prime\prime}\frac{\mathfrak{L}^{\prime\prime}}{\mathfrak{C}^{\prime\prime}}-A^{\prime\prime\prime}\frac{\mathfrak{L}^{\prime\prime\prime}}{\mathfrak{D}^{\prime\prime\prime}}-\text{etc.}\\[4pt]
B&=-\frac{\mathfrak{L}^{\prime}}{\mathfrak{B}^{\prime}}-B^{\prime\prime}\frac{\mathfrak{L}^{\prime\prime}}{\mathfrak{C}^{\prime\prime}}-B^{\prime\prime\prime}\frac{\mathfrak{L}^{\prime\prime\prime}}{\mathfrak{D}^{\prime\prime\prime}}-\text{etc.}\\[4pt]
C&=-\frac{\mathfrak{L}^{\prime\prime}}{\mathfrak{C}^{\prime\prime}}-C^{\prime\prime\prime}\frac{\mathfrak{L}^{\prime\prime\prime}}{\mathfrak{D}^{\prime\prime\prime}}-\text{etc.}\\
&\text{etc.}
\end{aligned}
\]
The other calculation is identical with the ordinary one, in which we put \(u^{0}=0,\allowbreak u^{\prime}=0,\allowbreak u^{\prime\prime}=0\) etc.

\Article{34}
What we set out in art.\ 32 consists only of special cases of a more general theorem, which is as follows:

\textsc{Theorem.} \textit{Let \(t\) denote the following linear function of the indeterminates \(x,y,z\) etc.}
\[
t=fx+gy+hz+\text{etc.}+k
\]
\textit{which, when transformed into a function of the indeterminates \(u^{0},u^{\prime},u^{\prime\prime}\) etc., becomes}
\[
t=k^{0}u^{0}+k^{\prime}u^{\prime}+k^{\prime\prime}u^{\prime\prime}+\text{etc.}+K
\]
\textit{Then \(K\) will be the most plausible value of \(t\), and the weight of this determination will be}
\[
=\frac1{\mathfrak{A}^{0}k^{0}k^{0}+\mathfrak{B}^{\prime}k^{\prime}k^{\prime}+\mathfrak{C}^{\prime\prime}k^{\prime\prime}k^{\prime\prime}+\text{etc.}}
\]
\textit{Proof.} The first part of the theorem is clear because the most plausible value of \(t\) must correspond to the values \(u^{0}=0,\allowbreak u^{\prime}=0,\allowbreak u^{\prime\prime}=0\) etc. To prove the lat\SourceLeaf{047}%
ter part, we observe that, since \(\tfrac12d\Omega=\xi\,dx+\eta\,dy+\zeta\,dz+\text{etc.}\) and \(dt=f\,dx+g\,dy+h\,dz+\text{etc.}\), the following holds for \(\xi=f.\quad\eta=g,\allowbreak\zeta=h\) etc., independently of the values of the differentials \(dx,dy,dz\) etc.:
\[
d\Omega=2dt
\]
It therefore follows that, for the same values \(\xi=f,\allowbreak\eta=g,\allowbreak\zeta=h\) etc.,
\[
\begin{aligned}
&\frac{u^{0}}{\mathfrak{A}^{0}}du^{0}+\frac{u^{\prime}}{\mathfrak{B}^{\prime}}du^{\prime}+\frac{u^{\prime\prime}}{\mathfrak{C}^{\prime\prime}}.du^{\prime\prime}+\text{etc.}\\
&\qquad=k^{0}du^{0}+k^{\prime}du^{\prime}+k^{\prime\prime}du^{\prime\prime}+\text{etc.}
\end{aligned}
\]
It is now readily seen that if \(dx,dy,dz\) etc. are independent of one another, then \(du^{0},du^{\prime},du^{\prime\prime}\) etc. are also independent of one another; from this we conclude that for \(\xi=f,\allowbreak\eta=g,\allowbreak\zeta=h\) etc.,
\[
u^{0}=\mathfrak{A}^{0}k^{0},\quad u^{\prime}=\mathfrak{B}^{\prime}k^{\prime},\quad u^{\prime\prime}=\mathfrak{C}^{\prime\prime}k^{\prime\prime}\quad\text{etc.}
\]
The value of \(\Omega\) corresponding to the same values will therefore be
\[
=\mathfrak{A}^{0}k^{0}k^{0}+\mathfrak{B}^{\prime}k^{\prime}k^{\prime}+\mathfrak{C}^{\prime\prime}k^{\prime\prime}k^{\prime\prime}+\text{etc.}+M
\]
from which the truth of our theorem follows directly by art.\ 29.

If, moreover, we wish to carry out the transformation of the function \(t\) directly, i.\ e. without knowing substitutions IV of art.\ 32, the following formulas are available:
\[
\begin{aligned}
f&=\mathfrak{A}^{0}k^{0}\\
g&=\mathfrak{B}^{0}k^{0}+\mathfrak{B}^{\prime}k^{\prime}\\
h&=\mathfrak{C}^{0}k^{0}+\mathfrak{C}^{\prime}k^{\prime}+\mathfrak{C}^{\prime\prime}k^{\prime\prime}\quad\text{etc.,}
\end{aligned}
\]
from which the coefficients \(k^{0},k^{\prime},k^{\prime\prime}\) etc. will be determined successively, and finally we shall have
\[
K=k-\mathfrak{L}^{0}k^{0}-\mathfrak{L}^{\prime}k^{\prime}-\mathfrak{L}^{\prime\prime}k^{\prime\prime}-\text{etc.}
\]

\clearpage

\Article{35}
The following problem deserves a separate treatment, both because of its practical usefulness and because of the elegance of its solution.

\textit{To find the changes in the most plausible values of the unknowns produced by the addition of a new equation, and the weights of the new determinations.}

We shall retain the notation used above, so that the original equations, reduced to weight \(=1\), are these: \(v=0,\allowbreak v^{\prime}=0,\allowbreak v^{\prime\prime}=0\) etc.; for the indefinite su\SourceLeaf{048}%
m we write \(vv+v^{\prime}v^{\prime}+v^{\prime\prime}v^{\prime\prime}\quad\text{etc.}=\Omega\); and \(\xi,\eta,\zeta\) etc. are the partial differential quotients
\[
\frac{d\Omega}{2dx},\quad\frac{d\Omega}{2dy},\quad\frac{d\Omega}{2dz}\quad\text{etc.}
\]
and finally indefinite elimination gives
\[
\left.\begin{aligned}
x&=A+[\alpha\alpha]\xi+[\alpha\beta]\eta+[\alpha\gamma]\zeta+\text{etc.}\\
y&=B+[\alpha\beta]\xi+[\beta\beta]\eta+[\beta\gamma]\zeta+\text{etc.}\\
z&=C+[\alpha\gamma]\xi+[\beta\gamma]\eta+[\gamma\gamma]\zeta+\text{etc.}
\end{aligned}\right\}\ (\mathrm{I})
\]
Now let us suppose that a new equation \(v^*=0\) is added (approximately true, and with weight \(=1\)), and let us investigate how much this will change both the most plausible values of the unknowns \(A,B,C\) etc. and the coefficients \([\alpha\alpha],[\alpha\beta]\) etc.

Let us put \(\Omega+v^*v^*=\Omega^*,\allowbreak\frac{d\Omega^*}{2dx}=\xi^*,\allowbreak\frac{d\Omega^*}{2dy}=\eta^*,\allowbreak\frac{d\Omega^*}{2dz}=\zeta^*\) etc., and suppose that elimination then gives
\[
x=A^*+[\alpha\alpha^*]\xi^*+[\alpha\beta^*]\eta^*+[\alpha\gamma^*]\zeta^*\quad\text{etc.}
\]
Finally, let
\[
v^*=fx+gy+hz+\text{etc.}+k
\]
so that, on substituting for \(x,y,z\) etc. their values from (I), we obtain
\[
v^*=F\xi+G\eta+H\zeta+\text{etc.}+K
\]
and let us put
\[
Ff+Gg+Hh+\text{etc.}=\omega
\]
Clearly \(K\) will be the most plausible value of the function \(v^*\) as far as it follows from the original equations, without regard to the value \(0\) supplied by the additional observation, and \(\frac1\omega\) will be the weight of this determination.

We now have
\[
\xi^*=\xi+fv^*,\quad\eta^*=\eta+gv^*,\quad\zeta^*=\zeta+hv^*\quad\text{etc.}
\]
and therefore
\[
\begin{aligned}
&F\xi^*+G\eta^*+H\zeta^*+\text{etc.}+K\\
&\qquad=v^*(1+Ff+Gg+Hh+\text{etc.})
\end{aligned}
\]
or
\[
v^*=\frac{F\xi^*+G\eta^*+H\zeta^*+\text{etc.}+K}{1+\omega}
\]
\SourceLeaf{049}
\noindent Similarly we obtain
\[
\begin{aligned}
x&=A+[\alpha\alpha]\xi^*+[\alpha\beta]\eta^*+[\alpha\gamma]\zeta^*+\text{etc.}\\
&\qquad-v^*(f[\alpha\alpha]+g[\alpha\beta]+h[\alpha\gamma]+\text{etc.})\\
&=A+[\alpha\alpha]\xi^*+[\alpha\beta]\eta^*+[\alpha\gamma]\zeta^*+\text{etc.}-Fv^*\\
&=A+[\alpha\alpha]\xi^*+[\alpha\beta]\eta^*+[\alpha\gamma]\zeta^*+\text{etc.}\\
&\qquad-\frac{F}{1+\omega}(F\xi^*+G\eta^*+H\zeta^*+\text{etc.}+K)
\end{aligned}
\]
From this we therefore conclude that
\[
A^*=A-\frac{FK}{1+\omega}
\]
which will be the most plausible value of \(x\) from \textit{all} the observations;
\[
[\alpha\alpha^*]=[\alpha\alpha]-\frac{FF}{1+\omega}
\]
and the weight of this determination is therefore
\[
=\frac1{[\alpha\alpha]-\dfrac{FF}{1+\omega}}
\]
In exactly the same way we find the most plausible value of \(y\), based on \textit{all} the observations,
\[
B^*=B-\frac{GK}{1+\omega}
\]
and the weight of this determination is
\[
=\frac1{[\beta\beta]-\dfrac{GG}{1+\omega}}
\]
and so on. Q.\ E.\ I.

Let us add a few remarks to this solution.

I. On substituting these new values \(A^*,B^*,C^*\) etc., the function \(v^*\) acquires the most plausible value
\[
K-\frac{K}{1+\omega}(Ff+Gg+Hh+\text{etc.})=\frac{K}{1+\omega}
\]
And since we have indefinitely
\[
v^*=\frac{F}{1+\omega}.\xi^*+\frac{G}{1+\omega}.\eta^*+\frac{H}{1+\omega}.\zeta^*+\text{etc.}+\frac{K}{1+\omega}
\]
\SourceLeaf{050}%
the weight of this determination is found by the principles of art.\ 29 to be
\[
=\frac{1+\omega}{Ff+Gg+Hh+\text{etc.}}=\frac1\omega+1
\]
The same results follow directly by applying the rule given at the end of art.\ 21; namely, the system of original equations had supplied the determination \(v^*=K\) with weight \(=\frac1\omega\), and the new observation then gave another determination, independent of the former, \(v^*=0\), with weight \(=1\); combining them gives the determination \(v^*=\frac{K}{1+\omega}\) with weight \(=\frac1\omega+1\).

II. It further follows that, since for \(x=A^*,\allowbreak y=B^*,\allowbreak z=C^*\) etc. we must have \(\xi^*=0,\allowbreak\eta^*=0,\allowbreak\zeta^*=0\) etc., the same values give
\[
\xi=-\frac{fK}{1+\omega},\quad\eta=-\frac{gK}{1+\omega},\quad\zeta=-\frac{hK}{1+\omega}\quad\text{etc.}
\]
and also, since indefinitely
\(\Omega=\xi(x-A)+\eta(y-B)+\zeta(z-C)+\text{etc.}+M\),
\[
\begin{aligned}
\Omega&=\frac{KK}{(1+\omega)^2}(Ff+Gg+Hh+\text{etc.})+M\\
&=M+\frac{\omega KK}{(1+\omega)^2}
\end{aligned}
\]
and finally, since indefinitely
\(\Omega^*=\Omega+v^*v^*\),
\[
\Omega^*=M+\frac{\omega KK}{(1+\omega)^2}+\frac{KK}{(1+\omega)^2}=M+\frac{KK}{1+\omega}
\]
III. Comparing this with what we taught in art.\ 30, we observe that the function \(\Omega\) here attains the smallest value it can take for the specified value of the function \(v^*=\frac{K}{1+\omega}\).

\Article{36}
For another problem, related to the preceding one, namely

\textit{To investigate the changes in the most plausible values of the unknowns arising from a change in the weight of one of the original observations, and the weights of the new determinations}

\noindent we shall give only the solution here, omitting for brevity the proof, which is easily completed on the model of the preceding article.

Let us suppose that only after completing the calculation we notice that one of the observations has been assigned a weight either too small or too large; e.\ g. that the first observation, which gave \(V=L\), should be assigned, instead of the weight \(p\) used in the calculation, more correctly a weight \(=p^*\). There will then be no need to repeat the entire calculation; instead, the corrections can be computed more conveniently by the following formulas.

\SourceLeaf{051}%
The corrected most plausible values of the unknowns will be these:
\[
\begin{aligned}
x&=A-\frac{(p^*-p)\alpha\lambda}{p+(p^*-p)(a\alpha+b\beta+c\gamma+\text{etc.})}\\[7pt]
y&=B-\frac{(p^*-p)\beta\lambda}{p+(p^*-p)(a\alpha+b\beta+c\gamma+\text{etc.})}\\[7pt]
z&=C-\frac{(p^*-p)\gamma\lambda}{p+(p^*-p)(a\alpha+b\beta+c\gamma+\text{etc.})}
\end{aligned}
\]
etc., and the weights of these determinations will be found by dividing unity respectively by
\[
\begin{aligned}
&[\alpha\alpha]-\frac{(p^*-p)\alpha\alpha}{p+(p^*-p)(a\alpha+b\beta+c\gamma+\text{etc.})}\\[7pt]
&[\beta\beta]-\frac{(p^*-p)\beta\beta}{p+(p^*-p)(a\alpha+b\beta+c\gamma+\text{etc.})}\\[7pt]
&[\gamma\gamma]-\frac{(p^*-p)\gamma\gamma}{p+(p^*-p)(a\alpha+b\beta+c\gamma+\text{etc.})}\quad\text{etc.}
\end{aligned}
\]
This solution also includes the case where, after completing the calculation, we realize that one of the observations should have been rejected altogether, since this is the same as putting \(p^*=0\); and similarly the value \(p^*=\infty\) refers to the case where the equation \(V=L\), which was treated as approximate in the calculation, actually has absolute precision.

Moreover, whenever either \textit{several} new equations are added to those on which the calculation was based, or we realize that \textit{several} of them have been assigned incorrect weights, the calculation of the corrections would become too complicated; in such a case it will therefore be better to redo the calculation from the beginning.

\clearpage

\Article{37}
In arts.\ 15.\ 16 we explained a method for determining the precision of observations approximately\footnote{The investigation of the same subject which we had presented in an earlier paper (\textit{Bestimmung der Genauigkeit der Beobachtungen. Zeitschrift für Astronomie und verwandte Wissenschaften} Vol.\ I, p.\ 185) rested on the same hypothesis concerning the nature of the function expressing the probability of errors on which we had based the method of least squares in Theoria motus corporum coelestium (see art.\ 9, III).}. But this method assumes that a sufficiently large number of the errors that actually occurred are known exactly, a condition which, strictly speaking, will very rarely, not to say never, be met. If, indeed, the quantities whose approximate values have become known through observations depend, according to a known law, on one or more unknown quantities, the most plausible values of these unknowns can be found by the method of least squares. The values of the quantities that were the objects of observation, computed from those values, will then be supposed to differ very little from the
\SourceLeaf{052}%
true values, so that the greater the number of observations, the more justification there will be for taking their differences from the observed values as the true errors of the observations. This practice has been followed by all calculators who have undertaken to estimate the precision of observations a posteriori in particular cases: but it is clearly wrong in theory, and although in many cases it may suffice for practical purposes, in others it can lead to enormous errors. This subject therefore very much deserves a more careful examination.

In this investigation we shall retain the notation used from art.\ 19 onward. The practice we have described regards the quantities \(A,B,C\) etc. as the true values of \(x,y,z\), and consequently \(\lambda,\lambda^{\prime},\lambda^{\prime\prime}\) etc. as the true values of the functions \(v,v^{\prime},v^{\prime\prime}\) etc. If all observations have equal precision and their weight \(p=p^{\prime}=p^{\prime\prime}\) etc. has been taken as unity, the same quantities, with their signs changed, represent the errors of the observations under that assumption; the rules of art.\ 15 then give the mean error of the observations \(m\)
\[
=\BareRoot{\frac{\lambda\lambda+\lambda^{\prime}\lambda^{\prime}+\lambda^{\prime\prime}\lambda^{\prime\prime}+\text{etc.}}{\pi}}=\BareRoot{\frac{M}{\pi}}
\]
If the observations do not have the same precision, the quantities \(-\lambda,-\lambda^{\prime},-\lambda^{\prime\prime}\) etc. represent the errors of the observations multiplied by the square roots of their weights, and the rules of art.\ 16 would lead to the same formula \(\BareRoot{\frac{M}{\pi}}\), now denoting the mean error of observations assigned weight \(=1\). But clearly an exact calculation would require that, instead of the quantities \(\lambda,\lambda^{\prime},\lambda^{\prime\prime}\) etc., the values of the functions \(v,v^{\prime},v^{\prime\prime}\) etc. obtained from the true values of \(x,y,z\) etc. be used; i.\ e. instead of \(M\), the value of the function \(\Omega\) corresponding to the true values of \(x,y,z\) etc. Although this value cannot be specified, we are nevertheless certain that it is greater than \(M\) (which is the smallest possible value), except in the infinitely improbable case where the most plausible values of the unknowns agree exactly with the true values. In general, therefore, we can assert that the usual practice produces a mean error smaller than it should be, or assigns the observations too great a precision. Let us now see what rigorous theory teaches.

\Article{38}
First of all it is necessary to investigate how \(M\) depends on the true errors of the observations. Let us denote these, as in art.\ 28, by \(e,e^{\prime},e^{\prime\prime}\) etc., and for greater simplicity put
\SourceLeaf{053}
\[
\begin{gathered}
e\BareRoot{p}=\varepsilon,\quad e^{\prime}\BareRoot{p^{\prime}}=\varepsilon^{\prime},\quad e^{\prime\prime}\BareRoot{p^{\prime\prime}}=\varepsilon^{\prime\prime}\quad\text{etc., and also}\\
m\BareRoot{p}=m^{\prime}\BareRoot{p^{\prime}}=m^{\prime\prime}\BareRoot{p^{\prime\prime}}\quad\text{etc.}=\mu
\end{gathered}
\]
Further, let the true values of \(x,y,z\) etc. be, respectively, \(A-x^{0},\allowbreak B-y^{0},\allowbreak C-z^{0}\) etc., and let the corresponding values of \(\xi,\eta,\zeta\) etc. be \(-\xi^{0},-\eta^{0},-\zeta^{0}\) etc. Clearly the same values will give for \(v,v^{\prime},v^{\prime\prime}\) etc. the values \(-\varepsilon,-\varepsilon^{\prime},-\varepsilon^{\prime\prime}\) etc., so that the following holds
\[
\begin{aligned}
\xi^{0}&=a\varepsilon+a^{\prime}\varepsilon^{\prime}+a^{\prime\prime}\varepsilon^{\prime\prime}+\text{etc.}\\
\eta^{0}&=b\varepsilon+b^{\prime}\varepsilon^{\prime}+b^{\prime\prime}\varepsilon^{\prime\prime}+\text{etc.}\\
\zeta^{0}&=c\varepsilon+c^{\prime}\varepsilon^{\prime}+c^{\prime\prime}\varepsilon^{\prime\prime}+\text{etc.}
\end{aligned}
\]
etc., and also
\[
\begin{aligned}
x^{0}&=\alpha\varepsilon+\alpha^{\prime}\varepsilon^{\prime}+\alpha^{\prime\prime}\varepsilon^{\prime\prime}+\text{etc.}\\
y^{0}&=\varbeta\varepsilon+\varbeta^{\prime}\varepsilon^{\prime}+\varbeta^{\prime\prime}\varepsilon^{\prime\prime}+\text{etc.}\\
z^{0}&=\gamma\varepsilon+\gamma^{\prime}\varepsilon^{\prime}+\gamma^{\prime\prime}\varepsilon^{\prime\prime}+\text{etc.}
\end{aligned}
\]
Finally, let us put
\[
\Omega^{0}=\varepsilon\varepsilon+\varepsilon^{\prime}\varepsilon^{\prime}+\varepsilon^{\prime\prime}\varepsilon^{\prime\prime}+\text{etc.}
\]
so that \(\Omega^{0}\) is equal to the value of the function \(\Omega\) corresponding to the true values of \(x,y,z\) etc. Since the following holds indefinitely
\[
\Omega=M+(x-A)\xi+(y-B)\eta+(z-C)\zeta+\text{etc.}
\]
it also follows that
\[
M=\Omega^{0}-x^{0}\xi^{0}-y^{0}\eta^{0}-z^{0}\zeta^{0}-\text{etc.}
\]
It is therefore clear that \(M\), when expanded, is a homogeneous function of the second order of the errors \(e,e^{\prime},e^{\prime\prime}\) etc., which may become larger or smaller according to the different values of the errors. But insofar as the sizes of the errors remain unknown to us, it will be appropriate to consider this function indefinitely and, above all, to assign its mean value according to the principles of the calculus of probability. We shall find this by writing, in place of the squares \(ee,e^{\prime}e^{\prime},e^{\prime\prime}e^{\prime\prime}\) etc., respectively, \(mm,m^{\prime}m^{\prime},m^{\prime\prime}m^{\prime\prime}\) etc., while omitting the products \(ee^{\prime},ee^{\prime\prime},e^{\prime}e^{\prime\prime}\) etc. altogether; or, what is the same, by writing in place of each square \(\varepsilon\varepsilon,\varepsilon^{\prime}\varepsilon^{\prime},\varepsilon^{\prime\prime}\varepsilon^{\prime\prime}\) etc. the value \(\mu\mu\), and disregarding the products \(\varepsilon\varepsilon^{\prime},\varepsilon\varepsilon^{\prime\prime},\varepsilon^{\prime}\varepsilon^{\prime\prime}\) etc. entirely. In this way the term \(\Omega^{0}\) clearly gives \(\pi\mu\mu\); the term \(-x^{0}\xi^{0}\) will give
\[
-(a\alpha+a^{\prime}\alpha^{\prime}+a^{\prime\prime}\alpha^{\prime\prime}+\text{etc.})\mu\mu=-\mu\mu
\]
\SourceLeaf{054}%
and similarly each of the remaining parts will give \(-\mu\mu\), so that the total mean value becomes \(=(\pi-\rho)\mu\mu\), where \(\pi\) denotes the number of observations and \(\rho\) the number of unknowns. The true value of \(M\) may indeed be greater or smaller than the mean, according to the errors chance has produced; but the greater the number of observations, the less significant the discrepancy will be, so that the following can be taken as an approximate value of \(\mu\):
\[
\BareRoot{\frac{M}{\pi-\rho}}
\]
Thus the value of \(\mu\) resulting from the erroneous practice discussed in the preceding article must be increased in the ratio of the quantity \(\BareRoot{(\pi-\rho)}\) to \(\BareRoot{\pi}\).

\clearpage

\Article{39}
To make clearer how far it is legitimate to equate the value of \(M\) arising by chance with its mean, it is still necessary to investigate the mean error to be feared when we put \(\frac{M}{\pi-\rho}=\mu\mu\). This mean error is equal to the square root of the mean value of the quantity
\[
\left(\frac{\Omega^{0}-x^{0}\xi^{0}-y^{0}\eta^{0}-z^{0}\zeta^{0}-\text{etc.}-(\pi-\rho)\mu\mu}{\pi-\rho}\right)^2
\]
which we shall express as follows:
\[
\begin{aligned}
&\left(\frac{\Omega^{0}-x^{0}\xi^{0}-y^{0}\eta^{0}-z^{0}\zeta^{0}-\text{etc.}}{\pi-\rho}\right)^2\\[4pt]
&\quad-\frac{2\mu\mu}{\pi-\rho}(\Omega^{0}-x^{0}\xi^{0}-y^{0}\eta^{0}-z^{0}\zeta^{0}-\text{etc.}-(\pi-\rho)\mu\mu)-\mu^4
\end{aligned}
\]
and since the mean value of the second term is clearly \(=0\), what we have to investigate is the mean value of the function
\[
\Psi=(\Omega^{0}-x^{0}\xi^{0}-y^{0}\eta^{0}-z^{0}\zeta^{0}-\text{etc.})^2
\]
Once this has been found and denoted by \(N\), the required mean error will be
\[
=\BareRoot{\left(\frac{N}{(\pi-\rho)^2}-\mu^4\right)}
\]
The expanded expression \(\Psi\) is clearly a homogeneous function either of the errors \(e,e^{\prime},e^{\prime\prime}\) etc. or of the quantities \(\varepsilon,\varepsilon^{\prime},\varepsilon^{\prime\prime}\) etc., and its mean value will be found if

\(1^\mathrm{o}\) the fourth powers \(e^4,e^{\prime4},e^{\prime\prime4}\) etc. are replaced by their mean values

\(2^\mathrm{o}\) each product of two squares, such as \(eee^{\prime}e^{\prime},\allowbreak eee^{\prime\prime}e^{\prime\prime},\allowbreak e^{\prime}e^{\prime}e^{\prime\prime}e^{\prime\prime}\) etc., is replaced by the product of their mean values, namely \(mmm^{\prime}m^{\prime},\allowbreak mmm^{\prime\prime}m^{\prime\prime},\allowbreak m^{\prime}m^{\prime}m^{\prime\prime}m^{\prime\prime}\) etc.
\par\SourceLeaf{055}%
\(3^\mathrm{o}\) all the remaining parts, which will involve either a factor such as \(e^3e^{\prime}\) or one such as \(eee^{\prime}e^{\prime\prime}\), are omitted altogether.

We shall assume the mean values of the fourth powers \(e^4,\allowbreak e^{\prime4},\allowbreak e^{\prime\prime4}\) etc. to be proportional to the fourth powers \(m^4,\allowbreak m^{\prime4},\allowbreak m^{\prime\prime4}\) etc. themselves (see art.\ 16), so that the former are to the latter as \(\nu^4\) to \(\mu^4\); thus \(\nu^4\) denotes the mean value of the fourth powers of observations whose weight is \(=1\). The preceding rules can therefore also be expressed as follows: in place of each fourth power \(\varepsilon^4,\varepsilon^{\prime4},\varepsilon^{\prime\prime4}\) etc. we must write \(\nu^4\), in place of each product of two squares, such as \(\varepsilon\varepsilon\varepsilon^{\prime}\varepsilon^{\prime},\allowbreak\varepsilon\varepsilon\varepsilon^{\prime\prime}\varepsilon^{\prime\prime},\allowbreak\varepsilon^{\prime}\varepsilon^{\prime}\varepsilon^{\prime\prime}\varepsilon^{\prime\prime}\) etc., we must write \(\mu^4\), and all remaining terms that will involve factors such as \(\varepsilon^3\varepsilon^{\prime}\) or \(\varepsilon\varepsilon\varepsilon^{\prime}\varepsilon^{\prime\prime}\) or \(\varepsilon\varepsilon^{\prime}\varepsilon^{\prime\prime}\varepsilon^{\prime\prime\prime}\) must be suppressed.

With this properly understood, it will readily be seen that

I. The mean value of the square \(\Omega^{0}\Omega^{0}\) is \(\pi\nu^4+(\pi\pi-\pi)\mu^4\)

II. The mean value of the product \(\varepsilon\varepsilon x^{0}\xi^{0}\) is \(=a\alpha\nu^4+(a^{\prime}\alpha^{\prime}+a^{\prime\prime}\alpha^{\prime\prime}+\text{etc.})\mu^4\), or, since \(a\alpha+a^{\prime}\alpha^{\prime}+a^{\prime\prime}\alpha^{\prime\prime}+\text{etc.}=1\),
\[
=a\alpha(\nu^4-\mu^4)+\mu^4
\]
And since, similarly, the mean value of the product \(\varepsilon^{\prime}\varepsilon^{\prime}x^{0}\xi^{0}\) is \(=a^{\prime}\alpha^{\prime}(\nu^4-\mu^4)+\mu^4\), while the mean value of the product \(\varepsilon^{\prime\prime}\varepsilon^{\prime\prime}x^{0}\xi^{0}\) is \(=a^{\prime\prime}\alpha^{\prime\prime}(\nu^4-\mu^4)+\mu^4\) and so on, it is clear that the mean value of the product \((\varepsilon\varepsilon+\varepsilon^{\prime}\varepsilon^{\prime}+\varepsilon^{\prime\prime}\varepsilon^{\prime\prime}+\text{etc.})x^{0}\xi^{0}\) or \(\Omega^{0}x^{0}\xi^{0}\) is
\[
=\nu^4-\mu^4+\pi\mu^4
\]
\begingroup\setlength{\rightskip}{0pt plus 2em}\noindent The products \(\Omega^{0}y^{0}\eta^{0},\allowbreak\Omega^{0}z^{0}\zeta^{0}\) etc. will have the same mean value. Therefore the mean value of the product \(\Omega^{0}(x^{0}\xi^{0}+y^{0}\eta^{0}+z^{0}\zeta^{0}+\text{etc.})\) is\par\endgroup
\[
=\rho\nu^4+\rho(\pi-1)\mu^4
\]

III. To keep the remaining expansions from becoming too lengthy, a suitable notation must be introduced. We shall therefore use the symbol \(\Sigma\) in a somewhat wider sense than has been done at various places above: it will denote the sum of the term to which it is prefixed and all similar but nonidentical terms arising from it by all permutations of the observations. In this way, e.\ g., we have \(x^{0}=\Sigma\alpha\varepsilon\), \(x^{0}x^{0}=\Sigma\alpha\alpha\varepsilon\varepsilon+2\Sigma\alpha\alpha^{\prime}\varepsilon\varepsilon^{\prime}\). Collecting the mean value of the product \(x^{0}x^{0}\xi^{0}\xi^{0}\) by parts, we therefore first have the mean value of the product \(\alpha\alpha\varepsilon\varepsilon\xi^{0}\xi^{0}\)
\[
\begin{aligned}
&=aa\alpha\alpha\nu^4+\alpha\alpha(a^{\prime}a^{\prime}+a^{\prime\prime}a^{\prime\prime}+\text{etc.})\mu^4\\
&=aa\alpha\alpha(\nu^4-\mu^4)+\alpha\alpha\mu^4\Sigma aa
\end{aligned}
\]
\SourceLeaf{056}
Similarly the mean value of the product \(\alpha^{\prime}\alpha^{\prime}\varepsilon^{\prime}\varepsilon^{\prime}\xi^{0}\xi^{0}\) is \(=a^{\prime}a^{\prime}\alpha^{\prime}\alpha^{\prime}(\nu^4-\mu^4)+\alpha^{\prime}\alpha^{\prime}\mu^4\Sigma aa\) and so on, and therefore the mean value of the product \(\xi^{0}\xi^{0}\Sigma\alpha\alpha\varepsilon\varepsilon\) is
\[
=(\nu^4-\mu^4)\Sigma aa\alpha\alpha+\mu^4\Sigma aa.\Sigma\alpha\alpha
\]
Further, the mean value of the product \(\alpha\alpha^{\prime}\varepsilon\varepsilon^{\prime}\xi^{0}\xi^{0}\) is \(=2aa^{\prime}\alpha\alpha^{\prime}\mu^4\), and similarly the mean value of the product \(\alpha\alpha^{\prime\prime}\varepsilon\varepsilon^{\prime\prime}\xi^{0}\xi^{0}\) is \(=2aa^{\prime\prime}\alpha\alpha^{\prime\prime}\mu^4\) etc.; from this it is readily concluded that the mean value of the product \(\xi^{0}\xi^{0}\Sigma\alpha\alpha^{\prime}\varepsilon\varepsilon^{\prime}\) is
\[
\begin{aligned}
&=2\mu^4\Sigma a\alpha a^{\prime}\alpha^{\prime}=\mu^4((\Sigma a\alpha)^2-\Sigma aa\alpha\alpha)\\
&=\mu^4(1-\Sigma aa\alpha\alpha)
\end{aligned}
\]
Collecting these, we have the mean value of the product \(x^{0}x^{0}\xi^{0}\xi^{0}\)
\[
=(\nu^4-3\mu^4)\Sigma aa\alpha\alpha+2\mu^4+\mu^4\Sigma aa.\Sigma\alpha\alpha
\]

IV. In a very similar way the mean value of the product \(x^{0}y^{0}\xi^{0}\eta^{0}\) is found to be
\[
\begin{aligned}
&=\nu^4\Sigma ab\alpha\varbeta+\mu^4\Sigma a\alpha b^{\prime}\varbeta^{\prime}\\
&\quad+\mu^4\Sigma ab\alpha^{\prime}\varbeta^{\prime}+\mu^4\Sigma a\varbeta b^{\prime}\alpha^{\prime}
\end{aligned}
\]
But the following holds
\[
\begin{aligned}
\Sigma a\alpha b^{\prime}\varbeta^{\prime}&=\Sigma a\alpha.\Sigma b\varbeta-\Sigma a\alpha b\varbeta\\
\Sigma ab\alpha^{\prime}\varbeta^{\prime}&=\Sigma ab.\Sigma\alpha\varbeta-\Sigma ab\alpha\varbeta\\
\Sigma a\varbeta b^{\prime}\alpha^{\prime}&=\Sigma a\varbeta.\Sigma b\alpha-\Sigma a\varbeta b\alpha
\end{aligned}
\]
therefore, because \(\Sigma a\alpha=1,\allowbreak\Sigma b\varbeta=1,\allowbreak\Sigma a\varbeta=0,\allowbreak\Sigma b\alpha=0\), that mean value becomes
\[
=(\nu^4-3\mu^4)\Sigma ab\alpha\varbeta+\mu^4(1+\Sigma ab.\Sigma\alpha\varbeta)
\]

V. Since, in exactly the same way, the mean value of the product \(x^{0}z^{0}\xi^{0}\zeta^{0}\) is
\[
=(\nu^4-3\mu^4)\Sigma ac\alpha\gamma+\mu^4(1+\Sigma ac.\Sigma\alpha\gamma)
\]
and so on, addition gives the mean value of the product \(x^{0}\xi^{0}(x^{0}\xi^{0}+y^{0}\eta^{0}+z^{0}\zeta^{0}+\text{etc.})\) as
\[
\begin{aligned}
&=(\nu^4-3\mu^4)\Sigma(a\alpha(a\alpha+b\varbeta+c\gamma+\text{etc.}))+(\rho+1)\mu^4\\
&\quad+\mu^4(\Sigma aa.\Sigma\alpha\alpha+\Sigma ab.\Sigma\alpha\varbeta+\Sigma ac.\Sigma\alpha\gamma+\text{etc.})\\
&=(\nu^4-3\mu^4)\Sigma(a\alpha(a\alpha+b\varbeta+c\gamma+\text{etc.}))+(\rho+2)\mu^4
\end{aligned}
\]

VI. In exactly the same way the mean value of the product \(y^{0}\eta^{0}(x^{0}\xi^{0}+y^{0}\eta^{0}+z^{0}\zeta^{0}+\text{etc.})\) is found to be
\SourceLeaf{057}
\[
=(\nu^4-3\mu^4)\Sigma(b\varbeta(a\alpha+b\varbeta+c\gamma+\text{etc.}))+(\rho+2)\mu^4
\]
then the mean value of the product \(z^{0}\zeta^{0}(x^{0}\xi^{0}+y^{0}\eta^{0}+z^{0}\zeta^{0}+\text{etc.})\) is
\[
=(\nu^4-3\mu^4)\Sigma(c\gamma(a\alpha+b\varbeta+c\gamma+\text{etc.}))+(\rho+2)\mu^4
\]
and so on. Addition therefore gives the mean value of the square \((x^{0}\xi^{0}+y^{0}\eta^{0}+z^{0}\zeta^{0}+\text{etc.})^2\)
\[
=(\nu^4-3\mu^4)\Sigma((a\alpha+b\varbeta+c\gamma+\text{etc.})^2)+(\rho\rho+2\rho)\mu^4
\]

VII. Finally, collecting everything properly gives
\[
\begin{aligned}
N&=(\pi-2\rho)\nu^4+(\pi\pi-\pi-2\pi\rho+4\rho+\rho\rho)\mu^4\\
&\quad+(\nu^4-3\mu^4)\Sigma((a\alpha+b\varbeta+c\gamma+\text{etc.})^2)\\
&=(\pi-\rho)(\nu^4-\mu^4)+(\pi-\rho)^2\mu^4\\
&\quad-(\nu^4-3\mu^4)[\rho-\Sigma((a\alpha+b\varbeta+c\gamma+\text{etc.})^2)]
\end{aligned}
\]
Thus the mean error to be feared in determining \(\mu\mu\) by the formula
\[
\mu\mu=\frac{M}{\pi-\rho}
\]
will be
\[
=\BareRoot{\left\{\frac{\nu^4-\mu^4}{\pi-\rho}-\frac{\nu^4-3\mu^4}{(\pi-\rho)^2}.[\rho-\Sigma((a\alpha+b\varbeta+c\gamma+\text{etc.})^2)]\right\}}
\]

\Article{40}
The quantity \(\Sigma((a\alpha+b\varbeta+c\gamma+\text{etc.})^2)\), which enters the expression just found, cannot in general be reduced to a simpler form. Nevertheless two bounds can be assigned between which its value must necessarily lie. \textit{First}, from the relations developed above it is readily proved that
\[
\begin{aligned}
&(a\alpha+b\beta+c\gamma+\text{etc.})^2+(a\alpha^{\prime}+b\beta^{\prime}+c\gamma^{\prime}+\text{etc.})^2\\
&\quad+(a\alpha^{\prime\prime}+b\beta^{\prime\prime}+c\gamma^{\prime\prime}+\text{etc.})^2+\text{etc.}\\
&=a\alpha+b\beta+c\gamma+\text{etc.}
\end{aligned}
\]
from which we conclude that \(a\alpha+b\beta+c\gamma+\text{etc.}\) is a positive quantity smaller than unity (at least not greater). The same holds for the quantity \(a^{\prime}\alpha^{\prime}+b^{\prime}\beta^{\prime}+c^{\prime}\gamma^{\prime}+\text{etc.}\), which is found to be equal to the sum
\[
\begin{aligned}
&(a^{\prime}\alpha+b^{\prime}\beta+c^{\prime}\gamma+\text{etc.})^2+(a^{\prime}\alpha^{\prime}+b^{\prime}\beta^{\prime}+c^{\prime}\gamma^{\prime}+\text{etc.})^2\\
&\quad+(a^{\prime}\alpha^{\prime\prime}+b^{\prime}\beta^{\prime\prime}+c^{\prime}\gamma^{\prime\prime}\text{ etc.})^2+\text{etc.}
\end{aligned}
\]
and similarly \(a^{\prime\prime}\alpha^{\prime\prime}+b^{\prime\prime}\beta^{\prime\prime}+c^{\prime\prime}\gamma^{\prime\prime}+\text{etc.}\) will be smaller than unity, and so
\SourceLeaf{058}%
on. Hence \(\Sigma((a\alpha+b\beta+c\gamma+\text{etc.})^2)\) is necessarily smaller than \(\pi\). \textit{Second}, we have \(\Sigma(a\alpha+b\beta+c\gamma+\text{etc.})=\rho\), since \(\Sigma a\alpha=1,\allowbreak\Sigma b\beta=1,\allowbreak\Sigma c\gamma=1\) etc.; from this it is readily deduced that the sum of squares \(\Sigma((a\alpha+b\beta+c\gamma+\text{etc.})^2)\) is greater than \(\frac{\rho\rho}{\pi}\), or at least not smaller. Thus the term
\[
\frac{\nu^4-3\mu^4}{(\pi-\rho)^2}.[\rho-\Sigma((a\alpha+b\beta+c\gamma+\text{etc.})^2)]
\]
necessarily lies between the bounds \(-\frac{\nu^4-3\mu^4}{\pi-\rho}\) and \(\frac{\nu^4-3\mu^4}{\pi-\rho}.\frac{\rho}{\pi}\) or, if we prefer wider ones, between \(-\frac{\nu^4-3\mu^4}{\pi-\rho}\) and \(+\frac{\nu^4-3\mu^4}{\pi-\rho}\), and therefore the square of the mean error to be feared in the value of \(\mu\mu=\frac{M}{\pi-\rho}\) lies between the bounds \(\frac{2\nu^4-4\mu^4}{\pi-\rho}\) and \(\frac{2\mu^4}{\pi-\rho}\), so that any degree of precision can be attained, provided only that the number of observations is sufficiently large.

It is very remarkable that under the hypothesis (art.\ 9, III) on which the theory of least squares was formerly based, that term disappears altogether; and just as, to obtain an approximate value of the mean error of the observations \(\mu\), in all cases the sum \(\lambda\lambda+\lambda^{\prime}\lambda^{\prime}+\lambda^{\prime\prime}\lambda^{\prime\prime}+\text{etc.}=M\) must be treated as if it were a sum of \(\pi-\rho\) errors arising by chance, so under that hypothesis the precision of this determination itself also becomes equal to that which we found should be assigned to a determination from \(\pi-\rho\) true errors in art.\ 15.
\par\nobreak\medskip\centerline{\rule{.25\linewidth}{.3pt}}
\clearpage

\clearpage
\pdfbookmark[0]{Supplement to the Theory of the Combination of Observations}{en-supplementum}\hypertarget{en-supplementum}{}\zlabel{en-supplementum}
\thispagestyle{empty}
\SourceLeaf{060}
\begin{center}
\vspace*{2em}
{\Large SUPPLEMENT\par}
\bigskip
{\Large TO THE THEORY\par}
\bigskip
{\Large\bfseries OF THE COMBINATION OF OBSERVATIONS\par}
\bigskip
{\large SUBJECT TO THE SMALLEST ERRORS\par}
\bigskip
BY\par
\bigskip
{\large CARL FRIEDRICH GAUSS\par}
\bigskip
{\small PRESENTED TO THE ROYAL SOCIETY OF SCIENCES IN 1826, ON SEPTEMBER 16.\par}
\bigskip
\rule{.7\linewidth}{.3pt}\par
\bigskip
Commentationes societatis regiae scientiarum Gottingensis recentiores.
\mbox{Vol.~\textsc{vi}.}
\par\medskip
Göttingen MDCCCXXVIII.
\par\bigskip
\rule{.7\linewidth}{.3pt}
\end{center}
\clearpage
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{en-supplementum-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\SourceLeaf{062}
\begin{center}
{\large SUPPLEMENT\par}
\medskip TO THE THEORY\par
\medskip {\large OF THE COMBINATION OF OBSERVATIONS\par}
\medskip SUBJECT TO THE SMALLEST ERRORS.\par
\medskip\rule{.25\linewidth}{.3pt}
\end{center}
\Article{1}
In the treatment of the theory of the combination of observations included in Volume V of the Commentationes Recentiores, we assumed that the quantities whose values are given by observations lacking absolute precision depend on certain unknown elements in such a way that they are represented as given functions of these elements, and that the main task is to derive these elements from the observations as accurately as possible.

In most cases, indeed, this assumption applies immediately. In other cases, however, the problem presents itself in a slightly different form, so that at first sight it seems doubtful how it can be reduced to the required form. It often happens, namely, that the quantities to which the observations refer have not yet been represented as functions of certain elements, and do not even seem reducible to such a form, at least not conveniently or without circuitous procedures; while, on the other hand, the nature of the matter supplies certain conditions which the true values of the observed quantities must satisfy exactly and necessarily.

Nevertheless, on closer consideration, it is easily seen that this case does not in fact differ essentially from the other, but can be reduced to it. For if the number of observed quantities is denoted by \(\pi\) and the number of conditional equations by \(\sigma\), and \(\pi-\sigma\) of the former are chosen arbitrarily, nothing prevents us from taking these themselves as the elements and considering the others, whose num\SourceLeaf{063}%
ber will be \(\sigma\), as functions of them by means of the conditional equations; in this way the matter will have been reduced to our assumption.

Yet even if this route leads quite conveniently to the intended goal in very many cases, it cannot be denied that it is less natural, and that it is therefore worthwhile to treat the problem separately in this other form, all the more so because it admits a very elegant solution. Indeed, since this new solution leads to quicker calculations than the solution of the problem in its earlier form whenever \(\sigma\) is smaller than \(\frac12\pi\), or, what is the same, whenever the number of elements, denoted in the preceding paper by \(\rho\), is greater than \(\frac12\pi\), it will be appropriate in such a case to prefer the new solution, which we shall explain in the present paper, to the earlier one, provided that the conditional equations can be drawn from the nature of the problem without circuitous procedures.

\Article{2}
Let us denote by \(v,v^{\prime},v^{\prime\prime}\) etc. the quantities, \(\pi\) in number, whose values become known through observation, and let an unknown quantity depend on them in such a way that it is represented by a given function of them, say \(u\); further, let \(l,l^{\prime},l^{\prime\prime}\) etc. be the values of the derivatives
\[
\frac{\mathrm du}{\mathrm dv},\quad \frac{\mathrm du}{\mathrm dv^{\prime}},\quad \frac{\mathrm du}{\mathrm dv^{\prime\prime}}\ \text{etc.}
\]
corresponding to the true values of the quantities \(v,v^{\prime},v^{\prime\prime}\) etc. Just as substituting these true values in the function \(u\) gives its true value, so, if for \(v.\ v^{\prime},v^{\prime\prime}\) etc. values differing from the true ones by the errors \(e,e^{\prime},e^{\prime\prime}\) etc. respectively are substituted, an erroneous value of the unknown quantity will be obtained, whose error can be written
\[
=le+l^{\prime}e^{\prime}+l^{\prime\prime}e^{\prime\prime}+\text{etc.}
\]
provided, as we shall always assume, that the errors \(e,e^{\prime},e^{\prime\prime}\) etc. are so small that (when the function \(u\) is not linear) their squares and products may be neglected. And although the sizes of the errors \(e,e^{\prime},e^{\prime\prime}\) etc. remain uncertain, the uncertainty inherent in such a determination of the unknown quantity can nevertheless be estimated in general, namely by the mean error to be feared in such a determination, which by the principles of the preceding paper becomes
\[
=\BareRoot{(llmm+l^{\prime}l^{\prime}m^{\prime}m^{\prime}+l^{\prime\prime}l^{\prime\prime}m^{\prime\prime}m^{\prime\prime}+\text{etc.})}
\]
\SourceLeaf{064}%
where \(m,m^{\prime},m^{\prime\prime}\) etc. denote the mean errors of the observations, or, if each observation is subject to equal uncertainty,
\[
=m\BareRoot{(ll+l^{\prime}l^{\prime}+l^{\prime\prime}l^{\prime\prime}+\text{etc.})}
\]
It is clear that in this calculation it is equally legitimate to take for \(l,l^{\prime},l^{\prime\prime}\) etc. the values of the derivatives corresponding to the observed values of the quantities \(v,v^{\prime},v^{\prime\prime}\) etc.

\clearpage

\Article{3}
Whenever the quantities \(v,v^{\prime},v^{\prime\prime}\) etc. are completely independent of one another, the unknown quantity can be determined from them in only one way; consequently, in that case the uncertainty can neither be avoided nor diminished in any way, and nothing is left to arbitrary choice concerning the value of the unknown quantity to be deduced from the observations.

But the situation is very different whenever there is a mutual dependence among the quantities \(v,v^{\prime},v^{\prime\prime}\) etc., which we shall assume to be expressed by \(\sigma\) conditional equations
\[
X=0,\quad Y=0,\quad Z=0\ \text{etc.}
\]
where \(X,Y,Z\) etc. denote given functions of the indeterminates \(v,v^{\prime},v^{\prime\prime}\) etc. In this case our unknown quantity can be determined in infinitely many different ways by combinations of the quantities \(v,v^{\prime},v^{\prime\prime}\) etc., since clearly, in place of the function \(u\), any other function \(U\) may be taken such that \(U-u\) vanishes identically when \(X=0,\ Y=0,\ Z=0\) etc. are set.

In applying this to a particular case, no difference in the value of the unknown quantity would result if the observations had absolute precision; but insofar as they remain subject to errors, a different combination will clearly in general give a different value of the unknown quantity. For example, in place of the error
\[
le+l^{\prime}e^{\prime}+l^{\prime\prime}e^{\prime\prime}+\text{etc.}
\]
which the function \(u\) had produced, we shall now have
\[
Le+L^{\prime}e^{\prime}+L^{\prime\prime}e^{\prime\prime}+\text{etc.}
\]
if we take the function \(U\) and denote the values of the derivatives \(\frac{\mathrm dU}{\mathrm dv},\frac{\mathrm dU}{\mathrm dv^{\prime}},\frac{\mathrm dU}{\mathrm dv^{\prime\prime}}\) etc. respectively by \(L,L^{\prime},L^{\prime\prime}\) etc. And although we cannot specify the errors themselves, it will nevertheless be possible to compare the mean errors to be fea%
\SourceLeaf{065}%
red in the different combinations of observations; the best combination will be that in which this mean error becomes as small as possible. Since it becomes
\[
=\BareRoot{(LLmm+L^{\prime}L^{\prime}m^{\prime}m^{\prime}+L^{\prime\prime}L^{\prime\prime}m^{\prime\prime}m^{\prime\prime}+\text{etc.})}
\]
the aim will be to make the sum \(LLmm+L^{\prime}L^{\prime}m^{\prime}m^{\prime}+L^{\prime\prime}L^{\prime\prime}m^{\prime\prime}m^{\prime\prime}+\text{etc.}\) attain its smallest value.

\Article{4}
Since the infinite variety of functions \(U\) which, under the condition stated in the preceding article, can take the place of \(u\) need be considered here only insofar as they give rise to different systems of values of the coefficients \(L,L^{\prime},L^{\prime\prime}\) etc., it will first of all be necessary to investigate the relation that must hold among all admissible systems. Let us denote the fixed values of the partial derivatives
\begingroup\GaussNewcommand{\arraystretch}{2}
\[
\begin{array}{ccc l}
\dfrac{\mathrm dX}{\mathrm dv},&\dfrac{\mathrm dX}{\mathrm dv^{\prime}},&\dfrac{\mathrm dX}{\mathrm dv^{\prime\prime}}&\text{etc.}\\[5pt]
\dfrac{\mathrm dY}{\mathrm dv},&\dfrac{\mathrm dY}{\mathrm dv^{\prime}},&\dfrac{\mathrm dY}{\mathrm dv^{\prime\prime}}&\text{etc.}\\[5pt]
\dfrac{\mathrm dZ}{\mathrm dv},&\dfrac{\mathrm dZ}{\mathrm dv^{\prime}},&\dfrac{\mathrm dZ}{\mathrm dv^{\prime\prime}}&\text{etc. etc.}
\end{array}
\]
\endgroup
which they take when the true values are assigned to \(v,v^{\prime},v^{\prime\prime}\) etc., respectively by
\[
\begin{array}{ccc l}
a,&a^{\prime},&a^{\prime\prime}&\text{etc.}\\
b,&b^{\prime},&b^{\prime\prime}&\text{etc.}\\
c,&c^{\prime},&c^{\prime\prime}&\text{etc. etc.}
\end{array}
\]
It is clear that if the quantities \(v,v^{\prime},v^{\prime\prime}\) etc. are conceived to receive increments \(\mathrm dv,\mathrm dv^{\prime},\mathrm dv^{\prime\prime}\) etc. which leave \(X,Y,Z\) etc. unchanged, so that each remains \(=0\), i.e. increments satisfying the equations
\[
\begin{aligned}
0&=a\mathrm dv+a^{\prime}\mathrm dv^{\prime}+a^{\prime\prime}\mathrm dv^{\prime\prime}+\text{etc.}\\
0&=b\mathrm dv+b^{\prime}\mathrm dv^{\prime}+b^{\prime\prime}\mathrm dv^{\prime\prime}+\text{etc.}\\
0&=c\mathrm dv+c^{\prime}\mathrm dv^{\prime}+c^{\prime\prime}\mathrm dv^{\prime\prime}+\text{etc. etc.}
\end{aligned}
\]
then \(u-U\) must also remain unchanged, and therefore
\[
0=(l-L)\mathrm dv+(l^{\prime}-L^{\prime})\mathrm dv^{\prime}+(l^{\prime\prime}-L^{\prime\prime})\mathrm dv^{\prime\prime}+\text{etc.}
\]
\SourceLeaf{066}%
From this it is easily concluded that the coefficients \(L,L^{\prime},L^{\prime\prime}\) etc. must be represented by formulas such as
\[
\begin{aligned}
L&=l+ax+by+cz+\text{etc.}\\
L^{\prime}&=l^{\prime}+a^{\prime}x+b^{\prime}y+c^{\prime}z+\text{etc.}\\
L^{\prime\prime}&=l^{\prime\prime}+a^{\prime\prime}x+b^{\prime\prime}y+c^{\prime\prime}z+\text{etc.}
\end{aligned}
\]
etc., where \(x,y,z\) etc. denote fixed multipliers. Conversely, it is clear that if a system of fixed multipliers \(x,y,z\) etc. is taken arbitrarily, a function \(U\) can always be specified whose corresponding values of \(L,L^{\prime},L^{\prime\prime}\) etc. conform to these equations, and which can take the place of \(u\) under the condition stated in the preceding article; indeed, this can be done in infinitely many different ways. The simplest way will be to set \(U=u+xX+yY+zZ+\text{etc.}\); more generally, one may set \(U=u+xX+yY+zZ+\text{etc.}+u^{\prime}\), where \(u^{\prime}\) denotes a function of the indeterminates \(v,v^{\prime},v^{\prime\prime}\) etc. which always vanishes for \(X=0,\ Y=0,\ Z=0\) etc., and whose value in the particular case under consideration becomes a maximum or minimum. But for our purpose this makes no difference.

\clearpage

\Article{5}
It will now be easy to assign to the multipliers \(x,y,z\) etc. such values that the sum
\[
LLmm+L^{\prime}L^{\prime}m^{\prime}m^{\prime}+L^{\prime\prime}L^{\prime\prime}m^{\prime\prime}m^{\prime\prime}+\text{etc.}
\]
attains its smallest value. Clearly, for this purpose it is not necessary to know the absolute magnitudes of the mean errors \(m,m^{\prime},m^{\prime\prime}\) etc.; their relative proportions suffice. We shall therefore introduce in their place the weights of the observations \(p,p^{\prime},p^{\prime\prime}\) etc., that is, numbers inversely proportional to the squares \(mm,m^{\prime}m^{\prime},m^{\prime\prime}m^{\prime\prime}\) etc., taking the weight of an arbitrarily chosen observation as unity. The quantities \(x,y,z\) etc. must therefore be determined so that the polynomial in the indeterminates
\[
\begin{gathered}
\frac{(ax+by+cz+\text{etc.}+l)^2}{p}+\frac{(a^{\prime}x+b^{\prime}y+c^{\prime}z+\text{etc.}+l^{\prime})^2}{p^{\prime}}\\[4pt]
{}+\frac{(a^{\prime\prime}x+b^{\prime\prime}y+c^{\prime\prime}z+\text{etc.}+l^{\prime\prime})^2}{p^{\prime\prime}}+\text{etc.}
\end{gathered}
\]
attains its smallest value, which we shall suppose to occur for \textit{determinate} values \(x^{0},y^{0},z^{0}\) etc.

Introducing the following notation
\SourceLeaf{067}
\[
\begin{aligned}
\frac{aa}{p}+\frac{a^{\prime}a^{\prime}}{p^{\prime}}+\frac{a^{\prime\prime}a^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}&=[aa]\\[4pt]
\frac{ab}{p}+\frac{a^{\prime}b^{\prime}}{p^{\prime}}+\frac{a^{\prime\prime}b^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}&=[ab]\\[4pt]
\frac{ac}{p}+\frac{a^{\prime}c^{\prime}}{p^{\prime}}+\frac{a^{\prime\prime}c^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}&=[ac]\\[4pt]
\frac{bb}{p}+\frac{b^{\prime}b^{\prime}}{p^{\prime}}+\frac{b^{\prime\prime}b^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}&=[bb]\\[4pt]
\frac{bc}{p}+\frac{b^{\prime}c^{\prime}}{p^{\prime}}+\frac{b^{\prime\prime}c^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}&=[bc]\\[4pt]
\frac{cc}{p}+\frac{c^{\prime}c^{\prime}}{p^{\prime}}+\frac{c^{\prime\prime}c^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}&=[cc]
\end{aligned}
\]
\begin{center}etc. and also\end{center}
\[
\begin{aligned}
\frac{al}{p}+\frac{a^{\prime}l^{\prime}}{p^{\prime}}+\frac{a^{\prime\prime}l^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}&=[al]\\[4pt]
\frac{bl}{p}+\frac{b^{\prime}l^{\prime}}{p^{\prime}}+\frac{b^{\prime\prime}l^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}&=[bl]\\[4pt]
\frac{cl}{p}+\frac{c^{\prime}l^{\prime}}{p^{\prime}}+\frac{c^{\prime\prime}l^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}&=[cl]
\end{aligned}
\]
\begin{center}etc.\end{center}
the condition for a minimum clearly requires that
\[
\left.\begin{aligned}
0&=[aa]x^{0}+[ab]y^{0}+[ac]z^{0}+\text{etc.}+[al]\\
0&=[ab]x^{0}+[bb]y^{0}+[bc]z^{0}+\text{etc.}+[bl]\\
0&=[ac]x^{0}+[bc]y^{0}+[cc]z^{0}+\text{etc.}+[cl]\\
&\text{etc.}
\end{aligned}\right\}\ (1)
\]
After the quantities \(x^{0},y^{0},z^{0}\) etc. have been derived from these equations by elimination, we shall set
\[
\left.\begin{aligned}
ax^{0}+by^{0}+cz^{0}+\text{etc.}+l&=L\\
a^{\prime}x^{0}+b^{\prime}y^{0}+c^{\prime}z^{0}+\text{etc.}+l^{\prime}&=L^{\prime}\\
a^{\prime\prime}x^{0}+b^{\prime\prime}y^{0}+c^{\prime\prime}z^{0}+\text{etc.}+l^{\prime\prime}&=L^{\prime\prime}\\
\text{etc.}\quad&
\end{aligned}\right\}\ (2)
\]
With this done, the function of the quantities \(v,v^{\prime},v^{\prime\prime}\) etc. that is best suited to determining our unknown quantity and subject to the least uncertainty will be the one whose partial derivatives, in the particular case under consideration, have the values \(L,L^{\prime},L^{\prime\prime}\) etc. respectively; and the weight of this determination, which we shall denote by \(P\), will be
\SourceLeaf{068}
\[
=\frac{1}{\dfrac{LL}{p}+\dfrac{L^{\prime}L^{\prime}}{p^{\prime}}+\dfrac{L^{\prime\prime}L^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}}\quad(3)
\]
or \(\frac1P\) will be the value of the polynomial given above for the system of values of the quantities \(x,y,z\) etc. that satisfies equations (1).

\Article{6}
In the preceding article we showed how to identify the function \(U\) that serves to give the most suitable determination of our unknown quantity; let us now see what \textit{value} the unknown quantity attains in this way. Let this value be denoted by \(K\); it therefore results from substituting in \(U\) the observed values of the quantities \(v,v^{\prime},v^{\prime\prime}\) etc.; let the same substitution give the function \(u\) the value \(k\); finally, let \(\kappa\) be the true value of the unknown quantity, which would therefore result from the true values of the quantities \(v,v^{\prime},v^{\prime\prime}\) etc. if we could substitute these in either \(U\) or \(u\). Thus we shall have
\[
\begin{aligned}
k&=\kappa+le+l^{\prime}e^{\prime}+l^{\prime\prime}e^{\prime\prime}+\text{etc.}\\
K&=\kappa+Le+L^{\prime}e^{\prime}+L^{\prime\prime}l^{\prime\prime}+\text{etc.}
\end{aligned}
\]
and consequently
\[
K=k(L-l)e+(L^{\prime}-l^{\prime})e^{\prime}+(L^{\prime\prime}-l^{\prime\prime})e^{\prime\prime}+\text{etc.}
\]
Substituting in this equation for \(L-l,\ L^{\prime}-l^{\prime},\ L^{\prime\prime}-l^{\prime\prime}\) etc. the values from (2), and setting
\[
\left.\begin{aligned}
ae+a^{\prime}e^{\prime}+a^{\prime\prime}e^{\prime\prime}+\text{etc.}&=\mathfrak A\\
be+b^{\prime}e^{\prime}+b^{\prime\prime}e^{\prime\prime}+\text{etc.}&=\mathfrak B\\
ce+c^{\prime}e^{\prime}+c^{\prime\prime}e^{\prime\prime}+\text{etc.}&=\mathfrak C
\end{aligned}\right\}\ (4)
\]
etc., we shall have
\[
K=k+\mathfrak A x^{0}+\mathfrak B y^{0}+\mathfrak C z^{0}\ \text{etc.}\qquad(5)
\]
We cannot, indeed, calculate the values of the quantities \(\mathfrak A,\mathfrak B,\mathfrak C\) etc. by formulas (4), since the errors \(e,e^{\prime},e^{\prime\prime}\) etc. remain unknown; but it is immediately clear that they are simply the values of the functions \(X,Y,Z\) etc. that result when the observed values are substituted for \(v,v^{\prime},v^{\prime\prime}\) etc. In this way the system of equations (1), (3), (5) gives the complete solution of our problem, since the remark we made at the end of Art. 2. about basing the calculation of the quantities \(l,l^{\prime},l^{\prime\prime}\) etc. on the observed values of the quan\SourceLeaf{069}%
tities \(v,v^{\prime},v^{\prime\prime}\) etc. clearly applies with equal force to the calculation of the quantities \(a,a^{\prime},a^{\prime\prime}\) etc. \(b,b^{\prime},b^{\prime\prime}\) etc. etc.

\clearpage

\Article{7}
In place of formula (3), which expresses the weight of the most plausible determination, several others can be given that will be worth developing.

First we observe that if equations (2) are multiplied respectively by \(\frac ap,\ \frac{a^{\prime}}{p^{\prime}},\ \frac{a^{\prime\prime}}{p^{\prime\prime}}\) etc. and added, the result is
\[\relax
[aa]x^{0}+[ab]y^{0}+[ac]z^{0}+\text{etc.}=\frac{aL}{p}+\frac{a^{\prime}L^{\prime}}{p^{\prime}}+\frac{a^{\prime\prime}L^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}
\]
The left side becomes \(=0\); by analogy, we denote the right side by \([aL]\); we therefore have
\[\relax
[aL]=0,\quad\text{and in exactly the same way}\quad[bL]=0,\ [cL]=0\ \text{etc.}
\]
Further, multiplying equations (2) in turn by \(\frac Lp,\ \frac{L^{\prime}}{p^{\prime}},\ \frac{L^{\prime\prime}}{p^{\prime\prime}}\) etc. and adding, we find
\[
\frac{lL}{p}+\frac{l^{\prime}L^{\prime}}{p^{\prime}}+\frac{l^{\prime\prime}L^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}=\frac{LL}{p}+\frac{L^{\prime}L^{\prime}}{p^{\prime}}+\frac{L^{\prime\prime}L^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}
\]
from which we obtain a \textit{second} expression for the weight,
\[
P=\frac{1}{\dfrac{lL}{p}+\dfrac{l^{\prime}L^{\prime}}{p^{\prime}}+\dfrac{l^{\prime\prime}L^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}}
\]
Finally, multiplying equations (2) in turn by \(\frac lp,\ \frac{l^{\prime}}{p^{\prime}},\ \frac{l^{\prime\prime}}{p^{\prime\prime}}\) etc. and adding, we arrive at a \textit{third} expression for the weight
\[
P=\frac{1}{[al]x^{0}+[bl]y^{0}+[cl]z^{0}+\text{etc.}+[ll]}
\]
if, in keeping with the other notation, we set
\[
\frac{ll}{p}+\frac{l^{\prime}l^{\prime}}{p^{\prime}}+\frac{l^{\prime\prime}l^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}=[ll]
\]
From this, with the aid of equations (1), it is easy to pass to a \textit{fourth expression}, which we give as follows:
\[
\begin{aligned}
\frac1P=[ll]&-[aa]x^{0}x^{0}-[bb]y^{0}y^{0}-[cc]z^{0}z^{0}-\text{etc.}\\
&-2[ab]x^{0}y^{0}-2[ac]x^{0}z^{0}-2[bc]y^{0}z^{0}-\text{etc.}
\end{aligned}
\]
\SourceLeaf{070}
\Article{8}
The general solution that we have developed so far is chiefly suited to the case in which \textit{one} unknown quantity depending on observed quantities is to be determined. But whenever the most plausible values of several unknown quantities depending on the same observations are required, or whenever it is still uncertain which particular unknown quantities ought to be derived from the observations, it will be appropriate to prepare the observations in another way, which we now proceed to develop.

We shall regard the quantities \(x,y,z\) etc. as indeterminates, set
\[
\left.\begin{aligned}\relax
[aa]x+[ab]y+[ac]z+\text{etc.}&=\xi\\
[ab]x+[bb]y+[bc]z+\text{etc.}&=\eta\\
[ac]x+[bc]y+[cc]z+\text{etc.}&=\zeta
\end{aligned}\right\}\ (6)
\]
etc., and suppose that elimination gives
\[
\left.\begin{aligned}\relax
[\alpha\alpha]\xi+[\alpha\beta]\eta+[\alpha\gamma]\zeta+\text{etc.}&=x\\
[\beta\alpha]\xi+[\beta\beta]\eta+[\beta\gamma]\zeta+\text{etc.}&=y\\
[\gamma\alpha]\xi+[\gamma\beta]\eta+[\gamma\gamma]\zeta+\text{etc.}&=z
\end{aligned}\right\}\ (7)
\]
etc.

Here it must first of all be observed that coefficients placed symmetrically must be equal, for example
\[
\begin{aligned}\relax
[\beta\alpha]&=[\alpha\beta]\\
[\gamma\alpha]&=[\alpha\gamma]\\
[\gamma\beta]&=[\beta\gamma]\\
\text{etc.}&
\end{aligned}
\]
This follows at once from the general theory of elimination in linear equations, but it will also be proved directly below without that theory.

We shall therefore have
\[
\left.\begin{aligned}
x^{0}&=-[\alpha\alpha].[al]-[\alpha\varbeta].[bl]-[\alpha\gamma].[cl]-\text{etc.}\\
y^{0}&=-[\alpha\varbeta].[al]-[\varbeta\varbeta].[bl]-[\varbeta\gamma].[cl]-\text{etc.}\\
z^{0}&=-[\alpha\gamma].[al]-[\varbeta\gamma].[bl]-[\gamma\gamma].[cl]-\text{etc.}
\end{aligned}\right\}\ (8)
\]
\begin{center}etc.\end{center}
from which, if we set
\SourceLeaf{071}
\[
\left.\begin{aligned}\relax
[\alpha\alpha]\mathfrak A+[\alpha\beta]\mathfrak B+[\alpha\gamma]\mathfrak C+\text{etc.}&=A\\
[\alpha\beta]\mathfrak A+[\beta\beta]\mathfrak B+[\beta\gamma]\mathfrak C+\text{etc.}&=B\\
[\alpha\gamma]\mathfrak A+[\beta\gamma]\mathfrak B+[\gamma\gamma]\mathfrak C+\text{etc.}&=C
\end{aligned}\right\}\ (9)
\]
etc., we obtain
\[
K=k-A[al]-B[bl]-C[cl]-\text{etc.}
\]
or if we further set
\[
\left.\begin{aligned}
aA+bB+cC+\text{etc.}&=p\varepsilon\\
a^{\prime}A+b^{\prime}B+c^{\prime}C+\text{etc.}&=p^{\prime}\varepsilon^{\prime}\\
a^{\prime\prime}A+b^{\prime\prime}B+c^{\prime\prime}C+\text{etc.}&=p^{\prime\prime}\varepsilon^{\prime\prime}
\end{aligned}\right\}\ (10)
\]
etc., we shall have
\[
K=k-l\varepsilon-l^{\prime}\varepsilon^{\prime}-l^{\prime\prime}\varepsilon^{\prime\prime}-\text{etc.}\qquad(11)
\]
\clearpage

\Article{9}
Comparison of equations (7), (9) shows that the auxiliary quantities \(A,B,C\) etc. are the values of the indeterminates \(x,y,z\) etc. corresponding to these values of the indeterminates \(\xi,\eta,\zeta\) etc.: \(\xi=\mathfrak A,\ \eta=\mathfrak B,\ \zeta=\mathfrak C\) etc. It is therefore clear that we have
\[
\left.\begin{aligned}\relax
[aa]A+[ab]B+[ac]C+\text{etc.}&=\mathfrak A\\
[ab]A+[bb]B+[bc]C+\text{etc.}&=\mathfrak B\\
[ac]A+[bc]B+[cc]C+\text{etc.}&=\mathfrak C
\end{aligned}\right\}\ (12)
\]
etc. Thus, multiplying equations (10) respectively by \(\frac ap,\ \frac{a^{\prime}}{p^{\prime}},\ \frac{a^{\prime\prime}}{p^{\prime\prime}}\) etc.\(\cdot\) and adding, we obtain
\[
\left.\begin{aligned}
\mathfrak A&=a\varepsilon+a^{\prime}\varepsilon^{\prime}+a^{\prime\prime}\varepsilon^{\prime\prime}+\text{etc.}\\
\text{and in exactly the same way}\quad&\\
\mathfrak B&=b\varepsilon+b^{\prime}\varepsilon^{\prime}+b^{\prime\prime}\varepsilon^{\prime\prime}+\text{etc.}\\
\mathfrak C&=c\varepsilon+c^{\prime}\varepsilon^{\prime}+c^{\prime\prime}\varepsilon^{\prime\prime}+\text{etc.}
\end{aligned}\right\}\ (13)
\]
etc. Now since \(\mathfrak A\) is the value of the function \(X\) when the observed values are substituted for \(v,v^{\prime},v^{\prime\prime}\) etc., it will readily be seen that if the corrections \(-\varepsilon,\ -\varepsilon^{\prime},\ -\varepsilon^{\prime\prime}\) etc. are respectively applied to these, the function \(X\) will thereby acquire the value \(0\), and likewise the functions
\SourceLeaf{072}
\(Y,Z\) etc. will thereby be reduced to a vanishing value. In a similar way it follows from equation (11) that \(K\) is the value of the function \(u\) resulting from the same substitution.

We shall call the application of the corrections \(-\varepsilon,-\varepsilon^{\prime},-\varepsilon^{\prime\prime}\) etc. to the observations the \textit{adjustment of the observations}; we have thus clearly been led to a conclusion of the greatest importance, namely, that the observations, adjusted in the way we have shown, satisfy all the conditional equations exactly, and give to any quantity depending in any way on the observations the very same value that would result from the most suitable combination of the unchanged observations. Since it is therefore impossible to recover the errors themselves \(e,e^{\prime},e^{\prime\prime}\) etc. from the conditional equations, whose number is insufficient, we have at least obtained the \textit{most plausible errors}, a name by which we may designate the quantities \(\varepsilon,\varepsilon^{\prime},\varepsilon^{\prime\prime}\) etc.

\Article{10}
Since the number of observations is assumed to be greater than the number of conditional equations, infinitely many other systems satisfying the conditional equations can be found besides the system of most plausible corrections \(-\varepsilon,-\varepsilon^{\prime},-\varepsilon^{\prime\prime}\) etc.; it is worth investigating how these are related to that system. Thus let \(-E,-E^{\prime},-E^{\prime\prime}\) etc. constitute such a system, different from the most plausible one; we shall have
\[
\begin{aligned}
aE+a^{\prime}E^{\prime}+a^{\prime\prime}E^{\prime\prime}+\text{etc.}&=\mathfrak A\\
bE+b^{\prime}E^{\prime}+b^{\prime\prime}E^{\prime\prime}+\text{etc.}&=\mathfrak B\\
cE+c^{\prime}E^{\prime}+c^{\prime\prime}E^{\prime\prime}+\text{etc.}&=\mathfrak C
\end{aligned}
\]
etc. Multiplying these equations respectively by \(A,B,C\) etc. and adding, we obtain with the aid of equations (10)
\[
p\varepsilon E+p^{\prime}\varepsilon^{\prime}E^{\prime}+p^{\prime\prime}\varepsilon^{\prime\prime}E^{\prime\prime}+\text{etc.}=A\mathfrak A+B\mathfrak B+C\mathfrak C+\text{etc.}
\]
In exactly the same way, however, equations (13) give
\[
p\varepsilon\varepsilon+p^{\prime}\varepsilon^{\prime}\varepsilon^{\prime}+p^{\prime\prime}\varepsilon^{\prime\prime}\varepsilon^{\prime\prime}+\text{etc.}=A\mathfrak A+B\mathfrak B+C\mathfrak C+\text{etc.}\quad(14)
\]
Combining these two equations, we easily deduce
\[
\begin{aligned}
&pEE+p^{\prime}E^{\prime}E^{\prime}+p^{\prime\prime}E^{\prime\prime}E^{\prime\prime}+\text{etc.}\\
&=p\varepsilon\varepsilon+p^{\prime}\varepsilon^{\prime}\varepsilon^{\prime}+p^{\prime\prime}\varepsilon^{\prime\prime}\varepsilon^{\prime\prime}+\text{etc.}
\\&\qquad+p(E-\varepsilon)^2+p^{\prime}(E^{\prime}-\varepsilon^{\prime})^2+p^{\prime\prime}(E^{\prime\prime}-\varepsilon^{\prime\prime})^2+\text{etc.}
\end{aligned}
\]
\SourceLeaf{073}
The sum \(pEE+p^{\prime}E^{\prime}E^{\prime}+p^{\prime\prime}E^{\prime\prime}E^{\prime\prime}+\text{etc.}\) will therefore necessarily be \textit{greater} than the sum \(p\varepsilon\varepsilon+p^{\prime}\varepsilon^{\prime}\varepsilon^{\prime}+p^{\prime\prime}\varepsilon^{\prime\prime}\varepsilon^{\prime\prime}+\text{etc.}\), which may be stated as a

\textsc{Theorem.} \textit{The sum of the squares of the corrections by which the observations can be made to agree with the conditional equations, with each square multiplied by the weight of the corresponding observation, is a minimum if the most plausible corrections are adopted.}

This is precisely the principle of least squares, from which equations (12), (10) can also easily be derived directly. Moreover, for this smallest sum, which we shall denote below by \(S\), equation (14) gives us the expression \(\mathfrak A A+B\mathfrak B+C\mathfrak C+\text{etc.}\)

\clearpage

\Article{11}
Since the determination of the most plausible errors is independent of the coefficients \(l,l^{\prime},l^{\prime\prime}\) etc., it clearly provides the most convenient preparation for whatever use one may wish to make of the observations. Furthermore, it is clear that this task does not require \textit{indefinite} elimination, or knowledge of the coefficients \([\alpha\alpha],[\alpha\beta]\) etc.; all that is required is to derive the auxiliary quantities \(A,B,C\) etc., which we shall hereafter call the \textit{correlates} of the conditional equations \(X=0,\ Y=0,\ Z=0\) etc., from equations (12) by definite elimination and substitute them in formulas (10).

Although this method leaves nothing to be desired whenever only the most plausible values of quantities depending on the observations are required, the situation nevertheless seems to be different whenever the weight of a determination is also desired. For this purpose, depending on which of the four expressions given above one wishes to use, knowledge of the quantities \(L,L^{\prime},L^{\prime\prime}\) etc., or at least of the quantities \(x^{0},y^{0},z^{0}\) etc., seems necessary. It will therefore be useful to investigate elimination more closely, which will open to us an easier way of finding the weights as well.

\Article{12}
The relation among the quantities occurring in this investigation is considerably clarified by introducing the function of the second degree in the indeterminates
\[
\begin{aligned}&[aa]xx+2[ab]xy+2[ac]xz+\text{etc.}\\&\qquad+[bb]yy+2[bc]yz+\text{etc.}+[cc]zz+\text{etc.}\end{aligned}
\]
which we shall denote by \(T\). First, it is immediately evident that this function becomes
\SourceLeaf{074}
\[
\begin{aligned}&\frac{(ax+by+cz+\text{etc.})^2}{p}+\frac{(a^{\prime}x+b^{\prime}y+c^{\prime}z+\text{etc.})^2}{p^{\prime}}\\&\qquad+\frac{(a^{\prime\prime}x+b^{\prime\prime}y+c^{\prime\prime}z+\text{etc.})^2}{p^{\prime\prime}}+\text{etc.}\quad(15)\end{aligned}
\]

Further, it is clear that
\[
T=x\xi+y\eta+z\zeta+\text{etc.}\qquad(16)
\]
and if here \(x,y,z\) etc. are again expressed in terms of \(\xi,\eta,\zeta\) etc. with the aid of equations (7),
\[
\begin{aligned}
T={}&[\alpha\alpha]\xi\xi+2[\alpha\beta]\xi\eta+2[\alpha\gamma]\xi\zeta+\text{etc.}\\&+[\beta\beta]\eta\eta+2[\beta\gamma]\eta\zeta+\text{etc.}\\
&+[\gamma\gamma]\zeta\zeta+\text{etc.}
\end{aligned}
\]

The theory developed above contains two systems of determinate values of the quantities \(x,y,z\) etc. and \(\xi,\eta,\zeta\) etc.; to the first, in which \(x=x^{0},y=y^{0},z=z^{0}\) etc. and \(\xi=-[al],\ \eta=-[bl],\ \zeta=-[cl]\) etc., there will correspond the following value of \(T\):
\[
T=[ll]-\frac1P
\]
This is immediately evident either from the third expression for the weight \(P\), compared with equation (16), or from the fourth; to the second, in which \(x=A,y=B,z=C\) etc. and \(\xi=\mathfrak A,\ \eta=\mathfrak B,\ \zeta=\mathfrak C\) etc., there corresponds the value \(T=S\), as is evident either from formulas (10) and (15), or from (14) and (16).

\clearpage

\Article{13}
The principal task now consists in a transformation of the function \(T\) similar to the one we presented in Theoria Motus Corporum Coelestium, Art. 182, and more fully in Disquisitione de elementis ellipticis Palladis. Namely, we shall set~(17)
\[
\begin{aligned}\relax
[bb,1]&=[bb]-\frac{[ab]^2}{[aa]}\\[4pt]
[bc,1]&=[bc]-\frac{[ab][ac]}{[aa]}\\[4pt]
[bd,1]&=[bd]-\frac{[ab][ad]}{[aa]}\\
\text{etc.}&\\
[cc,2]&=[cc]-\frac{[ac]^2}{[aa]}-\frac{[bc,1]^2}{[bb,1]}\\[4pt]
[cd,2]&=[cd]-\frac{[ac][ad]}{[aa]}-\frac{[bc,1][bd,1]}{[bb,1]}\\
\text{etc.}&\\
[dd,3]&=[dd]-\frac{[ad]^2}{[aa]}-\frac{[bd,1]^2}{[bb,1]}-\frac{[cd,2]^2}{[cc,2]}
\end{aligned}
\]
\SourceLeaf{075}
etc. etc. Then, on setting\footnote{In the preceding discussion, sets of three letters could suffice for the various systems of quantities referring to the first three conditional equations; here, however, it seemed appropriate to add a fourth, so that the rule of the algorithm might appear more clearly. And since the letters \(a,b,c;\ A,B,C;\ \mathfrak A,\mathfrak B,\mathfrak C\) in their natural sequence are naturally followed by \(d,D,\mathfrak D\), while in the sequence \(x,y,z\) the alphabet is exhausted, we have appended \(w\), and likewise to the sequence \(\xi,\eta,\zeta\) we have appended \(\varphi\).}
\[
\begin{aligned}\relax
[bb,1]y+[bc,1]z+[bd,1]w+\text{etc.}&=\eta^{\prime}\\
[cc,2]z.+[cd,2]w+\text{etc.}&=\zeta^{\prime\prime}\\
[dd,3]w+\text{etc.}&=\varphi^{\prime\prime\prime}
\end{aligned}
\]
\begin{center}etc., we shall have\end{center}
\[
T=\frac{\xi\xi}{[aa]}+\frac{\eta^{\prime}\eta^{\prime}}{[bb,1]}+\frac{\zeta^{\prime\prime}\zeta^{\prime\prime}}{[cc,2]}+\frac{\varphi^{\prime\prime\prime}\varphi^{\prime\prime\prime}}{[dd,3]}+\text{etc.}
\]
and the quantities \(\eta^{\prime},\zeta^{\prime\prime},\varphi^{\prime\prime\prime}\) etc. depend on \(\xi,\eta,\zeta,\varphi\) etc. through the following equations:
\[
\begin{aligned}
\eta^{\prime}&=\eta-\frac{[ab]}{[aa]}\xi\\[5pt]
\zeta^{\prime\prime}&=\zeta-\frac{[ac]}{[aa]}\xi-\frac{[bc,1]}{[bb,1]}\eta^{\prime}\\[5pt]
\varphi^{\prime\prime\prime}&=\varphi-\frac{[ad]}{[aa]}\xi-\frac{[bd,1]}{[bb,1]}\eta^{\prime}-\frac{[cd,2]}{[cc,2]}\zeta^{\prime\prime}\\
\text{etc.}&
\end{aligned}
\]

All the formulas necessary for our purpose can now easily be obtained from this. Namely, to determine the correlates \(A,B,C\) etc., we shall set (18)
\[
\begin{aligned}
\mathfrak B^{\prime}&=\mathfrak B-\frac{[ab]}{[aa]}\mathfrak A\\[5pt]
\mathfrak C^{\prime\prime}&=\mathfrak C-\frac{[ac]}{[aa]}\mathfrak A-\frac{[bc,1]}{[bb,1]}\mathfrak B^{\prime}\\[5pt]
\mathfrak D^{\prime\prime\prime}&=\mathfrak D-\frac{[ad]}{[aa]}\mathfrak A-\frac{[bd,1]}{[bb,1]}\mathfrak B^{\prime}-\frac{[cd,2]}{[cc,2]}\mathfrak C^{\prime\prime}
\end{aligned}
\]
etc.; then \(A,B,C,D\) etc. will be obtained by the following formulas, in reverse order, beginning with the last,
\[
\left.\begin{aligned}\relax
[aa]A+[ab]B+[ac]C+[ad]D+\text{etc.}&=\mathfrak A\\
[bb,1]B+[bc,1]C+[bd,1]D+\text{etc.}&=\mathfrak B^{\prime}\\
[cc,2]C+[cd,2]D+\text{etc.}&=\mathfrak C^{\prime\prime}\\
[dd,3]D+\text{etc.}&=\mathfrak D^{\prime\prime\prime}
\end{aligned}\right\}\ (19)
\]
\begin{center}etc.\end{center}
\SourceLeaf{076}
For the sum \(S\), however, we have the new formula (20)
\[
S=\frac{\mathfrak A\mathfrak A}{[aa]}+\frac{\mathfrak B^{\prime}\mathfrak B^{\prime}}{[bb,1]}+\frac{\mathfrak C^{\prime\prime}\mathfrak C^{\prime\prime}}{[cc,2]}+\frac{\mathfrak D^{\prime\prime\prime}\mathfrak D^{\prime\prime\prime}}{[dd,3]}\quad\text{etc.}
\]
\Needspace{12\baselineskip}
Finally, if the weight \(P\) to be assigned to the most plausible determination of the quantity expressed by the function \(u\) is desired, we shall set (21)
\[
\begin{aligned}\relax
[bl,1]&=[bl]-\frac{[ab][al]}{[aa]}\\[5pt]
[cl,2]&=[cl]-\frac{[ac][al]}{[aa]}-\frac{[bc,1][bl,1]}{[bb,1]}\\[5pt]
[dl,3]&=[dl]-\frac{[ad][al]}{[aa]}-\frac{[bd,1][bl,1]}{[bb,1]}-\frac{[cd,2][cl,2]}{[cc,2]}
\end{aligned}
\]
etc.; this gives (22)
\[
\frac1P=[ll]-\frac{[al]^2}{[aa]}-\frac{[bl,1]^2}{[bb,1]}-\frac{[cl,2]^2}{[cc,2]}-\frac{[dl,3]^2}{[dd,3]}-\text{etc.}
\]

Formulas (17)\(.\ .\ .\ .\)(22), whose simplicity seems to leave nothing to be desired, provide a solution to our problem that is complete in every respect.

\Article{14}
After completing the principal problems, we shall also touch on some secondary questions that will shed more light on this subject.

First we must investigate whether the elimination. by which \(x,y,z\) etc. must be derived from \(\xi,\eta,\zeta\) etc. can ever become impossible. This will clearly happen if the functions \(\xi,\eta,\zeta\) etc. are not independent of one another. Let us therefore suppose for the moment that one of them is already determined by the others, so that we have the identity
\[
\alpha\xi+\beta\eta+\gamma\zeta+\text{etc.}=0
\]
where \(\alpha,\beta,\gamma\) etc. denote determinate numbers. We shall therefore have
\[
\begin{aligned}
\alpha[aa]+\beta[ab]+\gamma[ac]+\text{etc.}&=0\\
\alpha[ab]+\beta[bb]+\gamma[bc]+\text{etc.}&=0\\
\alpha[ac]+\beta[bc]+\gamma[cc]+\text{etc.}&=0
\end{aligned}
\]
\Needspace{23\baselineskip}
etc.; hence, if we set
\SourceLeaf{077}
\[
\begin{aligned}
\alpha a+\beta b+\gamma c+\text{etc.}&=p\theta\\
\alpha a^{\prime}+\beta b^{\prime}+\gamma c^{\prime}+\text{etc.}&=p^{\prime}\theta^{\prime}\\
\alpha a^{\prime\prime}+\beta b^{\prime\prime}+\gamma c^{\prime\prime}+\text{etc.}&=p^{\prime\prime}\theta^{\prime\prime}
\end{aligned}
\]
etc., it follows directly that
\[
\begin{aligned}
a\theta+a^{\prime}\theta^{\prime}+a^{\prime\prime}\theta^{\prime\prime}+\text{etc.}&=0\\
b\theta+b^{\prime}\theta^{\prime}+b^{\prime\prime}\theta^{\prime\prime}+\text{etc.}&=0\\
c\theta+c^{\prime}\theta^{\prime}+c^{\prime\prime}\theta^{\prime\prime}+\text{etc.}&=0
\end{aligned}
\]
etc., and also
\[
p\theta\theta+p^{\prime}\theta^{\prime}\theta^{\prime}+p^{\prime\prime}\theta^{\prime\prime}\theta^{\prime\prime}+\text{etc.}=0
\]
Since all \(p,p^{\prime},p^{\prime\prime}\) etc. are by their nature positive quantities, this equation clearly cannot hold unless \(\theta=0,\ \theta^{\prime}=0,\ \theta^{\prime\prime}=0\) etc.

Let us now consider the values of the total differentials \(\mathrm dX,\mathrm dY,\mathrm dZ\) etc. corresponding to those values of the quantities \(v,v^{\prime},v^{\prime\prime}\) etc. to which the observations relate. By the conclusion we have just reached, these differentials, namely
\[
\begin{aligned}
&a\mathrm dv+a^{\prime}\mathrm dv^{\prime}+a^{\prime\prime}\mathrm dv^{\prime\prime}+\text{etc.}\\
&b\mathrm dv+b^{\prime}\mathrm dv^{\prime}+b^{\prime\prime}\mathrm dv^{\prime\prime}+\text{etc.}\\
&c\mathrm dv+c^{\prime}\mathrm dv^{\prime}+c^{\prime\prime}\mathrm dv^{\prime\prime}+\text{etc.}
\end{aligned}
\]
etc., will depend on one another in such a way that, when multiplied respectively by \(\alpha,\beta,\gamma\) etc., they produce a sum that vanishes identically; or, equivalently, any one of them whose corresponding multiplier \(\alpha,\beta,\gamma\) etc. is nonzero will itself vanish as soon as all the others are assumed to vanish. Consequently, at least one of the conditional equations \(X=0,\ Y=0,\ Z=0\) etc. must be regarded as \textit{redundant}, since it is satisfied automatically as soon as the others are satisfied.

However, if we look more deeply into the matter, it appears that this conclusion by itself holds only for an infinitely small range of variation of the indeterminates. More precisely, two cases must be distinguished: one in which one of the conditional equations \(X=0,\ Y=0,\ Z=0\) etc. is already contained in the others absolutely and generally, which can easily be avoided in any case; the other in which, as if by chance, for those concrete values of the quantities \(v,v^{\prime},v^{\prime\prime}\) etc. to which the observations re\SourceLeaf{078}%
late, one of the functions \(X,Y,Z\) etc., for example the first, \(X\), acquires a maximum or minimum value (or, more generally, a stationary value) with respect to all the changes we could make to the quantities \(v,v^{\prime},v^{\prime\prime}\) etc. while keeping the equations \(Y=0,\ Z=0\) etc. satisfied. Yet since in our investigation the variation of the quantities is considered only within limits so narrow that it can be treated as infinitely small, this second case (which will hardly ever occur in practice) will have the same effect as the first: namely, one of the conditional equations will have to be rejected as redundant. We can be certain that, if all the retained conditional equations are independent of one another in the sense intended here, elimination will necessarily be possible. However, we must reserve a fuller investigation for another occasion; this subject is not undeserving of one on account of its theoretical subtlety rather than its practical usefulness.

\clearpage

\Article{15}
In the preceding memoir, Art. 37 and following, we taught a method of determining the precision of observations a posteriori as closely as possible. Namely, if approximate values of \(\pi\) quantities have become known through observations of equal precision, and are compared with the values obtained by calculation from the most plausible values of the \(\rho\) elements on which those quantities depend, the squares of the differences must be added and their sum divided by \(\pi-\rho\). The resulting quotient may then be regarded as an approximate value of the square of the mean error belonging to this kind of observation. Whenever the observations have unequal precision, these rules need to be changed only in that the squares must be multiplied by the weights of the observations before they are added, and the mean error obtained in this way must refer to observations whose weight has been taken as unity.

Now, in the present treatment, that sum clearly agrees with the sum \(S\), and the difference \(\pi-\rho\) with the number of conditional equations \(\sigma\). Thus, for the mean error of observations whose weight \(=1\), we shall have the expression \(\BareRoot{\frac S\sigma}\); this determination will deserve greater confidence the larger the number \(\sigma\) is.

But it will be worthwhile to establish this independently of the preceding investigation as well. For this purpose it will be useful to introduce some new notation. Namely, let the following values of the indeterminates \(\xi,\eta,\zeta\) etc.,
\SourceLeaf{079}
\[
\xi=a,\quad\eta=b,\quad\zeta=c\quad\text{etc.}
\]
correspond to these values of \(x,y,z\) etc.,
\[
x=\alpha,\quad y=\beta,\quad z=\gamma\quad\text{etc.}
\]
so that we have
\[
\begin{aligned}
\alpha&=a[\alpha\alpha]+b[\alpha\beta]+c[\alpha\gamma]+\text{etc.}\\
\beta&=a[\alpha\beta]+b[\beta\beta]+c[\beta\gamma]+\text{etc.}\\
\gamma&=a[\alpha\gamma]+b[\beta\gamma]+c[\gamma\gamma]+\text{etc.}
\end{aligned}
\]
etc. Likewise, we shall suppose that to the values
\[
\xi=a^{\prime},\quad\eta=b^{\prime},\quad\zeta=c^{\prime}\quad\text{etc.}
\]
there correspond these,
\[
x=\alpha^{\prime},\quad y=\beta^{\prime},\quad z=\gamma^{\prime}\quad\text{etc.}
\]
and to these,
\[
\xi=a^{\prime\prime},\quad\eta=b^{\prime\prime},\quad\zeta=c^{\prime\prime}\quad\text{etc.}
\]
the following,
\[
x=\alpha^{\prime\prime},\quad y=\beta^{\prime\prime},\quad z=\gamma^{\prime\prime}\quad\text{etc.}
\]
and so on.

With these assumptions, combining equations (4) and (9) gives
\[
\begin{aligned}
A&=\alpha e+\alpha^{\prime}e^{\prime}+\alpha^{\prime\prime}e^{\prime\prime}+\text{etc.}\\
B&=\beta e+\beta^{\prime}e^{\prime}+\beta^{\prime\prime}e^{\prime\prime}+\text{etc.}\\
C&=\gamma e+\gamma^{\prime}e^{\prime}+\gamma^{\prime\prime}e^{\prime\prime}+\text{etc.}
\end{aligned}
\]
etc. Thus, since we have \(S=\mathfrak A A+\mathfrak B B+\mathfrak C C+\text{etc.}\), it is clear that
\[
\begin{aligned}
S={}&(ae+a^{\prime}e^{\prime}+a^{\prime\prime}e^{\prime\prime}+\text{etc.})(\alpha e+\alpha^{\prime}e^{\prime}+\alpha^{\prime\prime}e^{\prime\prime}+\text{etc.})\\
&+(be+b^{\prime}e^{\prime}+b^{\prime\prime}e^{\prime\prime}+\text{etc.})(\beta e+\beta^{\prime}e^{\prime}+\beta^{\prime\prime}e^{\prime\prime}+\text{etc.})\\
&+(ce+c^{\prime}e^{\prime}+c^{\prime\prime}e^{\prime\prime}+\text{etc.})(\gamma e+\gamma^{\prime}e^{\prime}+\gamma^{\prime\prime}e^{\prime\prime}+\text{etc.})+\text{etc.}
\end{aligned}
\]
\Article{16}
We may regard taking the observations, through which we obtain values of the quantities \(v,v^{\prime},v^{\prime\prime}\) etc. affected by random errors \(e,e^{\prime},e^{\prime\prime}\) etc., as
\SourceLeaf{080}
an experiment which cannot tell us the magnitude of each error committed, but which, by applying the rules explained above, supplies the value of the quantity \(S\), which by the formula just found is a given function of those errors. In such an experiment, some of the random errors may of course turn out larger and others smaller; but the more errors there are, the greater the hope that the value of the quantity \(S\) in an individual experiment will deviate little from its mean value. The essential point is therefore to establish the mean value of the quantity \(S\). By the principles presented in the preceding memoir, which it would be superfluous to repeat here, we find this mean value
\[
\begin{aligned}
&=(a\alpha+b\beta+c\gamma+\text{etc.})mm\\&\qquad+(a^{\prime}\alpha^{\prime}+b^{\prime}\beta^{\prime}+c^{\prime}\gamma^{\prime}+\text{etc.})m^{\prime}m^{\prime}\\
&\qquad+(a^{\prime\prime}\alpha^{\prime\prime}+b^{\prime\prime}\beta^{\prime\prime}+c^{\prime\prime}\gamma^{\prime\prime}+\text{etc.})m^{\prime\prime}m^{\prime\prime}+\text{etc.}
\end{aligned}
\]
\Needspace{20\baselineskip}

Denoting the mean error of observations whose weight \(=1\) by \(\mu\), so that \(\mu\mu=pmm=p^{\prime}m^{\prime}m^{\prime}=p^{\prime\prime}m^{\prime\prime}m^{\prime\prime}\) etc., the expression just found can be written as follows:
\[
\begin{aligned}
&\left(\frac{a\alpha}{p}+\frac{a^{\prime}\alpha^{\prime}}{p^{\prime}}+\frac{a^{\prime\prime}\alpha^{\prime\prime}}{p^{\prime\prime}}\ \text{etc.}\right)\mu\mu
\\&\qquad+\left(\frac{b\beta}{p}+\frac{b^{\prime}\beta^{\prime}}{p^{\prime}}+\frac{b^{\prime\prime}\beta^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}\right)\mu\mu\\
&\qquad+\left(\frac{c\gamma}{p}+\frac{c^{\prime}\gamma^{\prime}}{p^{\prime}}+\frac{c^{\prime\prime}\gamma^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}\right)\mu\mu+\text{etc.}
\end{aligned}
\]
But the sum \(\frac{a\alpha}{p}+\frac{a^{\prime}\alpha^{\prime}}{p^{\prime}}+\frac{a^{\prime\prime}\alpha^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}\) is found to be
\[
=[aa].[\alpha\alpha]+[ab].[\alpha\beta]+[ac].[\alpha\gamma]+\text{etc.}
\]
and therefore \(=1\), as is easily understood from the connection between equations (6) and (7). Likewise,
\[
\begin{aligned}
\frac{b\beta}{p}+\frac{b^{\prime}\beta^{\prime}}{p^{\prime}}+\frac{b^{\prime\prime}\beta^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}&=1\\[5pt]
\frac{c\gamma}{p}+\frac{c^{\prime}\gamma^{\prime}}{p^{\prime}}+\frac{c^{\prime\prime}\gamma^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}&=1
\end{aligned}
\]
and so on.

Hence, finally, the mean value of \(S\) is \(=\sigma\mu\mu\), and thus, insofar as it is permissible to adopt the random value of \(S\) as its mean value, we shall have \(\mu=\BareRoot{\frac S\sigma}\).

\clearpage

\Article{17}
The degree of confidence to be placed in this determination must be judged by the mean error to be feared either in the determination itself or in its square; in the latter case, this mean error is the square root
\SourceLeaf{081}
of the mean value of the expression
\[
\left(\frac S\sigma-\mu\mu\right)^2
\]
whose expansion follows by reasoning like that set out in the preceding paper, Arts. 39 ff. For the sake of brevity, that reasoning is omitted here, and we give only the formula itself. Namely, the mean error to be feared in the determination of the square \(\mu\mu\) is expressed by
\[
\BareRoot{\left(\frac{2\mu^4}{\sigma}+\frac{\nu^4-3\mu^4}{\sigma\sigma}\cdot N\right)}
\]
where \(\nu^4\) denotes the mean value of the fourth powers of errors. whose weight is \(=1.\), and \(N\) the sum
\[
\begin{aligned}
&(a\alpha+b\beta+c\gamma+\text{etc.})^2+(a^{\prime}\alpha^{\prime}+b^{\prime}\beta^{\prime}+c^{\prime}\gamma^{\prime}+\text{etc.})^2\\
&\qquad+(a^{\prime\prime}\alpha^{\prime\prime}+b^{\prime\prime}\beta^{\prime\prime}+c^{\prime\prime}\gamma^{\prime\prime}+\text{etc.})^2\text{etc.}
\end{aligned}
\]
In general this sum cannot be reduced to a simpler form; but, as can be shown in the same way as in Art. 40 of the preceding paper, its value always lies between \(\pi\) and \(\frac{\sigma\sigma}{\pi}\). Under the hypothesis on which the theory of least squares was founded from the outset, the term containing this sum vanishes, since \(\nu^4=3\mu^4\); and the precision to be attributed to the mean error determined by the formula \(\BareRoot{\frac S\sigma}\) is the same as if that mean error had been derived from \(\sigma\) exactly known errors according to Arts. 15 and 16 of the preceding paper.

\Article{18}
As we have seen above, two things are required for the adjustment of observations: first, the correlates of the conditional equations, that is, the numbers \(A,B,C\) etc. satisfying equations (12), must be derived; second, these numbers must be substituted in equations (10). An adjustment obtained in this way may be called \textit{perfect} or \textit{complete}, to distinguish it from an \textit{imperfect} or \textit{incomplete} adjustment. By the latter term we shall designate adjustments that result from the same equations (10), but with values of the quantities \(A,B,C\) etc. substituted that do not satisfy equations (12), that is, values satisfying only some of them or none. As for changes to the observations that cannot be expressed by formulas (10), they are excluded both from the present investigation and from the term “adjustments.” Since, insofar as equations (10) apply, equations (13) are wholly equivalent to equations (12), the distinction may also be stated as follows: \SourceLeaf{082}
Completely adjusted observations satisfy all the conditional equations \(X=0,\allowbreak Y=0,\allowbreak Z=0\) etc.; incompletely adjusted observations satisfy either none or at least not all of them. An adjustment, therefore, that satisfies all the conditional equations is necessarily complete.

\Article{19}
Since it follows from the very notion of an adjustment that the combination of two adjustments again constitutes an adjustment, it is readily seen that it makes no difference whether the rules by which a perfect adjustment is obtained are applied directly to the original observations or to observations that have already been incompletely adjusted.

Indeed, let \(-\theta,-\theta^{\prime},-\theta^{\prime\prime}\) etc. be a system of incomplete adjustments obtained from formulas (I):
\[
\begin{aligned}
\theta p&=A^{0}a+B^{0}b+C^{0}c+\text{etc.}\\
\theta^{\prime}p^{\prime}&=A^{0}a^{\prime}+B^{0}b^{\prime}+C^{0}c^{\prime}+\text{etc.}\\
\theta^{\prime\prime}p^{\prime\prime}&=A^{0}a^{\prime\prime}+B^{0}b^{\prime\prime}+C^{0}c^{\prime\prime}+\text{etc.}\\
&\text{etc.}
\end{aligned}
\]
Since the observations altered by these adjustments are assumed not to satisfy all the conditional equations, let \(\mathfrak A^*,\mathfrak B^*,\mathfrak C^*\) etc. be the values that \(X,Y,Z\) etc. take upon their substitution. We must find numbers \(A^*,B^*,C^*\) etc. satisfying equations (II):
\[
\begin{aligned}
\mathfrak A^*&=A^*[aa]+B^*[ab]+C^*[ac]+\text{etc.}\\
\mathfrak B^*&=A^*[ab]+B^*[bb]+C^*[bc]+\text{etc.}\\
\mathfrak C^*&=A^*[ac]+B^*[bc]+C^*[cc]+\text{etc.}
\end{aligned}
\]
etc. Once this has been done, a complete\textperiodcentered\ adjustment of the observations thus altered is effected by the new changes \(-\kappa,-\kappa^{\prime},-\kappa^{\prime\prime}\) etc., where \(\kappa,\kappa^{\prime},\kappa^{\prime\prime}\) etc. are computed from formulas (III):
\[
\begin{aligned}
\kappa p&=A^*a+B^*b+C^*c+\text{etc.}\\
\kappa^{\prime}p^{\prime}&=A^*a^{\prime}+B^*b^{\prime}+C^*c^{\prime}+\text{etc.}\\
\kappa^{\prime\prime}p^{\prime\prime}&=A^*a^{\prime\prime}+B^*b^{\prime\prime}+C^*c^{\prime\prime}+\text{etc.}
\end{aligned}
\]
Let us now inquire how these corrections are related to the complete adjustment of the original\SourceLeaf{083}
observations. First, it is evident that
\[
\begin{aligned}
\mathfrak A^*&=\mathfrak A-a\theta-a^{\prime}\theta^{\prime}-a^{\prime\prime}\theta^{\prime\prime}-\text{etc.}\\
\mathfrak B^*&=\mathfrak B-b\theta-b^{\prime}\theta^{\prime}-b^{\prime\prime}\theta^{\prime\prime}-\text{etc.}\\
\mathfrak C^*&=\mathfrak C-c\theta-c^{\prime}\theta^{\prime}-c^{\prime\prime}\theta^{\prime\prime}-\text{etc.}
\end{aligned}
\]
etc. Substituting in these equations the values of \(\theta,\theta^{\prime},\theta^{\prime\prime}\) etc. from (I), as well as the values of \(\mathfrak A^*,\mathfrak B^*,\mathfrak C^*\) etc. from (II), we find
\[
\begin{aligned}
\mathfrak A&=(A^{0}+A^*)[aa]+(B^{0}+B^*)[ab]+(C^{0}+C^*)[ac]+\text{etc.}\\
\mathfrak B&=(A^{0}+A^*)[ab]+(B^{0}+B^*)[bb]+(C^{0}+C^*)[bc]+\text{etc.}\\
\mathfrak C&=(A^{0}+A^*)[ac]+(B^{0}+B^*)[bc]+(C^{0}+C^*)[cc]+\text{etc.}
\end{aligned}
\]
etc.; hence it follows that the correlates of the conditional equations satisfying equations (12) are
\[
A=A^{0}+A^*,\quad B=B^{0}+B^*,\quad C=C^{0}+C^*\ \text{etc.}
\]
Equations (10), (I), and (III) therefore show that
\[
\varepsilon=\theta+\kappa,\quad\varepsilon^{\prime}=\theta^{\prime}+\kappa^{\prime}\quad\varepsilon^{\prime\prime}=\theta^{\prime\prime}+\kappa^{\prime\prime}\ \text{etc.}
\]
that is, the complete adjustment of the observations is the same whether computed directly or indirectly, starting from an incomplete adjustment.

\Article{20}
Whenever the number of conditional equations is very large, determining the correlates \(A,B,C\) etc. by direct elimination may become so lengthy that the person carrying out the calculation may lack the patience for it. It may then often be convenient to obtain a complete adjustment by successive approximations, with the aid of the theorem in the preceding article. Let the conditional equations be divided into two or more classes, and first determine an adjustment by which the equations of the first class are satisfied, neglecting the rest. Next, treat the observations altered by this adjustment so that only the equations of the second class are taken into account. Generally speaking, applying the second system of adjustments will disturb agreement with the equations of the first class; therefore, if only two classes have been made, we shall return to the equations of the first class and determine a third system that satisfies them; then we shall subject the observations, corrected three times, to a fourth adjustment,
\SourceLeaf{084}
where only the equations of the second class are considered. Thus, by turns attending now to the first class and now to the second, we shall obtain adjustments that continually decrease; and if the division has been arranged skillfully, after a few iterations we shall reach stable values. If more than two classes have been made, the procedure will be similar: the individual classes will successively enter into the calculation, after the last class, the first will enter the calculation again, and so on. But it suffices here to have indicated this method, whose effectiveness will certainly depend greatly on its skillful application.

\Article{21}
It remains for us to complete the proof of the lemma assumed in Art. 8, though for the sake of clarity we shall use other notations better suited to this subject.

Let \(x^{0},x^{\prime},x^{\prime\prime},x^{\prime\prime\prime}\) etc. be indeterminates, and suppose that from the equations
\[
\begin{aligned}
n^{00}x^{0}+n^{01}x^{\prime}+n^{02}x^{\prime\prime}+n^{03}x^{\prime\prime\prime}+\text{etc.}&=X^{0}\\
n^{10}x^{0}+n^{11}x^{\prime}+n^{12}x^{\prime\prime}+n^{13}x^{\prime\prime\prime}+\text{etc.}&=X^{\prime}\\
n^{20}x^{0}+n^{21}x^{\prime}+n^{22}x^{\prime\prime}+n^{23}x^{\prime\prime\prime}+\text{etc.}&=X^{\prime\prime}\\
n^{30}x^{0}+n^{31}x^{\prime}+n^{32}x^{\prime\prime}+n^{33}x^{\prime\prime\prime}+\text{etc.}&=X^{\prime\prime\prime}\\
\text{etc.}&
\end{aligned}
\]
elimination yields the following:
\[
\begin{aligned}
N^{00}X^{0}+N^{01}X^{\prime}+N^{02}X^{\prime\prime}+N^{03}X^{\prime\prime\prime}+\text{etc.}&=x^{0}\\
N^{10}X^{0}+N^{11}X^{\prime}+N^{12}X^{\prime\prime}+N^{13}X^{\prime\prime\prime}+\text{etc.}&=x^{\prime}\\
N^{20}X^{0}+N^{21}X^{\prime}+N^{22}X^{\prime\prime}+N^{23}X^{\prime\prime\prime}+\text{etc.}&=x^{\prime\prime}\\
N^{30}X^{0}+N^{31}X^{\prime}+N^{32}X^{\prime\prime}+N^{33}X^{\prime\prime\prime}+\text{etc.}&=x^{\prime\prime\prime}\\
\text{etc.}&
\end{aligned}
\]

Now, substituting in the first and second equations of the second system the values of the quantities \(X,X^{\prime},X^{\prime\prime},X^{\prime\prime\prime}\) etc. from the first system, we obtain
\[
\begin{aligned}
x^{0}={}&N^{00}(n^{00}x^{0}+n^{01}x^{\prime}+n^{02}x^{\prime\prime}+n^{03}x^{\prime\prime\prime}+\text{etc.})\\
&+N^{01}(n^{10}x^{0}+n^{11}x^{\prime}+n^{12}x^{\prime\prime}+n^{13}x^{\prime\prime\prime}+\text{etc.})\\
&+N^{02}(n^{20}x^{0}+n^{21}x^{\prime}+n^{22}x^{\prime\prime}+n^{23}x^{\prime\prime\prime}+\text{etc.})\\
&+N^{03}(n^{30}x^{0}+n^{31}x^{\prime}+n^{32}x^{\prime\prime}+n^{33}x^{\prime\prime\prime}+\text{etc.})\quad\text{etc.}
\end{aligned}
\]
\SourceLeaf{085}
and also
\[
\begin{aligned}
x^{\prime}={}&N^{10}(n^{00}x^{0}+n^{01}x^{\prime}+n^{02}x^{\prime\prime}+n^{03}x^{\prime\prime\prime}+\text{etc.})\\
&+N^{11}(n^{10}x^{0}+n^{11}x^{\prime}+n^{12}x^{\prime\prime}+n^{13}x^{\prime\prime\prime}+\text{etc.})\\
&+N^{12}(n^{20}x^{0}+n^{21}x^{\prime}+n^{22}x^{\prime\prime}+n^{23}x^{\prime\prime\prime}+\text{etc.})\\
&+N^{13}(n^{30}x^{0}+n^{31}x^{\prime}+n^{32}x^{\prime\prime}+n^{33}x^{\prime\prime\prime}+\text{etc.})\quad\text{etc.}
\end{aligned}
\]

Since each of these equations must plainly be an identity, in both the former and the latter we may substitute any determinate values whatever for \(x^{0},x^{\prime},x^{\prime\prime},x^{\prime\prime\prime}\) etc. In the former let us substitute
\[
x^{0}=N^{10},\quad x^{\prime}=N^{11},\quad x^{\prime\prime}=N^{12},\quad x^{\prime\prime\prime}=N^{13}\quad\text{etc.}
\]
and in the latter
\[
x^{0}=N^{00},\quad x^{\prime}=N^{01},\quad x^{\prime\prime}=N^{02},\quad x^{\prime\prime\prime}=N^{03}\quad\text{etc.}
\]
After this, subtraction gives
\[
\begin{aligned}
N^{10}-N^{01}={}&(N^{00}N^{11}-N^{10}N^{01})(n^{01}-n^{10})\\
&+(N^{00}N^{12}-N^{10}N^{02})(n^{02}-n^{20})\\
&+(N^{00}N^{13}-N^{10}N^{03})(n^{03}-n^{30})\\
&+\text{etc.}\\
&+(N^{01}N^{12}-N^{11}N^{02})(n^{12}-n^{21})\\
&+(N^{01}N^{13}-N^{11}N^{03})(n^{13}-n^{31})\\
&+\text{etc.}\\
&+(N^{02}N^{13}-N^{12}N^{03})(n^{23}-n^{32})\\
&+\text{etc. etc.}
\end{aligned}
\]
This equation can also be written as
\[
N^{10}-N^{01}=\Sigma(N^{0\alpha}N^{1\beta}-N^{1\alpha}N^{0\beta})(n^{\alpha\beta}-n^{\beta\alpha})
\]
where \(\alpha\beta\) denote all combinations of unequal indices.

Hence it follows that if
\[
\begin{aligned}
&n^{01}=n^{10},\quad n^{02}=n^{20},\quad n^{03}=n^{30}\\
&n^{12}=n^{21},\quad n^{13}=n^{31},\quad n^{23}=n^{32},\quad\text{etc.}
\end{aligned}
\]
or, more generally, if \(n^{\alpha\beta}=n^{\beta\alpha}\), then we shall also have
\[
N^{10}=N^{01}
\]
\SourceLeaf{086}
And since the order of the indeterminates in the given equations is arbitrary, under that supposition it is plainly true in general that
\[
N^{\alpha\beta}=N^{\beta\alpha}
\]

\Article{22}
Since the method set out in this memoir finds particularly frequent and convenient application in calculations pertaining to higher geodesy, we hope that readers will welcome an illustration of its rules by some examples drawn from this field.

The conditional equations among the angles of a system of triangles are to be sought chiefly from three sources.

\par\noindent\textbf{I.} The sum of the horizontal angles that complete a full turn of the horizon around the same vertex must equal four right angles.

\par\noindent\textbf{II.} The sum of the three angles in any triangle is equal to a given quantity, since, whenever a triangle lies on a curved surface, the excess of this sum over two right angles can be computed so accurately that it may be treated as absolutely exact.

\par\noindent\textbf{III.} The third source is the ratio of the sides in triangles forming a closed chain. Namely, if a series of triangles is connected so that the second triangle has one side \(a\) in common with the first and another, \(b\), with the third; likewise, if the fourth triangle has a side \(c\) in common with the third and a side \(d\) in common with the fifth, and so on up to the last triangle, whose side in common with the preceding triangle is \(k\), and with the first triangle again is \(l\), then the values of the ratios \(\frac al,\allowbreak\frac ba,\allowbreak\frac cb,\allowbreak\frac dc\ .\ .\ .\ .\ \frac lk\) will be known, respectively, from pairs of angles in successive triangles opposite their common sides, by known methods. Since the product of those fractions must be \(=1\), a conditional equation between the sines of those angles will result (with these angles respectively diminished by the third part of the spherical or spheroidal excess, if the triangles lie on a curved surface).

In more complicated systems of triangles, however, it often happens that more conditional equations of the second and third kinds present themselves than may be retained, since some of them are already contained in the others. The rarer case is that equations similar to the conditional equations of the second kind, concerning figures with more sides, must be added, namely only then; when \SourceLeaf{087}
polygons are formed that have not been divided into triangles by measurement. But these matters, which are too remote from the present purpose, we shall discuss more fully on another occasion. Still, we cannot omit a caution: if our theory is to be applied purely and rigorously, it presupposes that the quantities denoted by \(v,v^{\prime},v^{\prime\prime}\) etc. are either actually observed directly or derived from observations in such a way that they remain independent of one another, or at least may be regarded as such. In ordinary practice the angles of the triangles themselves are observed, and so may be taken as \(v,v^{\prime},v^{\prime\prime}\) etc. But we must remember that if the system also contains triangles whose angles have not been observed directly, but arise as sums or differences of angles actually observed, those angles must not be counted among the observed quantities; their composite form must instead be retained in the calculations. Matters are different in an observing method like that followed by the distinguished \textsc{Struve} (Astronomische Nachrichten II, p. 431), in which the directions of the individual sides issuing from the same vertex are obtained by comparison with one and the same arbitrary direction. In that case these very angles are to be taken as \(v,v^{\prime},v^{\prime\prime}\) etc.; thus all the angles of the triangles appear in the form of differences, and the conditional equations of the first kind, which are automatically satisfied by the nature of the case, cease to be needed. The observing method that I myself followed in the triangulation completed in earlier years differs from both the first and the second method, but in its effect it can be equated with the latter, so that at each station the directions of the sides issuing from it, counted from a starting direction chosen, as it were, arbitrarily, must be taken as the quantities \(v,v^{\prime},v^{\prime\prime}\) etc. We shall now work through two examples, one belonging to the first method and the other to the second.

\Article{23}
The work by the distinguished \textsc{de Krayenhof}, \textit{Précis historique des opérations trigonométriques faites en Hollande}, will furnish our first example. We shall subject to adjustment that part of the network of triangles which lies among the nine points Harlingen, Sneek, Oldeholtpade, Ballum, Leeuwarden, Dockum, Drachten, Oosterwolde, and Gröningen. Between these points nine triangles are formed, designated in that work by the numbers 121, 122, 123, 124, 125, 127, 128, 131, and 132. Their angles, distinguished by the indices specified by us, were observed as follows, according to the table on pp. 77–81:
\SourceLeaf{088}
\begin{center}
\begin{tabular}{r l l r r r}
\multicolumn{6}{c}{Triangle 121.}\\[5pt]
0.&Harlingen&. . . . .&\(50^{0}\)&\(58^{\prime}\)&\(15^{\prime\prime}238\)\\
1.&Leeuwarden&. . .&82&47&15,351\\
2.&Ballum&. . . . . . .&46&14&27,202
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{r l l r r r}
\multicolumn{6}{c}{Triangle 122.}\\[5pt]
3.&Harlingen&. . . . .&51&5&39,717\\
4.&Sneek&. . . . . . . .&70&48&33,445\\
5.&Leeuwarden&. . .&58&5&48,707
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{r l l r r r}
\multicolumn{6}{c}{Triangle 123.}\\[5pt]
6.&Sneek&. . . . . . . .&49&30&40,051\\
7.&Drachten&. . . . . .&42&52&59,382\\
8.&Leeuwarden&. . .&87&36&21,057
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{r l l r r r}
\multicolumn{6}{c}{Triangle 124.}\\[5pt]
9.&Sneek&. . . . . . . .&45&36&7,492\\
10.&Oldeholtpade&. . .&67&52&0,048\\
11.&Drachten&. . . . .&66&31&56,513
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{r l l r r r}
\multicolumn{6}{c}{Triangle 125.}\\[5pt]
12.&Drachten&. . . . . .&53&55&24,745\\
13.&Oldeholtpade&. . .&47&48&52,580\\
14.&Oosterwolde&. . .&78&15&42,347
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{r l l r r r}
\multicolumn{6}{c}{Triangle 127.}\\[5pt]
15.&Leeuwarden&. . .&59&24&0,645\\
16.&Dockum&. . . . . .&76&34&9,021\\
17.&Ballum&. . . . . . .&44&1&51,040
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{r l l r r r}
\multicolumn{6}{c}{Triangle 128.}\\[5pt]
18.&Leeuwarden&. . .&72&6&32,043\\
19.&Drachten&. . . . . .&46&53&27,163\\
20.&Dockum&. . . . . .&61&0&4,494
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{r l l r r r}
\multicolumn{6}{c}{Triangle 131.}\\[5pt]
21.&Dockum&. . . . . .&57&1&55,292\\
22.&Drachten&. . . . . .&83&33&14,515\\
23.&Gröningen&. . . . .&39&24&52,397
\end{tabular}
\end{center}
\SourceLeaf{089}
\begin{center}
\begin{tabular}{r l l r r r}
\multicolumn{6}{c}{Triangle 132.}\\[5pt]
24.&Oosterwolde&. . .&\(81^{0}\)&\(54^{\prime}\)&\(17^{\prime\prime}447\)\\
25.&Gröningen&. . . . .&31&52&46,094\\
26.&Drachten&. . . . .&66&12&57.246
\end{tabular}
\end{center}

An examination of the connections among these triangles shows that among the 27 angles whose approximate values have become known through observation there are 13 conditional equations: namely, two of the first kind, nine of the second, and two of the third. It is unnecessary to write all these equations here in their finite form, since the calculations require only the quantities denoted in the general theory by \(\mathfrak A,a,a^{\prime},a^{\prime\prime}\), etc., \(\mathfrak B,b,b^{\prime},b^{\prime\prime}\), etc. We therefore write at once, in their place, the equations designated above by (13), which exhibit those quantities; instead of the symbols \(\varepsilon,\varepsilon^{\prime},\varepsilon^{\prime\prime}\), etc., we shall simply write \((0),(1).\ (2)\), etc.

In this way, the following equations correspond to the two conditional equations of the first kind:
\[
\begin{aligned}
(1)+(5)+(8)+(15)+(18)&=-2^{\prime\prime}197\\
(7)+(11)+(12)+(19)+(22)+(26)&=-0^{\prime\prime}436
\end{aligned}
\]

We next find the spheroidal excesses of the nine triangles to be: \(1^{\prime\prime}749;\allowbreak1^{\prime\prime}147;\allowbreak1^{\prime\prime}243;\allowbreak1^{\prime\prime}698;\allowbreak0^{\prime\prime}873;\allowbreak1^{\prime\prime}167;\allowbreak1^{\prime\prime}104;\allowbreak2^{\prime\prime}161;\allowbreak1^{\prime\prime}403\). Thus the first conditional equation of the second kind is the following\footnote{. In this example we prefer to express the indices with Arabic numerals.}: \(v^{(0)}+v^{(1)}+v^{(2)}-180^{0}\,0^{\prime}\,1^{\prime\prime}749=0\), and the others are obtained in the same way; hence we have the following nine equations:
\[
\begin{aligned}
(0)+(1)+(2)&=-3^{\prime\prime}958\\
(3)+(4)+(5)&=+0{,}722\\
(6)+(7)+(8)&=-0{,}753\\
(9)+(10)+(11)&=+2{,}355\\
(12)+(13)+(14)&=-1{,}201\\
(15)+(16)+(17)&=-0{,}461\\
(18)+(19)+(20)&=+2{,}596\\
(21)+(22)+(23)&=+0{,}043\\
(24)+(25)+(26)&=-0{,}616
\end{aligned}
\]
The conditional equations of the third kind are more conveniently presented in logarithmic form; the first is therefore
\SourceLeaf{090}
\[
\begin{aligned}
&\log\sin(v^{(0)}-0^{\prime\prime}583)-\log\sin(v^{(2)}-0^{\prime\prime}583)\\
&\quad-\log\sin(v^{(3)}-0^{\prime\prime}382)+\log\sin(v^{(4)}-0^{\prime\prime}382)\\
&\quad-\log\sin(v^{(6)}-0^{\prime\prime}414)+\log\sin(v^{(7)}-0^{\prime\prime}414)\\
&\quad-\log\sin(v^{(16)}-0^{\prime\prime}389)+\log\sin(v^{(17)}-0^{\prime\prime}389)\\
&\quad-\log\sin(v^{(19)}-0^{\prime\prime}368)+\log\sin(v^{(20)}-0^{\prime\prime}368)=0
\end{aligned}
\]
It seems unnecessary to write the other one in finite form. The following equations correspond to these two equations; each coefficient refers to the seventh figure of the Briggsian logarithms:
\[
\begin{aligned}
&17{,}068(0)-20{,}174(2)-16{,}993(3)+7{,}328(4)\\
&\quad-17{,}976(6)+22{,}672(7)-5{,}028(16)+21{,}780(17)\\
&\quad-19{,}710(19)+11{,}671(20)=-371\\[5pt]
&17{,}976(6)-0{,}880(8)-20{,}617(9)+8{,}564(10)\\
&\quad-19{,}082(13)+4{,}375(14)+6{,}798(18)-11{,}671(20)\\
&\quad+13{,}657(21)-25{,}620(23)-2{,}995(24)+33{,}854(25)=+370
\end{aligned}
\]

Since no reason has been indicated for assigning unequal weights to the observations, we shall set \(p^{(0)}=p^{(1)}=p^{(2)}\text{etc.}=1\). Denoting the correlates of the conditional equations, in the order in which we have presented the corresponding equations, by \(A,\allowbreak B,\allowbreak C,\allowbreak D,\allowbreak E,\allowbreak F,\allowbreak G,\allowbreak H,\allowbreak I,\allowbreak K,\allowbreak L,\allowbreak M,\allowbreak N\), the following equations result for determining them:
\[
\begin{aligned}
-2^{\prime\prime}197&=5A+C+D+E+H+I+5{,}917N\\
-0{,}436&=6B+E+F+G+I+K+L+2{,}962M\\
-3{,}958&=A+3C-3{,}106M\\
+0{,}722&=A+3D-9{,}665M\\
-0{,}753&=A+B+3E+4{,}696M+17{,}096N\\
+2{,}355&=B+3F-12{,}053N\\
-1{,}201&=B+3G-14{,}707N\\
-0{,}461&=A+3H+16{,}752M\\
+2{,}596&=A+B+3I-8{,}039M-4{,}874N\\
+0{,}043&=B+3K-11{,}963N\\
-0{,}616&=B+3L+30{,}859N\\
-371&=+2{,}962B-3{,}106C-9{,}665D+4{,}696E\\
&\quad+16{,}752H-8{,}039I+2902{,}27M-459{,}33N\\
+370&=+5{,}917A+17{,}096E-12{,}053F-14{,}707G\\
&\quad-4{,}874I-11{,}963K+30{,}859L-459{,}33M+3385{,}96N
\end{aligned}
\]
\SourceLeaf{091}

By elimination we obtain:
\[
\begin{array}{r@{\;}c@{\;}l|r@{\;}c@{\;}l}
A&=&-0{,}598&H&=&+0{,}659\\
B&=&-0{,}255&I&=&+1{,}050\\
C&=&-1{,}234&K&=&+0{,}577\\
D&=&+0{,}086&L&=&-1{,}351\\
E&=&-0{,}477&M&=&-0{,}109792\\
F&=&+1{,}351&N&=&+0{,}119681\\
G&=&+0{,}271&&&
\end{array}
\]
Finally, the most probable errors are given by the formulas
\[
\begin{aligned}
(0)&=C+17{,}068M\\
(1)&=A+C\\
(2)&=C-20{,}174M\\
(3)&=D-16{,}993M
\end{aligned}
\]
etc., whence we obtain the following numerical values; for comparison, we append, with their signs changed, the corrections applied by the distinguished \textsc{de Krayenhof} to the observations:
\[
\begin{array}{r@{\;}c@{\;}r|r||r@{\;}c@{\;}r|r}
&&&\text{\textsc{de Kr.}}&&&&\text{\textsc{de Kr.}}\\[4pt]
(0)&=&-3^{\prime\prime}108&-2^{\prime\prime}090&(14)&=&+0^{\prime\prime}795&+2^{\prime\prime}400\\
(1)&=&-1{,}832&+0{,}116&(15)&=&+0{,}061&+1{,}273\\
(2)&=&+0{,}981&-1{,}982&(16)&=&+1{,}211&+5{,}945\\
(3)&=&+1{,}952&+1{,}722&(17)&=&-1{,}732&-7{,}674\\
(4)&=&-0.719&+2{,}848&(18)&=&+1{,}265&+1{,}876\\
(5)&=&-0{,}512&-3{,}848&(19)&=&+2{,}959&+6{,}251\\
(6)&=&+3{,}648&-0{,}137&(20)&=&-1{,}628&-5{,}530\\
(7)&=&-3{,}221&+1{,}000&(21)&=&+2{,}211&+3{,}486\\
(8)&=&-1{,}180&-1{,}614&(22)&=&+0{,}322&-3{,}454\\
(9)&=&-1{,}116&0&(23)&=&-2{,}489&0\\
(10)&=&+2{,}376&+5.928&(24)&=&-1{,}709&+0{,}400\\
(11)&=&+1{,}096&-3{,}570&(25)&=&+2{,}701&+2.054\\
(12)&=&+0{,}016&+2{,}414&(26)&=&-1{,}606&-3{,}077\\
(13)&=&-2{,}013&-6{,}014&&&&
\end{array}
\]
\SourceLeaf{092}

{\rightskip=0pt plus 1em The sum of the squares of our adjustments is found to be \(=97{,}8845\). Hence the mean error, insofar as it can be inferred from the 27 observed angles, is\par}
\[
=\BareRoot{\frac{97{,}8845}{13}}=2^{\prime\prime}7440
\]

The sum of the squares of the changes that the distinguished \textsc{de Krayenhof} himself applied to the observed angles is found to be \(=341{,}4201\).

\Article{24}
The triangles among five points of the Hanover triangulation—Falkenberg, Breithorn, Hauselberg, Wulfsode, and Wilsede—will furnish a second example. The directions were observed\footnote{The reference directions to which the individual directions are referred are here regarded as arbitrary, although in fact they coincide with the meridian lines of the stations. The observations will be published in full later; for the present, the figure is found in \textit{Astronomische Nachrichten}, Vol. I, p. 441.}:
\begin{center}
\begin{tabular}{r l l r r r}
\multicolumn{6}{c}{At station \textit{Falkenberg}}\\[5pt]
0.&Wilsede&. . . . .&\(187^{0}\)&\(47^{\prime}\)&\(30^{\prime\prime}311\)\\
1.&Wulfsode&. . . .&225&9&39,676\\
2.&Hauselberg&. . .&266&13&56,239\\
3.&Breithorn&. . . .&274&14&43,634
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{r l l r r r}
\multicolumn{6}{c}{At station \textit{Breithorn}}\\[5pt]
4.&Falkenberg&. . .&94&33&40,755\\
5.&Hauselberg&. . .&122&51&23,054\\
6.&Wilsede&. . . . .&150&18&35,100
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{r l l r r r}
\multicolumn{6}{c}{At station \textit{Hauselberg}}\\[5pt]
7.&Falkenberg&. . .&86&29&6,872\\
8.&Wilsede&. . . . .&154&37&9,624\\
9.&Wulfsode&. . . .&189&2&56,376\\
10.&Breithorn&. . . .&302&47&37,732
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{r l l r r r}
\multicolumn{6}{c}{At station \textit{Wulfsode}}\\[5pt]
11.&Hauselberg&. . .&9&5&36,593\\
12.&Falkenberg&. . .&45&27&33,556\\
13.&Wilsede&. . . . .&118&44&13,159
\end{tabular}
\end{center}
\SourceLeaf{093}
\begin{center}
\begin{tabular}{r l l r r r}
\multicolumn{6}{c}{At station \textit{Wilsede}}\\[5pt]
14.&Falkenberg&. . .&\(7^{0}\)&\(51^{\prime}\)&\(1^{\prime\prime}027\)\\
15.&Wulfsode&. . . .&298&29&49,519\\
16.&Breithorn&. . . .&330&3&7,392\\
17.&Hauselberg&. . .&334&25&26,746
\end{tabular}
\end{center}

These observations allow seven triangles to be formed.
\begin{center}
\begin{tabular}{l l r r r}
\multicolumn{5}{c}{Triangle I.}\\[5pt]
Falkenberg&. . . . . .&\(8^{0}\)&\(0^{\prime}\)&\(47^{\prime\prime}395\)\\
Breithorn&. . . . . . .&28&17&42,299\\
Hauselberg&. . . . . .&143&41&29,140
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{l l r r r}
\multicolumn{5}{c}{Triangle II.}\\[5pt]
Falkenberg&. . . . . .&86&27&13,323\\
Breithorn&. . . . . . .&55&44&54,345\\
Wilsede&. . . . . . . .&37&47&53.635
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{l l r r r}
\multicolumn{5}{c}{Triangle III.}\\[5pt]
Falkenberg&. . . . . .&41&4&16,563\\
Hauselberg&. . . . . .&102&33&49,504\\
Wulfsode&. . . . . . .&36&21&56,963
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{l l r r r}
\multicolumn{5}{c}{Triangle IV.}\\[5pt]
Falkenberg&. . . . . .&78&26&25,928\\
Hauselberg&. . . . . .&68&8&2,752\\
Wilsede&. . . . . . . .&35&25&34,281
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{l l r r r}
\multicolumn{5}{c}{Triangle V.}\\[5pt]
Falkenberg&. . . . . .&37&22&9,365\\
Wulfsode&. . . . . . .&73&16&39,603\\
Wilsede&. . . . . . . .&69&21&11,508
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{l l r r r}
\multicolumn{5}{c}{Triangle VI.}\\[5pt]
Breithorn&. . . . . . .&27&27&12,046\\
Hauselberg&. . . . \hspace{.5em} .&148&10&28,108\\
Wilsede&. . . . . . . .&4&22&19,354
\end{tabular}
\end{center}
\SourceLeaf{094}
\begin{center}
\begin{tabular}{l l r r r}
\multicolumn{5}{c}{Triangle VII.}\\[5pt]
Hauselberg&. . . . . .&\(34^{0}\)&\(25^{\prime}\)&\(46^{\prime\prime}752\)\\
Wulfsode&. . . . . . .&109&38&36,566\\
Wilsede&. . . . . . . .&35&55&37,227
\end{tabular}
\end{center}

There will therefore be seven conditional equations of the second kind (equations of the first kind are evidently absent). To derive them, we must first compute the spheroidal excesses of the seven triangles. For this purpose, the absolute magnitude of at least one side must be known: the side between Wilsede and Wulfsode is 22377,94 metres. The spheroidal excesses of triangles I, II, III, IV, V, VI, and VII are therefore, in order: I\(.\,.\,.\;0^{\prime\prime}202\); II\(.\,.\,.\;2^{\prime\prime}442\); III\(.\,.\,.\;1^{\prime\prime}257\); IV\(.\,.\,.\;1^{\prime\prime}919\); V\(.\,.\,.\;1^{\prime\prime}957\); VI\(.\,.\,.\;0^{\prime\prime}321\); VII\(.\,.\,.\;1^{\prime\prime}295\).

Now, if the directions are denoted by \(v^{(0)},v^{(1)},v^{(2)},v^{(3)}\) etc., in the order given above and distinguished by the indices, the angles of triangle I are
\[
v^{(3)}-v^{(2)},\quad v^{(5)}-v^{(4)},\quad 360^{0}+v^{(7)}-v^{(10)}
\]
and hence the first conditional equation is
\[
-v^{(2)}+v^{(3)}-v^{(4)}+v^{(5)}+v^{(7)}-v^{(10)}+179^{0}\,59^{\prime}\,59^{\prime\prime}798=0
\]
The other six triangles likewise furnish further equations. A little attention, however, shows that these seven equations are not independent: the second is identical with the sum of the first, fourth, and sixth, and the sum of the third and fifth is identical with the sum of the fourth and seventh. We shall therefore omit the second and fifth. In place of the remaining conditional equations in finite form, we write the corresponding equations from system (13), using (0), (1), (2), etc. for the symbols \(\varepsilon,\varepsilon^{\prime}\), etc.:
\[
\begin{aligned}
-1^{\prime\prime}368&=-(2)+(3)-(4)+(5)+(7)-(10)\\
+1{,}773&=-(1)+(2)-(7)+(9)-(11)+(12)\\
+1{,}042&=-(0)+(2)-(7)+(8)+(14)-(17)\\
-0{,}813&=-(5)+(6)-(8)+(10)-(16)+(17)\\
-0{,}750&=-(8)+(9)-(11)+(13)-(15)+(17)
\end{aligned}
\]

\textit{Eight} conditional equations of the third kind could be obtained from the system of triangles, since triples could be formed both from the four triangles I, II, IV, and VI and from the following
\SourceLeaf{095}
III, IV, V, and VII for this purpose. A little attention nevertheless shows that \textit{two} suffice, one from each group, since the others must already be contained in these and the preceding conditional equations. The sixth conditional equation will therefore be
\[
\begin{aligned}
&\log\sin(v^{(3)}-v^{(2)}-0^{\prime\prime}067)-\log\sin(v^{(5)}-v^{(4)}-0^{\prime\prime}067)\\
&+\log\sin(v^{(14)}-v^{(17)}-0^{\prime\prime}640)-\log\sin(v^{(2)}-v^{(0)}-0^{\prime\prime}640)\\
&+\log\sin(v^{(6)}-v^{(5)}-0^{\prime\prime}107)-\log\sin(v^{(17)}-v^{(16)}-0^{\prime\prime}107)=0
\end{aligned}
\]
and the seventh
\[
\begin{aligned}
&\log\sin(v^{(2)}-v^{(1)}-0^{\prime\prime}419)-\log\sin(v^{(12)}-v^{(11)}-0^{\prime\prime}419)\\
&+\log\sin(v^{(14)}-v^{(17)}-0^{\prime\prime}640)-\log\sin(v^{(2)}-v^{(0)}-0^{\prime\prime}640)\\
&+\log\sin(v^{(13)}-v^{(11)}-0^{\prime\prime}432)-\log\sin(v^{(17)}-v^{(15)}-0^{\prime\prime}432)=0
\end{aligned}
\]
with the corresponding equations from system (13) being
\[
\begin{aligned}
+25={}&+4{,}31(0)-153{,}88(2)+149{,}57(3)+39{,}11(4)-79{,}64(5)\\
&+40{,}53(6)+31{,}90(14)+275{,}39(16)-307{,}29(17)\\
-3={}&+4{,}31(0)-24{,}16(1)+19{,}85(2)+36{,}11(11)-28{,}59(12)\\
&-7{,}52(13)+31{,}90(14)+29{,}06(15)-60{,}96(17)
\end{aligned}
\]

If we now assign the same degree of certainty to each direction, setting \(p^{(0)}=p^{(1)}=p^{(2)}\ \text{etc.}=1\), and denote by \(A,B,C,D,E,F,G\) the correlates of the seven conditional equations in the order followed here, their determination is to be obtained from the following equations:
\[
\begin{aligned}
-1{,}368={}&+6A-2B-2C-2D+184{,}72F-19{,}85G\\
+1{,}773={}&-2A+6B+2C+2E-153{,}88F-20{,}69G\\
+1{,}042={}&-2A+2B+6C-2D-2E+181{,}00F+108{,}40G\\
-0{,}813={}&-2A-2C+6D+2E-462{,}51F-60{,}96G\\
-0{,}750={}&+2B-2C+2D+6E-307{,}29F-133{,}65G\\
+25={}&+184{,}72A-153{,}88B+181{,}00C-462{,}51D-307{,}29E\\
&+224868F+16694{,}1G\\
-3={}&-19{,}85A-20{,}69B+108{,}40C-60{,}96D-133{,}65E\\
&+16694{,}1F+8752{,}39G
\end{aligned}
\]

By elimination we deduce
\SourceLeaf{096}
\[
\begin{aligned}
A&=-0{,}225\\
B&=+0{,}344\\
C&=-0{,}088\\
D&=-0{,}171\\
E&=-0{,}323\\
F&=+0{,}000215915\\
G&=-0{,}00547462
\end{aligned}
\]

The most probable errors are now given by the formulas:
\[
\begin{aligned}
(0)&=-C+4{,}31F+4{,}31G\\
(1)&=-B-24{,}16G\\
(2)&=-A+B+C-153{,}88F+19{,}85G
\end{aligned}
\]
etc., from which the numerical values follow
\[
\begin{array}{r@{\;}l@{\qquad}|@{\qquad}r@{\;}l}
(0)=&+0^{\prime\prime}065&(9)=&+0^{\prime\prime}021\\
(1)=&-0{,}212&(10)=&+0{,}054\\
(2)=&+0{,}339&(11)=&-0{,}219\\
(3)=&-0{,}193&(12)=&+0{,}501\\
(4)=&+0{,}233&(13)=&-0{,}282\\
(5)=&-0{,}071&(14)=&-0{,}256\\
(6)=&-0{,}162&(15)=&+0{,}164\\
(7)=&-0{,}481&(16)=&+0{,}230\\
(8)=&+0{,}406&(17)=&-0{,}139
\end{array}
\]

The sum of the squares of these errors is found to be \(=1{,}2288\); hence the mean error of one direction, insofar as it can be inferred from the 18 observed directions, is
\[
=\BareRoot{\frac{1{,}2288}{7}}=0^{\prime\prime}4190
\]

\Article{25}
To illustrate the other part of our theory as well by an example, we investigate the precision with which the side Falkenberg–Breithorn is determined from the side Wilsede–Wulfsode with the aid of adjusted observations. The function \(u\) by which the former is expressed in this case is
\SourceLeaf{097}
\[
u=22877^{\mathrm m}94\times\frac{\sin(v^{(13)}-v^{(12)}-0^{\prime\prime}652).\sin(v^{(14)}-v^{(16)}-0^{\prime\prime}814)}{\sin(v^{(1)}-v^{(0)}-0^{\prime\prime}652).\sin(v^{(6)}-v^{(4)}-0^{\prime\prime}814)}
\]

Its value, obtained from the corrected values of the directions \(v^{(0)},v^{(1)}\) etc., is
\[
=26766^{\mathrm m}68
\]

Differentiating that expression gives the following, if the differentials \(\mathrm dv^{(0)},\allowbreak\mathrm dv^{(1)}\) etc. are taken to be expressed in seconds of arc:
\[
\begin{aligned}
\mathrm du={}&0^{\mathrm m}16991(\mathrm dv^{(0)}-\mathrm dv^{(1)})+0^{\mathrm m}08836(\mathrm dv^{(4)}-\mathrm dv^{(6)})\\
&-0^{\mathrm m}03899(\mathrm dv^{(12)}-\mathrm dv^{(13)})+0^{\mathrm m}16731(\mathrm dv^{(14)}-\mathrm dv^{(16)})
\end{aligned}
\]

From this we further find
\[
\begin{aligned}\relax
[al]&=-0{,}08836\\
[bl]&=+0{,}13092\\
[cl]&=-0{,}00260\\
[dl]&=+0{,}07895\\
[el]&=+0{,}03899\\
[fl]&=-40{,}1315\\
[gl]&=+10{,}9957\\
[ll]&=+0{,}13238
\end{aligned}
\]

Finally, by the methods given above, taking the metre as the unit of linear dimensions, we find
\[
\frac1P=0{,}08329,\quad\text{or}\quad P=12{,}006
\]
whence the mean error to be expected in the value of the side Falkenberg–Breithorn is \(=0{,}2886m\) metres (where \(m\) is the mean error to be expected in the observed directions, expressed in seconds of arc); accordingly, if we adopt the value of \(m\) derived above,
\[
=0^{\mathrm m}1209
\]

Moreover, inspection of the system of triangles readily shows that the point Hauselberg could have been omitted from it altogether, while the connection between the sides Wilsede–Wulfsode and Falkenberg–Breithorn remained intact. But it is contrary to sound method to \textit{discard} observations on that account when they relate to the point Hauselberg\SourceLeaf{098}\footnote{Most of these observations had already been made before the point Breithorn was discovered and incorporated into the system.}, since they can certainly contribute to increased precision. To make clearer how much increase in precision results from this, we repeated the calculation, excluding everything that relates to the point Hauselberg; in this way eight of the 18 directions given above are removed, and the most probable errors of the remainder are found as follows:
\[
\begin{array}{r@{\;}l@{\qquad}|@{\qquad}r@{\;}l}
(0)=&+0^{\prime\prime}327&(12)=&+0^{\prime\prime}206\\
(1)=&-0{,}206&(13)=&-0{,}206\\
(3)=&-0{,}121&(14)=&+0{,}327\\
(4)=&+0{,}121&(15)=&+0{,}206\\
(6)=&-0{,}121&(16)=&+0{,}121
\end{array}
\]
The value of the side Falkenberg–Breithorn then comes out to be \(=26766^{\mathrm m}63\), differing little from the value derived above; the calculation of the weight, however, gives
\[
\frac1P=0{,}13082\quad\text{or}\quad P=7{,}644
\]
and hence the mean error to be expected is \(=0{,}36169m\) metres \(=0^{\mathrm m}1515\). It is therefore evident that, through the addition of observations; which relate to the point Hauselberg, the weight of the determination of the side Falkenberg–Breithorn has increased in the ratio of 7,644 to 12,006, or of unity to 1.571.
\par\medskip\begin{center}\rule{.28\textwidth}{.3pt}\end{center}

\clearpage
\fancyhead[L]{\small NOTICES.}
\SourceLeaf{100}
\pdfbookmark[0]{Notices}{en-anzeigen}\hypertarget{en-anzeigen}{}\zlabel{en-anzeigen}
\begin{center}
{\Large\bfseries NOTICES.}\par
\vspace{1.8em}
\rule{.88\textwidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad 26 February 1821.\par
\rule{.88\textwidth}{.3pt}
\end{center}
\pdfbookmark[1]{26 February 1821}{en-anzeige-1821-02-26}

On 15 February, a lecture was submitted to the Royal Society by Councillor \textsc{Gauss}, entitled
\begin{center}
\textit{Theoria Combinationis observationum erroribus minimis obnoxiae, pars prior,}
\end{center}
\noindent and dealing with one of the most important applications of the calculus of probability. No observations concerning the determination of magnitudes in the natural world, however accurately they may be made and however excellent the instruments used, can ever have \textit{absolute} accuracy: they always remain approximations, subject to greater or smaller errors. The errors considered here are not those whose sources are exactly known and whose magnitude can each time be calculated for particular observations; such errors can and should be subtracted from the observed quantities, which is equivalent to their not being present at all. The situation is quite different for errors to be regarded as random, arising from the limited sharpness of the senses, from various unavoidable and irregular imperfections of instruments, and from external disturbances that act irregularly (at least as far as we can tell)—for example, the movement of the atmosphere when looking, or the lack of absolute stability when instruments are set up. These random errors, which
\SourceLeaf{101}
cannot be subjected to calculation, cannot be \textit{removed}; by careful attention and by multiplying the observations, the observer can only \textit{reduce} them. Once the observer has done what is possible, however, it is the geometer's task to assess, by strict mathematical principles, the uncertainty of the observations and of the quantities derived from them by calculation. Most important, wherever quantities connected with the observations can be derived from them by different combinations, the geometer must prescribe the method that leaves the least uncertainty to be feared.

Although random errors as such follow no law, and occur without order—larger in one observation, smaller in another—it is nevertheless certain that, for a specified kind of observation and with the observer and instruments also regarded as fixed, the errors arising from each simple source of error are not merely confined within certain limits: every possible error between those limits also has its own relative probability, so that errors of different sizes are expected more or less often according to their magnitude. Anyone with an exact and complete understanding of the nature of such a source of error would be able to determine these limits and the relation between the probability of each error and its magnitude, in much the same way that, once the rules of a game of chance are known, one can calculate the limits of possible gains and losses and their relative probabilities. The same holds for the total error arising from the combined action of the simple sources of error. These ideas are not confined to direct observations; they also apply to indirect determinations of magnitudes derived from observations. In practice, of course, we will almost always lack the means to specify \textit{a priori} the law governing the probabilities of errors.

How we are to assess, in general, the inadmissibility of a particular kind of observation depends in part on our discretion. We may take only the magnitude of the greatest possible errors as our measure, or also take account of the greater or lesser probability of each possible error. The latter seems more appropriate. This consideration, however, can be brought to bear in many ways
\SourceLeaf{102}
on the matter. Calculators have hitherto used the so-called probable (not \textit{most probable}) error as their measure: it is the error beyond which all possible errors together have just as much probability as all those on this side of it. For this purpose, however, it will be \textit{far more advantageous} to use the \textit{mean} error instead of the probable error, provided that this still-indeterminate notion is defined in the right way. Assign each error a moment depending on its magnitude; multiply the moment of each possible error by its probability and add the products. The error whose moment equals this aggregate must then be regarded as the mean error. Which function of the magnitude of the error we choose for its moment remains, in turn, a matter of our \textit{discretion}, provided that the function is always positive and is greater for larger errors than for smaller ones. The author chose the simplest such function, namely the square; this choice also has several other highly important advantages that no other choice has. Otherwise, any other power with an even exponent could be used; the larger the exponent, the closer one would come to the principle in which only the greatest errors serve as the measure of accuracy. Against the way in which a great geometer defined the mean error—equating the moments of errors to the errors themselves when positive, and using their opposites when negative—it may be observed that this conflicts with mathematical continuity, is no less arbitrary than any other choice, and gives results that are far less simple and satisfactory. It also seems more natural in itself for the moment of errors to grow more strongly than the errors themselves, since one would surely rather tolerate the simple error twice than the double error once.

These explanations had to be given first if anything at all was to be said here about the contents of the investigation, of which the present treatise forms the first part.

When the quantities whose values are found by observation are related in a known way to an equal number of unknown quantities, the values of the unknown quantities\SourceLeaf{103} can, generally speaking, be derived from the observations by calculation. Those values, of course, will be only approximately correct, insofar as the observations were; the calculus of probability has nothing to do here except assess the uncertainty of those determinations, taking the uncertainty of the observations as given. If there are more unknown quantities than observations, the unknowns cannot be determined from the observations at all. But if there are fewer unknown quantities than observations, the problem is overdetermined: infinitely many combinations are then possible for deriving the unknown quantities from the observations. These combinations would all have to yield the same results if the observations were absolutely accurate, but under the circumstances they yield results that differ more or less from one another. Choosing, from this infinitely varied set of combinations, the most suitable one—that is, the one for which the uncertainty of the results is as small as possible—is unquestionably one of the most important problems in applying mathematics to the natural sciences.

The author of the present treatise, who first investigated this problem in 1797 on the principles of the calculus of probability, soon found that it was impossible to determine the \textit{most probable} values of the unknown quantities unless the function representing the probability of errors was known. If it is not known, nothing remains but to assume such a function hypothetically. It seemed most natural to him first to take the reverse course and seek the function that must be assumed if it is to yield, in the simplest of all cases, a rule generally recognized as good: namely, that the arithmetic mean of several values found by observations of equal reliability for one and the same unknown quantity must be regarded as the most probable. It followed that the probability of an error \(x\) must be assumed proportional to an exponential quantity of the form \(e^{-hhxx}\), and that the very method to which he had already been led a few years earlier by other considerations then became generally necessary. He later had occasion to use this method almost daily, especially from 1801 onward, in all kinds of astronomical calculations; \textsc{Legendre} had meanwhile also arrived at it.
\SourceLeaf{104}
This method is now in general use under the name method of least squares; its justification by the calculus of probability, as well as the determination of the accuracy of the results themselves and other related investigations, is developed in detail in the \textit{Theoria Motus Corporum Coelestium}.

The Marquis \textsc{Delaplace}, who later considered this subject from a new point of view—not by seeking the most probable values of the unknown quantities, but by seeking the most suitable combination of the observations—found the remarkable result that, when the number of observations is regarded as infinitely large, the method of least squares is always the most suitable combination, independently of the function expressing the probability of errors.

It can be seen from this that both grounds for the method still leave something to be desired. The first depends entirely on the hypothetical form of the probability of errors; if that form is rejected, the values of the unknown quantities found by the method of least squares are no longer the most probable, just as the arithmetic means in the simplest case mentioned above are no longer so. The second ground leaves us completely in the dark about what is to be done with a moderate number of observations. In that case, the method of least squares no longer has the standing of a law prescribed by the calculus of probability; it recommends itself only through the simplicity of the operations involved.

In the present treatise, the author has taken up this investigation anew, starting from a point of view similar to \textsc{Delaplace}'s but defining the mean error to be feared in a different way, which seems to him more natural in itself. He hopes that friends of mathematics will be pleased to see that, on the new foundation given here, the method of least squares appears in general as the most suitable combination of observations—not approximately, but with mathematical exactness—whatever function may describe the probability of errors and whether the number of observations be large or small.

Many other remarkable investiga\-\SourceLeaf{105}tions are closely connected with the main subject, but their scope compelled the author to reserve the development of most of them for a future second lecture. Of those already included in this first part, allow us to state only one result here. If the function expressing the relative probability of each individual error is unknown, then naturally it is also impossible to determine the probability that an error falls between given limits. Nevertheless, provided that larger errors always have a smaller (at least, not a greater) probability than smaller ones, the probability that the error falls between the limits \(-x\) and \(+x\) must necessarily be greater (at least, not smaller) than \(\frac{x}{m}\surd\frac13\), when \(x\) is less than \(m\surd\frac34\), and not less than \(1-\frac{4mm}{9xx}\), when \(x\) is greater than \(m\surd\frac34\), where \(m\) denotes the mean error to be feared in the observations. For \(x=m\surd\frac34\), the two expressions, as one sees, coincide.
\par\bigskip\centerline{\rule{.88\textwidth}{.3pt}}

\Needspace{24\baselineskip}
\par\bigskip
\begin{center}
\rule{.88\textwidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad 24 February 1823.\par
\rule{.88\textwidth}{.3pt}
\end{center}
\pdfbookmark[1]{24 February 1823}{en-anzeige-1823-02-24}

A lecture presented to the Royal Society on 2 February by Councillor \textsc{Gauss}, entitled
\begin{center}
\textit{Theoria combinationis observationum erroribus minimis obnoxiae, pars posterior,}
\end{center}
\noindent is immediately connected with an earlier one, reviewed in these pages [26 February 1821]. We need only briefly recall that its purpose was to establish a new foundation for the so-called method of least squares. On this foundation the method appears as the most suitable way of combining observations, not approximately but with mathematical exactness; not only in the restricted case of a very large number of observations, and not depending on a hypothetical law for the probability of observational errors, but in complete generality. The present second part of the investigation now develops this doctrine further in a series of propositions and problems closely connected with it. It would not suit the arrange\SourceLeaf{106}%
ment of these pages to follow these investigations here step by step; nor is that necessary, since the treatise itself is already in press. We shall therefore confine ourselves to mentioning the subjects of some investigations that can more readily be isolated.

The values of the unknown quantities that accord with the method of least squares, and which may be called the \textit{safest values}, are found by means of a determinate elimination; the weights to be assigned to these determinations are found by an indeterminate elimination, as is already known from the \textit{Theoria motus Corporum Coelestium}. Here it is proved \textit{a priori}, in a new way, that under the assumptions in force this elimination is always possible. A remarkable symmetry among the coefficients arising in the indeterminate elimination is also demonstrated.

Although these elimination operations are, in general, easy and clear to survey, it cannot be denied that their actual numerical execution becomes burdensome when there is a considerable number of unknown quantities. As for the \textit{determinate} elimination, which suffices to find the safest values of the unknown quantities, the author has already indicated a procedure that shortens the actual calculation as much as the nature of the subject permits, in the \textit{Theoria Motus Corporum Coelestium}, and has developed it in detail in a paper in the first volume of the \textit{Commentt. Rec. Soc. R. Gott.}, entitled \textit{Disquisitio de elementis ellipticis Palladis}. This procedure also has the advantage that the weight of the determination of the one unknown quantity treated as the last in the calculation follows automatically. Since the order of the unknown quantities is entirely arbitrary, and any one of them may therefore be treated as last, this procedure suffices in every case where the weight is required for only one of the unknown quantities; the burdensome indeterminate elimination is then avoided.

The practice, which has since become so widespread among computational astronomers, of applying the method of least squares to difficult astronomical calculations—for example, to the complete determination of cometary orbits, where the number of unknown quantities rises to six—has, however, made keenly felt the need for finding the weights of the safest values of \textit{all} the unknown quantities \SourceLeaf{107}%
in a more convenient way than by indeterminate elimination.
Since the efforts of some geometers\footnote{For example, those of \textsc{Plana}. See \textit{Zeitschrift für Astronomie und verwandte Wissenschaften}, vol. 6, p. 258.} had not succeeded, the only recourse had been to carry out the algorithm mentioned above as many times as there were unknown quantities, changing their order each time and assigning each of them the last place once. It seems to us, however, that, compared with indeterminate elimination, this artless procedure gains nothing in brevity of calculation. The author has therefore made this important subject the object of a separate investigation and communicated a new algorithm for determining the weights of the values of \textit{all} the unknown quantities, which seems to possess all the flexibility and brevity that the nature of the subject can permit.

The safest value of a quantity that is a given function of the unknown quantities in the problem is found by substituting for the latter their safest values obtained by the method of least squares. A problem not hitherto treated, however, is how to find the weight to be assigned to that determination. The solution given here deserves all the more attention from computational astronomers, since it turns out that several of them have previously proceeded incorrectly in this matter.

As is well known, the sum of the squares of the differences between the quantities directly observed and those values obtained for them, as functions of the unknown quantities, by substituting the safest values for the latter, forms an absolute minimum. (If the observations have unequal reliability, each square must first be multiplied by its respective weight before the sum is taken.) Hence, as soon as one of the unknown quantities is assigned a value different from its safest value, a similar aggregate will always be larger than that minimum, whatever values may be assigned to the other unknown quantities. But the other unknown quantities can be determined in only one way so that the increase in the aggregate is as small as possible, or so that the aggregate itself becomes a relative minimum. The investigation carried out here by the au\SourceLeaf{108}%
thor leads to some interesting truths that shed still broader light on the whole doctrine.
It sometimes happens that only after an extensive calculation on a series of observations has been completed in every part does one learn of a new observation that one would like to include as well. In many cases it may be desirable not to have to begin the entire elimination process again from the start, but to be able to determine the modification caused by adding the new observation to the safest values and their weights. The author has therefore treated this problem separately, as well as the related problem in which one finds reason, after the fact, to assign a different weight from the one originally given to an observation already used, and wishes to obtain the changes in the final results without repeating the calculation from the beginning.

In a separate paper in the \textit{Zeitschrift für Astronomie und verwandte Wissenschaften} [March and April 1816], the author showed how the \textit{probable} error of a class of observations—the measure of their uncertainty used until now—can be found approximately from a sufficient number of actual observational errors. This procedure, like the use of probable error in general, depends, and had to depend, on the hypothetical form of the probability assigned to individual errors. The first part of the present treatise does show how, from the same data, the mean error of the observations—a suitable measure of their inaccuracy—can be found approximately. Yet the difficulty remains that, with full precision, one can seldom or almost never know the true magnitude of a set of actual observational errors. In practice, people have therefore always used the differences between what the observations yielded and the results of calculation based on the safest values of the unknown quantities on which the observations depend, as found by the method of least squares. But since one is not entitled to regard the safest values as the true values themselves, it is easy to see that this procedure must always make both the probable error and the mean error \textit{too small}, and therefore assign greater accuracy to the observations and the results de\SourceLeaf{109}%
rived from them than they really possess. Of course, in the case where the number of observations is many times greater than the number of unknown quantities, this inaccuracy is of little consequence. Yet the dignity of science requires, on the one hand, that we see fully and precisely how much error we risk making in this way; on the other, results of calculation have in fact often been presented in important cases by that defective procedure, where the stated assumption did not hold. The author has therefore made this subject the object of a separate investigation, which has led to a very remarkable and extremely simple result. To convert the mean error found by the indicated defective procedure into the correct one, it need only be multiplied by
\[
\surd\frac{\pi-\rho}{\pi}
\]
where \(\pi\) denotes the number of observations and \(\rho\) the number of unknown quantities.

The final investigation concerns the determination of the degree of accuracy to be assigned to this determination of the mean error itself; its results must, however, be read in the treatise itself.
\par\bigskip
\begin{center}
\rule{.88\textwidth}{.3pt}\par
\end{center}

\Needspace{24\baselineskip}
\par\bigskip
\begin{center}
\rule{.88\textwidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad 25 September 1826.\par
\rule{.88\textwidth}{.3pt}
\end{center}
\pdfbookmark[1]{25 September 1826}{en-anzeige-1826-09-25}

On 16 September Councillor \textsc{Gauss} presented to the Royal Society a lecture entitled:
\begin{center}
\textit{Supplementum Theoriae combinationis observationum erroribus minimis obnoxiae.}
\end{center}
\noindent In all earlier works on applying the calculus of probability to the most suitable use of observations, and particularly in the treatment of this subject in the fifth volume of the \textit{Commentationes recentiores}, the form of the main problem rests on a definite assumption that is indeed suited to most cases encountered in practice. This assumption is that the ob\SourceLeaf{110}%
served quantities depend in a known way on certain unknown quantities (elements), that is, that they are known functions of these elements. For the problem to belong to this class at all, the number of these elements must be smaller than the number of observed quantities, so that the latter are themselves dependent on one another.

Nevertheless, the assumed condition is not directly met in many cases: the observed quantities are not yet given as known functions of certain unknown elements, and it is not immediately apparent how to put them in that form. Instead, their mutual dependence—which must, of course, be given in some way—is expressed by certain equations of condition, which, by the nature of the matter, the true values of those quantities must satisfy exactly. On closer examination one soon sees that this case is not essentially different from the other, but differs only in form, and in theory can indeed readily be reduced to it. In application, however, this is often an unnatural detour that leads to calculations far more troublesome than a solution of its own, specially suited to the original form of the problem. The present treatise is devoted to such a solution. The solution of the problem, which the treatise gives as a self-contained whole independent of the earlier treatise, is itself so flexible that in some cases it may even be advantageous to use it where the assumption underlying the older method already holds.

The main problem now takes the following form. If another quantity depends in some way on the quantities \(v,\,v^{\prime},\,v^{\prime\prime}\), and so on, among which a relation holds that is given by one or more equations of condition—for example, if it can be expressed by the function \(u\)—then it can equally be determined in infinitely many other ways from those quantities, or expressed by infinitely many other functions in place of \(u\). Naturally, all these functions give the same results when the true values of \(v,\,v^{\prime},\,v^{\prime\prime}\), and so on, which satisfy all the equations of condition, are substituted. But if one has only approximate values of \(v,\,v^{\prime},\,v^{\prime\prime}\), and so on, as observations of limited accuracy can always provide, then \SourceLeaf{111}%
the quantities derived from them cannot claim absolute correctness either. Generally speaking, the different functions used for \(u\) will give unequal results, but, more importantly, results of unequal reliability. The problem is to select, from the infinite variety of functions by which the unknown quantity can be expressed, the one whose result is liable to the smallest possible unreliability.

The treatise in fact gives \textit{two} solutions to this problem. The first reaches the goal by the shortest route when only one unknown quantity, depending on the observations in a prescribed way, is actually to be derived. But closer consideration of this solution also leads to the remarkable theorem that the very same value for the unknown quantity as follows from the most suitable combination of the observations is obtained if one first makes certain changes in the observations, calculated according to specified rules, and then substitutes them into any arbitrary function expressing the unknown quantity. Besides satisfying all the equations of condition, these changes have the property that, among all conceivable systems that do so, the sum of their squares (assuming the observations to be equally reliable) is as small as possible. Thus a new foundation is obtained for the method of least squares, and this \textit{adjustment} of the observations, wholly independent of the function \(u\), furnishes a second solution that has a great advantage over the first when more than one unknown quantity is to be derived from the observations in the most suitable way: the observations are thereby prepared in advance for \textit{any} use to be made of them. This second solution still required special instructions for determining the degree of accuracy achieved in each individual application. The treatise contains complete instructions for all this, made as simple as possible; naturally, they cannot be excerpted here. Nor can we go into the details here of the further investigations carried out after the development of the main problems, although they are closely connected with the subject. We mention only one remarkable theorem: \SourceLeaf{112}%
the rules for the complete adjustment of the observations always give the same result whether applied to the original observations themselves or to observations that have already been \textit{incompletely} adjusted for the time being, provided that this concept is understood in the more precise sense defined in the treatise. As a special case, this includes the situation in which the observations have already undergone an adjustment carried out according to the rules but taking account of only part of the equations of condition.

The final part of the treatise consists of a couple of carefully worked examples of the method’s application, drawn in part from the geodetic measurements of General von \textsc{Krayenhoff} and in part from the triangulation carried out by the author himself in the Kingdom of Hanover. They can serve both to explain this theory’s application further and to shed more light generally on circumstances relating to measurements of this kind.

Trigonometric measurements belong especially to the field in which the calculus of probability applies, and particularly to the form of its application developed in the present treatise. Here it is the rule to make more observations than are strictly necessary, so that the measurements provide many mutual checks. Only by using the strict principles of the calculus of probability can one fully obtain the benefit available from this circumstance and give the results the greatest accuracy of which they are capable. These principles also provide the means to determine the accuracy of the measurements themselves and the admissibility of the results based on them. Finally, they make it possible to select the most suitable arrangement of a system of triangles from several among which one may have a choice. All this can be done according to firm and reliable rules, excluding all arbitrariness. Yet measurements can be judged with confidence and used to the fullest extent only when they are presented in unaltered authenticity and completeness. It would therefore be very desirable for all larger measurements of this kind that claim exceptional accuracy always to be published with all necessary detail. Far too often the opposite occurs, with only the final results for the individual mea\SourceLeaf{113}%
sured angles being communicated. If such final results are formed according to sound principles, by allowing all individual series of observations to contribute except those that certainly contain a wholly inadmissible error, the disadvantage is indeed far less than when one keeps only those series that best fit the nearby checks afforded by the sums of the angles in each triangle and by the sums of the horizontal angles around each point. When this wholly reprehensible procedure is used, whether from ignorance of the true principles of a sound theory or from a secret wish to give the measurements the appearance of greater accuracy, the standard for a fair assessment of the observations and the results to be derived from them is lost. The usual check by angle sums in individual triangles, and at points where the measured angles cover the whole horizon, then seems to prove a measurement accuracy that may in fact be very far from being attained; and if other checks are available, through side ratios in closed polygons or through diagonal directions, these will reveal with certainty the existence of much larger errors. Conversely, when the condition just mentioned holds and the observations are adjusted with respect to the checks without the reliable rules of the calculus of probability, the process must remain a groping in the dark and leads to larger, often much larger, corrections than necessary. This can readily give rise to an \textit{unduly} unfavorable judgment of the measurements. These remarks show the importance both of publishing measurements in sufficient detail and of mathematically combining geodetic measurements on strict principles. But they evidently apply, to a greater or lesser extent, to observations of every kind—astronomical, physical, and so on—that concern quantitative matters, insofar as the variety of circumstances involved affords means of mutual checks.
\par\medskip\centerline{\rule{.3\linewidth}{.3pt}}

\clearpage
\fancyhead[L]{\small DETERMINATION OF THE ACCURACY OF OBSERVATIONS}
\pdfbookmark[0]{Determination of the Accuracy of Observations}{en-genauigkeit}\hypertarget{en-genauigkeit}{}\zlabel{en-genauigkeit}
\SourceLeaf{114}
\begin{center}
\rule{.8\linewidth}{.3pt}\par\smallskip
{\small Zeitschrift für Astronomie, edited by B. von \textsc{Lindenau} and J. G. F. \textsc{Bohnenberger}.\par
Volume I. Issue for March and April 1816.\par}
\smallskip\rule{.8\linewidth}{.3pt}\par\bigskip
{\large\itshape Determination of the Accuracy of Observations.\par}
\end{center}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{en-genauigkeit-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\Article{1}
In establishing the so-called method of least squares, it is assumed that the probability of an observational error \(\Delta\) is expressed by the formula
\[
\frac{h}{\surd\pi}.e^{-hh\Delta\Delta}
\]
where \(\pi\) denotes half the circumference of a circle, \(e\) the base of hyperbolic logarithms, and \(h\) a constant which, as in Art. 178 of the \textit{Theoria Motus Corporum Coelestium}, may be regarded as the measure of the accuracy of the observations. When the method of least squares is applied to determine the most probable values of the quantities on which the observations depend, there is no need to know the value of \(h\); the \textit{ratio} of the accuracy of the results to that of the observations is also independent of \(h\). Nevertheless, knowledge of this quantity itself is always interesting and instructive, and I shall therefore show how such knowledge may be obtained from the observations themselves.

\Article{2}
I shall first offer a few remarks to explain the subject. For brevity, I denote the value of the integral
\SourceLeaf{115}
\[
\int\frac{2e^{-tt}\,\mathrm{d}t}{\surd\pi}
\]
taken from \(t=0\) by \(\theta t\). A few individual values will give an idea of the course of this function. We have
\[
\begin{array}{r@{\;=\;}l@{\;=\;}l}
0{,}5000000&\theta\,0{,}4769363&\theta\rho\\
0{,}6000000&\theta\,0{,}5951161&\theta\,1{,}247790\rho\\
0{,}7000000&\theta\,0{,}7328691&\theta\,1{,}536618\rho\\
0{,}8000000&\theta\,0{,}9061939&\theta\,1{,}900032\rho\\
0{,}8427008&\theta\,1&\theta\,2{,}096716\rho\\
0{,}9000000&\theta\,1{,}1630872&\theta\,2{,}438664\rho\\
0{,}9900000&\theta\,1{,}8213864&\theta\,3{,}818930\rho\\
0{,}9990000&\theta\,2{,}3276754&\theta\,4{,}880475\rho\\
0{,}9999000&\theta\,2{,}7510654&\theta\,5{,}768204\rho\\
1&\multicolumn{2}{l}{\theta\infty}
\end{array}
\]

The probability that the error of an observation lies between the limits \(-\Delta\) and \(+\Delta\), or, irrespective of its sign, is no greater than \(\Delta\), is
\[
=\int\frac{he^{-hhxx}\,\mathrm{d}x}{\surd\pi}
\]
if the integral is taken from \(x=-\Delta\) to \(x=+\Delta\); or it is twice as great as the same integral taken from \(x=0\) to \(x=\Delta\), and hence
\[
=\theta h\Delta
\]

The probability that the error is not less than \(\frac\rho h\) is therefore \(=\frac12\), or equal to the probability of the contrary event. We shall call this quantity \(\frac\rho h\) the \textit{probable error}, and denote it by \(r\). By contrast, the probability that the error exceeds \(2{,}438664r\) is only \(\frac1{10}\); the probability that the error exceeds \(3{,}818930r\) is only \(\frac1{100}\), and so on.

\Article{3}
Let us now suppose that in \(m\) actual observations the errors \(\alpha,\,\beta,\,\gamma,\,\delta\), and so on, have been made, and examine what may be inferred from them about the values of \(h\) and \(r\). If we make two \SourceLeaf{116}%
assumptions, taking the true value of \(h\) to be either \(=H\) or \(=H^{\prime}\), then the probabilities with which the errors \(\alpha,\,\beta,\,\gamma,\,\delta\), and so on, would be expected under them are respectively in the ratio

\[
\begin{gathered}
He^{-HH\alpha\alpha}.He^{-HH\beta\beta}.He^{-HH\gamma\gamma}.\text{ etc.}\\
\text{to}\quad H^{\prime}e^{-H^{\prime}H^{\prime}\alpha\alpha}.H^{\prime}e^{-H^{\prime}H^{\prime}\beta\beta}.H^{\prime}e^{-H^{\prime}H^{\prime}\gamma\gamma}.\text{ etc.}
\end{gathered}
\]
that is, in the ratio
\[
H^m e^{-HH(\alpha\alpha+\beta\beta+\gamma\gamma+\text{ etc.})}\quad\text{to}\quad
H^{\prime}{}^m e^{-H^{\prime}H^{\prime}(\alpha\alpha+\beta\beta+\gamma\gamma+\text{ etc.})}
\]
Consequently, \textit{after} the occurrence of those errors, the probabilities that \(H\) or \(H^{\prime}\) was the true value of \(h\) stand in the same ratio (\textit{T. M. C. C.}, Art. 176); or the probability of each value of \(h\) is proportional to
\[
h^m e^{-hh(\alpha\alpha+\beta\beta+\gamma\gamma+\text{ etc.})}
\]
The \textit{most probable} value of \(h\) is therefore the one for which this quantity is a maximum, and, by the known rules, is found to be
\[
=\surd\frac{m}{2(\alpha\alpha+\beta\beta+\gamma\gamma+\text{ etc.})}
\]
The most probable value of \(r\) is consequently
\[
\begin{aligned}
&=\rho\surd\frac{2(\alpha\alpha+\beta\beta+\gamma\gamma+\text{ etc.})}{m}\\[4pt]
&=0{,}6744897\surd\frac{\alpha\alpha+\beta\beta+\gamma\gamma+\text{ etc.}}{m}
\end{aligned}
\]
This result is general, whether \(m\) is large or small.

\Article{4}
It is easy to see that, for this determination of \(h\) and \(r\), the smaller \(m\) is, the less reason one has to expect a high degree of accuracy. Let us therefore develop the degree of accuracy to be assigned to this determination for the case where \(m\) is a large number. For brevity, let us denote the probable value of \(h\) that has been found
\[
\surd\frac{m}{2(\alpha\alpha+\beta\beta+\gamma\gamma+\text{ etc.})}
\]
by \(H\), and note that the probability that \(H\) is the
\SourceLeaf{117}%
true value of \(h\) is to the probability that the true value is \(=H+\lambda\) as
\[
H^m e^{-\frac m2}:(H+\lambda)^m e^{-\frac{m(H+\lambda)^2}{2HH}}
\]
or as
\[
1:e^{-\frac{\lambda\lambda m}{HH}(1-\frac13.\frac\lambda H+\frac{1\,\lambda\lambda}{4HH}-\frac15.\frac{\lambda^3}{H^3}\, .\,.\,.\,.)}
\]
The second term will be appreciable compared with the first only when \(\frac\lambda H\) is a small fraction; hence we may allow ourselves to use the following in place of the ratio given:
\[
1:e^{-\frac{\lambda\lambda m}{HH}}
\]
This in fact means that the probability that the true value of \(h\) lies between \(H+\lambda\) and \(H+\lambda+\mathrm{d}\lambda\) is very nearly
\[
=Ke^{-\frac{\lambda\lambda m}{HH}}\mathrm{d}\lambda
\]
where \(K\) is a constant that must be determined so that the integral
\[
\int Ke^{-\frac{\lambda\lambda m}{HH}}\mathrm{d}\lambda
\]
taken between the admissible limits of \(\lambda\), becomes \(=1\). Here, instead of such limits, since owing to the largeness of \(m\),
\[
e^{-\frac{\lambda\lambda m}{HH}}
\]
evidently becomes imperceptible as soon as \(\frac\lambda H\) ceases to be a small fraction, it is permissible to take the limits \(-\infty\) and \(+\infty\), which gives
\[
K=\frac1H\surd\frac m\pi
\]
Hence the probability that the true value of \(h\) lies between \(H-\lambda\) and \(H+\lambda\) is
\[
=\theta\bigl(\tfrac\lambda H\surd m\bigr)
\]
so that this probability is \(=\frac12\) when
\[
\frac\lambda H\surd m=\rho\quad\text{is.}
\]
\SourceLeaf{118}%
The odds are even that the true value of \(h\) lies
\[
\text{between}\quad H\bigl(1-\tfrac\rho{\surd m}\bigr)\quad\text{and}\quad H\bigl(1+\tfrac\rho{\surd m}\bigr)
\]
or that the true value of \(r\) lies
\[
\text{between}\quad\frac{R}{1-\frac\rho{\surd m}}\quad\text{and}\quad\frac{R}{1+\frac\rho{\surd m}}
\]
where \(R\) denotes the most probable value of \(r\) found in the preceding article. These limits may be called the \textit{probable limits of the true values of \(h\) and \(r\)}; evidently, for the probable limits of the true value of \(r\), we may also put
\[
R\bigl(1-\tfrac\rho{\surd m}\bigr)\quad\text{and}\quad R\bigl(1+\tfrac\rho{\surd m}\bigr)
\]

\Article{5}
In the preceding investigation, we took the view that \(\alpha,\,\beta,\,\gamma,\,\delta\), and so on, were definite and given quantities, and sought the probability that the true value of \(h\) or \(r\) lies between certain limits. The question can also be considered from another point of view: assuming that the observation errors obey some definite law of probability, we can determine the probability that the sum of the squares of \(m\) observation errors falls between certain limits. For large \(m\), this problem has already been solved by \textsc{Laplace}, as has the problem of finding the probability that the sum of \(m\) observation errors itself falls between certain limits. The investigation can readily be generalized further; I shall give only the result here.

Let \(\varphi x\) denote the probability of the observation error \(x\), so that \(\int\varphi x.\mathrm{d}x=1\) when the integral is taken from \(x=-\infty\) to \(x=+\infty\). Between the same limits, let us generally denote the value of the integral
\[
\int\varphi x.x^n\mathrm{d}x
\]
\SourceLeaf{119}
by \(K^{\mathrm n}\).\footnote{Or rather, the integral \(\int\varphi x.x^n\mathrm{d}x\) from \(x=0\) to \(x=\infty\) is to be denoted by
\[\tfrac12K^{\mathrm n}\]
[Handwritten remark].} Let \(S^{\mathrm n}\) be the sum
\[
\alpha^n+\beta^n+\gamma^n+\delta^n+\text{ etc.}
\]
where \(\alpha,\,\beta,\,\gamma,\,\delta\), and so on, represent any \(m\) observation errors; all terms in this sum are to be taken as positive, even when \(n\) is odd.

Then \(mK^{\mathrm n}\) is the most probable value of \(S^{\mathrm n}\), and the probability that the true value of \(S^{\mathrm n}\) lies between the limits \(mK^{\mathrm n}-\lambda\) and \(mK^{\mathrm n}+\lambda\) is
\[
=\theta\frac{\lambda}{\surd[2m(K^{2\mathrm n}-K^{\mathrm n}K^{\mathrm n})]}
\]
Consequently, the probable limits of \(S^{\mathrm n}\) are
\[
mK^{\mathrm n}-\rho\surd[2m(K^{2\mathrm n}-K^{\mathrm n}K^{\mathrm n})]\quad\text{and}\quad
mK^{\mathrm n}+\rho\surd[2m(K^{2\mathrm n}-K^{\mathrm n}K^{\mathrm n})]
\]
This result holds generally for every law of observation errors. Apply it to the case in which
\[
\varphi x=\frac h{\surd\pi}e^{-hhxx}
\]
is set; we then obtain
\[
K^{\mathrm n}=\frac{\Pi\,\frac12(n-1)}{h^n\surd\pi}
\]
with the characteristic \(\Pi\) taken in the sense of the \textit{Disquisitiones generales circa seriem infinitam} (Comm. nov. soc. Gotting. T. II.), M. 5, Art. 28 of the cited treatise. Thus
\[
\begin{aligned}
K&=1,&K^{\prime}&=\frac1{h\surd\pi},&K^{\prime\prime}&=\frac1{2hh},&K^{\prime\prime\prime}&=\frac1{h^3\surd\pi}\\[5pt]
K^{\mathrm{IV}}&=\frac{1.3}{4h^4},&K^{\mathrm{V}}&=\frac{1.2}{h^5\surd\pi},&K^{\mathrm{VI}}&=\frac{1.3.5}{8h^6},&K^{\mathrm{VII}}&=\frac{1.2.3}{h^7\surd\pi}\text{ etc.}
\end{aligned}
\]
Consequently, the most probable value of \(S^{\mathrm n}\) is
\[
\frac{m\Pi\,\frac12(n-1)}{h^n\surd\pi}
\]
and the probable limits of the true value of \(S^{\mathrm n}\) are
\SourceLeaf{120}
\[
\frac{m\Pi\,\frac12(n-1)}{h^n\surd\pi}\Bigl\{1-\rho\surd\Bigl(\frac2m.\Bigl(\frac{\Pi(n-\frac12).\surd\pi}{(\Pi\,\frac12(n-1))^2}-1\Bigr)\Bigr)\Bigr\}
\]
and
\[
\frac{m\Pi\,\frac12(n-1)}{h^n\surd\pi}\Bigl\{1+\rho\surd\Bigl(\frac2m.\Bigl(\frac{\Pi(n-\frac12).\surd\pi}{(\Pi\,\frac12(n-1))^2}-1\Bigr)\Bigr)\Bigr\}
\]
If, as above, we set
\[
\frac\rho h=r
\]
so that \(r\) represents the probable observation error, then the most probable value of
\[
\rho\BareRoot[n]{\frac{S^{\mathrm n}\surd\pi}{m\Pi\,\frac12(n-1)}}
\]
is evidently \(=r\); and the probable limits of the value of that quantity are
\[
r\Bigl\{1-\frac\rho n\surd\Bigl(\frac2m.\Bigl(\frac{\Pi(n-\frac12).\surd\pi}{(\Pi\,\frac12(n-1))^2}-1\Bigr)\Bigr)\Bigr\}
\]
and
\[
r\Bigl\{1+\frac\rho n\surd\Bigl(\frac2m.\Bigl(\frac{\Pi(n-\frac12).\surd\pi}{(\Pi\,\frac12(n-1))^2}-1\Bigr)\Bigr)\Bigr\}
\]
Thus one may also wager even odds that \(r\) lies between the limits
\[
\begin{aligned}
&\rho\BareRoot[n]{\frac{S^{\mathrm n}\surd\pi}{m\Pi\,\frac12(n-1)}}\\[3pt]
&\quad\Bigl\{1-\frac\rho n\surd\Bigl(\frac2m.\Bigl(\frac{\Pi(n-\frac12).\surd\pi}{(\Pi\,\frac12(n-1))^2}-1\Bigr)\Bigr)\Bigr\}
\end{aligned}
\]
and
\[
\begin{aligned}
&\rho\BareRoot[n]{\frac{S^{\mathrm n}\surd\pi}{m\Pi\,\frac12(n-1)}}\\[3pt]
&\quad\Bigl\{1+\frac\rho n\surd\Bigl(\frac2m.\Bigl(\frac{\Pi(n-\frac12).\surd\pi}{(\Pi\,\frac12(n-1))^2}-1\Bigr)\Bigr)\Bigr\}
\end{aligned}
\]
For \(n=2\), these limits are
\[
\rho\surd\frac{2S^{\prime\prime}}{m}\bigl\{1-\tfrac\rho{\surd m}\bigr\}\quad\text{and}\quad
\rho\surd\frac{2S^{\prime\prime}}{m}\bigl\{1+\tfrac\rho{\surd m}\bigr\}
\]
in full agreement with those found above (Art. 4). In general, for even \(n\), the limits are
\[
\begin{aligned}
&\rho\surd2.\BareRoot[n]{\frac{S^{\mathrm n}}{m.1.3.5.7\, .\,.\,.\,.\,(n-1)}}\\[4pt]
&\quad\Bigl\{1-\frac\rho n\surd\Bigl(\frac2m.\Bigl(\frac{(n+1).(n+3)\, .\,.\,.\,(2n-1)}{1.3.5\, .\,.\,.\,(n-1)}-1\Bigr)\Bigr)\Bigr\}
\end{aligned}
\]
and
\[
\begin{aligned}
&\rho\surd2.\BareRoot[n]{\frac{S^{\mathrm n}}{m.1.3.5.7\, .\,.\,.\,.\,(n-1)}}\\[4pt]
&\quad\Bigl\{1+\frac\rho n\surd\Bigl(\frac2m.\Bigl(\frac{(n+1).(n+3)\, .\,.\,.\,(2n-1)}{1.3.5\, .\,.\,.\,(n-1)}-1\Bigr)\Bigr)\Bigr\}
\end{aligned}
\]
and for odd \(n\), the following:
\[
\begin{aligned}
&\rho\BareRoot[n]{\frac{S^{\mathrm n}\surd\pi}{m.1.2.3\, .\,.\,.\,\frac12(n-1)}}\\[4pt]
&\quad\Bigl\{1-\frac\rho n\surd\Bigl(\frac1m.\Bigl(\frac{1.3.5.7\, .\,.\,.\,(2n-1)\pi}{(2.4.6\, .\,.\,.\,(n-1))^2}-2\Bigr)\Bigr)\Bigr\}
\end{aligned}
\]
and
\[
\begin{aligned}
&\rho\BareRoot[n]{\frac{S^{\mathrm n}\surd\pi}{m.1.2.3\, .\,.\,.\,\frac12(n-1)}}\\[4pt]
&\quad\Bigl\{1+\frac\rho n\surd\Bigl(\frac1m.\Bigl(\frac{1.3.5.7\, .\,.\,.\,(2n-1)\pi}{(2.4.6\, .\,.\,.\,(n-1))^2}-2\Bigr)\Bigr)\Bigr\}
\end{aligned}
\]

\SourceLeaf{121}
\Article{6}
I add the numerical values for the simplest cases:
\begin{center}Probable limits of \(r\)\end{center}
\[
\begin{array}{r@{\quad}l}
\mathrm{I}.&0{,}8453473\quad\dfrac{S^{\prime}}m.\bigl(1\mp\dfrac{0{,}5095841}{\surd m}\bigr)\\[10pt]
\mathrm{II}.&0{,}6744897\BareRoot[2]{\dfrac{S^{\prime\prime}}m}.\bigl(1\mp\dfrac{0{,}4769363}{\surd m}\bigr)\\[10pt]
\mathrm{III}.&0{,}5771897\BareRoot[3]{\dfrac{S^{\prime\prime\prime}}m}.\bigl(1\mp\dfrac{0{,}4971987}{\surd m}\bigr)\\[10pt]
\mathrm{IV}.&0{,}5125017\BareRoot[4]{\dfrac{S^{\prime\prime\prime\prime}}m}.\bigl(1\mp\dfrac{0{,}5507186}{\surd m}\bigr)\\[10pt]
\mathrm{V}.&0{,}4655532\BareRoot[5]{\dfrac{S^{\mathrm V}}m}.\bigl(1\mp\dfrac{0{,}6355080}{\surd m}\bigr)\\[10pt]
\mathrm{VI}.&0{,}4294972\BareRoot[6]{\dfrac{S^{\mathrm{VI}}}m}.\bigl(1\mp\dfrac{0{,}7557764}{\surd m}\bigr)
\end{array}
\]
This also shows that method II is the most advantageous of them all. One hundred observation errors treated by this formula give a result just as reliable as
\begin{center}
114 under I,\quad109 under III,\quad133 under IV,\quad178 under V,\quad251 under VI.
\end{center}
Formula I, however, has the advantage of being by far the easiest to calculate. Since it is not much less accurate than II, it may certainly be used when one neither already knows the sum of the squares of the errors for other reasons nor wishes to know it.

\Article{7}
An easier, though considerably less accurate, procedure is the following. Arrange all \(m\) observation errors in order of their absolute values, and call the middle one \(M\) when their number is odd, or the arithmetic mean of the two middle ones when their number is even. It can be shown—but this cannot be worked out further here—that for a large number of observations, \(r\) is the most probable value of \(M\), and that the probable limits of \(M\) are
\[
r\bigl(1-e^{\rho\rho}\surd\tfrac\pi{8m}\bigr)\quad\text{and}\quad r\bigl(1+e^{\rho\rho}\surd\tfrac\pi{8m}\bigr)
\]
or the probable limits of the value of \(r\) are
\SourceLeaf{122}
\[
\begin{gathered}
M\bigl(1-e^{\rho\rho}\surd\tfrac\pi{8m}\bigr)\quad\text{and}\quad M\bigl(1+e^{\rho\rho}\surd\tfrac\pi{8m}\bigr),\\[4pt]
\text{or numerically}\quad M\bigl(1\mp\tfrac{0{,}7520974}{\surd m}\bigr)
\end{gathered}
\]
This procedure is therefore only a little more accurate than applying formula VI; one would have to consult 249 observation errors to go as far as one does with 100 observation errors under formula II.

\Article{8}
Applying some of these methods to the errors reported in \textsc{Bode}'s Astronomical Yearbook for 1818, p. 234, from 48 observations of the right ascensions of the Pole Star by \textsc{Bessel}, gives
\[
S^{\prime}=60^{\prime\prime}46,\quad S^{\prime\prime}=110^{\prime\prime}600,\quad S^{\prime\prime\prime}=250^{\prime\prime}341118
\]
The most probable values of \(r\) that follow are
\begin{center}
\begin{tabular}{r@{\;}c@{\;}l@{\quad}l@{\;}l}
by formula I&.\,.\,.\,.&\(1^{\prime\prime}065,\)&probable uncertainty \(=\)&\(\pm0^{\prime\prime}078\)\\
II&.\,.\,.\,.&\(1{,}024\)&&\(\pm0{,}070\)\\
III&.\,.\,.\,.&\(1{,}001\)&&\(\pm0{,}072\)\\
by Art. 7&.\,.\,.\,.\,.&\(1{,}045\)&&\(\pm0{,}113\)
\end{tabular}
\end{center}
a degree of agreement hardly to be expected. \textsc{Bessel} himself gives \(1^{\prime\prime}067\), and therefore seems to have calculated according to formula I.
\begin{center}\rule{.24\linewidth}{.3pt}\end{center}

\clearpage
\fancyhead[L]{\small APPLICATION OF THE CALCULUS OF PROBABILITIES}
\pdfbookmark[0]{Posthumous papers. Application of the calculus of probabilities to determining the balance sheet of widows' funds}{en-witwen}\hypertarget{en-witwen}{}\zlabel{en-witwen}
\SourceLeaf{124}
\begin{center}
{\Large POSTHUMOUS PAPERS.\par}\bigskip
{\large [APPLICATION OF THE CALCULUS OF PROBABILITIES\par}
\medskip{\Large TO DETERMINING THE BALANCE SHEET\par}\medskip
{\large OF WIDOWS' FUNDS ]\par}
\medskip\rule{.15\linewidth}{.3pt}\par\bigskip
{\large [I.]\par}
\pdfbookmark[1]{I. General overview of the method}{en-witwen-I}
\textit{[General overview of the method.]}\par
\textit{[Extract from an opinion submitted in the written vote in the University Senate.]}\par
\end{center}
The preceding [placed in brackets here] opinion of Professor D.: [The Royal University Board of Curators seems to fear that, with the large number of widows now living, the fund will sooner or later be unable to meet the pensions, which have now risen to 250 Thl. It therefore requests a report on whether there are sound grounds for such concern, and by what means any threatened danger might be averted. .\,.\,.\,] expresses the actual \textit{point at issue} so aptly that I can only assent word for word to the first half of this opinion. If doubt has been raised as to whether the fund will be able to meet its obligation on a lasting basis, this is surely the most unsuitable moment to make \textit{greater} demands on it.

\indent I can remember public opinion of this institution going back as far as 40 years. Even then it was regarded as a splendid jewel of the University, unique of its kind, precisely because of its distinctive features. \textit{Complete} freedom to join or not, and indeed to rejoin, at a comparatively small sacrifice, after having withdrawn; a very small contribution. And at that time the pension amounted to only 150 or 160 Thl. The attraction was not the size of the pension, but the \textit{generous way in which} anyone who could become a professor at Göttingen was offered secure support for a widow left behind, with the prospect of its being gradually increased under wise administration. Anyone who wished for more also joined another widows' fund. The pension has now risen to 250 Thl., and the generous manner of the institution has remained the same to this day. God grant that it may never become necessary to change \textit{anything at all} about this! Compulsory percentage deductions from salaries, intended to obtain by turning the hour hand what only the gradual progress of the minute hand can provide, would not only be far too ineffective to achieve the purpose, but would entirely destroy the noble character of the institution.

\par\SourceLeaf{125}
I am therefore of the opinion that all the changes proposed by University Councillor O. should for the moment be left entirely aside; the P. M., for which we owe him our warm thanks, has shown that there is no immediate danger. Indeed, even if the addition of more widows were to produce some deficit in the next few years in place of the latest surplus, which is still gratifying, we must not forget that the accumulated surpluses are intended in part to cover just such fluctuations arising from temporary circumstances.

But I do consider a \textit{thorough} investigation necessary, in agreement with the rescript and with the views expressed by His Magnificence. Even on the most cheerful view one might take of the society's condition, such an investigation must in any event become necessary at least later on, if only for the following reason.

If I may express my \textit{opinion} \textit{before} a thorough investigation based on rigorous calculation has taken place, I believe that the present large number of widows must be regarded as anomalous. It is true that the number of participating professors must bear a certain relation to the number of widows, and that the former number is now much greater than it used to be. But the \textit{present} high number of widows has no connection with that at all. If the number of participating professors remains as large from now on, this is \textit{a point requiring very serious consideration}, but for the distant future, not for the present; only after 20 or 30 years or more can the consequences \textit{of this} become very apparent.

On this supposition, it is probable that, perhaps within a few years, the number of widows will fall again, perhaps considerably, and that the accumulated surpluses of 8149 Thl. will therefore grow again, perhaps considerably. \textit{But whether the number of widows will fall within, for example, \textup{10} years to or below \textup{15} is much more uncertain.} Suppose now that the surpluses had grown to 15000 Thl. or more, but the number of widows stubbornly remained at 16: what is to happen then? On the one hand, one does not wish to let the surpluses grow indefinitely; on the other, the \textit{statute} prevents an increase in the pension. A thorough examination \textit{must} then be made of whether, and \textit{to what extent}, one may \textit{alter the statute} without endangering the society.

I do not wish to decline the trust with which His Magnificence and some of my colleagues honour me in wishing me to undertake such an examination, namely to draw up a balance, based on the laws of mortality and the calculus of probabilities, between the institution's assets and its obligations. I must, however, make the following preliminary remarks.

First, those gentlemen who believe that such calculations can be completed within four weeks have a very mistaken idea of how time-consuming they are. I can therefore all the less commit myself to a definite deadline, the smaller the part of my time that I shall be able to devote to them.

Second, the calculations cannot be carried out thoroughly at all without the necessary \textit{data}, of which \textit{nothing whatsoever} is available at present. I shall indicate below what the required data consist of; without them I can undertake nothing at all. Whether, how, and how soon they can be brought together I must leave entirely to the Church Deputation.

Third, the distinctive arrangements of our widows' fund contain several elements that are independent of the law of mortality and cannot be subjected to calculation. For this reason the final result must remain subject to some imperfection; I hope, however, that substitutes can be found whose use will make this imperfection insignificant.

I shall now try to indicate briefly what this work involves.

\par\SourceLeaf{126}
The obligations of the W. K. fall under three main headings.

I. Obligations towards the widows now living and, where applicable, their children,

II. Obligations towards those professors who are now members of the W. K. society.

III. Obligations towards professors who will join in future.

Ad I. The obligation towards each individual widow without minor children has exactly the value of a life annuity for her, and can therefore be calculated exactly if her present age is known (and a definite choice is made of mortality table and interest rate). That, in each individual case, a provider who took on the obligation at this price would be playing a kind of game of chance goes without saying (and I shall therefore omit this reminder below, where it would have to be made repeatedly, since it is known to anyone with some mathematical education); but a provider who entered into the same contract with a \textit{very large number} of people would, if the calculation were correct, have to expect with moral certainty only fluctuations insignificant in proportion to the whole.

Where there are children, the calculation requires a modification, but retains the same validity as in the preceding case. Naturally, the children's ages must also be known.

Finally, strictly speaking, our widows' fund, which excludes widows who remarry, would require a further modification, which is apparently\footnote{This is not the place to justify why I consider this arrangement only \textit{apparently} advantageous, but I am quite willing to give the reasons to anyone interested.} to the fund's advantage, but which of course cannot be calculated in advance and must in any case be set practically \(=0\).

Thus the total amount of I. can also be valued in money, and a part of the fund's capital assets equal to this amount must be regarded as absorbed by it.

Ad II. In a similar way, the obligation towards each individual professor who is now a married member of the society could also be valued in money if matters in our society were exactly as in those voluntary societies where the annual contribution or entrance payment is regulated according to the ages of the married couple joining. What distinguishes such a society from ours, however, is the following.

A. In the former, the contract expires if the wife dies before the husband; if it is to be renewed when he remarries, this is an entirely new contract to be regulated according to the age of the second wife. We also have unmarried members, who can choose a bride of any age, as well as widowers who may possibly remarry. None of this can now be subjected to advance calculation. I would think, however, that, if one calculated for those members who are now married on the basis of their own ages and those of their present wives, and then used the mean of these first results for the others who are not now married, matters would more or less balance out. Possibly, for some members now married, it will not be their present wives but second or third wives who will one day receive the widow's pension; on the other hand, however, a proportion of those now unmarried will undoubtedly remain so. At least I do not see what more one could do here than let the two kinds of contingency, one disadvantageous and the other advantageous to the fund, cancel one another.

B. There is also the further difference that children, perhaps not even born yet, may subsequently share in the benefits. This too cannot therefore be assessed in this way; I believe, however, that an entirely adequate substitute can be found for this imperfection, which I shall not develop further here, so as not to become too lengthy.

\par\SourceLeaf{127}
It follows that liability II. too can be valued in money with a fair degree of reliability, and that, to carry out these calculations for I. and II., the year and day of birth must be obtained for
\begin{quote}
each of the widows now living,\par
their children under 20 years of age, where there are any, as in the cases of Mrs Hofr. M., Mrs G. J. R. M., and Mrs Prof. H.,\par
the members who are now married,\par
their wives.
\end{quote}
\noindent\hspace*{\parindent}Ad III. Most questionable, however, must seem the undertaking of expressing in figures the present monetary value of the fund's liability towards future members \textit{in saecula saeculorum}, under, of course, the present statutes and at the present levels of pensions and contributions. And yet it is \textit{necessary} to be put in a position to form at least an approximate idea of this, since the very question is \textit{to assess the stability}, not of a widows' fund whose arrangements may subsequently be altered according to circumstances, but \textit{of our widows' fund under its present arrangements.} Naturally, one must not forget that the calculation remains dependent on certain elements which can in part already be estimated only approximately and can in part undergo very considerable changes over time. I shall name two such elements: the level of the interest rate, and the average number of new members joining each year.

For an institution which is, and is to remain, based only to a very small extent on continuing contributions, and chiefly on income from capital, the level of the interest rate evidently bears an exact (inverse) relation to the amount of capital required. Thus, if, for example, at some point a gift of capital of 70000 Thl. just sufficed to sustain a society admitting on average the same number of new members each year at an interest rate of 4 p.c., a fall in the interest rate to \(3\frac12\) p.c. would require the capital to be increased to 80000 Thl. I regard this circumstance as precisely the least significant \textit{in relation to the difficulty of the assessment}. The assessment can do no more than make the size of its influence clear; from this it follows of itself that provision must already be made for the capital to receive a suitable average annual increase, to counter the gradual but unfailing fall in the interest rate over time.

It is equally evident that the amount of capital required will be exactly proportional to the average number of new members joining each year (\textit{ceteris paribus}). For the time being we can base ourselves only on our own experience, which extends over 100 years, and in which the more recent and most recent periods must naturally guide our judgment above all. His Magnificence rightly observes that the increase in the number of professors arising from increased scholarly needs and demands must have a substantial influence on the continued existence of professors' widows' funds of this kind, which are chiefly based on capital. It is therefore quite possible that the Göttingen results, for example over the last 30 or 40 years, cannot provide an entirely correct measure for the future, especially for the future of later centuries. But this uncertainty lies in the nature of the changeability of all human affairs; its consequences emerge \textit{gradually}, and can be met only by vigilance that never falls asleep. In our case, therefore, one calculates the capital required to meet liability III. on a lasting basis according to the best of our present knowledge, does not forget that this very uncertainty requires a somewhat larger capital to be available, \textit{repeats} the calculation continually at definite, not overly long
\SourceLeaf{128}
intervals, for example every 5 or 10 years, always making use of the newly acquired experience, and regards the surplus as partly available for disposal only when it has actually \textit{increased}.

But even apart from these two circumstances, or, in other words, even if one takes as a basis a definite interest rate and a definite average number of new members joining each year, the difficulty of the estimate still seems almost insuperable, since the ages of the spouses can stand in the most varied relations, not even to mention the remarriage of those who have been widowed. In this respect, therefore, the assessor seems to stand on roughly the same footing as someone who would have had to examine in advance the plan of one of the many widows' funds which, established without rigorous regard to the ages of the married couples joining, have almost all come to ruin. (If University Councillor K. believes that there will have been no lack of \textit{calculation} in all these funds either, he is undoubtedly right; but if he wishes to infer from this that the \textit{calculus of probabilities} has no sound foundation, he is wrong. There are indeed many words to which different people attach different meanings, and likewise words with a very definite scientific meaning under which everyday usage often lumps together very disparate things. Such is the case with the expression calculus of probabilities. Understood in its strict sense, there can be no question of applying it in any case where the necessary foundations are lacking. In establishing the arrangements of all the failed widows' funds, \textit{no use at all} was made of the rigorous calculus of probabilities, but only of vague impressions. I state this here merely as a fact, not as a reproach, since a basis in the calculus of probabilities was in fact impossible for the very reason that all the necessary conditions for it were lacking.) In the present case, however, although it is impossible to determine a final result by the calculus of probabilities from the individual elements, precisely because these elements are lacking, the fund's own hundred years of experience, if used in the right way, offer a rich store on which to base it. This experience must therefore first be collected and put in order. I presuppose the establishment of a book in which all members without exception, from the society's first foundation onwards, are entered in chronological order of joining, together with all information relevant to the purpose in question. This experience would certainly provide still much more fruitful material if the year and day of birth had also been recorded for all the persons concerned, namely for the professor joining, for his wife if he is already married, or if and whenever he marries after joining, and finally for the minor children living at the member's death. But all these things are lacking, and could now in most cases be supplied only for the member himself; little or no benefit could be derived from these isolated particulars. Nevertheless, what can undoubtedly still be brought together is of the greatest value. I mean, for each individual member,

1. The \textit{terminus a quo} and \textit{ad quem} of the contributions paid.

2. The \textit{terminus a quo} and \textit{ad quem} of the widow's pension received, in the cases where such a pension occurred.

3. The \textit{terminus a quo} and \textit{ad quem} of the orphan's pension received, where minor children remained after the death of the father or mother.

But the \textit{amounts} of money contributed by the members and drawn by the widows and orphans need not be extracted as well.

This, then, would be the \textit{third requirement}, which must indispensably be obtained before any calculations begin. I am entirely unfamiliar with the arrangement of the widows' fund's archive, and therefore do not know whether specially established books may already exist from which this material can be obtained with certainty, completeness
\SourceLeaf{129}
and ease. In any case, however, the 105 annual accounts, which have undoubtedly been preserved, could serve this purpose. Only after taking a closer look at the available papers myself could I say whether, and to what extent, I can promise my own help in this extraction.

For each individual member to be entered in this book, the data under the respective headings allow one to calculate how much he has paid to the society and how much it has paid to his surviving dependants at the present rates, and what the monetary value of this would have been, reckoned back at a definite interest rate to the time when he joined. Naturally, this varies greatly between individuals, being positive for some and negative for others. But by the eternal laws, the \textit{mean} of a large number is an element which can again be taken as a mean for the future, where there is no reason to suppose essential changes in the general circumstances. The table itself will already be able to give instructive indications on this point if one groups the whole and compares, for example, the mean for the first half with that for the second, or the first, second, and third thirds with one another. It will thus emerge how large is the monetary value of the liability which accrues to the society \textit{on average} when a new member joins. If, in accordance with what has already been remarked above, one has also made a plausible assumption about the average number joining annually, one can calculate, for a definite interest rate, how large the capital must be whose interest income can cover this perpetually continuing liability III. The three capitals for I., II., and III., added together and compared with the society's actual assets, will then show, as precisely as the nature of the subject permits, whether under its present arrangements its stability is \textit{more} than assured, or only just adequate, or whether its instability follows, so that its ruin must decidedly be expected sooner or later. Accordingly, the appropriate measures would then have to be considered and initiated in the different cases.

These are the main outlines of the plan according to which, in my opinion, a thorough examination and the drawing up of a balance sheet could and should be carried out. It is a substantial piece of work, which I shall, however, gladly undertake if desired. The shortness of the time will excuse my presenting this sketch only in a rough and hastily written form. If such a work is carried out now, it remains in any case urgently desirable, as already remarked above, that a new balance sheet should be drawn up repeatedly at definite intervals in future. This would then be much easier than the first time if a book such as I mentioned above were established, at least from now on, with all the \textit{date headings}, and regularly completed and continued.

I shall now also add my opinion on a couple of other points touched on in the other votes.

I am not in favour of repealing the provision of the statutes which excludes unsalaried professors. In relation to the widows' fund, the University as a corporation would always have to wish urgently that cases in which the title of professor is conferred on someone employed in a school or church should remain very rare. Apart from such a case, however, someone with neither a salary nor assets is unlikely to be so imprudent as to marry, and thus the entire provision will seldom, perhaps never, have any effect. But it is possible that an unsalaried professor who, feeling himself near death, had a bride whom he would certainly not otherwise have married before obtaining a salary might, if entry into the widows' fund were open to him, be tempted to burden the fund by a hasty marriage ceremony.

As long as people act \textit{bona fide}, unsalaried professors must rather regard that clause as
\SourceLeaf{130}
a fair provision to their advantage, which spares them the alternative of either contributing to the widows' fund during the very time when they receive nothing from the University, or later, once they receive a salary, having to make double back payments for the entire period of their unsalaried professorship.

\Needspace{32\baselineskip}
My second remark concerns the interest rate, on which I cannot entirely agree with what is said in the P. M. of U. R. O. Rather, the calculation by which the present interest rate is determined as \(4\tfrac1{10}\) per cent seems to me in part illusory. I shall explain myself by an example. According to today's price list, Austrian \(4\tfrac12\) per cent securities stand at \(103\tfrac58\). When buying from a banker, one will certainly have to pay \textit{more than} 104 in all; but I shall keep to 104 alone. Thus, on the money paid in, one actually receives only \(4\tfrac{17}{32}\), or not quite \(4\tfrac13\) per cent interest. It therefore takes at least 12 years before one can even say that one has actually enjoyed 4 per cent interest. Now, however, \textit{very large} sums of these securities are drawn each year and repaid at par. If the drawing occurs after only 2 years, one has actually enjoyed only \(4\tfrac23\) per cent in total, or \(2\tfrac13\) per cent for one year, leaving aside the costs attached to each collection. It is also always a dangerous circumstance for the holder of such a security that, if the drawing affecting him does not come to his attention and he therefore misses collecting at the proper time, he may suffer a very substantial loss. For the widows' fund, the banker from whom the securities were bought will probably always exercise the necessary vigilance, since every transaction that arises brings him a profit; but he will hardly assume actual responsibility for every loss caused by a possible oversight. In this connection, I shall therefore not fail to report here that, in the drawing of \textit{one and a half million gulden} of these securities which took place in Vienna eight days ago today, one of the widows' fund's bonds was also drawn, namely the one listed on page IX. of the accounts under No. 52, Litr. P No. 15472. I owe my ability to make this report only to the chance circumstance that today, while these very accounts are in my hands, I found a notice of the drawing in a newspaper and therefore noted down the designation of the number drawn, so that I could compare it at home with the widows' fund's list of capital holdings. With this report I shall bring this long exposition to a close.

\noindent 9. January 1845.\hfill\textsc{Gauss.}

\clearpage
\pdfbookmark[1]{II. Investigation of the present condition of the professors' widows' fund at Göttingen}{en-witwen-II}
\begin{center}
{\large [II.]\par}\medskip
\textit{Investigation of the present condition of the professors' widows' fund at Göttingen.}\par\medskip
\textit{Preface.}\par
\end{center}
\noindent\hspace*{\parindent}In the opinion I submitted on the matter of the widows' fund on 8 January of this year, I outlined the essential elements of the method which I regard as the only suitable one for arriving at as thorough a judgment as the nature of the subject permits. I have now completed the admittedly very lengthy calculations described there, and their results are contained in the second division of this memorandum.

Since, however, I cannot assume that most members of the body to which this paper is submitted are closely acquainted with the principles of such calculations, I thought they would welcome seeing the subject considered from other sides as well, and from more accessible points of view. Although this approach cannot yield truly \textit{precise}
\SourceLeaf{131}
results, but only general estimates and indications, it is nevertheless important to find these in agreement with the results of a more rigorous method, and in any case everything is thereby placed in a clearer light. Moreover, these explanations are closely connected with the re-examination of a key point in the existing regulations, an examination which I consider absolutely necessary and in which no obscurity must remain. I have therefore presented these developments in the first part of this essay in such detail and, I hope, so clearly that they can easily be followed.

\Needspace{5\baselineskip}\pdfbookmark[2]{First division}{en-witwen-II-1}
\begin{center}\textit{First division.}\end{center}
\noindent\hspace*{\parindent}The Senate's discussion of the condition of the widows' fund, and the deliberations which led the University Board of Curators to order a thorough investigation of that condition, were initially prompted by the concerns that arose in the autumn of last year. These were aroused especially by the rapid rise in the number of widows, far exceeding all previous experience (to twenty-two since the death of Privy Councillor of Justice M.), and were further heightened by a momentary shortage of cash in the fund to pay the pensions in full on the customary day.

That these and other circumstances caused some uneasiness is all the less surprising since people had grown accustomed to regarding the fund's condition as highly flourishing. Until Easter 1829 the annual pension had been 210 Thl., and through four increases of 10 Thl. each within the short period of \(6\tfrac12\) years by Michaelmas 1835 it had risen to 250 Thl. At that time, therefore, the point when the pensions would have grown to 300 Thl. was thought so near that plans were already being considered for the best use of the surplus thereafter\footnote{Two well-meaning members of the Church Deputation, both since deceased, suggested, the one abolishing the annual contributions, the other extending the orphans' pensions as far as establishing lifelong pensions for the unmarried daughters of professors.}. Yet it was precisely from that time onwards that circumstances began to become less favourable; to the twelve pensioners present at the end of 1835 twelve new widows were added within 9 years, while only two pensions ceased.

The momentary insufficiency of cash in the fund mentioned above is, incidentally, a matter of little importance, even if it had made a short-term interest-bearing loan necessary; according to the annual accounts for 1844—1845, however, this does not seem to have been the case on that occasion. Such eventualities can occur in the soundest fund, as with the soundest private individual engaged in many financial transactions, and all the more often the more effort is made to avoid leaving large sums of money unused for long.

Even the greatly increased number of widows in 1844 was, considered in itself, still no proof of imminent danger. It could reasonably be expected that this number would soon fall again, as indeed three widows died between March and June of this year. Nor is it unlikely that some further decline may occur before long: nevertheless, a calculation from today to tomorrow offers only very inadequate reassurance, and there is certainly no reason to expect a substantial and lasting fall in the number of widows.

It is not the temporary size of the number of widows that threatens the institution with danger, but something quite different, namely
\SourceLeaf{132}
\begin{quote}\textit{the unclear wording of that part of the regulations which is intended to determine the progression of the pension rates}\end{quote}
in conjunction with
\begin{quote}\raggedright\textit{the present greatly increased number of professors participating in the widows' fund.}\end{quote}
\noindent\hspace*{\parindent}The great importance of the latter circumstance has already been indicated in my opinion mentioned above. The significance of a large number of participants differs greatly according to the nature of a widows' fund. For a widows' fund which supports itself entirely through the members' contributions (or through entrance fees, or through both together), a very large number of participants will only be advantageous, provided that the fund rests on a correct calculation. A society of \textit{this} kind with twice as many members must, other circumstances being equal, expect twice as many widows as one of the original size: but it also has exactly twice the income, and can therefore grant each widow exactly as much, with greater protection, however, against the changing fluctuations, which are smaller in relation to the whole in the larger society than in the smaller one.

The situation is quite different, however, with an institution for the support of widows which is a pure benefaction and whose resources have a given size once and for all (through a specified holding of capital or land). Here too, every extension of participation will result in a proportionate increase in the number of widows, so that each individual widow will no longer be able to receive as much from the given resources as she could before, when participation was limited. Admittedly, the increase in the number of widows corresponding to the increased number of participants will take effect to its \textit{full} extent only after several decades and will, in the natural course of things, develop gradually until then. To make the idea definite, let us suppose that the size of such a society (which is a pure benefaction) has doubled within a certain time. One must then be prepared for an increased number of widows before long, and thus, if the assets themselves are not to be drawn upon, for a reduction in the pension to be granted to each individual widow; this reduction will gradually proceed as far as one half. But if such a society had a statute under which pensions of an unchanged amount \textit{must} continue to be paid to the widows despite their growing number, it would necessarily be ruined. There are, however, two cases in which this course of events will or may undergo a modification. \textit{First}, if the fund's resources before participation was extended were more than sufficient to meet the existing pensions, so that continual growth of the assets, and perhaps also an increase in the pension rate from time to time up to that point, had been possible. Here the effect of the extension will clearly depend on \textit{how much?} If the fund previously had a large annual surplus and the increase in the number of participants is not very considerable, it may perhaps survive the danger; the growth of its assets will merely become slower and slower, and it is possible that, when the effect of that cause has developed fully, the fund may still have sufficient means to grant the full pension even to the larger number of widows. Conversely, however, if the annual surplus was initially small but the increase in the number of participants very considerable, the annual surplus will soon turn into a deficit, and the fund's ruin will occur somewhat later than if resources and claims had originally been in equilibrium, but just as inevitably. \textit{Second}, in a fund of small size overall in terms of the number of participants, where this number must therefore still be regarded as small even after the increase, one cannot expect as regular a course of events as in larger funds; the fluctuations inherent in the nature of the matter, but \textit{relatively} much larger with small numbers, may weaken the regularity in the succession of events,
\SourceLeaf{133}
indeed obscure it entirely, without in the least impairing the correctness of the proposition that, according to averages from sufficiently long periods, twice the number of participants must also be followed by twice the number of widows. But for that reason the proportionately increased number of widows may take longer to appear in a small society than in a large one; it may just as well, however, appear much earlier. In a small society it may happen that, for a considerable number of years after the increase in the number of participants, the number of widows shows only a quite insignificant increase, remains almost stationary, or even falls somewhat again. This, however, would in fact be anything but desirable if it lulled the administration into a false sense of security and, relying on the assets still increasing at that moment, it ordered a further \textit{increase} in the pension at a time when a thorough consideration looking beyond the next day might already have recognised the necessity of a \textit{restriction}. For it needs no proof that restrictions which become necessary must be all the greater the longer they have been deferred.

What has been said about funds providing purely gratuitous support can now readily be applied to those which stand between them and funds supporting themselves entirely through contributions. The professors' widows' fund is such a mixed fund, although, because the contributions are so small, it stands much closer to the former than to the latter. On the basis of annual contributions of 10 Thl., as follows from the calculations to be discussed in the second division, the participants' survivors could be granted a pension of at most 44 Thl. or 48 Thl., according as an interest rate of \(3\tfrac12\) or 4 percent is assumed; and nothing has yet been deducted here for possible losses or for administrative and other expenses. Anything granted beyond this, thus, at the pension rate in force since 1835, an annual 202 to 206 Thl., must be regarded as the proceeds of a pure benefaction; with regard to the effects of the growing number of participants, exactly the same applies to it as was developed above concerning such funds.

This does indeed give grave importance to the circumstance that the number of participants in our widows' fund is now greater by one half than it was on average 20 to 30 years ago. To assess this importance properly, however, it must also be carefully considered that the recently so large number of widows, or more correctly of pensions (according to the \textit{average} of the last \textit{eight} years \(=20\)), is in no way a consequence of the present large number of participants, but would be just as large even if the number of participants had not increased so much. This is evident from the fact that the husbands of the widows who have made up the roll over the last eight years (or the fathers of the orphans who received pensions) had almost all belonged to the society before the rise in the number of participants, indeed mostly long before that rise. Rather, in a society whose size is increasing, the number of widows at any given time must be compared with the number of participants several decades earlier, rather than with their number at that same time. The following inference is then very natural: just as the society's former condition, with a number of participants which 20 to 30 years ago fluctuated between 31 and 38, has now produced an average number of 20 widows, so its present size — 51 participants — may quite reasonably produce 30 widows after a further few decades, with no guarantee whatever that this number is a maximum which cannot be exceeded. This does not say that it certainly \textit{will} actually happen, but only that, according to previous precedents, it may happen without our being entitled to regard it as anything extraordinary; in any case, even such a rough estimate shows that, amid the possible changes of fortune, the widows' fund is playing for much higher stakes than may previously have been believed.

\par\SourceLeaf{134}
Precisely this, however, gives a very troubling character to the lack of clarity\footnote{Anyone who takes exception to this description of an arrangement which has been in force for half a century is asked to suspend judgment until he has read the whole first division.} of the regulations in the provision intended to govern the amount and progression of the pension rate. The actual words of the rescript of the University Board of Curators dated 20 November 1794, which sanctioned this rule, are as follows:
\begin{quote}
— — — — Second, we approve that whenever the capital has increased by 5000 Thl., and the other revenues of the widows' fund have suffered no decrease, and the number of pensions has not risen above 15, each pension shall be increased by 10 Thl.
\end{quote}
\noindent\hspace*{\parindent}This provision is defective in that it does not make entirely unambiguous \textit{what} it is about a pension increase that is to depend on the preceding conditions: its continuation, or merely its beginning; in other words (considering only the last condition),
\begin{quote}
whether an increase which, in accordance with the statute, began at a time when the number of widows was at most 15 is to cease again, or at least be suitably modified, as soon as the number of pensions later exceeds that standard number,
\end{quote}
or else
\begin{quote}
whether an increase, once begun, is nevertheless to continue unaltered, independently of the standard number being exceeded later.
\end{quote}
\noindent\hspace*{\parindent}I am all the less inclined to dispute that the above formulation of the rule leads more naturally to the second interpretation than to the first, if one considers only the wording without any regard for the consequences that emerge from considering its substance, since the linguistic standpoint is quite subordinate in my present investigation, directed chiefly towards the substance of the arrangement itself. I cannot, however, refrain from setting down here for comparison the form in which \textsc{Brandes} cites the decree in his well-known work on the University of Göttingen. Since \textsc{Brandes} served in 1794 as the ministry's official responsible for university affairs, his understanding is certainly relevant to the matter, even though, from a legal standpoint (likewise outside my investigation), it cannot supersede the wording once used in the official rescript. The passage cited, p. 254, reads:
\begin{quote}
It was further agreed at that time that whenever the fund's capital had grown by 5000 Thl., each pension should be increased by 10 Thl., \textit{as long as} the number of pensioners does not exceed 15, which has never yet been the case.
\end{quote}
\noindent\hspace*{\parindent}Accordingly, \textsc{Brandes} seems to have understood the proviso concerning the 15 pensions rather in the sense of the \textit{first} interpretation, but to have regarded it as wholly irrelevant in practice because of the circumstance he mentions last. This may perhaps also explain why the wording of the rescript was not framed with the utmost precision.

\textsc{Brandes} would, however, probably have judged quite differently had he first examined the facts carefully. In saying `which has never yet been the case', \textsc{Brandes} cannot have meant the seven-year period from the introduction of the provision to the writing of his book, since no weight whatever could be attached to experience from so short a period; he must have meant the whole time since the fund was established. But then his assertion is factually incorrect. The number of pensions paid by the fund had indeed once risen above 15, namely during the first six months of 1778, when there were 16 pensions; indeed, the same would already have happened
\SourceLeaf{135}
two years earlier if the extension of orphans' pensions introduced only in 1794, prolonging them to the age of 20, had applied at that time. This circumstance appears very significant when one considers (in accordance with the remark already made above) that 20—30 years before that period, namely in 1747—1757, the average number of participants was only 21—22, whereas in 1794—1802 it was 35—36.

Subsequently, the number of pensions did not again rise above 15 until Easter 1837, and it has remained above that number ever since. The fund has continued paying the full pension amount, including all the successive increases since 1794, and has thus accepted the second interpretation of the doubtful point at least \textit{implicitly} — for I do not know whether the Church Deputation had previously deliberated on the matter.

But if, setting aside linguistic and formal legal considerations, we wish to decide between the two interpretations solely on their intrinsic grounds, the first question that immediately presents itself is this: if there is really no cause for concern in allowing an increased pension to \textit{continue} undiminished even for 16 recipients, why should it be forbidden to let it \textit{begin} even with 16 recipients? The danger, if there is any, is exactly as great in the one case as in the other. This argument becomes still more striking when we proceed to larger numbers. For allowing an increased pension to continue with 17 recipients (and how much more with 18, 19, and so forth) is quite evidently more dangerous to the fund than allowing the increase to begin with 16; yet, if the second interpretation is adopted, the former is permitted and the latter forbidden.

It is easy to see what conclusions follow from a strictly consistent application of the second interpretation.

In the printed regulations of 1838, §. 10 introduces the arrangement under discussion with the words: The widows' pension \textit{is} \textit{determined} partly by the amount of the fund's assets, partly by the number of widows. According to the introduction prefixed to the first publication of the regulations (1833), they are intended to establish the participants' obligations and rights, and a new member joins by signing a copy presented to him so that he may acquaint himself with those duties and rights. One must therefore assume that the regulations contain them \textit{completely}, and that the fund cannot assert against its members or their survivors any rights not contained in these regulations.

But they contain not a single word reserving the right to reduce the pension rate again if necessary, unless one accepts the first interpretation of the rule determining that rate according to the number of widows. Otherwise, strict consistency requires one to concede that the fund is obliged to continue paying undiminished all pension increases that came into effect while the number of pensions was under 16, even if the number of widows (and orphans) should later (for example, as a result of the overall extension of participation) \textit{grow to any size whatsoever.}

But this is downright absurd unless one assumes that the government is required to provide a guarantee, which is beyond my competence to judge.

At any given interest rate, an increase in capital of 5000 Thl. can cover a pension increase of 10 Thl. for only a certain number of pensioners; at an interest rate of 3 percent\footnote{When the proposal for the regulation under discussion was submitted in July 1794, the calculation was based, in unambiguous words, only on this interest rate and not on 4 percent. Accordingly, the following passage in the paper by University Councillor O. dated 15 December 1844, p. 5:
\begin{quote}\raggedright
‘The provision made in 1794 .\,.\,.\,.\,. was probably based on a calculation\par
‘that the interest on the fund raised to 5000 Thl., at 4 percent, would amount to 200 Thl.,\par
‘of which \(\tfrac14\) was to be added back to the capital, while \(\tfrac34\) was to be divided among the widows,\par
‘which, with 15 widows, would give 10 Thl. to each’
\end{quote}
must be corrected. There is \textit{nothing whatsoever} about such a calculation, about interest at 4 percent, or about setting aside a quarter of it in the deliberations of 1794, which will shortly be examined more closely.} for at most
\SourceLeaf{136}
15, at an interest rate of \(3\tfrac12\) percent for at most 17, and at an interest rate of 4 percent for at most 20 pensioners; when these numbers are reached, the interest yield of that increase in capital is entirely absorbed by them. Thus, if the number of those to receive pensions rises above these respective limits, there will be nothing to meet all the remaining pensions except 1) the surplus which the fund's annual income had provided before the increases in capital and pension rates, or rather would have provided if the respective standard number of pensions (15; 17; 20) had existed at that time\footnote{In fact, the income at that time (1794) had not quite been sufficient even for 18 pensions, although an annual subsidy of 150 Thl. was then still being paid from the church treasury, which later ceased. The above estimate is, however, subject to a modification, since, chiefly as a result of irregularities during the Westphalian government, the rule of progression was not followed exactly. Had it been followed with complete strictness, the pension rates since 1815 would always have had to be raised when the capital was still lower than it actually was when they were raised, — and the present capital assets would perhaps be 5000 Thl. poorer.}. 2) Any increase in the pharmacy rent brought about since that time. 3) The increased income from the members' contributions owing to their greater number. But these uncertain and meagre resources would soon be exhausted if those standard numbers were exceeded further, and all the sooner the higher the pension rate itself had already risen. This last remark is of great importance inasmuch as it shows with the utmost clarity that the danger arising from consistent adherence to the second interpretation becomes all the greater the more pension increases have already taken place before the standard number is exceeded.

Although it was remarked above that no proviso can be found in the printed regulations by which the fund could be prevented from bleeding to death sooner or later from this source, I must not conceal that the receipt forms on which the widows collect their pensions include the proviso that the pension is fixed at .\,.\,.\,.\,. Rthl. for the present, and \textit{for as long as the fund's circumstances will permit}. Probably few members of the widows' fund know this clause: at least I myself, although I have been a participant for 38 years, became aware of it only very recently. It is not, however, intended, as I initially supposed, to guard against possible dangers to be feared from the rule of progression; for it already appears, in precisely the same words, in the printed receipt forms before 1794. Such provisos, framed in entirely general terms, may have their merits in some respects: in the ordinary course of events, however, unless extraordinary circumstances arise, they remain unused until the most urgent necessity compels their application. No criterion for a decision, no standard is given by which one can recognise whether the fund's circumstances permit payment or do not permit it. If one waits until it has already repeatedly become necessary to draw on capital as well to pay the pensions, one has very probably already waited much too long, and what was remarked at [p. 128, l. 12] will then prove true. In any case, with regard to maintaining the fund's reputation for soundness, there is a great difference between a fall in the pension rate resulting from a quite definite, fixed rule (as on the first interpretation), and a reduction of pensions which the fund finally finds itself compelled to make because it can no longer meet the obligations which, under the
\SourceLeaf{137}
statute (on the second interpretation), it has in fact undertaken \textit{unconditionally}.

The foregoing developments were intended to demonstrate the vital importance of the rule of progression in a society whose number of participants increases considerably, and thus the truth of the assertion I made on p. [127]. To illuminate this subject from every side, however, it will be necessary to follow the history of the origin of that article of the statute step by step. For this purpose I have carefully read the relevant records, and read them repeatedly, and I give an extract from them insofar as they concern that article. Here and there I shall also have to bring out some incidental circumstances, subordinate in themselves, if they can help to make the course of these deliberations more intelligible. I shall first remark that in 1794 the annual contribution was 5 Thl. in gold, the widows' pension 110 Thl. Kassenmünze, and that orphans who had lost both father and mother were entitled to the pension until they had completed their \(12^{\text{th}}\) year.

In a ministerial rescript addressed to the University and dated 30 June 1794, reference was made to a gift of 1000 Thl.\footnote{Kassenmünze. According to the accounts for 1793, it was paid in on 18 April 1793.} which the King had made to the widows' fund some time previously, and notice was given of the grant of a second gift of 500 Thl. in gold. It was added that, since these gifts were intended to bring about an early increase in the pensions, the participants were expected to contribute on their part to attaining that end and to be willing to raise their annual contributions from 5 Thl. in gold to 10 Thl. Kassenmünze. According to the calculations in an attached P. M., there was no doubt that it was quite practicable to introduce an increase in the pensions immediately, so that the six oldest widows would henceforth receive, instead of the previous 110 Thl., 150 Thl., and all the others 130 Thl. each. In conclusion, an offer was made, should the widows' fund's capital not all be invested with complete security, to arrange its secure investment at 3 percent with public or municipal treasuries. A similar offer had already been made once before, in the comments on the annual accounts for 1792.

It is unnecessary for my purpose to go through the attached enclosure, whose author is not named, in detail. But I shall bring out a few incidental circumstances.

I. The widows' fund's capital, it says, was lent at unequal interest rates, some of it\footnote{At that time nearly the third part of the capital assets.} at 3 percent, other portions at higher rates. But since the interest rate on all the capital might easily fall to 3 percent, and estimates ought to reckon with sums as secure as possible, no more than 3 percent was to be assumed in the calculations.

This, together with the conclusion of the rescript just cited, explains why the University's deliberations likewise reckoned, without further remark, on only 3 percent for all future increases in capital; interest at \(3\tfrac12\) percent was entered only for the capital already present and already invested. Compare the note to p. [131.]

II. To estimate the number of widows on which the calculation should be based, the writer continues:

‘If, on the basis of previous experience, one now assumes that 3 existing marriages have to sup-\par
\noindent ‘port one widow, the 26 married professors (out of a total of 36) would have about 9 widows\par
\noindent ‘to maintain. But since it gives greater certainty to take the extreme case as the basis,\par
\noindent ‘one should rather reckon \(2\tfrac12\) marriages against \textit{one} widow, so that the existing\par
\noindent ‘26 professors' marriages would have to maintain — 10 widows.’
\par\SourceLeaf{138}
In the estimates made on the University's side, those 3 or \(2\tfrac12\) marriages to one widow were considered too many, and the ratio of 2 marriages to one widow was taken as the basis.

I have cited the passage from the P. M. here solely because it explains why people were so easily satisfied with the ratio of two marriages to one widow, although, very probably, even this is not yet suited to the circumstances of the professors' widows' fund, and still fewer marriages should be reckoned against one widow. More detail on the matter itself will follow below. But the course of the business involuntarily recalls (if I may draw an analogy here from a humbler sphere) buyers who, with an imperfect knowledge of the goods themselves, believe they have made a good bargain if they have bought far below the price first asked, although, on closer inspection, they still paid too much. I need not remind the reader that I do not wish this analogy to be stretched beyond its proper extent, for the unknown proposer undoubtedly put forward the ratios \(3:1\) and \(2\tfrac12:1\) in good faith as to their admissibility.

When the then Prorector F. circulated the rescript among the Senate on 6 July, he added a third subject for deliberation to the two it contained (increasing the contributions and increasing the pensions), by proposing to extend the duration of orphans' pensions until completion of the \(20^{\text{th}}\) year of life. He left it to the Senate members to express themselves on these matters immediately in writing, or at the Senate meeting fixed for 12 July.

This circular was signed by 17 Senate members; only a few of the statements made on it need to be mentioned here.

The then curator of the widows' fund, P., puts forward above all the principle that the fund owes present widows as much as future ones, but also owes future widows exactly as much as present ones. He explains this phrase (in itself indeed very vague) to mean that any future widow receiving less than another had received earlier would (in his opinion) truly suffer an injury, and that the first principle must therefore be to fix the pension amount so that, with the highest probability, it should never need to be reduced again. In this respect, however, P. considers the calculation in the rescript's enclosure insufficiently secure; one should reckon not \(2\tfrac12\) marriages to 1 widow but only 2, and should therefore set the maximum number of widows not at 10—12 but at 14—15, and consequently also assume smaller pension amounts.

\textsc{Kaestner} considers the question too involved and difficult for anything to be settled without a \textit{detailed} and \textit{precise} investigation; he too holds that only \textit{at most} 2 marriages to 1 widow may be reckoned. Since he had long since left the widows' fund (he had been a participant from 1755—1773), he had no vote in the matter (as senior of the Faculty of Philosophy he was nevertheless a member of the Church Deputation), but advised that no decision be taken without first consulting an expert, perhaps p. \textsc{Kritter}.

G. also wishes the fund's resources to be determined by precise calculations, and points to the \textit{terrible} consequences of hasty decisions to grant excessively large pensions, with the examples of the Hanoverian, Bremen and other widows' societies.

The remaining opinions partly agree with the preceding ones and partly develop misgivings about increasing the contributions or extending the orphans' pensions, which need not be excerpted here.

At the Senate meeting of 12 July, attended by 12 professors including the Prorector, 9 declared themselves unconditionally \textit{in favour of} increasing the contributions, 2 adding that they considered the increase too large; one (who had emphatically opposed it in the written vote) wished to join the majority. — F.'s proposal to extend the orphans' pensions was still deferred pending a closer consideration of the fund's circumstances. — As regards
\SourceLeaf{139}
increasing the widows' pensions, it was decided to obtain an opinion from \textsc{Kritter}\footnote{It does not appear that anything was decided as to \textit{the extent to which} \textsc{Kritter}'s advice was to be sought. \textsc{Kaestner} was not present at the meeting.}. Yet the meeting already declared itself \textit{against} the larger pension proposed in the rescript for the six oldest widows, since they were already favoured by V.'s bequest.

The consultation of p. \textsc{Kritter}, conducted through a letter from P. whose draft is among the records, was in fact a very limited one. After an account of the widows' fund's principal arrangements given only in very general outline, just two questions are put to \textsc{Kritter}: I) By what principle and ratio the maximum number of widows in a society of this kind should be determined, and II) by how much this maximum number of widows' pensions to be paid should be increased if, when there is no widow, or after her earlier death, entitlement to the pension passes to any orphans there may be and continues until the youngest child reaches the age of 20. The current number of all participants in the fund, and of the married men among them, is given, exactly as in the rescript's enclosure cited above, as 36 and 26. It is added that these numbers and their ratio are variable and could hardly be subjected to a rule of probability; the letter concludes with an offer to communicate immediately any further data the person consulted might need from previous experience concerning the ratio of participants to widows.

I enclose a complete copy of \textsc{Kritter}'s answer, or his ‘opinion’, dated 19 July\footnote{Opinion on some questions put to me concerning the Göttingen University widows' fund.

Ad I. The body of professors at Göttingen has existed for over 50 years since the University was founded, so that even 10 years ago it could have had the greatest number of widows who, according to the laws of mortality, must have existed for some 22 or 24 married professors, namely 12 widows. This has indeed been shown by the list communicated to me of the growth in the annually increasing number of widows, and would have been shown still better had the body of professors been able to consist of 100 persons. But since, by the nature of the matter, this number was only about the \(4^{\text{th}}\) part of 100, it was also natural that the number of widows from 1775 to 1780 exceeded 12, and from 1781 to 1792 was below 12, because with small numbers the order of mortality cannot occur as it does with large numbers. Nevertheless, one must still assume that the greatest number of widows, in an average of some 10 years, will constantly be about half the number of married professors.

Ad II. Since it is now desired that the orphaned families left by a deceased widow or also by a deceased widower should receive a pension equal to a widow's until completion of the \(20^{\text{th}}\) year, I can determine something about this only from the experience of the Bremen widows' fund. The Bremen society had to expect about the \(6^{\text{th}}\) part more in widows' pensions when it decided to pension orphaned families like a widow and to continue doing so until completion of the youngest child's \(18^{\text{th}}\) year. But since the orphaned families of the professors are to enjoy this until completion of the youngest child's \(20^{\text{th}}\) year, one must surely reckon, against 12 widows' pensions, more than 2 orphans' pensions.

I therefore consider it advisable to add to 12, as the maximum number of widows, at least 2, so that the divisor by which the annual income from the fund's assets and other sources is divided is set at 14. Since there are now only 10 widows, the whole annual revenue of the fund must not be divided among these 10, because otherwise the widows who join later would be shortchanged; instead one must divide by 14. Then within 10 years the fund will have been strengthened to about 25 widows' shares, the interest on which will suffice for one pension more than before, so that, when the true maximum of widows' and orphans' pensions occurs, it will be possible to pay 15 pensions; and should anything remain over, an addition could be given especially to poor widows.

Some allowance ought surely also to be made for possible misfortunes affecting the invested capital, loss of interest and other expenses.

Göttingen, 19 July 1794.\hfill J. A. \textsc{Kritter}.}.

\clearpage
\par\SourceLeaf{140}
Since this opinion and the interpretation given to it form the actual foundation of the arrangement which is the main subject of the 1st division of my memorandum, namely the rule of progression, I shall subject it further below to a detailed and exact examination, and therefore confine myself here, for the time being, to the following remarks.

The records do not show why \textsc{Kritter} speaks at the beginning of his opinion of 22—24 married professors, when P. had expressly mentioned 26, and only that number, in his letter. I suspect, however, that \textsc{Kritter} took those numbers 22—24 as applying to an \textit{earlier} time. To my knowledge, however, no complete registers of the personal circumstances of the members of the widows' fund have been kept in a form from which the number of \textit{married members} at any given time could be obtained. Thus either \textsc{Kritter} merely \textit{inferred} those numbers by a rough estimate from the number of all participants at an earlier time, or they rest on particular communications, which by the nature of the matter can then refer only to times not many years before, still remembered.

\textsc{Kritter}'s answer to the first question thus amounts, briefly, to saying that for the \textit{time} at which the maximum had occurred one could reckon one widow for about two existing marriages, hence for those 22—24 marriages 12 widows; this, he states, had been confirmed by the average of the last 17 years insofar as there had sometimes been more and sometimes fewer than 12 widows. That the number of widows corresponding to the present number of 26 marriages would then be one greater is not expressly stated, but is implicitly contained in this. In answer to the second question he states that, according to the experience of the Bremen widows' fund, where orphans' pensions last only until their \(18^{\text{th}}\) year, one reckons on an increase in the number of pensions by a sixth part; for the fund here, therefore, where their duration is to be 2 years longer, one would presumably have to assume somewhat more. — For the 24 marriages we thus arrive at somewhat more than 14, and for the 26 marriages, once their effect has been fully felt, at 15 according to \textsc{Kritter}'s words, or at somewhat more than \(15\tfrac12\), that is, nearly 16, according to the principles he has stated.

Whether, \textit{quite apart from a closer examination of the content of the opinion}, such a treatment of the subject can be called a \textit{detailed} and \textit{exact} investigation, as \textsc{Kaestner} had considered necessary, I leave aside here. On the basis of this opinion, however, P. now drafted a P. M. in which he shows that if the increase in pensions proposed by the governing board were fixed uniformly for all at 130 Rth., without a further special increase for the six oldest widows, this could be done without any danger to the fund even if the annual contributions were not increased; but that, if the increase in contributions in the manner indicated by the governing board were adopted, the extension of the orphans' pensions could also be introduced with all the greater safety, because in the prevailing circumstances this alteration could not be expected to take effect soon. P. finally closes his submission, to which I have no hesitation in giving my full assent \textit{up to this point}, with the following short addition. Since the subject of my own investigation, namely the rule of progression, here appears on the scene \textit{for the first time}, I copy it here completely and faithfully in P.'s own words:

\begin{quote}
‘In a general increase of the pensions to 130 Rth. there seems to me to be not the slightest danger:
\end{quote}
\SourceLeaf{141}
\begin{quote}
Rather, it also seems to me
\begin{list}{}{\setlength{\leftmargin}{1.8em}\setlength{\labelwidth}{1.4em}\setlength{\labelsep}{.4em}}
\item[3)] possible and useful that it should now be permissible to establish as a permanent rule that the widows' pensions are to be increased each time by 10 Thl. whenever the capital fund has grown by 5000 Thl. and the number of widows has not yet risen above the maximum of 15. It is clear that one can do this, for an increase of 10 Thl. for 15 widows amounts to 150 Thl., and 5000 Thl. at 3 percent yield just as much interest. But that the next time for an increase may come soon, even if our fund receives no extraordinary inflows, can at least be calculated as highly probable. Since at present we have only 10 widows to pension, over 1000 Thl. must remain in the fund every year if the new addition to the contributions is approved, and consequently 5000 Thl. must already have been added to the capital fund in 5 years, if the number of widows has not increased in the meantime; but even if one assumes the highly improbable case that the number were to increase each year by one widow until it had reached the maximum of 15, it could still scarcely take as long as 10 years.
\end{list}
It might at least be good if this circumstance were mentioned in the report to the Royal Government.’
\end{quote}

\noindent\hspace*{\parindent}Since what is necessary concerning the essential content of this article will be given further below in examining \textsc{Kritter}'s opinion and the conclusions attached to it, and in other places, only a few incidental circumstances will be touched upon here.

I. What is striking, coming from the pen of the curator of the widows' fund, is the \textit{incorrect} statement of the number of widows, or rather of pensions. At that time there were not 10 widows, nor 10 pensions, but 8 widows and, counting the children of Professor B., who had died on 8 June 1794, a total of 9 pensions. Nor can this inaccuracy be explained by supposing that the curator had not yet learned of the loss of the widow (M.) who had most recently died away from here (at Halle); for it is found that the amount of the pension for the last half year (Michaelmas 1793 to Easter 1794) was collected on the heiress's receipt, countersigned by P. and dated 3 May 1794.

II. The closing line (‘It might at least be good, etc.’) leaves us somewhat in the dark as to what the copied article is actually to be taken for: a formal motion put forward for a decision, or merely an idea thrown out. Neither the rescript nor the preceding deliberations had spoken of a definite rule for the variable pension rate applying for all future time. This was therefore a \textit{fourth} subject, newly added to those already under deliberation, and one which, being in no way less important than the other three, required the most careful examination from every side. Anyone putting forward a motion directed specifically to such an end is surely aware of the importance of the matter, which is scarcely brought out sufficiently by describing so vital a question as ‘this circumstance’. In the case of a remark, however, which has merely the character of a thought thrown out incidentally, one is more indulgent towards an inaccuracy that has slipped through inattention, and towards wording that is still defective. The numbering (3) should not mislead us here. In his paper P. does not \textit{count} the proposals, but the conclusions he derives from the rough calculations given beforehand. His No. 1 contains \textit{the} conclusion that all objections raised or to be raised against extending the orphans' pensions are disposed of if the proposed increase in contributions is adopted; and his No. 2, that the general increase of the pensions to 130 Rth. could indeed appropriately take place at once, whereas the exceptional increase to 150 Rth. for the six oldest widows would be neither just nor advisable.

\par\SourceLeaf{142}
In such circumstances the importance of the office of the chairman of a deliberative body becomes evident: he must distinguish the individual questions sharply, put each in its proper place, and submit them for deliberation and a vote in clear wording that excludes every ambiguity.

In the present case this task fell to F., as the prorector then in office. On 22 July he circulated the rescript, \textsc{Kritter}'s opinion and P.'s P. M. among all the professors, with a request which I give here in full in F.'s own words:
\begin{quote}
You are requested to state in writing whether you agree to P.'s entire proposal, or to express your views on the individual questions, namely 1) to what extent the increase in pensions seems just and advisable? 2) Whether an extension of the duration of the pension after the parents' death until the youngest child's \(20^{\text{th}}\) year is desired? 3) Whether the increase in annual contributions to 10 Thl. C. M. proposed by the Royal Government is approved, without condition; or subject to the condition in No. 2.
\end{quote}
\noindent\hspace*{\parindent}One sees that the last article of P.'s P. M. (above, p. [136]) is not mentioned by a single word. I myself now have no doubt that F. may have regarded it (perhaps not sufficiently appreciating the great importance of ‘this circumstance’) as an appendage already included in his No. 1: but I have just as little doubt that this failure to mention it, especially in contrast with the precisely logical form in which F. presents his third question, contributed greatly to pushing that main question into the background for many, perhaps for most, of those voting. I therefore thought it necessary to touch here on these incidental circumstances, insignificant in themselves, because they make more intelligible the otherwise so striking fact that of 41 voters not a single one entered into a discussion of that main question (unless one wishes to count E.'s vote on p. [139] as such); indeed, most voters did not mention it at all, and in fact only two voters mentioned it at all in an entirely unambiguous way.

These written deliberations (from 22 July to 6 August) are very voluminous, and some individual votes very detailed; but they turn almost exclusively on F.'s questions 2 and 3, which met with much opposition, especially the last; also on some new proposals introduced in the course of the deliberations, notably that of abolishing the existing freedom to join the widows' fund only later on paying double the contributions in arrears, a proposal which some voters supported and others emphatically rejected. I shall cite only a few of these votes which are more closely connected with my subject.

R. declares himself averse to all changes in general, but intends to accept the decisions of the majority. Although he does not mention P.'s Art. 3 at all, he does mention the underlying question of principle, on which he very firmly opposes the assertion made by P. in the earlier vote (above, p. [133], l. [21]).

He cannot, he says, convince himself of the correctness of the principle that, when the present widows' pension is increased, care must be taken that no necessity should arise later to reduce it and give future widows less than the present ones receive. This principle would certainly be correct if (as with other widows' funds) the fund's existence rested solely on the contributions. But since the professors' widows' fund is a benefaction, the contributions count for almost nothing, and participation in the benefaction is a condition of every professor's appointment, the far more natural principle is
\begin{quote}
Every widow receives the highest possible pension that the fund permits during her lifetime.
\end{quote}
\par\SourceLeaf{143}
On this principle no one has reason to complain, whether the fund rises or falls. If one says that future widows may receive less if the fund falls, he (R.) answers that present widows may receive less than future ones if the fund rises, and that this latter case is more probable than the former.

Thus R., as one sees, implicitly counters P.'s assertion that a future widow would suffer an injury if she received less than an earlier one had received, by replying that one could then, with exactly the same right, assert that a present widow would suffer an injury if she received less than a future one.

\textsc{Sch.} repeats the principle just cited (‘Every widow receives the highest possible, etc.’), adding: ‘H. H. R., it seems to me, has made this proposition evident, to which I refer. \textit{It also underlies No. 3 of P.'s proposal}’. After \textsc{Sch.} has also emphasised that the fund is a benefaction, a part of the salary, and that participation in it involves a kind of compulsion, albeit mild and just, he continues:
\begin{quote}
From this difference it follows, among other things, that the proposition ‘we owe present widows \textit{as much} as future ones, and conversely’, if \textit{as much} is meant to express the cash amount, is not applicable here. The fund has something of the character of shares, rising and falling under the sway of circumstances.

Increase of the widows' pensions: Mr. C. R. P. has determined the amounts of these (\textit{as also of the reduction}) by an unalterable rule.
\end{quote}
\noindent I have copied these two passages word for word because it follows from them, and in particular from the two which I have underlined twice, quite indisputably that \textsc{Sch.} understood P.'s Art. No. 3 in the sense of the first interpretation (above, p. [129]). Several others who voted subsequently, such as B., H., O., R., T., agreed with \textsc{Sch.}'s vote, although without specifying the individual questions. On the other hand, in F.'s vote to be cited [on the following p.] one recognises the second interpretation, which has also been followed in practice since 1837; and I therefore think that the wording of the rule of progression, which, as the comparison shows, passed unchanged into the rescript of 20 November 1794, can quite fairly be called \textit{unclear}.

Apart from \textsc{Sch.}, only M. mentioned our question (P.'s 3) expressly and unambiguously; but he says nothing more about it than that the \textit{establishment} of a rule for the future rise in the pension, as recommended by P., seems particularly important. One could say that, strictly speaking, this contains only an approval of the end, but not yet definitely an approval of the means proposed by P., nor a statement of the sense in which M. understood the latter. Without attaching any weight to this, however, I do not wish to leave unmentioned that \textsc{Meiners}, in his well-known work on the constitution and administration of German universities, p. 95, cites the existing rule of progression, just as \textsc{Brandes} does (see above, p. [129]), with the words: \textit{as long as} the number of widows does not exceed 15.

From P. himself we have nothing further on our question than the article given above on p. [136], Art. 3. If I may dwell a moment longer on the question of the sense in which P. himself understood it, I draw attention to the fact that the words ‘It is clear that one can do this’ admit of only two interpretations: namely, either P.'s view was that such an increase
\begin{quote}
should remain valid only as long as the number 15 had not yet been exceeded, but after it was exceeded should either cease again or be modified in a suitable way
\end{quote}
\noindent or P. considered the exceeding of the number 15 impossible, or at least so very improbable that taking such a case into account was entirely unnecessary.

\par\SourceLeaf{144}
A subtle scrutiny of the wording might perhaps find reasons in favour of the first hypothesis; but I shall dwell on this all the less, since I myself cannot regard that hypothesis as admissible, chiefly because P. would otherwise contradict his own principles (above, p. [133]). I believe rather that, misled by \textsc{Kritter}'s opinion, — or, as one may also say, and as I shall soon show in detail, by his mistaken understanding of this opinion — he regarded the number of 15 pensions as an impassable or almost impassable barrier, under whose protection he could make his plan in complete safety.

I find a reflection of similar confidence in E.'s vote, which is distinguished by being the only one to mention the fatalistic number 15, and whose essential content, insofar as it belongs here, is as follows.

F.'s two questions 1 and 2, says E., must be decided solely by the actual fund and its yield, compared with \textit{the tested} principles so convincingly presented by H. P. It might be that the extended duration of the orphans' pensions would cause the highest number of widows, 15, to be exceeded, which, as incompatible with the fund's safety, must absolutely never be allowed to happen. He therefore considers it advisable to approve the extension of the orphans' pensions only with the express restriction, \textit{as long as the number of pensions is not thereby raised above 15}. This restriction seems all the more necessary because the calculation of the children's circumstances is not supported by experience \textit{as certain} as the observed proportion of widows. I understand this as follows: E., whose understanding of P.'s plan is evidently the exact opposite of \textsc{Sch.}'s, regards it as certain, according to the \textsc{Kritter}-P. theory, that the number of widows can never exceed the calculated number (thus 13); but it is not equally certain that no more than 2 orphans' pensions could be added, and in case this did happen and the total number of pensions would thereby be driven above 15, the restriction of orphans' pensions would have to be reserved.

Similar fears that the number of orphans' pensions might have been estimated too low were also expressed by some other voters; but they were neither acted upon in the final decision nor confirmed by experience so far. In fact, from the establishment of the widows' fund until now, there have never yet been more than two orphans' pensions at the same time. I do not, however, wish to leave unmentioned that during a short part of the year 1776 the number would have risen to 3 if the extension of orphans' pensions until the completion of the \(20^{\text{th}}\) year had already been in force then.

With the \textit{number of widows}, however, matters stand quite differently. The supposed certainty that it could not rise above 13 has been destroyed by more recent experience, since it has already once risen to 22, and even its average during the last 8 years has been somewhat above 19. Long before 1794 the number of widows (again, that is, without counting the orphans' pensions) had once risen to 14, and during a period of five years (1774—1779) had maintained an average of 13. This fact, which could have been known to the curator but certainly not to the voting professors, could, if considered from the only admissible standpoint indicated above on p. [130], l. [4], already have served then to prove the incorrectness of P. and E.'s assumption.

But since the assumption of the number 13 as the highest number of widows rests on \textsc{Kritter}'s opinion, in which half the number of existing marriages is put forward as determining the maximum number of widows, the conclusion seems natural that there may be errors in it, and I have therefore reached the point at which I must subject this opinion itself to criticism.
\par\SourceLeaf{145}\noindent
To make this criticism completely intelligible, I am compelled to give some developments beforehand, which some readers might perhaps find it laborious to follow me through if it is not yet apparent from the outset what they will lead to. It will therefore, it seems to me, be appropriate to put the principal objections to \textsc{Kritter}'s opinion and the conclusions drawn from it at the very beginning here.
\Needspace{28\baselineskip}
\begin{list}{}{\setlength{\leftmargin}{2em}\setlength{\labelwidth}{1.5em}\setlength{\labelsep}{.5em}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}}
\item[1)] The applicability of the ratio of 1 widow to 2 existing marriages to the professors' widows' fund here is not certain; rather, as already remarked above on p. [133], l. [5], it is probable that the circumstances of this fund require one to reckon on somewhat more widows.
\item[2)] \textsc{Kritter}'s assertion [l. 10 of the reprint], even when put forward independently of this assumed ratio \(2:1\), namely that one may assume an average of 10 years already sufficient in every case to indicate very nearly the true ratio applicable to the fund's circumstances, is entirely false, and the incorrectness of this proposition can be demonstrated on theoretical grounds alone, even without appealing to experience.
\item[3)] Far more important than these two objections is the fact that P. has misinterpreted \textsc{Kritter}'s opinion, since what P. understood by the maximum number of widows, and what is denoted by this word when a definite standard ratio between existing marriages and widows is established, and what is actually meant in \textsc{Kritter}'s opinion,
\begin{center}\textit{are two very different things.}\end{center}
To this is added the equally important circumstance
\item[4)] that the numerical results which were admissible for a society of a certain size remaining nearly the same throughout must be substantially altered when that size expands considerably, as has already been discussed in detail above.
\end{list}
\par\medskip\centerline{\rule{.25\linewidth}{.3pt}}\medskip

\noindent\hspace*{\parindent}I begin with the (fictitious) assumption that a society has been formed by the coming together of a very large number of married couples of the most varied ages. Each year a number of marriages will be dissolved by the death of one or the other spouse: let this loss be replaced by a definite number of new married couples joining each year, enough for the size of the society as a whole to remain unchanged. Since the society is assumed to be very large, a proportionately very small part of the widows arising through the husband's death in the course of a year will themselves die during that same year, thus modifying somewhat the number of widows actually present at the year's end. By the end of the second year approximately as many new widows will have been added, but some of the widows remaining from the first year will already have died, so that at the end of the second year the number of widows will not be quite twice as great as at the end of the first. At the end of the third year approximately as many new widows have again been added; but the number present at the beginning of the third year will have suffered a loss almost twice as great as the balance of the second year had shown. One sees that in this way the number of widows does indeed grow continually, but ever more slowly, until it has finally become so great that the annual loss through the widows' deaths balances the increase through the deaths of husbands in the society: the steady state will then set in, the number of widows having reached its maximum and remaining unchanged from then on.

If to the above assumptions we add that both the number of married couples
\SourceLeaf{146}
newly joining each year and the proportion in which the various ages are mixed in such a group remain the same from year to year, and likewise that deaths keep exact pace with the mortality tables, then that steady state will deserve its name in the strictest sense; the number of married couples in the society will remain entirely unchanged, as will the number of widows once it has reached its highest value. It is further clear that, if one imagines a second similar society in which the new entrants are mixed in exactly the same proportion as in the first, but which comprises twice as many married couples, the highest number of widows will also be twice as great; or, to put it generally, the ratio of existing marriages to the number of widows after the steady state has set in will depend not on the size of the association (provided only that it is regarded as remaining constant), but solely on the proportion in which the various ages of the new entrants are mixed; and, if the latter proportion were completely known, the former could be determined a priori by calculation. Moreover, the steady state will set in, if not earlier, at any rate when the original participants have all died, which, if the most extreme cases are to be considered, might possibly be delayed until 80 years after the society first came together. One may, however, assume that after only 45—50 years the actual state will have come very close to the steady state\footnote{\textsc{Kritter}, in his opinion, is already content with 40 years.}. To make the ideas more definite, I shall give certain numbers by way of example; since they are intended only to illustrate the otherwise abstract exposition, however, they make no claim to perfectly exact appropriateness. Let the society consist of 2600 married couples, to which 130 new ones are added annually, while on average just as many leave, namely 70 through the husband's death and 60 through the wife's. Of the 70 widows arising during a year, one dies in that same year, so that at the close of the first year there are 69 widows. Of these, a further 2 have died by the end of the second year, but 69 new widows have again been added, so that 136 are present in all. Of these, 4 die during the third year; and since the newly added widows again number 69, the total at the close of the third year is 201. Progressing in this way ever more slowly, the number of widows may be, after 10 years, 600; after 20 years, 1000; after 30 years, 1200; after 40 years, 1280; after 45 years, 1294; and after 50 years, 1298; a few more are added later, producing the actual maximum of 1300. Here, then, we should have the ratio of existing marriages to the highest number of widows as two to one.

In a real society, where the required conditions hold not with their strict exactness but only on average, things naturally cannot proceed as regularly as in the fictitious one. In the former, not exactly 130 new married couples will join annually, but somewhat more in one year and somewhat fewer in another. Likewise, the various ages of the new entrants will be mixed somewhat differently in one year than in another, or than was assumed in the ideal society; for example, the average age of the men, or that of the women, or the average difference between the two will sometimes be somewhat greater, sometimes somewhat smaller. Finally, deaths in a given number of persons will not follow the mortality tables \textit{exactly}; in one year these will indicate somewhat too few, in another somewhat too many. The result of all this will be that in the real society the number of widows will at one time be somewhat greater than in the ideal one, at another somewhat smaller. A true steady state \textit{in the strictest sense} will never set in in the former, but rather a fluctuation about a mean
\SourceLeaf{147}
state. Thus, at the time when the number of widows in the ideal society would have reached the maximum of 1300 entirely or almost entirely, in the real one there will be fluctuations up and down above and below this number. There may be 1350 at one time, perhaps even 1360, and at another 1250, perhaps only 1240. But it is quite impossible here to set sharp limits and to assert definitely of any number, whichever one may choose, that it could still be reached but the next higher one could no longer be reached. The calculus of probabilities, in its present state, teaches how to reduce such fluctuations to a definite measure, derived, however, not from the extreme but from consideration of all intermediate levels and their relative probability. This is of course by no means the place to pursue this theory further; moreover, its applicability to concrete cases depends on either having mathematically precise knowledge of the determining elements (as is usually the case with games of chance, for example), or having a sufficiently rich body of experience available. Neither holds for subjects such as widows' funds, so that nothing can be done a priori towards such a measurement. But the theory does teach this: to infer from the fluctuations which have occurred in one case those which must with equal justification be expected in another case qualitatively the same but quantitatively different. In their absolute size the fluctuations will be greater in a large society than in a small one; in their relative size the reverse will hold. Thus, if, for example, a society of the above kind had at one time counted up to 60 widows more, at another up to 60 fewer, than the average of 1300, but in such a way that the number 1360, or one close to it, had occurred with some persistence, and likewise the number 1240 or one near it, one would be entitled to infer that in another society, which under otherwise similar circumstances counts on average only 26 married couples, the normal number of widows could just as readily appear increased or diminished by 6. Or, put somewhat differently: just as the number of widows in the large society can fluctuate up and down between 1360 and 1240, it can do so in the small one between 7 and 19; the \textit{absolute} fluctuation, if the size of the large society is 100 times greater than the size of the small one, is ten times as great in the large as in the small; with the \textit{relative} fluctuation, which in the large society (according to the above numbers) would amount to \(4\tfrac8{13}\) percent and in the small to \(46\tfrac2{13}\) percent, the relation is exactly reversed.

So much for the matter itself. As for the name, for the numbers in the examples 1300 and 13 I have just used the designation ‘normal number of widows’ instead of the lengthy circumlocution ‘average number of widows after the steady state has set in’, which will readily be admitted to be not inappropriate; but to my knowledge it is not \textit{usual}. Rather, it is quite common to denote that concept simply by \textit{highest number of widows}, entirely disregarding the irregular fluctuations and considering only the steady state in general as opposed to the preceding time. For anyone with some knowledge of the subject a misunderstanding will not readily be possible here; in any case, this much is certain, and immediately recognisable from the opinion if one reads it with only some attention: \textsc{Kritter} understood the highest number of widows in \textit{this} sense, and only in this sense. P., on the other hand, had something quite different in mind, namely the number beyond which the number of widows should never be able to go with the highest probability. Confusing the two numbers is much the same as confusing the average price of a commodity with its highest price. The objection made above on p. [140] under 3 has thereby been sufficiently proved. But a question about the highest number of widows in P.'s sense of the word is one to which no definite answer can be given at all.

\par\SourceLeaf{148}\noindent
From the earlier experience, however [p. 139, bottom], taking into account that in its first decades the society was much smaller than in 1794, and that this experience belonged to a time when the corresponding steady state must be regarded as not yet fully reached, one could have concluded that a number of widows far exceeding the average of 13 must henceforth be considered quite possible. (It must not be overlooked that nothing I have said here yet includes the further increase of \(\tfrac16\) required by \textsc{Kritter}'s opinion on account of the orphans' pensions.)

Experience has indeed sufficiently refuted \textsc{Kritter}'s assertion criticized on p. [140], no. 2. It is nevertheless useful to trace the error back to its actual, somewhat hidden source. In every application of mathematical calculation, both to natural phenomena and to social conditions, empirical data seldom occur in the pure form in which they are actually needed. They are almost always affected to a greater or lesser degree by disturbances or fluctuations whose changes follow no rule. As everyone knows, one then tries to remove the resulting disadvantage, or at least reduce it as far as possible, by taking the mean of many individual results. One counts on the random fluctuations largely compensating for one another when a large number of cases is used in this way, and assigns greater reliability to the mean value the more individual results are included. This is entirely correct in general, and the consistent further development and careful use of this principle have often yielded the most rewarding fruits, even brilliant results, especially in the natural sciences. But the soundness of the basic principle rests on an essential condition, often enough overlooked even by specialists: the irregular disturbances or fluctuations affecting the individual observations or experiences must be wholly independent of one another. Judging whether such independence exists can sometimes be very difficult, and impossible without a deep understanding of the circumstances. If doubts remain on this point, the weight to be assigned to the final results will also be uncertain.

Suppose, for example, that we were considering a meteorological quantity, such as the amount of rain falling annually at a particular place. This is known to differ greatly from year to year. But the normal value determined by the general local conditions of the place will be recognized with much greater certainty from an average of ten years than if one relied on a single year. The reason is that there is no particular connection between the deviations from the normal value occurring in the individual years. Rather, as experience also confirms, a large negative deviation can occur just as readily in a year immediately following one with a large positive deviation as in any other year.

\Needspace{32\baselineskip}
But this essential condition is absent in the counts of widows in successive years, precisely because a transition from one number to a substantially different one can occur only gradually. Suppose, for example, that in the larger society used above for illustration, where the \textit{average} annual increase is assumed to be 69 and the annual decrease is equally large once the steady state has been reached, the number has fallen to 1240, or that the negative deviation \(-60\) currently occurs. There is then the greatest improbability, bordering on impossibility, that a positive deviation from the normal value will occur in the following year. In a small society such as ours, the widows counted in the following year are very often still exactly the same individuals as in the preceding year, and even after 10 years only the smaller part will generally have been replaced. An average of 10 successive years is therefore not yet a mean of 10 wholly inde%
\SourceLeaf{149}%
pendent observations, and cannot give much more certain information about the actual normal number than the experience of a single year. To estimate the increased weight to be assigned to an average value, it is essential to consider how many wholly independent groups the observations come from. Now, since the average duration of widowhood is about 20 years, even a forty-year average would still provide no very secure guarantee that the fluctuations had been eliminated when determining the normal number empirically. That for forty successive years the number of widows should remain constantly below the normal value corresponding to the society's general circumstances is, at bottom, no more to be regarded as an altogether extraordinary occurrence than a faro player winning twice in succession. The lesson to be drawn is that, on the other side, in this respect 40 uninterrupted lean years are just as readily possible as 40 uninterrupted fat years.

The numerical ratio between existing marriages and widows, assumed for the professors' widows' fund in \textsc{Kritter}'s opinion to be \(2:1\), may differ greatly between societies drawn from different walks of life. If, to begin with, we compare a widows' fund society such as ours with all the existing marriages and widows in an entire country, considering only the general determining factor stated above [p. 140, top], we readily see that more widows must be counted for a given number of marriages in the former than in the latter. Among the great mass of a country's inhabitants, marriages take place at an earlier age on average, and the average difference between the ages of husband and wife is smaller than among university professors\footnote{For our widows' fund I have age data for only 62 married couples, from which the average difference is 9 years. For the whole population of a country one could hardly assume an average difference even half as large.}. Moreover, some members enter our widows' fund already married, whereas in the lists for an entire state all married couples are counted from the time of their marriage. But the effect of these two causes is small compared with the influence of another circumstance left aside in the abstract treatment above, pp. [140 ff.]: widows may leave the count through remarriage as well as through death. In a widows' fund where a widow who remarries loses all further claim to a pension, remarriage among widows tends to be rare. Our fund, in particular, records only a single such case in the whole period of its existence. For an entire country, however, it is assumed on the basis of experience that about a thirtieth of all widows leave the count each year through remarriage, and this substantially changes the ratio of existing marriages to widows. Finally, in a country whose population has been increasing for some time, this increase also has a substantial effect on the ratio of \textit{coexisting} marriages and widows: there will then be more existing marriages per widow than there would be without that circumstance.

It is usually stated as an empirical rule that for an entire country four existing marriages are to be counted per widow. The figures given by \textsc{Quetelet} for Belgium agree almost exactly with this ratio. For the whole Kingdom of Hanover, the counts of 1833—1842 give a somewhat smaller figure, namely 3,74 existing marriages per widow. But if the individual regions are distinguished, very large differences appear; for example,
\SourceLeaf{150}
\begin{center}
\begin{tabular}{l@{\;}r}
in the Landdrostei of Stade .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & 4,21\\
in the Landdrostei of Aurich .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & 3,28\\
in the Berghauptmannschaft of Clausthal .\,.\,.\,. & 2,56
\end{tabular}
\end{center}
\noindent existing marriages per widow.

{\rightskip=0pt plus 1em
In the second half of the previous century, a number of widows' funds were seen to collapse because they had been founded on the assumption (entirely false in light of the remarks above)\footnote{Some, admittedly, also because of \textit{even} grosser errors.} that the ratio of existing marriages to widows found from counts for an entire country could also be regarded as authoritative for widows' funds. \textsc{Kritter} was one of those who never tired of opposing such false principles. But whenever he makes definite statements of his own in his writings, he \textit{either} merely says that \textit{at the very least} one widow must be counted per two marriages (e.g. \textsc{Kritter}'s Vorstellung des bisherigen Erfolgs u. s. w., p. 22); \textit{or} he expressly stipulates (Prufung eines Aufsatzes in der Berliner Monatsschrift, p. 28) that the ratio \(2:1\) may be assumed only if a sixth of all widows remarry and their pensions thereby cease; \textit{or} he gives figures yielding substantially \textit{more} widows than half the number of existing marriages; for example:\par}

\begin{quote}
in the work just cited, p. 27, a calculation gives, for 3293 married couples, 1831 widows,

Prüfung einer kleinen Schrift u. s. w., p. 17, where, for 100 husbands, 60 widows are counted.
\end{quote}
\noindent This same ratio is given in
\begin{quote}
Sammlung dreier Aufsätze über die Calenbergische, Preussische und Dänische Witwenversorgungsanstalten, pp. 30—35.

Sammlung wichtiger Erfahrungen u. s. w., p. 35, where \textsc{Kritter} counts, for 450 husbands, 280 widows.
\end{quote}
\noindent\hspace*{\parindent}Moreover, \textsc{Kritter} nowhere based his figures on actual direct experience (adequate experience of this kind could hardly have been obtained from Germany at that time), but on mortality tables and certain assumptions about the average age relations of those entering the society. These assumptions are in any case no less favorable than the circumstances actually found in our professors' widows' fund.

{\rightskip=0pt plus 1em
I find actual experience from a large group, probably roughly comparable to our widows' fund, in \textsc{Price}, Observations on reversionary payments, pp. 79. 269. 276 (the third edition of this work, of 1773). There, for all ministers and professors in Scotland, an average of 17 years gives 667 existing marriages and 380 widows, thus very nearly in the ratio of 7 to 4. It is also noted that these occupational classes there began to receive the income from their posts at an average age of 27 years, thus certainly earlier than may be assumed on average for professors at German universities. Remarriage among those widows was also less rare than among the widows of Göttingen professors.\par}

Even apart from its small size, the normal ratio applicable to our society cannot be derived from its own direct experience, because the changes in the number of existing marriages within it are unknown. In the whole hundred years of the institution's existence, this number is known for only two points in time: the present moment and, according to P.'s statement (above, p. 132), the time of the deliberations
\SourceLeaf{151}
of 1794. Had it been regularly recorded, for all 204 professors who have so far joined the widows' fund, whether they were married and during which part of their membership, together with the exact ages of both themselves and their wives, this could be used with the mortality tables to determine the ratio in question very accurately by an indirect method. But to my knowledge none of this has been done. The more regrettable this is now, the more confidently one may hope that appropriate measures, taken at least from now on, will spare the person who gives an opinion after another 100 years the same cause for complaint.

So much for \textsc{Kritter}'s opinion, or rather for the part of it directly connected with the subject of my present criticism. I shall return to the second part of the opinion, concerning the increase in expenditure arising from orphans' pensions, in the second division of this memorandum. That the first part of \textsc{Kritter}'s opinion touches only the surface of the subject will, I think, have been sufficiently shown by the preceding discussion. Reflections or conjectures about how \textsc{Kritter} came to give so superficial an opinion, not even in agreement with his other public statements, would take me too far here. Nevertheless, I am inclined to believe that if, instead of restricting matters to putting two specific questions,
\begin{quote}
one of which, moreover, admitted no definite answer at all in the sense intended by the questioner, they had allowed p. \textsc{Kritter} to take part in the further deliberations, in whatever form, or had at least consulted him on the suitability of the plan they thought could be based on his opinion, with a full account of all the circumstances,
\end{quote}
\noindent the question of the rule for all future pension increases would not have been so hastily snapped over the knee as it was\footnote{The number of instances of lax handling of business cited or hinted at in my account above could easily have been increased further, but I considered this as unnecessary as it was unpleasant.}. But none of this was done. \textsc{Kritter} received a fee of 4 Thl. 24 mgr. from the widows' fund for his opinion, just as P. received, in the ministerial rescript of 20 November 1794, a commendation for his well-prepared memorandum.

This rescript approved the proposals made, but stipulated, concerning the increase in pensions, that if, contrary to expectation, \textit{unfortunate circumstances} should later make a reduction in pensions necessary, the widows then present must accept it. Ratification on each occasion was also reserved for future pension increases to be made under the progression rule. \textsuperscript{.} It seems noteworthy that only a necessity arising from unfortunate circumstances is considered here, and not one that might arise from too large a number of widows. Was such a case considered impossible, or was the regulation understood in the same sense as \textsc{Sch.} understood it, with a reduction of the pension in such a case regarded as self-evident? The same reservation was repeated when the first increase was ratified (1799 May 23), but only circumstances that might make another reduction necessary were mentioned in general, without the qualification ‘unfortunate’. In later instances of ratification, so far as I have been able to find, the reservation was not repeated.

\par\SourceLeaf{152}
It now remains for me to consider a little more closely several points, some of which have already been touched on above.

We have seen above how P. and R. held entirely opposite views on a basic principle (pp. [133] and [137]. When the latter speaks on p. [138, top] of a rise and \textit{fall} of the \textit{fund}, I suspect that he really meant only the \textit{income} from the fund. For it seems to me that, insofar as the institution is a benefaction, it is the strict duty of its management to ensure that the principal from which the benefaction flows is preserved intact. Even the losses on loans of capital that cannot from time to time be avoided despite every precaution make it impossible to ensure this unless, besides preservation, some gradual increase is also made the aim, always preferring to do a little too much rather than too little. In this way the \textit{whole body} of later recipients will not be shortchanged relative to the whole body of earlier recipients, but will rather tend to be better off. This is an advantage that the present recipients can all the more readily wish them to enjoy, since they themselves enjoy the fruits of similar restraint by \textit{their} predecessors. Fairness also requires an effort, through appropriate measures, to offset as far as possible the inevitable fluctuations in the number of recipients, which are proportionately very large in a small society. By contrast, P.'s demand that no future \textit{individual} recipient should ever receive less than any earlier recipient has received seems to me to have no basis in right for a society that, as \textsc{Sch.} very rightly observed, will always retain something of the character of a joint stock company. In any case, and this is the main point, such a demand cannot be met, if it is to count as unconditional, without the most obvious unfairness toward the present recipients. It is evident: the greater the certainty required that this case should never occur, the less may be given to the present recipients. The most extreme cases for the possible number of recipients would have to be considered, from which P.'s assumptions, as shown above, were far removed. This becomes still more striking in the estimates below on p. [150], based on an increased number of participants. Even in 1794 this eventuality could have been included among the future cases that were not merely possible but even probable. For at that time the total number of university professors was 45\footnote{One of them, K., died before the deliberations had ended, on 1794 August 21. Now (in the autumn of 1845) there are 57. But the number of married members of the widows' fund has increased in a much greater proportion, from 26 in 1794 to 42 in 1845.}, and fifty years earlier only 25. It is impossible to determine in advance what limits the continually increasing needs of the times will reach.

The second point concerns the interpretation of the progression rule in \textsc{Sch.}'s sense. When \textsc{Sch.} says [p. 138, line 19] that P. had determined the amount of the increase, and likewise of the reduction, by an unalterable rule, this necessarily presupposes the first interpretation on p. [129], but \textsc{Sch.} nevertheless concedes too much. An unalterable rule for reduction was contained in it only insofar as it specified \textit{when} a reduction must occur (namely, on that interpretation, immediately after the number of 15 pensions was exceeded), but not yet the \textit{size} of the reduction. This incompleteness could, it seems to me, most suitably have been supplied, given the circumstances at that time, by a provision worded as follows:
\begin{quote}
Whenever the capital assets have increased by 5000 Rthl., an increase in pensions takes place, amounting to 10 Rthl. for each individual pension if and for as long as no more than 15 pen%
\SourceLeaf{153}sions exist, but otherwise to a total sum of 150 Rthl., to be divided equally among the individual pensions. The same applies to each subsequent increase.
\end{quote}
\noindent In this way it would not even have been necessary to make the \textit{beginning} of an increase depend on the condition that the number of pensions should not exceed 15. In this respect, this form of provision would even have proved more advantageous to the widows. If a small excess persisted, the loss arising from the obligation to share the previous total increase among more recipients would soon be compensated, or more than compensated, by a new increase, whereas in such a case a new increase is not admissible at all under P.'s rule on the second interpretation.

Moreover, I am inclined to believe that the amended wording above, had anyone thought of proposing it at the time, would also have had to satisfy P. For his assumption that 15 was the highest number of pensions that could occur was either correct or incorrect. In the first case the amendment had no effect at all and was therefore immaterial; in the second it was necessary.

The consequence of such a rule would have been that people would have become accustomed to regarding the pension as composed of two parts: an unchangeable part and an allowance that could from time to time grow with the capital assets, but might also fall back somewhat in the process. The latter, however, would then follow a truly unalterable, simple rule by which each widow could easily check the matter herself. I have already drawn attention above on p. [131] to the distinction between such a reduction governed by a rule and one occurring under the receipt clause owing to the fund's inability to pay.

Thirdly, it seems well worth stating the causes to which the rapid and uninterrupted rise in the prosperity of the widows' fund over a period of more than forty years must be attributed. I find that this rise was especially favoured by the combined effect of two circumstances: one had not been counted on at all in 1794, while the other, at least, ought not to have been counted on.

The first cause is the rise in the rate of interest, which began only a few years after that date. As I have shown, it was then believed that only 3 per cent could safely be counted on. But already in 1799 the Curatorium remarked, in the rescript of 23 May cited above, that opportunities for safe investment at 4 per cent were by no means rare, and even offered its own help with this. Somewhat later, however, the rate of interest generally rose to 5 per cent and remained at that level for the greater part of the widows' fund's capital over a long series of years.

The second cause is that, over that long period, the number of pensions remained \textit{below} the expected mean (15); indeed, one must say \textit{considerably} below the expected mean if, following the more plausible estimate on p. [145], one takes this to be 17 (namely, \(\tfrac{4}{7}\times26\) widows, with an addition of \(\tfrac{1}{6}\) on account of the orphans). It has already been mentioned above on p. [144, line 7] that this occurrence should by no means be regarded as something very extraordinary. But it would have been no more extraordinary if exactly the opposite had occurred and, for example, only 20—25 years after that date of 1794, the mean had been considerably and persistently exceeded on the other side. In such a case the rapid increase in the fund's assets would have given way to a very slow one, perhaps even to a standstill, or indeed to the need to resort to the receipt clause if a sharp fall in the rate of interest had occurred at the same time.

A higher number of widows has in fact already been present for a number of years, p. [126, line 23] and
\SourceLeaf{154}
p. [128, line 29]; but the rate of interest, though it has fallen far from its former level, is still high enough for the fund to remain able to meet that higher number of pensions. In general, this high number, even if it had risen by one or a couple of pensions more, is in itself, and insofar as it is regarded merely as an unusually large fluctuation above the mean of 15 or 17, far less serious than \textit{the} circumstance to which I now turn
\begin{quote}
that the mean number of pensions, whether 15 or 17 is regarded as the most plausible, is valid only so long as the association does not grow beyond its size in 1794, and that this validity has now ceased altogether, since its size, measured by the number of married members, is more than 60 per cent greater than at that date.
\end{quote}
\noindent\hspace*{\parindent}This measure cannot be applied to the interval between 1794 and 1845, since the number of married members is not known. But so far as can be inferred from changes in the total number of all members, the size of the association, taken as a whole and apart from some fluctuations back and forth, was no greater up to about 1831, but rather somewhat smaller, than in 1794; and only in the last few years has the increase become \textit{very considerable}. The association's increased size is therefore in no way causally connected with the recent high number of widows, as already remarked above [p. 128].

The fourth point still to be considered here, and, as it were, the keystone of the first division, is to make an estimate of the future course of the number of widows in general, insofar as such an estimate can be reached along the path followed so far. The total number of professors is now 57; of these, 51 participate in the widows' fund, and 42 of them are married. If one first makes the estimate on the hypothesis that seems most appropriate to the circumstances of the professors' widows' fund here, namely, that for every 7 existing marriages, 4 widows are to be reckoned, the calculation gives 24 widows. This means that, once the society of that size has reached the steady state, the average number of widows will be 24. According to \textsc{Kritter}'s opinion, a further sixth would have to be added on account of the orphans' pensions; I shall, however, allow only an eighth, thus setting the average number of pensions in the steady state \(=27\). Admittedly, the steady state is to be expected only after 45—50 years; but one would be greatly mistaken in regarding its being so far off as a strong reason for reassurance. For long before that, the limiting state has been approached so closely that the difference no longer matters much. Compare the figures given above on p. [141] for the gradual rise in the number of widows: without claiming strict accuracy, they can nevertheless give some idea of the course of events. If one then considers that the society's former size had already given 17 pensions as the normal number (at the ratio \(7:4\)), and that what is at issue here is therefore only the gradual development of the increase estimated at 10, one will readily understand me when I must assert that after only about 25 years one must be prepared for 25 pensions as the \textit{mean}. To this must now be added the widening of the range owing to fluctuations, to which it is impossible to set sharp limits. But this much is certain: a fluctuation of 7 pensions above and below the mean must be included in the estimate as something by no means extraordinary, since earlier precedents establish that a fluctuation at least as large in proportion has actually occurred. The result of these considerations is therefore that one must expect to find the number of pensions around the year 1870 between 18 and 32, without being able to determine in advance \textit{where} within this wide range; that reaching either extreme must not be regarded as something very extraordinary; and finally, that these figures must later be increased a
\SourceLeaf{155}
little further, so that after a longer time the range must be designated by 20—34. That is all that the calculus of probabilities can teach, \textit{so long as the society is considered, as it were, only in the aggregate.} Some may perhaps think that this is little! I should think otherwise. It is very important to know the extent of the expectations one is entitled to have, and not to abandon oneself to an unfounded sense of security. Let us consider the two extremes. It is \textit{possible} that after 25 years the number of pensions has still not exceeded 18, and remains at that level, or only very little above it, for quite some time longer. The number of pensions may also first fall from its present level (19), and thus, from now until 1870, average appreciably below 18. In this way the fund can gather strength with which, when the tide turns only after a long time, it can withstand even the extreme cases on the other side. The worst thing would actually be if these favourable assumptions were realised to an even greater extent; I mean, if in the meantime the number of pensions were once again to fall below 16, so that under the existing statute the fund would be burdened with a further pension increase of 10, 20, perhaps even 30 Rthl. — If, conversely, as is equally possible, the number of pensions were after only 25 years to have risen to or near 32, a rough estimate suffices to show that, apart from quite extraordinary inflows, the fund will be unable to meet such demands, but will be compelled, presumably even earlier, to declare its inability to pay.

It goes without saying that the estimates become somewhat more favourable if, instead of the ratio \(7:4\), one assumes \(2:1\). One would then after 25 years have to expect a range of 16—28 pensions, and 18—30 after a still longer time.

Finally, I must remark that it is tacitly assumed here that the size of the association will remain at its present level from now on. If it increases further, one must be prepared for proportionately still larger numbers; if, on the other hand, it decreases again, some deduction from the above results will also be permissible. But by the nature of the matter, it seems unlikely that a \textit{considerable} decrease could occur except after a long time.

\Needspace{5\baselineskip}\pdfbookmark[2]{Second division}{en-witwen-II-2}
\begin{center}\textit{Second division.}\end{center}
\noindent\hspace*{\parindent}
Since I have already described in detail, in my opinion of 8 January of this year, the paths to be followed in drawing up the balance sheet of the widows' fund, and found no reason for alterations when carrying out the work, I need only refer to that opinion. I shall merely remark here that the essence of the method consists in determining the present monetary value of the fund's obligations under the three headings
\begin{quote}
Obligations towards the present 19 widows,\par
Obligations towards the widows (and orphans) of the present 51 members,\par
Obligations towards the widows and orphans of those joining in the future,
\end{quote}
\noindent where, under the second and third headings, the present monetary value of the contributions made in return is to be deducted. I shall first give some general explanations here.

The date to which all future payments are referred by discounting has been chosen as 1 October 1845. It is assumed that the widows and members have already respectively received their pensions and paid their contributions falling due by that date.
\par\SourceLeaf{156}
For the calculation I have used the highly valuable mortality tables that \textsc{Brune} derived from the experience of 31500 married couples in the Prussian widows' fund. These tables are deficient only for the deaths of men at the highest ages, since the fund's records contained insufficient data for this purpose. I have therefore preferred to reckon deaths among men over 80 according to the same proportions that the tables give for the female sex. To calculate the modifications in the value of widows' pensions arising from taking minor children into account, where such children are present, I have used \textsc{Deparcieux}'s mortality tables for the children. The choice of tables, both for the mortality of children and for that of men at the highest ages, has, however, only a very small influence on the results of the calculation.

All the results depend essentially on the rate of interest on which they are based. To leave nothing to be desired here, I have therefore carried out all the calculations both at a rate of 4 per cent and at one of \(3\tfrac{1}{2}\) per cent, although this exactly doubled the work. The currency amounts are always to be understood as gold. Throughout, the calculation has been carried to fractions of a thaler, but these fractions have been omitted in the present copy. This may here and there produce a difference of one or a couple of units in the sums. I mention this minor circumstance here only so that anyone who might check one or other sum should not take such differences as signs of inaccurate calculation, since, quite the reverse, they result from the greater precision observed in the calculation.

\Needspace{6\baselineskip}\pdfbookmark[3]{I. Calculation of the monetary value of widows' pensions}{en-witwen-II-2-I}
\par\medskip\noindent I.\quad Calculation of the monetary value, discounted to 1 October 1845, of widows' pensions.\par\smallskip
The total number of cases in which pensions have been granted since the establishment of the widows' fund until now is 68. To make my work as easy to follow as possible, I have given them consecutive numbers. The figures in the following table express the sums that would have to be paid to the individual widows if their claims were to be settled, or, conversely, the sums the widows would have to pay in if they wished to purchase an entitlement such as they now possess. The calculation is based on the present pension rate of 250 Rthl., except for No. 58, where it amounts to 200 Rthl. The widows 50. 53. 58. 64. 68 have children under 20 years of age, who have been taken exactly into account in the calculation, as has the fact that pensions are always still paid for the full month in which a recipient leaves.

\begin{center}
\footnotesize\setlength{\tabcolsep}{3pt}
\begin{tabular}{r|c|r|r||r|c|r|r}
\multicolumn{2}{c|}{}&\multicolumn{2}{c||}{\shortstack{Present value\\of the pension.}}&\multicolumn{2}{c|}{}&\multicolumn{2}{c}{\shortstack{Present value\\of the pensions.}}\\\cline{3-4}\cline{7-8}
No.& &\(3\tfrac{1}{2}\) per cent&4 per cent&No.& &\(3\tfrac{1}{2}\) per cent&4 per cent\\\hline
29&L.&957 Thl.&941 Thl.&58&G.&3172 Thl.&3000 Thl.\\
31&S.&1756 ,, &1708 ,, &59&W.&2850 ,, &2732 ,, \\
41&W.&1122 ,, &1101 ,, &60&S.&2606 ,, &2507 ,, \\
44&F.&2543 ,, &2448 ,, &62&B.&1648 ,, &1605 ,, \\
50&H.&3987 ,, &3759 ,, &63&G.&2113 ,, &2045 ,, \\
51&S.&735 ,, &725 ,, &64&M.&4170 ,, &3932 ,, \\
52&P.&2352 ,, &2270 ,, &65&H.&3026 ,, &2894 ,, \\
53&M.&2789 ,, &2676 ,, &66&H.&1916 ,, &1859 ,, \\
55&H.&2813 ,, &2698 ,, &68&M.&4175 ,, &3936 ,, \\\cline{5-8}
57&S.&1798 ,, &1748 ,, &\multicolumn{2}{c}{Total}&46529 Thl.&44582 Thl.
\end{tabular}
\end{center}

\SourceLeaf{157}
\Needspace{6\baselineskip}\pdfbookmark[3]{II. Valuation of obligations towards present members}{en-witwen-II-2-II}
\par\medskip{\raggedright\noindent II.\quad Valuation of the present monetary value of the widows' fund's obligations towards its present members.\par}\smallskip
As with the widows, I have also given all the members of the widows' fund consecutive numbers in the order in which they joined. Following throughout the path outlined in the place cited, I must first consider the 42 married members and, to begin with (which forms, as it were, the core of the investigation), determine the present monetary value both of the contributions they are obliged to pay and of the pensions their present wives will receive if they outlive their husbands, according to the principles of the calculus of probabilities and the mortality tables. Here I bring together on one page, in a table, the results of a long labour.

\begin{center}
\scriptsize\setlength{\tabcolsep}{1pt}
\begin{tabular}{r|c|r|r|r|r||r|c|r|r|r|r}
&\shortstack{Present\\married\\members}&\multicolumn{2}{c|}{\shortstack{Interest rate\\\(3\tfrac{1}{2}\) per cent}}&\multicolumn{2}{c||}{\shortstack{Interest rate\\4 per cent}}&&\shortstack{Present\\married\\members}&\multicolumn{2}{c|}{\shortstack{Interest rate\\\(3\tfrac{1}{2}\) per cent}}&\multicolumn{2}{c}{\shortstack{Interest rate\\4 per cent}}\\\cline{3-6}\cline{9-12}
No.&&\multicolumn{2}{c|}{\shortstack{Present monetary\\value of}}&\multicolumn{2}{c||}{\shortstack{Present monetary\\value of}}&No.&&\multicolumn{2}{c|}{\shortstack{Present monetary\\value of}}&\multicolumn{2}{c}{\shortstack{Present monetary\\value of}}\\
&&Pensions&\shortstack{Contri-\\butions}&Pensions&\shortstack{Contri-\\butions}&&&Pensions&\shortstack{Contri-\\butions}&Pensions&\shortstack{Contri-\\butions}\\\hline
&&Thl.&Thl.&Thl.&Thl.&&&Thl.&Thl.&Thl.&Thl.\\
109&L.&1752&59&1634&58&174&H.&1175&120&1053&114\\
135&O.&1509&85&1386&83&175&R.&1154&142&1007&134\\
138&C.&1846&70&1706&68&177&W.&1117&131&991&124\\
139&U.&937&109&854&104&180&T.&1064&132&944&125\\
140&H.&1451&106&1310&101&183&V.&943&148&824&139\\
141&L.&1091&93&1004&90&184&B.&1023&146&893&137\\
147&R.&1441&105&1301&101&187&W.&917&134&817&127\\
149&G.&1717&101&1545&97&188&S.&867&134&774&127\\
151&O.&1051&130&933&123&189&H.&1138&129&1011&122\\
153&B.&865&109&790&104&190&H.&936&142&825&134\\
155&K.&925&114&840&109&191&D.&892&123&804&117\\
156&S.&853&114&776&109&192&R.&943&139&848&131\\
160&H.&1376&123&1221&117&193&G.&1047&148&907&140\\
161&B.&876&120&795&114&195&D.&981&140&866&132\\
164&W.&1359&122&1209&117&197&R.&916&154&791&145\\
167&S.&995&140&878&132&198&W.&1072&144&936&136\\
168&K.&1345&135&1173&128&199&F.&1127&127&1005&120\\
169&Z.&1118&134&988&127&200&L.&861&153&749&144\\
170&R.&1541&99&1397&96&201&W.&1073&145&935&137\\
171&C.&1193&105&1084&101&203&B.&932&127&835&121\\
173&F.&1120&127&998&121&204&E.&787&146&729&138\\\cline{6-12}
\multicolumn{6}{r}{Total}&\multicolumn{2}{c|}{Thaler}&47324&5203&42366&4945
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}I increase the total value of the widows' pensions by a sixth of itself on account of the orphans' pensions, not so much because \textsc{Kritter} assumed this ratio in his opinion as because it follows very nearly from my own discussion of the experience of our widows' fund [p. 154]. The total value of the contributions is then deducted, giving the net value of the fund's obligation towards the 42 married members. Finally, an addition is made simply pro rata for the 9 members who are now unmarried. These calculations are then as follows:
\begin{center}
\footnotesize\setlength{\tabcolsep}{3pt}
\begin{tabular}{l r|r}
&\shortstack{Interest rate\\\(3\tfrac{1}{2}\) per cent}&\shortstack{Interest rate\\4 per cent}\\
\shortstack[l]{Widows' pensions of the 42\\married members}&47324 Thl.&42366 Thl.\\
Orphans' pensions . . . . . . . . . . . . . . . . . . . . . .&7887 ,, &7061 ,, \\[5pt]
Pensions . . . . . . . . . . . . . . . . . . . . . . . . . . .&55211 ,, &49427 ,, \\
Contributions . . . . . . . . . . . . . . . . . . . . . . . . . . . .&5203 ,, &4945
\end{tabular}
\end{center}
\SourceLeaf{158}
\begin{center}
\footnotesize\setlength{\tabcolsep}{3pt}
\begin{tabular}{l r|r}
&\shortstack{Interest rate\\\(3\tfrac{1}{2}\) per cent}&\shortstack{Interest rate\\4 per cent}\\
\shortstack[l]{Net obligation of the fund towards\\42 married members}&50008 Thl.&44482 Thl.\\
\shortstack[l]{On that basis, proportionately, towards\\9 unmarried members . . . .}&10716 ,, &9532 ,, \\[5pt]
\shortstack[l]{Total value under the second heading\\ . . . . . . . . . . . . . . . . . . . . . . . .}&60724 ,, &54014 ,,
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}I have already cautioned in my opinion, mentioned several times, that such a valuation cannot be accorded quite the same reliability as the calculation of the obligations under the first heading. For several circumstances arise in our widows' fund whose effect cannot be calculated in advance at all, and cannot even be estimated in the absence, for earlier times, of records such as those mentioned on p. [145, bottom]. I identify the remarriage of members after their wives' deaths as the most influential of these circumstances. For the wives' dying before their husbands is already among the chances taken into account in the calculation, and so every remarriage is a newly added charge on the fund's account that lies outside the calculation. On the other side, any other departure of a married member, for example through an appointment elsewhere, benefits the fund's account as an unestimated relief. The fact that widowed members who do not remarry nevertheless usually continue paying their contributions for at least a time after their wives' deaths belongs to the same category, although it is of little significance. Finally, perhaps the calculation for the presently unmarried members based on the average result for the married ones is somewhat too high. The body of unmarried members at any given time will usually be so composed that one or other of them is likely never to marry at all. This is, however, at least partly offset by the fact that the later the marriage takes place, the more probably one must presume that the wife will survive and have a long widowhood.

Although it is impossible to estimate in figures beforehand the effect of these various circumstances, one may nevertheless regard it as probable that they largely compensate for one another.

\Needspace{6\baselineskip}\pdfbookmark[3]{III. Valuation of obligations towards future members}{en-witwen-II-2-III}
\par\medskip\noindent III.\quad Valuation of the present monetary value of the fund's obligations towards all members joining in the future.\par\smallskip
For this third heading, the fund's past experience offers a highly valuable aid; indeed, without this experience an estimate would be quite impossible. My procedure is as follows.

For each member who joined by Michaelmas 1804, up to and including No. 108\footnote{My decision to go precisely this far and no further was deliberate, but it would take me too far to develop the reasons here in detail.}, I have reduced both the value of the contributions and that of the pensions received by their surviving dependants to the time of their entry, discounting at two different rates of interest, but with the following modifications, necessary for the use to be made of these calculations:

1) The annual contributions and the pensions have been reckoned, not as they were actually paid, but at their present levels, namely 10 Rthl. for the former and 250 Rthl. for the latter.

2) The orphans' pensions, which until 1794 were paid only until the youngest child had completed its 12\textsuperscript{th} year, have been reckoned as though they had lasted 8 years longer. Through investigat%
\SourceLeaf{159}ion in the court archives it has been established that all the youngest children concerned actually reached the age of 20. It may, however, be that somewhat too little has still been reckoned in this way, since at the death of one or other widowed professor or professor's widow there may possibly still have been children between 12 and 20 years of age, who would therefore have been entitled to pensions under the present arrangements and should thus have been included in my calculation: at least, the court records have not established the contrary with certainty in every case. Nevertheless, in any event this could not have produced a substantial increase in the total sum.

3) Among those 108 members there are 7 whose widows are still alive now. For these, I have added to the pension payments they have received so far the future amount already valued above by the calculus of probabilities, after discounting it back from the date 1845 October 1 to the time when the respective husbands joined. Without this procedure I should have had not merely to exclude these members, but, to be consistent, instead of members 1—108, to restrict myself to 1—60, a matter I cannot develop further here.

To save space, I give here not the results of the 108 calculations individually, but only their combined total. One finds
\begin{center}
\footnotesize\setlength{\tabcolsep}{3pt}
\begin{tabular}{l r|r}
&\multicolumn{2}{c}{at the interest rate}\\
&\(3\tfrac{1}{2}\) per cent&4 per cent\\\cline{2-3}
Sum of the discounted contributions . . . . .&13909,00 Thl.&13115,94 Thl.\\
—\quad —\quad —\quad Widows' pensions&67915,80 ,, &59019,67 ,, \\
—\quad —\quad —\quad Orphans' pensions&10945,04 ,, &9878,34 ,, \\
Sum of all discounted pensions . . .&78860,84 ,, &68898,01 ,,
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}It follows first that the (reduced) amount of the orphans' pensions is to be taken as very nearly equal to a sixth of the (reduced) amount of the widows' pensions: in fact, at a rate of \(3\tfrac{1}{2}\) per cent the former is somewhat smaller, but at a rate of 4 per cent somewhat larger, than this \(\tfrac{1}{6}\). It could easily be shown that this small variation in the result with the rate of interest is entirely grounded in the nature of the matter. Since, however, the body of experience is too small for minute precision to be ascribed to the result at all, I have, in the calculation above on p. [152], simply kept to the simple ratio \(1:6\).

One may further say that the combined rights of all those 108 members, valued at the present levels of pensions and contributions and reduced to the times of their respective entries, had the monetary value
\begin{center}
\begin{tabular}{l}
of 64951,84 thalers at an interest rate of \(3\tfrac{1}{2}\) per cent\\
\phantom{of }55782,07 thalers at an interest rate of 4 per cent
\end{tabular}
\end{center}
\noindent or, insofar as such extensive experience can serve as a guide, that on average entry into the fund has a monetary value of 601,40 thalers, or 516,50 thalers, for each individual, according as one reckons interest at \(3\tfrac{1}{2}\) or 4 per cent.

Some readers little acquainted with matters of this kind may perhaps be surprised by the smallness of this result. But much of what seems surprising disappears when one considers that the reduction to each individual's time of entry is the basis here, and that any sum of money appears enormously reduced when discounted over a considerable number of years. I shall illustrate this by the example of \textsc{Heyne}, who paid contributions for 48 years and whose widow received a pension for 21 years and 11 months. On my bases of calculation, the sum of the contributions thus comes to 480 Rthl. and that of the pension receipts to 5479 Rthl. 4 Ggr., and hence the
\SourceLeaf{160}
\textit{net} gain to the family through admission to the fund (not as it actually was, but as it would have been at the present levels of contributions and pensions) comes to 4999 Rthl. 4 Ggr. But if those sums are reduced by discounting at 4 per cent to the time of entry, Michaelmas 1763, they fall as follows:
\begin{center}
\begin{tabular}{l l r l r l}
the contributions&to&211&Rthl.&23&Ggr.\\
the pension receipts&to&527&,,&10&,,
\end{tabular}
\end{center}
\Needspace{24\baselineskip}
\noindent and hence that great gain, in its monetary value at that date, falls to the small sum of 315 Rthl. 11 Ggr. A check of the calculation would show exactly that this small capital, increased annually by the addition of 10 Rthl. and by interest at 4 per cent, and thus continually growing, would have reached such a size at the end of 1812 that from then on the further interest and, in part, withdrawals of capital covered the pension exactly until the end of November 1834.

For this reason, as well as for others whose development would take me too far here, the mean monetary value of admission to the society, in the sense in which it is understood here, is not at all comparable with the average monetary value of the claims of all the members coexisting at a given time, among whom there is always a large proportion who have already been in the society for a very long time.

If now \textit{one} new member joined each year, whose entitlement would have to be valued on average at the monetary value above, it is clear that the interest on a permanent capital would be necessary and sufficient to cover these claims continually being born anew; the amount of that capital
\begin{center}
\begin{tabular}{l}
at the interest rate of \(3\tfrac{1}{2}\) per cent at 17182,86thalers\\
at the interest rate of 4 per cent at 12912,50 thalers
\end{tabular}
\end{center}
\noindent would have to be set.

Up to this point the calculation rests on a secure foundation. To complete it, however, one essential element is still lacking, for which any estimate ventured in advance can, by the nature of the matter, have only very uncertain validity: I mean the average number of members newly joining each year in the future. If we consult experience, it shows a very large increase in this element in recent times. For the first eighty years of the institution's existence, the average number joining annually may be taken as nearly \(1\tfrac{1}{2}\); but in the last 20 years there have been 64 entries in all\footnote{These include G., whose widow receives a pension, although he himself had not, strictly speaking, been admitted. But if one must suppose that in a similar future case the administration will again adopt a similar decision, then such cases, though rare, must not be left out of account, but must be counted, in a longer series of experiences, as \textit{also} possible outcomes.}, of which 23 fall in the decade 1825—1835 and 41 in the decade 1835—1845. The mean from the last 20 years would accordingly be \(3\tfrac{1}{5}\), or, if one does not wish to count G., \(3\tfrac{3}{20}\). For the last 10 years alone this mean is \(4\tfrac{1}{10}\), and for the last 5 years alone, during which 27 new members joined, even \(5\tfrac{2}{5}\). From this one sees how precarious an undertaking it is to make a forecast for the future on this basis. Yet I should not venture to take the future annual average number as less than \(2\tfrac{1}{2}\), and this proportion could also be regarded as quite consistent with the present number of members, 51, insofar as past experience has shown 20 years, or a little more, to be the average duration of membership. On this hypothesis, therefore, the present monetary value
\SourceLeaf{161}
of the fund's obligations towards all future members, or of the obligations under the third heading, comes to:
\begin{center}
\begin{tabular}{l}
42957 thalers at \(3\tfrac{1}{2}\) per cent interest\\
32281 thalers at 4 per cent interest.
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}But if one wished to estimate the average annual entries at 3, one would have to set down 8591 or 6456 thalers \textit{more} for this heading, according to the rate of interest.

If, finally, we bring together the results of the estimates made so far, the three headings give
\begin{center}
\footnotesize\setlength{\tabcolsep}{3pt}
\begin{tabular}{l r|r}
&\(3\tfrac{1}{2}\) per cent&4 per cent\\
\shortstack[l]{Obligations towards current\\widows . . . . . . . . . . . . . . . . .}&46529 Thl.&44582 Thl.\\
\shortstack[l]{Obligations towards the surviving dependants\\of current members}&60724 ,, &54014 ,, \\
\shortstack[l]{Obligations towards future\\members . . . . . . . . . . . . .}&42957 ,, &32281 ,, \\\cline{2-3}
\shortstack[l]{Total sum of all obligations\\ . . . . . . . . . . . . . . . . . . . . . . . .}&150210 Thl.&130877 Thl.
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}Of incidental expenses, I shall here take into account only the following headings, based on the average of the last 15 years (all reduced to gold):
\begin{center}
\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{l r}
Building and repair costs, annually . . . . .&43 Rthl.\\
Legal costs after deducting reimbursements&39 ,, \\
Cost of accounting . . . . . . . . .&124 ,, \\\cline{2-2}
\multicolumn{1}{r}{Together . . . . . .}&206 Rthl.
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}The building and repair costs are perhaps estimated too low by this average. In the P. M. cited above on p. [132], they are set down for a period of 24 years (1768—1792) at 1844 thalers in treasury currency (1975 Thl. 17 Ggr. in gold), which would thus give an average annual amount of 82 thalers: I shall nevertheless keep to the mean above. These 206 thalers of annual expenditure represent a capital requirement of 5886 or 5150 thalers, according to the rate of interest.

It must not be overlooked that the principle of discounting on which all the calculations rest is valid only insofar as all interest is received at the proper time and immediately used again. In practice, however, this cannot be carried out; some part of the assets, now smaller, now larger, is always idle. For brevity, one could call the mean amount of this sum of money the working fund, although, strictly speaking, this name fits only that part of the cash value which must be kept ready so that the fund can meet its own payment obligations punctually. But one must also include money lying temporarily idle when an opportunity for safe and advantageous investment does not immediately present itself, and outstanding arrears. How much all this amounts to on an actual average can be gathered only imperfectly from the annual accounts, since they state only \textit{what} was received and spent in the course of the year, but not on what date (that this \textit{could} be supplied \textit{in part} from the \textit{supporting documents}, and even from these not without uncertainty, does not enter into consideration here). I have nevertheless sought to derive this amount as well as possible from the closing accounts of the last 11 years\footnote{Previously, the accounts did not set out the state of the assets at all.}, and have accordingly found 2636 thalers as the mean amount of the part of the assets not bearing interest.

I now give the combination of these various items:
\SourceLeaf{162}
\begin{center}
\fontsize{8}{9.6}\selectfont\setlength{\tabcolsep}{3pt}
\begin{tabular}{l r|r}
&\(3\tfrac{1}{2}\) per cent&4 per cent\\
\shortstack[l]{Obligations towards widows, current\\and future members}&150210 Thl.&130877 Thl.\\
\shortstack[l]{Fund to meet building, legal\\and accounting costs . .}&5886 ,, &5150 ,, \\
Fund bearing no interest . . . . . . . . . . . . . . . . . . . . . . . . . . . . . .&2636 ,, &2636 ,, \\\cline{2-3}
\multicolumn{1}{r}{Total sum . . . . .}&158732 Thl.&138663 Thl.
\end{tabular}
\end{center}

\noindent\hspace*{\parindent}Against this we must now set the capital value of the sources of income of the widows' fund. Since the amount of the members' contributions was already deducted in the first estimate above, only the monetary assets and the pharmacy rent remain to be valued here.

The assets are stated in the last closing account, thus for 1845 July 1, as 116369 Thl. 17 Ggr. 4 Pf. But to reduce them to 1 October in accordance with the basis of calculation cited above on p. [149], we must subtract the half-yearly amount of the widows' pensions which fell due at Michaelmas 1845, 2350 Thl.; on the other hand, we must add the members' contributions for the year 1844—1845, namely 480 Thl. in full contributions and 18 Thl. 17 Ggr. 4 Pf. in partial payments, and also the half-yearly pharmacy rent which fell due at Michaelmas 1845, 500 Thl. To omit nothing, we should also have to add the interest received during the three months from 1 July to 1 October, whose amount is unknown to me; but I shall probably not be far wrong if I take one quarter of last year's interest income after deducting the collection costs, at 1163 thalers. Accordingly, omitting the fractions, I set the fund's assets on 1 October 1845 at 116171 thalers.

The pharmacy rent, at its present level of 1000 Thl., represents capital assets of 28571 Thl. or 25000 Thl., according to the assumed rate of interest. The fund's effective assets are therefore:
\begin{center}
144742 Thl. or 141171 Thl., according as one assumes \(3\tfrac{1}{2}\) or 4 per cent.
\end{center}
\noindent\hspace*{\parindent}This finally gives the fund's \textit{balance}
\begin{center}
\begin{tabular}{l}
as a \textit{deficit} of 13990 Thl. at an interest rate of \(3\tfrac{1}{2}\) per cent\\
as a \textit{surplus} of 2508 Thl. at an interest rate of 4 per cent
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}It hardly needs to be remarked that the surplus arising on the second assumption is far smaller than the uncertainties remaining in the individual parts of the calculation: a single death can easily alter the entire balance at once by 3000—3500 Rthl. to the fund's disadvantage. Moreover, it must not be overlooked that I have allowed nothing at all for possible losses through the insolvency of debtors: I have omitted this because any advance estimate must remain extremely uncertain. It would be interesting to compile all the losses incurred since the foundation, but, given the form of the annual accounts, especially in earlier times, this could not be done without a very great expenditure of time: to obtain at least some idea of it, I myself have had to be content with a compilation for the last 14 years, which (if I have overlooked nothing) has given a total loss of 1729 Thl. 14 Ggr. 1 Pf., and thus an average annual loss \(=123\) Thl. 13 Ggr. Capitalized, this amounts to 3530 Thl. or 3088 Thl., according to the rate of interest; and if one were entitled to regard this average as a guide, the \textit{balance} would, at \textit{both} rates of interest, prove to be a \textit{deficit}, namely
\begin{center}
\begin{tabular}{l}
of 17520 Thl. at the interest rate of \(3\tfrac{1}{2}\) per cent\\
of\phantom{ 17} 580 Thl. at the interest rate of 4 per cent.
\end{tabular}
\end{center}
\noindent Göttingen 1845 November 2.\hfill C. F. \textsc{Gauss}.

\clearpage
\par\bigskip\SourceLeaf{163}
\Needspace{8\baselineskip}\pdfbookmark[1]{III. Commission report}{en-witwen-III}
\begin{center}
[III.]\par\medskip
[\textit{Commission report.}]
\end{center}
\noindent\hspace*{\parindent}The commission appointed to consider the affairs of the widows' fund has the honour to present the outcome of its deliberations.

The first question was what rate of interest should be taken as the basis for the measures to be adopted.

Most of the capital of the widows' fund is at present still invested at a rate above \(3\tfrac{1}{2}\) per cent; nevertheless, a proper assessment of the circumstances requires the average rate of interest to be regarded as definitely below 4 per cent. But, having considered the following grounds:

1) that the rate of interest in every country of Europe shows an unmistakable tendency to fall further, despite individual fluctuations\footnote{One of the most enlightened statesmen, especially in financial matters, the Grand Ducal Baden minister \textsc{Nebenius}, says in his well-known work Über die Herabsetzung der Zinsen der öffentlichen Schulden, p. 129: ‘The gradual further fall in the rate of interest, which cannot fail to occur if peace continues for a longer time, will eventually bring about a reduction to three per cent everywhere, here a little earlier, there a little later, or at least make it appear a measure depending only on the government's decision’; and elsewhere, p. 21: ‘A period of greater activity in productive undertakings, which checks the fall in the rate of interest for a time, is followed all the more certainly by a rapid fall in the rate of interest.’};

2) that every institution which depends essentially on the rate of interest must, if it is not to be regarded as entirely insecure, be based on a rate somewhat below the one prevailing at the moment;

3) that the regulations of 1794 also set us a good example, inasmuch as there was at least an intention at that time to make the fund secure at an interest rate of 3 per cent;

\noindent the commission considers it inadmissible to take a rate above \(3\tfrac{1}{2}\) per cent as the basis, and therefore considers it absolutely necessary to aim to cover the resulting deficit of 17520 thalers at this rate.

If it were thought that the annual surpluses still arising at present under the existing arrangements {\GaussNewcommand{\thefootnote}{**)}\footnote{The annual account for 1844—1845 shows no surplus, since
\par\noindent for 1844 July 1 the monetary assets were stated as 116375 Thl. 14 Ggr. 6 Pf.
\par\noindent but for 1845 July 1, only as . . . . . . . . . . . . . . . . . 116369 ,, 17 ,, 4 ,,
\par\noindent Since, however, there are three fewer widows in the current year, a surplus is again to be expected this year, and will probably continue for some time.}} were already in themselves steps towards covering the deficit, and that it would have been extinguished as soon as the present assets had increased by 17520 thalers, such an opinion would rest only on a confusion of concepts and a complete misunderstanding of the meaning of the deficit. The result of the calculation by which the size of the deficit was determined already implicitly takes full account of the annual savings still occurring at present; to regard these as steps towards covering it would be the same as counting them twice {\GaussNewcommand{\thefootnote}{***)}\footnote{Since similar views have reportedly been expressed here and there, but this report would not be the place to refute them, a further discussion of the subject has been added to the appendix, although it will be entirely superfluous for all who have already read and considered the memorandum with the necessary attention.}}. Let the association therefore entertain no illusion about the truth
\SourceLeaf{164}
that the deficit can and must be covered solely by suitable changes to the existing arrangements.

It is self-evident that weak measures can produce only weak effects. These would include making participation, hitherto voluntary, compulsory for all professors appointed in future, and removing the freedom to withdraw again at any time. That such a measure could have only a very slight effect is evident from the fact that, over a 50-year average, the average number of professors who did not contribute although entitled to participate was only \(=4{,}4\); hence the annual income thereby lost to the fund at the existing level of contributions was \(=44\) thalers, which accordingly represents permanent capital of 1100 or 1257 Rthl., depending on the rate of interest. But this is offset, if not wholly, at least in large part, by the penalties payable for delayed entry under the existing, very suitable arrangement. Some of these have been very substantial, as the following examples show. The following have made back payments at double the rate:
\begin{center}
L. for 12 years,\quad R. for 13 years,\quad L. for 19 years,\quad S. for 25 years,\quad \mbox{C. for 30 years.}
\end{center}
\noindent\hspace*{\parindent}The commission therefore considers that so small and doubtful an advantage as might accrue to the fund from turning the institution into a compulsory one cannot weigh against the destruction of the foundation's hitherto liberal character.

A couple of other measures whose effect is likewise only weak or uncertain will be mentioned at the end of this report.

Accordingly, only the following can be regarded as truly effective measures:

1) Increasing the contributions.

2) Reducing the pensions.

3) Combining both measures.

The balance calculation set out in the memorandum makes it possible to state exactly to what extent these measures must be applied if the aim is to be achieved, that is, if the balance is to show an improvement of 17520 Rthl. Details would be out of place here; the final result, however, is:

1) If the deficit is to be covered solely by increasing the contributions, these must be raised universally, that is, for \textit{all} present and future members, to \(4\tfrac{1}{4}\) Louis d'or.

2) If the reduction of pensions alone is to cover it, they must be reduced to 223 Rthl. (while that of Professor G.'s widow would remain at 200 Rthl.).

3) If the burden is shared between contributors and pensioners, the result would depend on the chosen proportion: if, for example, the former were to bear \(\tfrac{2}{3}\) and the latter \(\tfrac{1}{3}\), the contributions would have to be \(3\tfrac{1}{2}\) Louis d'or and the pensions 241 Rthl. If the contributions are to be raised only to 3 Louis d'or, then, if the deficit is really to be covered, only a pension of 235 Rthl. can be paid.

All these calculations assume that the chosen changes take effect from Michaelmas 1845, and that, in the second or third case, the reductions in pensions apply to all widows, present and future alike. If, without any increase in contributions and without a reduction in pensions for the present widows, the future widows were to bear the burden alone, only a pension of \(213\tfrac{1}{4}\) Rthl. could be granted to them.

\par\SourceLeaf{165}
If, however, the changes are for the present to be kept to the absolute minimum permissible, the commission considers that this can be done in the gentlest possible way by the following plan, which it therefore conditionally recommends for adoption.

I.\quad The annual contributions are raised to 3 Louis d'or.

II.\quad The pensions remain for the present at 250 Rthl., as long as the number of widows\footnote{For brevity, only widows are mentioned here throughout; it is, however, self-evident that an orphan's pension must always be counted as a widow's pension.}, excluding Professor G.'s widow, does not exceed 18, the present number. Otherwise the pension is determined by adding to a fixed part of 200 Rthl. the dividend falling to each widow when 900 Rthl. (as 18 times 50 Rthl.) is shared equally among those present. At the highest number of widows that has yet occurred, namely 21 (excluding Prof. G.'s widow), the pension would thus still be 242 Rthl. 20 Ggr. 7 Pf. in gold.

It is readily seen that this arrangement does not yet cover the deficit in full: the calculation in fact shows that, assuming it takes effect from 1 October 1845, 2963 Rthl. still remain uncovered, and proportionately more if the higher contribution begins later. If, however, the higher interest income still enjoyed at present continues for the time being without substantial diminution, and no other considerable losses occur, one might hope that this remaining deficit will be covered of itself after a moderate number of years. But, if it adopts this plan, the association must not conceal from itself that, with its resources so narrowly matched to its obligations, the widows' fund resembles a heavily laden ship sailing in shallow waters, whose safety lies only in continually and vigilantly taking soundings.

The commission therefore considers it absolutely necessary that the above regulation be accompanied by

III.\quad a careful new balance calculation, to be repeated at suitable intervals (say every 10 or 5 years), with further assistance reserved as necessary according to its results. As a necessary preparatory measure, precise records of the personal circumstances of all participants relevant to the widows' fund would have to be introduced from now on, as already indicated at several points in the memorandum.

The commission does not consider it necessary to develop the advantages of this regulation at length here, and draws attention only to the following. If the first or second revision shows that the balance has not merely improved, but has improved far more than could have been hoped, it will be permissible to raise the pensions further from 250 Rthl. to 260 Rthl. when the number of widows is below 18, or, when the number is high, to raise the whole supplementary dividend from 900 Rthl. to 1080 Rthl. (that is, 18 times 60 Rthl.). If, on the other hand, the revision shows a deterioration in the balance, one will have to accept some further exertion, but will also have all the more reason to congratulate oneself on not having sat with one's hands in one's lap in 1846. In either case, however, further measures can be taken with an awareness of their safety or their necessity.

It need not be pointed out that adoption of this regulation automatically removes the beginning of §. 10 of the regulations, whose unclear wording must be regarded as a main source of the present trouble.

In applying the rules contained in this plan, the widows' fund must make no
\SourceLeaf{166}
distinction between the present widows and those who join their number in future, for only on the assumption of entirely equal treatment has it been possible to reduce the deficit to the moderate remainder of 2963 Rthl. Moreover, if the earlier widows were granted an exceptional preference \textit{from the fund}, the new widows would consider themselves wronged, since the possibility of limiting the modifications of the pensions to so mild a level is due solely to the increase in contributions, which the husbands of the new widows will have paid, but those of the earlier widows did not. Since, however, it also seems desirable to forestall any dissatisfaction among the present widows, even if not founded on a right, the commission proposes
\begin{quote}
that the university address a request to the honourable Curatorium to have the university treasury make up, for the present widows, as many of them as are then still alive, the amount by which their pensions fall short of 250 Rthl. during the period in which the above regulation causes the pension to fall below 250 Rthl.
\end{quote}
\noindent\hspace*{\parindent}Such a request could be supported by readily apparent grounds. It is also easy to see that such assistance could impose no great burden on the university treasury. It would not even be impossible for the need for assistance \textit{never} to arise. But even if it were needed soon, because a new widow joined their number before one of the present widows had left it, the supplement for each widow could still be expected to amount to only a few thalers for a considerable time. In the more distant future, for example after 30 years, if we assume by way of example one of the most extreme cases, namely that no increase in the pension had by then become permissible and that the number of widows had risen to 30, the supplement for one widow could amount to 20 Rthl.; but by then probably only a few of the present widows would still be alive.

The commission believes that it must also mention here a couple of other arrangements put forward as ways of improving the balance, without, however, wishing to make a formal proposal for them.

First, the question arose whether some improvement in the balance could be achieved by giving extraordinary professors joining in future a claim only to a lower widow's pension. They would thus form a second class of participants, from which they would automatically rise to the first on promotion to an ordinary professorship; the contributions of members of the second class, however, were to remain at their existing level of 2 Louis d'or. The present extraordinary professors were to be given the choice of remaining in the first class or moving to the second, but in the latter case a return to the first class would be inadmissible as long as they remained extraordinary professors.

To assess this idea properly, it must first be borne well in mind that, in the main plan set out above on p. [160], the reduction of the deficit from 17520 Rthl. to 2963 Rthl. depends essentially on the assumption that the contributions of \textit{all} members, present and future alike, are raised from 2 to 3 Louis d'or. That main plan therefore cannot stand at all if this assumption suffers a substantial shortfall without full and secure compensation being provided elsewhere. This consideration itself rules out as inadmissible a way of setting the pension of the second class lower which would otherwise commend itself by its simplicity: namely, to allow widows of the second class only the fixed part of the pension, 200 Rthl., or to place them entirely on the same footing as Professor G.'s widow. For it is in fact easy to see that, very probably, \textit{the fund} would thereby receive no compensation at all for that loss of contributions, and only the widows of the first class would be somewhat better off, since the supplementary dividend would be shared among fewer participants.

\SourceLeaf{167}
An arrangement that might rather seem admissible would be to set the fixed part of the pension for widows of the second class below 200 Rthl., for example at 150 Rthl., while allowing them an equal share in the supplementary dividend. If, however, one considers

that the loss of contributions begins immediately upon the formation of the second class, and then increases continually as more new extraordinary professors are appointed;

that among the 51 members of the widows' fund there are now 20 extraordinary professors, and therefore, if a similar proportion continues in future, a part of the increase in contributions assumed in the main plan, gradually growing to \(\tfrac{2}{5}\), will fail to materialize; whereas, on the other hand,

compensation from the lower pensions that come into payment will in all probability begin only after a long time and, given the very low mortality at the age at which most extraordinary professors usually are, will also occur only rarely on average,

it remains very doubtful whether setting the fixed part of the pension at 150 Rthl. for the second class would suffice even to compensate the fund in full for the loss through the lower contributions. Still less could such a measure be assumed to be decidedly to the fund's \textit{advantage}. [One would be entitled to do so only if either the contributions in the second class were kept as high as in the first, or the pension were reduced considerably below 150 Rthl.; but either course would seem so harsh that the commission cannot endorse it.]

Another measure which might sometimes bring the fund some advantage would be to repeal the provision in Article 10 of the regulations by which a widow's pension lapses entirely on her remarriage. The purpose of this provision can only have been to secure a gain for the fund on the assumption that such cases would occur fairly often. But this purpose is almost entirely missed, since experience shows remarriages of widows in these circumstances to be almost unheard of. (It has already been noted in the memorandum that only one such case has occurred in more than 100 years.) The arrangement in other widows' funds, by which the widow's pension is merely suspended during a second marriage but revives if the remarried woman becomes a widow for the second time, is undoubtedly more suitable. Compare the statutes of the Hof- und Civil-Diener Witwenkasse, §. 25, the Prediger-Witwenkasse, §. 24, and the Schullehrer-Witwenkasse, §. 22. An exception would probably have to be made where the second husband is again a professor here, since it seems inadmissible to grant one widow (or one family) two pensions from our widows' fund. On the other hand, it would seem advisable to dispense with further restrictions on revival, and in particular to restore the full pension for a professor's widow even where the widow, through her second marriage, for example to a clergyman or another state servant, received a pension from a \textit{different} public fund. For it must be considered that a change to the existing state of affairs can be expected to have an effect only to the extent that it is not itself cancelled by exceptions. It is self-evident, moreover, that where there are children under 20 from the first marriage, the orphan's pension would have to continue during the second marriage to the same extent as before.

\Needspace{5\baselineskip}
\pdfbookmark[2]{Note on the commission report.}{en-witwen-iii-note}
\begin{center}\textit{Note on the commission report.}\end{center}
\noindent\hspace*{\parindent}When the expressions balance and deficit are used in connection with a state's financial budget, the former means the comparison of expenditure and income expected for one year, or for a small number of years forming a financial period, according to a provisional
\SourceLeaf{168}
estimate; deficit means the difference when expenditure amounts to a larger sum than income. In such a context, surpluses and deficit are direct opposites, and each excludes the other of itself.

The calculation made for the widows' fund in the second division of the memorandum differs from such a calculation in two essential respects.

1) It compares expenditure and income for neither one year nor a few years, but includes both for the whole unlimited future, as far and as accurately as it is possible to estimate it in advance.

2) It sums not the sums of money themselves, at the amounts in which they will be spent or received (which would in any case be meaningless because of the absence of a limit), but their values discounted or reduced to the initial epoch at a specified rate of interest. In this sense even a series of expenditure or income continuing without limit can nevertheless be summed to a definite finite result. This possibility is readily apparent if one considers how enormously a sum of money dwindles when discounted over a very long period: for example, a payment due after 422 years in the amount of 7000 Rthl. has, at an interest rate of \(3\tfrac{1}{2}\) per cent, a present value of only \textit{one pfennig}. The same result is reached still more easily by considering that the present monetary value of a payment to be made every year in the same amount without end is nothing other than the capital sum which, at the chosen rate, yields an equal amount of interest annually.

It is already self-evident that if, on the factual basis of such a calculation, expenditure will be greater in the future than now, while income other than interest on capital may not be assumed in the calculation to increase, the calculation will show a deficit if income does not now yield a surplus over expenditure. But one cannot simply assert the converse, that if income now yields surpluses over expenditure, there will be \textit{no} deficit in the total calculation: this requires not merely the existence of surpluses, but surpluses of sufficient size. If a correct total balance calculation has shown a deficit as its final result, this establishes that the present annual surpluses are too small to cover the shortfalls to come later. The correct calculation has already taken the present temporary surpluses into account as parts of the balance, and they must not be credited to the institution \textit{twice}.

Just as false as the belief that present temporary surpluses will reduce a presently existing deficit is the idea that this deficit will have been extinguished as soon as the assets have increased by an amount equal to it. Such a conclusion is admissible only in the single case where the increase in assets is brought about \textit{immediately}, and by \textit{external} inflows not already included in the balance. Suppose, for example, that after 20 years the assets of the widows' fund had increased (perhaps partly through new inflows, but not of a recurring kind) by 17520 Rthl.: even then the deficit will not thereby have been removed, but may possibly be greater than now. For the balance on 1 October 1865 will result from comparing the fund's assets then existing with the amount of all expenditure to come from then on, discounted to \textit{that} epoch. This amount will be much greater than the corresponding amount for 1 October 1845, for the simple reason that in 1865 the time of the much greater annual expenditure will have drawn so much closer; indeed, very probably, such expenditure will already have begun to a considerable extent.

\clearpage
\SourceLeaf{169}
\Needspace{9\baselineskip}
\pdfbookmark[1]{[IV.] Balance between the obligations and resources of the professors' widows' fund at Göttingen.}{en-witwen-iv}
\begin{center}
[IV.]\par\medskip
\textit{Balance between the obligations and resources of the professors' widows' fund at Göttingen.}
\end{center}
\noindent\hspace*{\parindent}In response to the wish conveyed to me some months ago by the university church deputation, I have undertaken a new calculation of the balance of the professors' widows' fund and have now completed this work. I shall arrange my report by first giving the necessary general explanations, then setting out the balance calculation itself in a concise, clearly arranged form, then discussing the individual items of the calculation more closely, and finally adding proposals for the period immediately ahead.
\begin{center}\rule{.26\textwidth}{.3pt}\end{center}
\noindent\hspace*{\parindent}The statement of the balance for an institution such as our widows' fund must evidently refer to a definite \textit{epoch}. My choice this time of 1 October 1851 will require no lengthy justification. The first balance calculation was made for 1 October 1845; for readily apparent reasons, the interval between two successive examinations must comprise a whole number of years to make the result stand out more clearly. Finally, if the new examination should make a change to the existing terms seem appropriate, the decision will evidently be based much more willingly on the latest state of affairs than on that of a year ago. The present statutes do prescribe a new revision every five years; but the time at which the request reached me no longer allowed another choice. Moreover, extending the five-year period to six years has caused no loss; rather, it has made the change in the state of affairs somewhat more distinct.

The essence of the entire balance calculation, both the present one and that of 1845, is that the institution's obligations on the one hand, and its resources on the other, are reduced to their equivalent capital value for the whole future, rather than for the next year or a few years. Only in this way is it possible to secure lasting viability for the whole future for an institution based only to a very small extent on contributions and chiefly on its assets, and whose membership has increased so greatly in recent decades.

Although this time, as in 1845, all calculations have been made twice, namely at an interest rate of \(3\tfrac{1}{2}\) and at one of 4 per cent, I have nevertheless considered it sufficient to give only the results at the former rate here. Part of the assets actually yields only \(3\tfrac{1}{2}\) per cent; for another part, now yielding a higher rate, a reduction in interest before too long is not improbable. In any case, prudence requires calculations of this kind always to be based on a rate somewhat below the one currently prevailing.

As mortality tables, in so far as the calculations depend on them, I have again used those of \textsc{Brune}, the most reliable in existence.

For the present balance calculation I have redetermined all those elements which can be derived only from the experience of the widows' fund itself, and which therefore gain in reliability when that experience covers a longer period, by combining the earlier experience with the new. Further details will be given under the individual items.

Finally, I note that all monetary amounts are to be understood in gold currency, and that although the original calculations were carried out throughout to fractions of a thaler, these fractions have been omitted in the present extract. This circumstance accounts for some apparent small
\SourceLeaf{170}
discrepancies in the stated sums, which may here and there amount to one or a couple of units.

\Needspace{210pt}
\begin{center}
\textit{Balance calculation of the widows\textquotesingle\ fund for 1 October 1851.}\par\smallskip
\footnotesize\setlength{\tabcolsep}{1pt}
\begin{minipage}[t]{.48\linewidth}
\centering
Liabilities.\par
\begin{tabular}{l r}
&Thalers\\
\shortstack[l]{Capital value of the fixed\\part of the pensions}&\\
\shortstack[l]{1. For the present\\widows . .}&28786\\
\shortstack[l]{2. For widows and orphans\\of the present members\\. . . . . . . . . . . . . . . . . . .}&58463\\
\shortstack[l]{3. For widows and orphans\\of members joining in future\\. . . . . . . . . . . .}&40712\\
\shortstack[l]{4. Capital value of the variable\\part of the pensions under\\the present rules . .}&25715\\
\shortstack[l]{5. Capital value of other\\expenditure . . .}&12907\\\cline{1-2}
\multicolumn{1}{r}{Total thalers}&166581
\end{tabular}
\end{minipage}\hfill\vrule\hfill
\begin{minipage}[t]{.48\linewidth}
\centering
Resources.\par
\begin{tabular}{l r}
&Thalers\\
Capital value&\\
\shortstack[l]{6. Of the pharmacy income\\. . . . . . . . .}&28571\\
\shortstack[l]{7. Of contributions from\\the present members . . .}&8961\\
\shortstack[l]{8. Of contributions from all\\members joining in future\\. . . . . . . . . . . . . . . . . . .}&13596\\
\shortstack[l]{9. Monetary assets of\\the widows\textquotesingle\ fund . . . . . .}&122290\\\cline{1-2}
\multicolumn{1}{r}{Total thalers}&173419
\end{tabular}\par\medskip
The balance calculation thus shows a \textit{surplus} of 6837 thalers.
\end{minipage}
\end{center}

\noindent\hspace*{\parindent}I give the following further explanations of the individual items in the preceding balance account.

For (1). The capital value of the fixed part of the widows' pensions for all 15 widows currently living (at 200 thalers for each) is the sum of the present capital values of these pensions, calculated separately for each widow according to her age, with allowance for possible orphan pensions where there are currently minor children. I give these values individually below: the widows are numbered according to the full sequence since the institution was founded.
\begin{center}
\footnotesize\setlength{\tabcolsep}{3pt}
\begin{tabular}{r|l|r l||r|l|r l||r|l|r l}
31&\textsc{Sch.}&1066&thalers&55&H.&1834&thalers&65&H.&2003&thalers\\
44&F.&1622&&58&G.&2730&&66&H.&1172&\\
50&H.&2849&&59&W.&1862&&68&M.&2923&\\
52&P.&1479&&62&B.&1003&&69&D.&2897&\\
53&M.&1812&&63&G.&1309&&70&L.&2224&
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}The figures (2) and (7) were obtained by the following procedure, whose justification can be found in the memorandum of 1845. Of the 53 members who currently make up the association, 47 are married at present. For each of them, according to the ages of the husband and wife, the present capital value has been calculated both of the contributions to be paid by the husband (at 15 thalers annually) and of the fixed part of the widow's pension that the wife would receive if she survives him (at 200 thalers). Understood in this sense, the sum of the contributions comes to 7947 thalers, and the sum of the pensions to 45364 thalers. To take account of the 6 members who are currently unmarried, these figures are multiplied by \(\tfrac{53}{47}\), giving contributions \(=8961\) thalers and pensions \(=51155\) thalers: the former figure is item (7) above. The latter, increased by \(\tfrac{1}{7}\) on account of orphan pensions, gives 58463 thalers, item (2).

The justification for adopting the fraction \(\tfrac{1}{7}\) for orphan pensions, instead of the fraction used in 1845, \(\tfrac{1}{6}\), will be given when items (3) and (8) are explained.

I also give below the results of the above calculation for each of the 47 married members. The numbering follows the order of entry into the institution; the figures in the third column are the contributions, and those in the fourth are the pensions.

\SourceLeaf{171}
\begin{center}
\footnotesize\setlength{\tabcolsep}{2pt}
\begin{tabular}{r|l|r|r||r|l|r|r||r|l|r|r}
135&O.&102 Thl.&1179 Thl.&170&R.&124 Thl.&1261 Thl.&199&F.&167 Thl.&937 Thl.\\
138&C.&82&1402&171&C.&132&955&200&L.&211&748\\
139&U.&137&730&173&F.&168&931&201&W.&194&749\\
140&H.&134&1199&174&H.&163&1354&202&M.&201&991\\
141&L.&113&833&175&R.&195&996&203&B.&167&751\\
147&R.&133&1188&176&L.&190&1122&204&E.&201&697\\
149&G.&127&1439&177&W.&176&936&205&H.&195&790\\
151&O.&173&870&180&T.&177&887&206&H.&188&854\\
153&B.&154&1271&185&W.&198&919&207&W.&200&783\\
155&K.&145&727&186&H.&169&1134&208&E.&175&1278\\
156&v. S.&146&662&187&W.&180&748&209&B.&154&1051\\
160&H.&161&1173&189&H.&172&953&211&S.&195&1164\\
161&B.&156&682&192&R.&188&782&212&T.&181&895\\
164&W.&159&1155&193&G.&206&896&213&W.&200&811\\
167&S.&190&835&195&D.&191&822&214&B.&188&915\\
169&Z.&180&943&196&B.&207&968&&&&
\end{tabular}
\end{center}

\noindent\hspace*{\parindent}The following explains items (3) and (8). The oldest of the present members is numbered 135: the first 134 have all died or left in some other way. For each of these 134 former members, the following has been calculated: the amount of the contributions he paid and, where survivors have received pensions, the amount of the widows' pensions and orphans' pensions. All these payments, however, have been entered at the rates currently in force rather than at their actual amounts, namely 15 thalers for the annual contribution and 200 thalers as the present amount of the fixed pension; in addition, all money paid or received has been discounted to the time when the member concerned joined. For the adjustments that still had to be made to these calculations for those of the 134 members whose widows are still living, I refer to my memorandum of 1845.

Understood in this sense, the totals for all these 134 members are
\begin{center}
\begin{tabular}{l r l}
the sum of all contributions . . . . . .&25506&thalers\\
the sum of all widows' pensions&66771&,,\\
the sum of all orphans' pensions&9604&,,
\end{tabular}
\end{center}
\noindent which gives the following average values: for contributions, 190,35 thalers; for widows' pensions, 498,29 thalers; for orphans' pensions, 71,67 thalers. In 1845, when the uninterrupted sequence of members who had left by then extended only to No. 108, I had carried out a very similar calculation for them. When put into the same form, it had given the following average values: 193,18 thalers; 503,08 thalers; 81,07 thalers. It is satisfying to see from this that the experience accumulated so far is already very suitable for establishing average values and thus provides a valuable basis for estimating future needs. According to the new result, the average ratio of the orphan's pension to the widow's pension is very nearly \(\tfrac{1}{7}\); this was used to establish item (2) (compare the end of p. [165]).

Furthermore, according to the average values, the gradual contributions of each new member, on the one hand, and the pension payments to his survivors, on the other, are equivalent to the sums of 190,35 and 569,96 thalers paid into and out of the fund, respectively, in a single payment at the time of his entry. Thus, if one new member joined each year, it would only be necessary to imagine these two payments repeated each year and then capitalize them, that is, assign to the fund once and for all the capital sum of 5439 thalers as income and charge the other 16285 thalers as expenditure, to take account of the obligations and entitlements of all members joining in future. These sums must, however, still be multiplied by the figure expressing the \SourceLeaf{172}average number of new members joining each year. In the memorandum of 1845 I assumed \(2\tfrac{1}{2}\) for this, without concealing that this element is very uncertain. Having weighed everything, I believed I had to retain the same figure this time too, and this gave the figures entered under items (8) and (3) in the balance account.

\par
Item (4) is the capitalized annual expenditure of 900 thalers from which the variable part of the widow's pension is to be met. This sum is divided equally among all eligible widows if their number is 18 or more; if there are fewer, each receives 50 thalers. It follows that in the latter case (which also applies at this moment) the fund makes a saving that has not been included in the balance account and cannot be calculated in advance at all for a somewhat longer period. In any case, this is only a temporary advantage which, later on, once the effects of the association's present great expansion have developed, will occur rarely or perhaps never again.

\Needspace{8\baselineskip}
I have assumed the following average values for incidental expenditure
\begin{center}
\small\setlength{\tabcolsep}{2pt}
\begin{tabular}{r r l r l r l p{196pt}}
&28&Thl.&4&Ggr&—&Pf.&for legal costs, insofar as not reimbursed,\\
&61&,,&8&,,&9&,,&for building costs\\
&133&,,&9&,,&5&,,&for keeping the accounts and copying fees\\
&136&,,&6&,,&3&,,&for losses\\
Total&359&Thl.&4&Ggr.&5&Pf.&
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}These estimates are based on the experience of the last 21 or 20 years. The calculation of 1845 could only be based on experience from 15 or 14 years, which had given the total of 323 Thl. 13 Ggr. The former figure, capitalized, yields 10262 Thl. 10 Ggr. This amount, with the addition of 2644 Thl. 4 Ggr. (as the mean value of the non-earning part of the assets over a 17-year average), forms item (5). For the latter figure, incidentally, the calculation of 1845, using an 11-year average, had assumed the nearly equal value of 2635 Thl. 18 Ggr. 4 Pf.

Item (6) arises from capitalizing the annual income from the lease rent of the university pharmacy (1000 thalers).

\par
Item (9) also requires some explanation. In the annual accounts for 1850—1851, the fund's monetary assets on 1 July 1851 are entered as 125076 Thl. 1 Ggr. 11 Pf., of which the interest-bearing capital amounts to 123372 Thl. 2 Ggr. 7 Pf.; the remainder consists of cash on hand, arrears and an interest-free advance granted to the university pharmacist. About half the capital is invested in mortgage loans to private debtors, and the remainder in non-redeemable government securities. In the latest annual accounts, as in several earlier ones, these latter securities are entered simply at their face value. In 1845, by contrast, these entries were made at the purchase prices, and I retained them unchanged in my calculation at that time because fluctuations in the value of government securities were then much smaller than they have been over the last 3 to 4 years. Now that a considerable part of the government securities belonging to the widows' fund stands so far below face value, I consider it necessary to value the securities in the balance account at their current actual value, at which they can be realized. For this I used the stock-exchange prices in Frankfurt and Hanover on 1 October, since a definite date had to be chosen. They are as follows
\begin{center}
\footnotesize\setlength{\tabcolsep}{2pt}
\begin{tabular}{l r|l r}
Austrian \(4\tfrac{1}{2}\) Metalliques . .&\(67\tfrac{1}{8}\)&Hanoverian 5 per cent . . .&\(104\tfrac{1}{2}\)\\
— \(4\tfrac{1}{2}\) at Goll . . . .&\(69\tfrac{3}{4}\)&— 4 per cent . . .&102\\
— \(4\tfrac{1}{2}\) at Bethmann&\(71\tfrac{3}{4}\)&— \(3\tfrac{1}{2}\) Courant&\(98\tfrac{1}{4}\)\\
Baden \(3\tfrac{1}{2}\) . . . . . . . . . . . . . .&\(87\tfrac{3}{4}\)&— \(3\tfrac{1}{2}\) Gold . .&\(97\tfrac{3}{4}\)
\end{tabular}
\end{center}
\SourceLeaf{173}\noindent\hspace*{\parindent}For the gold rate I assumed 1 Louisd’or \(=\) 9 fl. 38 kr. and \(=5\tfrac{1}{2}\) thalers Courant. Some of the prices have, incidentally, fallen a little further since then, although only slightly.

The result of these conversions is that the same interest-bearing capital entered at a face value of 123372 thalers yields only 119044 Thl. 23 Ggr. at current stock-exchange prices. To this sum I add the 800 thalers for which the former Müller house was sold. Thus, with the other items added (cash on hand, etc.), the monetary assets of the widows' fund on 1 July 1851 come to
\begin{center}121548 thalers 22 Ggr.\end{center}
\noindent\hspace*{\parindent}To estimate the adjustment to 1 October 1851 as far as I am able, I subtract from this sum the widows' pensions that fell due at Michaelmas, amounting to . 1787 Thl. 12 Ggr., and add
\begin{center}
\small\setlength{\tabcolsep}{2pt}
\begin{tabular}{l r l r l}
\shortstack[l]{the contributions for the year 1850 to 1851\\. . . . . . . . . . . . . . . . . . . . . .}&780&,,&&\\
\shortstack[l]{the half-year's lease rent for the pharmacy\\. . . . . . . . . . . . . . . . . . . . . . . . . . .}&500&,,&&\\
\shortstack[l]{and a quarter-year's interest income,\\based on last year's income after deducting\\collection costs . . . . . . . . . . . . . . . . . . . . . .}&1248&,,&10&,,
\end{tabular}
\end{center}
\noindent which then gives item (9) above.

\begin{center}\rule{.28\linewidth}{.3pt}\end{center}

\par
In view of the considerable surplus with which the balance account closes, an increase in the pension for the coming period appears permissible, and I have the following observations to make about the size of the increase.

If the question is asked by how much the variable part of the widow's pension must be increased, with all other arrangements retained, to bring debit and credit in the balance account into exact equality, a simple calculation gives this increase \(=\) 13 Thl. 7 Ggr. If a smaller increase is chosen, the revised balance account still closes with a surplus; it closes with a deficit if a larger increase is adopted. Thus, if the variable part of the pension were set at 60 thalers from now on, so that each eligible widow would receive a total of 260 thalers as long as their number does not exceed 18, and otherwise, in addition to the fixed part of 200 thalers, her corresponding share of the total sum of 1080 thalers, the balance account, drawn up in the same way as above, would still close with a surplus of 1695 thalers. There is therefore not only full justification for this measure but also the prospect of a further increase after a few years, provided that no \textit{large} losses occur, the benefit of the higher interest rate continues, and, while the number of widows has not yet reached 18, something is left over each year for the time being from the annual sum allowed for in the calculation.

The balance account would, however, close with a deficit of 877 thalers if the increase were set at 15 thalers, and with a deficit of 3448 thalers if it were set at 20 thalers. A deficit as small as that in the former case would be offset within a short time for the reasons just given. Thus there would, in itself, be no cause for concern at all in setting the variable part of the pension at 65 thalers (and consequently, when there are more than 18 widows, distributing the sum of 1170 thalers). Perhaps, however, one would be reluctant to depart from the practice always observed until now, by which the half-yearly pension has always amounted to a whole number of pistoles (a small convenience that will, of course, disappear of itself as soon as the number of widows has risen above 18). But I would consider setting the variable part at 70 thalers at this stage inadvisable on \SourceLeaf{174}principle alone, although, in the present favourable circumstances, I readily share the hope that the deficit of 3448 thalers would be considerably reduced in the coming years.

\medskip
I believe that in the foregoing I have brought together sufficient material for the university church deputation to make a decision with informed confidence; but I am glad to provide further explanations if these should be considered necessary.

Göttingen, 19 October 1851.\hfill C. F. \textsc{Gauss}.
\begin{center}\rule{.28\linewidth}{.3pt}\end{center}

\clearpage
\Needspace{75pt}
\pdfbookmark[1]{Calculation of the average values of contributions and pensions}{en-witwen-mittelwerthe}
\begin{center}[\textit{Calculation of the average values of contributions and pensions.}\end{center}
\noindent\hspace*{\parindent}The number of members who, in an uninterrupted sequence according to the numbering of their entry dates, had died or otherwise left the professors' widows' fund by 1 October 1851 is 134. For each of these 134 former members, the following table gives the year in which entry took place on 1 Oct. (and only exceptionally on 1 Apr. for No. 134), the number of years and months during which contributions were paid in or widows' and orphans' pensions paid out, and also those that elapsed up to the date from which the pension is reckoned. From these data, the values in the adjacent columns have been determined. At the time of entry, for interest rates of \(3\tfrac{1}{2}\) per cent and 4 per cent, they are equivalent to the contributions paid annually at 10 Thl. and the widows' and orphans' pensions paid at 250 Thl. The amounts of 10 Thl. and 250 Thl. were probably chosen by \textsc{Gauss} because most of the table had already been calculated on this basis in 1845. For the widows still living on 1 Oct. 1851, namely those of members Nos. 86. 103. 104. 109. 112. 114. 122 and 134, the capital value of the pension payments still to be made after that date has been determined with the aid of \textsc{Brune}'s mortality tables, on the assumption that payment is made at the end of each year, but only through the end of the month of death. The mean capital values of contributions and pensions obtained directly from this compilation were used in the balance account of 1851, after multiplication by a correction factor to allow for pensions being paid half-yearly rather than annually. For orphans' pensions, it is assumed here that they continued until the end of the month in which the child completed its 20\textsuperscript{th} year of life.

Unlike the present printed version, the manuscript table has no headings for the individual columns.]

\clearpage
\SourceLeaf{175}
\begin{center}
\fontsize{7.2}{9.3}\selectfont\setlength{\tabcolsep}{1pt}
\begin{adjustbox}{max width=\linewidth}\begin{tabular}{|r|r|l|r|r|r|r|r|r|r|r|r|r|r|}
\hline
\shortstack{Member\\no.}&\shortstack{Widow\\no.}&Name&\shortstack{Year\\of\\entry}&\shortstack{Contrib.\\paid}&Widow&Orphan&\shortstack{Pension\\starts\\after\\entry}&\multicolumn{6}{c|}{\shortstack{Discounted to the date of entry at an\\interest rate of \(3\tfrac{1}{2}\) per cent\qquad of 4 per cent}}\\
&&&&Y. M.&Y. M.&Y. M.&Y. M.&Contrib.&Wid.P&Orph.P&Contrib.&Wid.P&Orph.P\\\hline
1&16&Gebauer&1742&30&5. 9&&30. 9&183.92&391.82&&172.92&333.20&\\
2&1&Treuer&1742&0&18. 7&&0. 5&0&3325.27&&0&3181.63&\\
3&&Gesner&1742&18&&&&131.90&&&126.59&&\\
4&&Hollmann&1742&39&&&&211.02&&&195.84&&\\
5&&Heumann&1742&18&&&&131.90&&&126.59&&\\
6&&Crusius&1742&4&&&&36.73&&&36.30&&\\
7&&Oporin&1742&10&&&&83.17&&&81.11&&\\
8&2&Reinharth&1742&0&1. 6&&1&0&346.14&&0&342.26&\\
9&5&Kohler&1742&12&23. 8&&12. 9&96.63&2565.58&&93.85&2292.07&\\
10&18&Richter&1742&30&7&&31&183.92&526.20&&172.92&444.85&\\[3pt]
11&&v. Haller&1742&2&&&&19.00&&&18.86&&\\
12&&v. Segner&1742&12&&&&96.63&&&93.85&&\\
13&11&Feuerlein&1742&23&6. 8&&24&156.20&640.78&&148.57&560.68&\\
14&20&Ayrer&1742&31&24&&32&187.36&1335.21&&175.88&1086.57&\\
15&3&Penther&1742&7&52&&7. 3&61.14&4631.51&&60.02&4091.28&\\
16&&Kahle&1742&5&&&&45.15&&&44.52&&\\
17&8&Brendel&1742&15&24. 7&&15. 9&115.17&2371.13&&111.18&2084.67&\\
18&&Wähner&1742&17&&&&126.51&&&121.66&&\\
19&&Ribov&1742&16&&&&120.94&&&116.52&&\\
20&&Böhmer&1742&54&&&&241.13&&&219.93&&\\[3pt]
21&&Claproth&1742&5&&&&45.15&&&44.52&&\\
22&4&Kortholt&1742&9&&15. 3&9&76.08&&2139.12&74.35&&1976.36\\
23&6&Wahl&1743&11&14. 2&&12. 3&90.02&1807.60&&87.60&1647.63&\\
24&7&v. Mosheim&1747&7&25.11&&8. 9&61.14&3118.70&&60.02&2829.65&\\
25&&Pütter&1747&60&&&&249.45&&&226.23&&\\
26&27&Michaelis&1751&39&16. 2&&40. 3&211.02&762.94&&195.84&605.26&\\
27&14&Achenwall&1751&20&&18. 5&21. 0&142.12&&1627.44&135.90&&1410.52\\
28&&Weber, A.&1751&11&&&&90.02&&&87.60&&\\
29&&Förtsch&1751&21&&&&146.98&&&140.29&&\\
30&9&Mayer, Tob.&1751&10&18. 2&&10. 9&83.17&2293.04&&81.11&2089.04&\\[3pt]
31&10&Röderer&1751&11&&13. 0&12&90.02&&1704.54&87.60&&1559.24\\
32&19&Vogel&1754&19&33.10&&20&137.10&2468.73&&131.34&2095.65&\\
33&24&Walch&1755&29&3. 9&&29. 9&180.36&310.41&&169.84&265.91&\\
34&&Busching&1754&6&&&&53.29&&&52.42&&\\
35&23&Meister&1755&26&24. 4&&27&168.90&1599.74&&159.83&1332.82&\\
36&17&Matthiae&1755&17&27. 8&&18&126.51&2360.69&&121.66&2042.62&\\
37&21&Murray&1755&20&&15.10&20. 9&142.12&&1469.05&135.90&&1281.09\\
38&&Kuhlenkamp&1755&20&&&&142.12&&&135.90&&\\
39&15&Hamberger&1755&17&8.10&&17. 9&126.51&1016.16&&121.66&912.02&\\
40&&Kästner&1755&18&&&&131.90&&&126.59&&\\[3pt]
41&&Heilmann&1758&5&&&&45.15&&&44.52&&\\
42&&Büttner&1759&10&&&&83.17&&&81.11&&\\
43&34&Claproth, J.&1759&45&16. 1&&45. 9&224.95&629.01&&207.20&486.04&\\
44&30&Gatterer&1759&39&7. 0&&40. 0&211.02&386.09&&195.84&312.54&\\
45&&Klotz&1762&2&&&&19.00&&&18.86&&\\\hline
\end{tabular}\end{adjustbox}
\end{center}
\clearpage
\SourceLeaf{176}
\begin{center}
\fontsize{7.2}{9.3}\selectfont\setlength{\tabcolsep}{1pt}
\begin{adjustbox}{max width=\linewidth}\begin{tabular}{|r|r|l|r|r|r|r|r|r|r|r|r|r|r|}
\hline
\shortstack{Member\\no.}&\shortstack{Widow\\no.}&Name&\shortstack{Year\\of\\entry}&\shortstack{Contrib.\\paid}&Widow&Orphan&\shortstack{Pension\\starts\\after\\entry}&\multicolumn{6}{c|}{\shortstack{Discounted to the date of entry at an\\interest rate of \(3\tfrac{1}{2}\) per cent\qquad of 4 per cent}}\\
&&&&Y. M.&Y. M.&Y. M.&Y. M.&Contrib.&Wid.P&Orph.P&Contrib.&Wid.P&Orph.P\\\hline
46&12&Köhler, J.T.&1763&5&19. 0&&5. 6&45.15&2835.95&&44.52&2646.37&\\
47&39&Heyne&1763&48&21.11&&49. 3&230.91&694.88&&211.95&522.26&\\
48&&Less&1763&27&&&&172.85&&&163.30&&\\
49&13&Schröder&1764&7&21. 0&&7. 9&61.14&2814.56&&60.02&2588.00&\\
50&26&Murray, J.A.&1764&26&14.11&&27. 0&168.90&1132.47&&159.83&960.00&\\[3pt]
51&&Dieze&1764&19&&&&137.10&&&131.34&&\\
52&&Gatzert&1764&1&&&&9.66&&&9.62&&\\
53&37&Wrisberg&1764&43&25.10&&43. 9&220.63&933.65&&203.71&715.73&\\
54&&Zachariae&1765&9&&&&76.08&&&74.35&&\\
55&25&Miller&1766&22&4. 6&&23. 0&151.67&463.95&&144.51&409.87&\\
56&&Beckmann, J.&1766&44&&&&222.83&&&205.49&&\\
57&40&Richter&1767&44&18. 7&&45. 3&222.83&711.21&&205.49&548.26&\\
58&&Feder&1768&28&&&&176.67&&&166.63&&\\
59&&Pepin&1769&5&&&&45.15&&&44.52&&\\
60&&Schlözer&1769&39&&&&211.02&&&195.84&&\\[3pt]
61&29&Lichtenberg&1770&28&49. 3&&28. 9&176.67&2168.49&&166.63&1730.50&\\
62&22&Erxleben&1770&6&37. 2&&7. 3&53.29&4016.23&&52.42&3608.27&\\
63&35&Spangenberg&1771&33&1. 9&11. 6&33. 9&193.90&130.46&688.23&181.48&110.12&563.90\\
64&&Baldinger&1772&9&&&&76.08&&&74.35&&\\
65&38&Meiners&1772&37&15. 6&&38&205.70&798.55&&191.43&641.24&\\
66&32&Eyring&1773&29&23. 0&&30&180.36&1391.30&&169.84&1145.15&\\
67&33&Gmelin&1775&29&23. 2&&29. 6&180.36&1422.06&&169.84&1172.95&\\
68&&Koppe&1776&7&&&&61.14&&&60.02&&\\
69&&Blumenbach&1776&63&&&&253.00&&&228.87&&\\
70&51&Stromeyer&1776&54&17. 4&&54. 0&241.13&500.51&&219.93&370.77&\\[3pt]
71&&Spittler&1779&17&&&&126.51&&&121.66&&\\
72&41&Waldeck&1782&32&32. 4&&33. 3&190.69&1527.32&&178.74&1219.01&\\
73&&Reuss&1783&54&&&&241.13&&&219.93&&\\
74&&Böhmer, J.F.&1784&35&&&&200.01&&&186.65&&\\
75&&Meister&1784&44&&&&222.83&&&205.49&&\\
76&&v. Martens&1784&23&&&&156.20&&&148.57&&\\
77&&Planck&1784&49&&&&232.77&&&213.41&&\\
78&&Möckert&1784&7&&&&61.14&&&60.02&&\\
79&36&Runde&1784&22&14. 8&&22. 9&151.67&1293.70&&144.51&1119.91&\\
80&56&Tychsen&1784&50&10. 2&&50. 6&234.56&370.95&&214.82&283.52&\\[3pt]
81&&Sextro&1784&2&&&&19.00&&&18.86&&\\
82&&Volborth&1784&7&&&&61.14&&&60.02&&\\
83&&Brandis&1787&2&&&&19.00&&&18.86&&\\
84&&Grellmann&1787&14&&&&109.20&&&105.63&&\\
85&&Buhle&1787&8&&&&68.74&&&67.33&&\\
86&66&Heeren&1787&54&?&&54. 9&241.13&456.65&&219.93&337.14&\\
87&&Hugo&1788&56&&&&244.10&&&222.20&&\\
88&47&Eichhorn&1788&39&7.10&&39. 0&211.02&440.96&&195.84&358.01&\\
89&&Arnemann&1789&12&&&&96.63&&&93.85&&\\
90&&Seyffer&1789&14&&&&109.20&&&105.63&&\\\hline
\end{tabular}\end{adjustbox}
\end{center}
\clearpage
\SourceLeaf{177}
\begin{center}
\fontsize{7.2}{9.3}\selectfont\setlength{\tabcolsep}{1pt}
\begin{adjustbox}{max width=\linewidth}\begin{tabular}{|r|r|l|r|r|r|r|r|r|r|r|r|r|r|}
\hline
\shortstack{Member\\no.}&\shortstack{Widow\\no.}&Name&\shortstack{Year\\of\\entry}&\shortstack{Contrib.\\paid}&Widow&Orphan&\shortstack{Pension\\starts\\after\\entry}&\multicolumn{6}{c|}{\shortstack{Discounted to the date of entry at an\\interest rate of \(3\tfrac{1}{2}\) per cent\qquad of 4 per cent}}\\
&&&&Y. M.&Y. M.&Y. M.&Y. M.&Contrib.&Wid.P&Orph.P&Contrib.&Wid.P&Orph.P\\\hline
91&28&Bürger&1789&4&&17. 1&4. 9&36.73&&2695.53&36.30&&2532.99\\
92&&Schrage&1790&1&&&&9.66&&&9.62&&\\
93&46&Stäudlin&1790&36&4. 0&&36. 3&202.90&263.87&&189.08&218.97&\\
94&&Marezoll&1790&2&&&&19.00&&&18.86&&\\
95&45&Osiander&1792&29&5. 2&&29. 9&180.36&417.84&&169.84&356.78&\\
96&&Berg&1794&6&&&&53.29&&&52.42&&\\
97&&Althof&1794&3&&&&28.02&&&27.75&&\\
98&&v. Ammon&1794&10&&&&83.17&&&81.11&&\\
99&&Leist&1795&12&&&&96.63&&&93.85&&\\
100&49&Sartorius&1797&31&1.11&2. 7&31. 3&187.36&155.45&193.87&175.88&132.77&163.80\\[3pt]
101&&Mayer&1799&29&&&&180.36&&&169.84&&\\
102&48&Bouterweck&1799&29&&4. 1&29. 3&180.36&&342.13&169.84&&293.58\\
103&44&Fiorillo&1799&22&?&&22. 3&151.67&2465.51&&144.51&2051.41&\\
104&31&Schönemann&1799&2&?&&3. 0&19.00&5469.38&&18.86&4911.00&\\
105&&Martin&1803&1&&&&9.66&&&9.62&&\\
106&61&Himly&1803&33&8. 0&&33. 9&193.90&538.16&&181.48&447.97&\\
107&&Thibaut&1804&1&&&&9.66&&&9.62&&\\
108&60&Schrader&1804&32&13. 5&&32. 6&190.69&867.28&&178.74&717.98&\\
109&70&Langenbeck&1804&46&?&&46. 9&227.01&559.31&&208.85&427.74&\\
110&&Pätz&1805&1&&&&9.66&&&9.62&&\\[3pt]
111&&Herbart&1805&3&&&&28.02&&&27.75&&\\
112&55&Harding&1805&29&?&&29. 3&180.36&1610.43&&169.84&1316.31&\\
113&&Benecke&1805&16&&&&120.94&&&116.52&&\\
114&62&Bunsen&1805&31&?&&31. 9&187.36&1183.66&&175.88&969.77&\\
115&57&Stromeyer&1806&29&14. 9&&29. 3&180.36&1039.03&&169.84&871.57&\\
116&&Artaud&1806&28&&&&176.67&&&166.63&&\\
117&&Gauss&1807&38&&&&208.41&&&193.68&&\\
118&54&Hempel&1807&26&&8. 8&26. 9&168.90&&733.41&159.83&&630.52\\
119&&Lüder&1809&3&&&&28.02&&&27.75&&\\
120&&Bergmann&1810&34&&&&197.01&&&184.11&&\\[3pt]
121&42&Wunderlich&1810&5&25. 2&&5. 9&45.15&3394.86&&44.52&3129.00&\\
122&52&Planck&1810&21&?&&21. 6&146.98&2113.17&&140.29&1793.60&\\
123&&Salfeld&1810&3&&&&28.02&&&27.75&&\\
124&&Hausmann&1811&37&&&&205.70&&&191.43&&\\
125&&Pott&1814&15&&&&115.17&&&111.18&&\\
126&67&Bauer&1814&29&1. 6&&29. 0&180.36&132.10&&169.84&114.14&\\
127&&Heise&1814&3&&&&28.02&&&27.75&&\\
128&43&v. Crell&1814&2&14. 5&&2. 0&19.00&2606.64&&18.86&2495.03&\\
129&&Schulze&1814&18&&&&131.90&&&126.59&&\\
130&&Dissen&1814&15&&&&115.17&&&111.18&&\\[3pt]
131&&Eichhorn&1817&11&&&&90.02&&&87.60&&\\
132&&Schweppe&1818&3&&&&28.02&&&27.75&&\\
133&64&Müller&1819&21&6. 2&3. 3&21. 3&146.98&657.08&294.08&140.29&583.26&255.08\\
134&63&Göschen&1822&15. 6&?&&15. 9&118.66&2153.55&&113.85&1859.85&\\\hline
\end{tabular}\end{adjustbox}
\end{center}

\clearpage
\SourceLeaf{178}
\thispagestyle{empty}
\pdfbookmark[0]{Tables for determining the present value of single life annuities and joint life annuities}{en-tafeln-leibrenten}\hypertarget{en-tafeln-leibrenten}{}\zlabel{en-tafeln-leibrenten}
\vspace*{.9in}
\begin{center}
{\Large TABLES}\par\vspace{30pt}
{\large FOR DETERMINING THE PRESENT VALUE}\par\vspace{30pt}
{\Large OF SINGLE LIFE ANNUITIES}\par\vspace{25pt}
AND\par\vspace{25pt}
{\Large OF JOINT LIFE ANNUITIES.}
\end{center}
\clearpage
\clearpage
\SourceLeaf{179}
\fancyhead[L]{\small POSTHUMOUS PAPERS.}
\begin{center}
\fontsize{7.2}{10}\selectfont\setlength{\tabcolsep}{1pt}

\end{center}

\clearpage
\SourceLeaf{181}
\begin{center}
Joint life annuities.\par\smallskip
Man's age at the side. Woman's age difference at the top.\par\smallskip
Interest rate \(3\tfrac{1}{2}\) per cent\par\medskip
\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{1.3pt}
\begin{tabular}{|r|rrrrrrrrrrr|}
\hline
&\(+1\)&0&\(-1\)&\(-2\)&\(-3\)&\(-4\)&\(-5\)&\(-6\)&\(-7\)&\(-8\)&\(-9\)\\[8pt]
20&1.20442&1.20460&&&&&&&&&\\
21&1.20138&1.20177&1.20191&&&&&&&&\\
22&1.19796&1.19858&1.19893&1.19910&&&&&&&\\
23&1.19417&1.19504&1.19563&1.19600&1.19605&&&&&&\\
24&1.18999&1.19109&1.19193&1.19252&1.19278&1.19280&&&&&\\[5pt]
25&1.18541&1.18672&1.18780&1.18864&1.18912&1.18934&1.18935&&&&\\
26&1.18047&1.18201&1.18329&1.18435&1.18507&1.18552&1.18572&1.18569&&&\\
\hline\end{tabular}
\end{center}
\clearpage
\SourceLeaf{182}
\begin{center}
Joint life annuities.\par\smallskip
Man's age at the side. Woman's age difference at the top.\par\smallskip
Interest rate \(3\tfrac{1}{2}\) per cent.\par\medskip
\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{1.3pt}
%
\end{center}

\clearpage
\SourceLeaf{183}
\begin{center}
Joint life annuities.\par\smallskip
Man's age at the side. Woman's age difference at the top.\par\smallskip
Interest rate \(3\tfrac{1}{2}\) per cent.\par\medskip
\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{1.3pt}
%
\end{center}
\clearpage
\SourceLeaf{184}
\begin{center}
Joint life annuities.\par\smallskip
Man's age at the side. Woman's age difference at the top.\par\smallskip
Interest rate \(3\tfrac{1}{2}\) per cent.\par\medskip
\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{1.3pt}
%
\end{center}

\clearpage
\SourceLeaf{185}
\begin{center}
Joint life annuities.\par\smallskip
Man's age at the side. Woman's age difference at the top.\par\smallskip
Interest rate \(4\) per cent.\par\medskip
\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{1.3pt}
%
\end{center}
\clearpage
\SourceLeaf{186}
\begin{center}
Joint life annuities.\par\smallskip
Man's age at the side. Woman's age difference at the top.\par\smallskip
Interest rate \(4\) per cent.\par\medskip
\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{1.3pt}
%
\end{center}

\clearpage
\SourceLeaf{187}
\begin{center}
Joint life annuities.\par\smallskip
Man's age at the side. Woman's age difference at the top.\par\smallskip
Interest rate \(4\) per cent.\par\medskip
\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{1.3pt}
%
\end{center}
\clearpage
\SourceLeaf{188}
\begin{center}
Joint life annuities.\par\smallskip
Man's age at the side. Woman's age difference at the top.\par\smallskip
Interest rate \(4\) per cent.\par\medskip
\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{1.3pt}
%
\end{center}

\clearpage
\SourceLeaf{189}
\pdfbookmark[1]{Arrangement and use of the tables.}{en-witwen-einrichtung}
\begin{center}ARRANGEMENT AND USE OF THE TABLES.\end{center}
\noindent\hspace*{1.2em} [The numerical data in these tables are based on the observations compiled by \textsc{Brune} in volume 16 of \textsc{Crelle}'s Journal für Mathematik concerning the successive admission, from 1776 to 1834, of 31500 married couples to the Royal Prussian General Widows' Pension Institution. The tables give the logarithms of the numbers of women (\(\log fm\)) and men (\(\log FM\)) who, out of 10000 who had completed their 20\textsuperscript{th} year, survived to the end of the year of age (\(m\) or \(M\)) indicated in the middle. There is, however, this departure from \textsc{Brune}: the deaths of men over 80 are calculated in the same proportion as those observations give for women, because, as mentioned in the balance calculation of 1845, the records of the Prussian widows' fund contain insufficient data to determine directly the mortality of men at advanced ages. Beside the logarithms of the living, under the heading decr., stand the absolute values of the differences of those logarithms (\(\log gm=\log\frac{f(m-1)}{fm}\) and \(\log Gm=\log\frac{F(M-1)}{FM}\)), expressed in units of the seventh decimal place. Using the mortality table thus obtained, \textsc{Gauss} calculated the single life and joint life annuities at interest rates of \(3\tfrac{1}{2}\) per cent and 4 per cent.

The single life annuity values, given both as logarithms and as numbers (\(\varphi m,\Phi M\)), take the end of the year of age of the woman (\(m\)) or man (\(M\)) indicated in the middle as the present moment, and assume that one monetary unit is paid at the end of each subsequent year if the person survives to that time, so that
\[
\begin{aligned}
\varphi m\mathord{.}fm&=\rho f(m+1)+\rho\rho f(m+2)+\rho^3f(m+3)+.\ .\ .\\
\Phi M\mathord{.}FM&=\rho F(M+1)+\rho\rho F(M+2)+\rho^3F(M+3)+.\ .\ .
\end{aligned}
\]
where \(\rho\) denotes the discount factor (\(=\tfrac{200}{207}\) at \(3\tfrac{1}{2}\) per cent and \(=\tfrac{25}{26}\) at 4 per cent).

The joint life annuity table contains the logarithms of the values \(\psi(m,M)\). At the moment corresponding to the man's age (\(M\)) given at the side, these are the values of annuities paying one monetary unit at the end of each following year if the man (present age \(=M\)) and woman (age difference \(=m-M\)) are both alive. They are therefore determined by the formula:
\[
\begin{aligned}
\psi(m,M)\mathord{.}fm\mathord{.}Fm&=\rho f(m+1)\mathord{.}F(M+1)\\
&\quad+\rho\rho f(m+2)\mathord{.}F(M+2)\\
&\quad+\rho^3f(m+3)\mathord{.}F(M+3)+.\ .
\end{aligned}
\]
\SourceLeaf{190}
\Needspace{5\baselineskip}
\pdfbookmark[2]{Values of life annuities and life insurance for men.}{en-witwen-maenner}
\begin{center}\textit{Values of life annuities and life insurance for men.}\end{center}
\noindent\hspace*{1.2em} \textsc{Gauss} used the table of men's life annuities to calculate precisely the effect that the provision in the statutes prohibiting a living member from withdrawing would have. He finds that, for the 42 married members in the balance calculation of 1 Oct. 1845, it would increase the present value of the contributions by 898 thalers at \(3\tfrac{1}{2}\) per cent and by 665 thalers at 4 per cent. He also used this table for some calculations of life insurance values, taking, for a man's present age of \(M\) years, \(\rho-(1-\rho)\Phi M\) as the present value of one monetary unit payable at the end of the year of death.]

\Needspace{6\baselineskip}
\pdfbookmark[2]{Value of the existing widow's pension Pm.}{en-witwen-pension-pm}
\begin{center}\textit{Value of the existing widow's pension \(Pm\).}\end{center}
\noindent \(m\)\quad widow's present age.\par
\noindent \(\varphi m\)\quad value of the pension if payment is made annually and only to those still living.\par
\noindent \(\rho\)\quad discount factor (\(=\tfrac{25}{26}\) for 4 per cent, \(=\tfrac{200}{207}\) for \(3\tfrac{1}{2}\) per cent), or the interest rate understood in the sense that \(\rho\) grows to 1 after one year.\par
\noindent \(fx\)\quad persons living at age \(x\), as given in the mortality table.

[The balance is calculated for 1 October of a specified year, and this moment is everywhere called simply the present moment. Under the Regulations of 11 October 1833 and the subsequent orders concerning the professors' widows' fund, the pension is paid in half-yearly instalments due on 1 April and 1 October of each year, and for widows it ceases with the month of death, which is paid in full. Accordingly, for the probable present value \(Pm\) of a widow's pension paying one monetary unit annually:]
\[
\begin{aligned}
fm\mathord{.}Pm&=\tfrac{1}{12}\rho^{\frac{1}{2}}\{fm+f(m+\tfrac{1}{12})+f(m+\tfrac{2}{12})+.\ .+f(m+\tfrac{5}{12})\}\\
&\quad+\tfrac{1}{12}\rho\{f(m+\tfrac{6}{12})+f(m+\tfrac{7}{12})+.\ .\ .\ .+f(m+\tfrac{11}{12})\}\\
&\quad+\text{etc.}
\end{aligned}
\]
\noindent or
\[
fm\mathord{.}Pm=\tfrac{1}{2}\rho^{\frac{1}{2}}f(m+\tfrac{5}{24})+\tfrac{1}{2}\rho f(m+\tfrac{17}{24})+\tfrac{1}{2}\rho^{\frac{3}{2}}f(m+\tfrac{29}{24})+\text{etc.}
\]
\noindent for which one may take
\[
=\rho^{\frac{3}{4}}f(m+\tfrac{11}{24})+\rho^{\frac{7}{4}}f(m+\tfrac{35}{24})+\text{etc.}
\]
\noindent The table gives
\[
fm\mathord{.}\varphi m=\rho f(m+1)+\rho\rho f(m+2)+.\ .\ .
\]
\noindent thus
\[
\begin{aligned}
Pm&=\rho^{-\frac{1}{4}}\mathord{.}\frac{f(m-\tfrac{13}{24})}{fm}\mathord{.}\varphi(m-\tfrac{13}{24})\\
&=\rho^{-\frac{1}{4}}\mathord{.}g(m+\tfrac{11}{48})^{\frac{13}{24}}\mathord{.}\varphi(m-\tfrac{13}{24})
\end{aligned}
\]
\relax
[if the values of \(\log f(m-1)-\log fm\) given in the above table under decr. in units of the seventh decimal place are denoted by \(\log\mathord{.}gm\). A formula somewhat more convenient for calculating auxiliary tables is obtained if, for every integer \(n\) and every proper fraction \(k\), \(f(n+k)\) is replaced by the quantity \((k-1)fn+kf(n+1)\), namely:]
\SourceLeaf{191}
\[
Pm=A+B\mathord{.}\varphi m
\]
\noindent where
\[
48A=19\rho^{\frac{1}{2}}+7\rho,\qquad48B=5\rho^{-\frac{1}{2}}+17+19\rho^{\frac{1}{2}}+7\rho
\]
\noindent and, with sufficient approximation
\[
A=\tfrac{13}{24}\rho^{\frac{33}{52}},\qquad B=\rho^{\frac{7}{24}}
\]
\noindent for \(3\tfrac{1}{2}\) per cent.\quad \(\log\tfrac{1}{\rho}=0.0149403\)\quad Exact
\[
A=0.52998474,\qquad\log B=9.9956901
\]
\noindent the approximate formula gives
\[
A=0.5299694,\qquad\log B=9.9956424
\]
\noindent The calculation had used \(\tfrac{13}{24}+\varphi m=P^{0}\)\par
\noindent one may therefore put
\[
\begin{aligned}
P&=\rho^{\frac{7}{24}}P^{0}-\tfrac{13}{24}(\rho^{\frac{7}{24}}-\rho^{\frac{3}{4}})\\
&=P^{0}-\tfrac{7}{24}(1-\rho)P^{0}-\tfrac{143}{576}(1-\rho)
\end{aligned}
\]
\noindent thus for \(3\tfrac{1}{2}\) per cent.\quad \(P=P^{0}-\tfrac{49}{4968}P^{0}-\tfrac{1091}{119232}\)\par
\noindent for 4 per cent.\quad \(P=P^{0}-\tfrac{7}{624}P^{0}-\tfrac{11}{1152}\)

\Needspace{14\baselineskip}
Example: no. 65. H.\ . 4 per cent.\quad \(m=53.784\)
\begin{center}
\fontsize{8}{13}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{ll}
\(\log\varphi(m-\tfrac{13}{24})\ .\ .\ .\ .\ .\)&1.05488\\
\(\text{comp.}\log\rho^{\frac{1}{4}}\ .\ .\ .\ .\ .\ .\)&0.00426\\
\(\log g(m+\tfrac{11}{49})^{\frac{13}{28}}\ .\ .\ .\ .\)&0.00440\\\cline{2-2}
&1.06354\\
\(P=\)&11.5755
\end{tabular}\qquad
\begin{tabular}{ll}
\(\log\varphi m\ .\ .\ .\ .\)&1.04830\\
\(\log\rho^{\frac{7}{24}}\ .\ .\)&\(-0.00497\)\\
\(B\varphi m\ .\ .\ .\ .\)&11.0492\\
\(\tfrac{13}{24}\rho^{\frac{3}{4}}\ .\ .\ .\ .\ .\)&0.5260\\\cline{2-2}
&11.5752
\end{tabular}\par\medskip
Correction of the earlier value \(P^{0}\)\par\smallskip
\(P^{0}-\tfrac{1}{99}\tfrac{105}{104}P^{0}-\tfrac{11}{1152}\)\par\smallskip
\begin{tabular}{r}
\(\tfrac{13}{24}+\varphi m=11.7179\)\\
\(-0.1314\ 5\)\\
\(-0.0095\ 5\)\\\hline
11.5769
\end{tabular}
\end{center}

\Needspace{5\baselineskip}
\pdfbookmark[2]{Existing marriage.}{en-witwen-stehende-ehe}
\begin{center}\textit{Existing marriage.}\end{center}
\noindent\hspace*{1.2em} The man's age is \(M\) and the woman's \(m\) as of Oct. 1. In the mortality table, living men of age \(x=Fx\); value of the widow's pension \(=R-Q\).

[Under the statutes, the pension begins when the quarter of grace ends, is paid in half-yearly instalments due on 1 April and 1 October each year, and ceases at the end of the month of death. Thus, for the present value \(R-Q\) of a widow's pension that may become payable, amounting to one monetary unit annually,
\[
\begin{aligned}
(R-Q)\mathord{.}fm\mathord{.}Fm&=\tfrac{1}{12}\rho\{Fm-F(m+\tfrac{1}{4})\}\\
&\qquad\{f(m+\tfrac{6}{12})+f(m+\tfrac{7}{12})+f(m+\tfrac{8}{12})\}\\
&\quad+\tfrac{1}{12}\rho\{Fm-F(m+\tfrac{2}{4})\}\\
&\qquad\{f(m+\tfrac{9}{12})+f(m+\tfrac{10}{12})+f(m+\tfrac{11}{12})\}\\
&\quad+\tfrac{1}{12}\rho^{\frac{3}{2}}\{Fm-F(m+\tfrac{3}{4})\}\\
&\qquad\{f(m+\tfrac{12}{12})+f(m+\tfrac{13}{12})+f(m+\tfrac{14}{12})\}\\
&\quad+\tfrac{1}{12}\rho^{\frac{3}{2}}\{Fm-F(m+\tfrac{4}{4})\}\\
&\qquad\{f(m+\tfrac{15}{12})+f(m+\tfrac{16}{12})+f(m+\tfrac{17}{12})\}\\
&\quad+\text{etc.}
\end{aligned}
\]
\noindent or:]
\[
\begin{aligned}
R\mathord{.}fm&=\tfrac{1}{2}\rho f(m+\tfrac{17}{24})+\tfrac{1}{2}\rho^{\frac{3}{2}}f(m+\tfrac{29}{24})+\tfrac{1}{2}\rho\rho f(m+\tfrac{41}{24})+.\ .\\
&=\rho^{\frac{5}{4}}f(m+\tfrac{23}{24})+\rho^{\frac{9}{4}}f(m+\tfrac{47}{24})+.\ .
\end{aligned}
\]
\[
R=\tfrac{1}{24}\rho^{\frac{5}{4}}+\rho^{\frac{7}{24}}\varphi m
\]
\[
\begin{aligned}
Q\mathord{.}fm\mathord{.}Fm&=\rho^{\frac{5}{4}}f(m+\tfrac{23}{24})\mathord{.}F(M+\tfrac{5}{8})\\
&\quad+\rho^{\frac{9}{4}}f(m+\tfrac{47}{24})F(M+\tfrac{13}{8})+.\ .
\end{aligned}
\]
\SourceLeaf{192}
\Needspace{5\baselineskip}
\pdfbookmark[2]{Value of the contributions still to be paid S.}{en-witwen-beitraege}
\begin{center}\textit{Value of the contributions still to be paid \(S\).}\end{center}
\noindent\hspace*{1.2em} [Regulations of 11 October 1833 and 24 November 1846. Every participant in the widows' fund must pay the contribution to the accountant annually in arrears on 17 September, and these contributions are reckoned from Michaelmas to Michaelmas. — If a member of the widows' fund dies in the first half of the contribution year, that is, in the months from October to March inclusive, the heirs no longer have to pay the contribution for that year; but if a member dies in the second half of the year, the heirs must still pay the full contribution on 17 September of the year of death. — Participants must give notice of withdrawal by a written declaration before 17 September of the membership year running from Michaelmas to Michaelmas; the annual contribution falling due on that day must nevertheless be paid once more in full. Anyone who misses this deadline must still pay for the whole following membership year, but also remains a member until then.

For the present value \(S\) of one monetary unit payable annually as a contribution, one therefore obtains:]
\[
S\mathord{.}fm\mathord{.}Fm=\rho\mathord{.}fm\mathord{.}F(M+\tfrac{1}{2})+\rho\rho\mathord{.}f(m+1)\mathord{.}F(M+\tfrac{3}{2})+.\ .
\]
\noindent Thus, if one writes
\[
\psi(m,M)\mathord{.}fm\mathord{.}Fm=\rho f(m+1)F(m+1)+\rho\rho f(m+2)F(m+2)+.\ .\ .
\]
\noindent then
\[
\begin{aligned}
Q&=\frac{f(m-\tfrac{1}{24})}{fm}\mathord{.}\frac{F(M-\tfrac{3}{8})}{FM}\mathord{.}\rho^{\frac{1}{4}}\psi(m-\tfrac{1}{24},M-\tfrac{3}{8})\\[5pt]
S&=\frac{f(m-1)}{fm}\mathord{.}\frac{F(M-\tfrac{1}{2})}{FM}\mathord{.}\psi(m-1,M-\tfrac{1}{2})
\end{aligned}
\]
\noindent If one also writes
\[
\begin{aligned}
\frac{f(m-1)}{fm}&=gm\\[5pt]
\frac{F(M-1)}{FM}&=GM
\end{aligned}
\]
\noindent one obtains
\[
\begin{aligned}
R&=\tfrac{1}{24}\rho^{\frac{5}{4}}+\rho^{\frac{7}{24}}\varphi m\\
Q&=g(m+\tfrac{23}{48})^{\frac{1}{24}}\mathord{.}G(M+\tfrac{5}{16})^{\frac{3}{8}}\mathord{.}\rho^{\frac{1}{4}}\mathord{.}\psi(m-\tfrac{1}{24},M-\tfrac{3}{8})\\
S&=gm\mathord{.}G(M+\tfrac{1}{4})^{\frac{1}{2}}\mathord{.}\psi(m-1,M-\tfrac{1}{2})
\end{aligned}
\]
\SourceLeaf{193}
\Needspace{17\baselineskip}
Example: no. 138 Conradi.\quad \(M=65.02,\quad m=46.08\)
\begin{center}
\fontsize{9}{14}\selectfont\setlength{\tabcolsep}{5pt}
\begin{tabular}{lrr}
&4 per cent.&\(3\tfrac{1}{2}\) per cent.\\
\(\log\varphi m\ .\ .\ .\ .\)&1.12875&1.15233\\
\(\tfrac{7}{24}\log\rho\ .\ .\ .\ .\)&\(-497\)&\(-436\)\\
&13.2979&14.0594\\
\(\tfrac{1}{24}\rho^{\frac{5}{4}}\ .\ .\ .\ .\)&0.0397&399\\\cline{2-3}
\(R=\)&13.3376&14.0993\\\cline{2-3}
for \(Q,\ \log\psi\ .\ .\ .\)&0.80912&0.82183\\
\(\log gG\ .\ .\)&\(+897\)&\(+897\)\\
\(\tfrac{1}{4}\log\rho\ .\ .\ .\)&\(-426\)&\(-374\)\\
\(Q=\)&6.5137&6.7150\\
\(R-Q=\)&6.8239&7.3843\\\hline
for \(S,\ \log\psi\ .\ .\ .\)&0.81325&0.82606\\
\(\log gG\ .\ .\)&\(+1744\)&\(+1744\)\\
\(S=\)&6.7716&6.9743\\\hline
\end{tabular}
\end{center}
\[
\begin{aligned}
\log\rho&=-0.0170333393\quad\text{for 4 per cent.}\\
\log\rho&=-0.0149403498\quad\text{for }3\tfrac{1}{2}\text{ per cent.}
\end{aligned}
\]
\begin{center}
\fontsize{9}{14}\selectfont\setlength{\tabcolsep}{4pt}
\begin{tabular}{c|c}
for \(Q\)&for \(S\)\\
\(\psi(46.04;64.65)\ .\ .\ 18.61\)&\(\psi(45.08;64.52)\ .\ .\ 19.44\)\\
18.61&19.44\\
\begin{tabular}{r||r|r}64&0.82079&0.83374\\65&0.80284&0.81540\end{tabular}&\begin{tabular}{r|r}0.82251&0.83552\\0.80470&0.81732\end{tabular}\\
\(g(46.56)\ .\ .\ .\ 25\)&\(g(46.08)\ .\ .\ .\ 588\)\\
\(G(65.33)\ .\ .\ .\ 872\)&\(G(65.27)\ .\ .\ .\ 1156\)
\end{tabular}
\end{center}

\noindent\hspace*{1.2em} In constructing these tables, \textsc{Gauss} used his five-place table for calculating the logarithm of the sum of quantities given only by their logarithms rather than by the quantities themselves, and therefore began, for each interest rate and each age difference, by determining the annuity values for the highest ages. For this reason, even apart from the improvement that the mortality table has already undergone since then through the broader observations of the Prussian widows' fund, individual numerical entries may be inaccurate by a few units in the fifth decimal place of the logarithms.

I have corrected in printing some computational errors that I noticed by forming the quotients between the \(3\tfrac{1}{2}\) and 4 per cent annuity values and the differences between successive quotients. In units of the fifth decimal place of the logarithm, these errors amount, at the places where they originate, to: \(+20\) for the woman's 77th year in her single life annuity values at 4 per cent, and also for the man's 71st and 93rd years and the woman's respective age differences of \(+1\) and 0 years at \(3\tfrac{1}{2}\) per cent; \(+10\) for the man's 76th year in his single life annuity value at \(3\tfrac{1}{2}\) per cent, and the same amount for the man's 79th year and the woman's age difference of \(-9\) years at 4 per cent; \(-10\) for the man's 28th, 68th, 91st, 94th and 94th years and the respective age differences of \(-8\), \(-13\), \(-11\), \(-2\), and \(-14\) years at the respective rates \(4.4.3\tfrac{1}{2}.4\) and \(3\tfrac{1}{2}\) per cent. These and a few other smaller computational errors have had some influence on the determination of the annuity values for the immediately younger ages; this influence disappears gradually and, in the extreme case, only at the end of the second decade. The numerical values of the single life annuities are derived from the logarithms, and after the stated correction of the latter they have also had to undergo a corresponding change here.

The formulas to be used in applying the tables, and their worked examples, are taken from scattered notes on individual slips and are explained here by a few inserted passages
\begin{flushright}\textsc{Schering.}\end{flushright}
\begin{center}\rule{.3\linewidth}{.3pt}\end{center}

\clearpage
\SourceLeaf{194}
\thispagestyle{empty}
\pdfbookmark[0]{General solution of the problem of mapping parts of a given surface to another}{en-abbildung}\hypertarget{en-abbildung}{}\zlabel{en-abbildung}
\vspace*{.35in}
\begin{center}
{\large GENERAL SOLUTION OF THE PROBLEM}\par\bigskip
{\Large OF MAPPING THE PARTS OF A GIVEN SURFACE}\par\bigskip
TO ANOTHER GIVEN SURFACE IN SUCH A WAY\par\bigskip
THAT THE IMAGE IS SIMILAR TO THE OBJECT MAPPED\par\bigskip
IN THEIR SMALLEST PARTS\par\vspace{28pt}
BY\par\vspace{28pt}
{\large CARL FRIEDRICH GAUSS}\par\vspace{30pt}
{\small AS AN ANSWER TO THE PRIZE QUESTION SET BY THE ROYAL SOCIETY OF SCIENCES\par
AT COPENHAGEN FOR MDCCCXXII.}\par\bigskip
\end{center}
\begin{flushright}‘From these the way is paved to greater things.’\end{flushright}
\vfill
\begin{center}
\rule{.8\linewidth}{.3pt}\par\smallskip
Astronomische Abhandlungen edited by H. C. \textsc{Schumacher}.\par
Third fascicle. Altona 1825.\par\smallskip
\rule{.8\linewidth}{.3pt}
\end{center}
\clearpage
\SourceLeaf{196}
\fancyhead[L]{\small GENERAL SOLUTION OF THE PROBLEM}
\pdfbookmark[1]{Preface, December 1822}{en-abbildung-vorrede}
The author of this treatise believed he had to regard the choice, twice made, of the problem that forms its subject as evidence of the importance the Royal Society attaches to it. This encouraged him to submit to the Society the solution he had found some time before; otherwise, learning of the prize question so late would have deterred him. He regrets that this circumstance forced him to confine himself almost entirely to the essentials and to indicating a few more immediate applications to map projections and higher geodesy. Without the approaching deadline, he would gladly have pursued the development of certain subsidiary matters further and treated the many applications in higher geodesy in detail; he must now reserve this for another time and place.

December 1822.
\begin{center}\rule{.3\linewidth}{.3pt}\end{center}
\clearpage
\SourceLeaf{198}
\begin{center}
{\large GENERAL SOLUTION OF THE PROBLEM}\par\bigskip
OF MAPPING THE PARTS OF A GIVEN SURFACE\par\medskip
TO ANOTHER GIVEN SURFACE IN SUCH A WAY\par\medskip
THAT THE IMAGE IS SIMILAR TO THE OBJECT MAPPED\par\medskip
IN THEIR SMALLEST PARTS.\par\bigskip
\rule{.25\linewidth}{.3pt}
\end{center}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{en-abbildung-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\Article{1}
The nature of a curved surface is determined by an equation between the coordinates \(x,y,z\) of each of its points. By virtue of this equation, each of these three variable quantities can be regarded as a function of the other two. It is more general still to introduce two further variable quantities \(t,u\) and represent each of \(x,y,z\) as a function of \(t\) and \(u\); then, at least generally speaking, definite values of \(t\) and \(u\) always correspond to a definite point on the surface, and conversely.

\Article{2}
For a second curved surface, let \(X,Y,Z,T,U\) have meanings analogous to those of \(x,y,z,t,u\), respectively, for the first.

\Article{3}
To \textit{map} the first surface to the second means to specify a rule by which a definite point on the second surface is to correspond to each point on the first. This is done by setting \(T\) and \(U\) equal to definite functions of the two variable quantities \(t\) and \(u\).
\SourceLeaf{199}
If the mapping is to satisfy certain conditions, these functions can no longer be arbitrary. Since \(X,Y,Z\) thereby also become functions of \(t\) and \(u\), these functions must satisfy both the condition prescribed by the nature of the second surface and the condition that the mapping is to fulfill.

\Article{4}
The problem set by the Royal Society of Sciences requires the image to be similar to the object mapped in the smallest parts. The first step is to express this condition analytically.

Let differentiation of the functions of \(t,u\) that express \(x,\allowbreak y,\allowbreak z,\allowbreak X,\allowbreak Y,\allowbreak Z\) give the following equations:
\[
\begin{aligned}
\mathrm{d}x&=a\,\mathrm{d}t+a^{\prime}\,\mathrm{d}u\\
\mathrm{d}y&=b\,\mathrm{d}t+b^{\prime}\,\mathrm{d}u\\
\mathrm{d}z&=c\,\mathrm{d}t+c^{\prime}\,\mathrm{d}u\\
\mathrm{d}X&=A\,\mathrm{d}t+A^{\prime}\,\mathrm{d}u\\
\mathrm{d}Y&=B\,\mathrm{d}t+B^{\prime}\,\mathrm{d}u\\
\mathrm{d}Z&=C\,\mathrm{d}t+C^{\prime}\,\mathrm{d}u
\end{aligned}
\]
\noindent The prescribed condition requires, first, that all infinitesimal lines issuing from one point on the first surface and lying in it be proportional to their corresponding lines on the second surface, and second, that the former make the same angles with one another as the latter.

Such a line element on the first surface is
\[
\begin{aligned}
={}&\BareRoot{\bigl((aa+bb+cc)\mathrm{d}t^2+2(aa^{\prime}+bb^{\prime}+cc^{\prime})\mathrm{d}t\mathord{.}\mathrm{d}u}\\
&\qquad+(a^{\prime}a^{\prime}+b^{\prime}b^{\prime}+c^{\prime}c^{\prime})\mathrm{d}u^2\bigr)
\end{aligned}
\]
\noindent and the corresponding element on the second surface is
\[
\begin{aligned}
={}&\BareRoot{\bigl((AA+BB+CC)\mathrm{d}t^2+2(AA^{\prime}+BB^{\prime}+CC^{\prime})\mathrm{d}t\mathord{.}\mathrm{d}u}\\
&\qquad+(A^{\prime}A^{\prime}+B^{\prime}B^{\prime}+C^{\prime}C^{\prime})\mathrm{d}u^2\bigr).
\end{aligned}
\]
\noindent If the two are to stand in a definite ratio to one another, independently of \(\mathrm{d}t\) and \(\mathrm{d}u\), then the three quantities
\[
aa+bb+cc,\quad aa^{\prime}+bb^{\prime}+cc^{\prime},\quad a^{\prime}a^{\prime}+b^{\prime}b^{\prime}+c^{\prime}c^{\prime}
\]
\noindent must evidently be proportional, respectively, to the following three:
\SourceLeaf{200}
\[
AA+BB+CC,\quad AA^{\prime}+BB^{\prime}+CC^{\prime},\quad A^{\prime}A^{\prime}+B^{\prime}B^{\prime}+C^{\prime}C^{\prime}
\]
\noindent If the values
\[
t,u\quad\text{and}\quad t+\delta t,u+\delta u
\]
\noindent correspond to the endpoints of a second element on the first surface, then the cosine of the angle it makes with the first element is
\[
=\frac{\begin{gathered}(a\,\mathrm{d}t+a^{\prime}\,\mathrm{d}u)(a\delta t+a^{\prime}\delta u)+(b\,\mathrm{d}t+b^{\prime}\,\mathrm{d}u)(b\delta t+b^{\prime}\delta u)\\+(c\,\mathrm{d}t+c^{\prime}\,\mathrm{d}u)(c\delta t+c^{\prime}\delta u)\end{gathered}}{\begin{gathered}\BareRoot{((a\,\mathrm{d}t+a^{\prime}\,\mathrm{d}u)^2+(b\,\mathrm{d}t+b^{\prime}\,\mathrm{d}u)^2+(c\,\mathrm{d}t+c^{\prime}\,\mathrm{d}u)^2)}\\\mathord{.}((a\delta t+a^{\prime}\delta u)^2+(b\delta t+b^{\prime}\delta u)^2+(c\delta t+c^{\prime}\delta u)^2)\end{gathered}}
\]
\noindent and an entirely similar expression for the cosine of the angle between the corresponding elements on the second surface is obtained simply by changing \(a,b,c,a^{\prime},b^{\prime},c^{\prime}\) into \(A,B,C,A^{\prime},B^{\prime},C^{\prime}\). Evidently the two expressions become equal when the above proportionality holds, so the second condition is already included in the first; this also becomes clear of itself on some reflection.

The analytical expression of the condition of our problem is therefore that
\[
\frac{AA+BB+CC}{aa+bb+cc}=\frac{AA^{\prime}+BB^{\prime}+CC^{\prime}}{aa^{\prime}+bb^{\prime}+cc^{\prime}}=\frac{A^{\prime}A^{\prime}+B^{\prime}B^{\prime}+C^{\prime}C^{\prime}}{a^{\prime}a^{\prime}+b^{\prime}b^{\prime}+c^{\prime}c^{\prime}}
\]
\noindent must hold. This will be a finite function of \(t\) and \(u\), which we shall set \(=mm\). Then \(m\) expresses the ratio by which linear dimensions on the first surface are enlarged or reduced in their image on the second (according as \(m\) is greater or less than 1). Generally speaking, this ratio will vary from place to place: in the particular case where \(m\) is constant, there will be perfect similarity also in the finite parts, and if, in addition, \(m=1\), there will be perfect equality, and one surface will be developable on the other.

\Article{5}
For brevity we set
\[
\begin{aligned}
(aa+bb+cc)\mathrm{d}t^2+2(aa^{\prime}+bb^{\prime}+cc^{\prime})\mathrm{d}t\mathord{.}\mathrm{d}u&\\
+(a^{\prime}a^{\prime}+b^{\prime}b^{\prime}+c^{\prime}c^{\prime})\mathrm{d}u^2&=\omega
\end{aligned}
\]
\noindent and observe that the differential equation \(\omega=0\) will allow \textit{two} integrations. For when the trinomial \(\omega\) is split into two factors linear in
\SourceLeaf{201}
\(\mathrm{d}t\) and \(\mathrm{d}u\), either one factor or the other must become \(=0\), which will give two different integrations. One integration will correspond to the equation
\[
\begin{aligned}
0={}&(aa+bb+cc)\mathrm{d}t\\
&+\bigl\{aa^{\prime}+bb^{\prime}+cc^{\prime}+i\BareRoot{\bigl((aa+bb+cc)(a^{\prime}a^{\prime}+b^{\prime}b^{\prime}+c^{\prime}c^{\prime})}\\
&\qquad-(aa^{\prime}+bb^{\prime}+cc^{\prime})^2\bigr)\bigr\}\mathrm{d}u
\end{aligned}
\]
\noindent (where \(i\) is written for brevity in place of \(\BareRoot{-1}\), since it is easy to see that the irrational part of the expression must become imaginary); the other will correspond to an entirely similar equation with \(i\) replaced by \(-i\). If, then, the integral of the former equation is
\[
p+iq=\text{Const.}
\]
\noindent where \(p\) and \(q\) denote real functions of \(t\) and \(u\), the other integral will be
\[
p-iq=\text{Const.}
\]
\noindent and the nature of the problem requires that
\[
(\mathrm{d}p+i\,\mathrm{d}q)\mathord{.}(\mathrm{d}p-i\,\mathrm{d}q)\quad\text{or}\quad\mathrm{d}p^2+\mathrm{d}q^2
\]
\noindent be a factor of \(\omega\), or that
\[
\omega=n(\mathrm{d}p^2+\mathrm{d}q^2)
\]
\noindent hold, where \(n\) will be a finite function of \(t\) and \(u\).

Let us consider the trinomial obtained from
\[
\mathrm{d}X^2+\mathrm{d}Y^2+\mathrm{d}Z^2
\]
\noindent by substituting for \(\mathrm{d}X,\mathrm{d}Y,\mathrm{d}Z\) their values in terms of \(T,U,\mathrm{d}T,\mathrm{d}U\). We shall denote this trinomial by \(\Omega\) and assume that, as before, the two integrals of the equation \(\Omega=0\) are
\[
\begin{aligned}
P+iQ&=\text{Const.}\\
P-iQ&=\text{Const.}
\end{aligned}
\]
\noindent and
\[
\Omega=N(\mathrm{d}P^2+\mathrm{d}Q^2)
\]
\noindent where \(P,Q,N\) will denote real functions of \(T\) and \(U\).
\par\indent\SourceLeaf{202}%
Clearly, these integrations can be carried out before solving our main problem (setting aside the general difficulties of integration).

If we now substitute for \(T,U\) functions of \(t,u\) that satisfy the condition of our main problem, \(\Omega\) changes into \(mm\omega\), and we obtain
\[
\frac{(\mathrm{d}P+i\,\mathrm{d}Q)\mathord{.}(\mathrm{d}P-i\,\mathrm{d}Q)}{(\mathrm{d}p+i\,\mathrm{d}q)\mathord{.}(\mathrm{d}p-i\,\mathrm{d}q)}=\frac{mmn}{N}
\]
\noindent It is easy to see, however, that the numerator on the first side of this equation can be divisible by the denominator only if
\[
\begin{aligned}
&\text{either }\mathrm{d}P+i\,\mathrm{d}Q\text{ by }\mathrm{d}p+i\,\mathrm{d}q,\text{ and }\mathrm{d}P-i\,\mathrm{d}Q\text{ by }\mathrm{d}p-i\,\mathrm{d}q,\\
&\text{or }\mathrm{d}P+i\,\mathrm{d}Q\text{ by }\mathrm{d}p-i\,\mathrm{d}q,\text{ and }\mathrm{d}P-i\,\mathrm{d}Q\text{ by }\mathrm{d}p+i\,\mathrm{d}q
\end{aligned}
\]
\noindent the indicated divisibilities hold. In the former case, therefore, \(\mathrm{d}P+i\,\mathrm{d}Q\) will vanish if \(\mathrm{d}p+i\,\mathrm{d}q=0\), or \(P+iQ\) will become constant if \(p+iq\) is taken to be constant; that is, \(P+iQ\) will be a function only of \(p+iq\), and likewise \(P-iQ\) a function of \(p-iq\). In the other case, \(P+iQ\) will be a function of \(p-iq\), and \(P-iQ\) a function of \(p+iq\). It is easy to see that these conclusions also hold conversely: if for \(P+iQ,P-iQ\) we assume functions of \(p+iq,p-iq\) (either respectively or in the reverse order). the finite divisibility of \(\Omega\) by \(\omega\), and hence the proportionality found necessary above, will hold.

It is also easy to see that if, for example,
\[
\begin{aligned}
P+iQ&=f(p+iq)\\
P-iQ&=f^{\prime}(p-iq)
\end{aligned}
\]
\noindent are set, the nature of the function \(f^{\prime}\) is already determined by that of \(f\). If the constant quantities that the latter may involve are all real, the other function \(f^{\prime}\) must be identical with \(f\), so that real values of \(p,q\) always correspond to real values of \(P,Q\); otherwise \(f^{\prime}\) will differ from \(f\) only in that, in the imaginary elements of \(f\), \(i\) is everywhere replaced by its opposite \(-i\).

We next have
\SourceLeaf{203}
\[
\begin{aligned}
P&=\tfrac{1}{2}f(p+iq)+\tfrac{1}{2}f^{\prime}(p-iq)\\
iQ&=\tfrac{1}{2}f(p+iq)-\tfrac{1}{2}f^{\prime}(p-iq)
\end{aligned}
\]
\noindent or, equivalently, with the function \(f\) taken quite arbitrarily (including constant imaginary elements if desired), \(P\) is set equal to the real part and \(iQ\) (in the second solution \(-iQ\)) to the imaginary part of \(f(p+iq)\). From this, by elimination, \(T\) and \(U\) are then expressed as functions of \(t\) and \(u\). This solves the proposed problem quite generally and completely.

\Article{6}
If \(p^{\prime}+iq^{\prime}\) denotes any specified function of \(p+iq\) (where \(p^{\prime},q^{\prime}\) are real functions of \(p,q\)), it is easy to see that
\[
p^{\prime}+iq^{\prime}=\text{Const.}\quad\text{and}\quad p^{\prime}-iq^{\prime}=\text{Const.}
\]
\noindent also represent the integrals of the differential equation \(\omega=0\). Indeed, they will be entirely equivalent to the preceding equations
\[
p+iq=\text{Const.}\quad\text{and}\quad p-iq=\text{Const.}
\]
\noindent respectively. Likewise, the integrals of the differential equation \(\Omega=0\)
\[
P^{\prime}+iQ^{\prime}=\text{Const.}\quad\text{and}\quad P^{\prime}-iQ^{\prime}=\text{Const.}
\]
\noindent will be entirely equivalent to the preceding equations
\[
P+iQ=\text{Const.}\quad\text{and}\quad P-iQ=\text{Const.}
\]
\noindent if \(P^{\prime}+iQ^{\prime}\) denotes any specified function of \(P+iQ\) (where \(P^{\prime},Q^{\prime}\) are real functions of \(P,Q\)). It follows that in the general solution to our problem that we gave in the preceding article, \(p^{\prime},q^{\prime}\) may take the place of \(p,q\) and \(P^{\prime},Q^{\prime}\) the place of \(P,Q\), respectively. Although this change adds nothing to the generality of the solution, one form may sometimes be more convenient for one purpose and the other for another.
\SourceLeaf{204}
\Article{7}
If the functions obtained by differentiating the arbitrary functions \(f,f^{\prime}\) are denoted by \(\varphi\) and \(\varphi^{\prime}\), respectively, so that \(\mathrm{d}\mathord{.}f\upsilon=\varphi\upsilon\mathord{.}\mathrm{d}\upsilon\), \(\mathrm{d}\mathord{.}f^{\prime}\upsilon=\varphi^{\prime}\upsilon\mathord{.}\mathrm{d}\upsilon\), our general solution gives
\[
\frac{\mathrm{d}P+i\,\mathrm{d}Q}{\mathrm{d}p+i\,\mathrm{d}q}=\varphi(p+iq),\qquad
\frac{\mathrm{d}P-i\,\mathrm{d}Q}{\mathrm{d}p-i\,\mathrm{d}q}=\varphi^{\prime}(p-iq)
\]
\noindent hence
\[
\frac{mmn}{N}=\varphi(p+iq)\mathord{.}\varphi^{\prime}(p-iq)
\]
\noindent The ratio of magnification is therefore determined by the formula
\[
m=\BareRoot{\Bigl\{\frac{\mathrm{d}p^2+\mathrm{d}q^2}{\omega}\mathord{.}\frac{\Omega}{\mathrm{d}P^2+\mathrm{d}Q^2}\mathord{.}\varphi(p+iq)\mathord{.}\varphi^{\prime}(p-iq)\Bigr\}}
\]

\Article{8}
We now wish to illustrate our general solution with a few examples. These will best bring out both how it is applied and the nature of some further circumstances to be considered in applying it.

First let both surfaces be planes, in which case we can set
\[
\begin{aligned}
x&=t,&y&=u,&z&=0\\
X&=T,&Y&=U,&Z&=0
\end{aligned}
\]
\noindent The differential equation
\[
\omega=\mathrm{d}t^2+\mathrm{d}u^2=0
\]
\noindent here gives the two integrals
\[
t+iu=\text{Const.},\quad t-iu=\text{Const.}
\]
\noindent and similarly the two integrals of the equation \(\Omega=\mathrm{d}T^2+\mathrm{d}U^2=0\) are
\[
T+iU=\text{Const.},\quad T-iU=\text{Const.}
\]
\noindent The two general solutions of the problem are therefore
\[
\begin{aligned}
\mathrm{I.}\quad&T+iU=f(t+iu),\quad T-iU=f^{\prime}(t-iu)\\
\mathrm{II.}\quad&T+iU=f(t-iu),\quad T-iU=f^{\prime}(t+iu).
\end{aligned}
\]
\par\indent\SourceLeaf{205}%
We can also express this result as follows. With the symbol \(f\) denoting an arbitrary function, we take the real part of \(f(x+iy)\) for \(X\) and the imaginary part, with the factor \(i\) omitted, for either \(Y\) or \(-Y\).

If we use the symbols \(\varphi,\varphi^{\prime}\) in the sense of Article 7 and put
\[
\varphi(x+iy)=\xi+i\eta,\quad\varphi^{\prime}(x-iy)=\xi-i\eta
\]
\noindent where \(\xi\) and \(\eta\) will evidently be real functions of \(x\) and \(y\), the \textit{first} solution gives
\[
\begin{aligned}
\mathrm{d}X+i\,\mathrm{d}Y&=(\xi+i\eta)(\mathrm{d}x+i\,\mathrm{d}y)\\
\mathrm{d}X-i\,\mathrm{d}Y&=(\xi-i\eta)(\mathrm{d}x-i\,\mathrm{d}y)
\end{aligned}
\]
\noindent and hence
\[
\begin{aligned}
\mathrm{d}X&=\xi\,\mathrm{d}x-\eta\,\mathrm{d}y\\
\mathrm{d}Y&=\eta\,\mathrm{d}x+\xi\,\mathrm{d}y
\end{aligned}
\]
\noindent If we now set
\[
\begin{aligned}
\xi&=\sigma\mathord{.}\cos\gamma,&\eta&=\sigma\mathord{.}\sin\gamma\\
\mathrm{d}x&=\mathrm{d}s\mathord{.}\cos g,&\mathrm{d}y&=\mathrm{d}s\mathord{.}\sin g\\
\mathrm{d}X&=\mathrm{d}S\mathord{.}\cos G,&\mathrm{d}Y&=\mathrm{d}S\mathord{.}\sin G
\end{aligned}
\]
\noindent so that \(\mathrm{d}s\) denotes a linear element in the first plane, \(g\) its inclination to the abscissa axis, \(\mathrm{d}S\) the corresponding linear element in the second plane, and \(G\) its inclination to the abscissa axis, the preceding equations give
\[
\begin{aligned}
\mathrm{d}S\mathord{.}\cos G&=\sigma\mathord{.}\mathrm{d}s\mathord{.}\cos(g+\gamma)\\
\mathrm{d}S\mathord{.}\sin G&=\sigma\mathord{.}\mathrm{d}s\mathord{.}\sin(g+\gamma)
\end{aligned}
\]
\noindent and hence, if we. as we may, take \(\sigma\) to be positive,
\[
\mathrm{d}S=\sigma\mathord{.}\mathrm{d}s,\quad G=g+\gamma
\]
\noindent We thus see (in agreement with Article 7) that \(\sigma\) represents the ratio of magnification of the element \(\mathrm{d}s\) in its representation \(\mathrm{d}S\), and. as it should be, is independent of \(g\). Similarly, the independence of the angle \(\gamma\) from \(g\) shows that all linear elements issuing from a point in the first plane
\SourceLeaf{206}
are represented by elements in the second plane that form the same angles with one another as the original elements and, we may add, \textit{in the same sense}.

If we choose a linear function for \(f\), so that \(f\upsilon=A+B\upsilon\), with constant coefficients of the form
\[
A=a+bi,\quad B=c+ei
\]
\noindent then
\[
\varphi\upsilon=B=c+ei
\]
\noindent and therefore
\[
\sigma=\BareRoot{(cc+ee)},\quad\gamma=\mathrm{Arc.}\,\mathrm{tang}\frac{e}{c}
\]
\noindent The ratio of magnification is therefore constant at every point, and the representation is similar in every respect to what it represents.

For any other function \(f\) the ratio of magnification will vary, as is easy to prove, and similarity can therefore hold only in the smallest parts.

If the positions in the representation corresponding to a specified number of given points in the first plane are prescribed, we can readily use the usual method of interpolation to find the simplest algebraic function \(f\) satisfying this condition. Denote the values of \(x+iy\) at the given points by \(a,b,c\) and so on, and the corresponding values of \(X+iY\) by \(A,B,C\) and so on. We must then set
\[
\begin{aligned}
f\upsilon={}&\frac{(\upsilon-b)(\upsilon-c).\ .\ .}{(a-b)(a-c).\ .\ .}\mathord{.}A
+\frac{(\upsilon-a)(\upsilon-c).\ .\ .}{(b-a)(b-c).\ .\ .}\mathord{.}B\\
&+\frac{(\upsilon-a)(\upsilon-b).\ .\ .}{(c-a)(c-b).\ .\ .}\mathord{.}C+\text{etc.}
\end{aligned}
\]
\noindent which is an algebraic function of \(\upsilon\) whose degree is one less than the number of prescribed points. With two points the function becomes linear, so there is perfect similarity.

This method has a useful application in geodesy. If the correct positions of a number of points are known, the method can improve a map based on measurements of middling quality that is good in its finer details but somewhat distorted as a whole. It goes without saying, however, that such a transformation must not extend far beyond the region those points enclose.

If we carry out the \textit{second} solution in the same way, we find that the only difference is that the similarity is reversed. All elements in the representation do form angles with one another equal to those in what is represented, but in the opposite sense, so that
\SourceLeaf{207}
what lies on the right there is on the left here. This difference, however, is inessential and disappears if in one of the planes we take as the lower side the side we had previously regarded as upper. This last remark applies whenever one of the two surfaces is a plane, so in the following examples of this kind we can confine ourselves to the first solution.

\Article{9}
We now consider, as a second example, the representation of the surface of a right cone in a plane. For the equation of the cone we take
\[
xx+yy-kkzz=0
\]
\noindent where we further set
\[
\begin{aligned}
x&=kt\cos u\\
y&=kt\sin u\\
z&=t
\end{aligned}
\]
\noindent and, as before, put \(X=T,Y=U,Z=0\).

The differential equation
\[
\omega=(kk+1)\mathrm{d}t^2+kktt\,\mathrm{d}u^2=0
\]
\noindent here gives the two integrals
\[
\log t\pm i\BareRoot{\frac{kk}{kk+1}}\mathord{.}u=\text{Const.}
\]
\noindent We therefore have the solution
\[
\begin{aligned}
X+iY&=f(\log t+i\BareRoot{\frac{kk}{kk+1}}\mathord{.}u)\\
X-iY&=f^{\prime}(\log t-i\BareRoot{\frac{kk}{kk+1}}\mathord{.}u)
\end{aligned}
\]
\noindent That is, with \(f\) denoting an arbitrary function, we take for \(X\) the real part of
\[
f(\log t+i\BareRoot{\frac{kk}{kk+1}}\mathord{.}u)
\]
\noindent and for \(Y\) the imaginary part, with the factor \(i\) omitted.
\par\indent\SourceLeaf{208}%
If, for example, we take an exponential quantity for \(f\), namely
\[
f\upsilon=he^{\upsilon}
\]
\noindent where \(h\) is constant and \(e\) denotes the base of the hyperbolic logarithms, we obtain the simplest representation
\[
X=ht\cos\BareRoot{\frac{kk}{kk+1}}\mathord{.}u,\quad
Y=ht\sin\BareRoot{\frac{kk}{kk+1}}\mathord{.}u
\]

Applying the formulas of Article 7 here gives
\[
n=(kk+1)tt,\quad N=1
\]
\noindent and, since \(\varphi\upsilon=\varphi^{\prime}\upsilon=he^{\upsilon}\),
\[
\varphi(\log t+i\BareRoot{\frac{kk}{kk+1}}\mathord{.}u)\mathord{.}\varphi^{\prime}(\log t-i\BareRoot{\frac{kk^{\prime}}{kk+1}}\mathord{.}u)=hhtt
\]
\noindent hence
\[
m=\frac{h}{\BareRoot{(kk+1)}}
\]
\noindent so the ratio is constant. If we also set
\[
h=\BareRoot{(kk+1)}
\]
\noindent the representation becomes a perfect development.

\Article{10}
Third, let the surface of a sphere with radius \(=a\) be represented in a plane. Here we set
\[
\begin{aligned}
x&=a\cos t\mathord{.}\sin u\\
y&=a\sin t\mathord{.}\sin u\\
z&=a\cos u
\end{aligned}
\]
\noindent which gives
\[
\omega=aa\sin u^2\,\mathrm{d}t^2+aa\,\mathrm{d}u^2
\]
\noindent The differential expression \(\omega=0\) therefore gives
\[
\mathrm{d}t\mp i\mathord{.}\frac{\mathrm{d}u}{\sin u}=0
\]
\noindent and integrating it gives
\[
t\pm i\log\mathrm{cotang}\tfrac{1}{2}u=\text{Const.}
\]
\par\indent\SourceLeaf{209}%
Thus, if we again use the symbol \(f\) to denote an arbitrary function, \(X\) must be set equal to the real part and \(iY\) to the imaginary part of
\[
f(t+i\log\mathrm{cotang}\tfrac{1}{2}u)
\]
\noindent We will give a few special cases of this general solution.

If we choose a linear function for \(f\) by setting \(f\upsilon=k\upsilon\), we get
\[
X=kt,\quad Y=k\log\mathrm{cotang}\tfrac{1}{2}u
\]
\noindent Applied to the Earth, this is evidently the same as \textsc{Mercator}'s projection if \(t\) denotes geographic longitude and \(90^{0}-u\) latitude. The formulas of Article 7 give the ratio of magnification as
\[
m=\frac{k}{a\sin u}
\]

If we take an imaginary exponential function for \(f\), beginning with the simplest one \(f\upsilon=ke^{i\upsilon}\), we get
\[
f(t+i\log\mathrm{cotang}\tfrac{1}{2}u)=ke^{\log\mathrm{tang}\frac{1}{2}u+it}=k\,\mathrm{tang}\tfrac{1}{2}u(\cos t+i\sin t)
\]
\noindent and
\[
X=k\,\mathrm{tang}\tfrac{1}{2}u\mathord{.}\cos t,\quad
Y=k\,\mathrm{tang}\tfrac{1}{2}u\mathord{.}\sin t
\]
\noindent which, as is easy to see, is the polar stereographic projection.

More generally, if we set \(f\upsilon=ke^{i\lambda\upsilon}\), we get
\[
X=k\,\mathrm{tang}\tfrac{1}{2}u^{\lambda}\mathord{.}\cos\lambda t,\quad
Y=k\,\mathrm{tang}\tfrac{1}{2}u^{\lambda}\mathord{.}\sin\lambda t
\]
\noindent For the ratio of magnification we obtain
\[
n=aa\sin u^2,\quad N=1,\quad\varphi\upsilon=i\lambda ke^{i\lambda\upsilon}
\]
\noindent and hence
\[
m=\frac{\lambda k\,\mathrm{tang}\frac{1}{2}u^{\lambda}}{a\sin u}
\]

We see here that the representation of all points for which \(u\) is constant falls on a single circle, and that of all points for which \(t\) is constant falls on a single straight line. We also see that the circles belonging to the different values of \(u\) are concentric. This gives a very useful map projection when only a part of the spherical surface is to be represented. In that case it is best to choose \(\lambda\) so that the ratio of magnification is the same at the
\SourceLeaf{210}
extreme values of \(u\), and thus reaches its smallest value toward the middle. If these extreme values of \(u\) are \(u^{0}\) and \(u^{\prime}\), we must therefore set
\[
\lambda=\frac{\log\sin u^{\prime}-\log\sin u^{0}}{\log\mathrm{tang}\frac{1}{2}u^{\prime}-\log\mathrm{tang}\frac{1}{2}u^{0}}
\]
\noindent Sheets Nos. 19---26 of Professor \textsc{Harding}'s star charts were drawn using this projection.

\Article{11}
The general solution for the example treated in the previous article can also be given in another form. We think we should include it here for its elegance.

It follows from what was set out in Article 6 that, since
\[
\mathrm{tang}\tfrac{1}{2}u(\cos t+i\sin t)
\]
\noindent is a function of
\[
t+i\log\mathrm{cotang}\tfrac{1}{2}u
\]
\noindent and
\[
\mathrm{tang}\tfrac{1}{2}u(\cos t+i\sin t)=\frac{\sin u\cos t+i\sin u\sin t}{1+\cos u}=\frac{x+iy}{a+z}
\]
\noindent the general solution can also be represented by
\[
X+iY=f\frac{x+iy}{a+z},\quad X-iY=f^{\prime}\frac{x-iy}{a+z}
\]
\noindent That is, \(X\) must be set equal to the real part and \(iY\) to the imaginary part of \(f\frac{x+iy}{a+z}\), where \(f\) denotes an arbitrary function. In place of \(f\frac{x+iy}{a+z}\) we may also take, as is easy to see, an arbitrary function of \(\frac{y+iz}{a+x}\) or of \(\frac{z+ix}{a+y}\).

\Article{12}
As a fourth example, we will consider the representation of the surface of an ellipsoid of revolution in a plane. Let \(a\) and \(b\) be its two principal semiaxes, so that we can set
\[
\begin{aligned}
x&=a\cos t\sin u\\
y&=a\sin t\sin u\\
z&=b\cos u
\end{aligned}
\]
\SourceLeaf{211}%
\noindent This gives
\[
\omega=aa\sin u^2\,\mathrm{d}t^2+(aa\cos u^2+bb\sin u^2)\mathrm{d}u^2
\]
\noindent and the differential expression \(\omega=0\) gives the following if we put \(\BareRoot{(1-\frac{bb}{aa})}=\varepsilon\) for brevity, provided that the semiaxis along the axis of revolution satisfies \(b<a\)
\[
0=\mathrm{d}t\mp i\,\mathrm{d}u\mathord{.}\BareRoot{(\mathrm{cotang}\,u^2+1-\varepsilon\varepsilon)}
\]

If we set
\[
\BareRoot{(1-\varepsilon\varepsilon)}\mathord{.}\mathrm{tang}\,u=\mathrm{tang}\,w
\]
\noindent where, in the application to the Earth spheroid, \(90^{0}-w\) will denote geographic latitude and \(t\) longitude, the equation becomes
\[
0=\mathrm{d}t\mp i\,\mathrm{d}w\mathord{.}\frac{1-\varepsilon\varepsilon}{(1-\varepsilon\varepsilon\cos w^2)\sin w}
\]
\noindent whose integral is
\[
\text{Const.}=t\pm i\log\mathord{.}\Bigl\{\mathrm{cotang}\tfrac{1}{2}w\mathord{.}\Bigl(\frac{1-\varepsilon\cos w}{1+\varepsilon\cos w}\Bigr)^{\frac{1}{2}\varepsilon}\Bigr\}
\]
\noindent Hence, with \(f\) denoting an arbitrary function, we take for \(X\) the real part and for \(iY\) the imaginary part of
\[
f\Bigl(t+i\log\Bigl\{\mathrm{cotang}\tfrac{1}{2}w\mathord{.}\Bigl(\frac{1-\varepsilon\cos w}{1+\varepsilon\cos w}\Bigr)^{\frac{1}{2}\varepsilon}\Bigr\}\Bigr)
\]
\noindent --- If we choose a linear function for \(f\), that is, \(f\upsilon=k\upsilon\), we get
\[
X=kt,\quad Y=k\log\mathrm{cotang}\tfrac{1}{2}w-\tfrac{1}{2}k\varepsilon\log\frac{1+\varepsilon\cos w}{1-\varepsilon\cos w}
\]
\noindent which gives a projection analogous to \textsc{Mercator}'s.

If, on the other hand, we take for \(f\) an imaginary exponential function \(f\upsilon=ke^{i\lambda\upsilon}\), we obtain
\[
\begin{aligned}
X&=k\mathord{.}\mathrm{tang}\tfrac{1}{2}w^{\lambda}\mathord{.}\Bigl(\frac{1+\varepsilon\cos w}{1-\varepsilon\cos w}\Bigr)^{\frac{1}{2}\varepsilon\lambda}\mathord{.}\cos\lambda t,\\
Y&=k\,\mathrm{tang}\tfrac{1}{2}w^{\lambda}\mathord{.}\Bigl(\frac{1+\varepsilon\cos w}{1-\varepsilon\cos w}\Bigr)^{\frac{1}{2}\varepsilon\lambda}\mathord{.}\sin\lambda t
\end{aligned}
\]
\noindent This gives a projection analogous to the polar stereographic projection if we set \(\lambda=1\). In general it gives a very useful projection for representing part of the Earth’s surface when its flattening is to be taken into account.

What is to be said about the other case, where \(b>a\), can readily be deduced directly from the foregoing. If we keep the same
\SourceLeaf{212}
notation, \(\varepsilon\) becomes imaginary, but \((\frac{1+\varepsilon\cos w}{1-\varepsilon\cos w})^{\frac{1}{2}\varepsilon}\) is again real. For the sake of completeness, however, we will give the formulas for this case separately, setting \(\BareRoot{(\frac{bb}{aa}-1)}=\eta\) at the outset. We then determine \(w\) from the equation
\[
\BareRoot{(1+\eta\eta)}\mathord{.}\mathrm{tang}\,u=\mathrm{tang}\,w
\]
\noindent and the differential equation
\[
0=\mathrm{d}t\mp i\,\mathrm{d}w\mathord{.}\frac{1+\eta\eta}{(1+\eta\eta\cos w^2)\sin w}
\]
\noindent gives the integral
\[
\text{Const.}=t\pm i(\log\mathrm{cotang}\tfrac{1}{2}w+\eta\,\mathrm{Arc}\,\mathrm{tang}.\,\eta\cos w)
\]
\noindent so that \(X\) is to be taken for the real part and \(iY\) for the imaginary part of
\[
f(t+i(\log\mathrm{cotang}\tfrac{1}{2}w+\eta\,\mathrm{Arc}\,\mathrm{tang}.\,\eta\cos w))
\]
\noindent The counterparts of the two special applications above follow at once. In the first of these the values
\[
X=kt,\qquad Y=k\log\mathrm{cotang}\tfrac{1}{2}w+\eta k\,\mathrm{Arc}\,\mathrm{tang}.\,\eta\cos w
\]
\noindent and in the second the values
\[
\begin{aligned}
X&=k\,\mathrm{tang}\tfrac{1}{2}w^{\lambda}\mathord{.}e^{-\eta\lambda\,\mathrm{Arc}\,\mathrm{tang}.\,\eta\cos w}\mathord{.}\cos\lambda t\\
Y&=k\,\mathrm{tang}\tfrac{1}{2}w^{\lambda}\mathord{.}e^{-\eta\lambda\,\mathrm{Arc}\,\mathrm{tang}.\,\eta\cos w}\mathord{.}\sin\lambda t
\end{aligned}
\]
\noindent must be used.

\Article{13}
As our last example, we will consider the general representation of the surface of an ellipsoid of revolution on a spherical surface. For the ellipsoid we retain the notation of the previous article. With the radius of the sphere \(=A\), we set
\[
\begin{aligned}
X&=A\cos T\sin U\\
Y&=A\sin T\sin U\\
Z&=A\cos U
\end{aligned}
\]
\SourceLeaf{213}%
\Needspace{10\baselineskip}
\noindent Applying the general solution of Article 5 here, we find that, with \(f\) denoting an arbitrary function, \(T\) and \(i\log\mathrm{cotang}\tfrac{1}{2}U\) must be set equal to the real and imaginary parts of
\[
f(t+i\log\{\mathrm{cotang}\tfrac{1}{2}w\mathord{.}(\frac{1-\varepsilon\cos w}{1+\varepsilon\cos w})^{\frac{1}{2}\varepsilon}\})
\]
\noindent respectively\footnote{We pass over here both the second solution of Article 5, which would differ from the one above only by exchanging \(-T\) for \(+T\) and would give a reversed representation, and the case of an elongated ellipsoid, whose treatment follows directly from that of the flattened ellipsoid in view of what was set out in the previous article.}.

The simplest solution is to set \(f\upsilon=\upsilon\), giving
\[
T=t,\qquad \mathrm{tang}\tfrac{1}{2}U=\mathrm{tang}\tfrac{1}{2}w\mathord{.}(\frac{1+\varepsilon\cos w}{1-\varepsilon\cos w})^{\frac{1}{2}\varepsilon}
\]
\noindent This provides a transformation of great use in higher geodesy, though here we can give only a few brief indications of its use. Consider points on the ellipsoid and on the sphere to correspond if they have the same longitude and if their latitudes, \(90^{0}-w\) and \(90^{0}-U\) respectively, are related by the equation given above. Then a system of comparatively small triangles on the spheroid formed by shortest lines corresponds to a system of triangles on the sphere. Triangles usable for actual measurement will always be comparatively small. The angles of the spherical triangles are \textit{exactly} equal to the corresponding angles on the spheroid. Their sides depart so little from arcs of great circles that in most cases, where the utmost precision is not required, they can be regarded as coinciding with those arcs. Where the greatest accuracy is required, the departure from the great circle can readily be calculated to the necessary precision by simple formulas. Thus, after first transferring one side of a triangle properly to the sphere, we can calculate the whole system from the angles just as if the system lay on the sphere itself, with the modification just indicated if necessary. For every point in the system we can determine \(T\) and \(U\) and go back from the latter values to the corresponding values of \(w\), most easily with an auxiliary table that is very easy to construct.

\par\indent\SourceLeaf{214}%
A triangulation network always extends over only a very limited part of the Earth’s surface. We can therefore replace \(f\upsilon=\upsilon\) with \(f\upsilon=\upsilon+\text{Const.}\) to extend the general solution a little further and achieve the stated purpose more fully. Giving this constant a real value would evidently gain us nothing. It would simply make \(T\) and \(t\) differ by this constant, changing only the origins from which longitude is measured. The situation is quite different if the constant is given an imaginary value. If we set it \(=-i\log k\), we obtain
\[
T=t,\qquad \mathrm{tang}\tfrac{1}{2}U=k\,\mathrm{tang}\tfrac{1}{2}w\mathord{.}(\frac{1+\varepsilon\cos w}{1-\varepsilon\cos w})^{\frac{1}{2}\varepsilon}
\]
\par\indent To decide on the most suitable value of \(k\), we must first determine the ratio of magnification.

In the notation of Articles 5 and 7, we have here
\[
\begin{aligned}
n&=aa\sin u^2\\
N&=AA\sin U^2\\
\varphi\upsilon&=1
\end{aligned}
\]
\par\indent Hence
\[
\begin{aligned}
m&=\frac{A\sin U}{a\sin u}=\frac{A\sin U}{a\sin w}\mathord{.}\BareRoot{(1-\varepsilon\varepsilon\cos w^2)}\\
&=\frac{A}{a}\mathord{.}\frac{k(1-\varepsilon\varepsilon\cos w^2)^{\frac{1}{2}+\frac{1}{2}\varepsilon}}{\cos\frac{1}{2}w^2(1-\varepsilon\cos w)^{\varepsilon}+kk\sin\frac{1}{2}w^2(1+\varepsilon\cos w)^{\varepsilon}}
\end{aligned}
\]
\noindent so this ratio depends only on latitude. We obtain the least possible departure from perfect similarity by choosing \(k\) so that \(m\) has equal values at the extreme latitudes. It follows that \(m\) at the middle latitude will be very close to its maximum or minimum. If we denote the extreme values of \(w\) by \(w^{0}\) and \(w^{\prime}\), this gives
\[
k=\BareRoot{\frac{\displaystyle\frac{\cos\frac{1}{2}{w^{0}}^{2}(1-\varepsilon\cos w^{0})^{\varepsilon}}{(1-\varepsilon\varepsilon\cos {w^{0}}^{2})^{\frac{1}{2}+\frac{1}{2}\varepsilon}}-\frac{\cos\frac{1}{2}{w^{\prime}}^{2}(1-\varepsilon\cos w^{\prime})^{\varepsilon}}{(1-\varepsilon\varepsilon\cos {w^{\prime}}^{2})^{\frac{1}{2}+\frac{1}{2}\varepsilon}}}{\displaystyle\frac{\sin\frac{1}{2}{w^{\prime}}^{2}(1+\varepsilon\cos w^{\prime})^{\varepsilon}}{(1-\varepsilon\varepsilon\cos {w^{\prime}}^{2})^{\frac{1}{2}+\frac{1}{2}\varepsilon}}-\frac{\sin\frac{1}{2}{w^{0}}^{2}(1+\varepsilon\cos w^{0})^{\varepsilon}}{(1-\varepsilon\varepsilon\cos {w^{0}}^{2})^{\frac{1}{2}+\frac{1}{2}\varepsilon}}}}
\]
\noindent To find the latitude at which \(m\) reaches its greatest or least value, we have
\SourceLeaf{215}%
\[
\begin{aligned}
\frac{\mathrm{d}m}{m}&=\mathrm{cotang}\,U\mathord{.}\mathrm{d}u-\mathrm{cotang}\,w\mathord{.}\mathrm{d}w+\frac{\varepsilon\varepsilon\cos w\mathord{.}\sin w\mathord{.}\mathrm{d}w}{1-\varepsilon\varepsilon\cos w^2}\\
\frac{\mathrm{d}U}{\sin U}&=\frac{\mathrm{d}w}{\sin w}-\frac{\varepsilon\varepsilon\sin w\mathord{.}\mathrm{d}w}{1-\varepsilon\varepsilon\cos w^2}=\frac{(1-\varepsilon\varepsilon)\mathrm{d}w}{(1-\varepsilon\varepsilon\cos w^2)\sin w}
\end{aligned}
\]
\noindent and hence
\[
\frac{\mathrm{d}m}{m}=\frac{(1-\varepsilon\varepsilon)\mathrm{d}w}{\sin w(1-\varepsilon\varepsilon\cos w^2)}\mathord{.}(\cos U-\cos w)
\]
\noindent This shows that \(m\) reaches its greatest or least value when \(U=w\). If we denote the value of \(w\) at that point by \(W\), we get
\[
k=(\frac{1-\varepsilon\cos W}{1+\varepsilon\cos W})^{\frac{1}{2}\varepsilon}\quad\text{or}\quad \cos W=\frac{1-k^{\frac{2}{\varepsilon}}}{\varepsilon(1+k^{\frac{2}{\varepsilon}})}
\]
\noindent from which we can determine \(W\) once \(k\) has been calculated by the formula above. In practice, exact equality of the values of \(m\) at the extreme latitudes is of little importance. We can simply choose approximately the middle latitude for \(90^{0}-W\) and derive \(k\) from it. The general relation between \(U\) and \(w\) is then given by the formula
\[
\mathrm{tang}\tfrac{1}{2}U=\mathrm{tang}\tfrac{1}{2}w\left\{\frac{(1-\varepsilon\cos W)(1+\varepsilon\cos w)}{(1+\varepsilon\cos W)(1-\varepsilon\cos w)}\right\}^{\frac{1}{2}\varepsilon}
\]
\noindent For actual numerical calculation, however, it is more advantageous to use series. They can be put in various forms, and we will leave their derivation aside here.

It is easy to see that when \(w<W\), we have \(U>w\), so \(\cos U-\cos w\), and consequently also \(\frac{\mathrm{d}m}{\mathrm{d}w}\), is negative. When \(w>W\), we have \(U<w\), and hence \(\frac{\mathrm{d}m}{\mathrm{d}w}\) is positive. It is therefore clear that when \(w=U=W\), the value of \(m\) is always a minimum, namely
\[
=\frac{A}{a}\BareRoot{(1-\varepsilon\varepsilon\cos W^2)}
\]
\noindent Thus, if we choose the radius of the sphere \(A=\frac{a}{\BareRoot{(1-\varepsilon\varepsilon\cos W^2)}}\), the representation of infinitely small parts of the ellipsoid at latitude \(90^{0}-W\) is similar and indeed equal to the original. At other latitudes it is larger.

It is advantageous to expand the logarithm of \(m\) in a series in successive powers of \(\cos U-\cos W\). Its first terms, sufficient for practical use, are
\SourceLeaf{216}%
\[
\begin{aligned}
\log\mathrm{hyp}.\,m&=\log\{\frac{A}{a}\BareRoot{(1-\varepsilon\varepsilon\cos W^2)}\}+\frac{\varepsilon\varepsilon}{2(1-\varepsilon\varepsilon)}\mathord{.}(\cos U-\cos W)^2\\
&\qquad-\frac{2\varepsilon^4\cos W}{3(1-\varepsilon\varepsilon)^2}\mathord{.}(\cos U-\cos W)^3\ .\ .\ .\ .
\end{aligned}
\]
\par\indent If, for example, we transfer the Danish monarchy between the latitude limits \(53^{0}\) and \(58^{0}\) to the sphere in this way and set \(W=34^{0}\,30^{\prime}\), then with flattening \(\frac{1}{303}\) the representation at the limits is enlarged by only \(\frac{1}{530000}\) in its linear dimensions.

We must content ourselves here with giving only a brief indication of \textit{one} use of transferring figures in higher geodesy, and reserve a proper treatment for another place.

\Article{14}
We still have to consider in a little more detail a circumstance that arises in our general solution. In Article 5 we showed that there are always two solutions. In one, \(P+iQ\) must be a function of \(p+iq\) and \(P-iQ\) a function of \(p-iq\). In the other, \(P+iQ\) must be a function of \(p-iq\) and \(P-iQ\) a function of \(p+iq\). We will now show that in one solution the parts of the representation always have a similar position to the corresponding parts of the original, while in the other their position is reversed. We will also give a criterion for distinguishing the two in advance.

First, we note that we can speak of perfect or reversed similarity only if we distinguish two sides on each surface and regard one as upper and the other as lower. Since this choice is in itself somewhat arbitrary, the two solutions do not differ essentially. A reversed similarity becomes a perfect one as soon as we take the side of one surface previously regarded as upper to be lower. This distinction could therefore play no part in our solution, since the surfaces were defined solely by the coordinates of their points. To take the distinction into account, we must first specify the surfaces in another way that incorporates it. For this purpose let the nature of the first surface be determined by the equation \(\psi=0\), where \(\psi\) is a given single-valued function of \(x,y,z\). Thus at every point of the surface the
\SourceLeaf{217}
value of \(\psi\) vanishes, and at every point of space outside the surface it is nonzero. On crossing the surface, at least generally speaking, the value of \(\psi\) passes from positive to negative, and on crossing in the opposite direction from negative to positive. In other words, the value of \(\psi\) is positive on one side and negative on the other. We take the former to be the upper side and the latter the lower side. We proceed in exactly the same way for the second surface, whose nature is determined by the equation \(\Psi=0\), where \(\Psi\) is a given single-valued function of the coordinates \(X,Y,Z\). Let differentiation further give
\[
\begin{aligned}
\mathrm{d}\psi&=e\,\mathrm{d}x+g\,\mathrm{d}y+h\,\mathrm{d}z\\
\mathrm{d}\Psi&=E\,\mathrm{d}X+G\,\mathrm{d}Y+H\,\mathrm{d}Z
\end{aligned}
\]
\noindent where \(e,g,h\) are functions of \(x,y,z\) and \(E,G,H\) are functions of \(X,Y,Z\).

The considerations needed to reach our goal are somewhat unusual, though they present no difficulty in themselves, so we will try to explain them as clearly as possible. Between the two corresponding representations on the surfaces with equations \(\psi=0\) and \(\Psi=0\), let us take six intermediate representations in the plane. We then have eight different representations to consider.
\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{@{}lll@{}}
\multicolumn{3}{r}{\parbox{1.55in}{\raggedright taking as corresponding the points whose coordinates are, respectively, \(=\)}}\\[2pt]
1\textsuperscript{s}&the original on the surface with equation \(\psi=0\) . .&\(x,\ y,\ z\)\\
2\textsuperscript{s}&representation in the plane . . . . . . . . . . . . . . . . . . . . .&\(x,\ y,\ 0\)\\
3\textsuperscript{s}&\quad „\quad „\quad „\quad „\quad . . . . . . . . . . . . . . . . . . . . .&\(t,\ u,\ 0\)\\
4\textsuperscript{s}&\quad „\quad „\quad „\quad „\quad . . . . . . . . . . . . . . . . . . . . .&\(p,\ q,\ 0\)\\
5\textsuperscript{s}&\quad „\quad „\quad „\quad „\quad . . . . . . . . . . . . . . . . . . . . .&\(P,\ Q,\ 0\)\\
6\textsuperscript{s}&\quad „\quad „\quad „\quad „\quad . . . . . . . . . . . . . . . . . . . . .&\(T,\ U,\ 0\)\\
7\textsuperscript{s}&\quad „\quad „\quad „\quad „\quad . . . . . . . . . . . . . . . . . . . . .&\(X,\ Y,\ 0\)\\
8\textsuperscript{s}&representation on the surface with equation \(\Psi=0\) . .&\(X,\ Y,\ Z\)
\end{tabular}\endgroup
\end{center}
\par\indent We will now compare these representations solely with respect to the relative \textit{position} of the infinitely small linear elements, %
\SourceLeaf{218}%
leaving their relative magnitudes entirely aside. We regard two representations as similarly positioned if, for two linear elements issuing from one point, the element on the right in one representation corresponds to the element on the right in the other. Otherwise we call their positions reversed. For the plane in Nos. 2---7 we always regard the side on which the third coordinate takes positive values as the upper side. For the first and last surfaces, however, the distinction between upper and lower depends solely on whether \(\psi\) and \(\Psi\) are positive or negative, as specified above.

First, it is clear that at any point of the first surface where, with \(x\) and \(y\) fixed, a positive increment in \(z\) takes us to its upper side, representation 2 has a position similar to that of representation 1. This evidently holds wherever \(h\) is positive. The reverse occurs when \(h\) is negative, and the representations have reversed positions.

In the same way, representations 7 and 8 are similarly positioned or reversed, according as \(H\) is positive or negative.

To compare representations 2 and 3, let \(\mathrm{d}s\) in the former be the length of an infinitely small line from the point with coordinates \(x,y\) to another with coordinates \(x+\mathrm{d}x,y+\mathrm{d}y\), and let \(l\) be its inclination to the abscissa axis, increasing in the direction in which we turn from the \(x\)-axis to the \(y\)-axis. Thus
\[
\mathrm{d}x=\mathrm{d}s\mathord{.}\cos l,\quad \mathrm{d}y=\mathrm{d}s\mathord{.}\sin l
\]
\noindent In representation 3 let \(\mathrm{d}\sigma\) be the length of the line corresponding to \(\mathrm{d}s\), and let its inclination to the abscissa axis, in the same sense as before, be \(\lambda\), so that
\[
\mathrm{d}t=\mathrm{d}\sigma\mathord{.}\cos\lambda,\quad \mathrm{d}u=\mathrm{d}\sigma\mathord{.}\sin\lambda
\]
\noindent Hence, in the notation of Article 4, we have
\[
\begin{aligned}
\mathrm{d}s\mathord{.}\cos l&=\mathrm{d}\sigma(a\cos\lambda+a^{\prime}\sin\lambda)\\
\mathrm{d}s\mathord{.}\sin l&=\mathrm{d}\sigma(b\cos\lambda+b^{\prime}\sin\lambda)
\end{aligned}
\]
\noindent and therefore
\[
\mathrm{tang}\,l=\frac{b\cos\lambda+b^{\prime}\sin\lambda}{a\cos\lambda+a^{\prime}\sin\lambda}
\]

\SourceLeaf{219}%
\noindent If we now hold \(x\) and \(y\) fixed and vary \(l,\lambda\), differentiation gives
\[
\begin{aligned}
\frac{\mathrm{d}l}{\mathrm{d}\lambda}&=\frac{ab^{\prime}-ba^{\prime}}{(a\cos\lambda+a^{\prime}\sin\lambda)^2+(b\cos\lambda+b^{\prime}\sin\lambda)^2}\\
&=(ab^{\prime}-ba^{\prime})\mathord{.}\frac{\mathrm{d}\sigma^2}{\mathrm{d}s^2}
\end{aligned}
\]
\noindent We see that according as \(ab^{\prime}-ba^{\prime}\) is positive \textit{or} negative, \(l\) and \(\lambda\) always increase together \textit{or} change in opposite directions. In the first case representations 2 and 3 are similarly positioned, and in the other their positions are reversed.

Combining this result with the preceding one, we find that representations 1 and 3 are similarly positioned or reversed according as \(\frac{ab^{\prime}-ba^{\prime}}{h}\) is positive or negative.

On the surface with equation \(\psi=0\) we have
\[
e\,\mathrm{d}x+g\,\mathrm{d}y+h\,\mathrm{d}z=0
\]
\noindent and hence also
\[
(ea+gb+hc)\mathrm{d}t+(ea^{\prime}+gb^{\prime}+hc^{\prime})\mathrm{d}u=0
\]
\noindent whatever ratio we choose for \(\mathrm{d}t\) and \(\mathrm{d}u\). Thus the following identities must hold
\[
ea+gb+hc=0,\qquad ea^{\prime}+gb^{\prime}+hc^{\prime}=0
\]
\noindent from which it follows that \(e,g,h\) are proportional to the quantities \(bc^{\prime}-cb^{\prime},ca^{\prime}-ac^{\prime},ab^{\prime}-ba^{\prime}\), respectively. Hence
\[
\frac{bc^{\prime}-cb^{\prime}}{e}=\frac{ca^{\prime}-ac^{\prime}}{g}=\frac{ab^{\prime}-ba^{\prime}}{h}
\]
\noindent We can therefore take any one of these three expressions or multiply by the inherently positive quantity \(ee+gg+hh\) and take the resulting symmetric quantity
\[
ebc^{\prime}+gca^{\prime}+hab^{\prime}-ecb^{\prime}-gac^{\prime}-hba^{\prime}
\]
\noindent as the criterion of similar or reversed position of the parts in representations 1 and 3.

In exactly the same way, the similar or reversed position of the parts in representations 6 and 8 depends on whether the quantity
\[
\frac{BC^{\prime}-CB^{\prime}}{E}=\frac{CA^{\prime}-AC^{\prime}}{G}=\frac{AB^{\prime}-BA^{\prime}}{H}
\]
\SourceLeaf{220}%
\noindent or, if preferred, the symmetric quantity
\[
EBC^{\prime}+GCA^{\prime}+HAB^{\prime}-ECB^{\prime}-GAC^{\prime}-HBA^{\prime}
\]
\noindent is positive or negative.

The comparison of representations 3 and 4 proceeds on much the same grounds as that of 2 and 3. Whether the parts are similarly positioned or reversed depends on the positive or negative sign of the quantity
\[
(\frac{\mathrm{d}p}{\mathrm{d}t})\mathord{.}(\frac{\mathrm{d}q}{\mathrm{d}u})-(\frac{\mathrm{d}p}{\mathrm{d}u})\mathord{.}(\frac{\mathrm{d}q}{\mathrm{d}t})
\]
\noindent and in the same way the positive or negative sign of
\[
(\frac{\mathrm{d}P}{\mathrm{d}T})\mathord{.}(\frac{\mathrm{d}Q}{\mathrm{d}U})-(\frac{\mathrm{d}P}{\mathrm{d}U})\mathord{.}(\frac{\mathrm{d}Q}{\mathrm{d}T})
\]
\noindent determines the similar or reversed position of the parts in representations 5 and 6.

Finally, to compare representations 4 and 5 we can refer to the analysis in Article 8. It shows that their smallest parts have similar or reversed positions according as we choose the first or second solution, that is, according as we set
\[
P+iQ=f(p+iq)\quad\text{and}\quad P-iQ=f^{\prime}(p-iq)
\]
\noindent or
\[
P+iQ=f(p-iq)\quad\text{and}\quad P-iQ=f^{\prime}(p+iq)
\]
\noindent respectively.

From all this we conclude that, for the smallest parts of the representation on the surface with equation \(\Psi=0\) to be similar in shape and also similarly positioned to the original on the surface with equation \(\psi=0\), we must count the negative quantities among these four
\[
\begin{gathered}
\frac{ab^{\prime}-ba^{\prime}}{h},\quad (\frac{\mathrm{d}p}{\mathrm{d}t})\mathord{.}(\frac{\mathrm{d}q}{\mathrm{d}u})-(\frac{\mathrm{d}p}{\mathrm{d}u})\mathord{.}(\frac{\mathrm{d}q}{\mathrm{d}t}),\\
(\frac{\mathrm{d}P}{\mathrm{d}T})\mathord{.}(\frac{\mathrm{d}Q}{\mathrm{d}U})-(\frac{\mathrm{d}P}{\mathrm{d}U})\mathord{.}(\frac{\mathrm{d}Q}{\mathrm{d}T}),\quad \frac{AB^{\prime}-BA^{\prime}}{H}
\end{gathered}
\]
\noindent If there are none or an even number, we must choose the first solution. If one or three of them are negative, we must choose the second. The opposite choice always produces a reversed similarity.
\par\indent\SourceLeaf{221}%
It can also be shown that if we denote the four quantities above by \(r,s,S,R\), respectively, then we always have
\[
\frac{r\BareRoot{(ee+gg+hh)}}{s}=\pm n,\qquad\frac{R\BareRoot{(EE+GG+HH)}}{S}=\pm N
\]
\noindent with \(n\) and \(N\) in the sense of Article 5. We omit the proof of this theorem here, although it is easy to find, since we have no further need of it for our purpose.

\par\bigskip\Needspace{7\baselineskip}
\pdfbookmark[1]{Marginal remarks in Gauss's own copy}{en-abbildung-randbemerkungen}
\begin{center}[\textit{Marginal remarks in} \textsc{Gauss}'s \textit{own copy}:]\end{center}
\begingroup\small
\par\indent[Article 10, beside the last equation for determining \(\lambda\)] or \(\lambda=\cos u^*\), if the minimum value [of the ratio of magnification] is to occur at \(u=u^*\).

[Article 12, beside the equation that introduces the quantity \(w\) in this printing] The symbol \(\omega\) was used in print against my intention. It should be \(w\).

[Article 13, beside the equations for the mapping determined by the function \(f\upsilon=\upsilon-i\log k\), the corresponding equations for the function \(f\upsilon=a\upsilon-i\log k\) are written down. They were later included in the first paper of the \textit{Untersuchungen über Gegenstände der höhern Geodäsie}.]
\par\endgroup
\begin{center}\rule{1.2in}{.3pt}\end{center}

\clearpage
\SourceLeaf{222}
\thispagestyle{empty}
\pdfbookmark[0]{General investigations of curved surfaces}{en-superficies}\hypertarget{en-superficies}{}\zlabel{en-superficies}
\vspace*{.5in}
\begin{center}
{\large GENERAL INVESTIGATIONS}\par\bigskip
{\Large OF CURVED SURFACES}\par\vspace{50pt}
BY\par\vspace{55pt}
{\large CARL FRIEDRICH GAUSS}\par\vspace{45pt}
{\small PRESENTED TO THE ROYAL SOCIETY ON 8 OCTOBER 1827.}
\end{center}
\vfill
\begin{center}
\rule{.8\linewidth}{.3pt}\par\smallskip
\small Commentationes societatis regiae scientiarum Gottingensis recentiores. Vol. \textsc{vi}.\par
Göttingen \textsc{mdcccxxviii}.\par\smallskip
\rule{.8\linewidth}{.3pt}
\end{center}
\clearpage

\SourceLeaf{224}
\fancyhead[L]{\small GENERAL INVESTIGATIONS OF CURVED SURFACES}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{en-superficies-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\begin{center}
GENERAL INVESTIGATIONS\par\medskip
{\large OF CURVED SURFACES.}\par\medskip
\rule{.65in}{.3pt}
\end{center}
\Article{1}
\indent Investigations into the directions of various straight lines in space usually gain considerably in clarity and simplicity if we use an auxiliary spherical surface of radius \(=1\) drawn about an arbitrary centre. Each point on it is taken to represent the direction of the straight lines parallel to the radius that ends at that point. Since the position of every point in space is determined by three coordinates, namely its distances from three fixed planes perpendicular to one another, we must first consider the directions of the axes perpendicular to those planes. We shall denote the points on the spherical surface that represent these directions by \((1),(2),(3)\). The distance between any two of these points will therefore be a quadrant. We shall also assume that the axes are directed toward the sides on which the corresponding coordinates increase.

\Article{2}
\indent It may be useful to set out here a few propositions that are often used in questions of this kind.

I. The angle between two intersecting straight lines is measured by the arc between the points on the spherical surface that correspond to their directions.

II. The orientation of any plane can be represented by a great circle on the spherical surface whose plane is parallel to the given plane.

\par\indent\SourceLeaf{225}%
III. The angle between two planes equals the spherical angle between the great circles that represent them. It is therefore also measured by the arc between the poles of these great circles. In the same way, the inclination of a straight line to a plane is measured by the arc drawn from the point corresponding to the direction of the line, perpendicular to the great circle that represents the orientation of the plane.

IV. If \(x,y,z;\ x^{\prime},y^{\prime},z^{\prime}\) denote the coordinates of two points, \(r\) their distance apart, and \(L\) the point on the spherical surface that represents the direction of the line drawn from the first point to the second, then
\[
x^{\prime}=x+r\cos(1)L,\qquad y^{\prime}=y+r\cos(2)L,\qquad z^{\prime}=z+r\cos(3)L
\]
\par\indent V. It follows readily that in general
\[
\cos(1)L^2+\cos(2)L^2+\cos(3)L^2=1
\]
\noindent and, if \(L^{\prime}\) denotes any other point on the spherical surface, that
\[
\cos(1)L\mathord{.}\cos(1)L^{\prime}+\cos(2)L\mathord{.}\cos(2)L^{\prime}+\cos(3)L\mathord{.}\cos(3)L^{\prime}=\cos LL^{\prime}
\]
\par\indent VI. \textsc{Theorem.} \textit{If \(L,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\) denote four points on the surface of the sphere and \(A\) the angle that the arcs \(LL^{\prime},L^{\prime\prime}L^{\prime\prime\prime}\) form at their intersection, then}
\[
\cos LL^{\prime\prime}\mathord{.}\cos L^{\prime}L^{\prime\prime\prime}-\cos LL^{\prime\prime\prime}\mathord{.}\cos L^{\prime}L^{\prime\prime}=\sin LL^{\prime}\mathord{.}\sin L^{\prime\prime}L^{\prime\prime\prime}\mathord{.}\cos A
\]
\par\indent\textit{Proof.} Let \(A\) also denote the point of intersection itself, and set
\[
AL=t,\quad AL^{\prime}=t^{\prime},\quad AL^{\prime\prime}=t^{\prime\prime},\quad AL^{\prime\prime\prime}=t^{\prime\prime\prime}
\]
\noindent We therefore have
\[
\begin{aligned}
\cos LL^{\prime\prime}&=\cos t\cos t^{\prime\prime}+\sin t\sin t^{\prime\prime}\cos A\\
\cos L^{\prime}L^{\prime\prime\prime}&=\cos t^{\prime}\cos t^{\prime\prime\prime}+\sin t^{\prime}\sin t^{\prime\prime\prime}\cos A\\
\cos LL^{\prime\prime\prime}&=\cos t\cos t^{\prime\prime\prime}+\sin t\sin t^{\prime\prime\prime}\cos A\\
\cos L^{\prime}L^{\prime\prime}&=\cos t^{\prime}\cos t^{\prime\prime}+\sin t^{\prime}\sin t^{\prime\prime}\cos A
\end{aligned}
\]
\noindent and hence
\[
\begin{aligned}
&\cos LL^{\prime\prime}\mathord{.}\cos L^{\prime}L^{\prime\prime\prime}-\cos LL^{\prime\prime\prime}\mathord{.}\cos L^{\prime}L^{\prime\prime}\\
&\quad=\cos A(\cos t\cos t^{\prime\prime}\sin t^{\prime}\sin t^{\prime\prime\prime}+\cos t^{\prime}\cos t^{\prime\prime\prime}\sin t\sin t^{\prime\prime}\\
&\qquad\qquad-\cos t\cos t^{\prime\prime\prime}\sin t^{\prime}\sin t^{\prime\prime}-\cos t^{\prime}\cos t^{\prime\prime}\sin t\sin t^{\prime\prime\prime})\\
&\quad=\cos A(\cos t\sin t^{\prime}-\sin t\cos t^{\prime})(\cos t^{\prime\prime}\sin t^{\prime\prime\prime}-\sin t^{\prime\prime}\cos t^{\prime\prime\prime})\\
&\quad=\cos A\mathord{.}\sin(t^{\prime}-t)\mathord{.}\sin(t^{\prime\prime\prime}-t^{\prime\prime})\\
&\quad=\cos A\mathord{.}\sin LL^{\prime}\mathord{.}\sin L^{\prime\prime}L^{\prime\prime\prime}
\end{aligned}
\]

\SourceLeaf{226}%
\noindent Now two branches of each great circle issue from the point \(A\), so the two angles formed there add up to \(180^{0}\). Our analysis shows that we must take the branches whose directions agree with the sense in which we proceed from \(L\) to \(L^{\prime}\) and from \(L^{\prime\prime}\) to \(L^{\prime\prime\prime}\). It is then clear that, since the great circles intersect at two points, we may choose either one. In place of the angle \(A\) we may also use the arc between the poles of the great circles of which \(LL^{\prime},L^{\prime\prime}L^{\prime\prime\prime}\) are arcs. Evidently we must choose poles that lie on the same side relative to their respective arcs. For instance, as we proceed from \(L\) toward \(L^{\prime}\) and from \(L^{\prime\prime}\) toward \(L^{\prime\prime\prime}\), both poles may lie on the right or both on the left.

VII. Let \(L,L^{\prime},L^{\prime\prime}\) be three points on the spherical surface, and for brevity set
\[
\begin{aligned}
\cos(1)L&=x,&\cos(2)L&=y,&\cos(3)L&=z\\
\cos(1)L^{\prime}&=x^{\prime},&\cos(2)L^{\prime}&=y^{\prime},&\cos(3)L^{\prime}&=z^{\prime}\\
\cos(1)L^{\prime\prime}&=x^{\prime\prime},&\cos(2)L^{\prime\prime}&=y^{\prime\prime},&\cos(3)L^{\prime\prime}&=z^{\prime\prime}
\end{aligned}
\]
\noindent and also
\[
xy^{\prime}z^{\prime\prime}+x^{\prime}y^{\prime\prime}z+x^{\prime\prime}yz^{\prime}-xy^{\prime\prime}z^{\prime}-x^{\prime}yz^{\prime\prime}-x^{\prime\prime}y^{\prime}z=\Delta
\]
\noindent Let \(\lambda\) denote the pole of the great circle containing the arc \(LL^{\prime}\), choosing the pole that lies in the same position relative to this arc as the point \((1)\) does relative to the arc \((2)(3)\). By the preceding theorem, \(yz^{\prime}-y^{\prime}z=\cos(1)\lambda\mathord{.}\sin(2)(3)\mathord{.}\sin LL^{\prime}\), or, since \((2)(3)=90^{0}\),
\[
\begin{aligned}
yz^{\prime}-y^{\prime}z&=\cos(1)\lambda\mathord{.}\sin LL^{\prime},\ \text{and similarly}\\
zx^{\prime}-z^{\prime}x&=\cos(2)\lambda\mathord{.}\sin LL^{\prime}\\
xy^{\prime}-x^{\prime}y&=\cos(3)\lambda\mathord{.}\sin LL^{\prime}
\end{aligned}
\]
\noindent Multiplying these equations by \(x^{\prime\prime},y^{\prime\prime},z^{\prime\prime}\), respectively, and adding them, we obtain, with the help of the second theorem stated in \(V\),
\[
\Delta=\cos\lambda L^{\prime\prime}\mathord{.}\sin LL^{\prime}
\]
\noindent We must now distinguish three cases. \textit{First}, whenever \(L^{\prime\prime}\) lies on the same great circle that contains the arc \(LL^{\prime}\), we have \(\lambda L^{\prime\prime}=90^{0}\) and therefore \(\Delta=0\). When \(L^{\prime\prime}\) lies off that great circle, we have the \textit{second} case if it is on the same side as \(\lambda\), and the \textit{third} if it is on the opposite side. In these two cases the points \(L,L^{\prime},L^{\prime\prime}\)

\SourceLeaf{227}
form a spherical triangle. In the second case they lie in the same order as the points \((1),(2),(3)\), and in the third they lie in the reverse order. If we denote the angles of this triangle simply by \(L,L^{\prime},L^{\prime\prime}\) and the perpendicular drawn on the spherical surface from the point \(L^{\prime\prime}\) to the side \(LL^{\prime}\) by \(p\), then
\[
\sin p=\sin L\mathord{.}\sin LL^{\prime\prime}=\sin L^{\prime}\mathord{.}\sin L^{\prime}L^{\prime\prime},\quad\text{and}\quad\lambda L^{\prime\prime}=90^{0}\mp p
\]
\noindent where the upper sign applies in the second case and the lower sign in the third. We therefore conclude that
\[
\begin{aligned}
\pm\Delta&=\sin L\mathord{.}\sin LL^{\prime}\mathord{.}\sin LL^{\prime\prime}=\sin L^{\prime}\mathord{.}\sin LL^{\prime}\mathord{.}\sin L^{\prime}L^{\prime\prime}\\
&=\sin L^{\prime\prime}\mathord{.}\sin LL^{\prime\prime}\mathord{.}\sin L^{\prime}L^{\prime\prime}
\end{aligned}
\]
\noindent The first case can evidently be regarded as included in the second or third. It is easy to see that \(\pm\Delta\) gives six times the volume of the pyramid formed by the points \(L,L^{\prime},L^{\prime\prime}\) and the centre of the sphere. Finally, we can readily conclude that the same expression \(\pm\tfrac{1}{6}\Delta\) generally gives the volume of any pyramid formed by the origin of coordinates and the points with coordinates \(x,y,z;\ x^{\prime},y^{\prime},z^{\prime};\ x^{\prime\prime},y^{\prime\prime},z^{\prime\prime}\).

\Article{3}
\indent A curved surface is said to have continuous curvature at a point \(A\) on it if the directions of all straight lines drawn from \(A\) to all points of the surface infinitely close to \(A\) depart by an infinitely small amount from one and the same plane through \(A\). This plane is said to \textit{touch} the curved surface at \(A\). If this condition cannot be met at a point, continuity of curvature is interrupted there, as happens, for example, at the apex of a cone. The present investigations will be confined to curved surfaces, or to parts of surfaces, where continuity of curvature is nowhere interrupted. Here we only note that at singular points, where continuity of curvature is interrupted, the methods for determining the position of the tangent plane cease to be effective and must lead to indeterminate results.

\Article{4}
\indent The orientation of the tangent plane is most easily found from the direction of the line perpendicular to it at \(A\). This line is also called the normal to the curved surface itself. We shall represent the direction of this normal by the point \(L\) on the auxiliary sphere and set

\SourceLeaf{228}%
\[
\cos(1)L=X,\qquad\cos(2)L=Y,\qquad\cos(3)L=Z
\]
\noindent and we denote the coordinates of the point \(A\) by \(x,y,z\). Let \(x+\mathrm{d}x,y+\mathrm{d}y,z+\mathrm{d}z\) be the coordinates of another point \(A^{\prime}\) on the curved surface. Let \(\mathrm{d}s\) be its infinitely small distance from \(A\), and let \(\lambda\) be the point on the spherical surface that represents the direction of the element \(AA^{\prime}\). Then
\[
\mathrm{d}x=\mathrm{d}s\mathord{.}\cos(1)\lambda,\quad\mathrm{d}y=\mathrm{d}s\mathord{.}\cos(2)\lambda,\quad\mathrm{d}z=\mathrm{d}s\mathord{.}\cos(3)\lambda
\]
\noindent and since we must have \(\lambda L=90^{0}\),
\[
X\cos(1)\lambda+Y\cos(2)\lambda+Z\cos(3)\lambda=0
\]
\noindent Combining these equations, we obtain
\[
X\mathrm{d}x+Y\mathrm{d}y+Z\mathrm{d}z=0
\]
\par\indent There are two general methods for specifying a curved surface. The \textit{first} uses an equation between the coordinates \(x,y,z\), which we assume has been reduced to the form \(W=0\), where \(W\) is a function of the indeterminates \(x,y,z\). Let the total differential of the function \(W\) be
\[
\mathrm{d}W=P\mathrm{d}x+Q\mathrm{d}y+R\mathrm{d}z
\]
\noindent and on the curved surface we have
\[
P\mathrm{d}x+Q\mathrm{d}y+R\mathrm{d}z=0
\]
\noindent and therefore
\[
P\cos(1)\lambda+Q\cos(2)\lambda+R\cos(3)\lambda=0
\]
\noindent Since this equation, like the one we established above, must hold for the directions of all elements \(\mathrm{d}s\) on the curved surface, we can readily see that \(X,Y,Z\) must be proportional to \(P,Q,R\). Consequently, from
\[
XX+YY+ZZ=1
\]
\noindent we obtain either
\begingroup\small
\[
X=\frac{P}{\BareRoot{(PP+QQ+RR)}},\quad Y=\frac{Q}{\BareRoot{(PP+QQ+RR)}},\quad Z=\frac{R}{\BareRoot{(PP+QQ+RR)}}
\]\endgroup

\noindent or
\begingroup\small
\[
X=\frac{-P}{\BareRoot{(PP+QQ+RR)}},\quad Y=\frac{-Q}{\BareRoot{(PP+QQ+RR)}},\quad Z=\frac{-R}{\BareRoot{(PP+QQ+RR)}}
\]\endgroup

\par\indent\SourceLeaf{229}%
The \textit{second} method expresses the coordinates as functions of two variables \(p,q\). Suppose that differentiating these functions gives
\[
\begin{aligned}
\mathrm{d}x&=a\mathrm{d}p+a^{\prime}\mathrm{d}q\\
\mathrm{d}y&=b\mathrm{d}p+b^{\prime}\mathrm{d}q\\
\mathrm{d}z&=c\mathrm{d}p+c^{\prime}\mathrm{d}q
\end{aligned}
\]
\noindent Substituting these values into the formula given above, we obtain
\[
(aX+bY+cZ)\mathrm{d}p+(a^{\prime}X+b^{\prime}Y+c^{\prime}Z)\mathrm{d}q=0
\]
\noindent Since this equation must hold independently of the values of the differentials \(\mathrm{d}p,\mathrm{d}q\), we must evidently have
\[
aX+bY+cZ=0,\qquad a^{\prime}X+b^{\prime}Y+c^{\prime}Z=0
\]
\noindent from which we conclude that \(X,Y,Z\) must be proportional to the quantities
\[
bc^{\prime}-cb^{\prime},\quad ca^{\prime}-ac^{\prime},\quad ab^{\prime}-ba^{\prime}
\]
\par\indent Thus, setting for brevity
\[
\BareRoot{((bc^{\prime}-cb^{\prime})^2+(ca^{\prime}-ac^{\prime})^2+(ab^{\prime}-ba^{\prime})^2)}=\Delta
\]
\noindent we have either
\[
X=\frac{bc^{\prime}-cb^{\prime}}{\Delta},\quad Y=\frac{ca^{\prime}-ac^{\prime}}{\Delta},\quad Z=\frac{ab^{\prime}-ba^{\prime}}{\Delta}
\]
\noindent or
\[
X=\frac{cb^{\prime}-bc^{\prime}}{\Delta},\quad Y=\frac{ac^{\prime}-ca^{\prime}}{\Delta},\quad Z=\frac{ba^{\prime}-ab^{\prime}}{\Delta}
\]
\par\indent Besides these two general methods there is a \textit{third}, in which one coordinate, say \(z\), is expressed as a function of the other two \(x,y\). This method is evidently a special case of either the first or the second. If we set
\[
\mathrm{d}z=t\mathrm{d}x+u\mathrm{d}y
\]
\noindent we have either
\[
X=\frac{-t}{\BareRoot{(1+tt+uu)}},\quad Y=\frac{-u}{\BareRoot{(1+tt+uu)}},\quad Z=\frac{1}{\BareRoot{(1+tt+uu)}}
\]
\noindent or
\[
X=\frac{t}{\BareRoot{(1+tt+uu)}},\quad Y=\frac{u}{\BareRoot{(1+tt+uu)}},\quad Z=\frac{-1}{\BareRoot{(1+tt+uu)}}
\]

\SourceLeaf{230}%
\Article{5}
\indent The two solutions found in the preceding article evidently refer to opposite points on the spherical surface, or to opposite directions. This is natural, since the normal may be drawn toward either side of the curved surface. If we choose to distinguish the two regions adjoining the surface and call one exterior and the other interior, we can also assign each normal its appropriate solution by means of the theorem developed in Article 2 (VII), once a criterion has been established for distinguishing the two regions.

In the first method, such a criterion must be drawn from the sign of the value of \(W\). Generally speaking, the curved surface separates the parts of space in which \(W\) takes a positive value from those in which the value of \(W\) becomes negative. It readily follows from that theorem that if \(W\) takes a positive value toward the exterior side and we take the normal to be drawn outward, the first solution must be chosen. In each case it will be easy to decide whether the same rule for the sign of \(W\) holds throughout the whole surface or whether different rules hold for different parts. As long as the coefficients \(P,Q,R\) are finite and do not all three vanish at once, the law of continuity precludes any change.

If we follow the second method, we can conceive of two families of curves on the curved surface. In one, \(p\) varies while \(q\) is constant. In the other, \(q\) varies while \(p\) is constant. The relative position of these curves with respect to the exterior side must determine which solution to choose. Take the branch of a curve of the first family that leaves \(A\) as \(p\) increases, the branch of a curve of the second family that leaves \(A\) as \(q\) increases, and the normal drawn toward the exterior side. Whenever these three lines are arranged \textit{in the same way} as the respective axes \(x,y,z\) starting from the origin of the abscissas (for example, if in each set of three lines the first can be imagined as pointing left, the second right, and the third upward), the first solution must be chosen. Whenever the relative arrangement of the three lines is opposite to that of the axes \(x,y,z\), the second solution applies.

In the third method, we must consider whether giving \(z\) a positive increment while keeping \(x\) and \(y\) unchanged takes us toward the exterior or the interior. For the outward normal, the first solution applies in the former case, the second in the latter.

\SourceLeaf{231}%
\Article{6}
\indent When the direction of the normal to the curved surface is transferred to the sphere, a definite point on the sphere corresponds to each definite point on the curved surface. In the same way, any line or figure on the curved surface will be represented by a corresponding line or figure on the sphere. In comparing two figures that correspond to one another in this way, one of which will be, as it were, an image of the other, we must consider two aspects. In one we consider quantity alone. In the other we set aside quantitative relations and consider position alone.

The first aspect will form the basis of certain notions that it seems useful to introduce into the theory of curved surfaces. To every part of a curved surface enclosed within definite boundaries we shall assign a \textit{total} or \textit{integral curvature}, expressed by the area of the corresponding figure on the sphere. We must carefully distinguish this integral curvature from a kind of specific curvature, which we shall call the \textit{measure of curvature}. The latter refers to a \textit{point} of the surface and denotes the quotient obtained by dividing the integral curvature of the surface element adjoining the point by the area of that element itself. It therefore gives the ratio of the corresponding infinitely small areas on the curved surface and on the sphere. We hope that what we explain later will amply confirm the usefulness of these innovations. As for the terminology, we thought it especially important to prevent any ambiguity. We therefore thought it unsuitable to follow strictly the analogy of the terminology commonly accepted, though not approved by everyone, in the theory of plane curves. By that analogy we would have had to call the measure of curvature simply curvature, and the integral curvature amplitude. But why should we not be free in our choice of words, provided that the subject has substance and the wording leaves no room for misinterpretation?

The position of a figure on the sphere can be similar to that of the corresponding figure on the curved surface or opposite (reversed). The former is the case when two lines that leave the same point on the curved surface in different directions that are not opposite are represented on the sphere by lines similarly placed, for example when the image of the line on the right is itself on the right. The latter is the case when the reverse holds. We shall distinguish these two cases by the positive or negative \textit{sign} of the measure of curvature. Evidently this distinction applies only insofar as, on each of the two surfaces, %
%
\SourceLeaf{232}%
we choose a definite side on which we imagine the figure to~lie. On the auxiliary sphere we shall always use the exterior side, facing away from the centre. On the curved surface we may likewise use the exterior side or the side regarded as exterior, or more precisely the side from which we imagine the normal rising. Clearly the similarity of the figures is unaffected if both the figure on the curved surface and the normal are transferred to the opposite side, provided that the image of the figure is always drawn on the same side of the sphere.

We also extend to the integral curvature of a finite figure on the curved surface the positive or negative sign that we assign to the \textit{measure} of curvature according to the position of an infinitely small figure. But if we undertake to treat the subject in full generality, a few points need clarification, which we shall touch on only briefly here. As long as the figure on the curved surface is such that each point inside it corresponds to a \textit{distinct} point on the sphere, the definition needs no further explanation. When this condition fails, we shall have to count certain parts of the figure on the sphere twice or more, so that they may add up or cancel according to whether their position is similar or reversed. In such a case the simplest way is to imagine the figure on the curved surface divided into parts that each satisfy the condition when considered separately. We assign each part its integral curvature, with the magnitude determined by the area of the corresponding figure on the sphere and the sign by its position. Finally we assign the whole figure the integral curvature obtained by adding the integral curvatures of its individual parts. In general, then, the integral curvature of a figure is \(=\int k\,\mathrm{d}\sigma\), where \(\mathrm{d}\sigma\) denotes the element of area of the figure and \(k\) the measure of curvature at any point. The main points concerning the geometric representation of this integral are as follows. The boundary of the figure on the curved surface, subject to the restriction of Article 3, will always correspond to a line on the sphere that returns to itself. If this line nowhere intersects itself, it will divide the whole sphere into two parts, one of which corresponds to the figure on the curved surface. The area of that part gives the integral curvature of the figure on the curved surface when taken positively or negatively according to whether that part lies relative to its own boundary in the same way as the original figure relative to its boundary or in the reverse way. But whenever the line crosses itself once or more, it gives a complicated figure, to which we may nevertheless assign a definite area just as legitimately as to figures without nodes. Properly understood, this area will always give the correct value of the integral curvature. We must, however, %
%
\SourceLeaf{233}%
reserve for another occasion a fuller account of this subject for figures taken in the greatest generality.

\Article{7}
Let us now seek a formula for the measure of curvature at any point of a curved surface. Let \(\mathrm{d}\sigma\) denote the area of an element of this surface. Then \(Z\mathrm{d}\sigma\) will be the area of its projection onto the plane of the coordinates \(x,y\). Likewise, if \(\mathrm{d}\Sigma\) is the area of the corresponding element on the sphere, \(Z\mathrm{d}\Sigma\) will be the area of its projection onto the same plane. The positive or negative sign of \(Z\) indicates whether the position of the projection is similar or opposite to that of the projected element. Clearly, then, these projections bear the same ratio in magnitude and the same relation in position to one another as the elements themselves. Let us now consider a triangular element on the curved surface and suppose that the coordinates of the three points forming its projection are
\[
\begin{array}{ll}
x,&y\\
x+\mathrm{d}x,&y+\mathrm{d}y\\
x+\delta x,&y+\delta y
\end{array}
\]
Twice the area of this triangle is expressed by the formula
\[
\mathrm{d}x\mathord{.}\delta y-\mathrm{d}y\mathord{.}\delta x
\]
with positive or negative sign according to whether the side from the first point to the third lies relative to the side from the first point to the second as the coordinate axis \(y\) lies relative to the coordinate axis \(x\), or in the opposite way.

Likewise, if the coordinates of the three points forming the projection of the corresponding element on the sphere, with the centre of the sphere as origin, are
\[
\begin{array}{ll}
X,&Y\\
X+\mathrm{d}X,&Y+\mathrm{d}Y\\
X+\delta X,&Y+\delta Y
\end{array}
\]
twice the area of this projection is expressed by
\[
\mathrm{d}X\mathord{.}\delta Y-\mathrm{d}Y\mathord{.}\delta X
\]
and the same rules as above apply to the sign of this expression. Therefore, at this point of the curved surface, %
%
\SourceLeaf{234}%
the measure of curvature is
\[
k=\frac{\mathrm{d}X\mathord{.}\delta Y-\mathrm{d}Y\mathord{.}\delta X}{\mathrm{d}x\mathord{.}\delta y-\mathrm{d}y\mathord{.}\delta x}
\]
If we now suppose the curved surface to be specified by the third method considered in Article 4, \(X\) and \(Y\) are functions of the quantities \(x,y\). Hence we have
\[
\begin{aligned}
\mathrm{d}X&=(\tfrac{\mathrm{d}X}{\mathrm{d}x})\mathrm{d}x+(\tfrac{\mathrm{d}X}{\mathrm{d}y})\mathrm{d}y\\
\delta X&=(\tfrac{\mathrm{d}X}{\mathrm{d}x})\delta x+(\tfrac{\mathrm{d}X}{\mathrm{d}y})\delta y\\
\mathrm{d}Y&=(\tfrac{\mathrm{d}Y}{\mathrm{d}x})\mathrm{d}x+(\tfrac{\mathrm{d}Y}{\mathrm{d}y})\mathrm{d}y\\
\delta Y&=(\tfrac{\mathrm{d}Y}{\mathrm{d}x})\delta x+(\tfrac{\mathrm{d}Y}{\mathrm{d}y})\delta y
\end{aligned}
\]
Substituting these values into the preceding expression gives
\[
k=(\tfrac{\mathrm{d}X}{\mathrm{d}x})(\tfrac{\mathrm{d}Y}{\mathrm{d}y})-(\tfrac{\mathrm{d}X}{\mathrm{d}y})(\tfrac{\mathrm{d}Y}{\mathrm{d}x})
\]
\par\indent Setting, as above,
\[
\frac{\mathrm{d}z}{\mathrm{d}x}=t,\qquad\frac{\mathrm{d}z}{\mathrm{d}y}=u
\]
and also
\[
\frac{\mathrm{d}\mathrm{d}z}{\mathrm{d}x^2}=T,\qquad\frac{\mathrm{d}\mathrm{d}z}{\mathrm{d}x\mathord{.}\mathrm{d}y}=U,\qquad\frac{\mathrm{d}\mathrm{d}z}{\mathrm{d}y^2}=V
\]
or
\[
\mathrm{d}t=T\mathrm{d}x+U\mathrm{d}y,\qquad\mathrm{d}u=U\mathrm{d}x+V\mathrm{d}y
\]
we have from the formulas given above
\[
X=-tZ,\qquad Y=-uZ,\qquad(1+tt+uu)ZZ=1
\]
and hence
\[
\begin{aligned}
&\mathrm{d}X=-Z\mathrm{d}t-t\mathrm{d}Z\\
&\mathrm{d}Y=-Z\mathrm{d}u-u\mathrm{d}Z\\
&(1+tt+uu)\mathrm{d}Z+Z(t\mathrm{d}t+u\mathrm{d}u)=0
\end{aligned}
\]
or
\[
\begin{aligned}
\mathrm{d}Z&=-Z^3(t\mathrm{d}t+u\mathrm{d}u)\\
\mathrm{d}X&=-Z^3(1+uu)\mathrm{d}t+Z^3tu\mathrm{d}u\\
\mathrm{d}Y&=+Z^3tu\mathrm{d}t-Z^3(1+tt)\mathrm{d}u\mathord{.}
\end{aligned}
\]

\SourceLeaf{235}%
and consequently
\[
\begin{aligned}
\frac{\mathrm{d}X}{\mathrm{d}x}&=Z^3(-(1+uu)T+tuU)\\
\frac{\mathrm{d}X}{\mathrm{d}y}&=Z^3(-(1+uu)U+tuV)\\
\frac{\mathrm{d}Y}{\mathrm{d}x}&=Z^3(tuT-(1+tt)U)\\
\frac{\mathrm{d}Y}{\mathrm{d}y}&=Z^3(tuU-(1+tt)V)
\end{aligned}
\]
Substituting these values into the preceding expression gives
\[
k=Z^6(TV-UU)(1+tt+uu)=Z^4(TV-UU)=\frac{TV-UU}{(1+tt+uu)^2}
\]
\Article{8}
By a suitable choice of origin and coordinate axes, we can readily arrange that, at a given point \(A\), the values of \(t,u,U\) vanish. In fact, the first two conditions are already met if we take the tangent plane at this point as the plane of the coordinates \(x,y\). If we also place the origin of these coordinates at \(A\) itself, the expression for the coordinate \(z\) evidently takes the form
\[
z=\tfrac{1}{2}T^{0}xx+U^{0}xy+\tfrac{1}{2}V^{0}yy+\Omega
\]
where \(\Omega\) is of order greater than two. Then, on rotating the axes \(x,y\) through an angle \(M\) such that
\[
\mathrm{tang}\,2M=\frac{2U^{0}}{T^{0}-V^{0}}
\]
we readily see that the resulting equation has the form
\[
z=\tfrac{1}{2}Txx+\tfrac{1}{2}Vyy+\Omega
\]
The third condition is thus satisfied as well. Once this has been done, the following is clear.

I. If the curved surface is cut by a plane normal to it and passing through the coordinate axis \(x\), the result is a plane curve whose radius of curvature at \(A\) is \(=\frac{1}{T}\). The positive or negative sign indicates concavity or convexity toward the side in the direction of positive \(z\) coordinates.

II. Similarly, \(\frac{1}{V}\) is the radius of curvature at \(A\) of the plane curve formed by cutting the curved surface with the plane through the axes \(y,z\).

\par\indent\SourceLeaf{236}%
III. Setting \(x=r\cos\varphi,\ y=r\sin\varphi\) gives
\[
z=\tfrac{1}{2}(T\cos\varphi^2+V\sin\varphi^2)rr+\Omega
\]
It follows that a section by a plane normal to the surface at \(A\) and inclined to the \(x\)-axis at an angle \(\varphi\) gives a plane curve whose radius of curvature at \(A\) is
\[
=\frac{1}{T\cos\varphi^2+V\sin\varphi^2}
\]
\par\indent IV. Thus, whenever \(T=V\), the radii of curvature in \textit{all} normal planes will be equal. If \(T\) and \(V\) are unequal, then, since \(T\cos\varphi^2+V\sin\varphi^2\), for any value of the angle \(\varphi\), lies between \(T\) and \(V\), the radii of curvature in the principal sections considered in I and II evidently correspond to the extreme curvatures. If \(T\) and \(V\) have the same sign, one corresponds to the greatest curvature and the other to the least. If \(T\) and \(V\) have opposite signs, one corresponds to the greatest convexity and the other to the greatest concavity. These conclusions contain almost all that the distinguished \textsc{Euler} first taught about the curvature of curved surfaces.

V. The measure of curvature of the curved surface at \(A\) takes the very simple form \(k=TV\). This gives us the following theorem.

\textsc{Theorem.} \textit{The measure of curvature at any point of the surface equals a fraction with numerator one and denominator the product of the two extreme radii of curvature in sections by normal planes.}

It is also clear that the measure of curvature is positive for concave-concave or convex-convex surfaces (the distinction is inessential) and negative for concave-convex surfaces. If the surface consists of parts of both kinds, the measure of curvature must vanish at the boundaries between them. We shall discuss in more detail below the nature of curved surfaces on which the measure of curvature vanishes everywhere.

\Article{9}
The general formula for the measure of curvature given at the end of Article 7 is the simplest of all, since it involves only five elements. We arrive at a more complicated formula, involving nine elements, if we choose to use

\SourceLeaf{237}%
the first method of describing the curved surface. Keeping the notation of Article 4, we also set:
\[
\begin{array}{lll}
\dfrac{\mathrm{d}\mathrm{d}W}{\mathrm{d}x^2}=P^{\prime},&\dfrac{\mathrm{d}\mathrm{d}W}{\mathrm{d}y^2}=Q^{\prime},&\dfrac{\mathrm{d}\mathrm{d}W}{\mathrm{d}z^2}=R^{\prime}\\[6pt]
\dfrac{\mathrm{d}\mathrm{d}W}{\mathrm{d}y\mathord{.}\mathrm{d}z}=P^{\prime\prime},&\dfrac{\mathrm{d}\mathrm{d}W}{\mathrm{d}x\mathord{.}\mathrm{d}z}=Q^{\prime\prime},&\dfrac{\mathrm{d}\mathrm{d}W}{\mathrm{d}x\mathord{.}\mathrm{d}y}=R^{\prime\prime}
\end{array}
\]
so that
\[
\begin{aligned}
\mathrm{d}P&=P^{\prime}\mathrm{d}x+R^{\prime\prime}\mathrm{d}y+Q^{\prime\prime}\mathrm{d}z\\
\mathrm{d}Q&=R^{\prime\prime}\mathrm{d}x+Q^{\prime}\mathrm{d}y+P^{\prime\prime}\mathrm{d}z\\
\mathrm{d}R&=Q^{\prime\prime}\mathrm{d}x+P^{\prime\prime}\mathrm{d}y+R^{\prime}\mathrm{d}z
\end{aligned}
\]
Now, since \(t=-\frac{P}{R}\), we find by differentiation that
\[
\begin{aligned}
RR\mathrm{d}t&=-R\mathrm{d}P+P\mathrm{d}R=(PQ^{\prime\prime}-RP^{\prime})\mathrm{d}x\\
&\quad +(PP^{\prime\prime}-RR^{\prime\prime})\mathrm{d}y+(PR^{\prime}-RQ^{\prime\prime})\mathrm{d}z
\end{aligned}
\]
or, on eliminating \(\mathrm{d}z\) by means of the equation \(P\mathrm{d}x+Q\mathrm{d}y+R\mathrm{d}z=0\),
\[
\begin{aligned}
R^3\mathrm{d}t&=(-RRP^{\prime}+2PRQ^{\prime\prime}-PPR^{\prime})\mathrm{d}x\\
&\quad +(PRP^{\prime\prime}+QRQ^{\prime\prime}-PQR^{\prime}-RRR^{\prime\prime})\mathrm{d}y
\end{aligned}
\]
In exactly the same way, we obtain
\[
\begin{aligned}
R^3\mathrm{d}u&=(PRP^{\prime\prime}+QRQ^{\prime\prime}-PQR^{\prime}-RRR^{\prime\prime})\mathrm{d}x\\
&\quad +(-RRQ^{\prime}+2QRP^{\prime\prime}-QQR^{\prime})\mathrm{d}y
\end{aligned}
\]
From this we conclude that
\[
\begin{aligned}
R^3T&=-RRP^{\prime}+2PRQ^{\prime\prime}-PPR^{\prime}\\
R^3U&=PRP^{\prime\prime}+QRQ^{\prime\prime}-PQR^{\prime}-RRR^{\prime\prime}\\
R^3V&=-RRQ^{\prime}+2QRP^{\prime\prime}-QQR^{\prime}
\end{aligned}
\]
Substituting these values in the formula of Article 7, we obtain the following symmetric expression for the measure of curvature \(k\):
\[
\begin{aligned}
&(PP+QQ+RR)^2k\\
&\quad=PP(Q^{\prime}R^{\prime}-P^{\prime\prime}P^{\prime\prime})+QQ(P^{\prime}R^{\prime}-Q^{\prime\prime}Q^{\prime\prime})+RR(P^{\prime}Q^{\prime}-R^{\prime\prime}R^{\prime\prime})\\
&\qquad+2QR(Q^{\prime\prime}R^{\prime\prime}-P^{\prime}P^{\prime\prime})+2PR(P^{\prime\prime}R^{\prime\prime}-Q^{\prime}Q^{\prime\prime})+2PQ(P^{\prime\prime}Q^{\prime\prime}-R^{\prime}R^{\prime\prime})
\end{aligned}
\]
\Article{10}
We obtain a still more complicated formula, made up of fifteen elements, if we follow the second general method for describing the nature of

\SourceLeaf{238}%
curved surfaces. Yet it is very important to work out this formula too. Keeping the symbols of Article 4, we also set
\[
\begin{array}{lll}
\dfrac{\mathrm{d}\mathrm{d}x}{\mathrm{d}p^2}=\alpha,&\dfrac{\mathrm{d}\mathrm{d}x}{\mathrm{d}p\mathord{.}\mathrm{d}q}=\alpha^{\prime},&\dfrac{\mathrm{d}\mathrm{d}x}{\mathrm{d}q^2}=\alpha^{\prime\prime}\\[6pt]
\dfrac{\mathrm{d}\mathrm{d}y}{\mathrm{d}p^2}=\beta,&\dfrac{\mathrm{d}\mathrm{d}y}{\mathrm{d}p\mathord{.}\mathrm{d}q}=\beta^{\prime},&\dfrac{\mathrm{d}\mathrm{d}y}{\mathrm{d}q^2}=\beta^{\prime\prime}\\[6pt]
\dfrac{\mathrm{d}\mathrm{d}z}{\mathrm{d}p^2}=\gamma,&\dfrac{\mathrm{d}\mathrm{d}z}{\mathrm{d}p\mathord{.}\mathrm{d}q}=\gamma^{\prime},&\dfrac{\mathrm{d}\mathrm{d}z}{\mathrm{d}q^2}=\gamma^{\prime\prime}
\end{array}
\]
For brevity, we also put
\[
\begin{aligned}
bc^{\prime}-cb^{\prime}&=A\\
ca^{\prime}-ac^{\prime}&=B\\
ab^{\prime}-ba^{\prime}&=C
\end{aligned}
\]
We first observe that \(A\mathrm{d}x+B\mathrm{d}y+C\mathrm{d}z=0\), or \(\mathrm{d}z=-\frac{A}{C}\mathrm{d}x-\frac{B}{C}\mathrm{d}y\). Thus, insofar as \(z\) is regarded as a function of \(x,y\), we have
\[
\begin{aligned}
\frac{\mathrm{d}z}{\mathrm{d}x}&=t=-\frac{A}{C}\\
\frac{\mathrm{d}z}{\mathrm{d}y}&=u=-\frac{B}{C}
\end{aligned}
\]
We further deduce from \(\mathrm{d}x=a\mathrm{d}p+a^{\prime}\mathrm{d}q,\ \mathrm{d}y=b\mathrm{d}p+b^{\prime}\mathrm{d}q\) that
\[
\begin{aligned}
C\mathrm{d}p&=b^{\prime}\mathrm{d}x-a^{\prime}\mathrm{d}y\\
C\mathrm{d}q&=-b\mathrm{d}x+a\mathrm{d}y
\end{aligned}
\]
From this we obtain the total differentials of \(t,u\)
\[
\begin{aligned}
C^3\mathrm{d}t&=(A\tfrac{\mathrm{d}C}{\mathrm{d}p}-C\tfrac{\mathrm{d}A}{\mathrm{d}p})(b^{\prime}\mathrm{d}x-a^{\prime}\mathrm{d}y)\\
&\quad +(C\tfrac{\mathrm{d}A}{\mathrm{d}q}-A\tfrac{\mathrm{d}C}{\mathrm{d}q})(b\mathrm{d}x-a\mathrm{d}y)\\
C^3\mathrm{d}u&=(B\tfrac{\mathrm{d}C}{\mathrm{d}p}-C\tfrac{\mathrm{d}B}{\mathrm{d}p})(b^{\prime}\mathrm{d}x-a^{\prime}\mathrm{d}y)\\
&\quad +(C\tfrac{\mathrm{d}B}{\mathrm{d}q}-B\tfrac{\mathrm{d}C}{\mathrm{d}q})(b\mathrm{d}x-a\mathrm{d}y)
\end{aligned}
\]
Now, if we substitute the following into these formulas
\[
\begin{aligned}
\frac{\mathrm{d}A}{\mathrm{d}p}&=c^{\prime}\beta+b\gamma^{\prime}-c\beta^{\prime}-b^{\prime}\gamma\\
\frac{\mathrm{d}A}{\mathrm{d}q}&=c^{\prime}\beta^{\prime}+b\gamma^{\prime\prime}-c\beta^{\prime\prime}-b^{\prime}\gamma^{\prime}\\
\frac{\mathrm{d}B}{\mathrm{d}p}&=a^{\prime}\gamma+c\alpha^{\prime}-a\gamma^{\prime}-c^{\prime}\alpha\\
\frac{\mathrm{d}B}{\mathrm{d}q}&=a^{\prime}\gamma^{\prime}+c\alpha^{\prime\prime}-a\gamma^{\prime\prime}-c^{\prime}\alpha^{\prime}\\
\frac{\mathrm{d}C}{\mathrm{d}p}&=b^{\prime}\alpha+a\beta^{\prime}-b\alpha^{\prime}-a^{\prime}\beta\\
\frac{\mathrm{d}C}{\mathrm{d}q}&=b^{\prime}\alpha^{\prime}+a\beta^{\prime\prime}-b\alpha^{\prime\prime}-a^{\prime}\beta^{\prime}
\end{aligned}
\]

\SourceLeaf{239}%
and bear in mind that the resulting values of the differentials \(\mathrm{d}t,\mathrm{d}u\) must be equal, independently of the differentials \(\mathrm{d}x,\mathrm{d}y\), to the quantities \(T\mathrm{d}x+U\mathrm{d}y\) and \(U\mathrm{d}x+V\mathrm{d}y\), respectively, we will find, after some fairly evident transformations:
\[
\begin{aligned}
C^3T&=\alpha Ab^{\prime}b^{\prime}+\beta Bb^{\prime}b^{\prime}+\gamma Cb^{\prime}b^{\prime}\\
&\quad-2\alpha^{\prime}Abb^{\prime}-2\beta^{\prime}Bbb^{\prime}-2\gamma^{\prime}Cbb^{\prime}\\
&\quad+\alpha^{\prime\prime}Abb+\beta^{\prime\prime}Bbb+\gamma^{\prime\prime}Cbb\\
C^3U&=-\alpha Aa^{\prime}b^{\prime}-\beta Ba^{\prime}b^{\prime}-\gamma Ca^{\prime}b^{\prime}\\
&\quad+\alpha^{\prime}A(ab^{\prime}+ba^{\prime})+\beta^{\prime}B(ab^{\prime}+ba^{\prime})+\gamma^{\prime}C(ab^{\prime}+ba^{\prime})\\
&\quad-\alpha^{\prime\prime}Aab-\beta^{\prime\prime}Bab-\gamma^{\prime\prime}Cab\\
C^3V&=\alpha Aa^{\prime}a^{\prime}+\beta Ba^{\prime}a^{\prime}+\gamma Ca^{\prime}a^{\prime}\\
&\quad-2\alpha^{\prime}Aaa^{\prime}-2\beta^{\prime}Baa^{\prime}-2\gamma^{\prime}Caa^{\prime}\\
&\quad+\alpha^{\prime\prime}Aaa+\beta^{\prime\prime}Baa+\gamma^{\prime\prime}Caa
\end{aligned}
\]
If, then, for brevity we put
\[
\begin{aligned}
A\alpha+B\beta+C\gamma&=D\qquad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(1)\\
A\alpha^{\prime}+B\beta^{\prime}+C\gamma^{\prime}&=D^{\prime}\qquad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(2)\\
A\alpha^{\prime\prime}+B\beta^{\prime\prime}+C\gamma^{\prime\prime}&=D^{\prime\prime}\qquad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(3)
\end{aligned}
\]
we have
\[
\begin{aligned}
C^3T&=Db^{\prime}b^{\prime}-2D^{\prime}bb^{\prime}+D^{\prime\prime}bb\\
C^3U&=-Da^{\prime}b^{\prime}+D^{\prime}(ab^{\prime}+ba^{\prime})-D^{\prime\prime}ab\\
C^3V&=Da^{\prime}a^{\prime}-2D^{\prime}aa^{\prime}+D^{\prime\prime}aa
\end{aligned}
\]
Expanding this, we find
\[
C^6(TV-UU)=(DD^{\prime\prime}-D^{\prime}D^{\prime})(ab^{\prime}-ba^{\prime})^2=(DD^{\prime\prime}-D^{\prime}D^{\prime})CC
\]
and hence the formula for the measure of curvature
\[
k=\frac{DD^{\prime\prime}-D^{\prime}D^{\prime}}{(AA+BB+CC)^2}
\]
\Article{11}
We shall now build on the formula just obtained to derive another, which should rank among the most fruitful theorems in the theory of curved surfaces. Let us introduce the following notation:

\SourceLeaf{240}%
\[
\begin{aligned}
aa+bb+cc&=E\\
aa^{\prime}+bb^{\prime}+cc^{\prime}&=F\\
a^{\prime}a^{\prime}+b^{\prime}b^{\prime}+c^{\prime}c^{\prime}&=G\\
a\alpha+b\beta+c\gamma&=m\qquad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(4)\\
a\alpha^{\prime}+b\beta^{\prime}+c\gamma^{\prime}&=m^{\prime}\qquad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(5)\\
a\alpha^{\prime\prime}+b\beta^{\prime\prime}+c\gamma^{\prime\prime}&=m^{\prime\prime}\qquad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(6)\\
a^{\prime}\alpha+b^{\prime}\beta+c^{\prime}\gamma&=n\qquad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(7)\\
a^{\prime}\alpha^{\prime}+b^{\prime}\beta^{\prime}+c^{\prime}\gamma^{\prime}&=n^{\prime}\qquad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(8)\\
a^{\prime}\alpha^{\prime\prime}+b^{\prime}\beta^{\prime\prime}+c^{\prime}\gamma^{\prime\prime}&=n^{\prime\prime}\qquad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(9)\\
AA+BB+CC&=EG-FF=\Delta
\end{aligned}
\]
\par\indent Let us eliminate the quantities \(\beta,\gamma\) from equations 1, 4, 7. We do this by multiplying the equations by \(bc^{\prime}-cb^{\prime},\ b^{\prime}C-c^{\prime}B,\ cB-bC\), respectively, and adding them. This gives
\[
\begin{aligned}
&(A(bc^{\prime}-cb^{\prime})+a(b^{\prime}C-c^{\prime}B)+a^{\prime}(cB-bC))\alpha\\
&\quad=D(bc^{\prime}-cb^{\prime})+m(b^{\prime}C-c^{\prime}B)+n(cB-bC)
\end{aligned}
\]
an equation we can readily put in the following form:
\[
AD=\alpha\Delta+a(nF-mG)+a^{\prime}(mF-nE)
\]
Likewise, eliminating the quantities \(\alpha,\gamma\) or \(\alpha,\beta\) from the same equations gives
\[
\begin{aligned}
BD&=\beta\Delta+b(nF-mG)+b^{\prime}(mF-nE)\\
CD&=\gamma\Delta+c(nF-mG)+c^{\prime}(mF-nE)
\end{aligned}
\]
Multiplying these three equations by \(\alpha^{\prime\prime},\beta^{\prime\prime},\gamma^{\prime\prime}\) and adding, we obtain
\[
\begin{aligned}
DD^{\prime\prime}&=(\alpha\alpha^{\prime\prime}+\beta\beta^{\prime\prime}+\gamma\gamma^{\prime\prime})\Delta\\
&\quad+m^{\prime\prime}(nF-mG)+n^{\prime\prime}(mF-nE)\quad .\ .\ .\ .\quad(10)
\end{aligned}
\]
\par\indent Treating equations 2, 5, 8 in the same way gives
\[
\begin{aligned}
AD^{\prime}&=\alpha^{\prime}\Delta+a(n^{\prime}F-m^{\prime}G)+a^{\prime}(m^{\prime}F-n^{\prime}E)\\
BD^{\prime}&=\beta^{\prime}\Delta+b(n^{\prime}F-m^{\prime}G)+b^{\prime}(m^{\prime}F-n^{\prime}E)\\
CD^{\prime}&=\gamma^{\prime}\Delta+c(n^{\prime}F-m^{\prime}G)+c^{\prime}(m^{\prime}F-n^{\prime}E)
\end{aligned}
\]
Multiplying these equations by \(\alpha^{\prime},\beta^{\prime},\gamma^{\prime}\) and adding gives:
\[
\begin{aligned}
D^{\prime}D^{\prime}&=(\alpha^{\prime}\alpha^{\prime}+\beta^{\prime}\beta^{\prime}+\gamma^{\prime}\gamma^{\prime})\Delta\\
&\quad+m^{\prime}(n^{\prime}F-m^{\prime}G)+n^{\prime}(m^{\prime}F-n^{\prime}E)
\end{aligned}
\]

\par\indent\SourceLeaf{241}%
Combining this equation with equation (10) gives
\begingroup\fontsize{10}{12}\selectfont
\[
\begin{aligned}
DD^{\prime\prime}-D^{\prime}D^{\prime}&=(\alpha\alpha^{\prime\prime}+\beta\beta^{\prime\prime}+\gamma\gamma^{\prime\prime}-\alpha^{\prime}\alpha^{\prime}-\beta^{\prime}\beta^{\prime}-\gamma^{\prime}\gamma^{\prime})\Delta\\
&\quad+E(n^{\prime}n^{\prime}-nn^{\prime\prime})+F(nm^{\prime\prime}-2m^{\prime}n^{\prime}+mn^{\prime\prime})+G(m^{\prime}m^{\prime}-mm^{\prime\prime})
\end{aligned}
\]
\endgroup
Now it is evident that
\[
\begin{gathered}
\frac{\mathrm{d}E}{\mathrm{d}p}=2m,\quad\frac{\mathrm{d}E}{\mathrm{d}q}=2m^{\prime},\quad\frac{\mathrm{d}F}{\mathrm{d}p}=m^{\prime}+n,\\
\frac{\mathrm{d}F}{\mathrm{d}q}=m^{\prime\prime}+n^{\prime},\quad\frac{\mathrm{d}G}{\mathrm{d}p}=2n^{\prime},\quad\frac{\mathrm{d}G}{\mathrm{d}q}=2n^{\prime\prime}
\end{gathered}
\]
or
\[
\begin{array}{lll}
m=\tfrac{1}{2}\dfrac{\mathrm{d}E}{\mathrm{d}p},&m^{\prime}=\tfrac{1}{2}\dfrac{\mathrm{d}E}{\mathrm{d}q},&m^{\prime\prime}=\dfrac{\mathrm{d}F}{\mathrm{d}q}-\tfrac{1}{2}\dfrac{\mathrm{d}G}{\mathrm{d}p}\\[6pt]
n=\dfrac{\mathrm{d}F}{\mathrm{d}p}-\tfrac{1}{2}\dfrac{\mathrm{d}E}{\mathrm{d}q},&n^{\prime}=\tfrac{1}{2}\dfrac{\mathrm{d}G}{\mathrm{d}p},&n^{\prime\prime}=\tfrac{1}{2}\dfrac{\mathrm{d}G}{\mathrm{d}q}
\end{array}
\]
It is also easy to verify that
\[
\begin{aligned}
&\alpha\alpha^{\prime\prime}+\beta\beta^{\prime\prime}+\gamma\gamma^{\prime\prime}-\alpha^{\prime}\alpha^{\prime}-\beta^{\prime}\beta^{\prime}-\gamma^{\prime}\gamma^{\prime}\\
&\quad=\frac{\mathrm{d}n}{\mathrm{d}q}-\frac{\mathrm{d}n^{\prime}}{\mathrm{d}p}=\frac{\mathrm{d}m^{\prime\prime}}{\mathrm{d}p}-\frac{\mathrm{d}m^{\prime}}{\mathrm{d}q}\\
&\quad=-\tfrac{1}{2}\mathord{.}\frac{\mathrm{d}\mathrm{d}E}{\mathrm{d}q^2}+\frac{\mathrm{d}\mathrm{d}F}{\mathrm{d}p\mathord{.}\mathrm{d}q}-\tfrac{1}{2}\mathord{.}\frac{\mathrm{d}\mathrm{d}G}{\mathrm{d}p^2}
\end{aligned}
\]
If we now substitute these various expressions into the formula for the measure of curvature derived at the end of the preceding article, we arrive at the following formula, which is formed solely from the quantities \(E,F,G\) and their first- and second-order differential quotients:
\[
\begin{aligned}
4(EG-FF)^2k&=E(\tfrac{\mathrm{d}E}{\mathrm{d}q}\mathord{.}\tfrac{\mathrm{d}G}{\mathrm{d}q}-2\tfrac{\mathrm{d}F}{\mathrm{d}p}\mathord{.}\tfrac{\mathrm{d}G}{\mathrm{d}q}+(\tfrac{\mathrm{d}G}{\mathrm{d}p})^2)\\
&\quad+F(\tfrac{\mathrm{d}E}{\mathrm{d}p}\mathord{.}\tfrac{\mathrm{d}G}{\mathrm{d}q}-\tfrac{\mathrm{d}E}{\mathrm{d}q}\mathord{.}\tfrac{\mathrm{d}G}{\mathrm{d}p}-2\tfrac{\mathrm{d}E}{\mathrm{d}q}\mathord{.}\tfrac{\mathrm{d}F}{\mathrm{d}q}\\
&\qquad+4\tfrac{\mathrm{d}F}{\mathrm{d}p}\mathord{.}\tfrac{\mathrm{d}F}{\mathrm{d}q}-2\tfrac{\mathrm{d}F}{\mathrm{d}p}\mathord{.}\tfrac{\mathrm{d}G}{\mathrm{d}p})\\
&\quad+G(\tfrac{\mathrm{d}E}{\mathrm{d}p}\mathord{.}\tfrac{\mathrm{d}G}{\mathrm{d}p}-2\mathord{.}\tfrac{\mathrm{d}E}{\mathrm{d}p}\mathord{.}\tfrac{\mathrm{d}F}{\mathrm{d}q}+(\tfrac{\mathrm{d}E}{\mathrm{d}q})^2)\\
&\quad-2(EG-FF)(\tfrac{\mathrm{d}\mathrm{d}E}{\mathrm{d}q^2}-2\tfrac{\mathrm{d}\mathrm{d}F}{\mathrm{d}p\mathord{.}\mathrm{d}q}+\tfrac{\mathrm{d}\mathrm{d}G}{\mathrm{d}p^2})
\end{aligned}
\]
\Article{12}
Since the following holds without restriction
\[
\mathrm{d}x^2+\mathrm{d}y^2+\mathrm{d}z^2=E\mathrm{d}p^2+2F\mathrm{d}p\mathord{.}\mathrm{d}q+G\mathrm{d}q^2
\]
it is evident that \(\BareRoot{(E\mathrm{d}p^2+2F\mathrm{d}p\mathord{.}\mathrm{d}q+G\mathrm{d}q^2)}\) is the general expression for the line element on a curved surface. Thus the analysis developed in the preceding article shows that, to find the measure of curvature, we need no finite formulas expressing the coordinates

\SourceLeaf{242}%
 \(x,y,z\) as functions of the indeterminates \(p,q\). The general expression for the magnitude of any line element suffices. Let us go on to some applications of this most important theorem.

Suppose that our curved surface can be developed onto another surface, curved or plane, so that to each point on the first surface determined by the coordinates \(x,y,z\) there corresponds a definite point on the second surface, with coordinates \(x^{\prime},y^{\prime},z^{\prime}\). Evidently \(x^{\prime},y^{\prime},z^{\prime}\) can also be regarded as functions of the indeterminates \(p,q\). For the element \(\BareRoot{(\mathrm{d}x^{\prime2}+\mathrm{d}y^{\prime2}+\mathrm{d}z^{\prime2})}\) we thus obtain an expression of the form
\[
\BareRoot{(E^{\prime}\mathrm{d}p^2+2F^{\prime}\mathrm{d}p\mathord{.}\mathrm{d}q+G^{\prime}\mathrm{d}q^2)}
\]
where \(E^{\prime},F^{\prime},G^{\prime}\) likewise denote functions of \(p,q\). The very notion of the \textit{development} of one surface onto another makes it clear that corresponding elements on the two surfaces must be equal. We therefore have the identities
\[
E=E^{\prime},\quad F=F^{\prime},\quad G=G^{\prime}
\]
Thus the formula of the preceding article leads directly to the remarkable

\textsc{Theorem.} \textit{If a curved surface is developed onto any other surface, the measure of curvature at each point remains unchanged.}

It is also evident that \textit{any finite part of the curved surface retains the same integral curvature after development onto another surface.}

Surfaces that can be developed onto a plane make up the special case to which geometers have so far confined their investigations. Our theory shows directly that the measure of curvature of such surfaces is \(=0\) at every point. Consequently, if their nature is described by the third method, the following holds everywhere
\[
\frac{\mathrm{d}\mathrm{d}z}{\mathrm{d}x^2}\mathord{.}\frac{\mathrm{d}\mathrm{d}z}{\mathrm{d}y^2}-(\frac{\mathrm{d}\mathrm{d}z}{\mathrm{d}x\mathord{.}\mathrm{d}y})^2=0
\]
This criterion, though long known, is generally proved with less rigor than one might wish, at least in our judgment.
\Article{13}
What we set out in the preceding article is connected with a particular way of considering surfaces that amply deserves careful study by geometers. Specifically, when a surface is viewed apart from its role as the boundary of a solid and considered as a

\SourceLeaf{243}%
flexible, inextensible solid with one dimension taken to vanish, the properties of the surface depend in part on the shape we suppose it has been brought into. In part they are absolute and remain unchanged whatever shape the surface is bent into. The study of these latter properties opens up a new and fertile field for geometry. They include the measure of curvature and integral curvature in the sense in which we use these expressions. The theory of shortest lines also belongs here, along with several other topics that we reserve for later treatment. From this point of view a plane surface and a surface that can be developed onto a plane, for example a cylindrical surface, a conical surface or the like, are regarded as essentially identical. The proper way of expressing in general the nature of a surface considered in this way always rests on the formula \(\BareRoot{(E\mathrm{d}p^2+2F\mathrm{d}p\mathord{.}\mathrm{d}q+G\mathrm{d}q^2)}\), which relates the element to the two indeterminates \(p,q\). Before pursuing this subject further, however, we must first set out the principles of the theory of shortest lines on a given curved surface.
\Article{14}
A curved line in space is generally specified by expressing the coordinates \(x,y,z\) of each of its points as functions of a single variable, which we shall denote by \(w\). The length of such a line from an arbitrary starting point to the point with coordinates \(x,y,z\) is expressed by the integral
\[
\int\mathrm{d}w\mathord{.}\BareRoot{((\tfrac{\mathrm{d}x}{\mathrm{d}w})^2+(\tfrac{\mathrm{d}y}{\mathrm{d}w})^2+(\tfrac{\mathrm{d}z}{\mathrm{d}w})^2)}
\]
If we suppose that the position of the curved line undergoes an infinitesimal variation, so that the coordinates of each point acquire the variations \(\delta x,\delta y,\delta z\), we find the variation of the total length
\[
=\int\frac{\mathrm{d}x\mathord{.}\mathrm{d}\delta x+\mathrm{d}y\mathord{.}\mathrm{d}\delta y+\mathrm{d}z\mathord{.}\mathrm{d}\delta z}{\BareRoot{(\mathrm{d}x^2+\mathrm{d}y^2+\mathrm{d}z^2)}}
\]
We put this expression in the following form:
\[
\begin{aligned}
&\frac{\mathrm{d}x\mathord{.}\delta x+\mathrm{d}y\mathord{.}\delta y+\mathrm{d}z\mathord{.}\delta z}{\BareRoot{(\mathrm{d}x^2+\mathrm{d}y^2+\mathrm{d}z^2)}}\\
&-\int(\delta x\mathord{.}\mathrm{d}\frac{\mathrm{d}x}{\BareRoot{(\mathrm{d}x^2+\mathrm{d}y^2+\mathrm{d}z^2)}}+\delta y\mathord{.}\mathrm{d}\frac{\mathrm{d}y}{\BareRoot{(\mathrm{d}x^2+\mathrm{d}y^2+\mathrm{d}z^2)}}\\
&\quad+\delta z\mathord{.}\mathrm{d}\frac{\mathrm{d}z}{\BareRoot{(\mathrm{d}x^2+\mathrm{d}y^2+\mathrm{d}z^2)}})
\end{aligned}
\]
When the line is shortest between its endpoints, it is clear that what stands here under the integral sign must vanish. Insofar as the line must lie on a

\SourceLeaf{244}%
given surface whose nature is expressed by the equation \(P\mathrm{d}x+Q\mathrm{d}y+R\mathrm{d}z=0\), the variations \(\delta x,\delta y,\delta z\) must also satisfy the equation \(P\delta x+Q\delta y+R\delta z=0\). It then follows readily from the usual principles that the differentials
\[
\mathrm{d}\frac{\mathrm{d}x}{\BareRoot{(\mathrm{d}x^2+\mathrm{d}y^2+\mathrm{d}z^2)}},\quad
\mathrm{d}\frac{\mathrm{d}y}{\BareRoot{(\mathrm{d}x^2+\mathrm{d}y^2+\mathrm{d}z^2)}},\quad
\mathrm{d}\frac{\mathrm{d}z}{\BareRoot{(\mathrm{d}x^2+\mathrm{d}y^2+\mathrm{d}z^2)}}
\]
must be proportional to the quantities \(P,Q,R\), respectively. Now let \(\mathrm{d}r\) be the element of the curved line, \(\lambda\) the point on the sphere representing the direction of this element, and \(L\) the point on the sphere representing the direction of the normal to the curved surface. Finally, let \(\xi,\eta,\zeta\) be the coordinates of \(\lambda\) and \(X,Y,Z\) those of \(L\), both with respect to the center of the sphere. Then we have
\[
\mathrm{d}x=\xi\mathrm{d}r,\quad\mathrm{d}y=\eta\mathrm{d}r,\quad\mathrm{d}z=\zeta\mathrm{d}r
\]
from which we conclude that those differentials become \(\mathrm{d}\xi,\mathrm{d}\eta,\mathrm{d}\zeta\). Since the quantities \(P\mathord{.}\ Q\mathord{.}\ R\) are proportional to \(X,Y,Z\), the shortest line is characterized by the equations
\[
\frac{\mathrm{d}\xi}{X}=\frac{\mathrm{d}\eta}{Y}=\frac{\mathrm{d}\zeta}{Z}
\]
It is also easy to see that \(\BareRoot{(\mathrm{d}\xi^2+\mathrm{d}\eta^2+\mathrm{d}\zeta^2)}\) equals the small arc on the sphere that measures the angle between the directions of the tangents at the beginning and end of the element \(\mathrm{d}r\). It is therefore \(=\frac{\mathrm{d}r}{\rho}\) if \(\rho\) denotes the radius of curvature of the shortest line at this point. Thus we have
\[
\rho\mathrm{d}\xi=X\mathrm{d}r,\quad\rho\mathrm{d}\eta=Y\mathrm{d}r,\quad\rho\mathrm{d}\zeta=Z\mathrm{d}r
\]
\Article{15}
Suppose that countless shortest curves issue from a given point \(A\) on a curved surface. We distinguish them by the angle that the initial element of each makes with the initial element of one of these lines chosen as the first. Let \(\varphi\) be this angle, or more generally a function of it, and let \(r\) be the length of such a shortest line from the point \(A\) to the point with coordinates \(x,y,z\). Since definite values of the variables \(r,\varphi\) correspond to definite points of the surface, the coordinates \(x,y,z\) can be regarded as functions of \(r,\varphi\). We shall retain the notation \(\lambda,L,\xi,\eta,\zeta,X,Y,Z\) in the same sense

\SourceLeaf{245}%
as in the preceding article, provided that the symbols refer in general to an unspecified point on any of the shortest lines.

All the shortest lines of the same length \(r\) end on another line. We denote its length, measured from an arbitrary starting point, by \(v\). Thus \(v\) can be regarded as a function of the indeterminates \(r,\varphi\). If \(\lambda^{\prime}\) denotes the point on the sphere corresponding to the direction of the element \(\mathrm{d}v\), and \(\xi^{\prime},\eta^{\prime},\zeta^{\prime}\) denote its coordinates with respect to the center of the sphere, we have:
\[
\frac{\mathrm{d}x}{\mathrm{d}\varphi}=\xi^{\prime}\mathord{.}\frac{\mathrm{d}v}{\mathrm{d}\varphi},\quad
\frac{\mathrm{d}y}{\mathrm{d}\varphi}=\eta^{\prime}\mathord{.}\frac{\mathrm{d}v}{\mathrm{d}\varphi},\quad
\frac{\mathrm{d}z}{\mathrm{d}\varphi}=\zeta^{\prime}\mathord{.}\frac{\mathrm{d}v}{\mathrm{d}\varphi}
\]
From this and from
\[
\frac{\mathrm{d}x}{\mathrm{d}r}=\xi,\quad\frac{\mathrm{d}y}{\mathrm{d}r}=\eta,\quad\frac{\mathrm{d}z}{\mathrm{d}r}=\zeta
\]
it follows that
\[
\begin{aligned}
\frac{\mathrm{d}x}{\mathrm{d}r}\mathord{.}\frac{\mathrm{d}x}{\mathrm{d}\varphi}+\frac{\mathrm{d}y}{\mathrm{d}r}\mathord{.}\frac{\mathrm{d}y}{\mathrm{d}\varphi}+\frac{\mathrm{d}z}{\mathrm{d}r}\mathord{.}\frac{\mathrm{d}z}{\mathrm{d}\varphi}
&=(\xi\xi^{\prime}+\eta\eta^{\prime}+\zeta\zeta^{\prime})\mathord{.}\frac{\mathrm{d}v}{\mathrm{d}\varphi}\\
&=\cos\lambda\lambda^{\prime}\mathord{.}\frac{\mathrm{d}v}{\mathrm{d}\varphi}
\end{aligned}
\]
We denote the left side of this equation, which is also a function of \(r,\varphi\), by \(S\). Differentiating it with respect to \(r\) gives:
\[
\begin{aligned}
\frac{\mathrm{d}S}{\mathrm{d}r}&=\frac{\mathrm{d}\mathrm{d}x}{\mathrm{d}r^2}\mathord{.}\frac{\mathrm{d}x}{\mathrm{d}\varphi}+\frac{\mathrm{d}\mathrm{d}y}{\mathrm{d}r^2}\mathord{.}\frac{\mathrm{d}y}{\mathrm{d}\varphi}+\frac{\mathrm{d}\mathrm{d}z}{\mathrm{d}r^2}\mathord{.}\frac{\mathrm{d}z}{\mathrm{d}\varphi}\\
&\quad+\tfrac{1}{2}\mathord{.}\frac{\mathrm{d}((\tfrac{\mathrm{d}x}{\mathrm{d}r})^2+(\tfrac{\mathrm{d}y}{\mathrm{d}r})^2+(\tfrac{\mathrm{d}z}{\mathrm{d}r})^2)}{\mathrm{d}\varphi}\\
&=\frac{\mathrm{d}\xi}{\mathrm{d}r}\mathord{.}\frac{\mathrm{d}x}{\mathrm{d}\varphi}+\frac{\mathrm{d}\eta}{\mathrm{d}r}\mathord{.}\frac{\mathrm{d}y}{\mathrm{d}\varphi}+\frac{\mathrm{d}\zeta}{\mathrm{d}r}\mathord{.}\frac{\mathrm{d}z}{\mathrm{d}\varphi}\\
&\quad+\tfrac{1}{2}\mathord{.}\frac{\mathrm{d}(\xi\xi+\eta\eta+\zeta\zeta)}{\mathrm{d}\varphi}
\end{aligned}
\]
But \(\xi\xi+\eta\eta+\zeta\zeta=1\), so the differential of this sum is \(=0\). If \(\rho\) again denotes the radius of curvature on the line \(r\), the preceding article gives
\[
\frac{\mathrm{d}\xi}{\mathrm{d}r}=\frac{X}{\rho},\quad\frac{\mathrm{d}\eta}{\mathrm{d}r}=\frac{Y}{\rho},\quad\frac{\mathrm{d}\zeta}{\mathrm{d}r}=\frac{Z}{\rho}
\]
We thus obtain
\[
\frac{\mathrm{d}S}{\mathrm{d}r}=\frac{1}{\rho}\mathord{.}(X\xi^{\prime}+Y\eta^{\prime}+Z\zeta^{\prime})\mathord{.}\frac{\mathrm{d}v}{\mathrm{d}\varphi}=\frac{1}{\rho}\mathord{.}\cos L\lambda^{\prime}\mathord{.}\frac{\mathrm{d}v}{\mathrm{d}\varphi}=0
\]
since \(\lambda^{\prime}\) evidently lies on the great circle whose pole is \(L\). From this we conclude that \(S\) is independent of \(r\) and hence a function of \(\varphi\) alone. But for \(r=0\) we evidently have \(v=0\), and therefore also \(\frac{\mathrm{d}v}{\mathrm{d}\varphi}=0\) and \(S=0\), independently of \(\varphi\). It is therefore necessary that \(S=0\) in general, hence \(\cos\lambda\lambda^{\prime}=0\), that is, \(\lambda\lambda^{\prime}=90^{0}\). From this we conclude

\par\indent\SourceLeaf{246}%
\textsc{Theorem.} \textit{If countless shortest lines of equal length are drawn on a curved surface from the same initial point, the line joining their endpoints is normal to each of them.}

We thought it worthwhile to deduce this theorem from the fundamental property of shortest lines. Its truth can also be seen without calculation by the following reasoning. Let \(AB,AB^{\prime}\) be two shortest lines of the same length that enclose an infinitesimal angle at \(A\). Suppose one of the angles made by the element \(BB^{\prime}\) with the lines \(BA,B^{\prime}A\) differs from a right angle by a finite amount. By the law of continuity one angle will then be greater than a right angle and the other smaller. Suppose the angle at \(B\) is \(=90^{0}-\omega\). On the line \(BA\) take a point \(C\) such that \(BC=BB^{\prime}\mathord{.}\mathrm{cosec}\,\omega\). Since the infinitesimal triangle \(BB^{\prime}C\) can be treated as plane, we have \(CB^{\prime}=BC\mathord{.}\cos\omega\), and therefore
\[
\begin{aligned}
AC+CB^{\prime}&=AC+BC\mathord{.}\cos\omega=AB-BC\mathord{.}(1-\cos\omega)\\
&=AB^{\prime}-BC(1-\cos\omega)
\end{aligned}
\]
that is, the path from \(A\) to \(B^{\prime}\) through \(C\) is shorter than the shortest~line.~Q.~E.~A.
\Article{16}
We add another theorem to that of the preceding article and state it as follows. \textit{Suppose we take any line on a curved surface, with countless shortest lines of equal length leaving its individual points at right angles and toward the same side. The curve joining their other endpoints cuts each of them at right angles.} The preceding analysis proves this with one change. Here \(\varphi\) must denote the length of the \textit{given} curve measured from an arbitrary point or, if you prefer, a function of that length. All the reasoning still applies, with the modification that \(S=0\) for \(r=0\) is already implied by the hypothesis itself. This second theorem is more general than the preceding one, which can be regarded as contained in it when we take the given line to be an infinitesimal circle drawn about the center \(A\). Finally, we note that geometric considerations can replace the analysis here as well. They are evident enough that we need not dwell on them here.
\Article{17}
We return to the formula \(\BareRoot{(E\mathrm{d}p^2+2F\mathrm{d}p\mathord{.}\mathrm{d}q+G\mathrm{d}q^2)}\), which gives in general

\SourceLeaf{247}%
the magnitude of the line element on a curved surface. Let us first examine the geometric meaning of the coefficients \(E,F,G\). We already noted in Article 5 that we can conceive of two systems of lines on a curved surface. Along each line of the first system only \(p\) varies and \(q\) is constant. Along each line of the second system only \(q\) varies and \(p\) is constant. Any point of the surface can be regarded as the intersection of a line of the first system with a line of the second. The element of the first line adjacent to this point and corresponding to the variation \(\mathrm{d}p\) is \(=\BareRoot{E}\mathord{.}\mathrm{d}p\), and the element of the second line corresponding to the variation \(\mathrm{d}q\) is \(=\BareRoot{G}\mathord{.}\mathrm{d}q\). Finally, if we denote the angle between these elements by \(\omega\), it is easy to see that \(\cos\omega=\frac{F}{\BareRoot{EG}}\). The area of the parallelogram element on the curved surface between the two lines of the first system corresponding to \(q,q+\mathrm{d}q\) and the two lines of the second system corresponding to \(p,p+\mathrm{d}p\) is \(\BareRoot{(EG-FF)}\mathrm{d}p\mathord{.}\mathrm{d}q\).

Any line on the curved surface belonging to neither system arises when we regard \(p\) and \(q\) as functions of a single new variable or one of them as a function of the other. Let \(s\) be the length of such a curve, measured from an arbitrary starting point, with either direction taken as positive. Let \(\theta\) denote the angle that the element \(\mathrm{d}s=\BareRoot{(E\mathrm{d}p^2+2F\mathrm{d}p\mathord{.}\mathrm{d}q+G\mathrm{d}q^2)}\) makes with the line of the first system drawn through the start of the element. To leave no ambiguity, we assume that the angle is always measured from the branch of this line along which \(p\) increases, and that it is taken as positive toward the side on which \(q\) increases. With these conventions it is easy to see that
\[
\begin{aligned}
\cos\theta\mathord{.}\mathrm{d}s&=\BareRoot{E}\mathord{.}\mathrm{d}p+\BareRoot{G}\mathord{.}\cos\omega\mathord{.}\mathrm{d}q=\frac{E\mathrm{d}p+F\mathrm{d}q}{\BareRoot{E}}\\
\sin\theta\mathord{.}\mathrm{d}s&=\BareRoot{G}\mathord{.}\sin\omega\mathord{.}\mathrm{d}q=\frac{\BareRoot{(EG-FF)}\mathord{.}\mathrm{d}q}{\BareRoot{E}}
\end{aligned}
\]
\Article{18}
We shall now investigate the condition under which this line is shortest. Since its length \(s\) is given by the integral
\[
s=\int\BareRoot{(E\mathrm{d}p^2+2F\mathrm{d}p\mathord{.}\mathrm{d}q+G\mathrm{d}q^2)}
\]
the condition for a minimum requires that the variation of this integral arising from an infinitesimal change in the path of the line be \(=0\). For our purpose the calculation is easier in this case if we regard \(p\) as a function of \(q\).

\SourceLeaf{248}%
With this choice, if we denote the variation by the symbol \(\delta\), we have
\[
\begin{aligned}
\delta s&=\int\frac{(\tfrac{\mathrm{d}E}{\mathrm{d}p}\mathord{.}\mathrm{d}p^2+\tfrac{2\mathrm{d}F}{\mathrm{d}p}\mathord{.}\mathrm{d}p\mathord{.}\mathrm{d}q+\tfrac{\mathrm{d}G}{\mathrm{d}p}\mathrm{d}q^2)\delta p+(2E\mathrm{d}p+2F\mathrm{d}q)\mathrm{d}\delta p}{2\mathrm{d}s}\\
&=\frac{E\mathrm{d}p+F\mathrm{d}q}{\mathrm{d}s}\mathord{.}\delta p+\int\delta p\mathord{.}\{\frac{\tfrac{\mathrm{d}E}{\mathrm{d}p}\mathord{.}\mathrm{d}p^2+\tfrac{2\mathrm{d}F}{\mathrm{d}p}\mathord{.}\mathrm{d}p\mathord{.}\mathrm{d}q+\tfrac{\mathrm{d}G}{\mathrm{d}p}\mathord{.}\mathrm{d}q^2}{2\mathrm{d}s}-\mathrm{d}\mathord{.}\frac{E\mathrm{d}p+F\mathrm{d}q}{\mathrm{d}s}\}
\end{aligned}
\]
It is clear that what stands here under the integral sign must vanish independently of \(\delta p\). We therefore obtain
\[
\begin{aligned}
\frac{\mathrm{d}E}{\mathrm{d}p}\mathord{.}\mathrm{d}p^2+\frac{2\mathrm{d}F}{\mathrm{d}p}\mathord{.}\mathrm{d}p\mathord{.}\mathrm{d}q+\frac{\mathrm{d}G}{\mathrm{d}p}\mathord{.}\mathrm{d}q^2&=2\mathrm{d}s\mathord{.}\mathrm{d}\mathord{.}\frac{E\mathrm{d}p+F\mathrm{d}q}{\mathrm{d}s}\\
&=2\mathrm{d}s\mathord{.}\mathrm{d}\mathord{.}\BareRoot{E}\mathord{.}\cos\theta\\
&=\frac{\mathrm{d}s\mathord{.}\mathrm{d}E\mathord{.}\cos\theta}{\BareRoot{E}}-2\mathrm{d}s\mathord{.}\mathrm{d}\theta\mathord{.}\BareRoot{E}\mathord{.}\sin\theta\\
&=\frac{(E\mathrm{d}p+F\mathrm{d}q)\mathrm{d}E}{E}-\BareRoot{(EG-FF)}\mathord{.}\mathrm{d}q\mathord{.}\mathrm{d}\theta\\
&=(\frac{E\mathrm{d}p+F\mathrm{d}q}{E})\mathord{.}(\frac{\mathrm{d}E}{\mathrm{d}p}\mathord{.}\mathrm{d}p+\frac{\mathrm{d}E}{\mathrm{d}q}\mathord{.}\mathrm{d}q)\\
&\quad-2\BareRoot{(EG-FF)}\mathord{.}\mathrm{d}q\mathord{.}\mathrm{d}\theta
\end{aligned}
\]
This gives us the following equation expressing the condition for a shortest line:
\[
\begin{aligned}
\BareRoot{(EG-FF)}\mathord{.}\mathrm{d}\theta
&=\tfrac{1}{2}\frac{F}{E}\mathord{.}\frac{\mathrm{d}E}{\mathrm{d}p}\mathord{.}\mathrm{d}p+\tfrac{1}{2}\mathord{.}\frac{F}{E}\mathord{.}\frac{\mathrm{d}E}{\mathrm{d}q}\mathord{.}\mathrm{d}q\\
&\quad+\tfrac{1}{2}\mathord{.}\frac{\mathrm{d}E}{\mathrm{d}q}\mathord{.}\mathrm{d}p-\frac{\mathrm{d}F}{\mathrm{d}p}\mathrm{d}p-\tfrac{1}{2}\mathord{.}\frac{\mathrm{d}G}{\mathrm{d}p}\mathrm{d}q
\end{aligned}
\]
which can also be written
\[
\BareRoot{(EG-FF)}\mathord{.}\mathrm{d}\theta=\tfrac{1}{2}\frac{F}{E}\mathord{.}\mathrm{d}E+\tfrac{1}{2}\mathord{.}\frac{\mathrm{d}E}{\mathrm{d}q}\mathord{.}\mathrm{d}p-\frac{\mathrm{d}F}{\mathrm{d}p}\mathord{.}\mathrm{d}p-\tfrac{1}{2}\mathord{.}\frac{\mathrm{d}G}{\mathrm{d}p}\mathord{.}\mathrm{d}q
\]
Furthermore, by means of the equation
\[
\mathrm{cotg}\,\theta=\frac{E}{\BareRoot{(EG-FF)}}\mathord{.}\frac{\mathrm{d}p}{\mathrm{d}q}+\frac{F}{\BareRoot{(EG-FF)}}
\]
we can eliminate the angle \(\theta\) from that equation and thereby derive a second-order differential equation relating \(p\) and \(q\). It would, however, be more complicated and less useful for applications than the preceding one.
\Article{19}
The general formulas that we derived in Articles 11 and 18 for the measure of curvature and the change in direction of a shortest line become much simpler if the quantities \(p,q\) are chosen so that the lines of the first system intersect those of the second at right angles everywhere, that is, so that \(\omega=90^{0}\) or \(F=0\) holds in general. The formula for the measure of curvature then becomes

\SourceLeaf{249}%
\[
\begin{aligned}
4EEGGk&=E\mathord{.}\frac{\mathrm{d}E}{\mathrm{d}q}\mathord{.}\frac{\mathrm{d}G}{\mathrm{d}q}+E(\frac{\mathrm{d}G}{\mathrm{d}p})^2+G\mathord{.}\frac{\mathrm{d}E}{\mathrm{d}p}\mathord{.}\frac{\mathrm{d}G}{\mathrm{d}p}\\
&\quad+G(\frac{\mathrm{d}E}{\mathrm{d}q})^2-2EG(\frac{\mathrm{d}\mathrm{d}E}{\mathrm{d}q^2}+\frac{\mathrm{d}\mathrm{d}G}{\mathrm{d}p^2})
\end{aligned}
\]
and for the variation of the angle \(\theta\)
\[
\BareRoot{EG}\mathord{.}\mathrm{d}\theta=\tfrac{1}{2}\mathord{.}\frac{\mathrm{d}E}{\mathrm{d}q}\mathord{.}\mathrm{d}p-\tfrac{1}{2}\mathord{.}\frac{\mathrm{d}G}{\mathrm{d}p}\mathord{.}\mathrm{d}q
\]
\par\indent Among the various cases in which this orthogonality condition holds, the most important is the one in which all the lines of either system, for example the first, are shortest lines. Here, for a constant value of \(q\), the angle \(\theta\) is \(=0\). The equation just given for the variation of the angle \(\theta\) therefore shows that we must have \(\frac{\mathrm{d}E}{\mathrm{d}q}=0\), or that the coefficient \(E\) must be independent of \(q\). In other words, \(E\) must be either constant or a function of \(p\) alone. The simplest choice for \(p\) is the length of each line of the first system itself, measured from the point where all the lines of the first system meet whenever there is such a point, or from any line of the second system if there is no common intersection. With these conventions it is clear that \(p\) and \(q\) now denote the same quantities that we represented by \(r\) and \(\varphi\) in Articles 15 and 16, and that we now have \(E=1\). The two preceding formulas thus become the following:
\[
\begin{aligned}
4GGk&=(\frac{\mathrm{d}G}{\mathrm{d}p})^2-2G\frac{\mathrm{d}\mathrm{d}G}{\mathrm{d}p^2}\\
\BareRoot{G}\mathord{.}\mathrm{d}\theta&=-\tfrac{1}{2}\mathord{.}\frac{\mathrm{d}G}{\mathrm{d}p}\mathord{.}\mathrm{d}q
\end{aligned}
\]
or, on setting \(\BareRoot{G}=m\),
\[
k=-\frac{1}{m}\mathord{.}\frac{\mathrm{d}\mathrm{d}m}{\mathrm{d}p^2},\qquad\mathrm{d}\theta=-\frac{\mathrm{d}m}{\mathrm{d}p}\mathord{.}\mathrm{d}q
\]
In general, \(m\) will be a function of \(p,q\), and \(m\mathrm{d}q\) will be the expression for the element of any line of the second system. In the special case where all the lines \(p\) start from the same point, we must clearly have, for \(p=0\), \(m=0\). If in this case we also take for \(q\) the angle that the first element of any line of the first system makes with the element of one of these lines chosen arbitrarily, then for an infinitesimal value of \(p\) the element of the line of the second system, which may be regarded as a circle described with radius \(p\), is \(=p\mathrm{d}q\). We therefore have for an infinitesimal value of \(p,m=p\). Consequently, for \(p=0\), both \(m=0\) and \(\frac{\mathrm{d}m}{\mathrm{d}p}=1\) hold.
\Article{20}
Let us stay with the same assumption a little longer. Let \(p\) denote, in general, the length of a shortest line drawn from a fixed point \(A\) to any point on the surface,

\SourceLeaf{250}%
and \(q\) the angle that the first element of this line makes with the first element of a given shortest line issuing from \(A\). Let \(B\) be a fixed point on this line, along which \(q=0\), and let \(C\) be another fixed point on the surface, for which we shall denote the value of \(q\) simply by \(A\). Suppose that the points \(B,C\) are joined by a shortest line. We shall denote the lengths along it measured from \(B\), as in Article 18, in general by \(s\). As there, let \(\theta\) denote the angle that any element \(\mathrm{d}s\) makes with the element \(\mathrm{d}p\). Finally, let \(\theta^{0},\theta^{\prime}\) be the values of the angle \(\theta\) at the points \(B,C\). We thus have a triangle on the curved surface bounded by shortest lines. Its angles at \(B\) and \(C\), which we shall denote simply by those same letters, are respectively what must be added to \(\theta^{0}\) to make \(180^{0}\) and the angle \(\theta^{\prime}\) itself. Anyone examining our analysis will readily see that we understand all the angles to be expressed as numbers instead of in degrees, taking as the unit the angle \(57^{0}\,17^{\prime}\,45^{\prime\prime}\), which corresponds to an arc equal in length to the radius. So, denoting the circumference of the circle by \(2\pi\), we must set
\[
\theta^{0}=\pi-B,\qquad\theta^{\prime}=C
\]
Let us now examine the total curvature of this triangle, which is \(=\int k\mathrm{d}\sigma\), where \(\mathrm{d}\sigma\) denotes an element of the triangle’s surface. Since this element is expressed by \(m\mathrm{d}p\mathord{.}\mathrm{d}q\), we must find the integral \(\int\!\int km\mathrm{d}p\mathord{.}\mathrm{d}q\) over the entire surface of the triangle. Let us begin with integration with respect to \(p\). By \(k=-\frac{1}{m}\mathord{.}\frac{\mathrm{d}\mathrm{d}m}{\mathrm{d}p^2}\), this gives \(\mathrm{d}q\mathord{.}(\mathrm{Const.}-\frac{\mathrm{d}m}{\mathrm{d}p})\) for the total curvature of the area between the lines of the first system corresponding to the values \(q,q+\mathrm{d}q\) of the second variable. Since this curvature must vanish at \(p=0\), the constant introduced by integration must equal the value of \(\frac{\mathrm{d}m}{\mathrm{d}p}\) at \(p=0\), that is, one. We therefore have \(\mathrm{d}q(1-\frac{\mathrm{d}m}{\mathrm{d}p})\), where for \(\frac{\mathrm{d}m}{\mathrm{d}p}\) we must take the value corresponding to the end of this area on the line \(CB\). On this line, however, we have \(\frac{\mathrm{d}m}{\mathrm{d}p}\mathord{.}\mathrm{d}q=-\mathrm{d}\theta\) by the preceding article, so that our expression becomes \(\mathrm{d}q+\mathrm{d}\theta\). Carrying out the second integration from \(q=0\) to \(q=A\), we obtain the total curvature of the triangle \(=A+\theta^{\prime}-\theta^{0}=A+B+C-\pi\).

The total curvature equals the area of the part of the sphere’s surface corresponding to the triangle, with a positive or negative sign according as the curved surface on which the triangle lies is concave-concave or concave-convex. The unit of area is the square whose side is one unit (the radius of the sphere), so that the entire surface area of the sphere is \(=4\pi\). Thus the part of the sphere’s surface

\SourceLeaf{251}%
corresponding to the triangle is to the entire surface of the sphere as \(\pm(A+B+C-\pi)\) is to \(4\pi\). This theorem, which, if we are not mistaken, seems to rank among the most elegant in the theory of curved surfaces, can also be stated as follows:

\textit{The amount by which the sum of the angles of a triangle formed by shortest lines on a concave-concave curved surface exceeds \(180^{0}\), or by which the sum for a triangle formed by shortest lines on a concave-convex curved surface falls short of \(180^{0}\), is measured by the area of the part of the sphere’s surface corresponding to that triangle through the directions of the normals, if the entire surface area is taken to equal 720 degrees.}

More generally, in any polygon with \(n\) sides, each formed by a shortest line, the excess of the angle sum over \(2n-4\) right angles, or its deficit from \(2n-4\) right angles (according to the nature of the curvature of the surface), equals the area of the corresponding polygon on the sphere’s surface, provided the entire surface of the sphere is taken to equal 720 degrees. This follows directly from the preceding theorem by dividing the polygon into triangles.
\Article{21}
Let us restore to the symbols \(p,q,E,F,G,\omega\) the general meanings they had above, and suppose that the nature of the curved surface is also determined in a similar way by two other variables \(p^{\prime},q^{\prime}\), with the general line element expressed by
\[
\BareRoot{(E^{\prime}\mathrm{d}p^{\prime2}+2F^{\prime}\mathrm{d}p^{\prime}\mathord{.}\mathrm{d}q^{\prime}+G^{\prime}\mathrm{d}q^{\prime2})}
\]
Thus definite values of \(p,q\) specifying any point of the surface correspond to definite values of \(p^{\prime},q^{\prime}\). These will therefore be functions of \(p,q\), and we suppose that differentiating them gives
\[
\begin{aligned}
\mathrm{d}p^{\prime}&=\alpha\mathrm{d}p+\varbeta\mathrm{d}q\\
\mathrm{d}q^{\prime}&=\gamma\mathrm{d}p+\delta\mathrm{d}q
\end{aligned}
\]
We now propose to investigate the geometric meaning of these coefficients \(\alpha,\varbeta,\gamma,\delta\).

\textit{Four} systems of lines can now be conceived on the curved surface, in which \(q,p,q^{\prime},p^{\prime}\) are constant, respectively. Suppose we draw through a fixed point, corresponding to the values \(p,q,p^{\prime},q^{\prime}\) of the variables, the four lines belonging to the respective systems. The elements of these lines corresponding to the positive increments

\SourceLeaf{252}%
\(\mathrm{d}p,\mathrm{d}q,\mathrm{d}p^{\prime},\mathrm{d}q^{\prime}\) will be
\[
\BareRoot{E}\mathord{.}\mathrm{d}p,\qquad\BareRoot{G}\mathord{.}\mathrm{d}q,\qquad\BareRoot{E^{\prime}}\mathord{.}\mathrm{d}q^{\prime},\qquad\BareRoot{G^{\prime}}\mathord{.}\mathrm{d}q^{\prime}
\]
We shall denote by \(M,N,M^{\prime},N^{\prime}\) the angles that the directions of these elements make with an arbitrary fixed direction, measuring in the sense in which the second lies with respect to the first, so that \(\sin(N-M)\) is positive. We suppose, as we may, that the fourth lies in the same sense with respect to the third, so that \(\sin(N^{\prime}-M^{\prime})\) is positive as well. With these conventions, consider another point at an infinitesimal distance from the first, with variable values
\[
p+\mathrm{d}p,\quad q+\mathrm{d}q,\quad p^{\prime}+\mathrm{d}p^{\prime},\quad q^{\prime}+\mathrm{d}q^{\prime}
\]
A little attention shows that the following holds in general, independently of the values of the increments \(\mathrm{d}p,\mathrm{d}q,\mathrm{d}p^{\prime},\mathrm{d}q^{\prime}\),
\[
\begin{aligned}
&\BareRoot{E}\mathord{.}\mathrm{d}p\mathord{.}\sin M+\BareRoot{G}\mathord{.}\mathrm{d}q\mathord{.}\sin N\\
&=\BareRoot{E^{\prime}}\mathord{.}\mathrm{d}p^{\prime}\mathord{.}\sin M^{\prime}+\BareRoot{G^{\prime}}\mathord{.}\mathrm{d}q^{\prime}\mathord{.}\sin N^{\prime}
\end{aligned}
\]
since each expression is simply the distance of the new point from the line from which the direction angles are measured. By the notation already introduced above we have \(N-M=\omega\). By analogy we set \(N^{\prime}-M^{\prime}=\omega^{\prime}\), and in addition \(N-M^{\prime}=\psi\). The equation just found can therefore be written in the following form
\[
\begin{aligned}
&\BareRoot{E}\mathord{.}\mathrm{d}p\mathord{.}\sin(M^{\prime}-\omega+\psi)+\BareRoot{G}\mathord{.}\mathrm{d}q\mathord{.}\sin(M^{\prime}+\psi)\\
&=\BareRoot{E^{\prime}}\mathord{.}\mathrm{d}p^{\prime}\mathord{.}\sin M^{\prime}+\BareRoot{G^{\prime}}\mathord{.}\mathrm{d}q^{\prime}\mathord{.}\sin(M^{\prime}+\omega^{\prime})
\end{aligned}
\]
or in this form
\[
\begin{aligned}
&\BareRoot{E}\mathord{.}\mathrm{d}p\mathord{.}\sin(N^{\prime}-\omega-\omega^{\prime}+\psi)+\BareRoot{G}\mathord{.}\mathrm{d}q\mathord{.}\sin(N^{\prime}-\omega^{\prime}+\psi)\\
&=\BareRoot{E^{\prime}}\mathord{.}\mathrm{d}p^{\prime}\mathord{.}\sin(N^{\prime}-\omega^{\prime})+\BareRoot{G^{\prime}}\mathord{.}\mathrm{d}q^{\prime}\mathord{.}\sin N^{\prime}
\end{aligned}
\]

Since the equation clearly must be independent of the initial direction, we may choose that direction at will. Setting \(N^{\prime}=0\) in the second form or \(M^{\prime}=0\) in the first, we obtain the following equations:
\[
\begin{aligned}
\BareRoot{E^{\prime}}\mathord{.}\sin\omega^{\prime}\mathord{.}\mathrm{d}p^{\prime}&=\BareRoot{E}\mathord{.}\sin(\omega+\omega^{\prime}-\psi)\mathord{.}\mathrm{d}p+\BareRoot{G}\mathord{.}\sin(\omega^{\prime}-\psi)\mathord{.}\mathrm{d}q\\
\BareRoot{G^{\prime}}\mathord{.}\sin\omega^{\prime}\mathord{.}\mathrm{d}q^{\prime}&=\BareRoot{E}\mathord{.}\sin(\psi-\omega)\mathord{.}\mathrm{d}p+\BareRoot{G}\mathord{.}\sin\psi\mathord{.}\mathrm{d}q
\end{aligned}
\]
Since these equations must be identical with
\[
\begin{aligned}
\mathrm{d}p^{\prime}&=\alpha\mathrm{d}p+\beta\mathrm{d}q\\
\mathrm{d}q^{\prime}&=\gamma\mathrm{d}p+\delta\mathrm{d}q
\end{aligned}
\]

\SourceLeaf{253}%
they determine the coefficients \(\alpha\mathord{.}\ \beta,\ \gamma\mathord{.}\ \delta\). We have
\[
\begin{aligned}
\alpha&=\BareRoot{\frac{E}{E^{\prime}}}\mathord{.}\frac{\sin(\omega+\omega^{\prime}-\psi)}{\sin\omega^{\prime}},&\quad\beta&=\BareRoot{\frac{G}{E^{\prime}}}\mathord{.}\frac{\sin(\omega^{\prime}-\psi)}{\sin\omega^{\prime}}\\
\gamma&=\BareRoot{\frac{E}{G^{\prime}}}\mathord{.}\frac{\sin(\psi-\omega)}{\sin\omega^{\prime}},&\delta&=\BareRoot{\frac{G}{G^{\prime}}}\mathord{.}\frac{\sin\psi}{\sin\omega^{\prime}}
\end{aligned}
\]
We must add the equations
\[
\begin{aligned}
\cos\omega&=\frac{F}{\BareRoot{EG}},&\cos\omega^{\prime}&=\frac{F^{\prime}}{\BareRoot{E^{\prime}G^{\prime}}},\\
\sin\omega&=\BareRoot{\frac{EG-FF}{EG}},&\sin\omega^{\prime}&=\BareRoot{\frac{E^{\prime}G^{\prime}-F^{\prime}F^{\prime}}{E^{\prime}G^{\prime}}}
\end{aligned}
\]
so that the four equations can also be written as
\[
\begin{aligned}
\alpha\BareRoot{(E^{\prime}G^{\prime}-F^{\prime}F^{\prime})}&=\BareRoot{EG^{\prime}}\mathord{.}\sin(\omega+\omega^{\prime}-\psi)\\
\beta\BareRoot{(E^{\prime}G^{\prime}-F^{\prime}F^{\prime})}&=\BareRoot{GG^{\prime}}\mathord{.}\sin(\omega^{\prime}-\psi)\\
\gamma\BareRoot{(E^{\prime}G^{\prime}-F^{\prime}F^{\prime})}&=\BareRoot{EE^{\prime}}\mathord{.}\sin(\psi-\omega)\\
\delta\BareRoot{(E^{\prime}G^{\prime}-F^{\prime}F^{\prime})}&=\BareRoot{GE^{\prime}}\mathord{.}\sin\psi
\end{aligned}
\]

Since the substitutions \(\mathrm{d}p^{\prime}=\alpha\mathrm{d}p+\varbeta\mathrm{d}q\) and \(\mathrm{d}q^{\prime}=\gamma\mathrm{d}p+\delta\mathrm{d}q\) must transform the trinomial \(E^{\prime}\mathrm{d}p^{\prime2}+2F^{\prime}\mathrm{d}p^{\prime}\mathord{.}\mathrm{d}q^{\prime}+G^{\prime}\mathrm{d}q^{\prime2}\) into \(E\mathrm{d}p^2+2F\mathrm{d}p\mathord{.}\mathrm{d}q+G\mathrm{d}q^2\), we easily obtain
\[
EG-FF=(E^{\prime}G^{\prime}-F^{\prime}F^{\prime})(\alpha\delta-\varbeta\gamma)^2
\]
and since, conversely, the latter trinomial must be transformed back into the former by the substitution
\[
(\alpha\delta-\varbeta\gamma)\mathrm{d}p=\delta\mathrm{d}p^{\prime}-\varbeta\mathrm{d}q^{\prime},\qquad(\alpha\delta-\varbeta\gamma)\mathrm{d}q=-\gamma\mathrm{d}p^{\prime}+\alpha\mathrm{d}q^{\prime}
\]
we find
\[
\begin{aligned}
E\delta\delta-2F\gamma\delta+G\gamma\gamma&=\frac{EG-FF}{E^{\prime}G^{\prime}-F^{\prime}F^{\prime}}\mathord{.}E^{\prime}\\
E\beta\delta-F(\alpha\delta+\beta\gamma)+G\alpha\gamma&=-\frac{EG-FF}{E^{\prime}G^{\prime}-F^{\prime}F^{\prime}}\mathord{.}F^{\prime}\\
E\beta\beta-2F\alpha\beta+G\alpha\alpha&=\frac{EG-FF}{E^{\prime}G^{\prime}-F^{\prime}F^{\prime}}\mathord{.}G^{\prime}
\end{aligned}
\]
\Article{22}
From the general investigation of the preceding article we turn to an application of very wide scope. While \(p\) and \(q\) are still taken in their most general sense, for \(p^{\prime},q^{\prime}\) we take the quantities denoted by \(r,\varphi\) in Article 15. These symbols

\SourceLeaf{254}%
will be used here as well. For any point of the surface, \(r\) is to be its shortest distance from a fixed point, and \(\varphi\) is the angle at that fixed point between the first element of \(r\) and a fixed direction. Thus we have \(E^{\prime}=1\), \(F^{\prime}=0\), \(\omega^{\prime}=90^{0}\). We also set \(\BareRoot{G^{\prime}}=m\), so that any line element \mbox{is \(=\BareRoot{(\mathrm{d}r^2+mm\mathrm{d}\varphi^2)}\)}. The four equations derived in the preceding article for \(\alpha,\beta,\gamma,\delta\) therefore give:
\[
\begin{aligned}
\BareRoot{E}\mathord{.}\cos(\omega-\psi)&=\frac{\mathrm{d}r}{\mathrm{d}p}\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(1)\\
\BareRoot{G}\mathord{.}\cos\psi&=\frac{\mathrm{d}r}{\mathrm{d}q}\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(2)\\
\BareRoot{E}\mathord{.}\sin(\psi-\omega)&=m\mathord{.}\frac{\mathrm{d}\varphi}{\mathrm{d}p}\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(3)\\
\BareRoot{G}\mathord{.}\sin\psi&=m\mathord{.}\frac{\mathrm{d}\varphi}{\mathrm{d}q}\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(4)
\end{aligned}
\]
The last and the next-to-last equations of that article, however, give
\[
\begin{aligned}
EG-FF&=E(\frac{\mathrm{d}r}{\mathrm{d}q})^2-2F\mathord{.}\frac{\mathrm{d}r}{\mathrm{d}p}\mathord{.}\frac{\mathrm{d}r}{\mathrm{d}q}+G(\frac{\mathrm{d}r}{\mathrm{d}p})^2\quad .\ .\ .\ .\ .\ .\quad(5)\\
(E\mathord{.}\frac{\mathrm{d}r}{\mathrm{d}q}-F\mathord{.}\frac{\mathrm{d}r}{\mathrm{d}p})\mathord{.}\frac{\mathrm{d}\varphi}{\mathrm{d}q}&=(F\mathord{.}\frac{\mathrm{d}r}{\mathrm{d}q}-G\mathord{.}\frac{\mathrm{d}r}{\mathrm{d}p})\mathord{.}\frac{\mathrm{d}\varphi}{\mathrm{d}p}\quad .\ .\ .\ .\ .\ .\ .\quad(6)
\end{aligned}
\]

From these equations we must determine \(r,\varphi,\psi\) and, if it seems necessary, \(m\) in terms of \(p\) and \(q\). Integrating equation (5) gives \(r\). Once this has been found, integrating equation (6) gives \(\varphi\), and either equation (1) or (2) gives \(\psi\) itself. Finally, \(m\) is obtained from either equation (3) or (4).

The general integration of equations (5) and (6) must introduce two arbitrary functions. Their meaning is easy to understand if we consider that these equations apply just as well beyond the case considered here, when \(r\) and \(\varphi\) are taken in the more general sense of Article 16. In that case \(r\) is the length of a shortest line drawn normal to a fixed but arbitrarily chosen line, and \(\varphi\) is an arbitrary function of the length of the portion of that line between a variable shortest line and an arbitrarily chosen fixed point. The general solution must therefore embrace all these possibilities, and the arbitrary functions become determinate only once that arbitrarily chosen line and the function of its portions that \(\varphi\) is to represent have been prescribed. In our case we can take an infinitesimal circle centred at the point from which the distances \(r\) are measured, and \(\varphi\) will denote the lengths of the arcs of this circle divided by the radius,

\SourceLeaf{255}%
from which we readily conclude that equations (5) and (6) are entirely sufficient for our case, provided that what they leave undetermined is chosen so that \(r\) and \(\varphi\) agree with the required values at the initial point and at points at an infinitesimal distance from it.

As for the integration of equations (5) and (6) itself, it is known that it can be reduced to the integration of ordinary differential equations. These generally become so intricate that little is gained. By contrast, expansion in series presents no difficulty, and the series are more than sufficient for practical use whenever the portions of the surface in question are small. The formulas given thus offer a rich source for solving many problems of great importance. Here, however, we shall work out just one example to show the nature of the method.
\Article{23}
We shall consider the case in which all lines along which \(p\) is constant are shortest lines that intersect the line given by \(\varphi=0\) at right angles. We can regard the latter as the line of abscissas. Let \(A\) be the point for which \(r=0\), let \(D\) be any point on the line of abscissas, and let \(AD=p\). Let \(B\) be any point on the shortest line normal to \(AD\) at \(D\), and let \(BD=q\). Then \(p\) can be regarded as the abscissa and \(q\) as the ordinate of \(B\). We take the abscissas as positive on the branch of the line of abscissas corresponding to \(\varphi=0\), while we always regard \(r\) as positive. We take the ordinates as positive on the side where \(\varphi\) is measured between 0 and \(180^{0}\).

By the theorem of Article 16 we shall have \(\omega=90^{0}\), \(F=0\). We also have \(G=1\), and we set \(\BareRoot{E}=n\). Thus \(n\) will be a function of \(p,q\). For \(q=0\) it must be \(=1\). Applying the formula given in Article 18 to our case shows that on \textit{any} shortest line we must have \(\mathrm{d}\theta=-\frac{\mathrm{d}n}{\mathrm{d}q}\mathord{.}\mathrm{d}p\), where \(\theta\) denotes the angle between an element of this line and the element of the line along which \(q\) is constant. Now the line of abscissas is itself a shortest line, and along it \(\theta=0\) everywhere. Therefore, for \(q=0\), we must have \(\frac{\mathrm{d}n}{\mathrm{d}q}=0\) everywhere. Hence if we expand \(n\) in a series in ascending powers of \(q\), the series must have the following form
\[
n=1+fqq+gq^3+hq^4+\text{etc.}
\]
where \(f,g,h\) and so on are functions of \(p\). We set

\SourceLeaf{256}%
\[
\begin{aligned}
f&=f^{0}+f^{\prime}p+f^{\prime\prime}pp+\text{etc.}\\
g&=g^{0}+g^{\prime}p+g^{\prime\prime}pp+\text{etc.}\\
h&=h^{0}+h^{\prime}p+h^{\prime\prime}pp+\text{etc.}
\end{aligned}
\]
and so on, or
\[
\begin{aligned}
n=1+f^{0}qq&+f^{\prime}pqq+f^{\prime\prime}ppqq+\text{etc.}\\
&+g^{0}q^3+g^{\prime}pq^3+\text{etc.}\\
&\phantom{+g^{0}q^3}+h^{0}q^4+\text{etc. etc.}
\end{aligned}
\]
\Article{24}
In our case the equations of Article 22 give
\[
\begin{gathered}
n\sin\psi=\frac{\mathrm{d}r}{\mathrm{d}p},\quad\cos\psi=\frac{\mathrm{d}r}{\mathrm{d}q},\quad-n\cos\psi=m\mathord{.}\frac{\mathrm{d}\varphi}{\mathrm{d}p},\quad\sin\psi=m\mathord{.}\frac{\mathrm{d}\varphi}{\mathrm{d}q}\\
nn=nn(\frac{\mathrm{d}r}{\mathrm{d}q})^2+(\frac{\mathrm{d}r}{\mathrm{d}p})^2,\quad nn\mathord{.}\frac{\mathrm{d}r}{\mathrm{d}q}\mathord{.}\frac{\mathrm{d}\varphi}{\mathrm{d}q}+\frac{\mathrm{d}r}{\mathrm{d}p}\mathord{.}\frac{\mathrm{d}\varphi}{\mathrm{d}p}=0
\end{gathered}
\]
With the help of these equations, the fifth and sixth of which are already contained in the others, we can expand \(r,\varphi,\psi,m\) or any functions of these quantities in series. We present here those especially worthy of attention.

Since for infinitesimal values of \(p,q\) we must have \(rr=pp+qq\), the series for \(rr\) begins with the terms \(pp+qq\). We obtain the terms of higher order by the method of undetermined coefficients\footnote{We considered it unnecessary to set down the calculation here. It can be shortened somewhat by a few devices.} with the help of the equation
\[
(\tfrac{1}{n}\mathord{.}\frac{\mathrm{d}rr}{\mathrm{d}p})^2+(\frac{\mathrm{d}rr}{\mathrm{d}q})^2=4rr
\]
which gives
\[
\begin{aligned}
\relax[1]\quad rr={}&pp+\tfrac{2}{3}f^{0}ppqq+\tfrac{1}{2}f^{\prime}p^3qq+(\tfrac{2}{5}f^{\prime\prime}-\tfrac{4}{45}f^{0}f^{0})p^4qq\quad\text{etc.}\\
&+qq+\tfrac{1}{2}g^{0}ppq^3+\tfrac{2}{5}g^{\prime}p^3q^3\\
&+(\tfrac{2}{5}h^{0}-\tfrac{7}{45}f^{0}f^{0})ppq^4
\end{aligned}
\]

Next, from the formula \(r\sin\psi=\frac{1}{2n}\mathord{.}\frac{\mathrm{d}rr}{\mathrm{d}p}\), we have
\[
\begin{aligned}
\relax[2]\quad r\sin\psi={}&p-\tfrac{1}{3}f^{0}pqq-\tfrac{1}{4}f^{\prime}ppqq-(\tfrac{1}{5}f^{\prime\prime}+\tfrac{8}{45}f^{0}f^{0})p^3qq\quad\text{etc.}\\
&-\tfrac{1}{2}g^{0}pq^3-\tfrac{2}{5}g^{\prime}ppq^3\\
&-(\tfrac{3}{5}h^{0}-\tfrac{8}{45}f^{0}f^{0})pq^4
\end{aligned}
\]

\SourceLeaf{257}%
and from the formula \(r\cos\psi=\tfrac{1}{2}\mathord{.}\frac{\mathrm{d}rr}{\mathrm{d}q}\) we have
\[
\begin{aligned}
\relax[3]\quad r\cos\psi={}&q+\tfrac{2}{3}f^{0}ppq+\tfrac{1}{2}f^{\prime}p^3q+(\tfrac{2}{5}f^{\prime\prime}-\tfrac{4}{45}f^{0}f^{0})p^4q\quad\text{etc.}\\
&+\tfrac{3}{4}g^{0}ppqq+\tfrac{3}{5}g^{\prime}p^3qq\\
&+(\tfrac{4}{5}h^{0}-\tfrac{14}{45}f^{0}f^{0})ppq^3
\end{aligned}
\]
This also determines the angle \(\psi\). Likewise, to compute the angle \(\varphi\) it is more convenient to expand \(r\cos\varphi\) and \(r\sin\varphi\) in series, using the partial differential equations
\[
\begin{aligned}
\frac{\mathrm{d}\mathord{.}r\cos\varphi}{\mathrm{d}p}&=n\cos\varphi\mathord{.}\sin\psi-r\sin\varphi\mathord{.}\frac{\mathrm{d}\varphi}{\mathrm{d}p}\\
\frac{\mathrm{d}\mathord{.}r\cos\varphi}{\mathrm{d}q}&=\cos\varphi\mathord{.}\cos\psi-r\sin\varphi\mathord{.}\frac{\mathrm{d}\varphi}{\mathrm{d}q}\\
\frac{\mathrm{d}\mathord{.}r\sin\varphi}{\mathrm{d}p}&=n\sin\varphi\mathord{.}\sin\psi+r\cos\varphi\mathord{.}\frac{\mathrm{d}\varphi}{\mathrm{d}p}\\
\frac{\mathrm{d}\mathord{.}r\sin\varphi}{\mathrm{d}q}&=\sin\varphi\mathord{.}\cos\psi+r\cos\varphi\mathord{.}\frac{\mathrm{d}\varphi}{\mathrm{d}q}\\
n\cos\psi\mathord{.}\frac{\mathrm{d}\varphi}{\mathrm{d}q}+\sin\psi\mathord{.}\frac{\mathrm{d}\varphi}{\mathrm{d}p}&=0
\end{aligned}
\]
which, when combined, give
\[
\begin{aligned}
\frac{r\sin\psi}{n}\mathord{.}\frac{\mathrm{d}\mathord{.}r\cos\varphi}{\mathrm{d}p}+r\cos\psi\mathord{.}\frac{\mathrm{d}\mathord{.}r\cos\varphi}{\mathrm{d}q}&=r\cos\varphi\\
\frac{r\sin\psi}{n}\mathord{.}\frac{\mathrm{d}\mathord{.}r\sin\varphi}{\mathrm{d}p}+r\cos\psi\mathord{.}\frac{\mathrm{d}\mathord{.}r\sin\varphi}{\mathrm{d}q}&=r\sin\varphi
\end{aligned}
\]
From these we can easily derive the series for \(r\cos\varphi,r\sin\varphi\), whose first terms must clearly be \(p\) and \(q\), respectively. We obtain
\[
\begin{aligned}
\relax[4]\quad r\cos\varphi={}&p+\tfrac{2}{3}f^{0}pqq+\tfrac{5}{12}f^{\prime}ppqq+(\tfrac{3}{10}f^{\prime\prime}-\tfrac{8}{45}f^{0}f^{0})p^3qq\quad\text{etc.}\\
&+\tfrac{1}{2}g^{0}pq^3+\tfrac{7}{20}g^{\prime}ppq^3\\
&+(\tfrac{2}{5}h^{0}-\tfrac{7}{45}f^{0}f^{0})pq^4
\end{aligned}
\]
\[
\begin{aligned}
\relax[5]\quad r\sin\varphi={}&q-\tfrac{1}{3}f^{0}ppq-\tfrac{1}{6}f^{\prime}p^3q-(\tfrac{1}{10}f^{\prime\prime}-\tfrac{7}{90}f^{0}f^{0})p^4q\quad\text{etc.}\\
&-\tfrac{1}{4}g^{0}ppqq-\tfrac{3}{20}g^{\prime}p^3qq\\
&-(\tfrac{1}{5}h^{0}+\tfrac{13}{90}f^{0}f^{0})ppq^3
\end{aligned}
\]
By combining equations [2], [3], [4], [5] we could derive a series for \(rr\cos(\psi+\varphi)\), then divide by series [1] to obtain a series for \(\cos(\psi+\varphi)\), and from that pass to a series for the angle \(\psi+\varphi\) itself. The same series, however, is obtained more elegantly

\SourceLeaf{258}%
as follows. Differentiating the first and second of the equations given at the beginning of this article, we obtain
\[
\sin\psi\mathord{.}\frac{\mathrm{d}n}{\mathrm{d}q}+n\cos\psi\mathord{.}\frac{\mathrm{d}\psi}{\mathrm{d}q}+\sin\psi\mathord{.}\frac{\mathrm{d}\psi}{\mathrm{d}p}=0
\]
which, combined with
\[
n\cos\psi\mathord{.}\frac{\mathrm{d}\varphi}{\mathrm{d}q}+\sin\psi\mathord{.}\frac{\mathrm{d}\varphi}{\mathrm{d}p}=0
\]
gives
\[
\frac{r\sin\psi}{n}\mathord{.}\frac{\mathrm{d}n}{\mathrm{d}q}+\frac{r\sin\psi}{n}\mathord{.}\frac{\mathrm{d}(\psi+\varphi)}{\mathrm{d}p}+r\cos\psi\mathord{.}\frac{\mathrm{d}(\psi+\varphi)}{\mathrm{d}q}=0
\]
From this equation we can easily obtain the series for \(\psi+\varphi\) by the method of undetermined coefficients, bearing in mind that its first term must be \(\tfrac{1}{2}\pi\) when the radius is taken as the unit and \(2\pi\) denotes the circumference of the circle,
\[
\begin{aligned}
\relax[6]\quad\psi+\varphi={}&\tfrac{1}{2}\pi-f^{0}pq-\tfrac{2}{3}f^{\prime}ppq-(\tfrac{1}{2}f^{\prime\prime}-\tfrac{1}{6}f^{0}f^{0})p^3q\quad\text{etc.}\\
&-g^{0}pqq-\tfrac{3}{4}g^{\prime}ppqq\\
&-(h^{0}-\tfrac{1}{3}f^{0}f^{0})pq^3
\end{aligned}
\]

It seems worth expanding the area of triangle \(ABD\) in a series as well. For this expansion we use the following condition, which is easily derived from fairly evident geometric considerations and in which \(S\) denotes the area sought:
\[
\frac{r\sin\psi}{n}\mathord{.}\frac{\mathrm{d}S}{\mathrm{d}p}+r\cos\psi\mathord{.}\frac{\mathrm{d}S}{\mathrm{d}q}=\frac{r\sin\psi}{n}\mathord{.}\int n\,\mathrm{d}q
\]
with the integration starting at \(q=0\). We then obtain by the method of undetermined coefficients
\[
\begin{aligned}
\relax[7]\quad S={}&\tfrac{1}{2}pq-\tfrac{1}{12}f^{0}p^3q-\tfrac{1}{20}f^{\prime}p^4q-(\tfrac{1}{30}f^{\prime\prime}-\tfrac{1}{60}f^{0}f^{0})p^5q\quad\text{etc.}\\
&-\tfrac{1}{12}f^{0}pq^3-\tfrac{3}{40}g^{0}p^3qq-\tfrac{1}{20}g^{\prime}p^4qq\\
&-\tfrac{7}{120}f^{\prime}ppq^3-(\tfrac{1}{15}h^{0}+\tfrac{2}{45}f^{\prime\prime}+\tfrac{1}{60}f^{0}f^{0})p^3q^3\\
&-\tfrac{1}{10}g^{0}pq^4-\tfrac{3}{40}g^{\prime}ppq^4\\
&-(\tfrac{1}{10}h^{0}-\tfrac{1}{30}f^{0}f^{0})pq^5
\end{aligned}
\]
\Article{25}
The formulas of the preceding article concern a right triangle formed by shortest lines. We now proceed to the general case. Let \(C\) be another point on the same shortest line

\SourceLeaf{259}%
\(DB\). For this point, \(p\) remains the same, and the symbols \(q^{\prime},r^{\prime},\varphi^{\prime},\psi^{\prime},S^{\prime}\) have the meanings that \(q,r,\varphi,\psi,S\) have for the point \(B\). This gives a triangle with vertices \(A,B,C\). We denote its angles by \(A,B,C\), the sides opposite those angles by \(a,b,c\), and the area by \(\sigma\). We represent the measure of curvature at \(A,B,C\) by \(\alpha,\varbeta,\gamma\), respectively. If we assume, as we may, that \(p,q,q-q^{\prime}\) are positive, we have
\[
\begin{gathered}
A=\varphi-\varphi^{\prime},\quad B=\psi,\quad C=\pi-\psi^{\prime},\\
a=q-q^{\prime},\quad b=r^{\prime},\quad c=r,\quad\sigma=S-S^{\prime}
\end{gathered}
\]

First we shall express the area \(\sigma\) as a series. Replacing each quantity in [7] that refers to \(B\) by its counterpart for \(C\) gives the formula for \(S^{\prime}\). From this we obtain, up to quantities of the sixth order
\[
\begin{aligned}
\sigma=\tfrac{1}{2}p(q-q^{\prime})\{&1-\tfrac{1}{6}f^{0}(pp+qq+qq^{\prime}+q^{\prime}q^{\prime})\\
&-\tfrac{1}{60}f^{\prime}p(6pp+7qq+7qq^{\prime}+7q^{\prime}q^{\prime})\\
&-\tfrac{1}{20}g^{0}(q+q^{\prime})(3pp+4qq+4qq^{\prime}+4q^{\prime}q^{\prime})\}
\end{aligned}
\]
With the help of series [2], namely
\[
c\sin B=p(1-\tfrac{1}{3}f^{0}qq-\tfrac{1}{4}f^{\prime}pqq-\tfrac{1}{2}g^{0}q^3-\text{etc.})
\]
this formula takes the following form
\[
\begin{aligned}
\sigma=\tfrac{1}{2}ac\sin B\{&1-\tfrac{1}{6}f^{0}(pp-qq+qq^{\prime}+q^{\prime}q^{\prime})\\
&-\tfrac{1}{60}f^{\prime}p(6pp-8qq+7qq^{\prime}+7q^{\prime}q^{\prime})\\
&-\tfrac{1}{20}g^{0}(3ppq+3ppq^{\prime}-6q^3+4qqq^{\prime}+4qq^{\prime}q^{\prime}+4q^{\prime3})\}
\end{aligned}
\]

The measure of curvature at any point of the surface becomes (by Article 19, in which \(m,p,q\) stood for what we now denote by \(n,q,p\))
\[
\begin{aligned}
&=-\frac{1}{n}\mathord{.}\frac{\mathrm{d}\mathrm{d}n}{\mathrm{d}q^2}=-\frac{2f+6gq+12hqq+\text{etc.}}{1+fqq+\text{etc.}}\\
&=-2f-6gq-(12h-2ff)qq-\text{etc.}
\end{aligned}
\]
This gives, when \(p,q\) refer to the point \(B\),
\[
\varbeta=-2f^{0}-2f^{\prime}p-6g^{0}q-2f^{\prime\prime}pp-6g^{\prime}pq-(12h^{0}-2f^{0}f^{0})qq-\text{etc.}
\]
and also
\[
\begin{aligned}
\gamma&=-2f^{0}-2f^{\prime}p-6g^{0}q^{\prime}-2f^{\prime\prime}pp-6g^{\prime}pq^{\prime}-(12h^{0}-2f^{0}f^{0})q^{\prime}q^{\prime}-\text{etc.}\\
\alpha&=-2f^{0}
\end{aligned}
\]

\SourceLeaf{260}%
Substituting these measures of curvature into the series for \(\sigma\) gives the following expression, accurate through orders below the sixth:
\[
\begin{aligned}
\sigma=\tfrac{1}{2}ac\sin B\{&1+\tfrac{1}{120}\alpha(4pp-2qq+3qq^{\prime}+3q^{\prime}q^{\prime})\\
&+\tfrac{1}{120}\beta(3pp-6qq+6qq^{\prime}+3q^{\prime}q^{\prime})\\
&+\tfrac{1}{120}\gamma(3pp-2qq+qq^{\prime}+4q^{\prime}q^{\prime})\}
\end{aligned}
\]
The precision is unchanged if we substitute for \(p,q,q^{\prime}\) the quantities \(c\sin B,c\cos B,c\cos B-a\). We then obtain
\[
\begin{aligned}
\relax[8]\quad\sigma=\tfrac{1}{2}ac\sin B\{&1+\tfrac{1}{120}\alpha(3aa+4cc-9ac\cos B)\\
&+\tfrac{1}{120}\beta(3aa+3cc-12ac\cos B)\\
&+\tfrac{1}{120}\gamma(4aa+3cc-9ac\cos B)\}
\end{aligned}
\]
Since every term referring to the line \(AD\) drawn normal to \(BC\) has disappeared from this equation, we may also permute the points \(A,B,C\) and their corresponding quantities. Thus, with the same precision, we have
\[
\begin{aligned}
\relax[9]\quad\sigma=\tfrac{1}{2}bc\sin A\{&1+\tfrac{1}{120}\alpha(3bb+3cc-12bc\cos A)\\
&+\tfrac{1}{120}\beta(3bb+4cc-9bc\cos A)\\
&+\tfrac{1}{120}\gamma(4bb+3cc-9bc\cos A)\}
\end{aligned}
\]
\[
\begin{aligned}
\relax[10]\quad\sigma=\tfrac{1}{2}ab\sin C\{&1+\tfrac{1}{120}\alpha(3aa+4bb-9ab\cos C)\\
&+\tfrac{1}{120}\beta(4aa+3bb-9ab\cos C)\\
&+\tfrac{1}{120}\gamma(3aa+3bb-12ab\cos C)\}
\end{aligned}
\]
\Article{26}
It is very useful to consider a plane rectilinear triangle with sides equal to \(a,b,c\). We shall denote its angles by \(A^*,B^*,C^*\). They differ from the angles of the triangle on the curved surface, namely \(A,B,C\), by quantities of the second order, and it is worth expanding these differences precisely. The calculations are more tedious than difficult, so it is enough to set down their main steps.

In formulas [1], [4], [5], replacing the quantities associated with \(B\) by their counterparts for \(C\) gives us formulas for \(r^{\prime}r^{\prime},r^{\prime}\cos\varphi^{\prime},r^{\prime}\sin\varphi^{\prime}\). Then expanding \(rr+r^{\prime}r^{\prime}-(q-q^{\prime})^2-2r\cos\varphi\mathord{.}r^{\prime}\cos\varphi^{\prime}-2r\sin\varphi\mathord{.}r^{\prime}\sin\varphi^{\prime}\), which takes the form \(=bb+cc-aa-2bc\cos A=2bc(\cos A^*-\cos A)\), and combining that expansion with the expansion

\SourceLeaf{261}%
of \(r\sin\varphi\mathord{.}r^{\prime}\cos\varphi^{\prime}-r\cos\varphi\mathord{.}r^{\prime}\sin\varphi^{\prime}\), which takes the form \(=bc\sin A\), gives the following formula
\[
\begin{aligned}
\cos A^*-\cos A=-(q-q^{\prime})p\sin A\{&\tfrac{1}{3}f^{0}+\tfrac{1}{6}f^{\prime}p+\tfrac{1}{4}g^{0}(q+q^{\prime})\\
&+(\tfrac{1}{10}f^{\prime\prime}-\tfrac{1}{45}f^{0}f^{0})pp+\tfrac{3}{20}g^{\prime}p(q+q^{\prime})\\
&+(\tfrac{1}{5}h^{0}-\tfrac{7}{90}f^{0}f^{0})(qq+qq^{\prime}+q^{\prime}q^{\prime})+\text{etc.}\}
\end{aligned}
\]
From this we further obtain, up to quantities of the fifth order,
\[
\begin{aligned}
A^*-A=-(q-q^{\prime})p\{&\tfrac{1}{3}f^{0}+\tfrac{1}{6}f^{\prime}p+\tfrac{1}{4}g^{0}(q+q^{\prime})+\tfrac{1}{10}f^{\prime\prime}pp\\
&+\tfrac{3}{20}g^{\prime}p(q+q^{\prime})+\tfrac{1}{5}h^{0}(qq+qq^{\prime}+q^{\prime}q^{\prime})\\
&-\tfrac{1}{90}f^{0}f^{0}(7pp+7qq+12qq^{\prime}+7q^{\prime}q^{\prime})\}
\end{aligned}
\]
Combining this formula with the relation
\[
2\sigma=ap(1-\tfrac{1}{6}f^{0}(pp+qq+qq^{\prime}+q^{\prime}q^{\prime}-\text{etc.}))
\]
and with the values of the quantities \(\alpha,\varbeta,\gamma\) given in the preceding article, we obtain, up to quantities of the fifth order,
\[
\begin{aligned}
\relax[11]\quad A^*=A-\sigma\{&\tfrac{1}{6}\alpha+\tfrac{1}{12}\varbeta+\tfrac{1}{12}\gamma+\tfrac{2}{15}f^{\prime\prime}pp+\tfrac{1}{5}g^{\prime}p(q+q^{\prime})\\
&+\tfrac{1}{5}h^{0}(3qq-2qq^{\prime}+3q^{\prime}q^{\prime})\\
&+\tfrac{1}{90}f^{0}f^{0}(4pp-11qq+14qq^{\prime}-11q^{\prime}q^{\prime})\}
\end{aligned}
\]
By exactly analogous operations we find
\[
\begin{aligned}
\relax[12]\quad B^*=B-\sigma\{&\tfrac{1}{12}\alpha+\tfrac{1}{6}\varbeta+\tfrac{1}{12}\gamma+\tfrac{1}{10}f^{\prime\prime}pp+\tfrac{1}{10}g^{\prime}p(2q+q^{\prime})\\
&+\tfrac{1}{5}h^{0}(4qq-4qq^{\prime}+3q^{\prime}q^{\prime})\\
&-\tfrac{1}{90}f^{0}f^{0}(2pp+8qq-8qq^{\prime}+11q^{\prime}q^{\prime})\}
\end{aligned}
\]
\[
\begin{aligned}
\relax[13]\quad C^*=C-\sigma\{&\tfrac{1}{12}\alpha+\tfrac{1}{12}\varbeta+\tfrac{1}{6}\gamma+\tfrac{1}{10}f^{\prime\prime}pp+\tfrac{1}{10}g^{\prime}p(q+2q^{\prime})\\
&+\tfrac{1}{5}h^{0}(3qq-4qq^{\prime}+4q^{\prime}q^{\prime})\\
&-\tfrac{1}{90}f^{0}f^{0}(2pp+11qq-8qq^{\prime}+8q^{\prime}q^{\prime})\}
\end{aligned}
\]
Since the sum \(A^*+B^*+C^*\) equals two right angles, we also deduce the excess of the sum \(A+B+C\) over two right angles, namely
\[
\begin{aligned}
\relax[14]\quad A+B+C=\pi+\sigma\{&\tfrac{1}{3}\alpha+\tfrac{1}{3}\varbeta+\tfrac{1}{3}\gamma+\tfrac{1}{3}f^{\prime\prime}pp+\tfrac{1}{2}g^{\prime}p(q+q^{\prime})\\
&+(2h^{0}-\tfrac{1}{3}f^{0}f^{0})(qq-qq^{\prime}+q^{\prime}q^{\prime})\}
\end{aligned}
\]
Formula [6] could also have served as the basis for this last equation.

\SourceLeaf{262}
\Article{27}
\indent If the curved surface is a sphere of radius \(=R\), we have
\[
\begin{gathered}
\alpha=\varbeta=\gamma=-2f^{0}=\frac{1}{RR};\quad f^{\prime\prime}=0,\quad g^{\prime}=0,\\
6h^{0}-f^{0}f^{0}=0\quad\text{or}\quad k^{0}=\frac{1}{24R^4}
\end{gathered}
\]
Formula [14] then becomes
\[
A+B+C=\pi+\frac{\sigma}{RR}
\]
This holds exactly, whereas formulas 11—13 give
\[
\begin{aligned}
A^*&=A-\frac{\sigma}{3RR}-\frac{\sigma}{180R^4}(2pp-qq+4qq^{\prime}-q^{\prime}q^{\prime})\\
B^*&=B-\frac{\sigma}{3RR}+\frac{\sigma}{180R^4}(pp-2qq+2qq^{\prime}+q^{\prime}q^{\prime})\\
C^*&=C-\frac{\sigma}{3RR}+\frac{\sigma}{180R^4}(pp+qq+2qq^{\prime}-2q^{\prime}q^{\prime})
\end{aligned}
\]
or, with the same precision,
\[
\begin{aligned}
A^*&=A-\frac{\sigma}{3RR}-\frac{\sigma}{180R^4}(bb+cc-2aa)\\
B^*&=B-\frac{\sigma}{3RR}-\frac{\sigma}{180R^4}(aa+cc-2bb)\\
C^*&=C-\frac{\sigma}{3RR}-\frac{\sigma}{180R^4}(aa+bb-2cc)
\end{aligned}
\]
If quantities of the fourth order are neglected, this yields the familiar theorem first proposed by the distinguished \textsc{Legendre}.

\Article{28}
\indent When the terms of the fourth order are dropped, our general formulas become very simple. They are
\[
\begin{aligned}
A^*&=A-\tfrac{1}{12}\sigma(2\alpha+\varbeta+\gamma)\\
B^*&=B-\tfrac{1}{12}\sigma(\alpha+2\varbeta+\gamma)\\
C^*&=C-\tfrac{1}{12}\sigma(\alpha+\varbeta+2\gamma)
\end{aligned}
\]
Different corrections must therefore be applied to the angles \(A,B,C\) on a non-spherical surface so that the sines of the resulting angles are proportional to their opposite sides. In general, the differences between the corrections will be of the third order. If the surface differs little from a sphere, these differences will be of a higher order. Even in the largest triangles on the Earth’s surface whose angles can actually be measured, the difference can always be regarded as

\SourceLeaf{263}%
too small to detect. For example, in the largest triangle we measured in previous years, the one between Hohenhagen, Brocken and Inselsberg, the sum of the angles had an excess \(=14^{\prime\prime}85348\). The calculation gave the following corrections to the angles.
\begin{center}
\begin{tabular}{ll}
Hohenhagen \(.\ .\ .\ .\ .\)&\(-4^{\prime\prime}95113\)\\
Brocken \(.\ .\ .\ .\ .\ .\)&\(-4{,}95104\)\\
Inselsberg\(.\ .\ .\ .\ .\ .\)&\(-4{,}95131\)
\end{tabular}
\end{center}
\Article{29}
\indent To conclude, we shall also compare the area of a triangle on a curved surface with that of a rectilinear triangle whose sides are \(a,b,c\). We denote the latter area by \(\sigma^*\) \(=\tfrac{1}{2}bc\sin A^*=\tfrac{1}{2}ac\sin B^*=\tfrac{1}{2}ab\sin C^*\)

Up to quantities of the fourth order, we have
\[
\sin A^*=\sin A-\tfrac{1}{12}\sigma\cos A\mathord{.}(2\alpha+\beta+\gamma)
\]
or, to the same accuracy,
\[
\sin A=\sin A^*\mathord{.}(1+\tfrac{1}{24}bc\cos A\mathord{.}(2\alpha+\beta+\gamma))
\]
Substituting this value in formula [9] gives, up to quantities of the sixth order,
\[
\begin{aligned}
\sigma=\tfrac{1}{2}bc\sin A^*\mathord{.}\{1&+\tfrac{1}{120}\alpha(3bb+3cc-2bc\cos A)\\
&+\tfrac{1}{120}\beta(3bb+4cc-4bc\cos A)\\
&+\tfrac{1}{120}\gamma(4bb+3cc-4bc\cos A)\}
\end{aligned}
\]
or, to the same accuracy,
\[
\begin{aligned}
\sigma=\sigma^*\{1&+\tfrac{1}{120}\alpha(aa+2bb+2cc)+\tfrac{1}{120}\beta(2aa+bb+2cc)\\
&+\tfrac{1}{120}\gamma(2aa+2bb+cc)\}
\end{aligned}
\]
For a spherical surface this formula takes the form
\[
\sigma=\sigma^*(1+\tfrac{1}{24}\alpha(aa+bb+cc))
\]
It is easy to verify that the following formula can be used in its place with the same precision
\[
\sigma=\sigma^*\BareRoot{\frac{\sin A\mathord{.}\sin B\mathord{.}\sin C}{\sin A^*\mathord{.}\sin B^*\mathord{.}\sin C^*}}
\]
If the same formula is applied to triangles on a curved surface that is not spherical, the error will generally be of the fifth order. It will be too small to detect in any triangle of the kind that can be measured on the Earth’s surface.
\par\medskip\centerline{\rule{.75in}{.3pt}}

\clearpage
\SourceLeaf{264}
\thispagestyle{empty}
\pdfbookmark[0]{Investigations into Topics in Higher Geodesy. First Memoir}{en-geodaesie1}\hypertarget{en-geodaesie1}{}\zlabel{en-geodaesie1}
\vspace*{.3in}
\begin{center}
{\large INVESTIGATIONS}\par\bigskip
INTO\par\bigskip
{\Large TOPICS IN HIGHER GEODESY}\par\vspace{25pt}
FIRST MEMOIR\par\vspace{35pt}
BY\par\vspace{35pt}
{\large CARL FRIEDRICH GAUSS}\par\vspace{35pt}
{\small PRESENTED TO THE ROYAL SOCIETY ON 23 OCTOBER 1843.}
\end{center}
\vfill
\begin{center}
\rule{.8\linewidth}{.3pt}\par\smallskip
Abhandlungen der Königl. Gesellschaft der Wissenschaften zu Göttingen. Vol. II.\par
Göttingen 1844.\par\smallskip
\rule{.8\linewidth}{.3pt}
\end{center}
\par\bigskip\begingroup\fontsize{9}{11}\selectfont\raggedright\noindent The first higher-geodesy memoir is translated from the German in \textit{Werke}, Band IV. Its appended tables are reproduced from the same edition. The opening of the \href{https://doi.org/10.3931/e-rara-2860}{ETH-Bibliothek copy of the separate 1844 printing} was consulted in OCR. Related terminology was compared with \href{https://arxiv.org/abs/math/0409578}{Erhard Scholz} (2004), \href{https://doi.org/10.12902/zfv-0387-2022}{Miljenko Lapaine} (2022), and \href{https://en.wikisource.org/w/index.php?oldid=12858814}{J. W. L. Glaisher's entry on mathematical tables} (1911).\par\endgroup
\clearpage

\SourceLeaf{266}
\fancyhead[L]{\small INVESTIGATIONS INTO TOPICS IN HIGHER GEODESY}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{en-geodaesie1-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\begin{center}
INVESTIGATIONS\par\bigskip
INTO\par\bigskip
{\large TOPICS IN HIGHER GEODESY.}\par\medskip
\rule{.65in}{.3pt}
\end{center}
\noindent\hspace*{\parindent}The trigonometric surveys that extended over the whole Kingdom of Hanover, carried out partly by me and partly under my direction, followed methods that differ from those usually employed. This concerns the way the measurements were made and, still more, their subsequent mathematical treatment and the way the results were obtained from them. I had originally intended, once the measurements were entirely finished, to set them out in a separate work together with every procedure I had used. For reasons I need not go into here, I have so far been unable to carry out that plan. I am therefore choosing to publish what is distinctive about my theoretical work in a series of memoirs. I am all the more willing to take this course because it leaves me free to develop in detail a number of investigations that are of interest in their own right and closely related to the others, even where I made no direct use of them in my surveys. This applies especially to most of the present first memoir.

\SourceLeaf{267}
\Article{1}
\indent For the problem of
\begin{quote}
mapping the parts of a given surface onto another given surface so that, down to the smallest parts, the image is similar to the original
\end{quote}
\noindent I gave a general solution in 1822, which Conference Councillor \textsc{Schumacher} had printed in issue 3 of the Astronomische Abhandlungen. When this problem is applied to higher geodesy, for which it provides an especially fruitful resource, a need arises for a distinct name for mappings that satisfy the stated condition. I shall therefore call them \textit{conformal} mappings or transfers, giving this otherwise vague adjective a sharply defined mathematical meaning.

In the work cited, the general solution, which contains an arbitrary function, is also applied to several \textit{particular} surfaces. The last example treated there concerns the conformal mapping of the surface of an ellipsoid of revolution onto a spherical surface. It also gives [Art. 13] a choice of the arbitrary function that can be put to very practical use in higher geodesy. That application was only briefly indicated there, with a fuller development left for later. In this memoir, however, I shall develop a slightly modified method for conformally mapping the ellipsoidal surface onto the sphere, much better suited to geodetic applications than \textit{that} particular solution. I shall also include everything required to use it in this way.

\Article{2}
\indent Applying the general solution of the problem to the ellipsoidal and spherical surfaces gives formula (1) below, which covers all conformal mappings from one surface to the other.
\[
T+i\log\operatorname{cotg}\tfrac{1}{2}U=f(t+i\log\{\operatorname{cotg}\tfrac{1}{2}w\mathord{.}(\tfrac{1-e\cos w}{1+e\cos w})^{\frac{1}{2}e}\})
\]

The symbols have the following meanings.

\SourceLeaf{268}
\begin{list}{}{\setlength{\leftmargin}{1.5em}\setlength{\itemindent}{-1.5em}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}}
\item \(e\) is the eccentricity of the ellipse that generates the ellipsoidal surface by revolving about its minor axis.
\item \(t\) and \(90^{0}-w\) are the longitude and latitude of an arbitrary point on this surface. Thus \(w\) is the angle between the normal to the surface at this point and the minor axis.
\item \(T\) and \(90^{0}-U\) are the longitude and latitude of the corresponding point on the spherical surface.
\item \(i\) is the imaginary unit \(\BareRoot{-1}\).
\item \(f\) is the symbol for a function that can be chosen arbitrarily.
\end{list}
\noindent The logarithms are always natural.\par
\noindent We shall denote the scale factor by \(m\). It is defined so that each line element on the ellipsoidal surface stands to the corresponding element on the spherical surface as 1 to \(m\). The ratio has a definite value at each point of either surface and can vary from point to point.

The simplest solution is obtained by taking the arbitrary function to be equal to its argument, setting
\[
f\upsilon=\upsilon
\]
This is indeed the most suitable mapping if the \textit{entire} surface of the ellipsoid is to be mapped onto the spherical surface. In geodetic calculations, where only a relatively small part of the Earth’s surface is ever considered, it is much more advantageous, as already noted there, to add a constant imaginary part to the function, setting
\[
f\upsilon=\upsilon-i\log k
\]
The radius of the sphere and the constant \(k\) can then be chosen so that the scale factor \(m\) \(=1\) on the middle parallel and differs scarcely at all from 1 within a few degrees to the north and south. The convenience of using the mapping in geodetic calculations depends chiefly on how little this factor varies within the area mapped. The deviation from 1 is of the second order with respect to

\SourceLeaf{269}%
the distance from the middle parallel and also contains the flattening, or the square of \(e\), as a factor.

This advantage can be increased considerably by choosing a slightly different form of the arbitrary function that is almost as convenient for computation. Introducing a second constant \(\alpha\), we set
\[
f\upsilon=\alpha\upsilon-i\log k
\]
By choosing the two constants suitably, we can then make the deviation of the scale factor \(m\) from 1 a quantity of the third order in the distance from the middle parallel, apart from the factor \(ee\), which remains present.

\Article{3}
\indent With this choice of the function \(f\), formula 1 gives the following.
\[
T=\alpha t \quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(2)
\]
\[
\operatorname{tang}\tfrac{1}{2}U=k\operatorname{tang}\tfrac{1}{2}w^\alpha(\tfrac{1+e\cos w}{1-e\cos w})^{\frac{1}{2}\alpha e} \quad .\ .\ .\ .\ .\ .\ .\ .\ .\quad(3)
\]
For \(m\), the principles developed in the paper already mentioned several times readily give the expression
\[
m=\frac{\alpha A\sin U\BareRoot{(1-ee\cos w^2)}}{a\sin w} \quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(4)
\]
where \(a\) denotes the semimajor axis of the ellipsoid and \(A\) the radius of the sphere.

Differentiating equation 3 written in logarithmic form gives
\[
\frac{\mathrm{d}U}{\sin U}=\frac{\alpha\mathrm{d}w}{\sin w}-\frac{\alpha ee\sin w\mathrm{d}w}{1-ee\cos w^2}
\]
or
\[
\frac{\mathrm{d}U}{\mathrm{d}w}=\frac{\alpha(1-ee)\sin U}{(1-ee\cos w^2)\sin w} \quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(5)
\]
Likewise, differentiating equation 4 gives
\[
\begin{aligned}
\mathrm{d}\log m&=\operatorname{cotg}U\mathrm{d}U-\operatorname{cotg}w\mathrm{d}w+\frac{ee\cos w\mathord{.}\sin w\mathrm{d}w}{1-ee\cos w^2}\\
&=\operatorname{cotg}U\mathrm{d}U-\frac{(1-ee)\cos w\mathrm{d}w}{(1-ee\cos w^2)\sin w}
\end{aligned}
\]

\SourceLeaf{270}%
Consequently, using 5 to eliminate either \(\mathrm{d}U\) or \(\mathrm{d}w\), we have
\[
\frac{\mathrm{d}\log m}{\mathrm{d}w}=\frac{(1-ee)(\alpha\cos U-\cos w)}{(1-ee\cos w^2)\sin w} \quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(6)
\]
\[
\frac{\mathrm{d}\log m}{\mathrm{d}U}=\operatorname{cotg}U-\frac{\cos w}{\alpha\sin U}=\frac{\alpha\cos U-\cos w}{\alpha\sin U} \quad .\ .\ .\ .\ .\ .\ .\quad(7)
\]

Differentiating equation 7 once more gives
\[
\begin{aligned}
\frac{\mathrm{dd}\log m}{\mathrm{d}U^2}&=-\frac{1}{\sin U^2}+\frac{\cos U\cos w}{\alpha\sin U^2}+\frac{\sin w}{\alpha\sin U}\mathord{.}\frac{\mathrm{d}w}{\mathrm{d}U}\\
&=-\frac{1}{\sin U^2}+\frac{\cos U\cos w}{\alpha\sin U^2}+\frac{(1-ee\cos w^2)\sin w^2}{\alpha\alpha(1-ee)\sin U^2} \quad .\ .\ .\ .\ .\ .\quad(8)
\end{aligned}
\]

Suppose that \(m\) is to equal unity at a specified latitude (standard latitude) and to differ from 1 at other latitudes only by quantities of the third order, with the differences in latitude treated as quantities of the first order. Let \(P\) denote the standard latitude on the ellipsoid and \(Q\) the corresponding latitude on the sphere. Then for \(w=90^{0}-P\), \(U=90^{0}-Q\), equations 4, 7 and 8 require the following.
\[
A=\frac{a\cos P}{\alpha\cos Q\BareRoot{(1-ee\sin P^2)}} \quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(9)
\]
\[
\alpha\sin Q=\sin P \quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(10)
\]
\[
0=1-\frac{\sin P\sin Q}{\alpha}-\frac{(1-ee\sin P^2)\cos P^2}{\alpha\alpha(1-ee)}
\]
Or, substituting in the last equation the value of \(\sin Q\) from 10, we obtain
\[
\alpha\alpha=1+\frac{ee\cos P^4}{1-ee} \quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(11)
\]

This equation thus gives \(\alpha\) once a particular value of \(P\) has been chosen. Equation 10 can then be used to determine \(Q\), and equation 9 to determine \(A\). Finally, \(k\) is obtained by substituting \(w=90^{0}-P\), \(U=90^{0}-Q\) into the general equation 3, giving
\[
k=\frac{\operatorname{tang}(45^{0}+\frac{1}{2}P)^\alpha}{\operatorname{tang}(45^{0}+\frac{1}{2}Q)}\mathord{.}(\tfrac{1-e\sin P}{1+e\sin P})^{\frac{1}{2}\alpha e} \quad .\ .\ .\ .\ .\ .\ .\ .\quad(12)
\]

\Article{4}
\indent One will want to calculate the constants \(A,\alpha,k\) and the standard latitude on the sphere \(Q\) from \(P\) and \(e\) with particular care and precision, since all these quantities are to be regarded as the basis for

\SourceLeaf{271}%
applications within a given zone. Some rearrangements that help with this calculation therefore deserve a place here. A rearrangement is in any event \textit{necessary} if we take the standard latitude on the sphere in place of the one on the ellipsoid, that is, if we start from a given value of \(Q\) and calculate the other quantities from it.

If we introduce three auxiliary angles \(\varphi,\zeta,\eta\) by setting
\[
\sin\varphi=e \quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(13)
\]
\[
\operatorname{tang}\zeta=\operatorname{tang}\varphi\cos P^2 \quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(14)
\]
\[
\operatorname{tang}\eta=\sin\zeta\operatorname{tang}P \quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(15)
\]
we obtain
\[
\alpha=\frac{1}{\cos\zeta} \quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(16)
\]
\[
\sin Q=\cos\zeta\sin P \quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(17)
\]
\[
\cos\eta\cos Q=\cos P \quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(18)
\]
\[
\sin\eta=\operatorname{tang}\zeta\operatorname{tang}Q \quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(19)
\]
\[
\operatorname{tang}\tfrac{1}{2}(P-Q)=\operatorname{tang}\tfrac{1}{2}\zeta\mathord{.}\operatorname{tang}\tfrac{1}{2}\eta \quad .\ .\ .\ .\ .\ .\ .\ .\ .\quad(20)
\]
\[
\sin(2\zeta-\varphi)=e\cos2Q \quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(21)
\]

Equation 18 follows easily by combining 15 and 17. Then 19 follows by combining 15, 17 and 18, 20 from 17, 18 and 19, and finally 21 from 14 and 17.

The calculation is most precise when we use formulas 14, 15 and 20, with \(P\) given, to determine \(\zeta,\eta,Q\) in that order. When \(Q\) is given, we use equations 21, 19 and 20 to obtain \(\zeta,\eta,P\). One or more of the remaining equations may then be used as a check. If we introduce a fourth auxiliary angle \(\theta\) by the formula
\[
\sin\theta=e\sin P \quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(22)
\]
we obtain
\[
\cos\varphi=\cos\zeta\cos\eta\cos\theta \quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(23)
\]
and formulas 9 and 12 take the following forms.
\[
A=\frac{a\cos P}{\alpha\cos\theta\cos Q}=\frac{a\cos\eta}{\alpha\cos\theta}=\frac{a\cos\varphi}{\cos\theta^2}=\frac{a\cos\varphi}{1-ee\sin P^2}
\]
\[
k=\frac{\operatorname{tang}(45^{0}+\frac{1}{2}P)^\alpha}{\operatorname{tang}(45^{0}+\frac{1}{2}Q)\operatorname{tang}(45^{0}+\frac{1}{2}\theta)^{\alpha e}}
\]

\SourceLeaf{272}
\Article{5}
\indent I accompany the instructions in this whole memoir with a numerical example worked out with the greatest precision. For others who wish to use the method presented here to process their measurements, it can serve either as a model for computing the necessary auxiliary tables or directly as an aid for a large part of the temperate zone. In most cases, however, \textit{much} less precision will suffice.

I choose \(52^{0}\ 40^{\prime}\) as the standard latitude, roughly the middle parallel of the Kingdom of Hanover. In some respects it is more advantageous to choose a round number for the standard latitude on the sphere than for that on the ellipsoid, so I set
\[
Q=52^{0}\ 40^{\prime}\ 0^{\prime\prime}
\]
\indent I carry out the calculation using the latest dimensions of the Earth that \textsc{Bessel} derived from arc measurements (Astronomische Nachrichten, vol. 19, p. 116). Taking the toise as the unit gives
\[
\begin{aligned}
\log a&=6{,}5148235337\\
\log\cos\varphi&=9{,}9985458202
\end{aligned}
\]
With the help of ten-digit logarithms we obtain
\[
\begin{aligned}
\varphi&=4^{0}\ 41^{\prime}\ 9^{\prime\prime}98262\\
\log e&=8{,}9122052079\\
\zeta&=1^{0}\ 43^{\prime}\ 26^{\prime\prime}80402\\
\eta&=2\quad15\quad42\ 34083\\
P&=52\quad42\quad2{,}53251\\
\log\alpha&=0{,}0001966553\\
\theta&=3^{0}\ 43^{\prime}\ 34^{\prime\prime}24669\\
\log\frac{1}{k}&=0{,}0016708804\\
\log A&=6{,}5152074703
\end{aligned}
\]
Taking the French legal metre as the unit gives
\[
\log A=6{,}8050274003
\]

\SourceLeaf{273}%
\noindent If, however, we took the ten-millionth part of the Earth’s quadrant itself as the unit, on the basis of the dimensions given above, we would have
\[
\log A=6{,}8049902365
\]
\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. 6}{en-geodaesie1-art-6}\centerline{\textbf{6}}\nobreak\smallskip
\indent The latitude on the sphere can readily be calculated from the latitude on the ellipsoid by formula 3 if the calculation is required in only a few cases. For more extensive applications, however, it will be advantageous to use a series. The necessary formulas for developing it follow.

I denote an arbitrary latitude on the ellipsoid, or an arbitrary value of \(90^{0}-w\), by \(P+p\), and the corresponding latitude on the sphere, or the value of \(90^{0}-U\), by \(Q+q\). By \textsc{Taylor}'s theorem we have
\[
q=\frac{\mathrm{d}U}{\mathrm{d}w}\mathord{.}p-\frac{1}{2}\mathord{.}\frac{\mathrm{dd}U}{\mathrm{d}w^2}\mathord{.}pp+\frac{1}{6}\mathord{.}\frac{\mathrm{d}^3U}{\mathrm{d}w^3}\mathord{.}p^3-\frac{1}{24}\mathord{.}\frac{\mathrm{d}^4U}{\mathrm{d}w^4}\mathord{.}p^4+\text{and so on}
\]
where the derivatives are to be replaced by the particular values corresponding to \(p=0\), or to \(w=90^{0}-P\), \(U=90^{0}-Q\). Developing the derivatives successively in their general form gives
\[
\frac{\mathrm{d}U}{\mathrm{d}w}=\frac{\alpha(1-ee)\sin U}{(1-ee\cos w^2)\sin w}
\]
\[
\begin{aligned}
\frac{\mathrm{dd}U}{\mathrm{d}w^2}={}&\frac{\alpha(1-ee)\sin U}{(1-ee\cos w^2)^2\sin w^2}\\
&\quad\{\alpha(1-ee)\cos U-\cos w+ee(\cos w^3-2\cos w\sin w^2)\}
\end{aligned}
\]
\[
\begin{aligned}
\frac{\mathrm{d}^3U}{\mathrm{d}w^3}={}&\frac{\alpha(1-ee)\sin U}{(1-ee\cos w^2)^3\sin w^3}\{\alpha\alpha(1-ee)^2(\cos U^2-\sin U^2)\\
&-3\alpha(1-ee)\cos U(\cos w-ee(\cos w^3-2\cos w\sin w^2))\\
&+2\cos w^2+\sin w^2-ee(4\cos w^4-2\sin w^4)\\
&+e^4(2\cos w^6-\cos w^4\sin w^2+6\cos w^2\sin w^4)\}
\end{aligned}
\]
I have also worked out the next two derivatives, whose general forms I omit here to save space.

Substituting \(w=90^{0}-P\), \(U=90^{0}-Q\) then gives the following, provided that at the same time
\par\noindent in place of \(\alpha\sin Q\) we substitute the value \(\sin P\) (by equation 10), and
\par\noindent in place of \(\alpha\cos Q\) the value \(\frac{\cos P}{\cos\zeta\cos\eta}=\frac{\cos\theta\cos P}{\cos\varphi}\) (by equations 18, 16, 23),
\par\noindent and write \(\cos P=c\), \(\sin P=s\) for short.

\SourceLeaf{274}
\[
\begin{aligned}
\frac{\mathrm{d}U}{\mathrm{d}w}&=\frac{\cos\varphi}{\cos\theta}\\
\frac{\mathrm{dd}U}{\mathrm{d}w^2}&=-\frac{3ee\cos\varphi}{\cos\theta^3}\mathord{.}cs\\
\frac{\mathrm{d}^3U}{\mathrm{d}w^3}&=\frac{ee\cos\varphi}{\cos\theta^5}(3cc-3ss+ee(12ccss+3s^4))
\end{aligned}
\]
\[
\frac{\mathrm{d}^4U}{\mathrm{d}w^4}=\frac{ee\cos\varphi}{\cos\theta^7}\mathord{.}cs(16-ee(49cc-13ss)-e^4(56ccss+29s^4))
\]
\[
\begin{aligned}
\frac{\mathrm{d}^5U}{\mathrm{d}w^5}={}&\frac{ee\cos\varphi}{\cos\theta^9}(-16cc+12ss+ee(49c^4-378ccss+9s^4)\\
&+e^4(628c^4ss+174ccs^4-54s^6)+e^6(268c^4s^4+220ccs^6+33s^8))
\end{aligned}
\]
\indent In this expansion of \(q\) in a series in \(p\), it is tacitly assumed that both quantities are expressed in parts of the arc equal in length to the radius. If, however, \(q\) is to be in seconds and \(p\) in degrees, the first term of the series must be multiplied by \(3600\), the second by \(\tfrac{3600\pi}{180}=20\pi\), the third by \(3600(\tfrac{\pi}{180})^2=\tfrac{1}{9}\pi\pi\), and so on. With this assumption, applying the formulas to our example gives the following numerical values. I write them in a form that avoids lengthy decimal fractions.
\[
\begin{aligned}
q={}&359556^{\prime\prime}69447\mathord{.}\frac{p}{100}\\
&+3041{,}386524\mathord{.}(\frac{p}{100})^2\\
&-946{,}260563\mathord{.}(\frac{p}{100})^3\\
&-4135{,}396057\mathord{.}(\frac{p}{100})^4\\
&+227{,}04342\mathord{.}(\frac{p}{100})^5
\end{aligned}
\]
Since \(p\) is to amount to only a few units in applications, this series always converges very quickly. To confirm the accuracy of these numbers, I carried out the calculation for \(p=-6\) and for \(p=+6\), that is, for
\[
\begin{aligned}
P+p&=46^{0}\ 42^{\prime}\ 2^{\prime\prime}53251\quad\text{and for}\\
P+p&=58\quad42\quad2{,}53251
\end{aligned}
\]
using both the series and the finite formula 3. The series gives

\SourceLeaf{275}
\[
\begin{aligned}
Q+q&=46^{0}\ 40^{\prime}\ 37^{\prime\prime}69794\\
Q+q&=58\quad39\quad44{,}09285
\end{aligned}
\]
while the finite formula gives
\[
\begin{aligned}
Q+q&=46^{0}\ 40^{\prime}\ 37^{\prime\prime}69794\\
Q+q&=58\quad39\quad44{,}09283
\end{aligned}
\]
so the results agree as closely as ten-digit logarithms allow.

\Article{7}
\indent Similarly, the logarithm of \(m\) can be expanded in a series whose first terms are as follows.
\[
\begin{aligned}
\log m={}&-\frac{\sin2\varphi^2}{6\cos\theta^4}\mathord{.}csp^3-\frac{\sin2\varphi^2}{24\cos\theta^6}(cc+11eess)p^4\\
&+\frac{\sin2\varphi^2}{120\cos\theta^8}\mathord{.}\frac{s}{c}(2cc-3ss-ee(40c^4-20ccss-6s^4)\\
&\qquad-e^4ss(104c^4+22ccss+3s^4))p^5
\end{aligned}
\]
I have also worked out the next term (by a different method), though only as far as the principal part of its coefficient, which is of order \(ee\). I obtained
\[
+\frac{\sin2\varphi^2}{720\cos\theta^{10}}\mathord{.}\frac{1}{cc}(2c^4-18ccss-15s^4)p^6
\]
\indent The logarithm expressed by this series is the hyperbolic logarithm, and \(p\) is understood, as above, to be expressed in parts of the radius. If the Briggsian logarithm is wanted, with \(p\) denoting degrees, the modulus must be included as a factor and \(\tfrac{\pi p}{180}\) written in place of \(p\). In this form our example gives
\[
\begin{aligned}
\log m={}&-0{,}0049612433(\frac{p}{100})^3\\
&-0{,}0017329876(\frac{p}{100})^4\\
&-0{,}002393772(\frac{p}{100})^5\\
&-0{,}0124746(\frac{p}{100})^6
\end{aligned}
\]

\SourceLeaf{276}%
\noindent Applying this series to the individual cases considered above gives
\[
\begin{aligned}
\text{for}\quad p&=-6,\quad\log m=+0{,}000001050448\\
\text{for}\quad p&=+6,\quad\log m=-0{,}000001096531
\end{aligned}
\]
The finite formula 4, which can also be written as
\[
\begin{aligned}
m&=\frac{\alpha A\cos(Q+q)\BareRoot{(1-ee\sin(P+p)^2)}}{a\cos(P+p)}\\
&=\frac{\cos\eta\cos(Q+q)\BareRoot{(1-ee\sin(P+p)^2)}}{\cos\theta\cos(P+p)}
\end{aligned}
\]
gives exactly the same result apart from the tenth digit when calculated with ten-digit logarithms.
\Article{8}
\indent For the inverse problem, in which \(q\) is given and \(p\) is sought, expansion in a series is even more important, since in this case the finite formula 3 could lead to the result only indirectly. \textsc{Taylor}'s theorem gives
\[
p=\frac{\mathrm{d}w}{\mathrm{d}U}\mathord{.}q-\frac{\mathrm{dd}w}{2\mathrm{d}U^2}\mathord{.}qq+\frac{\mathrm{d}^3w}{6\mathrm{d}U^3}\mathord{.}q^3-\text{and so on}
\]
where the derivatives are to be replaced by the particular values corresponding to \(q=0\) or to \(U=90^{0}-Q\), \(w=90^{0}-P\). The general values of the first three derivatives are given by the following expressions.
\[
\frac{\mathrm{d}w}{\mathrm{d}U}=\frac{(1-ee\cos w^2)\sin w}{\alpha(1-ee)\sin U}
\]
\[
\begin{aligned}
\frac{\mathrm{dd}w}{\mathrm{d}U^2}={}&\frac{(1-ee\cos w^2)\sin w}{\alpha\alpha(1-ee)^2\sin U^2}\\
&\quad(\alpha(1-ee)\cos U-\cos w+ee\cos w(\cos w^2-2\sin w^2))
\end{aligned}
\]
\[
\begin{aligned}
\frac{\mathrm{d}^3w}{\mathrm{d}U^3}={}&\frac{(1-ee\cos w^2)\sin w}{\alpha^3(1-ee)^3\sin U^3}\{\alpha\alpha(1-ee)^2(\cos U^2+2\sin U^2)\\
&-3\alpha(1-ee)\cos U\cos w(1-ee(\cos w^2-2\sin w^2))\\
&+\cos w^2-\sin w^2-ee(2\cos w^4-12\cos w^2\sin w^2+2\sin w^4)\\
&+e^4(\cos w^6-11\cos w^4\sin w^2+6\cos w^2\sin w^4)\}
\end{aligned}
\]
\indent I omit the next two coefficients, which I have also worked out in full, to save space, since they are only intermediate quantities used to obtain the final results. The final results are obtained after the %

\SourceLeaf{277}%
substitution of \(90^{0}-P\), \(90^{0}-Q\) for \(w,U\), and after applying the transformation given in Article 6 to \(\alpha\cos U\) and \(\alpha\sin U\), while writing \(c,s\) in place of \(\cos P,\sin P\) for short. This gives
\[
\begin{aligned}
p={}&\frac{\cos\theta}{\cos\varphi}\mathord{.}q\\
&-\frac{3ee}{2\cos\varphi^2}\mathord{.}csqq\\
&+\frac{ee}{2\cos\varphi^3\cos\theta}\{-cc+ss+ee(5ccss-s^4)\}q^3\\
&+\frac{ee}{24\cos\varphi^4\cos\theta^2}cs\{16+ee(41cc-77ss)-e^4(101ccss-61s^4)\}q^4
\end{aligned}
\]
\[
\begin{aligned}
&+\frac{ee}{120\cos\varphi^5\cos\theta^3}\{16cc-12ss+ee(41c^4-522ccss+81s^4)\\
&\quad-e^4(538c^4ss-1536ccs^4+126s^6)+e^6(857c^4s^4-1030ccs^6+57s^8)\}q^5\\
&+\text{and so on}
\end{aligned}
\]
\indent The numerical values for our example follow in a form similar to that above, with \(p\) expressed in seconds and \(q\) in degrees.
\[
\begin{aligned}
p={}&360443^{\prime\prime}852122(\frac{q}{100})\\
&-3052{,}649780(\frac{q}{100})^2\\
&+1002{,}642506(\frac{q}{100})^3\\
&+4119{,}589282(\frac{q}{100})^4\\
&-431{,}181623(\frac{q}{100})^5\quad\text{and so on}
\end{aligned}
\]
\Article{9}
\indent Similarly, the hyperbolic logarithm of \(m\) is expanded as the following series in successive powers of \(q\). The coefficient of \(q^6\) was derived by a different method, with the derivation limited to its principal part.
\[
\begin{aligned}
\log m={}&-\frac{2ee}{3\cos\varphi\cos\theta}\mathord{.}csq^3\\
&-\frac{ee}{6\cos\varphi^2\cos\theta^2}\mathord{.}cc(1-7eess)q^4\\
&+\frac{ee}{30\cos\varphi^3\cos\theta^3}\mathord{.}\frac{s}{c}\{2cc-3ss+ee(20c^4-10ccss+6s^4)\\
&\qquad-e^4(59c^4ss-8ccs^4+3s^6)\}q^5\\
&+\frac{ee}{180\cos\varphi^4\cos\theta^4}\mathord{.}\frac{1}{cc}(2c^4-18ccss-15s^4)q^6
\end{aligned}
\]

\SourceLeaf{278}
\par\indent The numerical values in our example (for the Briggsian logarithm, with \(q\) expressed in degrees) are
\[
\begin{aligned}
\log m={}&-0{,}0049796163\ 94(\frac{q}{100})^3\\
&-0{,}0016150307\ 6(\frac{q}{100})^4\\
&-0{,}0023973954(\frac{q}{100})^5\\
&-0{,}0125671(\frac{q}{100})^6
\end{aligned}
\]
\Article{10}
\indent In an extensive survey, where very many points must be transferred from the spheroid to the sphere or in the opposite direction, it will be preferable to compute an extensive table once and for all, instead of going back to the formulas each time. Such a table will be easier to use if its argument is the latitude on the sphere, \(Q+q\), instead of the latitude on the spheroid, since the passage from the former to the latter is required much more often than the reverse. Anyone experienced in computation will scarcely need to be told that constructing such a table requires calculating only a moderate number of entries directly. From these, the rest can be determined with the same precision and very little effort by a suitable interpolation method. The series given in Articles 8 and 9 will therefore be used for this purpose. This is precisely why it is advantageous to avoid choosing a round number for \(P\) and to choose one for \(Q\).

I append such a table at the end of this memoir. It is based on the standard value \(Q=52^{0} 40^{\prime}\) (as in the example considered so far) and runs through twelve degrees, from \(46^{0} 40^{\prime}\) to \(58^{0} 40^{\prime}\), covering every value of the argument \(Q+q\) at one-minute intervals. It gives the corresponding value of \(P+p\) to five decimal places of a second, and the Briggsian logarithm of \(m\) to ten places, in units of the tenth decimal place. It also gives the value of \(-\tfrac{\mathrm{d}m}{2m\mathrm{d}q}\), expressed in seconds. The use of this last column will be explained below. I have given the table to so many decimal places so that it will suffice even for the most precise calculation of a trigonometric survey, namely for a

\SourceLeaf{279}%
calculation carried out with ten-digit logarithms. Anyone using this table to compute measurements within this zone may omit some of the last decimal places as they wish if lower precision is sufficient (as it usually is). Whatever form is used to present the \textit{results} of a measurement, consistency requires presenting them with a precision that matches that of the measurements themselves. The figures in the results should always allow the observed quantities to be recovered with the same precision as when they were measured. Thus, if only longitudes and latitudes are chosen for this purpose, even trigonometric measurements of moderate precision would hardly be done justice if the results were given only to the precision with which longitudes and latitudes can be determined astronomically. This would give a false measure of the quality of the work and would often deprive us of its most decisive checks.

\Article{11}
\indent The conformal mapping considered here, from the surface of the ellipsoid to that of the sphere, can be used in more than one way to compute trigonometric measurements. This memoir discusses only its direct use. Other, derived ways of using it for the same purpose are reserved for a second memoir.

The direct use was already sketched in its essentials in the work cited above. A system of triangles formed on the surface of the ellipsoid by shortest lines, or geodesics, is represented on the surface of the sphere by a system of triangles whose angles are exactly equal to the corresponding angles on the spheroid. The sides, unless they are meridian arcs, differ in strict terms from arcs of great circles, but the differences are so small that in most cases the sides may be treated as coinciding with those arcs. At least, where the highest accuracy is required, the deviation can readily be calculated with all the necessary precision, always provided that

\SourceLeaf{280}
\begin{list}{}{\leftmargin=2em\rightmargin=0pt\itemindent=0pt\itemsep=0pt\parsep=0pt}
\item first, the triangles are not too far from the standard parallel, and
\item second, they are small in the sense that their sides are short compared with an entire quadrant of the Earth, as is always the case with triangles that can actually be measured.
\end{list}
\Needspace{8\baselineskip}
\noindent\hspace*{\parindent}The triangle sides mapped onto the sphere fit great-circle arcs even more closely in the conformal representation considered above than in the one proposed in the work just cited. At a distance of \(2\tfrac{1}{2}\) degrees from the standard parallel, that earlier representation [according to Art. 13] gave a linear enlargement of \(\tfrac{1}{530000}\), whereas the new method would give a change of only \(\tfrac{1}{5800000}\).

We may therefore first transfer one side of a triangle properly to the surface of the sphere, then use the angles to calculate the whole system just as if it lay on that surface itself, with the modification just indicated if necessary. We can then find the latitudes and longitudes of all the points and pass from these to the latitudes and longitudes on the ellipsoid by means of the formulas given above, or rather, for the latitudes, by means of an auxiliary table such as the one appended here.

\Article{12}
\indent It remains to develop a way of determining how far a geodesic mapped onto the sphere deviates from the great-circle arc between the same endpoints. This also lets us judge in each case whether the deviation needs to be taken into account. There is more than one way to treat this problem. For the present purpose, where the correction can only ever be very small, the following method seems the most suitable.

Let \(L\) be the geodesic in question on the ellipsoid, considered with no fixed limit to its extent, \(M\) its conformal image on the sphere, \(F\) and \(G\) the endpoints of a particular portion of \(M\), and \(N\) a great circle through those two points. Determine each point on \(N\) by its distance \(x\) from an origin chosen arbitrarily on \(N\), and each point on \(M\) by its perpendicular distance \(y\) from \(N\) and by the coordinate of the foot of that perpendicular,

\SourceLeaf{281}%
\(x\). These coordinates are understood to be expressed in parts of the radius. They must therefore still be multiplied by \(A\) if they are wanted as lengths, or by \(206265^{\prime\prime}\) if they are wanted in angular measure.

An element of \(M\) is expressed by
\[
\BareRoot{(\cos y^2\mathrm{d}x^2+\mathrm{d}y^2)}
\]
or by \(\frac{\cos y}{\cos\psi}\mathord{.}\mathrm{d}x\) if we set
\[
\frac{\mathrm{d}y}{\cos y\mathrm{d}x}=\operatorname{tang}\psi
\]
so that \(\psi\) denotes the inclination of the element to the parallel to \(N\). To fix the picture, one may imagine the \(x\) increasing from right to left and the \(y\) from bottom to top. This determines the direction of positive \(\psi\).

The scale ratio for mapping the ellipsoid onto the sphere, denoted as above by \(m\), may here be regarded as a function of \(x\) and \(y\). The length of the element of \(L\) corresponding to that element of \(M\) will be
\[
=\frac{A\cos y}{m\cos\psi}\mathord{.}\mathrm{d}x
\]
and if, for brevity, we set
\[
\begin{aligned}
\log\operatorname{tang}(45^{0}+\tfrac{1}{2}y)&=u\\
\frac{\cos y}{m}&=n
\end{aligned}
\]
then \(n\) too will be a function of \(x\) and \(y\), or, equivalently, of \(x\) and \(u\). We then have
\[
\operatorname{tang}\psi=\frac{\mathrm{d}u}{\mathrm{d}x}
\]
and the element of \(L\)
\[
=\frac{An}{\cos\psi}\mathord{.}\mathrm{d}x
\]
\indent The nature of the line \(M\) is thus determined by the condition that, between any prescribed limits, the integral \(\int\frac{n}{\cos\psi}\mathrm{d}x\) or
\[
\int n\BareRoot{(1+\frac{\mathrm{d}u^2}{\mathrm{d}x^2})}\mathrm{d}x
\]

\SourceLeaf{282}%
is to be a minimum. The rules of the calculus of variations give the equation
\[
\frac{\mathrm{d}n}{\mathrm{d}u}\mathord{.}\BareRoot{(1+\frac{\mathrm{d}u^2}{\mathrm{d}x^2})}\mathrm{d}x=\mathrm{d}\frac{\frac{n\mathrm{d}u}{\mathrm{d}x}}{\BareRoot{(1+\frac{\mathrm{d}u^2}{\mathrm{d}x^2})}}
\]
or
\[
\frac{\mathrm{d}n}{\mathrm{d}u}\mathord{.}\frac{\mathrm{d}x}{\cos\psi}=\mathrm{d}\mathord{.}n\sin\psi
\]
Here \(\tfrac{\mathrm{d}n}{\mathrm{d}u}\) denotes the partial derivative. This formula is exact and holds in general. For our purpose, however, only the portion between \(F\) and \(G\) of the curve \(M\) comes into consideration. At all its points, \(u\) and \(\psi\) can have only very small values. We may therefore write \(1\) in place of \(\cos\psi\) and \(\operatorname{tang}\psi\) in place of \(\sin\psi\), and hence set
\[
\frac{\mathrm{d}n}{\mathrm{d}u}\mathord{.}\mathrm{d}x=\mathrm{d}\mathord{.}n\operatorname{tang}\psi
\]
or
\[
n\operatorname{tang}\psi=\int\frac{\mathrm{d}n}{\mathrm{d}u}\mathrm{d}x+\text{Const.}
\]
At the same time we may use in this formula, in place of the values that \(n\) and \(\tfrac{\mathrm{d}n}{\mathrm{d}u}\) have on the line \(M\), those at the corresponding points of the line \(N\) (for \(u=0\) or \(y=0\)), which thus agree with the values of \(\tfrac{1}{m}\) and \(-\tfrac{\mathrm{d}m}{mm\mathrm{d}u}=-\tfrac{\mathrm{d}m}{mm\mathrm{d}y}\).

To make the further developments easier, count the abscissas from the point \(F\), or set \(x=0\) at that point and at \(G\) set \(x=h\). I further set \(\tfrac{\mathrm{d}m}{m\mathrm{d}y}=l\). In general this is a function of \(x\) and \(y\), but here we consider only its value on the line \(N\) or for \(y=0\), and so as a function of \(x\) alone. Finally, let \(\psi^{0},m^{0},l^{0}\) be the particular values of \(\psi,m,l\) at \(F\), and \(\psi^{\prime},m^{\prime},l^{\prime}\) those at \(G\). The formula above then becomes
\[
\operatorname{tang}\psi=\frac{m\operatorname{tang}\psi^{0}}{m^{0}}-m\int\frac{l}{m}\mathrm{d}x
\]
where integration starts at \(x=0\). Suppose now that \(l\) and \(m\) are expanded in the following series in successive powers of \(x\)

\SourceLeaf{283}%
\[
\begin{aligned}
l&=l^{0}+\lambda x+\lambda^{\prime}xx+\text{etc.}\\
m&=m^{0}(1+\mu x+\mu^{\prime}xx+\text{etc.})
\end{aligned}
\]
Then the calculation gives
\[
\begin{aligned}
\operatorname{tang}\psi={}&(1+\mu x+\mu^{\prime}xx+\text{etc.})\operatorname{tang}\psi^{0}\\
&-l^{0}x-\tfrac{1}{2}(\lambda+l^{0}\mu)xx\\
&-(\tfrac{1}{3}\lambda^{\prime}+\tfrac{1}{6}\lambda\mu-\tfrac{1}{6}l^{0}\mu\mu+\tfrac{2}{3}l^{0}\mu^{\prime})x^3-\text{etc.}
\end{aligned}
\]
and from this, since \(u=\int\operatorname{tang}\psi\mathord{.}\mathrm{d}x\),
\[
\begin{aligned}
u={}&(x+\tfrac{1}{2}\mu xx+\tfrac{1}{3}\mu^{\prime}x^3+\text{etc.})\operatorname{tang}\psi^{0}\\
&-\tfrac{1}{2}l^{0}xx-\tfrac{1}{6}(\lambda+l^{0}\mu)x^3\\
&-(\tfrac{1}{12}\lambda^{\prime}+\tfrac{1}{24}\lambda\mu-\tfrac{1}{24}l^{0}\mu\mu+\tfrac{1}{6}l^{0}\mu^{\prime})x^4-\text{etc.}
\end{aligned}
\]
where no constant need be added, because at \(x=0\) we also have \(u=0\). Since at \(x=h\) we likewise have \(u=0\), it follows from this equation that
\[
\operatorname{tang}\psi^{0}=\tfrac{1}{2}l^{0}h+(\tfrac{1}{6}\lambda-\tfrac{1}{12}l^{0}\mu)hh+(\tfrac{1}{12}\lambda^{\prime}-\tfrac{1}{24}\lambda\mu)h^3+\text{etc.}
\]
Now take the equation for \(\psi\) and substitute for \(x\) the value \(h\), and for \(\operatorname{tang}\psi^{0}\) the value just found. This gives
\[
\begin{aligned}
\operatorname{tang}\psi^{\prime}={}&-\tfrac{1}{2}l^{0}h-(\tfrac{1}{3}\lambda+\tfrac{1}{12}l^{0}\mu)hh\\
&-(\tfrac{1}{4}\lambda^{\prime}+\tfrac{1}{24}\lambda\mu-\tfrac{1}{12}l^{0}\mu\mu+\tfrac{1}{6}l^{0}\mu^{\prime})h^3\quad\text{etc.}
\end{aligned}
\]
\Needspace{19\baselineskip}
Since
\[
\begin{aligned}
l^{\prime}&=l^{0}+\lambda h+\lambda^{\prime}hh+\text{etc}\\
m^{\prime}&=m^{0}(1+\mu h+\mu^{\prime}hh+\text{etc.})
\end{aligned}
\]
we have
\[
\begin{aligned}
(\tfrac{1}{3}l^{0}+\tfrac{1}{6}l^{\prime})h\BareRoot[6]{\frac{m^{0}}{m^{\prime}}}={}&\tfrac{1}{2}l^{0}h+(\tfrac{1}{6}\lambda-\tfrac{1}{12}l^{0}\mu)hh\\
&+(\tfrac{1}{6}\lambda^{\prime}-\tfrac{1}{36}\lambda\mu+\tfrac{7}{144}l^{0}\mu\mu-\tfrac{1}{12}l^{0}\mu^{\prime})h^3\quad\text{etc.}
\end{aligned}
\]
\[
\begin{aligned}
-(\tfrac{1}{6}l^{0}+\tfrac{1}{3}l^{\prime})h\BareRoot[6]{\frac{m^{\prime}}{m^{0}}}={}&-\tfrac{1}{2}l^{0}h-(\tfrac{1}{3}\lambda+\tfrac{1}{12}l^{0}\mu)hh\\
&-(\tfrac{1}{3}\lambda^{\prime}+\tfrac{1}{18}\lambda\mu-\tfrac{5}{144}l^{0}\mu\mu+\tfrac{1}{12}l^{0}\mu^{\prime})h^3\quad\text{etc.}
\end{aligned}
\]
These thus agree in their first two terms, or through order \(hh\), with the above values of \(\operatorname{tang}\psi^{0},\operatorname{tang}\psi^{\prime}\). These convenient expressions can therefore be taken as sufficiently accurate values of the tangents, or, on including the factor \(206265^{\prime\prime}\), as the values of the angles \(\psi^{0},\psi^{\prime}\) themselves.

The length of the line \(L\) itself, between the points on the ellipsoid corresponding to the points \(F,G\) on the sphere, is the integral

\SourceLeaf{284}%
\[
A\int\frac{\cos y}{m\cos\psi}\mathrm{d}x
\]
taken from \(x=0\) to \(x=h\). We may always set \(\cos y\) equal to one, set \(\cos\psi=1\), and use for \(m\) the value that holds on the line \(M\) or for \(y=0\). The integral thus becomes
\[
\begin{aligned}
&=A\int\frac{\mathrm{d}x}{m^{0}(1+\mu x+\mu^{\prime}xx+\text{etc.})}\\
&=\frac{A}{m^{0}}(h-\tfrac{1}{2}\mu hh+(\tfrac{1}{3}\mu\mu-\tfrac{1}{3}\mu^{\prime})h^3-\text{etc.})
\end{aligned}
\]
It is always sufficient to use the value that agrees with it through order \(hh\)
\[
\frac{Ah}{\BareRoot{m^{0}m^{\prime}}}
\]
in its place.

\Article{13}
The quantities \(l^{0},l^{\prime}\) are determined as follows. Let \(\chi\) be the angle that the great-circle arc \(N\), taken in the direction of increasing \(x\), makes with the meridian at any point of the arc. Take the meridian in the direction from north to south and count the angle from the meridian to the arc from left to right. Let \(S\) be the latitude at that point and \(T\) the longitude reckoned eastward from any chosen meridian. At that point we then have
\[
\begin{aligned}
\mathrm{d}S&=-\cos\chi\mathord{.}\mathrm{d}x+\sin\chi\mathord{.}\mathrm{d}y\\
\mathrm{d}T&=-\frac{\sin\chi}{\cos S}\mathrm{d}x-\frac{\cos\chi}{\cos S}\mathrm{d}y
\end{aligned}
\]
and hence the partial differential quotient
\[
\frac{\mathrm{d}m}{m\mathrm{d}y}=\sin\chi\mathord{.}\frac{\mathrm{d}m}{m\mathrm{d}S}-\frac{\cos\chi}{\cos S}\mathord{.}\frac{\mathrm{d}m}{m\mathrm{d}T}
\]

In our conformal mapping, \(m\) is independent of longitude, or equivalently \(\tfrac{\mathrm{d}m}{m\mathrm{d}T}=0\). Thus
\[
l=\sin\chi\mathord{.}\frac{\mathrm{d}m}{m\mathrm{d}S}
\]

Denote the values of \(\chi\) at \(F\) and \(G\) by \(V^{0}\) and \(180^{0}+V^{\prime}\) (so that in ordinary usage \(V^{0}\) is the azimuth of the great-circle arc \(FG\) at \(F\), and \(V^{\prime}\) the azimuth of the great-circle arc

\SourceLeaf{285}%
\(GF\) at \(G\)). Denote likewise the (always negative) values of \(\tfrac{206265^{\prime\prime}\mathrm{d}m}{2m\mathrm{d}S}\) at those same points by \(-k^{0},-k^{\prime}\). Then
\[
\begin{aligned}
206265^{\prime\prime}l^{0}&=-2k^{0}\sin V^{0}\\
206265^{\prime\prime}l^{\prime}&=+2k^{\prime}\sin V^{\prime}
\end{aligned}
\]

When converted into seconds, the expressions for \(\psi^{0},\psi^{\prime}\) given in the preceding article therefore become, if we omit the factors \(\BareRoot[6]{\tfrac{m^{0}}{m^{\prime}}},\BareRoot[6]{\tfrac{m^{\prime}}{m^{0}}}\) that differ only imperceptibly from unity here,
\[
\begin{aligned}
\psi^{0}&=-\tfrac{1}{3}h(2k^{0}\sin V^{0}-k^{\prime}\sin V^{\prime})\\
\psi^{\prime}&=-\tfrac{1}{3}h(2k^{\prime}\sin V^{\prime}-k^{0}\sin V^{0})
\end{aligned}
\]

In its last column, headed \(k\), the table appended to this memoir gives the values of \(k^{0},k^{\prime}\) for the corresponding values of \(S\), which are to be found in the first column under the heading \(Q+q\). Since \(k\) is always positive and \(\sin V^{0},\sin V^{\prime}\) always have opposite signs, \(\psi^{0}\) is negative and \(\psi^{\prime}\) positive when \(G\) lies west of \(F\), and conversely. In making the calculation, remember that in these formulas \(h\) is understood to be expressed in parts of the radius. The distance between the points \(F,G\), given in any unit of length, must therefore first be divided by the value of \(A\) expressed in the same unit.

\begingroup\rightskip=0pt plus 1em
In our conformal mapping from the ellipsoid to the sphere, a meridian on the former is again represented by a meridian on the latter. It is therefore clear that each element of \(L\) has the same inclination to the meridian as the corresponding element of \(M\), and hence that the azimuths of the geodesic at its two endpoints will be \(V^{0}+\psi^{0}\) and \(V^{\prime}+\psi^{\prime}\), respectively. Conversely, if these are given, they are reduced to the sphere by applying \(-\psi^{0},-\psi^{\prime}\). In calculating these corrections, which are always nearly zero, it clearly makes no difference if the azimuths on the ellipsoid are used in the above formulas in place of \(V^{0},V^{\prime}\).\par\endgroup

\Article{14}
To calculate the reductions of the directions according to the rules given, for transfer from the ellipsoid to the sphere or vice versa,

\SourceLeaf{286}%
one does need approximate values for the lengths of the lines, the oriented azimuths, and the latitudes of the endpoints. These can be obtained only by a preliminary calculation of the triangles. This is of no consequence, however, since it is in many respects advisable anyway to carry out preliminary calculations step by step as the measurements proceed. Such calculations are even necessary for centering the angles measured off center and for determining the spherical or spheroidal excess of the sum of the angles of each triangle. Indeed, for the first purpose, a very rough approximation will always suffice, given how small those reductions are, whereas precise centering may sometimes require a much closer approximation if the stations are appreciably off center. I have developed the rules so that, \textit{if} one wants to take these reductions into account, everything needed to calculate them as accurately as possible is at hand, and if one does \textit{not} want to take them into account, one can readily see exactly how little is lost by leaving them out. Throughout the Hanoverian triangulation network, the reductions are so extremely small that taking them into account appears entirely unnecessary. Across the full twelve degrees of latitude for which I supply the auxiliary material, they still fall below the fractions of a second of arc to which one ordinarily limits the calculations for most measurements. To make this especially clear, I include the numerical calculations for a couple of examples here.

In the Hanoverian triangulation network, the greatest reductions occur in the directions of the sides of the triangle Brocken-Hohehagen-Inselsberg. This is both the largest triangle and the farthest from the standard parallel. For all the other triangle sides, the reductions nowhere exceed two thousandths of a second, and most do not even reach \(0^{\prime\prime}001\).

For these points we have
\begin{center}
\begin{tabular}{l|c|c|r}
&\multicolumn{2}{c|}{Latitude}&\\
&on the ellipsoid&on the sphere&\(k\)\\\hline
Brocken&\(51^{0}\quad48^{\prime}\quad2^{\prime\prime}\)&\(51^{0}\quad46^{\prime}\quad3^{\prime\prime}\)&\(0^{\prime\prime}164\)\\
Hohehagen&\(51\quad28\quad31\)&\(51\quad26\quad35\)&\(0{,}303\)\\
Inselsberg&\(50\quad51\quad9\)&\(50\quad49\quad16\)&\(0{,}687\)
\end{tabular}
\end{center}

\SourceLeaf{287}
\Needspace{6\baselineskip}
\hspace*{\parindent}The logarithms of the sides of the triangle in toises are
\begin{center}
\begin{tabular}{lr}
Hohehagen-Inselsberg&\(4{,}6393865\)\\
Inselsberg-Brocken&\(4{,}7353929\)\\
Brocken-Hohehagen&\(4{,}5502669\)
\end{tabular}
\end{center}
\hspace*{\parindent}The azimuths are
\begin{center}
\begin{tabular}{lrrr}
&\multicolumn{3}{c}{Station Brocken}\\
Inselsberg&\(5^{0}\)&\(42^{\prime}\)&\(22^{\prime\prime}\)\\
Hohehagen&58&49&8\\
&\multicolumn{3}{c}{Station Hohehagen}\\
Brocken&238&9&2\\
Inselsberg&324&23&1\\
&\multicolumn{3}{c}{Station Inselsberg}\\
Hohehagen&144&55&51\\
Brocken&185&35&21
\end{tabular}
\end{center}
\hspace*{\parindent}There is no need here to distinguish between values on the spheroid and those on the sphere. For the logarithms of the distances, a difference first appears in the eighth or ninth decimal place, and for the azimuths, in the thousandths of a second. For our purpose, logarithms to four decimal places and azimuths to the minute are already more precise than necessary. Calculation by the formulas above then gives the following reductions, which are to be added with their signs to the azimuths on the spheroid to obtain the azimuths on the sphere.
\begin{center}
\begin{tabular}{lr}
Brocken-Inselsberg&\(+0^{\prime\prime}00055\)\\
Brocken-Hohehagen&\(+0{,}00196\)\\
Hohehagen-Brocken&\(-0{,}00238\)\\
Hohehagen-Inselsberg&\(-0{,}00332\)\\
Inselsberg-Hohehagen&\(+0{,}00428\)\\
Inselsberg-Brocken&\(-0{,}00083\)
\end{tabular}
\end{center}
\hspace*{\parindent}Thus the angles of the triangle on the spheroid (between the geodesics) undergo the following changes when reduced to the angles of the spherical triangle (between great-circle arcs)

\SourceLeaf{288}%
\begin{center}
\begin{tabular}{lr}
Brocken&\(+0^{\prime\prime}00141\)\\
Hohehagen&\(-0{,}00094\)\\
Inselsberg&\(-0{,}00511\)
\end{tabular}
\end{center}
\Needspace{14\baselineskip}
\hspace*{\parindent}I take a second example from the trigonometric survey of Switzerland\footnote{Ergebnisse der trigonometrischen Vermessungen in der Schweiz, herausgegeben von J. \textsc{Eschmann}. Zurich 1840. S. 79. 99. 189. 190. 196.}, where the largest principal triangle, between Chasseral, Suchet, and Berra, falls right at the limit of the range of our auxiliary table. For these points we have
\begin{center}
\begin{tabular}{l|c|c|r}
&\multicolumn{2}{c|}{Latitude.}&\\
&on the ellipsoid&on the sphere&\(k\)\\\hline
Chasseral&\(47^{0}\quad8^{\prime}\quad1^{\prime\prime}\)&\(47^{0}\quad6^{\prime}\quad33^{\prime\prime}\)&\(6^{\prime\prime}137\)\\
Suchet&\(46\quad46\quad23\)&\(46\quad44\quad57\)&\(6{,}948\)\\
Berra&\(46\quad40\quad36\)&\(46\quad39\quad11\)&\(7{,}173\)
\end{tabular}
\end{center}
The logarithms of the sides of the triangle in meters are
\begin{center}
\begin{tabular}{lr}
Suchet-Berra&\(4{,}7474503\)\\
Berra-Chasseral&\(4{,}7133766\)\\
Chasseral-Suchet&\(4{,}7808768\)
\end{tabular}
\end{center}
The azimuths
\begin{center}
\begin{tabular}{lrrr}
&\multicolumn{3}{c}{Station Chasseral}\\
Suchet&\(48^{0}\)&\(36^{\prime}\)&\(41^{\prime\prime}\)\\
Berra&349&21&54\\
&\multicolumn{3}{c}{Station Suchet}\\
Chasseral&228&10&40\\
Berra&280&47&19\\
&\multicolumn{3}{c}{Station Berra}\\
Suchet&101&18&40\\
Chasseral&169&27&22
\end{tabular}
\end{center}
\hspace*{\parindent}This gives the reductions of the spheroidal azimuths to the spherical azimuths

\SourceLeaf{289}%
\begin{center}
\begin{tabular}{lr}
Chasseral-Suchet&\(+0^{\prime\prime}04536\)\\
Chasseral-Berra&\(-0{,}00966\)\\
Suchet-Chasseral&\(+0{,}06221\)\\
Suchet-Berra&\(+0{,}01014\)\\
Berra-Suchet&\(-0{,}04717\)\\
Berra-Chasseral&\(-0{,}06039\)
\end{tabular}
\end{center}
so here too they have no effect on the calculation, which in the work cited is carried out to tenths of a second.
\Article{15}
The rules given solve the problem treated in Arts. 12 and 13 with more accuracy than its application requires. Still, it is worth carrying the accuracy one order further in a special case, and doing so is even necessary to complete, on a consistent basis, an investigation to be presented later. This special case is subject to the condition that the line \(N\) meets the standard parallel between \(F\) and \(G\), at a point \(H\). In this case it is better to move the origin of \(x\) from \(F\), where it was placed above, to \(H\). As a result, when \(l\) and \(m\) are expanded in series in ascending powers of \(x\), the first and second terms of the former series and the second and third terms of the latter drop out. The series therefore take the following form
\[
\begin{aligned}
l&=\lambda xx+\lambda^{\prime}x^3+\text{etc.}\\
m&=1+\mu x^3+\mu^{\prime}x^4+\text{etc.}
\end{aligned}
\]
\indent For our purpose only one coefficient in these series, \(\lambda\), will be needed. The following expression for it follows readily from the formula for \(\log m\) given in Art. 9, combined with the expansions in Art. 13
\[
\lambda=-\frac{2ee\cos P\sin P\sin\chi\cos\chi^2}{\cos\varphi\cos\theta}
\]
Here \(e,P,\varphi,\theta\) retain the meanings explained above, and the value to use for \(\chi\) is the azimuth at the point \(H\) of the arc \(N\).

If the above series are used to integrate the equations

\SourceLeaf{290}%
\[
\begin{aligned}
\mathrm{d}\mathord{.}\frac{\operatorname{tang}\psi}{m}&=-\frac{l\mathrm{d}x}{m}\\
\mathrm{d}u&=\operatorname{tang}\psi\mathord{.}\mathrm{d}x
\end{aligned}
\]
we obtain
\[
\begin{aligned}
\operatorname{tang}\psi&=\mathfrak{A}(1+\mu x^3+\mu^{\prime}x^4+\text{etc.})-\tfrac{1}{3}\lambda x^3-\tfrac{1}{4}\lambda^{\prime}x^4-\text{etc.}\\
u&=\mathfrak{B}+\mathfrak{A}(x+\tfrac{1}{4}\mu x^4+\tfrac{1}{5}\mu^{\prime}x^5+\text{etc.})-\tfrac{1}{12}\lambda x^4-\tfrac{1}{20}\lambda^{\prime}x^5-\text{etc.}
\end{aligned}
\]
\indent The constants introduced by the integration, \(\mathfrak{A},\mathfrak{B}\), can be determined from the condition that \(u=0\) for the two values of \(x\) corresponding to the points \(F,G\). Let these values be \(x=-\tfrac{1}{2}(h-\delta)\) and \(x=+\tfrac{1}{2}(h+\delta)\), where \(\delta\) denotes the value of \(2x\) at the point midway between \(F\) and \(G\) and is generally a quantity of the same order as \(h\), or of a higher order if \(H\) lies very close to that midpoint. From this it is easy to derive the following expression, accurate through order \(h^3\) inclusive, for \(\mathfrak{A}\)
\[
\mathfrak{A}=\frac{\lambda((h+\delta)^4-(h-\delta)^4)}{192h}=\tfrac{1}{24}\lambda\delta(hh+\delta\delta)
\]
\indent Substitute this into the series for \(\operatorname{tang}\psi\). Then give the variable \(x\) the particular values \(-\tfrac{1}{2}(h-\delta),+\tfrac{1}{2}(h+\delta)\), and we obtain, again with third-order accuracy,
\[
\begin{aligned}
\operatorname{tang}\psi^{0}&=\tfrac{1}{24}\lambda h(hh-2h\delta+3\delta\delta)\\
\operatorname{tang}\psi^{\prime}&=-\tfrac{1}{24}\lambda h(hh-2h\delta+3\delta\delta)
\end{aligned}
\]
\indent In the special case of the investigation to be developed later, the condition stated above is accompanied by a further circumstance. The standard parallel lies midway between the two parallels on which the points \(F,G\) lie. Consequently, the abbreviated expressions
\[
\begin{aligned}
\operatorname{tang}\psi^{0}&=\tfrac{1}{24}\lambda h^3\\
\operatorname{tang}\psi^{\prime}&=-\tfrac{1}{24}\lambda h^3
\end{aligned}
\]
will already be accurate to third order, as is easy to show in the following way. Denote the latitude of \(F\) by \(Q+q\) and that of \(G\) by \(Q-q\). The spherical triangles (\(F,H\), pole) and (\(G,H\), pole) then give the equations

\SourceLeaf{291}%
\[
\begin{aligned}
\sin(Q+q)&=\sin Q\cos\tfrac{1}{2}(h-\delta)+\cos Q\sin\tfrac{1}{2}(h-\delta)\cos\chi\\
\sin(Q-q)&=\sin Q\cos\tfrac{1}{2}(h+\delta)-\cos Q\sin\tfrac{1}{2}(h+\delta)\cos\chi
\end{aligned}
\]
and their sum divided by \(2\cos Q\) gives
\[
\operatorname{tang}Q\mathord{.}(\cos q-\cos\tfrac{1}{2}h\mathord{.}\cos\tfrac{1}{2}\delta)=-\cos\tfrac{1}{2}h\sin\tfrac{1}{2}\delta\cos\chi
\]
\indent Since \(\cos q-\cos\tfrac{1}{2}h\mathord{.}\cos\tfrac{1}{2}\delta\) is evidently a quantity of second order, \(\sin\tfrac{1}{2}\delta\cos\chi\) and \(\delta\cos\chi\) will also be of that order. Hence, since \(\lambda\) contains the factor \(\cos\chi^2\), \(\lambda hh\delta\) is of fourth order and \(\lambda h\delta\delta\) of fifth order. This justifies dropping these terms.

Under the stated assumption, the final result of this expansion is therefore given by the following formulas, with the arcs themselves written in place of the tangents of \(\psi^{0},\psi^{\prime}\)
\[
\begin{aligned}
\psi^{0}&=-\frac{ee\cos P\sin P\sin\chi\cos\chi^2h^3}{12\cos\varphi\cos\theta}\\
\psi^{\prime}&=+\frac{ee\cos P\sin P\sin\chi\cos\chi^2h^3}{12\cos\varphi\cos\theta}
\end{aligned}
\]
\Article{16}
The calculation of the triangulation network on the sphere has three main parts:
\begin{list}{}{\setlength{\leftmargin}{1.8em}\setlength{\labelwidth}{1.4em}\setlength{\labelsep}{.4em}\setlength{\itemsep}{0pt}}
\item[1)] adjusting the angles according to all the condition equations arising from the structure of the network.
\item[2)] calculating all the sides of the triangles.
\item[3)] \begingroup\rightskip=0pt plus 1em
determining the longitudes and latitudes of the triangulation points, together with the orientations of the triangle sides that leave each point.\par\endgroup
\end{list}
\hspace*{\parindent}The longitudes and latitudes on the sphere are then converted to the true longitudes and latitudes on the spheroid. The longitudes are divided by the constant divisor \(\alpha\), and the latitudes are found using the auxiliary table attached here, or another table specially constructed in a similar way if there is reason to choose a different standard parallel.

I pass over the first two operations, which rest on familiar principles, and add a few remarks here about the third. It comes down to solving the following problem\footnote{Since this problem is treated here on its own, some letters can be used here with meanings different from those given above without causing any difficulty.}: from the length, expressed in arc units, of

\SourceLeaf{292}%
a triangle side \(r\), its azimuth \(T\) at the starting point, and the latitude \(S\) of that point, derive the azimuth \(T^{\prime}\pm180^{0}\) of the side at the other endpoint, its latitude \(S^{\prime}\), and the difference in longitude \(\lambda\) between the two points. This amounts to solving a spherical triangle. The problem deserves a place here only because the usual formulas need some rearrangement if, in view of the remark in Art. 10, we want results as accurate as the given \(r\) without using logarithms with more digits. So that we can choose among the methods of solution according to the needs of each case, I first give those based on the familiar elementary formulas of spherical trigonometry.

First method
\[
\begin{aligned}
\operatorname{tang}s&=\cos T\operatorname{tang}r\\
\operatorname{tang}\lambda&=\frac{\operatorname{tang}T\sin s}{\cos(S-s)}\\
\operatorname{tang}S^{\prime}&=\cos\lambda\operatorname{tang}(S-s)\\
\sin T^{\prime}&=\frac{\sin T\cos S}{\cos S^{\prime}}
\end{aligned}
\]
\indent Second method
\[
\begin{aligned}
\operatorname{tang}R&=\frac{\operatorname{tang}S}{\cos T}\\
\operatorname{tang}T^{\prime}&=\frac{\operatorname{tang}T\cos R}{\cos(R-r)}\\
\operatorname{tang}S^{\prime}&=\cos T^{\prime}\operatorname{tang}(R-r)\\
\sin\lambda&=\frac{\sin r\sin T}{\cos S^{\prime}}=\frac{\sin r\sin T^{\prime}}{\cos S}
\end{aligned}
\]
\indent Third method
\[
\begin{aligned}
\sin(45^{0}+\tfrac{1}{2}S^{\prime})\sin\tfrac{1}{2}(T^{\prime}+\lambda)&=\sin(45^{0}+\tfrac{1}{2}(S+r))\sin\tfrac{1}{2}T\\
\sin(45^{0}+\tfrac{1}{2}S^{\prime})\cos\tfrac{1}{2}(T^{\prime}+\lambda)&=\sin(45^{0}+\tfrac{1}{2}(S-r))\cos\tfrac{1}{2}T\\
\cos(45^{0}+\tfrac{1}{2}S^{\prime})\sin\tfrac{1}{2}(T^{\prime}-\lambda)&=\cos(45^{0}+\tfrac{1}{2}(S+r))\sin\tfrac{1}{2}T\\
\cos(45^{0}+\tfrac{1}{2}S^{\prime})\cos\tfrac{1}{2}(T^{\prime}-\lambda)&=\cos(45^{0}+\tfrac{1}{2}(S-r))\cos\tfrac{1}{2}T
\end{aligned}
\]
\indent The third method has some advantage over the other two in the brevity of the calculation, while those two can generally give slightly more accurate results, particularly for \(\lambda\), which they always give with fully sufficient accuracy. The first method, however, determines \(T^{\prime}\) comparatively imprecisely when it is close to a right angle. If all three results are required with uniform accuracy, sufficient from the point of view of Art. 10,

\SourceLeaf{293}%
the following rearrangement is most advantageous for a direct, rigorous solution. The first two formulas remain the same as in the first method.

Fourth method
\[
\begin{aligned}
\operatorname{tang}s&=\cos T\operatorname{tang}r\\
\operatorname{tang}\lambda&=\frac{\operatorname{tang}T\sin s}{\cos(S-s)}\\
\operatorname{tang}t&=\sin T\sin r\operatorname{tang}(S-s)\\
\sin\tau&=\sin T\operatorname{tang}\tfrac{1}{2}r\sin s\\
\sin\sigma&=\operatorname{tang}t\operatorname{tang}\tfrac{1}{2}\lambda\cos(S-s)\\
S^{\prime}&=S-s-\sigma\\
T^{\prime}&=T-t-\tau
\end{aligned}
\]
\indent This fourth method leaves nothing to be desired in accuracy. Calculating directly in this form, however, requires rather laborious interpolation to determine small arcs from the logarithms of their tangents or sines. This drawback is easily avoided by expanding the trigonometric functions in series. We can then carry out the calculations using the logarithms of numbers without losing accuracy. It will suffice to give only the main steps of this transformation here.

Let
\[
\begin{aligned}
r\cos T&=s^{0}\\
r\sin T&=v
\end{aligned}
\]
Then, if for brevity we denote the length of one second of arc in units of the radius, or the fraction \(\tfrac{\pi}{648000}\), by \(\rho\) and regard \(r\) as a quantity of first order, we have, with accuracy up to but excluding quantities of fifth order,
\[
s=s^{0}(1+\tfrac{1}{3}\rho\rho rr-\tfrac{1}{3}\rho\rho s^{0}s^{0})=s^{0}(1+\tfrac{1}{3}\rho\rho vv)
\]
If we then also set
\[
\begin{aligned}
v\operatorname{tang}(S-s)&=t^{0}\\
\frac{v}{\cos(S-s)}&=\lambda^{0}
\end{aligned}
\]
we obtain

\SourceLeaf{294}%
\[
\begin{aligned}
t&=t^{0}(1-\tfrac{1}{6}\rho\rho rr-\tfrac{1}{3}\rho\rho t^{0}t^{0})\\
\lambda&=\lambda^{0}(1-\tfrac{1}{6}\rho\rho s^{0}s^{0}-\tfrac{1}{3}\rho\rho t^{0}t^{0})\\
\sigma&=\tfrac{1}{2}\rho vt^{0}(1-\tfrac{1}{12}\rho\rho rr-\tfrac{1}{4}\rho\rho s^{0}s^{0}-\tfrac{1}{4}\rho\rho t^{0}t^{0})\\
\tau&=\tfrac{1}{2}\rho vs^{0}(1+\tfrac{5}{12}\rho\rho rr-\tfrac{1}{2}\rho\rho s^{0}s^{0})
\end{aligned}
\]
accurate up to, but excluding, fifth-order quantities for \(t\) and \(\lambda\), and sixth-order quantities for \(\sigma\) and \(\tau\). It is even more convenient and just as accurate to use logarithms from the outset. If for brevity we denote the product of the quantity \(\tfrac{1}{12}\rho\rho\) and the modulus of Briggs's logarithms by \(\mu\), the formulas take the following form:
\[
\begin{aligned}
\log s&=\log s^{0}+4\mu rr-4\mu s^{0}s^{0}\\
\log t&=\log t^{0}-2\mu rr-4\mu t^{0}t^{0}\\
\log\lambda&=\log\lambda^{0}-2\mu s^{0}s^{0}-4\mu t^{0}t^{0}\\
\log\sigma&=\log\tfrac{1}{2}\rho vt^{0}-\mu rr-3\mu s^{0}s^{0}-3\mu t^{0}t^{0}\\
\log\tau&=\log\tfrac{1}{2}\rho vs^{0}+5\mu rr-6\mu s^{0}s^{0}
\end{aligned}
\]
\indent These five formulas, together with the preceding ones for \(s^{0},t^{0},\lambda^{0}\), form a fifth method of solution. Its distinctive feature is that approximate values of \(s,t,\lambda,\sigma,\tau\) are made accurate by small corrections to the logarithms, which are very easy to calculate. The constant logarithms used here are
\[
\begin{aligned}
\log\rho&=4{,}6855748668&&(-10)\\
\log\tfrac{1}{2}\rho&=4{,}3845448712&&(-10)\\
\log\mu&=7{,}9297527989&&(-20)
\end{aligned}
\]
or, if the corrections are to appear directly in units of the seventh decimal place,
\[
\log\mu=4{,}9297527989\qquad(-10)
\]
Only the first digits of these logarithms are used here, however.
\Article{17}
The relations between the quantities \(r,S,S^{\prime},T,T^{\prime},\lambda\) can be expressed much more simply, however, if we start from the mean of the two latitudes

\SourceLeaf{295}%
and the mean of the two azimuths. If we write
\[
\tfrac{1}{2}(S+S^{\prime})=B,\quad\tfrac{1}{2}(T+T^{\prime})=A,\quad S-S^{\prime}=b,\quad T-T^{\prime}=a
\]
we first obtain the formulas
\[
\begin{aligned}
\sin\tfrac{1}{2}r\sin A&=\sin\tfrac{1}{2}\lambda\cos B\\
\sin\tfrac{1}{2}r\cos A&=\cos\tfrac{1}{2}\lambda\sin\tfrac{1}{2}b\\
\cos\tfrac{1}{2}r\sin\tfrac{1}{2}a&=\sin\tfrac{1}{2}\lambda\sin B\\
\cos\tfrac{1}{2}r\cos\tfrac{1}{2}a&=\cos\tfrac{1}{2}\lambda\cos\tfrac{1}{2}b
\end{aligned}
\]
Thus, if \(A,B,r\) are taken as given, we determine \(a\) and \(\lambda\) from the formulas
\[
\begin{aligned}
\sin A\operatorname{tang}B\operatorname{tang}\tfrac{1}{2}r&=\sin\tfrac{1}{2}a\\
\frac{\sin A\sin\tfrac{1}{2}r}{\cos B}&=\sin\tfrac{1}{2}\lambda
\end{aligned}
\]
and then \(b\) from
\[
\frac{\cos A\operatorname{tang}\tfrac{1}{2}r}{\cos\tfrac{1}{2}a}=\operatorname{tang}\tfrac{1}{2}b
\]
or from
\[
\frac{\cos A\sin\tfrac{1}{2}r}{\cos\tfrac{1}{2}\lambda}=\sin\tfrac{1}{2}b
\]
Because \(r,a,\lambda,b\) are small, however, we will prefer to use the following formulas. They are much more convenient and are accurate up to but excluding fifth order:
\[
\begin{aligned}
a^{0}&=r\sin A\operatorname{tang}B\\
\lambda^{0}&=\frac{r\sin A}{\cos B}\\
b^{0}&=r\cos A\\
\log a&=\log a^{0}+\mu rr+\tfrac{1}{2}\mu a^{0}a^{0}\\
\log\lambda&=\log\lambda^{0}-\tfrac{1}{2}\mu rr+\tfrac{1}{2}\mu\lambda^{0}\lambda^{0}\\
\log b&=\log b^{0}+\tfrac{1}{2}\mu a^{0}a^{0}+\mu\lambda^{0}\lambda^{0}
\end{aligned}
\]
As we can see, the third correction equals the sum of the first and twice the second.

These formulas give no direct solution to our problem, but they can serve as a check or as a concise overview of the direct solution. Anyone with some skill in numerical calculations will also find it easy to use them for an indirect solution and will prefer that solution to all others for its convenience and accuracy, especially when a rough approximation has already been made for other purposes.
\par\medskip\centerline{\rule{.25\textwidth}{.3pt}}

\clearpage
\SourceLeaf{296}
\pdfbookmark[0]{Tables.}{en-geodaesie1-tafeln}\hypertarget{en-geodaesie1-tafeln}{}\zlabel{en-geodaesie1-tafeln}
\thispagestyle{empty}
\vspace*{.32\textheight}
\begin{center}\Large TABLES.\end{center}
\clearpage

\clearpage
\SourceLeaf{298}
\begingroup
\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{3pt}
\GaussNewcommand{\arraystretch}{1.08}
\begin{center}

\end{center}
\endgroup

\clearpage
\SourceLeaf{306}
\thispagestyle{empty}
\pdfbookmark[0]{Investigations into Topics in Higher Geodesy. Second Memoir}{en-geodaesie2}\hypertarget{en-geodaesie2}{}\zlabel{en-geodaesie2}
\vspace*{.3in}
\begin{center}
{\large INVESTIGATIONS}\par\bigskip
INTO\par\bigskip
{\Large TOPICS IN HIGHER GEODESY}\par\vspace{25pt}
SECOND MEMOIR\par\vspace{35pt}
BY\par\vspace{35pt}
{\large CARL FRIEDRICH GAUSS}\par\vspace{35pt}
{\small PRESENTED TO THE ROYAL SOCIETY ON I SEPTEMBER MDCCCXLVI.}
\end{center}
\vfill
\begin{center}
\rule{.8\linewidth}{.3pt}\par\smallskip
Abhandlungen der Königl. Gesellschaft der Wissenschaften zu Göttingen. Vol. III.\par
Göttingen 1847.\par\smallskip
\rule{.8\linewidth}{.3pt}
\end{center}
\par\bigskip\begingroup\fontsize{9}{11}\selectfont\raggedright\noindent The complete second higher-geodesy memoir is translated from the German in \textit{Werke}, Band IV. The title, introduction and Articles 18--35 in the \href{https://doi.org/10.3931/e-rara-2861}{ETH-Bibliothek copy of the separate 1847 printing} were consulted in OCR.\par\endgroup
\clearpage

\SourceLeaf{308}
\fancyhead[L]{\small INVESTIGATIONS INTO TOPICS IN HIGHER GEODESY}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{en-geodaesie2-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\begin{center}
INVESTIGATIONS\par\bigskip
INTO\par\bigskip
{\large TOPICS IN HIGHER GEODESY.}\par\medskip
\rule{.65in}{.3pt}
\end{center}
\noindent\hspace*{\parindent}Given the length of a triangle side on the Earth's surface and the azimuth and geographical latitude at one endpoint, finding the azimuth and latitude at the other endpoint and the difference in longitude between the two points is one of the main tasks of higher geodesy. For the sphere, the relation between these six quantities was given at the end of the first memoir in the simplest form suitable for calculation to the highest accuracy. That form also lends itself readily to a convenient solution of the problem itself. This naturally makes one want a similar method of solution that applies directly to the ellipsoid, and the purpose of the present memoir is to develop one. First, however, the solution for the sphere will be set out more clearly. To make references easier, I continue the numbering of the articles from the first memoir.

\Article{18}
To judge more accurately how much precision the formulas in Art. 17 give, we must work out the terms of the next order. It is worth

\SourceLeaf{309}%
giving the method by which this expansion can be carried as far as desired.

I take the liberty of making a few changes to the notation used there, partly to make printing easier and partly to give the notation in the various parts of the present memoir a little more symmetry. Here, to begin with, let
\begin{list}{}{\setlength{\leftmargin}{1.4em}\setlength{\itemindent}{-1.4em}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}}
\item \(r\) denote the distance between the two points, taking the radius of the sphere as the unit.
\item \(B+\frac12b\) and \(B-\frac12b\) denote the latitudes at the first and second endpoints of \(r\).
\item \(T+\frac12t\) and \(T-\frac12t\pm180^{0}\) denote the azimuth of the second endpoint from the first and of the first endpoint from the second, respectively.
\item \(l\) denote the difference in longitude.
\end{list}
\noindent We assume that the azimuth is counted from south toward west and that \(l\) is positive when the second point lies farther west than the first.

We also set
\[
\begin{aligned}
\beta&=r\cos T\\
\tau&=r\sin T\mathord{.}\operatorname{tang}B\\
\lambda&=\frac{r\sin T}{\cos B}
\end{aligned}
\]
These quantities express what was denoted by \(b^{0},a^{0},\lambda^{0}\) in Art. 17, namely the values of \(b,t,l\) accurate up to but excluding third order. They satisfy the equation
\[
rr+\tau\tau=\beta\beta+\lambda\lambda
\]
Throughout, the orders are understood by treating \(r\) as a quantity of first order.

\indent For brevity we also write
\[
\begin{aligned}
\frac{2\operatorname{tang}\frac12r}{r}&=m\\
\frac{2\sin\frac12r}{r}&=n
\end{aligned}
\]
The easiest way to obtain the intended expansion is to convert the equation
\[
x=\sin y
\]

\SourceLeaf{310}%
into the series
\[
\log y=\log x+\tfrac16xx+\tfrac{11}{180}x^4+\tfrac{191}{5670}x^6+\tfrac{2497}{113400}x^8+\text{etc.}
\]
which is easily derived from the familiar series
\[
y=x(1+\tfrac16xx+\tfrac3{40}x^4+\tfrac5{112}x^6+\tfrac{35}{1152}x^8+\text{etc.})
\]
If we first apply this series to the equation
\[
\operatorname{tang}B\mathord{.}\sin T\mathord{.}\operatorname{tang}\tfrac12r=\sin\tfrac12t
\]
or
\[
\tfrac12m\tau=\sin\tfrac12t
\]
and set \(x=\frac12m\tau\) and \(y=\frac12t\), we obtain (I)
\[
\begin{aligned}
\log t={}&\log\tau+\log m+\tfrac1{24}mm\tau\tau+\tfrac{11}{2880}m^4\tau^4\\
&+\tfrac{191}{362880}m^6\tau^6+\tfrac{2497}{29030400}m^8\tau^8+\text{etc.}
\end{aligned}
\]

\indent Similarly, applying it to the equation
\[
\frac{\sin T\sin\frac12r}{\cos B}=\sin\tfrac12l
\]
or
\[
\tfrac12n\lambda=\sin\tfrac12l
\]
gives (II)
\[
\begin{aligned}
\log l={}&\log\lambda+\log n+\tfrac1{24}nn\lambda\lambda+\tfrac{11}{2880}n^4\lambda^4\\
&+\tfrac{191}{362880}n^6\lambda^6+\tfrac{2497}{29030400}n^8\lambda^8+\text{etc.}
\end{aligned}
\]

\indent We apply the series a third time, to the equation
\[
\frac{\cos B\operatorname{tang}\frac12l}{\operatorname{tang}T}=\sin\tfrac12b
\]
after using the substitutions
\[
\begin{aligned}
\operatorname{tang}\tfrac12l&=\frac{n\lambda}{2\BareRoot{(1-\frac14nn\lambda\lambda)}}\\
\frac{\cos B}{\operatorname{tang}T}&=\frac\beta\lambda
\end{aligned}
\]
to put it in the following form
\[
\frac{n\beta}{2\BareRoot{(1-\frac14nn\lambda\lambda)}}=\sin\tfrac12b
\]
This gives (III)

\SourceLeaf{311}
\[
\begin{aligned}
\log b={}&\log\beta+\log n+\tfrac18nn\lambda\lambda+\tfrac1{64}n^4\lambda^4+\tfrac1{384}n^6\lambda^6+\tfrac1{2048}n^8\lambda^8+\text{etc.}\\
&+\tfrac1{24}\beta\beta(nn+\tfrac14n^4\lambda\lambda+\tfrac1{16}n^6\lambda^4+\tfrac1{64}n^8\lambda^6+\text{etc.})\\
&+\tfrac{11}{2880}\beta^4(n^4+\tfrac12n^6\lambda\lambda+\tfrac3{16}n^8\lambda^4+\text{etc.})\\
&+\tfrac{191}{362880}\beta^6(n^6+\tfrac34n^8\lambda\lambda+\text{etc.})\\
&+\tfrac{2497}{29030400}\beta^8(n^8+\text{etc.})\\
&+\text{etc.}
\end{aligned}
\]
or, collecting terms of the same order,
\[
\begin{aligned}
\log b={}&\log\beta+\log n\\
&+\tfrac1{24}nn(\beta\beta+3\lambda\lambda)\\
&+\tfrac1{2880}n^4(11\beta^4+30\beta\beta\lambda\lambda+45\lambda^4)\\
&+\tfrac1{362880}n^6(191\beta^6+693\beta^4\lambda\lambda+945\beta\beta\lambda^4+945\lambda^6)\\
&+\tfrac1{29030400}n^8(2497\beta^8+11460\beta^6\lambda\lambda+20790\beta^4\lambda^4\\
&\qquad\qquad+18900\beta\beta\lambda^6+14175\lambda^8)\\
&+\text{etc.}
\end{aligned}
\]

\indent To expand equations I, II, and III fully, we make the further substitutions
\[
\begin{aligned}
\log m&=\tfrac1{12}rr+\tfrac7{1440}r^4+\tfrac{31}{90720}r^6+\tfrac{127}{4838400}r^8+\text{etc.}\\
mm&=1+\tfrac16rr+\tfrac{17}{720}r^4+\tfrac{31}{10080}r^6+\text{etc.}\\
m^4&=1+\tfrac13rr+\tfrac3{40}r^4+\text{etc.}\\
m^6&=1+\tfrac12rr+\text{etc.}\\
&\text{etc.}\\
\log n&=-\tfrac1{24}rr-\tfrac1{2880}r^4-\tfrac1{181440}r^6-\tfrac1{9676800}r^8-\text{etc.}\\
nn&=1-\tfrac1{12}rr+\tfrac1{360}r^4-\tfrac1{20160}r^6+\text{etc.}\\
n^4&=1-\tfrac16rr+\tfrac1{80}r^4-\text{etc.}\\
n^6&=1-\tfrac14rr+\text{etc.}\\
&\text{etc.}
\end{aligned}
\]

\indent We thus obtain compound series for the logarithms of \(t,l,b\), or more precisely for the differences between these logarithms and the approximate values \(\log\tau,\log\lambda,\log\beta\). These series proceed
\begin{list}{}{\setlength{\leftmargin}{1.4em}\setlength{\itemindent}{0pt}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}}
\item for \(\log t\), in even powers of \(\tau\) and \(r\), and their products,
\item for \(\log l\), similarly in powers of \(\lambda\) and \(r\),
\item for \(\log b\), in powers of \(\beta,\lambda\) and \(r\),
\end{list}

\SourceLeaf{312}%
and the numbers given carry the expansion through quantities of eighth order inclusive. Thus \(t,l,b\) themselves are determined through quantities of ninth order inclusive, or up to but excluding eleventh order.

The expansion of \(\log b\) can also be carried out in another way, in powers of \(\beta,\tau\) and \(r\). If we set
\[
z=\operatorname{tang}y
\]
we obtain
\[
y=z-\tfrac13z^3+\tfrac15z^5-\tfrac17z^7+\tfrac19z^9-\text{etc.}
\]
and from this
\[
\log y=\log z-\tfrac13zz+\tfrac{13}{90}z^4-\tfrac{251}{2835}z^6+\tfrac{3551}{56700}z^8-\text{etc.}
\]
Applying this series to the equation
\[
\operatorname{tang}\tfrac12b=\frac{\operatorname{tang}\frac12t}{\operatorname{tang}B\mathord{.}\operatorname{tang}T}
\]
after using the substitutions
\[
\begin{aligned}
\operatorname{tang}B\mathord{.}\operatorname{tang}T&=\frac\tau\beta\\
\operatorname{tang}\tfrac12t&=\frac{m\tau}{2\BareRoot{(1-\frac14mm\tau\tau)}}
\end{aligned}
\]
to put it in the following form
\[
\frac{\beta m}{2\BareRoot{(1-\frac14mm\tau\tau)}}=\operatorname{tang}\tfrac12b
\]
gives
\[
\begin{aligned}
\log b={}&\log\beta+\log m+\tfrac18mm\tau\tau+\tfrac1{64}m^4\tau^4+\tfrac1{384}m^6\tau^6+\tfrac1{2048}m^8\tau^8+\text{etc.}\\
&-\tfrac1{12}\beta\beta(mm+\tfrac14m^4\tau\tau+\tfrac1{16}m^6\tau^4+\tfrac1{64}m^8\tau^6+\text{etc.})\\
&+\tfrac{13}{1440}\beta^4(m^4+\tfrac12m^6\tau\tau+\tfrac3{16}m^8\tau^4+\text{etc.})\\
&-\tfrac{251}{181440}\beta^6(m^6+\tfrac34m^8\tau\tau+\text{etc.})\\
&+\tfrac{3551}{14515200}\beta^8(m^8+\text{etc.})\\
&+\text{etc.}
\end{aligned}
\]
or, collecting terms of the same order,

\SourceLeaf{313}
\[
\begin{aligned}
\log b={}&\log\beta+\log m\\
&-\tfrac1{24}mm(2\beta\beta-3\tau\tau)\\
&+\tfrac1{2880}m^4(26\beta^4-60\beta\beta\tau\tau+45\tau^4)\\
&-\tfrac1{362880}m^6(502\beta^6-1638\beta^4\tau\tau+1890\beta\beta\tau^4-945\tau^6)\\
&+\tfrac1{29030400}m^8(7102\beta^8-30120\beta^6\tau\tau+49140\beta^4\tau^4\\
&\qquad\qquad-37800\beta\beta\tau^6+14175\tau^8)\\
&-\text{etc.}
\end{aligned}
\]

\indent Substituting the values given above for \(\log m,mm,m^4\) and so on gives the series sought. It can also be derived directly from the first series, in powers of \(\beta,\lambda,r\), by substituting \(rr-\beta\beta-\tau\tau\) for \(\lambda\lambda\).

\Article{19}
For our purpose, it is enough to give the formulas accurately through the fourth order inclusive, as follows.
\[
\begin{aligned}
\log t={}&\log\tau+\tfrac1{24}(2rr+\tau\tau)+\tfrac1{2880}(14r^4+20rr\tau\tau+11\tau^4)\\
\log l={}&\log\lambda-\tfrac1{24}(rr-\lambda\lambda)-\tfrac1{2880}(r^4+10rr\lambda\lambda-11\lambda^4)\\
\log b={}&\log\beta-\tfrac1{24}(rr-\beta\beta-3\lambda\lambda)\\
&-\tfrac1{2880}(r^4+10rr\beta\beta+30rr\lambda\lambda-11\beta^4-30\beta\beta\lambda\lambda-45\lambda^4)
\end{aligned}
\]
Any one of the following formulas may also be used in place of the last one:
\[
\begin{aligned}
\log b={}&\log\beta+\tfrac1{24}(2rr-2\beta\beta+3\tau\tau)\\
&+\tfrac1{2880}(14r^4-40rr\beta\beta+60rr\tau\tau+26\beta^4-60\beta\beta\tau\tau+45\tau^4)\\
\log b={}&\log\beta+\tfrac1{24}(2\lambda\lambda+\tau\tau)\\
&-\tfrac1{2880}(12\beta\beta\lambda\lambda-12\beta\beta\tau\tau-14\lambda^4-32\lambda\lambda\tau\tau+\tau^4)\\
\log b={}&\log\beta+\tfrac1{24}(2\lambda\lambda+\tau\tau)\\
&-\tfrac1{2880}(12rr\lambda\lambda-12rr\tau\tau-26\lambda^4-8\lambda\lambda\tau\tau-11\tau^4)
\end{aligned}
\]
In all these formulas, \(r,\beta,\lambda,\tau,b,l,t\) are understood to be expressed in units of the radius, and the logarithms are natural logarithms. If instead those seven quantities are to be expressed in arcseconds and Briggs's logarithms are to be used, the formulas require only two changes. The common numerical coefficient of the second-order terms, \(\frac1{24}\), must be replaced by \(\frac12\mu\), and the common numerical coefficient of the fourth-order terms, \(\frac1{2880}\), by \(\nu\), where \(\mu,\nu\) denote the products obtained by multiplying the quantities \(\frac1{12}\rho\rho\) and \(\frac1{2880}\rho^4\)

\SourceLeaf{314}%
by the modulus of Briggs's logarithms, with \(\rho\) taken in the sense specified in Article 16 (and hence \(\mu\) as well). For these constant factors we have
\[
\begin{aligned}
\log\mu&=7.9297527989\,(-20)\\
\log\nu&=4.9206912908\,(-30)
\end{aligned}
\]

\indent Through the second-order terms, these results agree with those given in Article 17. The sole purpose of the further expansion above was to make it clear that the second-order terms are entirely sufficient even for the most precise calculation. In fact, in the whole Hanoverian triangulation network there is no case in which the fourth-order terms reach two units in the tenth decimal place, and only a couple of cases in which they exceed \textit{one} unit in the tenth decimal place.

\Article{20}
If our formulas, which start from the mean latitude and azimuth at the two points instead of their values at one point, are to be used to solve the problem stated at the beginning of this memoir, the solution must proceed indirectly, or more precisely by successive approximation carried as far as desired. The procedure starts from any approximate value of \(T\) (if no other information or estimate is available, the given azimuth at the first point can serve as the initial value). A much more accurate value is derived from it, and the same calculation is repeated with that value. This continues until the results stabilize. In the first calculations, only 4 or 5 digits of the logarithms need to be taken into account, and \(\beta\) and \(\tau\) may be used in place of the corrected \(b\) and \(t\). Thus \(\lambda\) and \(l\) need not be considered yet in these first calculations. If the latitude at the first point is denoted by \(B^{0}\) and its azimuth by \(T^{0}\), the formulas are, in order:
\[
\begin{aligned}
\varbeta&=r\cos T\\
B&=B^{0}-\tfrac12\varbeta\\
\tau&=r\sin T\operatorname{tang}B\\
T&=T^{0}-\tfrac12\tau
\end{aligned}
\]

\SourceLeaf{315}%
Once the value of \(T\) no longer changes when five-digit logarithms are used, \(\lambda\) is calculated from the formula
\[
\lambda=r\sin T\sec B
\]
A new calculation is then carried out to seven decimal places, using the logarithmic corrections from the formulas
\[
\begin{aligned}
\log b&=\log\beta+\mu\lambda\lambda+\tfrac12\mu\tau\tau\\
\log t&=\log\tau+\mu rr+\tfrac12\mu\tau\tau
\end{aligned}
\]
and setting \(B=B^{0}-\frac12b\) and \(T=T^{0}-\frac12t\). One further repetition will generally give the same results or results that differ only imperceptibly. Only then is the calculation of \(l\) added, using the following formula:
\[
\log l=\log\lambda-\tfrac12\mu rr+\tfrac12\mu\lambda\lambda
\]
To show by an example how quickly the approximation proceeds (which depends chiefly on how small \(r\) is), I give here the main steps of the calculation from the triangulation point Brocken to the point Inselsberg. This is the longest triangle side in the Hanoverian triangulation network, much longer than the sides usually encountered in trigonometric surveys.

In the conformal representation on the sphere worked out on the principles of the first memoir, the latitude of Brocken is \(B^{0}=51^{0}\,46^{\prime}\,3^{\prime\prime}\,6345\), and the azimuth of the side Brocken-Inselsberg is \(T^{0}=5^{0}\,42^{\prime}\,21^{\prime\prime}\,7704\). The logarithm of the length of this side is \(=4{,}7353929\) in toises, \(=8{,}22018543\) in units of the radius, or \(\log r=3{,}5346106\) in arcseconds, as assumed in our formulas. Setting \(T=5^{0}\,42^{\prime}\) at first gives
\[
\begin{aligned}
\varbeta&=3408^{\prime\prime}\\
B&=51^{0}\,17^{\prime}\,40^{\prime\prime}\\
\tau&=424^{\prime\prime}
\end{aligned}
\]
and hence a closer approximation
\[
T=5^{0}\,38^{\prime}\,50^{\prime\prime}
\]

\SourceLeaf{316}%
Repeating the calculation with this value gives
\[
\begin{aligned}
\varbeta&=3407^{\prime\prime}\,9\\
B&=51^{0}\,17^{\prime}\,39^{\prime\prime}\,7\\
\tau&=420^{\prime\prime}\,55\\
T&=5^{0}\,38^{\prime}\,51^{\prime\prime}\,5
\end{aligned}
\]
The more precise calculation now starts from this value of \(T\) and includes the logarithmic correction. The values in units of the seventh decimal place are
\[
\begin{aligned}
\mu rr&=99.76\\
\mu\lambda\lambda&=2.47\\
\mu\tau\tau&=1.50
\end{aligned}
\]
hence
\[
\begin{aligned}
\mu\lambda\lambda+\tfrac12\mu\tau\tau&=+3\\
\mu rr+\tfrac12\mu\tau\tau&=+101\\
-\tfrac12\mu rr+\tfrac12\mu\lambda\lambda&=-49
\end{aligned}
\]
and
\[
\begin{aligned}
\log\varbeta&=3.5324974\\
\log b&=3.5324977\\
b&=3407^{\prime\prime}\,9852\\
B&=51^{0}\,17^{\prime}\,39^{\prime\prime}\,6419\\
\log\tau&=2.6238492\\
\log t&=2.6238593\\
t&=420^{\prime\prime}\,5904\\
T&=5^{0}\,38^{\prime}\,51^{\prime\prime}\,4752
\end{aligned}
\]
Repeating the calculation once more with this value of \(T\) leaves \(b\) entirely unchanged, and \(t\) becomes \(420^{\prime\prime}\,5898\). The results are therefore
\begin{center}Latitude of the point Inselsberg\end{center}
\[
B^{0}-\varbeta=50^{0}\,49^{\prime}\,15^{\prime\prime}\,6493
\]
\begin{center}Azimuth of the triangle side Inselsberg-Brocken\end{center}
\[
T^{0}-\tau+180^{0}=185^{0}\,35^{\prime}\,21^{\prime\prime}\,1806
\]

\SourceLeaf{317}%
The final values are
\[
\begin{aligned}
\log\lambda&=2.7315487\\
\log l&=2.7315438\\
l&=538^{\prime\prime}\,9442=0^{0}\,8^{\prime}\,58^{\prime\prime}\,9442.
\end{aligned}
\]

\indent The full convenience of this procedure only becomes apparent once one has mastered the little aids that make up the working machinery of methods of this kind. Instructions on that would be out of place here. I will only point out that what looks like four calculations in the example above should be written as a single calculation, with only the last digits filled in or corrected at each new pass. In any case, one need keep only the last calculation. This is a great advantage, especially in surveys of considerable extent, since the entire essential part of the calculation for all the triangle sides is then available in the smallest possible space and in the clearest form for checking its accuracy whenever desired.

\Article{21}
I now turn to the main problem itself. It calls for a method for the surface of the ellipsoid like the one given above for the surface of the sphere. This rather intricate problem will be solved here in two entirely different ways. The first derivation is based on the conformal mapping from the ellipsoid onto the sphere. The theory of this mapping was developed in the first memoir. Finding this solution may therefore be regarded as the \textit{first indirect} use of that theory for higher geodesy. (See Art. 11.)

Let \(B+\frac12b\) and \(B-\frac12b\) now denote the latitudes of two points on the ellipsoid, with their difference in longitude denoted by \(l\), the segment of a geodesic line between them (measured here in any unit) by \(r\), and the azimuths of the line at the first and second endpoints by \(T+\frac12t\) and \(T-\frac12t\pm180^{0}\). The problem, then, is to find \(b,l\) and \(t\) from \(r,B\) and \(T\) by formulas analogous to those given above

\SourceLeaf{318}%
for the sphere, which reduce to those same formulas when the eccentricity is set \(=0\) or the two semiaxes of the generating ellipse are set equal to each other and \(=1\).

As in Art. 3 above, I denote the latitude of the standard parallel on which the conformal mapping onto the sphere is based by \(P\) for the ellipsoid and by \(Q\) for the sphere. I also assume that this standard parallel is chosen so that \(Q\) equals the arithmetic mean of the latitudes of the two points concerned on the sphere. Let the latitudes themselves be \(Q+\frac12q\) and \(Q-\frac12q\). Let \(a,A,\alpha,e,\varphi,\theta\) retain the same meanings as in the first memoir, Arts. 2, 3, 4 and following. Here
\begin{list}{}{\setlength{\leftmargin}{1em}\setlength{\itemindent}{0pt}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}}
\item \(a\) is the semimajor axis of the ellipsoid, or the radius of the equator,
\item \(A\) is the radius of the sphere,
\item \(1:\alpha\) is the constant ratio of longitude differences on the ellipsoid to the corresponding differences on the sphere,
\item \(e=\sin\varphi\) is the eccentricity of the generating ellipse,
\item \(\sin\theta=e\sin P\).
\end{list}

\indent I denote the great-circle arc between the two points on the sphere by \(s\), and the azimuths of this arc at the first and second endpoints by \(U+\frac12u\) and \(U-\frac12u\pm180^{0}\). Taking into account that the difference in longitude between the two points is \(=\alpha l\) gives first the four exact formulas
\[
\begin{aligned}
\sin\tfrac12s\mathord{.}\cos U&=\cos\tfrac12\alpha l\mathord{.}\sin\tfrac12q\\
\sin\tfrac12s\mathord{.}\sin U&=\sin\tfrac12\alpha l\mathord{.}\cos Q\\
\cos\tfrac12s\mathord{.}\cos\tfrac12u&=\cos\tfrac12\alpha l\mathord{.}\cos\tfrac12q\\
\cos\tfrac12s\mathord{.}\sin\tfrac12u&=\sin\tfrac12\alpha l\mathord{.}\sin Q
\end{aligned}
\]
and from these the approximate formulas
\[
\begin{aligned}
q&=s\mathord{.}\cos U(1+\tfrac1{24}qq-\tfrac1{24}ss+\tfrac18\alpha\alpha ll)\quad .\ .\ .\ .\ .\ .\ .\quad(1)\\
\alpha l&=s\mathord{.}\frac{\sin U}{\cos Q}(1-\tfrac1{24}ss+\tfrac1{24}\alpha\alpha ll)\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(2)\\
u&=s\mathord{.}\sin U\mathord{.}\operatorname{tang}Q(1+\tfrac1{12}ss+\tfrac1{24}uu)\quad .\ .\ .\ .\ .\ .\ .\ .\quad(3)
\end{aligned}
\]
It hardly needs pointing out that \(l,q,s,u\) in these three equations are understood to be expressed in units of the radius. It is easy to see that the equations are accurate

\SourceLeaf{319}%
up to but excluding fifth order, with \(s\) treated as a quantity of first order, and that in the parenthesized terms on the right, \(q,\alpha l\) and \(u\) may be replaced by \(s\mathord{.}\cos U\), \(s\mathord{.}\frac{\sin U}{\cos Q}\), \(s\mathord{.}\sin U\mathord{.}\operatorname{tang}Q\) without loss of accuracy.

\Article{22}
The quantities \(B,b,T,t,r\), which refer to the ellipsoid, must first be compared with their counterparts on the sphere, \(Q,q,U,u,As\). All the equations to be set up for this purpose will be accurate through at least the third order inclusive. The derivation itself will make it easy to see that this requirement is met.

If the series given in Art. 8 is applied to our two points, the quantities denoted there in general by \(p\) and \(q\) must be expressed in our present notation
\begin{center}
\begin{tabular}{ll}
for the first point by & \(B+\frac12b-P\) and \(\frac12q\)\\
for the second point by & \(B-\frac12b-P\) and \(-\frac12q\)
\end{tabular}
\end{center}
and we therefore have the two equations
\begingroup\fontsize{10}{12}\selectfont
\[
\begin{aligned}
B+\tfrac12b={}&P+\frac{\cos\theta}{2\cos\varphi}\mathord{.}q-\frac{3ee}{8\cos\varphi^2}\mathord{.}\cos P\mathord{.}\sin P\mathord{.}qq\\
&+\frac{ee}{16\cos\varphi^3\cos\theta}(-\cos P^2+\sin P^2+ee(5\cos P^2\mathord{.}\sin P^2-\sin P^4))q^3\\
B-\tfrac12b={}&P-\frac{\cos\theta}{2\cos\varphi}\mathord{.}q-\frac{3ee}{8\cos\varphi^2}\mathord{.}\cos P\mathord{.}\sin P\mathord{.}qq\\
&-\frac{ee}{16\cos\varphi^3\cos\theta}(-\cos P^2+\sin P^2+ee(5\cos P^2\mathord{.}\sin P^2-\sin P^4))q^3
\end{aligned}
\]
\endgroup
Addition and subtraction thus give
\[
\begin{aligned}
B={}&P-\frac{3ee}{8\cos\varphi^2}\mathord{.}\cos P\mathord{.}\sin P\mathord{.}qq\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(4)\\
b={}&\frac{\cos\theta}{\cos\varphi}\mathord{.}q+\frac{ee}{8\cos\varphi^3\cos\theta}(-\cos P^2+\sin P^2\\
&\qquad+ee(5\cos P^2\mathord{.}\sin P^2-\sin P^4))q^3\qquad(5)
\end{aligned}
\]
It is easy to see, moreover, that equation (4) differs from the exact relation by fourth-order quantities, while equation (5) differs only by fifth-order quantities.

To compare \(T\) and \(t\) with \(U\) and \(u\), the formulas developed at the end of Art. 15 must be used. They were based on an assumption

\SourceLeaf{320}%
that is satisfied in the present investigation. It is only necessary to note that \(\psi^{0}\) and \(\psi^{\prime}\) there are exactly \(T+\frac12t-(U+\frac12u)\) and \(T-\frac12t-(U-\frac12u)\) here, that \(h\) there is the same as \(s\) here, and finally that \(\chi\) there can in general differ from the quantity denoted here by \(U\) only by a quantity of second order, though in any case the difference is of at least first order. This gives, accurately through the third order inclusive,
\[
\begin{aligned}
T+\tfrac12t&=U+\tfrac12u-\frac{ee\cos P\mathord{.}\sin P\mathord{.}\sin U\mathord{.}\cos U^2}{12\cos\varphi\cos\theta}\mathord{.}s^3\\
T-\tfrac12t&=U-\tfrac12u+\frac{ee\cos P\mathord{.}\sin P\mathord{.}\sin U\mathord{.}\cos U^2}{12\cos\varphi\cos\theta}\mathord{.}s^3
\end{aligned}
\]
and therefore, with the same accuracy,
\[
\begin{aligned}
T&=U\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(6)\\
t&=u-\frac{ee\cos P\mathord{.}\sin P\mathord{.}\sin U\mathord{.}\cos U^2}{6\cos\varphi\cos\theta}\mathord{.}s^3\quad .\ .\ .\ .\ .\ .\ .\ .\ .\quad(7)
\end{aligned}
\]

\indent The comparison between the length of the geodesic line on the ellipsoid and the great-circle arc on the sphere was not worked out specifically in Art. 15 for the case under consideration, but it is very easy to supply it. In the notation used there, the length of the geodesic arc takes the form
\[
=A\int\frac{\cos y}{m\cos\psi}\mathord{.}\mathrm{d}x
\]
where the integration is to extend from \(x=-\frac12(h-\delta)\) to \(x=+\frac12(h+\delta)\). Since \(y\) and \(\psi\) are quantities of only third order, it is easy to see that omitting the factor \(\frac{\cos y}{\cos\psi}\) can introduce only an error of seventh order in the value of the integral. The length is therefore, accurately through the fifth order inclusive,
\[
\begin{aligned}
=A\int\frac{\mathrm{d}x}{m}&=A\int\mathrm{d}x(1-\mu x^3-\mu^{\prime}x^4)\\
&=A(x-\tfrac14\mu x^4-\tfrac15\mu^{\prime}x^5)+\text{Const.}\\
&=A\{h-\tfrac18(h^3\delta+h\delta^3)\mu-\tfrac1{80}(h^5+10h^3\delta\delta+5h\delta^4)\mu^{\prime}\}
\end{aligned}
\]
The coefficients \(\mu,\mu^{\prime}\) can be obtained by taking the series
\[
m=1-\frac{2ee\cos P\mathord{.}\sin P}{3\cos\varphi\cos\theta}\mathord{.}q^3-\frac{ee\cos P^2}{6\cos\varphi^2\cos\theta^2}(1-7ee\sin P^2)q^4\quad .\ .\ .\ .
\]
(which follows directly from the one given in Art. 9), making the substitution for \(q\)

\SourceLeaf{321}
\[
q=-\cos\chi\mathord{.}x-\tfrac12\operatorname{tang}Q\mathord{.}\sin\chi^2xx\quad .\ .\ .
\]
(whose derivation is straightforward and may be omitted here), and comparing the result with the series
\[
m=1+\mu x^3+\mu^{\prime}x^4\quad .\ .\ .
\]
For our present purpose, however, it is enough to show that the required length of the geodesic arc differs from \(Ah\) by no more than a quantity of fifth order. Since \(h^5+10h^3\delta\delta+5h\delta^4\) is evidently such a quantity, there is no need to give the expanded value of \(\mu^{\prime}\) here. For \(\mu\), however, the value is
\[
\mu=\frac{2ee\cos P\mathord{.}\sin P}{3\cos\varphi\cos\theta}\mathord{.}\cos\chi^3
\]
and since \(\delta\cos\chi\) is a quantity of second order by Art. 15, \((h^3\delta+h\delta^3)\mu\) is evidently also a quantity of fifth order.

Since \(h\) means what is now denoted by \(s\), we therefore have, accurately up to but excluding fifth order,
\[
s=\frac rA\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(8)
\]

\Needspace{14\baselineskip}
\indent Finally, to gather everything needed for the further development in one place, I give the following exact equations, already used in the first memoir (Arts. 4, 6 and 3),
\[
\begin{aligned}
A&=\frac{a\cos\varphi}{\cos\theta^2}\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(9)\\
\cos Q&=\frac{\cos\theta\cos P}{\alpha\cos\varphi}\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(10)\\
\sin Q&=\frac{\sin P}{\alpha}
\end{aligned}
\]
and the equation obtained by combining the latter two
\[
\operatorname{tang}Q=\frac{\cos\varphi\operatorname{tang}P}{\cos\theta}\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(11)
\]

\Article{23}
To achieve our purpose, it now suffices to combine these equations appropriately.

\SourceLeaf{322}%
\par\noindent\hspace*{\parindent} First, combining equations (1), (2) and (3) shows that \(qq+\alpha\alpha ll-uu-ss\) is a quantity of fourth order. Hence in place of (2) one can also write
\[
l=\frac{s\mathord{.}\sin U}{\alpha\mathord{.}\cos Q}(1-\tfrac1{24}qq+\tfrac1{24}uu)
\]
or, using (8), (9) and (10) to write
\[
s=\frac{r\cos\theta^2}{a\cos\varphi},\qquad \alpha\cos Q=\frac{\cos\theta\cos P}{\cos\varphi}
\]
one obtains
\[
l=\frac{r\cos\theta\sin U}{a\cos P}(1-\tfrac1{24}qq+\tfrac1{24}uu)
\]
Next, with equation (4) and a simple calculation, \(\frac{\cos\theta}{\cos P}=\frac{\BareRoot{(1-ee\sin P^2)}}{\cos P}\) expands to
\[
\frac{\cos\theta}{\cos P}=\frac{\BareRoot{(1-ee\sin B^2)}}{\cos B}(1+\frac{3ee\sin P^2}{8(1-ee\sin P^2)}\mathord{.}qq)
\]
which is accurate up to but excluding fourth order. Therefore, if in accordance with equation (6) \(T\) is also written in place of \(U\), we have
\[
l=\frac{r\BareRoot{(1-ee\sin B^2)}\mathord{.}\sin T}{a\cos B}(1-\frac{1-10ee\sin P^2}{24(1-ee\sin P^2)}\mathord{.}qq+\tfrac1{24}uu)
\]
\Needspace{14\baselineskip}
In the parenthesized part, one can now substitute \(\frac{\cos\varphi}{\BareRoot{(1-ee\sin P^2)}}\mathord{.}b\) for \(q\), then \(t\) for \(u\) and finally \(B\) for \(P\). As equations (5), (7) and (4) readily show, all these substitutions preserve the degree of accuracy. If we also write, for brevity,
\[
\BareRoot{(1-ee\sin B^2)}=k
\]
then we obtain (I)
\[
l=\frac{kr\sin T}{a\cos B}(1-\frac{(1-10ee\sin B^2)\cos\varphi^2}{24k^4}\mathord{.}bb+\tfrac1{24}tt)
\]

\Article{24}
Similarly, equation (1) becomes
\[
q=s\cos U(1-\tfrac1{12}qq+\tfrac1{12}ss+\tfrac18uu)
\]
and hence equation (5) becomes

\SourceLeaf{323}%
\[
\begin{aligned}
b={}&\frac{r\cos\theta^3\cos U}{a\cos\varphi^2}\{1-[\tfrac1{12}+\frac{ee}{8\cos\varphi^2\cos\theta^2}(\cos P^2-\sin P^2\\
&\qquad-ee(5\cos P^2\sin P^2-\sin P^4))]qq+\tfrac1{12}ss+\tfrac18uu\}
\end{aligned}
\]
For \(\cos\theta^3=(1-ee\sin P^2)^{\frac32}\), equation (4) readily gives the expansion to the order needed here
\[
\cos\theta^3=(1-ee\sin B^2)^{\frac32}(1-\frac{9e^4\cos P^2\sin P^2}{8\cos\varphi^2(1-ee\sin P^2)}\mathord{.}qq)
\]
so the preceding equation becomes
\[
\begin{aligned}
b={}&\frac{r(1-ee\sin B^2)^{\frac32}\cos U}{a\cos\varphi^2}\{1-[\tfrac1{12}+\frac{ee}{8\cos\varphi^2(1-ee\sin P^2)}(\cos P^2-\sin P^2\\
&\qquad+ee(4\cos P^2\sin P^2+\sin P^4))]qq+\tfrac1{12}ss+\tfrac18uu\}
\end{aligned}
\]
or, in a slightly different form,
\[
\begin{aligned}
b={}&\frac{rk^3\cos U}{a\cos\varphi^2}\{1-\frac{1}{24\cos\varphi^2(1-ee\sin P^2)}\\
&\qquad(2+ee-(8ee-14e^4)\sin P^2-9e^4\sin P^4)qq\\
&\qquad+\tfrac1{12}ss+\tfrac18uu\}
\end{aligned}
\]
\Needspace{20\baselineskip}
If one now writes in this expression
\[
\begin{aligned}
&\frac{\cos\varphi\mathord{.}b}{\BareRoot{(1-ee\sin P^2)}}\quad\text{in place of }q,\quad\text{using }(5)\\
&\frac{rr(1-ee\sin P^2)^2}{aa\cos\varphi^2}\quad\text{in place of }ss,\quad\text{using }(8)\text{ and }(9)\\
&T\text{ and }t\text{ in place of }U\text{ and }u,\quad\text{using }(6)\text{ and }(7)
\end{aligned}
\]
and finally
\[
B\text{ for }P\text{ using }(4),
\]
(all of which can be done without loss of accuracy), one obtains (II)
\[
\begin{aligned}
b={}&\frac{rk^3}{a\cos\varphi^2}\mathord{.}\cos T\{1-\frac1{24k^4}(2+ee-(8ee-14e^4)\sin B^2-9e^4\sin B^4)\mathord{.}bb\\
&\qquad+\frac{k^4}{12aa\cos\varphi^2}\mathord{.}rr+\tfrac18tt\}
\end{aligned}
\]

\Article{25}
\begingroup\raggedright
\hspace*{1.2em}Equations (1) and (3) show that \(qqu\) differs from \(s^3\cos U^2\sin U\operatorname{tang}Q\), or, by (11), from \(\frac{s^3\cos\varphi\cos U^2\sin U\mathord{.}\operatorname{tang}P}{\cos\theta}\) by only a quantity of fifth order. We may therefore also write equation (7) as\par\endgroup
\[
t=u(1-\frac{ee\cos P^2}{6\cos\varphi^2}\mathord{.}qq)
\]

\SourceLeaf{324}%
or, if one substitutes the value from (3) for \(u\) and uses (8), (9), and (11) to set
\[
s=\frac{r\cos\theta^2}{a\cos\varphi}=\frac{r\cos\theta\operatorname{tang}P}{a\operatorname{tang}Q}
\]
one obtains
\[
t=\frac{r\cos\theta\operatorname{tang}P\mathord{.}\sin U}{a}(1+\tfrac1{24}uu+\tfrac1{12}ss-\frac{ee\cos P^2}{6\cos\varphi^2}\mathord{.}qq)
\]
For \(\cos\theta\mathord{.}\operatorname{tang}P=\BareRoot{(1-ee\sin P^2)}\mathord{.}\operatorname{tang}P\), equation (4) gives the value expanded to the order needed here
\[
\BareRoot{(1-ee\sin B^2)}\mathord{.}\operatorname{tang}B(1+\frac{3ee-6e^4\sin P^2+3e^4\sin P^4}{8\cos\varphi^2(1-ee\sin P^2)}\mathord{.}qq)
\]
and consequently
\[
\begin{aligned}
t={}&\frac{rk\operatorname{tang}B\sin U}{a}(1+\frac{5ee+(4ee-14e^4)\sin P^2+5e^4\sin P^4}{24\cos\varphi^2(1-ee\sin P^2)}\mathord{.}qq\\
&\qquad+\tfrac1{12}ss+\tfrac1{24}uu)
\end{aligned}
\]
If one now makes the same substitutions here as in the preceding article, the final result is (III)
\[
\begin{aligned}
t={}&\frac{rk\operatorname{tang}B\mathord{.}\sin T}{a}(1+\frac{5ee+(4ee-14e^4)\sin B^2+5e^4\sin B^4}{24k^4}\mathord{.}bb\\
&\qquad+\frac{k^4}{12aa\cos\varphi^2}\mathord{.}rr+\tfrac1{24}tt)
\end{aligned}
\]

\indent The three formulas I, II, III give, in essence, the solution to our problem. Their derivation shows directly that they are accurate through the third order inclusive. That their accuracy in fact extends one order further, or that the error in each of the formulas is of fifth order, could easily be shown by a few supplementary intermediate expansions. It could also be shown from the fact that the expressions, by their nature, cannot contain quantities of even order. I will pass over this point, however, since the \textit{second} derivation of the formulas, to be carried out in the following articles (26---32), yields the same result on its own.

\Article{26}
This investigation is to be treated as self-contained and independent of everything that precedes it. For convenience and to avoid uncertainty, all the notation used in it will therefore be explained as it is introduced. Most letters already used in the first derivation will retain the meanings they had there. Two of them (\(u\) and \(s\)), however, since they represent only auxiliary quantities%

\SourceLeaf{325}%
there and no longer appear in the results, may be used here for a different purpose without difficulty.

Draw a geodesic line, initially of unspecified extent, through the two points on the surface of the ellipsoid to which the problem relates, and choose an arbitrary starting point on it. Denote the part of this line from the starting point to an unspecified point by \(u\). At the latter point, take the geodesic in the direction of increasing \(u\) and the meridian from north to south, and denote by \(X\) the angle the geodesic makes with the meridian. Let \(Y\) and \(Z\) denote the latitude and longitude of the unspecified point. I assume that longitudes increase from west to east and azimuths \(X\) from south toward west. If, as throughout, the semimajor axis and eccentricity of the generating ellipse are denoted by \(a\) and \(e\), we have, for well-known reasons,
\[
\begin{aligned}
\frac{\mathrm{d}Y}{\mathrm{d}u}&=-\frac{\cos X(1-ee\sin Y^2)^{\frac32}}{(1-ee)a}\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(1)\\
\frac{\mathrm{d}Z}{\mathrm{d}u}&=-\frac{\sin X(1-ee\sin Y^2)^{\frac12}}{a\cos Y}\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(2)
\end{aligned}
\]
\Needspace{8\baselineskip}
Furthermore, by a well-known theorem, the quantity
\[
\frac{\sin X\cos Y}{\BareRoot{(1-ee\sin Y^2)}}
\]
is constant for all points on the same geodesic line. Logarithmic differentiation thus gives
\[
\operatorname{cotang}X\,\mathrm{d}X=(\operatorname{tang}Y-\frac{ee\cos Y\sin Y}{1-ee\sin Y^2})\mathrm{d}Y=\frac{(1-ee)\operatorname{tang}Y}{1-ee\sin Y^2}\mathord{.}\mathrm{d}Y
\]
and hence, on combining this with (1),
\[
\frac{\mathrm{d}X}{\mathrm{d}u}=-\frac{\sin X\operatorname{tang}Y(1-ee\sin Y^2)^{\frac12}}{a}\quad .\ .\ .\ .\ .\ .\ .\ .\ .\quad(3)
\]

\indent We will, however, take our problem in a more general form and set
\[
\frac{\mathrm{d}X}{\mathrm{d}u}=x,\qquad\frac{\mathrm{d}Y}{\mathrm{d}u}=y,\qquad\frac{\mathrm{d}Z}{\mathrm{d}u}=z
\]
assuming for now only that \(x,y,z\) are arbitrary given functions of the two variables \(X\) and \(Y\). Further differentiation gives

\SourceLeaf{326}%
\[
\begin{aligned}
\mathrm{d}x&=x^{\prime}\mathrm{d}X+x^{\prime\prime}\mathrm{d}Y\\
\mathrm{d}y&=y^{\prime}\mathrm{d}X+y^{\prime\prime}\mathrm{d}Y\\
\mathrm{d}z&=z^{\prime}\mathrm{d}X+z^{\prime\prime}\mathrm{d}Y
\end{aligned}
\]
and differentiating once more gives
\[
\begin{aligned}
\mathrm{d}x^{\prime}&=x^{\prime\prime\prime}\mathrm{d}X+x^{\prime\prime\prime\prime}\mathrm{d}Y,&\qquad \mathrm{d}x^{\prime\prime}&=x^{\prime\prime\prime\prime}\mathrm{d}X+x^{\mathrm{v}}\mathrm{d}Y\\
\mathrm{d}y^{\prime}&=y^{\prime\prime\prime}\mathrm{d}X+y^{\prime\prime\prime\prime}\mathrm{d}Y,&\mathrm{d}y^{\prime\prime}&=y^{\prime\prime\prime\prime}\mathrm{d}X+y^{\mathrm{v}}\mathrm{d}Y\\
\mathrm{d}z^{\prime}&=z^{\prime\prime\prime}\mathrm{d}X+z^{\prime\prime\prime\prime}\mathrm{d}Y,&\mathrm{d}z^{\prime\prime}&=z^{\prime\prime\prime\prime}\mathrm{d}X+z^{\mathrm{v}}\mathrm{d}Y
\end{aligned}
\]
Thus, insofar as \(Z\) is implicitly a function of \(u\) alone, we have
\[
\begin{aligned}
\frac{\mathrm{d}Z}{\mathrm{d}u}&=z\\
\frac{\mathrm{dd}Z}{\mathrm{d}u^2}&=xz^{\prime}+yz^{\prime\prime}\\
\frac{\mathrm{d}^3Z}{\mathrm{d}u^3}&=xx^{\prime}z^{\prime}+xy^{\prime}z^{\prime\prime}+x^{\prime\prime}yz^{\prime}+yy^{\prime\prime}z^{\prime\prime}+xxz^{\prime\prime\prime}+2xyz^{\prime\prime\prime\prime}+yyz^{\mathrm{v}}
\end{aligned}
\]

\indent The successive derivatives of \(X\) and \(Y\) can be developed in the same way, or derived directly from those of \(Z\) by replacing \(z\) with \(x\) and \(y\), respectively, with the same derivative marks, if any.

\Article{27}
Let the \textit{particular} values of the four quantities \(u,X,Y,Z\) at the two points to which our problem relates be, in that order,
\[
\begin{array}{lllll}
\text{for the first point}&R-\tfrac12r,&T+\tfrac12t,&B+\tfrac12b,&L+\tfrac12l\\
\text{for the second point}&R+\tfrac12r,&T-\tfrac12t,&B-\tfrac12b,&L-\tfrac12l
\end{array}
\]
and likewise let their values at the point midway between the two on the geodesic line be \(R,\mathrm{T},\mathrm{B},\mathrm{L}\), respectively. The italic letters \(T,B,L\) must therefore be carefully distinguished from the upright letters \(\mathrm{T},\mathrm{B},\mathrm{L}\).

Further, let the eighteen undetermined quantities that appear as functions of \(X\) and \(Y\)
\[
\begin{aligned}
&x,\ x^{\prime},\ x^{\prime\prime},\ x^{\prime\prime\prime},\ x^{\prime\prime\prime\prime},\ x^{\mathrm{v}}\\
&y,\ y^{\prime},\ y^{\prime\prime},\ y^{\prime\prime\prime},\ y^{\prime\prime\prime\prime},\ y^{\mathrm{v}}\\
&z,\ z^{\prime},\ z^{\prime\prime},\ z^{\prime\prime\prime},\ z^{\prime\prime\prime\prime},\ z^{\mathrm{v}}
\end{aligned}
\]

\SourceLeaf{327}%
take the particular values below under the substitution \(X=T,\ Y=B\)
\[
\begin{aligned}
&f,\ f^{\prime},\ f^{\prime\prime},\ f^{\prime\prime\prime},\ f^{\prime\prime\prime\prime},\ f^{\mathrm{v}}\\
&g,\ g^{\prime},\ g^{\prime\prime},\ g^{\prime\prime\prime},\ g^{\prime\prime\prime\prime},\ g^{\mathrm{v}}\\
&h,\ h^{\prime},\ h^{\prime\prime},\ h^{\prime\prime\prime},\ h^{\prime\prime\prime\prime},\ h^{\mathrm{v}}
\end{aligned}
\]
whereas they take the following values under the substitution \(X=\mathrm{T},\ Y=\mathrm{B}\)
\[
\begin{aligned}
&\mathrm{f},\ \mathrm{f}^{\prime},\ \mathrm{f}^{\prime\prime},\ \mathrm{f}^{\prime\prime\prime},\ \mathrm{f}^{\prime\prime\prime\prime},\ \mathrm{f}^{\mathrm{v}}\\
&\mathrm{g},\ \mathrm{g}^{\prime},\ \mathrm{g}^{\prime\prime},\ \mathrm{g}^{\prime\prime\prime},\ \mathrm{g}^{\prime\prime\prime\prime},\ \mathrm{g}^{\mathrm{v}}\\
&\mathrm{h},\ \mathrm{h}^{\prime},\ \mathrm{h}^{\prime\prime},\ \mathrm{h}^{\prime\prime\prime},\ \mathrm{h}^{\prime\prime\prime\prime},\ \mathrm{h}^{\mathrm{v}}
\end{aligned}
\]
By \textsc{Taylor}’s theorem, the value of \(Z\) for \(u=R-\frac12r\) expands into the series
\[
\mathrm{L}-\tfrac12r\mathord{.}\frac{\mathrm{d}Z}{\mathrm{d}u}+\tfrac18rr\mathord{.}\frac{\mathrm{dd}Z}{\mathrm{d}u^2}-\tfrac1{48}r^3\mathord{.}\frac{\mathrm{d}^3Z}{\mathrm{d}u^3}+\text{etc.}
\]
and its value for \(u=R+\frac12r\) into
\[
\mathrm{L}+\tfrac12r\mathord{.}\frac{\mathrm{d}Z}{\mathrm{d}u}+\tfrac18rr\mathord{.}\frac{\mathrm{dd}Z}{\mathrm{d}u^2}+\tfrac1{48}r^3\mathord{.}\frac{\mathrm{d}^3Z}{\mathrm{d}u^3}+\text{etc.}
\]
where the derivatives must take their particular values corresponding to \(u=R\), namely
\[
\begin{aligned}
\frac{\mathrm{d}Z}{\mathrm{d}u}&=\mathrm{h}\\
\frac{\mathrm{dd}Z}{\mathrm{d}u^2}&=\mathrm{fh}^{\prime}+\mathrm{gh}^{\prime\prime}\\
\frac{\mathrm{d}^3Z}{\mathrm{d}u^3}&=\mathrm{ff^{\prime}h}^{\prime}+\mathrm{fg^{\prime}h}^{\prime\prime}+\mathrm{f^{\prime\prime}gh}^{\prime}+\mathrm{gg^{\prime\prime}h}^{\prime\prime}+\mathrm{ffh}^{\prime\prime\prime}+2\mathrm{fgh}^{\prime\prime\prime\prime}+\mathrm{ggh}^{\mathrm{v}}
\end{aligned}
\]
Since these two values of \(Z\) are, respectively, \(=L+\frac12l\) and \(L-\frac12l\), we obtain
\begingroup\fontsize{10}{12}\selectfont
\[
\begin{aligned}
L={}&\mathrm{L}+\tfrac18(\mathrm{fh}^{\prime}+\mathrm{gh}^{\prime\prime})rr\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(4)\\
l={}&-\mathrm{h}r-\tfrac1{24}(\mathrm{ff^{\prime}h}^{\prime}+\mathrm{fg^{\prime}h}^{\prime\prime}+\mathrm{f^{\prime\prime}gh}^{\prime}+\mathrm{gg^{\prime\prime}h}^{\prime\prime}+\mathrm{ffh}^{\prime\prime\prime}+2\mathrm{fgh}^{\prime\prime\prime\prime}+\mathrm{ggh}^{\mathrm{v}})r^3\ .\ .\quad(5)
\end{aligned}
\]
\endgroup
where the first equation is accurate up to but excluding quantities of fourth order, and the second up to but excluding quantities of fifth order\footnote{The orders are measured by treating \(\frac ra\) as a quantity of first order. It is easy to see that the coefficients of \(r,\ rr,\ r^3\), and so on, implicitly contain the divisors \(a,\ aa,\ a^3\), and so on.}.

\SourceLeaf{328}%
\par\noindent\hspace*{\parindent} Consider that the expansion above assumes only that \(Z\) is a variable quantity depending on \(u\) and that its derivative \(\frac{\mathrm{d}Z}{\mathrm{d}u}=z\) is expressed by some function of \(X\) and \(Y\). The results obtained can therefore be carried over directly to any other variable in the same situation, in particular to \(X\) or \(Y\) itself. It suffices to replace \(L,\mathrm{L},l\) and the variously marked forms of \(\mathrm{h}\) with \(T,\mathrm{T},t\) and the corresponding forms of \(\mathrm{f}\), or with \(B,\mathrm{B},b\) and the corresponding forms of \(\mathrm{g}\), respectively. Thus equation (4), which is otherwise of no direct use here, first gives us the following two equations, likewise accurate up to but excluding fourth order.
\[
\begin{aligned}
T&=\mathrm{T}+\tfrac18(\mathrm{ff}^{\prime}+\mathrm{f}^{\prime\prime}\mathrm{g})rr\\
B&=\mathrm{B}+\tfrac18(\mathrm{fg}^{\prime}+\mathrm{gg}^{\prime\prime})rr
\end{aligned}
\]
From this we first infer that \(h\) and \(\mathrm{h}\), as the values of \(z\) obtained by substituting \(T\) and \(B\), or \(\mathrm{T}\) and \(\mathrm{B}\), for \(X\) and \(Y\), differ by a quantity of second order. This difference is determined, with accuracy up to but excluding fourth order, by the formula
\[
h=\mathrm{h}+\tfrac18(\mathrm{ff}^{\prime}+\mathrm{f}^{\prime\prime}\mathrm{g})rr\mathord{.}(\tfrac{\mathrm{d}z}{\mathrm{d}X})+\tfrac18(\mathrm{fg}^{\prime}+\mathrm{gg}^{\prime\prime})rr(\tfrac{\mathrm{d}z}{\mathrm{d}Y})
\]
where the partial derivatives \((\frac{\mathrm{d}z}{\mathrm{d}X})\) and \((\frac{\mathrm{d}z}{\mathrm{d}Y})\), or \(z^{\prime},z^{\prime\prime}\), are to take their particular values at \(X=\mathrm{T},\ Y=\mathrm{B}\), namely \(\mathrm{h}^{\prime}\) and \(\mathrm{h}^{\prime\prime}\). Thus, with accuracy up to the fourth order,
\[
\mathrm{h}=h-\tfrac18(\mathrm{ff^{\prime}h}^{\prime}+\mathrm{fg^{\prime}h}^{\prime\prime}+\mathrm{f^{\prime\prime}gh}^{\prime}+\mathrm{gg^{\prime\prime}h}^{\prime\prime})rr
\]
and substituting this value in equation (5) gives, with accuracy up to but excluding fifth order,
\[
\begin{aligned}
l={}&-hr+\tfrac1{24}(2\mathrm{ff^{\prime}h}^{\prime}+2\mathrm{fg^{\prime}h}^{\prime\prime}+2\mathrm{f^{\prime\prime}gh}^{\prime}+2\mathrm{gg^{\prime\prime}h}^{\prime\prime}\\
&\qquad-\mathrm{ffh}^{\prime\prime\prime}-2\mathrm{fgh}^{\prime\prime\prime\prime}-\mathrm{ggh}^{\mathrm{v}})r^3
\end{aligned}
\]

\indent For the same reasons that \(\mathrm{h}\) differs from \(h\), the quantities \(\mathrm{f},\mathrm{f}^{\prime},\mathrm{f}^{\prime\prime}\) and so on, \(\mathrm{g},\mathrm{g}^{\prime},\mathrm{g}^{\prime\prime}\) and so on, and \(\mathrm{h}^{\prime},\mathrm{h}^{\prime\prime}\) and so on will differ from \(f,f^{\prime},f^{\prime\prime}\) and so on, \(g,g^{\prime},g^{\prime\prime}\) and so on, and \(h^{\prime},h^{\prime\prime}\) and so on, respectively, by quantities of second order. In the expression just given for \(l\), one may therefore replace the former quantities with the latter without reducing the degree of accuracy. Thus, likewise with accuracy up to but excluding fifth order,

\SourceLeaf{329}%
\[
\begin{aligned}
l={}&-hr+\tfrac1{24}(2ff^{\prime}h^{\prime}+2f^{\prime\prime}gh^{\prime}+2fg^{\prime}h^{\prime\prime}+2gg^{\prime\prime}h^{\prime\prime}\\
&\qquad-ffh^{\prime\prime\prime}-2fgh^{\prime\prime\prime\prime}-ggh^{\mathrm{v}})r^3\ .\ .\quad(6)
\end{aligned}
\]
In view of the observation above, one may now also replace \(l\) in this equation with \(t\) or with \(b\), provided one substitutes as follows
\[
\begin{array}{rl}
\text{in place of}&h,\ h^{\prime},\ h^{\prime\prime},\ h^{\prime\prime\prime},\ h^{\prime\prime\prime\prime},\ h^{\mathrm{v}}\\
\text{in the first case}&f,\ f^{\prime},\ f^{\prime\prime},\ f^{\prime\prime\prime},\ f^{\prime\prime\prime\prime},\ f^{\mathrm{v}}\\
\text{and in the other}&g,\ g^{\prime},\ g^{\prime\prime},\ g^{\prime\prime\prime},\ g^{\prime\prime\prime\prime},\ g^{\mathrm{v}}
\end{array}
\]
which gives
\[
\begin{aligned}
t={}&-fr+\tfrac1{24}(2ff^{\prime}f^{\prime}+2f^{\prime}f^{\prime\prime}g+2ff^{\prime\prime}g^{\prime}+2f^{\prime\prime}gg^{\prime\prime}\\
&\qquad-fff^{\prime\prime\prime}-2ff^{\prime\prime\prime\prime}g-f^{\mathrm{v}}gg)r^3\ .\ .\quad(7)\\
b={}&-gr+\tfrac1{24}(2ff^{\prime}g^{\prime}+2f^{\prime\prime}gg^{\prime}+2fg^{\prime}g^{\prime\prime}+2gg^{\prime\prime}g^{\prime\prime}\\
&\qquad-ffg^{\prime\prime\prime}-2fgg^{\prime\prime\prime\prime}-ggg^{\mathrm{v}})r^3\ .\ .\quad(8)
\end{aligned}
\]

\Article{28}
The three formulas (6), (7), (8) already contain what is essential for solving our problem. To complete them, all that remains is a mechanical calculation, namely to derive the values of the various derivatives and substitute them. In this expansion we write at once, in place of the undetermined values \(x,x^{\prime}\) and so on, \(y\) and so on, the particular values corresponding to \(X=T,\ Y=B\), namely \(f,f^{\prime}\) and so on, \(g\) and so on. Setting, for brevity,
\[
\begin{aligned}
\cos B&=c\\
\sin B&=s\\
\BareRoot{(1-ee\sin B^2)}&=k
\end{aligned}
\]
we obtain the following eighteen values
\[
\begin{aligned}
f&=-\frac{k\sin T}{ac}\mathord{.}s\\
f^{\prime}&=-\frac{k\cos T}{ac}\mathord{.}s\\
f^{\prime\prime}&=-\frac{\sin T}{akcc}\mathord{.}(1-2eess+ees^4)\\
f^{\prime\prime\prime}&=+\frac{k\sin T}{ac}\mathord{.}s\\
f^{\prime\prime\prime\prime}&=-\frac{\cos T}{akcc}\mathord{.}(1-2eess+ees^4)\\
f^{\mathrm{v}}&=-\frac{\sin T}{ak^3c^3}\mathord{.}((2-3ee)s+(ee+2e^4)s^3-(2ee+e^4)s^5+e^4s^7)
\end{aligned}
\]

\SourceLeaf{330}%
\[
\begin{aligned}
g&=-\frac{k^3\cos T}{a(1-ee)}\\
g^{\prime}&=+\frac{k^3\sin T}{a(1-ee)}\\
g^{\prime\prime}&=+\frac{3kee\cos T}{a(1-ee)}\mathord{.}cs\\
g^{\prime\prime\prime}&=+\frac{k^3\cos T}{a(1-ee)}\\
g^{\prime\prime\prime\prime}&=-\frac{3kee\sin T}{a(1-ee)}\mathord{.}cs\\
g^{\mathrm{v}}&=+\frac{3ee\cos T}{a(1-ee)k}\mathord{.}(1-(2+2ee)ss+3ees^4)\\
h&=-\frac{k\sin T}{ac}\\
h^{\prime}&=-\frac{k\cos T}{ac}\\
h^{\prime\prime}&=-\frac{\sin T}{acck}\mathord{.}(1-ee)s\\
h^{\prime\prime\prime}&=+\frac{k\sin T}{ac}\\
h^{\prime\prime\prime\prime}&=-\frac{\cos T}{acck}\mathord{.}(1-ee)s\\
h^{\mathrm{v}}&=-\frac{(1-ee)\sin T}{ac^3k^3}\mathord{.}(1+ss-2ees^4)
\end{aligned}
\]

\Article{29}
We will now put the three equations (7), (8), (6) in the following form
\[
\begin{aligned}
t&=-fr(1+Frr)\\
b&=-gr(1+Grr)\\
l&=-hr(1+Hrr)
\end{aligned}
\]
\Needspace{12\baselineskip}
where
\[
\begin{aligned}
-fr&=\frac{k\sin T\mathord{.}\operatorname{tang}B}{a}\mathord{.}r\\
-gr&=\frac{k^3\cos T}{a(1-ee)}\mathord{.}r\\
-hr&=\frac{k\sin T}{a\cos B}\mathord{.}r
\end{aligned}
\]
are, respectively, the approximate values, accurate up to but excluding third order, of \(t,b,l\). For brevity we will denote them by \(\tau,\beta,\lambda\). Each of the quantities \(F,G,H\) is a sum of seven terms, namely

\SourceLeaf{331}%
\[
\begin{aligned}
F={}&-\tfrac1{12}f^{\prime}f^{\prime}-\frac{f^{\prime}f^{\prime\prime}g}{12f}-\tfrac1{12}f^{\prime\prime}g^{\prime}-\frac{f^{\prime\prime}gg^{\prime\prime}}{12f}+\tfrac1{24}ff^{\prime\prime\prime}+\tfrac1{12}f^{\prime\prime\prime\prime}g+\frac{f^{\mathrm{v}}gg}{24f}\\
G={}&-\frac{ff^{\prime}g^{\prime}}{12g}-\tfrac1{12}f^{\prime\prime}g^{\prime}-\frac{fg^{\prime}g^{\prime\prime}}{12g}-\tfrac1{12}g^{\prime\prime}g^{\prime\prime}+\frac{ffg^{\prime\prime\prime}}{24g}+\tfrac1{12}fg^{\prime\prime\prime\prime}+\tfrac1{24}gg^{\mathrm{v}}\\
H={}&-\frac{ff^{\prime}h^{\prime}}{12h}-\frac{f^{\prime\prime}gh^{\prime}}{12h}-\frac{fg^{\prime}h^{\prime\prime}}{12h}-\frac{gg^{\prime\prime}h^{\prime\prime}}{12h}+\frac{ffh^{\prime\prime\prime}}{24h}+\frac{fgh^{\prime\prime\prime\prime}}{12h}+\frac{ggh^{\mathrm{v}}}{24h}
\end{aligned}
\]

\Article{30}
The values of the seven terms of \(F\) are, in order
\[
\begin{aligned}
1)\quad&-\frac{kk\cos T^2}{12aacc}\mathord{.}ss\\
2)\quad&-\frac{kk\cos T^2}{12aa(1-ee)cc}\mathord{.}(1-2eess+ees^4)\\
3)\quad&+\frac{kk\sin T^2}{12aa(1-ee)cc}\mathord{.}(1-2eess+ees^4)\\
4)\quad&+\frac{eekk\cos T^2}{4aa(1-ee)^2}\mathord{.}(1-2eess+ees^4)\\
5)\quad&-\frac{kk\sin T^2}{24aacc}\mathord{.}ss\\
6)\quad&+\frac{kk\cos T^2}{12aa(1-ee)cc}\mathord{.}(1-2eess+ees^4)\\
7)\quad&+\frac{kk\cos T^2}{24aa(1-ee)^2cc}\mathord{.}(2-3ee+(ee+2e^4)ss-(2ee+e^4)s^4)
\end{aligned}
\]
Here terms 2 and 6 cancel each other. Terms 1, 4 and 7 combine to give
\[
+\frac{kk\cos T^2}{24aa(1-ee)^2}\mathord{.}(2+3ee+(2ee-12e^4)ss+5e^4s^4)
\]
while terms 3 and 5 combine to give
\[
+\frac{kk\sin T^2}{24aa(1-ee)cc}\mathord{.}(2-(1+3ee)ss+2ees^4)
\]
or, since \(2-(1+3ee)ss+2ees^4\) is identical to \(2cckk+(1-ee)ss\), they give
\[
+\frac{k^4\sin T^2}{12aa(1-ee)}+\frac{kk\sin T^2}{24aacc}\mathord{.}ss
\]
If one now also replaces \(\frac{k^4\sin T^2}{12aa(1-ee)}\) with
\[
\frac{k^4}{12aa(1-ee)}-\frac{k^4\sin T^2}{12aa(1-ee)}
\]
and combines everything, one obtains
\begingroup\fontsize{10}{12}\selectfont
\[
F=\frac{k^4}{12aa(1-ee)}+\frac{kk\sin T^2\operatorname{tang}B^2}{24aa}+\frac{kk\cos T^2}{24aa(1-ee)^2}\mathord{.}(5ee+(4ee-14e^4)ss+5e^4s^4)
\]
\endgroup

\SourceLeaf{332}%
and from this, in accordance with \(t=\tau(1+Frr)\),
\[
\begin{aligned}
t=\tau\{1+\frac{k^4}{12aa(1-ee)}\mathord{.}rr+\tfrac1{24}\tau\tau\\
{}+\frac1{24k^4}(5ee+(4ee-14e^4)ss+5e^4s^4)\beta\beta\}\quad .\ .\quad(9)
\end{aligned}
\]
\Article{31}
The seven terms of \(G\) have the following values
\[
\begin{aligned}
1)\quad&+\frac{kk\sin T^2}{12aacc}\mathord{.}ss\\
2)\quad&+\frac{kk\sin T^2}{12aa(1-ee)cc}\mathord{.}(1-2eess+ees^4)\\
3)\quad&-\frac{eekk\sin T^2}{4aa(1-ee)}\mathord{.}ss\\
4)\quad&-\frac{3e^4kk\cos T^2}{4aa(1-ee)^2}\mathord{.}ccss\\
5)\quad&-\frac{kk\sin T^2}{24aacc}\mathord{.}ss\\
6)\quad&+\frac{eekk\sin T^2}{4aa(1-ee)}\mathord{.}ss\\
7)\quad&-\frac{eekk\cos T^2}{8aa(1-ee)^2}\mathord{.}(1-(2+2ee)ss+3ees^4)
\end{aligned}
\]
Here terms 3 and 6 cancel each other. The remaining terms, grouped as 1, 2 and 5 and as 4 and 7, give
\[
\begin{aligned}
&+\frac{kk\sin T^2}{24aa(1-ee)cc}\mathord{.}(2+(1-5ee)ss+2ees^4)\\
&-\frac{eekk\cos T^2}{8aa(1-ee)^2}\mathord{.}(1-(2-4ee)ss-3ees^4)
\end{aligned}
\]
Since \(2+(1-5ee)ss+2ees^4\) is identical to \(2cckk+3(1-ee)ss\), the first term becomes
\[
\frac{k^4\sin T^2}{12aa(1-ee)}+\frac{kk\sin T^2}{8aacc}\mathord{.}ss
\]
If we split \(\frac{k^4\sin T^2}{12aa(1-ee)}\) into \(\frac{k^4}{12aa(1-ee)}-\frac{kk\cos T^2}{12aa(1-ee)}\mathord{.}(1-eess)\), combining all the terms gives
\[
\begin{aligned}
G={}&\frac{k^4}{12aa(1-ee)}+\frac{kk\sin T^2\operatorname{tang}B^2}{8aa}\\
&-\frac{kk\cos T^2}{24aa(1-ee)^2}\mathord{.}(2+ee-(8ee-14e^4)ss-9e^4s^4)
\end{aligned}
\]
and from this, in accordance with \(b=\beta(1+Grr)\),
\[
\begin{aligned}
b=\beta\{1+\frac{k^4}{12aa(1-ee)}\mathord{.}rr+\tfrac18\tau\tau\\
{}-\frac1{24k^4}\mathord{.}(2+ee-(8ee-14e^4)ss-9e^4s^4)\beta\beta\}\quad .\ .\quad(10)
\end{aligned}
\]

\SourceLeaf{333}%
\Article{32}
Finally, the seven terms of \(H\) have the following values
\[
\begin{aligned}
1)\quad&-\frac{kk\cos T^2}{aacc}\mathord{.}ss\\
2)\quad&-\frac{kk\cos T^2}{12aa(1-ee)cc}\mathord{.}(1-2eess+ees^4)\\
3)\quad&+\frac{kk\sin T^2}{12aacc}\mathord{.}ss\\
4)\quad&+\frac{eekk\cos T^2}{4aa(1-ee)}\mathord{.}ss\\
5)\quad&-\frac{kk\sin T^2}{24aacc}\mathord{.}ss\\
6)\quad&+\frac{kk\cos T^2}{12aacc}\mathord{.}ss\\
7)\quad&+\frac{kk\cos T^2}{24aa(1-ee)cc}\mathord{.}(1+ss-2ees^4)
\end{aligned}
\]
Terms 1 and 6 cancel each other. Combining the remaining terms gives
\[
H=\frac{kk\sin T^2}{24aacc}\mathord{.}ss-\frac{kk\cos T^2}{24aa(1-ee)}\mathord{.}(1-10eess)
\]
from which it follows, in accordance with \(l=\lambda(1+Hrr)\), that
\[
l=\lambda(1+\tfrac1{24}\tau\tau-\frac{1-ee}{24k^4}\mathord{.}(1-10eess)\beta\beta)\quad .\ .\ .\ .\ .\ .\quad(11)
\]

Formulas 9, 10, 11, which give the solution to our problem, differ from formulas III, II, I (Arts. 25, 24, 23) only in that the former have \(\tau\) and \(\beta\) inside the parentheses where the latter have \(t\) and \(b\). As is easy to see, this produces only fifth-order differences in the final results. The former formulas, as their derivation shows, are accurate up to but excluding fifth order. This proves that formulas I, II, III found by the first method (Arts. 23---25) have the same accuracy.

\Article{33}
For numerical computation, it is preferable to put formulas 9, 10, 11 in the following logarithmic form, which clearly preserves their degree of accuracy. Here \(M\) denotes the modulus of the chosen system of logarithms.

\SourceLeaf{334}%
\[
\begin{aligned}
\log t={}&\log\tau+\frac{Mk^4}{12aa(1-ee)}\mathord{.}rr+\tfrac1{24}M\tau\tau\\
&+\frac M{24k^4}(5ee+(4ee-14e^4)ss+5e^4s^4)\beta\beta\\
\log b={}&\log\beta+\frac{Mk^4}{12aa(1-ee)}\mathord{.}rr+\tfrac18M\tau\tau\\
&-\frac M{24k^4}(2+ee-(8ee-14e^4)ss-9e^4s^4)\beta\beta\\
\log l={}&\log\lambda+\tfrac1{24}M\tau\tau-\frac{(1-ee)M}{24k^4}(1-10eess)\beta\beta
\end{aligned}
\]

As is easy to see, all the formulas developed so far assume that the quantities \(t,\tau,b,\beta,l,\lambda\) are expressed in units of the radius. If these quantities are to be expressed in arcseconds and the same symbols are to be retained, the formulas for \(\tau,\beta,\lambda\) (Art. 29) must be given an additional factor \(\frac1\rho\). In equations 9, 10, 11, however, and in the logarithmic equations derived from them, the terms containing \(\tau\tau\) or \(\beta\beta\) must be given an additional factor \(\rho\rho\). Here \(\rho\), as in Arts. 16 and 19 above, denotes the length of an arc subtending one arcsecond in units of the radius. If we also retain \(\mu\) with the meaning used above, namely
\[
\mu=\tfrac1{12}M\rho\rho
\]
and abbreviate as follows
\[
\begin{aligned}
(1)&=\frac{k}{a\rho}\\
(2)&=\frac{k^3}{a(1-ee)\rho}\\
(3)&=\frac{Mk^4}{12aa(1-ee)}\\
(4)&=\frac{\mu}{2k^4}(5ee+(4ee-14e^4)ss+5e^4s^4)\\
(5)&=\frac{\mu}{2k^4}(2+ee-(8ee-14e^4)ss-9e^4s^4)\\
(6)&=\frac{(1-ee)\mu}{2k^4}(1-10eess)\\
(7)&=\tfrac12\mu
\end{aligned}
\]
then the following six formulas give our solution
\[
\begin{aligned}
\tau&=(1)r\sin T\operatorname{tang}B\\
\beta&=(2)r\cos T\\
\lambda&=(1)r\sin T\sec B\\
\log t&=\log\tau+(3)rr+(4)\beta\beta+(7)\tau\tau\\
\log b&=\log\beta+(3)rr-(5)\beta\beta+3(7)\tau\tau\\
\log l&=\log\lambda-(6)\beta\beta+(7)\tau\tau
\end{aligned}
\]

\SourceLeaf{335}%
\Article{34}
Of the seven coefficients (1), (2), and so on, the last is constant, with
\[
\log(7)=7{,}6287228032(-20)
\]
and
\[
\log3(7)=8{,}1058440580(-20)
\]
Once specific values are chosen for the dimensions of the ellipsoid, the other coefficients become functions of the latitude \(B\). They can therefore be tabulated with \(B\) as the argument. With such a table at hand, computation by this method is as convenient for the ellipsoid as it is for the sphere.

At the end of this memoir I include such a table for the zone from \(51^{0}\) to \(54^{0}\), in which the values of \(B\) advance by one minute at a time. I make the following remarks about it.

The table depends on the parameters of the ellipsoid only insofar as it uses a particular flattening, or a particular value of \(e\). This is the value obtained in the latest calculation by \textsc{Bessel}, and it is also the basis of the table appended to the first memoir (see Art. 5). To make the numerical value of \(a\) depend only on the flattening, the unit chosen is the ten-millionth part of the Earth’s meridian, in place of the toise or any other arbitrary measure. Thus \(a\) can be found directly from \(e\) by means of the equation
\[
\begin{aligned}
\pi a(1-\tfrac14ee-\frac{1\mathord{.}3}{4\mathord{.}16}e^4-\frac{1\mathord{.}3\mathord{.}15}{4\mathord{.}16\mathord{.}36}e^6\\
{}-\frac{1\mathord{.}3\mathord{.}15\mathord{.}35}{4\mathord{.}16\mathord{.}36\mathord{.}64}e^8
-\frac{1\mathord{.}3\mathord{.}15\mathord{.}35\mathord{.}63}{4\mathord{.}16\mathord{.}36\mathord{.}64\mathord{.}100}e^{10}-\text{and so on})\\
=20000000
\end{aligned}
\]
whose pattern is evident, or by means of the equivalent equation
\[
a=\frac{20000000}{\pi}(1+\tfrac14ee+\tfrac7{64}e^4+\tfrac{15}{256}e^6+\tfrac{579}{16384}\mathord{.}e^8+\tfrac{1515}{65536}e^{10}+\text{and so on})
\]
This gives the following results for that value of \(e\).
\[
\begin{aligned}
a&=6376851{,}447\\
\log a&=6{,}8046062999
\end{aligned}
\]
Of course, to use our table one must first express \(r\) in the same unit. To make this conversion, one must, using the value given by

\SourceLeaf{336}%
\textsc{Bessel} for \(a\) in toises (Art. 5), add the following to the logarithm if \(r\) was originally expressed in toises
\[
0{,}2897827662
\]
or, if \(r\) was originally given in French legal meters, subtract the following from the logarithm
\[
0{,}0000371638
\]

The terms containing the factors (3), (4), and so on can be regarded as corrections that turn the approximate logarithms \(\log\tau,\log\beta,\log\lambda\) into the corrected logarithms \(\log t,\log b,\log l\). In all cases for which our method is intended, these corrections are very small decimal fractions. Since the logarithms are usually computed to seven figures, it is convenient to obtain the corrections directly in units of the seventh decimal place. To do this, one multiplies the values assigned to coefficients (3), (4), and so on in the preceding article by ten million, or increases their logarithms by seven units. This is how they are entered in our table. Accordingly, we also set
\[
\begin{aligned}
\log(7)&=4{,}62872\ (-10)\\
\log3(7)&=5{,}10584\ (-10)
\end{aligned}
\]
Even with this change, (3), (4), (5), (6), like (1) and (2), are still proper fractions, so their logarithms are themselves negative. They appear in the table in the usual way, with ten units borrowed for every logarithm.

\Article{35}
Everything said above (Art. 20) about solving the same problem on the sphere applies almost unchanged, with only minor adjustments, to the use of our formulas to solve the problem posed at the beginning of this memoir. Denote the quantities actually given, namely the latitude and azimuth at the first point, by \(B^{0}\) and \(T^{0}\). First, starting from an approximate value of \(T\) (if no other information is available, %

\SourceLeaf{337}%
\(T^{0}\) may be used), apply the four formulas
\[
\begin{aligned}
\varbeta&=(2)r\cos T\\
B&=B^{0}-\tfrac12\varbeta\\
\tau&=(1)r\sin T\operatorname{tang}B\\
T&=T^{0}-\tfrac12\tau
\end{aligned}
\]
The value of (2) should be taken from the table with \(B\) as the argument. For the first calculation one can use \(B^{0}\), unless one thinks a closer value of \(B\) can be estimated in advance. Take the value of (1) from the table using the value of \(B\) just found.

Repeat the same calculation with the value of \(T\) obtained from the fourth equation, taking (1) and (2) from the table using the already improved \(B\). Repeat again if necessary until the result stabilizes, that is, until the fourth formula returns the same value of \(T\) that was last used as the starting point. Use only five-figure logarithms for all these calculations.

In subsequent repetitions, use seven-figure logarithms, include the logarithmic corrections to \(\log\tau\) and \(\log\beta\), and set \(B=B^{0}-\tfrac12b,\ T=T^{0}-\tfrac12t\). Only once this calculation has also given stable results should \(\lambda\) and \(l\) be calculated from the formulas at the end of Article 33. To illustrate these instructions, here are the main steps of an example based on the side Brocken-Inselsberg of the triangle, just as in the spherical calculation in Article 20 above.

In the calculation for the ellipsoid, the latitude of Brocken is
\[
=51^{0}\ 48^{\prime}\ 1^{\prime\prime}\ 9294=B^{0}
\]
and the azimuth of the side Brocken-Inselsberg is
\[
=5^{0}\ 42^{\prime}\ 21^{\prime\prime}\ 7699=T^{0}
\]
The logarithm of the side of the triangle in toises is the same to the seventh decimal place as in the conformal representation on the sphere, namely \(=4{,}7353929\). Hence, in the unit on which our auxiliary table is based, \(\log r=5{,}0251757\).

\SourceLeaf{338}%
\par\indent For the first approximation, set \(T=5^{0}\ 42^{\prime}\ 22^{\prime\prime}\) and take from the table with argument \(51^{0}\ 48^{\prime}\) the logarithmic value \((2)=8{,}51004\). This gives \(\varbeta=3412^{\prime\prime},\ B=51^{0} 19^{\prime}36^{\prime\prime}\). If one now sets \(\log(1)=8{,}50893\), one obtains \(\tau=425\) and \(T=5^{0}\ 38^{\prime}\ 49^{\prime\prime}\). A new calculation with this value, using the previously obtained value of \(B\) to set \(\log(2)=8{,}51007\), gives
\[
\varbeta=3413^{\prime\prime},\quad B=51^{0}\ 19^{\prime}\ 35^{\prime\prime},\quad\tau=420^{\prime\prime}\ 5,\quad T=5^{0}\ 38^{\prime}\ 51^{\prime\prime}\ 5
\]
With the value found for \(B\), take from the table
\[
\begin{aligned}
\log(1)&=8{,}5089337\\
\log(2)&=8{,}5100716\\
\log(3)&=1{,}94876\\
\log(4)&=3{,}32553\\
\log(5)&=4{,}92770\\
\log(6)&=4{,}61132
\end{aligned}
\]
With \(T=5^{0}\ 38^{\prime}\ 51^{\prime\prime}\ 5\), one first finds \(\log\varbeta=3{,}5331341\), or \(\varbeta=3412^{\prime\prime}\ 983\). Using \(\varbeta\) once more in place of \(b\) gives \(B=51^{0} 19^{\prime}35^{\prime\prime}\ 4379\). This in turn gives \(\log\tau=2{,}6238475\). Next, in units of the seventh decimal place, one finds
\[
\begin{aligned}
(3)rr&=99{,}80\\
(4)\beta\beta&=2{,}46\\
(5)\beta\beta&=98{,}62\\
(6)\beta\beta&=47{,}60\\
3(7)\tau\tau&=2{,}26\\
(7)\tau\tau&=0{,}75
\end{aligned}
\]
and from these the logarithmic corrections
\[
\begin{aligned}
\text{for}\quad\log\beta\quad .\ .\ .\ .\ .\quad&+\phantom{10}3\\
\log\tau\quad .\ .\ .\ .\ .\quad&+103\\
\log\lambda\quad .\ .\ .\ .\ .\quad&-\phantom{1}47
\end{aligned}
\]
One could have done this calculation using the earlier values of \(\log\beta\) and \(\log\tau\) and obtained the same result. With \(\log b=3{,}5331344\), the values \(b=3412^{\prime\prime}\ 985\) and \(B=51^{0} 19^{\prime}35^{\prime\prime}4369\)

\SourceLeaf{339}%
would then have followed at once. This makes no difference to \(\log\tau\), so we have \(\log t=2{,}6238578,\ t=420^{\prime\prime}\ 5889,\ T=5^{0} 38^{\prime}51^{\prime\prime}4755\). Repeating the calculation with this value of \(T\) would leave \(B\) unchanged. For \(\log\tau\) one would find \(2{,}6238470\), giving \(\log t=2{,}6238573,\ t=420^{\prime\prime}\ 5884\) and hence \(T=5^{0} 38^{\prime}51^{\prime\prime}4757\). Repeating the calculation once more with this value would give no change at all. Clearly, one could have stopped at the previous result, since with seven-figure logarithms the fourth decimal place of the second can still fluctuate by one or a few units. The final result is therefore
\[
\begin{gathered}
\text{Latitude of Inselsberg}=B^{0}-b=50^{0}\ 51^{\prime}\ 8^{\prime\prime}\ 9444\\
\text{Azimuth of the side Inselsberg-Brocken}=180^{0}+T^{0}-t\\
=185^{0}\ 35^{\prime}\ 21^{\prime\prime}\ 1815
\end{gathered}
\]
Finally, for the difference in longitude one finds
\[
\begin{aligned}
\log\lambda&=2{,}7313519\\
\log l&=2{,}7313472\\
l&=538^{\prime\prime}7002=0^{0}\ 8^{\prime}\ 58^{\prime\prime}\ 7002
\end{aligned}
\]

There is no need to repeat the remarks made at the end of Article 20, which still apply in full here.
\par\medskip\centerline{\rule{.25\textwidth}{.3pt}}

\clearpage
\SourceLeaf{340}
\pdfbookmark[0]{Table.}{en-geodaesie2-tafel}\hypertarget{en-geodaesie2-tafel}{}\zlabel{en-geodaesie2-tafel}
\thispagestyle{empty}
\vspace*{.32\textheight}
\begin{center}\Large TABLE.\end{center}
\clearpage

\clearpage
\SourceLeaf{342}
\begingroup
\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{5pt}
\GaussNewcommand{\arraystretch}{1.09}
\begin{center}
\begin{tabular}{||r||r|r|r|r|r|r||}
\hline\hline
\(B\)&\(\log(1)\)&\(\log(2)\)&\(\log(3)\)&\(\log(4)\)&\(\log(5)\)&\(\log(6)\)\\
\hline
\(51^{\circ}\ 0^{\prime}\) & \(8.5089417\) & \(8.5100959\) & \(1.94879\) & \(3.32421\) & \(4.92773\) & \(4.61145\)\\
\(1\) & \(13\) & \(47\) & \(79\) & \(27\) & \(73\) & \(45\)\\
\(2\) & \(09\) & \(34\) & \(79\) & \(34\) & \(73\) & \(44\)\\
\(3\) & \(05\) & \(22\) & \(79\) & \(41\) & \(72\) & \(43\)\\
\(4\) & \(8.5089401\) & \(8.5100909\) & \(78\) & \(48\) & \(72\) & \(43\)\\
\(5\) & \(8.5089397\) & \(8.5100897\) & \(78\) & \(55\) & \(72\) & \(42\)\\
\(6\) & \(93\) & \(85\) & \(78\) & \(61\) & \(72\) & \(41\)\\
\(7\) & \(88\) & \(72\) & \(78\) & \(68\) & \(72\) & \(41\)\\
\(8\) & \(84\) & \(60\) & \(78\) & \(75\) & \(72\) & \(40\)\\
\(9\) & \(80\) & \(47\) & \(78\) & \(82\) & \(71\) & \(39\)\\[3pt]
\(10\) & \(8.5089376\) & \(8.5100835\) & \(1.94877\) & \(3.32488\) & \(4.92771\) & \(4.61138\)\\
\(11\) & \(72\) & \(23\) & \(77\) & \(3.32495\) & \(71\) & \(38\)\\
\(12\) & \(68\) & \(8.5100810\) & \(77\) & \(3.32502\) & \(71\) & \(37\)\\
\(13\) & \(64\) & \(8.5100798\) & \(77\) & \(09\) & \(71\) & \(36\)\\
\(14\) & \(59\) & \(85\) & \(77\) & \(15\) & \(71\) & \(36\)\\
\(15\) & \(55\) & \(73\) & \(77\) & \(22\) & \(70\) & \(35\)\\
\(16\) & \(51\) & \(61\) & \(76\) & \(29\) & \(70\) & \(34\)\\
\(17\) & \(47\) & \(48\) & \(76\) & \(36\) & \(70\) & \(34\)\\
\(18\) & \(43\) & \(36\) & \(76\) & \(42\) & \(70\) & \(33\)\\
\(19\) & \(39\) & \(23\) & \(76\) & \(49\) & \(70\) & \(32\)\\[3pt]
\(20\) & \(8.5089335\) & \(8.5100711\) & \(1.94876\) & \(3.32556\) & \(4.92770\) & \(4.61132\)\\
\(21\) & \(31\) & \(8.5100699\) & \(76\) & \(63\) & \(69\) & \(31\)\\
\(22\) & \(26\) & \(86\) & \(75\) & \(69\) & \(69\) & \(30\)\\
\(23\) & \(22\) & \(74\) & \(75\) & \(76\) & \(69\) & \(29\)\\
\(24\) & \(18\) & \(61\) & \(75\) & \(83\) & \(69\) & \(29\)\\
\(25\) & \(14\) & \(49\) & \(75\) & \(90\) & \(69\) & \(28\)\\
\(26\) & \(10\) & \(37\) & \(75\) & \(3.32596\) & \(69\) & \(27\)\\
\(27\) & \(06\) & \(24\) & \(75\) & \(3.32603\) & \(68\) & \(27\)\\
\(28\) & \(8.5089302\) & \(12\) & \(74\) & \(10\) & \(68\) & \(26\)\\
\(29\) & \(8.5089298\) & \(8.5100600\) & \(74\) & \(17\) & \(68\) & \(25\)\\[3pt]
\(30\) & \(8.5089293\) & \(8.5100587\) & \(1.94874\) & \(3.32623\) & \(4.92768\) & \(4.61125\)\\
\(31\) & \(89\) & \(75\) & \(74\) & \(30\) & \(68\) & \(24\)\\
\(32\) & \(85\) & \(62\) & \(74\) & \(37\) & \(68\) & \(23\)\\
\(33\) & \(81\) & \(50\) & \(74\) & \(44\) & \(67\) & \(23\)\\
\(34\) & \(77\) & \(38\) & \(73\) & \(50\) & \(67\) & \(22\)\\
\(35\) & \(73\) & \(25\) & \(73\) & \(57\) & \(67\) & \(21\)\\
\(36\) & \(69\) & \(13\) & \(73\) & \(64\) & \(67\) & \(20\)\\
\(37\) & \(65\) & \(8.5100501\) & \(72\) & \(70\) & \(67\) & \(20\)\\
\(38\) & \(60\) & \(8.5100488\) & \(73\) & \(77\) & \(67\) & \(19\)\\
\(39\) & \(56\) & \(76\) & \(73\) & \(84\) & \(66\) & \(18\)\\[3pt]
\(40\) & \(8.5089252\) & \(8.5100463\) & \(1.94872\) & \(3.32691\) & \(4.92766\) & \(4.61118\)\\
\(41\) & \(48\) & \(51\) & \(72\) & \(3.32697\) & \(66\) & \(17\)\\
\(42\) & \(44\) & \(39\) & \(72\) & \(3.32704\) & \(66\) & \(16\)\\
\(43\) & \(40\) & \(26\) & \(72\) & \(11\) & \(66\) & \(16\)\\
\(44\) & \(36\) & \(14\) & \(72\) & \(17\) & \(66\) & \(15\)\\
\(45\) & \(32\) & \(0.5100402\) & \(72\) & \(24\) & \(65\) & \(14\)\\
\(46\) & \(27\) & \(8.5100389\) & \(71\) & \(31\) & \(65\) & \(14\)\\
\(47\) & \(23\) & \(77\) & \(71\) & \(37\) & \(65\) & \(13\)\\
\(48\) & \(19\) & \(65\) & \(71\) & \(44\) & \(65\) & \(12\)\\
\(49\) & \(15\) & \(52\) & \(71\) & \(51\) & \(65\) & \(11\)\\[3pt]
\(50\) & \(8.5089211\) & \(8.5100340\) & \(1.94871\) & \(3.32757\) & \(4.92765\) & \(4.61111\)\\
\hline\hline
\end{tabular}
\end{center}
\endgroup
\clearpage

\clearpage
\SourceLeaf{343}
\begingroup
\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{5pt}
\GaussNewcommand{\arraystretch}{1.09}
\begin{center}
\begin{tabular}{||r||r|r|r|r|r|r||}
\hline\hline
\(B\)&\(\log(1)\)&\(\log(2)\)&\(\log(3)\)&\(\log(4)\)&\(\log(5)\)&\(\log(6)\)\\
\hline
\(51^{\circ}\ 50^{\prime}\) & \(8.5089211\) & \(8.5100340\) & \(1.94871\) & \(3.32757\) & \(4.92765\) & \(4.61111\)\\
\(51\) & \(07\) & \(28\) & \(71\) & \(64\) & \(64\) & \(10\)\\
\(52\) & \(8.5089203\) & \(15\) & \(70\) & \(71\) & \(64\) & \(09\)\\
\(53\) & \(8.5089199\) & \(8.5100303\) & \(70\) & \(78\) & \(64\) & \(09\)\\
\(54\) & \(95\) & \(8.5100291\) & \(70\) & \(84\) & \(64\) & \(08\)\\
\(55\) & \(90\) & \(78\) & \(70\) & \(91\) & \(64\) & \(07\)\\
\(56\) & \(86\) & \(66\) & \(70\) & \(3.32798\) & \(64\) & \(07\)\\
\(57\) & \(82\) & \(54\) & \(70\) & \(3.32804\) & \(63\) & \(06\)\\
\(58\) & \(78\) & \(41\) & \(69\) & \(11\) & \(63\) & \(05\)\\
\(59\) & \(74\) & \(29\) & \(69\) & \(18\) & \(63\) & \(05\)\\[3pt]
\(52\ 0\) & \(8.5089170\) & \(8.5100217\) & \(1.94869\) & \(3.32824\) & \(4.92763\) & \(4.61104\)\\
\(1\) & \(66\) & \(8.5100204\) & \(69\) & \(31\) & \(63\) & \(03\)\\
\(2\) & \(62\) & \(8.5100192\) & \(69\) & \(38\) & \(63\) & \(02\)\\
\(3\) & \(58\) & \(80\) & \(69\) & \(44\) & \(62\) & \(02\)\\
\(4\) & \(53\) & \(67\) & \(68\) & \(51\) & \(62\) & \(01\)\\
\(5\) & \(49\) & \(55\) & \(68\) & \(58\) & \(62\) & \(00\)\\
\(6\) & \(45\) & \(43\) & \(68\) & \(64\) & \(62\) & \(4.61100\)\\
\(7\) & \(41\) & \(30\) & \(68\) & \(71\) & \(62\) & \(4.61099\)\\
\(8\) & \(37\) & \(18\) & \(68\) & \(78\) & \(62\) & \(98\)\\
\(9\) & \(33\) & \(8.5100106\) & \(68\) & \(84\) & \(61\) & \(98\)\\[3pt]
\(10\) & \(8.5089129\) & \(8.5100094\) & \(1.94868\) & \(3.32891\) & \(4.92761\) & \(4.61097\)\\
\(11\) & \(25\) & \(81\) & \(67\) & \(3.32898\) & \(61\) & \(96\)\\
\(12\) & \(21\) & \(69\) & \(67\) & \(3.32904\) & \(61\) & \(96\)\\
\(13\) & \(17\) & \(57\) & \(67\) & \(11\) & \(61\) & \(95\)\\
\(14\) & \(12\) & \(44\) & \(67\) & \(17\) & \(61\) & \(94\)\\
\(15\) & \(08\) & \(32\) & \(67\) & \(24\) & \(60\) & \(94\)\\
\(16\) & \(04\) & \(20\) & \(67\) & \(31\) & \(60\) & \(93\)\\
\(17\) & \(8.5089100\) & \(8.5100007\) & \(66\) & \(37\) & \(60\) & \(92\)\\
\(18\) & \(8.5089096\) & \(8.5099995\) & \(66\) & \(44\) & \(60\) & \(91\)\\
\(19\) & \(92\) & \(83\) & \(66\) & \(51\) & \(60\) & \(91\)\\[3pt]
\(20\) & \(8.5089088\) & \(8.5099971\) & \(1.94866\) & \(3.32957\) & \(4.92760\) & \(4.61090\)\\
\(21\) & \(84\) & \(58\) & \(66\) & \(64\) & \(59\) & \(89\)\\
\(22\) & \(80\) & \(46\) & \(66\) & \(71\) & \(59\) & \(89\)\\
\(23\) & \(76\) & \(34\) & \(65\) & \(77\) & \(59\) & \(88\)\\
\(24\) & \(71\) & \(21\) & \(65\) & \(84\) & \(59\) & \(87\)\\
\(25\) & \(67\) & \(8.5099909\) & \(65\) & \(90\) & \(59\) & \(87\)\\
\(26\) & \(63\) & \(8.5099897\) & \(65\) & \(3.32997\) & \(59\) & \(86\)\\
\(27\) & \(59\) & \(85\) & \(65\) & \(3.33004\) & \(58\) & \(85\)\\
\(28\) & \(55\) & \(72\) & \(65\) & \(10\) & \(58\) & \(85\)\\
\(29\) & \(51\) & \(60\) & \(64\) & \(17\) & \(58\) & \(84\)\\[3pt]
\(30\) & \(8.5089047\) & \(8.5099848\) & \(1.94864\) & \(3.33024\) & \(4.92758\) & \(4.61083\)\\
\(31\) & \(43\) & \(36\) & \(64\) & \(30\) & \(58\) & \(83\)\\
\(32\) & \(39\) & \(23\) & \(64\) & \(37\) & \(58\) & \(82\)\\
\(33\) & \(35\) & \(8.5099811\) & \(64\) & \(43\) & \(57\) & \(81\)\\
\(34\) & \(31\) & \(8.5099799\) & \(64\) & \(50\) & \(57\) & \(80\)\\
\(35\) & \(27\) & \(86\) & \(63\) & \(57\) & \(57\) & \(80\)\\
\(36\) & \(22\) & \(74\) & \(63\) & \(63\) & \(57\) & \(79\)\\
\(37\) & \(18\) & \(62\) & \(63\) & \(70\) & \(57\) & \(78\)\\
\(38\) & \(14\) & \(50\) & \(63\) & \(76\) & \(57\) & \(78\)\\
\(39\) & \(10\) & \(37\) & \(63\) & \(83\) & \(56\) & \(77\)\\[3pt]
\(40\) & \(8.5089006\) & \(8.5099725\) & \(1.94863\) & \(3.33090\) & \(4.92756\) & \(4.61076\)\\
\hline\hline
\end{tabular}
\end{center}
\endgroup
\clearpage

\clearpage
\SourceLeaf{344}
\begingroup
\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{5pt}
\GaussNewcommand{\arraystretch}{1.09}
\begin{center}
\begin{tabular}{||r||r|r|r|r|r|r||}
\hline\hline
\(B\)&\(\log(1)\)&\(\log(2)\)&\(\log(3)\)&\(\log(4)\)&\(\log(5)\)&\(\log(6)\)\\
\hline
\(52^{\circ}\ 40^{\prime}\) & \(8.5089006\) & \(8.5099725\) & \(1.94863\) & \(3.33090\) & \(4.92756\) & \(4.61076\)\\
\(41\) & \(8.5089002\) & \(13\) & \(62\) & \(3.33096\) & \(56\) & \(76\)\\
\(42\) & \(8.5088998\) & \(8.5099701\) & \(62\) & \(3.33103\) & \(56\) & \(75\)\\
\(43\) & \(94\) & \(8.5099688\) & \(62\) & \(09\) & \(56\) & \(74\)\\
\(44\) & \(90\) & \(76\) & \(62\) & \(16\) & \(56\) & \(74\)\\
\(45\) & \(86\) & \(64\) & \(62\) & \(22\) & \(55\) & \(73\)\\
\(46\) & \(82\) & \(52\) & \(62\) & \(29\) & \(55\) & \(72\)\\
\(47\) & \(78\) & \(40\) & \(61\) & \(36\) & \(55\) & \(72\)\\
\(48\) & \(73\) & \(27\) & \(61\) & \(42\) & \(55\) & \(71\)\\
\(49\) & \(69\) & \(15\) & \(61\) & \(49\) & \(55\) & \(70\)\\[3pt]
\(50\) & \(8.5088965\) & \(8.5099603\) & \(1.94861\) & \(3.33155\) & \(4.92755\) & \(4.61070\)\\
\(51\) & \(61\) & \(8.5099591\) & \(61\) & \(62\) & \(54\) & \(69\)\\
\(52\) & \(57\) & \(78\) & \(61\) & \(69\) & \(54\) & \(68\)\\
\(53\) & \(53\) & \(66\) & \(60\) & \(75\) & \(54\) & \(67\)\\
\(54\) & \(49\) & \(54\) & \(60\) & \(82\) & \(54\) & \(67\)\\
\(55\) & \(45\) & \(42\) & \(60\) & \(88\) & \(54\) & \(66\)\\
\(56\) & \(41\) & \(29\) & \(60\) & \(3.33195\) & \(54\) & \(65\)\\
\(57\) & \(37\) & \(17\) & \(60\) & \(3.33201\) & \(53\) & \(65\)\\
\(58\) & \(33\) & \(8.5099505\) & \(60\) & \(08\) & \(53\) & \(64\)\\
\(59\) & \(29\) & \(8.5099493\) & \(59\) & \(14\) & \(53\) & \(63\)\\[3pt]
\(53\ 0\) & \(8.5088925\) & \(8.5099481\) & \(1.94859\) & \(3.33221\) & \(4.92753\) & \(4.61063\)\\
\(1\) & \(20\) & \(68\) & \(59\) & \(28\) & \(53\) & \(62\)\\
\(2\) & \(16\) & \(56\) & \(59\) & \(34\) & \(53\) & \(61\)\\
\(3\) & \(12\) & \(44\) & \(59\) & \(41\) & \(52\) & \(61\)\\
\(4\) & \(08\) & \(32\) & \(59\) & \(47\) & \(52\) & \(60\)\\
\(5\) & \(04\) & \(20\) & \(59\) & \(54\) & \(52\) & \(59\)\\
\(6\) & \(8.5088900\) & \(8.5099407\) & \(58\) & \(60\) & \(52\) & \(59\)\\
\(7\) & \(8.5088896\) & \(8.5099395\) & \(58\) & \(67\) & \(52\) & \(58\)\\
\(8\) & \(92\) & \(83\) & \(58\) & \(73\) & \(52\) & \(57\)\\
\(9\) & \(88\) & \(71\) & \(58\) & \(80\) & \(51\) & \(57\)\\[3pt]
\(10\) & \(8.5088884\) & \(8.5099359\) & \(1.94858\) & \(3.33286\) & \(4.92751\) & \(4.61056\)\\
\(11\) & \(80\) & \(46\) & \(58\) & \(93\) & \(51\) & \(55\)\\
\(12\) & \(76\) & \(34\) & \(57\) & \(3.33299\) & \(51\) & \(54\)\\
\(13\) & \(72\) & \(22\) & \(57\) & \(3.33306\) & \(51\) & \(54\)\\
\(14\) & \(68\) & \(8.5099310\) & \(57\) & \(13\) & \(51\) & \(53\)\\
\(15\) & \(64\) & \(8.5099298\) & \(57\) & \(19\) & \(51\) & \(52\)\\
\(16\) & \(60\) & \(86\) & \(57\) & \(26\) & \(50\) & \(52\)\\
\(17\) & \(55\) & \(73\) & \(57\) & \(32\) & \(50\) & \(51\)\\
\(18\) & \(51\) & \(61\) & \(56\) & \(39\) & \(50\) & \(50\)\\
\(19\) & \(47\) & \(49\) & \(56\) & \(45\) & \(50\) & \(50\)\\[3pt]
\(20\) & \(8.5088843\) & \(8.5099237\) & \(1.94856\) & \(3.33352\) & \(4.92750\) & \(4.61049\)\\
\(21\) & \(39\) & \(25\) & \(56\) & \(58\) & \(50\) & \(48\)\\
\(22\) & \(35\) & \(13\) & \(56\) & \(65\) & \(49\) & \(48\)\\
\(23\) & \(31\) & \(8.5099200\) & \(56\) & \(71\) & \(49\) & \(47\)\\
\(24\) & \(27\) & \(8.5099188\) & \(55\) & \(78\) & \(49\) & \(46\)\\
\(25\) & \(23\) & \(76\) & \(55\) & \(84\) & \(49\) & \(46\)\\
\(26\) & \(19\) & \(64\) & \(55\) & \(91\) & \(49\) & \(45\)\\
\(27\) & \(15\) & \(52\) & \(55\) & \(3.33397\) & \(49\) & \(44\)\\
\(28\) & \(11\) & \(40\) & \(55\) & \(3.33404\) & \(48\) & \(44\)\\
\(29\) & \(07\) & \(27\) & \(55\) & \(10\) & \(48\) & \(43\)\\[3pt]
\(30\) & \(8.5088803\) & \(8.5099115\) & \(1.94854\) & \(3.33417\) & \(4.92748\) & \(4.61042\)\\
\hline\hline
\end{tabular}
\end{center}
\endgroup
\clearpage

\clearpage
\SourceLeaf{345}
\begingroup
\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{5pt}
\GaussNewcommand{\arraystretch}{1.09}
\begin{center}
\begin{tabular}{||r||r|r|r|r|r|r||}
\hline\hline
\(B\)&\(\log(1)\)&\(\log(2)\)&\(\log(3)\)&\(\log(4)\)&\(\log(5)\)&\(\log(6)\)\\
\hline
\(53^{\circ}\ 30^{\prime}\) & \(8.5088803\) & \(8.5099115\) & \(1.94854\) & \(3.33417\) & \(4.92748\) & \(4.61042\)\\
\(31\) & \(8.5088799\) & \(8.5099103\) & \(54\) & \(23\) & \(48\) & \(42\)\\
\(32\) & \(95\) & \(8.5099091\) & \(54\) & \(30\) & \(48\) & \(41\)\\
\(33\) & \(91\) & \(79\) & \(54\) & \(36\) & \(48\) & \(40\)\\
\(34\) & \(87\) & \(67\) & \(54\) & \(43\) & \(47\) & \(39\)\\
\(35\) & \(83\) & \(55\) & \(54\) & \(49\) & \(47\) & \(39\)\\
\(36\) & \(78\) & \(42\) & \(53\) & \(56\) & \(47\) & \(38\)\\
\(37\) & \(74\) & \(30\) & \(53\) & \(62\) & \(47\) & \(37\)\\
\(38\) & \(70\) & \(18\) & \(53\) & \(69\) & \(47\) & \(37\)\\
\(39\) & \(66\) & \(8.5099006\) & \(53\) & \(75\) & \(47\) & \(36\)\\[3pt]
\(40\) & \(8.5088762\) & \(8.5098994\) & \(1.94853\) & \(3.33481\) & \(4.92746\) & \(4.61035\)\\
\(41\) & \(58\) & \(82\) & \(53\) & \(88\) & \(46\) & \(35\)\\
\(42\) & \(54\) & \(70\) & \(53\) & \(3.33494\) & \(46\) & \(34\)\\
\(43\) & \(50\) & \(58\) & \(52\) & \(3.33501\) & \(46\) & \(33\)\\
\(44\) & \(46\) & \(45\) & \(52\) & \(07\) & \(46\) & \(33\)\\
\(45\) & \(42\) & \(33\) & \(52\) & \(14\) & \(46\) & \(32\)\\
\(46\) & \(38\) & \(21\) & \(52\) & \(20\) & \(45\) & \(31\)\\
\(47\) & \(34\) & \(8.5098909\) & \(52\) & \(27\) & \(45\) & \(31\)\\
\(48\) & \(30\) & \(8.5098897\) & \(52\) & \(33\) & \(45\) & \(30\)\\
\(49\) & \(26\) & \(85\) & \(51\) & \(40\) & \(45\) & \(29\)\\[3pt]
\(50\) & \(8.5088722\) & \(8.5098873\) & \(1.94851\) & \(3.33546\) & \(4.92745\) & \(4.61029\)\\
\(51\) & \(18\) & \(61\) & \(51\) & \(53\) & \(45\) & \(28\)\\
\(52\) & \(14\) & \(49\) & \(51\) & \(59\) & \(44\) & \(27\)\\
\(53\) & \(10\) & \(36\) & \(51\) & \(65\) & \(44\) & \(27\)\\
\(54\) & \(06\) & \(24\) & \(51\) & \(72\) & \(44\) & \(26\)\\
\(55\) & \(8.5088702\) & \(12\) & \(50\) & \(78\) & \(44\) & \(25\)\\
\(56\) & \(8.5088698\) & \(8.5098800\) & \(50\) & \(85\) & \(44\) & \(25\)\\
\(57\) & \(94\) & \(8.5098788\) & \(50\) & \(91\) & \(44\) & \(24\)\\
\(58\) & \(90\) & \(76\) & \(50\) & \(3.33598\) & \(43\) & \(23\)\\
\(59\) & \(86\) & \(64\) & \(50\) & \(3.33604\) & \(43\) & \(23\)\\[3pt]
\(54^{\circ}\ 0\) & \(8.5088682\) & \(8.5098752\) & \(1.94850\) & \(3.33611\) & \(4.92743\) & \(4.61022\)\\
\multicolumn{7}{||c||}{\rule{0pt}{140pt}}\\
\hline\hline
\end{tabular}
\end{center}
\endgroup
\clearpage

\fancyhead[L]{\small NOTICES.}
\SourceLeaf{346}
\pdfbookmark[0]{Notices. Disquisitiones generales circa superficies curvas.}{en-anzeigen-curvas}\hypertarget{en-anzeigen-curvas}{}\zlabel{en-anzeigen-curvas}
\begin{center}
\Large NOTICES.\par\medskip
\normalsize\rule{.85\textwidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad 5 November 1827.\par
\rule{.85\textwidth}{.3pt}
\end{center}
\hspace*{\parindent}On 8 October, Court Councillor \textsc{Gauss} submitted a lecture to the Royal Society.
\begin{center}\textit{Disquisitiones generales circa superficies curvas.}\end{center}
\hspace*{\parindent}Geometers have devoted much work to general investigations of curved surfaces, and their findings account for a substantial part of higher geometry. Yet the subject remains so far from exhausted that one can say that only a small part of a remarkably fertile field has so far been cultivated. Some years ago the author sought a new way into this branch of study by solving the problem of finding every representation of a given surface on another for which the smallest parts remain similar. The purpose of the present memoir is to open up further perspectives and develop some of the new truths thereby made accessible. We will give an account here of what can be made clear without going into too much detail. We must point out in advance, however, that both the new concepts and the theorems still need restrictions or more precise specifications in some cases if the greatest generality is to be covered. We must pass over those qualifications here.

\SourceLeaf{347}%
\par\indent When an investigation involves many directions of straight lines in space, it helps to represent the directions by points on the surface of a fixed sphere. These points are the endpoints of radii drawn parallel to the respective lines. The center and radius of this \textit{auxiliary sphere} are entirely arbitrary. The unit of length can serve as its radius. This is essentially the method used constantly in astronomy, where all directions are referred to an imaginary celestial sphere of infinitely large radius. Spherical trigonometry and several other theorems can then solve the problems that arise in comparing the various directions. The author has added a new theorem to these that can often be applied.

If one represents the direction of the normal erected at each point of a curved surface by the corresponding point on the sphere, using the method just described, then each point on the curved surface has a corresponding point on the surface of the auxiliary sphere. Generally speaking, a line on the curved surface then corresponds to a line on the auxiliary sphere, and a patch of the former surface to a patch of the latter. The less a patch departs from a plane, the smaller its corresponding patch on the sphere. The area of the corresponding spherical patch therefore suggests itself as a measure of the total curvature to be assigned to the patch of the curved surface. The author accordingly calls this area the \textit{total curvature} of the corresponding patch of the curved surface. Along with size, the \textit{orientation} of the parts also matters. Regardless of their relative sizes, the two patches may have similar or reversed orientations. A positive or negative sign before the total curvature can distinguish these cases. The distinction has a definite meaning only if the figures are taken on specified sides of the two surfaces. The author takes the outside of the sphere and the side of the curved surface on which the normal is erected. It follows that the sign is positive for convex-convex or concave-concave surfaces, which are essentially alike, and %

\SourceLeaf{348}%
negative for concave-convex surfaces. If the patch under consideration consists of parts of different kinds in this respect, further specifications are needed and must be passed over here.

Comparing the areas of corresponding patches of the curved surface and the auxiliary sphere leads to a new concept, much as comparing volume and mass leads to the concept of density. The author calls the value of a fraction the \textit{measure of curvature} at a point on the curved surface. Its denominator is the area of an infinitely small patch of the curved surface at that point. Its numerator is the area of the corresponding patch of the auxiliary sphere, or the total curvature of that element. One can see that, in the author's sense, total curvature and measure of curvature on curved surfaces are analogous, respectively, to amplitude and curvature itself for curved lines. He had reservations about transferring the latter terms to curved surfaces, since they owe their acceptance more to habit than to fitness. The names themselves are less important than having substantive theorems to justify introducing them.

The problem of finding the measure of curvature at each point of a curved surface takes different forms according to how the surface is specified. The simplest is to distinguish points in space by three rectangular coordinates \(x,y.\ z\) and express one coordinate as a function of the other two. This gives the simplest expression for the measure of curvature. It also reveals a remarkable connection between this measure and the curvatures of the curves formed by intersecting the surface with planes normal to it. As is well known, \textsc{Euler} first showed that there are two such cutting planes, themselves at right angles to one another, with the greatest radius of curvature in one and the smallest in the other, or more precisely, with the two extreme curvatures occurring in them. The expression for the measure of curvature just mentioned shows that it equals a fraction with numerator one and denominator the product of the two extreme radii of curvature. The expression for the measure of curvature is less simple when

\SourceLeaf{349}%
the curved surface is specified by an equation relating \(x,y,z\). It becomes more complicated still when the surface is specified by expressing \(x,y,z\) as functions of two new variables \(p,q\). In this last case the expression contains fifteen elements, namely the first and second partial derivatives of \(x,y,z\) with respect to \(p\) and \(q\). Its chief importance is that it leads to another expression, which ranks among the most remarkable results of this theory. When the curved surface is specified in this way, the general expression for any line element on it,
\[
\text{or for}\quad\BareRoot(\mathrm{d}x^2+\mathrm{d}y^2+\mathrm{d}z^2),\quad\text{takes the form}\quad\BareRoot(E\mathrm{d}x^2+2F\mathrm{d}x\mathord{.}\mathrm{d}y+G\mathrm{d}y^2)
\]
where \(E,F.\ G\) are in turn functions of \(p\) and \(q\). The new expression for the measure of curvature contains only these quantities and their first and second partial derivatives. Thus the general expression for a line element alone suffices to determine the measure of curvature, independently of the expressions for the coordinates \(x,y,z\) themselves. A direct consequence is the remarkable theorem that if a curved surface, or a patch of it, can be developed onto another surface, the measure of curvature at every point remains unchanged after the development. A special case follows. On a curved surface that can be developed onto a plane, the measure of curvature is everywhere \(=0\). This immediately gives the characteristic equation of surfaces that can be developed onto a plane, where \(z\) is regarded as a function of \(x\) and \(y\),
\[
\frac{\mathrm{dd}z}{\mathrm{d}x^2}\mathord{.}\frac{\mathrm{dd}z}{\mathrm{d}y^2}-(\frac{\mathrm{dd}z}{\mathrm{d}x\mathord{.}\mathrm{d}y})^2=0
\]
an equation known for a long time, although in the author's judgment a proof with the required rigor had yet to be given.

These results suggest a new way of looking at the theory of curved surfaces, opening up a wide field of inquiry that is still wholly uncultivated. If one treats surfaces as bodies with one vanishing dimension, setting aside their role as boundaries of bodies, and regards them as flexible and inextensible, one sees that two essentially different kinds of

\SourceLeaf{350}%
relations must be distinguished. Some presuppose a definite shape of the surface in space. Others are independent of the different shapes the surface can take. The latter are the subject here. As the preceding discussion shows, the measure of curvature belongs to this class. The same is true, as one can readily see, of the study of figures drawn on the surface, their angles, areas and total curvature, of joining points by shortest lines, and of similar questions. All such investigations must start from the premise that the nature of the curved surface itself is given by the expression for an arbitrary line element of the form \(\BareRoot(E\mathrm{d}p^2+2F\mathrm{d}p\mathord{.}\mathrm{d}q+G\mathrm{d}q^2)\). In the present memoir the author has included some of the investigations he has pursued in this field for several years. He has limited himself to those that remain close to the starting point and some of which can serve as general tools for many further investigations. In our notice we must narrow the scope further and give just a few examples. The following theorems may serve.

If infinitely many shortest lines of equal length start from a single point on a curved surface, the line through their endpoints intersects each of them at right angles. If shortest lines of equal length are drawn from each point of an arbitrary line on a curved surface, perpendicular to that line, then they are also all perpendicular to the line joining their other endpoints. Both theorems, the second of which can be viewed as a generalization of the first, are proved analytically and by simple geometric arguments. \textit{The sum of the angles of a triangle formed by shortest lines exceeds two right angles by the total curvature of the triangle.} The unit for angles is taken to be the angle subtended by an arc equal to the radius \((57^{0}\ 17^{\prime}\ 45^{\prime\prime})\). For total curvature as a patch of the auxiliary sphere, the unit is the area of a square whose side equals the radius of that sphere. This important theorem can clearly be stated another way. The excess of the angles of a triangle formed by shortest lines over two right angles is to eight right angles as the corresponding patch of the surface of the %

\SourceLeaf{351}%
auxiliary sphere, which gives the triangle's total curvature, is to the entire surface of that sphere. In general, the excess of the angles of a polygon with \(n\) sides over \(2n-4\) right angles equals its total curvature if its sides are shortest lines.

At the end of the memoir the general investigations developed there are applied to triangles formed by shortest lines. We give only a couple of the main theorems here. Let \(a,b,c\) be the sides of such a triangle, regarded as quantities of first order, \(A,B,C\) the opposite angles, \(\alpha,\beta,\gamma\) the measures of curvature at the vertices, and \(\sigma\) the area of the triangle. Apart from quantities of fourth order, \(\tfrac13(\alpha+\beta+\gamma)\sigma\) is the excess of the sum \(A+B+C\) over two right angles. To the same accuracy, the angles of a plane straight-sided triangle with sides \(a,b,c\) are, in order,
\[
\begin{aligned}
&A-\tfrac1{12}(2\alpha+\beta+\gamma)\sigma\\
&B-\tfrac1{12}(\alpha+2\beta+\gamma)\sigma\\
&C-\tfrac1{12}(\alpha+\beta+2\gamma)\sigma
\end{aligned}
\]
It is immediately clear that the last theorem generalizes the familiar one first stated by \textsc{Legendre}. According to that theorem, apart from quantities of fourth order, one obtains the angles of the straight-sided triangle by reducing each angle of the spherical triangle by one third of the spherical excess. On a nonspherical surface one must therefore apply unequal reductions to the angles, and the inequality is generally a quantity of third order. If, however, the entire surface departs only slightly from a sphere, the inequality also involves a factor of the order of that departure. It is unquestionably important for higher geodesy to be able to calculate these inequalities and thereby be fully assured that they are imperceptible for all measurable triangles on Earth's surface. For example, in the largest triangle of the author's triangulation, whose largest side is nearly 15 geographical miles long and whose angle sum exceeds two right angles by nearly 15 seconds, the three reductions of the angles to %

\SourceLeaf{352}%
those of a straight-sided triangle are \(4^{\prime\prime}95113,\ 4^{\prime\prime}95104,\ 4^{\prime\prime}95131\). The author also derived the fourth-order terms missing from the expressions above. They take a very simple form for the sphere. For measurable triangles on Earth's surface they are imperceptible, however. In the example just given they would have decreased the first reduction by only two units in the fifth decimal place and increased the third by the same amount.


\pdfbookmark[0]{Notices. Investigations into Topics in Higher Geodesy. 1843.}{en-anzeigen-geodaesie-erste}\hypertarget{en-anzeigen-geodaesie-erste}{}\zlabel{en-anzeigen-geodaesie-erste}
\begin{center}
\rule{.85\textwidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad 6 November 1843.\par
\rule{.85\textwidth}{.3pt}
\end{center}
\hspace*{\parindent}On 23 October, Court Councillor \textsc{Gauss} submitted a lecture to the Royal Society under the title
\begin{center}\textit{Investigations into Topics in Higher Geodesy},\end{center}
\noindent of which a short account will be given here.

In the trigonometrical part of the degree measurement that the author carried out in 1821---1827, and in the later trigonometrical surveys connected with it that extended over the whole Kingdom of Hanover, he took a different course from the usual one. This applied to the way the measurements were made, and even more to their subsequent mathematical treatment and the derivation of results from them. Some of Court Councillor \textsc{Gauss}'s distinctive methods have already been made public, partly by him in several papers published long ago and partly by others who learned of the methods in conversation or by letter and applied them in their own trigonometrical measurements. But the more substantial part of these methods has yet to be presented. These are the methods that differ most from those in common use and require a deeper mathematical grounding to be understood. The author had intended, once the measurements were entirely finished, to present the measurements themselves and all the procedures he had used in a separate work. Circumstances that need no explanation here have deferred that plan for the time being, so he has chosen instead to publish, in a series of separate memoirs, what is distinctive about his approach in the %

\SourceLeaf{353}%
theoretical part. This has the further advantage that some investigations of interest in their own right, which are closely related to the others, prepare the way for them and shed more light on them, can be developed in greater detail than would have been consistent with treating the topics uniformly under the earlier plan. This holds even where those investigations had no direct application in the measurements in question.

The investigation that forms the subject of the present \textit{first} memoir belongs in particular to this class. The main part of the memoir consists of a method by which a triangulation network on the surface of an ellipsoid of revolution can be calculated as if it lay on a sphere, without any loss of accuracy. The method rests on the solution of a much broader problem. The author gave the solution in a memoir written in 1822 and brought into print by Conference Councillor \textsc{Schumacher} in the third fascicle of the \textit{Astronomische Abhandlungen}, under the title \textit{Allgemeine Auflösung der Aufgabe, die Theile einer gegebenen Fläche auf einer andern gegebenen Fläche so abzubilden, dass die Abbildung dem Abgebildeten in den kleinsten Theilen ähnlich wird.} For brevity, and because these representations of one surface on another are such a rich resource for calculations in higher geodesy that they well deserve a name of their own, the author has called those that meet the stated condition \textit{conformal mappings}. Thus the otherwise vague adjective is always to be understood here in a precisely defined sense. \textsc{Mercator}'s projection and the stereographic projection are familiar examples of conformal mappings of the sphere onto the plane.

It scarcely needs to be pointed out that similarity in the smallest (infinitesimal) parts must be carefully distinguished from similarity in all finite parts. The latter can be attained only in special cases, when the first surface can be developed onto the second itself or onto a surface similar to it. In general, however, when conformality consists \textit{only} in the similarity of the smallest parts, the \textit{scale ratio}, that is, the ratio of corresponding infinitesimal lines on the two surfaces to one another, is a number that %

\SourceLeaf{354}%
varies from place to place on the surfaces. In \textsc{Mercator}'s projection, for example, the scale ratio is greater the farther the places in question are from the equator. In the stereographic projection it is greater the farther they are from the viewpoint.

There are infinitely many conformal mappings of any given surface onto another given surface. The general solution comprises them all by including an arbitrary function, which can be chosen at will or to suit the purpose at hand. If only part of one surface is to be mapped, it is generally best to choose a conformal mapping in which the variation in the scale ratio stays within the narrowest possible limits over the region to be mapped.

The problem of mapping the ellipsoid conformally onto the sphere is treated in its own right among the examples in the work cited. Two particular solutions are given alongside the general solution. One is especially suited to mapping the whole ellipsoid. The other is much better suited to the case in which only a moderate portion of the Earth's surface, regarded as ellipsoidal, is to be mapped conformally onto a sphere, as is always the case in specific applications to geodesy. An example given in that work shows how well this second mapping meets the requirement stated above. Within a zone spanning five degrees of latitude, the variation in the scale ratio is only~\(\frac1{530000}\). That work also sketches the main features of the method by which a conformal mapping can in general be used to calculate a triangulation network. The detailed execution and the application to this particular mapping were left for later treatment.

The present memoir is meant to fulfill this obligation, though in a somewhat different way from the one originally envisaged. It takes as its basis a third particular solution of the problem, different from the one just mentioned, which achieves the intended purpose even more fully. In these pages we must content ourselves with giving only a general idea of it.

\SourceLeaf{355}%
\par\indent When a triangulation network on the spheroid, whose sides are so-called geodesic lines, is mapped conformally onto the sphere, it is represented by a corresponding triangulation network. As follows directly from the meaning of conformality, its angles are \textit{exactly} equal to the corresponding angles in the original network. Its sides, though very close to great-circle arcs, differ from them in the strict mathematical sense. Suppose these deviations can be made negligible throughout the entire network at the accuracy required for the calculation. Then, once one side of the spheroidal network has been mapped onto the sphere, the whole network can clearly be calculated directly as an ordinary spherical triangulation. Only at the end is it necessary to convert from longitudes and latitudes on the sphere back to longitudes and latitudes on the spheroid, if the final results of the measurements are wanted in that form. This conversion can be made either with the formulas provided by the chosen mapping or with a table calculated in advance. If, on the other hand, the deviation is large enough to be worth taking into account, each angle obtained from the measurements will first need a small reduction before the precise calculation on the sphere. This will add little to the work if the numerical values of the reductions can be calculated easily.

With the mapping developed in this memoir, the deviation of the curve that represents a geodesic arc on the sphere from the great-circle arc between the same endpoints can always be treated as negligible near a certain parallel (the standard parallel). This parallel can be chosen at will. If one sets up the entire calculation oneself from the beginning for a given triangulation network, the most suitable choice may be to put the parallel roughly through the middle of the whole network. The farther one goes north or south from this standard parallel. the greater these deviations may become. which, in addition, depend both on the lengths of the triangle sides and on their orientation relative to the meridian. Even at a very considerable distance from the standard parallel, however, they are always still so %

\SourceLeaf{356}%
small that for most measurements one will hardly consider them worth even the slight trouble of taking them into account.

The memoir fully develops the theory of all these calculations and others related to them, illustrates it with a worked example from start to finish, and supplies an auxiliary table. The table is intended in the first instance for the zone containing the Hanoverian triangulation network, but it can also be used directly for surveys that extend far beyond that zone. It spans twelve degrees of latitude, with the chosen standard parallel at \(52^{0}\,40^{\prime}\) latitude in the middle. The table is calculated to an accuracy sufficient even for a triangulation network to be calculated with ten-figure logarithms, and thus to much greater accuracy than will be retained in most cases. Still, the slight saving in space that would have resulted from dropping a couple of decimal places seemed too small to justify leaving any out in print.

What is perceptible and what is imperceptible in calculations are relative notions. It is therefore worth putting a definite measure on them with a couple of examples taken from the memoir.

The largest triangle in the Hanoverian triangulation network, which is also the farthest from the standard parallel, is the triangle formed by Brocken, Hohenhagen and Inselsberg. It therefore also contains the largest values of the direction reductions. They occur on the Hohenhagen-Inselsberg side, where the azimuth reduction is \(-0^{\prime\prime}00332\) at the first endpoint and \(+0^{\prime\prime}00428\) at the other. In the entire network there are only two other triangle sides for which the reductions exceed \(0^{\prime\prime}001\). On all the remaining sides they stay below that amount.

The largest principal triangle in the trigonometrical surveys of Switzerland is the one between Chasseral, Suchet and Berra. It just reaches the southern limit of the auxiliary table, so the direction reductions can still be calculated with it. The largest reduction is the one that applies to the azimuth of Chasseral at Suchet, and it amounts to \(+0^{\prime\prime}06221\).

It follows that throughout the zone containing the Hanoverian triangulation network, the reduction can be left out entirely when the calculation is carried to

\SourceLeaf{357}%
hundredths of a second, and that even throughout the twelve-degree zone covered by the auxiliary table, the reductions can be left out when only tenths of a second are recorded in the calculation.


\Needspace{11\baselineskip}
\pdfbookmark[0]{Notices. Investigations into Topics in Higher Geodesy. 1846.}{en-anzeigen-geodaesie-zweite}\hypertarget{en-anzeigen-geodaesie-zweite}{}\zlabel{en-anzeigen-geodaesie-zweite}
\begin{center}
\rule{.85\textwidth}{.3pt}\par
Nachrichten von der K. Gesellschaft der Wissenschaften zu Göttingen.\par 28 September 1846.\par
\rule{.85\textwidth}{.3pt}
\end{center}
\hspace*{\parindent}On 1\textsuperscript{st} September, Privy Court Councillor \textsc{Gauss} submitted a lecture to the Royal Society of Sciences under the title
\begin{center}\textit{Investigations into Topics in Higher Geodesy, Second Memoir},\end{center}
\noindent whose contents and connection with the first memoir are to be briefly described here.

The first memoir presented a new method for treating geodetic measurements. Its main feature is that most calculations are carried out just as, or almost as, they would be if the triangulation network lay on a sphere instead of a spheroid, with no loss whatsoever in the utmost accuracy of the results. One of the principal problems in geodetic calculation starts from the length of a triangle side that is a geodesic line, the latitude of one endpoint, and the azimuth at which the other endpoint appears from it. The aim is to determine the latitude of that other endpoint, the azimuth of the side there, and the difference in longitude between the two points. With the method just described, this reduces to solving a spherical triangle. Nevertheless, a couple of pages in that memoir are devoted to the problem because the ordinary formulas of spherical trigonometry would not always give the results quite sufficient accuracy unless logarithms with more digits were used. Certain transformations of those formulas therefore become necessary. Moreover, the sides of triangles whose angles are actually measured can only ever be small quantities compared with the dimensions of the %

\SourceLeaf{358}%
Earth as a whole. This allows transformations of the formulas that make them much more flexible and convenient. Indeed, although the transformed formulas are really only approximations, they can give as much or even more accuracy than the strictly exact formulas. This is something one. will not find paradoxical when one considers that the exact formulas must in any case be applied with the aid of trigonometrical tables, whose accuracy is finite and limited by the number of decimal digits. Among the various formulas given for this purpose in the first memoir, the combination at its close is especially noteworthy. It expresses the relationship between the six quantities in the most convenient form for calculation and gives more than enough accuracy even for the largest triangles that can actually be measured. This was bound to create a desire for analogous formulas that apply directly to the ellipsoid, and developing them is the main subject of the present \textit{second} memoir.

The formulas for the sphere mentioned above were found using entirely elementary propositions. Finding their counterparts on the ellipsoid, however, requires a series of fairly intricate operations. It is therefore undoubtedly welcome to be shown more than one way of reaching the same goal. The author carried out all these investigations for his own use more than thirty years ago and had so far found no particular occasion to publish them. In the present memoir he now gives \textit{two} entirely different derivations that lead in the end to exactly the same results. One of them is rooted in the theory of conformally mapping the ellipsoid onto the sphere. In this respect the second memoir also follows on from the first. Yet the two are to be regarded as entirely independent of each other insofar as one remains free to carry out the geodetic calculations solely by the method taught in either the first or the second memoir.

The problem of passing from the geographical position of a point on the spheroid to that of another point joined to it by a %

\SourceLeaf{359}%
geodesic line of known length and direction has long been treated in many ways. In choosing a method suited to one's needs, one must indeed consider various circumstances. For example, it matters whether the problem has to be solved for just one or a few specific cases or for very many. In the latter case it is important that the method make each final calculation as convenient and easy to follow as possible, even if applying the method may first require some general preparatory work. Equally important is whether all the results of an extensive trigonometrical survey are wanted in the form of geographical longitude and latitude, and \textit{only} in \textit{that} form, or whether the positions of all the points are also given in another form, for example in rectangular coordinates. In the latter case there is less need to give the geographical position with the very highest accuracy.

The formulas given by \textsc{Dusejour}, \textsc{Legendre}, \textsc{Delambre} and others take account of only the first power of the flattening. This will scarcely matter in practice, since the flattening of the Earth's spheroid is after all only a small fraction. The new method works independently of how small the flattening is. The intention here is to attach no great practical importance to that advantage. The better of those methods may well give sufficient accuracy in most cases, although an adequate mathematical demonstration is lacking. It can be said, however, that when the necessary prerequisites are at hand, the new method gives a more convenient calculation whose essential content can be set out in considerably less space. \textsc{Bessel}'s solution of 1825 bears the mark of great mathematical refinement and is entirely independent of the assumption that the distance between the two points is small compared with the dimensions of the whole terrestrial spheroid. This is undoubtedly an advantage of the method from a theoretical point of view. In judging its practical value, however, the following circumstances must be considered. The method makes no distinction at all between large and smaller distances. It requires calculations of the same length in every case,

\SourceLeaf{360}%
and therefore forgoes the advantages that other methods can draw from the shorter distance, a far more common case in practice. The useful application of \textsc{Bessel}'s method will therefore be limited to cases in which the two points are connected through a longer chain of triangles instead of directly by a side of an actually measured triangle. But then one must rightly ask. how the \textit{data} for the problem are to be obtained, namely the actual length of the geodesic line joining the two points and the angle it makes with the meridian at one endpoint? To determine these by a purely \textit{spherical} calculation of the intervening triangles, as \textsc{Bessel} did for the Prussian degree measurement of limited extent, would no longer be admissible at a much greater distance. But if this passage is calculated on the spheroid, this alone will require as much work as determining at once the latitude, longitude and reverse azimuth of each succeeding point. These remarks also apply to \textsc{Ivory}'s method of solution, which closely resembles \textsc{Bessel}'s but gives little attention to what is actually needed in practice.

A few further remarks may be made here about the method given in the present memoir.

The formulas give directly the \textit{differences} between the two latitudes and between the two azimuths, as well as the difference in longitude. The smallness of these differences is what makes the calculation accurate without requiring logarithms with more digits, provided that for the azimuths one is reckoned from the south side of the meridian and the other from the north side. The symmetry and simplicity of the formulas, on the other hand, come from their depending in the first instance on the mean of the two latitudes and the mean of the two azimuths, instead of on the latitude and azimuth at one endpoint. It follows that the formulas can be used to solve the problem as stated above only by an indirect procedure, or by successive approximation. Skilled calculators who are familiar with the devices used in such operations will hardly find this inconvenient, especially since it can be assumed that close approximations to the quantities to be determined are almost always already available by the time the precise %

\SourceLeaf{361}%
calculation is to be carried out. Strictly speaking, all the other ways of solving the problem, including \textsc{Bessel}'s in particular, also have this character of indirect operations in part. What matters most, however, is that only the last of the successive approximations has to be kept. It contains the entire substance of the calculation, with a brevity and clarity that no other method offers.

The formulas for solving the problem on the spheroid differ from those for the sphere only in that certain intermediate quantities, which are constant in the latter. depend on latitude in the former. These quantities can therefore be entered in an auxiliary table with latitude as its argument. With such a table at hand, the calculation on the spheroid is just as easy in every specific case as it is on the sphere. Such a table is appended to the memoir for the zone from 51---54 degrees of latitude, which suffices for the Hanoverian triangulation network. It uses the value of the flattening that \textsc{Bessel} derived from all the degree measurements made up to that time, which also served as the basis of the first memoir. Anyone wishing to apply the same method to a triangulation network outside this zone would first have to extend the table as far as needed, or construct a new table if a different flattening were to be used. In working up a large triangulation network, this preliminary work is of no consequence, and the convenience in use amply repays the effort spent on it. Where only one or a couple of specific solutions to the problem in question are wanted, however, the method was not intended particularly for that case.


\clearpage
\SourceLeaf{362}%
\pdfbookmark[0]{Notices. Mollweide: Archimedes. 1808.}{en-anzeigen-mollweide-1808}\hypertarget{en-anzeigen-mollweide-1808}{}\zlabel{en-anzeigen-mollweide-1808}
\begin{center}
\rule{.85\textwidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad 9 January 1808.\par
\rule{.85\textwidth}{.3pt}
\end{center}
\hspace*{\parindent}As is well known, in his \textit{Circuli dimensio} \textsc{Archimedes} determined bounds for the circumference of a circle by enclosing it between the perimeters of a circumscribed and an inscribed 96-gon. He calculates these numbers, or more precisely finds a number greater than the former and one smaller than the latter, by proceeding in stages from the hexagon to the 12-gon, from that to the 24-gon, and so on. For both 96-gons he therefore starts, in our terms, from an approximate value of the irrational quantity \(\BareRoot{3}\). One of these values, namely \(\frac{265}{153}\), is slightly too small, and the other, \(\frac{1351}{780}\). is slightly too large. The former is used for the circumscribed polygons, the latter for the inscribed ones. On closer inspection these approximate values are found in the sequence \(\frac21,\frac53,\frac74,\frac{19}{11},\frac{26}{15}\) and so on, whose terms are alternately greater and smaller than \(\BareRoot{3}\), and each of which differs less from it than any other fraction expressed by smaller numbers. The fraction \(\frac{265}{153}\) is the eighth term of the sequence and \(\frac{1351}{780}\) the eleventh. It therefore seems that \textsc{Archimedes} found these approximate values by a method rather than by chance. Yet he gives no account at all of how he arrived at them, and there is otherwise no indication that the ancients knew our methods of solving such problems. This leaves room for conjecture. Professor \textsc{Mollweide} of Halle has investigated the matter in a short memoir recently sent to the Royal Society, of which he is a correspondent, entitled
\begin{center}\textit{De methodo ab Archimede adhibita ad rationem, in qua inter se sunt latus trianguli aequilateri et radius circuli circumscripti, numeris veritati proxime exprimendam}\end{center}
\noindent He gives a procedure suited to the state of arithmetic among the ancients, which may therefore be the very one \textsc{Archimedes} used. Mr. M. denotes the side of the triangle by \(AC\) and the radius of the %

\SourceLeaf{363}%
circumscribed circle by \(AB\), and denotes a line \(=AC-AB\) by \(CF\). He then derives the following proportions by arguments in the form customary among ancient geometers.
\par
{\fontsize{10}{12}\selectfont
\[
\begin{aligned}
AC:AB&=5AB+2CF:3AB+CF=19AB+7CF:11AB+4CF\\
&=71AB+26CF:41AB+15CF=265AB+97CF:153AB+56CF\\
&=989AB+362CF:571AB+209CF
\end{aligned}
\]
}
From the next-to-last proportion it follows readily that \(AC:AB>265:153\). The last gives the following if one introduces a line \(BD=2AB-AC=AB-CF\).
\[
AC:AB=1351AB-362BD:780AB-209BD<1351:780
\]
We readily grant that Mr. M., who has made himself very familiar with the form in which ancient geometers presented arithmetical arguments, may indeed have guessed \textsc{Archimedes}'s line of thought. A decision on this is all the harder because such inquiries can be approached in a great many ways. There are also other indications that the great Greek must have known a number of truths and devices of a decidedly uncommon kind, even in higher arithmetic.

One question still remains. If \textsc{Archimedes} found his approximate values methodically. why did he go as far as the eleventh term for the larger ones, when he went only as far as the eighth for the smaller ones? One would think that for the larger ones he would have been content with the ninth term \(\frac{362}{209}\), which would in any case have been sufficient to establish the lower bound \(3\frac{10}{71}\). One might perhaps be tempted to conclude from this that \textsc{Archimedes} found the fraction \(\frac{1351}{780}\) after all by a kind of lucky accident, and that the simpler \(\frac{362}{209}\) escaped him. Mr. M. thinks that \textsc{Archimedes} chose the former fraction because it was the simplest with a numerator of the order of thousands, just as he chose the fraction \(\frac{265}{153}\) as the simplest of the order of hundreds. But this reason does not seem satisfactory to us. We find it more likely that he preferred the fraction \(\frac{1351}{780}\) because he found that it happened to make a convenient simplification possible later in the calculation. For the 24-gon, this meant that a very close bound for the ratio which, in our terms, is \(1:\operatorname{cotang}7^{0}\,30^{\prime}\) could be expressed very %

\SourceLeaf{364}%
simply as \(240:1823\). He would have had to do without this advantage if he had started from the fraction \(\frac{362}{209}\).

At the close of the memoir, Mr. M. also remarks that \textsc{Columella}, \textit{de re rustica} V, 2, made use of one of the approximate values of \(\BareRoot{3}\), namely \(\frac{26}{15}\). For the area of an equilateral triangle he takes the sum of one third and one tenth of the square described on its side.


\Needspace{10\baselineskip}
\pdfbookmark[0]{Notices. Monge: Géométrie descriptive. 1813.}{en-anzeigen-monge-1813}\hypertarget{en-anzeigen-monge-1813}{}\zlabel{en-anzeigen-monge-1813}
\begin{center}
\rule{.85\textwidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad 31 July 1813.\par
\rule{.85\textwidth}{.3pt}
\end{center}
\hspace*{\parindent}\textit{Géométrie descriptive par} \textsc{Gaspard Monge}, \textit{de l’institut des sciences etc. Nouvelle édition. Avec un supplément par} \textsc{M. Hachette}, \textit{instituteur à l’école impériale polytechnique etc.} Paris, published by \textsc{J. Klostermann} the younger. 162 and 118 pages, in quarto.

Geometry studies spatial relations. It divides into two broad branches depending on whether space is considered in only two dimensions, in the plane, or in all three dimensions together. It is easy to see that the second branch must by its nature cover much more ground and offer a far greater variety of questions and inquiries than the first. If even in our elementary geometry plane geometry takes up more room than solid geometry, this is simply because the latter has been worked out and developed much less fully. Indeed, in more recent times there has been a preference for treating inquiries of the latter sort in particular by analysis, thus in a sense taking them away from geometry, which relies entirely on direct intuition. The advantages of the analytical over the geometrical treatment are undeniable. Its brevity, simplicity, uniform procedure and especially its generality tend to stand out all the more clearly as the inquiries become harder and more intricate. Even so, it remains very important to keep developing the geometrical method as well. In some particular %

\SourceLeaf{365}%
cases it leads to the goal more directly and by a shorter route than analysis, especially when analysis is applied without dexterity. It then has an elegance of its own. Beyond this, it will remain indispensable, especially for formal training and for study at an early age. It guards against a one-sided approach, sharpens the sense of rigor and clarity, and gives understanding a vividness and immediacy that analytical methods do much less to foster and sometimes even put at risk. For these reasons it is a pleasure to see that in recent decades some French geometers have begun to give particular attention to the branch of geometry that deals with relations among points and lines that do not lie in a single plane, with the relations of different planes to one another, and with lines of double curvature and curved surfaces. To the extent that they use geometrical methods alone, they cultivate it as a separate discipline under the name \textit{Géométrie descriptive}. We must give this book on the subject particular credit for the clarity and economy of its exposition, the careful progression from easier to harder matters, and the wealth of fresh perspectives and successful developments. We therefore recommend studying it as sustaining food for the mind, which can surely do much to revive and preserve the genuine spirit of geometry that is sometimes missed elsewhere in modern mathematics. Beyond the purely scientific side of these inquiries, there are the many uses they have in arts concerned with spatial relations, especially drawing, land surveying, architecture and fortification. In this respect, too, the author has managed to make his work more interesting through various applications, though for the most part he has suggested them rather than carried them out.

\par
\SourceLeaf{366}%


\Needspace{8\baselineskip}
\pdfbookmark[0]{Notices. Herschel: Cotes’s theorem. 1814.}{en-anzeigen-herschel-1814}\hypertarget{en-anzeigen-herschel-1814}{}\zlabel{en-anzeigen-herschel-1814}
\begin{center}
\rule{.85\textwidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad 14 February 1814.\par
\rule{.85\textwidth}{.3pt}
\end{center}
\hspace*{\parindent}\textit{Philosophical Transactions of the Royal Society of London for the Year} 1813. IV and 304 pages. 26 pages of the \textit{Meteorological Journal} and 8 pages of the \textit{Index}, in quarto.

\textit{Mathematical and astronomical papers. --- On a remarkable Application of} \textsc{Cotes}\textit{'s Theorem, by} \textsc{J. F. W. Herschel} (son of the astronomer). Let \(n\) be any integer, let \(n\omega=360^{0}\), and let \(N\) be any angle. Under these assumptions, \textsc{Cotes}'s theorem gives a simple expression for the product of all the radius vectors that, in astronomical terms, correspond on a conic section to the true anomalies \(N,\ N+\omega,\ N+2\omega,\ N+3\omega\mathpunct{.}\mathpunct{.}\mathpunct{.}\mathpunct{.}N+(n-1)\omega\). Though these and the other similar developments that make up the paper present no particular difficulties in themselves, the paper is a pleasure to read because of the way the subject is treated. Some more recent mathematical writers use the notation \(\cos^2 A\) for the square of \(\cos A\), entirely contrary to analogy, according to which it ought to mean the cosine of an arc \(=\cos A\). What the author says about this notation has our full approval.


\Needspace{8\baselineskip}
\pdfbookmark[0]{Notices. Mollweide: Commentationes mathematico-philologicae. 1814.}{en-anzeigen-mollweide-1814}\hypertarget{en-anzeigen-mollweide-1814}{}\zlabel{en-anzeigen-mollweide-1814}
\begin{center}
\rule{.85\textwidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad 2 May 1814.\par
\rule{.85\textwidth}{.3pt}
\end{center}
\hspace*{\parindent}\textit{Commentationes mathematico-philologicae tres, sistentes explicationem duorum locorum difficilium, alterius} \textsc{Virgilii}, \textit{alterius} \textsc{Platonis}, \textit{itemque examinationem duorum mensurarum praeceptorum} \textsc{Columellae}. \textit{Adjecta est epistola ad v.\,cl.} J. G. \textsc{Schneider} \textit{de excerptis geometricis} \textsc{Epaphroditi} \textit{et} \textsc{Vitruvii Rufi} \textit{scripta ab auctore harum commentationum} \textsc{Carolo Brandano Mollweide}, \textit{astron. in acad. Lipsiensi professore.} Leipzig 1813. 122 pages in octavo, with a copperplate.

[The review of the first treatise is reprinted in the astronomy volume of the works of \textsc{Gauss}.]

The second treatise, on an obscure passage in \textsc{Plato}’s Meno, was already submitted in manuscript in 1805 to the Royal Society of Sciences here, %

\SourceLeaf{367}%
and a short extract from it was printed in our journal at the time (1805, no.~124). Here we note only that this is the passage in which Socrates uses an example from geometry to show how one should prepare to solve a problem by first adopting certain more precise specifications. The geometrical problem Socrates chooses is whether it is possible to inscribe a given triangle in a given circle. The words by which he first seeks to impose certain restrictions on the kind of triangle, however, have given his interpreters much trouble. Mr. \textsc{Mollweide} shows with much scholarly acumen that the property referred to is the ability to divide the triangle into two other triangles similar to the whole. This is, of course, essentially just an affected way of saying \textit{right-angled} triangle. Mr. M.'s proof that the property can belong only to a right-angled triangle is much more intricate and lengthy than was needed here, since this follows immediately from the equality of the three angles \(ABC,ADB,BDC\) (p.~46).

The third treatise, too, had already been submitted to our Society in manuscript, and an account of it appeared in our \textit{Gelehrte Anzeigen} (1807, no.~74). It appears here with substantial additions. It explains two methods given by \textsc{Columella} for finding approximate areas, one for an equilateral triangle and one for a circular segment. There is a small oversight on p.~71, where it is claimed that no other fraction with both numerator and denominator under 100 can come as close as \(\frac{13}{30}\) to the true ratio of the equilateral triangle to the square on the same side. The two fractions \(\frac{29}{67}\) and \(\frac{42}{97}\) are in fact more accurate.

The letter to the distinguished Professor \textsc{Schneider} in Breslau contains a few remarks on the excerpts that \textsc{Hase} presented in \textsc{Bredow}’s \textit{Epistolae Parisienses} from the admittedly very unimportant mathematical writings of \textsc{Vitruvius Rufus} and \textsc{Epaphroditus}.

\par
\SourceLeaf{368}%


\Needspace{9\baselineskip}
\pdfbookmark[0]{Notices. Kries: Mathematical Geography. 1814.}{en-anzeigen-kries-1814}\hypertarget{en-anzeigen-kries-1814}{}\zlabel{en-anzeigen-kries-1814}
\begin{center}
\rule{.85\textwidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad 13 June 1814.\par
\rule{.85\textwidth}{.3pt}
\end{center}
\hspace*{\parindent}\textit{Textbook of Mathematical Geography by} \textsc{Friedrich Kries}, professor at the Gymnasium in Gotha. With seven copperplates. 236 pages in octavo. Leipzig, published by \textsc{G. J. Göschen}.

In writing this textbook on a science that is of interest in so many ways to anyone with an education, the author aimed to find a suitable middle course. On one side are the scant and superficial outlines usually placed at the beginning of textbooks of political geography, which merely list the main results without justifying or explaining them mathematically. On the other side are the larger works, which assume subtler and less widespread knowledge of higher mathematics. In a work of this kind, one expects only an apt selection from what is already known to be presented in an orderly, thorough and clear way. One does not expect new insights that advance the science itself. The author has indeed achieved that aim. In ten sections he discusses the shape of the Earth in general, the mathematical division of the terrestrial globe and its size, its rotation about its axis and the related phenomena, and how to determine the geographical latitude of a place and lay out a meridian line. He discusses the motion of the Earth around the Sun, the division of the celestial and terrestrial globes in relation to that motion and the phenomena it produces on Earth, and how to determine time and geographical longitude. He then treats the spheroidal shape of the Earth, the making of terrestrial globes and maps, and the use of a terrestrial globe to solve problems in mathematical geography. We can only give our general approval to this organization and choice of topics, although in our view a few more subjects that go unmentioned could have been included here and there, while others, such as the various kinds of map projection, might have been treated a little more briefly. We would, for instance, have liked some guidance on calculating the surface area of individual countries,

\SourceLeaf{369}%
even if the Earth were treated only as a sphere, and on calculating the distance between individual points on the Earth's surface. More generally, we would have liked to see some use of spherical trigonometry. In discussing the spheroidal shape of the Earth, the author might also have explained \textit{more explicitly} how the concept of geographical latitude must be modified from the spherical case and how the relative position with respect to the Earth's equator, axis and centre depends on that latitude. These are minor points that take nothing away from the book's overall value. The author could easily attend to them if a new edition should be called for, as it well might be for a book that can be so warmly recommended for teaching.


\Needspace{7\baselineskip}
\pdfbookmark[0]{Notices. Schwab and Metternich: Parallel Lines. 1816.}{en-anzeigen-schwab-metternich-1816}\hypertarget{en-anzeigen-schwab-metternich-1816}{}\zlabel{en-anzeigen-schwab-metternich-1816}
\begin{center}
\rule{.85\textwidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad 20 April 1816.\par
\rule{.85\textwidth}{.3pt}
\end{center}
\hspace*{\parindent}\textit{Commentatio in primum elementorum} \textsc{Euclidis} \textit{librum, qua veritatem geometriae principiis ontologicis niti evincitur, omnesque propositiones, axiomatum geometricorum loco habitae, demonstrantur. Auctore} \textsc{J. C. Schwab}, \textit{Regi Württembergiae a consiliis aulicis secretioribus, academiae scientiarum Petropolitanae, Berolinensis et Harlemensis Sodali.} (65 pages in octavo.) Stuttgart 1814. Typis \textsc{J. F. Steinkopf}.

\textit{Vollständige Theorie der Parallel-Linien. Nebst einem Anhange, in welchem der erste Grundsatz zur Technik der geraden Linie angegeben wird. Herausgegeben von} \textsc{Matthias Metternich}, \textit{Doctor der Philosophie, Professor der Mathematik, Mitglied der gelehrten Gesellschaft nützlicher Wissenschaften zu Erfurt.} 44 pages in octavo. Mainz 1815. Published at the author's expense and distributed by \textsc{Florian Kupferberg}.

Few topics in mathematics have likely been written about as much as the gap at the beginning of geometry in the foundations of the theory of parallel lines. A year seldom goes by without a new attempt to fill this gap. Yet if we are to speak honestly and openly, we cannot say that in substance we have gone any farther than \textsc{Euclid} had %

\SourceLeaf{370}%
2000 years ago. Such a candid and unreserved admission seems to us more in keeping with the dignity of science than the vain effort to hide a gap that cannot be filled behind an untenable web of sham proofs.

The author of the first work made a similar attempt 15 years ago in a short treatise, \textit{Tentamen novae parallelarum theoriae notione situs fundatae}, in which he sought to base everything on the concept of identity of position. He defines parallel lines as straight lines that have the same position. From this he concludes that any third straight line must intersect them at equal angles, since these angles are simply the measure of how far the position of this third line differs from the positions of the two parallel lines. This form of proof is repeated in the present work, and we could hardly say that it has gained strength from the philosophical considerations woven into it. Every geometer must dispute the assertion on p.~24, Notionem situs e geometria adeo non excludi posse, ut potius notionibus eius fundamentalibus annumeranda sit, \textit{dudum omnes agnovere geometrae}, in the sense in which the author uses the concept of position in his proof. If we start from the author's definition, Situs est modus, quo plura coëxistunt vel iuxta se existunt in spatio, position is a purely relational concept. We can certainly say that two straight lines \(A,B\) have a certain position relative to one another that is the same as the relative position of two other lines \(C,D\). In his proof, however, the author uses the word position as an absolute concept, speaking of identity of position for two straight lines that do not coincide. This meaning is clearly empty and without foundation until we know what to understand by such an identity and how to recognize it. If it is to be recognized by equality of angles with \textit{one} third straight line, then without a prior proof we still do not know whether the same equality holds for the angles with a fourth straight line. If equality of angles with \textit{every} other straight line is to be the criterion, then we still do not know whether the same position is possible without coincidence. Thus \textit{after} the author's proof we stand exactly where we stood \textit{before} it.

Much of the work concerns the claim against \textsc{Kant}

\SourceLeaf{371}%
that the certainty of geometry has no basis in intuition and rests on definitions and on the principles of identity and contradiction. \textsc{Kant} presumably did not mean to deny that these logical aids are constantly used to give form to the truths of geometry and link them together. But surely no one familiar with the nature of geometry can fail to see that by themselves they achieve nothing and produce only barren flowers unless the fertilizing influence of a living intuition of the subject is present throughout. Mr.~\textsc{Schwab}'s objection, moreover, seems in part to rest on a misunderstanding. At least, judging from Section~16 of his work, which calls on the faculty of intuition from beginning to end and is meant to end by proving postulata \textsc{Euclidis} in generaliora resolvi posse, non sensu et \textit{intuitione} sed \textit{intellectu} fundata, it seems to us that Mr.~\textsc{Schwab} must have understood these names for different branches of the faculty of cognition differently from the Königsberg philosopher.

Although the author of the second work has treated his subject in an altogether different and genuinely mathematical way, we can judge the result no more favourably. We do not intend to set out the whole course of his attempted proof here. We will simply single out the point on which everything essentially depends. Imagine two straight lines intersecting at right angles at \(N\), and from a point \(S\) lying off those lines but in the same plane drop perpendiculars to them, \(ST\) and \(SM\). The point now is to prove that \(MST\) is a right angle. The author attempts a proof by contradiction. He first assumes that \(MST\) is acute, drops from \(T\) to \(MS\) the perpendicular \(Tp\), and proves that \(p\) must fall between \(S\) and \(M\). He then drops from \(p\) to \(NT\) the perpendicular \(pq\), so that \(q\) will fall between \(T\) and \(N\). He next drops from \(q\) to \(MS\) the perpendicular \(qp^{\prime}\), so that \(p^{\prime}\) will lie between \(p\) and \(M\). He then drops from \(p^{\prime}\) to \(NT\) the perpendicular \(p^{\prime}q^{\prime}\), and so on. These operations can be continued without end, and so from the line \(MS\) the pieces \(Sp,pp^{\prime}\) and so on are cut off one after another, each with an assignable magnitude and with no limit to their number. The author now takes this to be a contradiction, since \(MS\) would necessarily have to be exhausted in this way in the end.

\SourceLeaf{372}%
It is hard to understand how he could have deceived himself in this way. He even raises the objection himself that if the pieces \(Sp,pp^{\prime}\) and so on become smaller and smaller, their sum might still never grow beyond a certain limit, although their number increases without end. He thinks he can answer this objection by saying that even as those pieces become smaller and smaller, they always remain greater than \textit{an assignable magnitude}. For those pieces are legs of right triangles, and hence are always greater than the difference between the hypotenuse and the other leg. It almost seems that the author was misled by a grammatical ambiguity, namely the two meanings of the article \textit{an} in an assignable magnitude. The author's inference would be valid only if it could be shown that the pieces \(Sp,pp^{\prime}\) and so on always remain greater. than \textit{a fixed} assignable magnitude, for example the difference between the hypotenuse \(pT\) and the leg \(ST\). All that can be proved, however, is that each piece always remains greater than an assignable magnitude that is different for each piece. Thus \(Sp\) is greater than the difference between \(pT\) and \(ST\), \(pp^{\prime}\) is greater than the difference between \(qp^{\prime}\) and \(qp\), and so on. With this the proof loses all its force.

By the same method he thought would establish his proof, he could also prove that in a plane triangle \(ABC\) in which \(B\) is a right angle, \(C\) cannot be acute. He would only have to drop from \(B\) a perpendicular \(BD\) to the hypotenuse \(AC\), then drop the perpendicular \(DE\) to \(AB\), and go on without end dropping the perpendiculars \(EF,FG,GH\) and so on alternately to \(AC\) and \(AB\). The pieces \(CD,DF,FH\) and so on are always greater than the assignable difference betweenhypotenuse and one leg of \textit{the particular} right triangle in which each in turn is the other leg. Yet their sum clearly never exhausts the hypotenuse \(AC\), however large their number is taken to be.

We would almost have to regret dwelling so long on such familiar and easy matters, were it not for the more than usual attention this work drew from the way it was announced in the public press even before it appeared. The author, incidentally, seems genuinely concerned with the truth. We will therefore add only that the author subsequently tries, by a very similar and therefore equally ineffective argument, to prove %

\SourceLeaf{373}%
that the angle \(MST\) cannot be obtuse. There is, however, a substantial difference here, since the impossibility of this case can in fact be proved with full rigour. This is no place to pursue the matter further.


\Needspace{7\baselineskip}
\pdfbookmark[0]{Notices. Müller: Theory of Parallels. 1822.}{en-anzeigen-mueller-1822}\hypertarget{en-anzeigen-mueller-1822}{}\zlabel{en-anzeigen-mueller-1822}
\begin{center}
\rule{.85\textwidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad 28 October 1822.\par
\rule{.85\textwidth}{.3pt}
\end{center}
\hspace*{\parindent}\textit{Theory of Parallels, by} \textsc{Carl Reinhard Müller}, \textit{Doctor of Philosophy, extraordinary professor of mathematics, and so on.} 40 pages in quarto. Marburg 1822.

Six years ago the reviewer already expressed his conviction in these pages that all previous attempts to prove the theory of parallel lines rigorously or to fill the gap in \textsc{Euclid}ean geometry had brought us no closer to that goal. He can only extend this judgment to all subsequent attempts that have come to his attention. Even so, despite missing their real aim, some of these attempts are still worth reading for anyone fond of geometry because of the ingenuity they show, and. In this respect the reviewer believes he must single out the present short work, published on the occasion of a school examination, for particular recognition. To set out the author's whole ingenious line of thought in detail here would take up too much room in these pages and would also be unnecessary, since the work itself deserves to be read. It has a weak point, however, as all the other attempts do, and the purpose of this review is to bring it out. We find this weak point on p.~15 in the proof of the theorem of Article~15. This theorem is the vital nerve of the entire theory, which collapses if the theorem cannot be proved rigorously. We therefore begin by stating the theorem here. Anyone can easily draw the corresponding figure.

If each angle at the base \(ON\) of an isosceles triangle is greater than the angle at the vertex \(A\), and if at \(O\) one constructs on the side \(OA\) an angle equal to angle \(A\) whose other arm \(OL\) meets \(AN\) at the point \(L\) between \(A\) and \(N\), and then cuts off

\SourceLeaf{374}%
from \(AO\) a segment \(OM=NL\) and draws \(ML\), and if at \(M\) one again constructs on \(MA\) an angle equal to angle \(A\) whose other arm \(MC\) meets \(AN\) at the point \(C\) between \(A\) and \(L\), then cuts off from \(AM\) a segment \(MB=LC\) and draws \(BC\), and continues this construction in the same way so that on the line \(OA\) lie the points \(O,M,B,E,G,K\) and so on, and on the line \(NA\) lie the points \(N,L,C,D,F,H\) and so on, then it is asserted that the segments \(OM,MB,BE,EG,GK\) and so on, or the segments equal to them respectively, \(NL,LC,CD,DF,FH\) and so on, form a decreasing progression.

The author tries to prove this theorem by contradiction. He lists the other possible cases if the theorem were false and attempts to show that each is impossible. He claims that on that assumption one of the following five cases must occur. The successive segments, counting from \(OM\), would be
\par\noindent\hspace*{\parindent}1) all equal to one another, or
\par\noindent\hspace*{\parindent}2) each succeeding segment larger than the preceding one, or
\par\noindent\hspace*{\parindent}3) some equal to one another and the next larger or smaller, or
\par\noindent\hspace*{\parindent}4) some consecutive segments decreasing progressively and the ones that follow increasing progressively or
\par\noindent\hspace*{\parindent}5) the segments alternately larger and smaller.
\par\noindent This list leaves out the possible case in which the segments first increase progressively and then decrease progressively. In the reviewer's own conviction (the deeper reasons for which cannot be given here), disposing of that case would be the main issue and the real untying of the Gordian knot. Still, one can grant that the omission matters little here insofar as the author's way of proving the third case impossible, if it were valid, would extend of itself to this case too. Yet we cannot grant any validity to this very purported proof that the third case is impossible. The author puts it as follows. If, for example, in the third case the first two segments are assumed equal and the third larger, then \(DC\) would be greater than \(CL\). But \(AML\) is likewise an isosceles triangle that meets the same basic condition as the original triangle \(AON\). So if that third case with its assumed subdivision were the applicable one,

\SourceLeaf{375}%
then \(DC=CL\) would have to hold, in contradiction with the result found before. We believe we have indicated what matters at this stage of the proof, as the author sees it, a little more clearly and precisely than he did himself. This, it seems to us, also makes the weakness of the proof easier to see. The assumption made here is clearly entirely arbitrary. In all isosceles triangles with angle \(A\) at the vertex and larger angles at the base, when the construction indicated in the theorem is carried out, the succession of the segments cut off, with respect to their staying equal, becoming larger or becoming smaller, must always, regardless of the size of the sides. necessarily be the same. That assumption cannot possibly be regarded as self-evident. Since the attempted proof that the third case (as well as the fourth and fifth) is impossible rests on this alone, and the entire article offers no other means of proving the omitted case impossible, we believe we have thus sufficiently justified the judgment stated above. We gladly give full credit, however, to the whole ingenious treatment in the articles that follow.


\Needspace{10\baselineskip}
\pdfbookmark[0]{Notices. Opérations géodésiques et astronomiques. 1830.}{en-anzeigen-operations-1830}\hypertarget{en-anzeigen-operations-1830}{}\zlabel{en-anzeigen-operations-1830}
\begin{center}
\rule{.85\textwidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad 27 February 1830.\par
\rule{.85\textwidth}{.3pt}
\end{center}
\hspace*{\parindent}\textit{Opérations géodésiques et astronomiques pour la mesure d’un arc du parallèle moyen, exécutées en Piémont et en Savoie par une commission composée d’officiers de l’état major général et d’astronomes Piémontais et Autrichiens en} 1821, 1822, 1823. \textit{Milan, de l’imprimerie impériale et royale: Tome premier} 1825. 238 pages. \textit{Tome second} 1827. 412 pages, in quarto. With a separate booklet containing figures, maps and six panoramic views.

The idea for the great survey of an arc of longitude, of which the operations published in this work form a principal part, originally came from \textsc{Laplace}. Since 1802, French engineers had carried out extensive triangulation in northern Italy, initially for topographical and military

\SourceLeaf{376}%
purposes. By about 1811 a triangulation network from Fiume to Turin had been completed. It thus extended over seven degrees of longitude along a parallel at the 45th degree of latitude. To put this work to broader scientific use in determining the shape of the Earth, the French government of the time decided, at \textsc{Laplace}’s suggestion, to extend the triangulation network westward to the Atlantic Ocean and to combine it with the operations needed to measure an arc of longitude. The work began at once and with enthusiasm. Events interrupted it for a time, but it soon resumed with equal vigour. By 1818 the triangulation network had been surveyed across French territory from the Atlantic Ocean near Bordeaux to the border of Savoy. The only part of the geodetic work still to be completed was the section in the dominions of the king of Sardinia. The Sardinian and Austrian governments, both keenly aware of the scientific importance of this great undertaking, decided to appoint a commission of astronomers and officers from both states to carry out the remaining geodetic operations and the astronomical operations needed in Italy. These operations are the subject of the present work, which appears to have been jointly edited by the astronomers \textsc{Carlini} and \textsc{Plana}.

The first volume is devoted entirely to the geodetic operations. The two eastern endpoints of the triangulation network in France, Mont Colombier and Mont Granier (near Chambery), form the side from which the new survey had to start and continue to the westernmost side of the network in Lombardy, Massé --- Superga (near Turin). One might have expected that in this terrain, where the highest mountains in Europe are to be found, it would be easy to form large triangles and that a very small number of intermediate points would suffice to make the connection --- Mont Granier is only 150000 metres from Superga. Yet the very opposite was true. This modest stretch presented the greatest difficulties, since the summits of the higher mountains are inaccessible or difficult to reach, the materials for building the signals can be carried up only with the greatest effort, and violent storms both

\SourceLeaf{377}%
threaten the signals and make the observations themselves very difficult. These circumstances prompted the surveyors to form a comparatively large number of fairly small triangles. There are sixteen, and the shortest connecting side is only 18671 metres long. We must observe, however, that heliotropes, which make all signals entirely dispensable and make it just as easy to measure angles accurately in the very largest triangles as in the smallest, were still unknown in Italy at the time.

The angles were measured with eight-inch theodolites made by \textsc{Reichenbach}. The Piedmontese and Austrian officers worked separately, each group determining all the angles of the network independently. This gave two determinations of every angle, and the mean, with due regard to the number of series that had contributed to each, was taken as the final value. The Piedmontese officers' results are mostly based on six series of 10 repetitions each. The Austrian officers' results are mostly based on two series, with some based on three or four. All the measurements are printed in the greatest detail, though without identifying who made each observation.

In a survey of such extent, the accuracy attained in determining the angles is of great interest. The sums of the angles in the individual triangles offer a way to judge it, though in some circumstances this can be somewhat misleading. If the present measurements may be judged by that means, their accuracy is indeed admirable. The largest error in the sum of the angles of any of the 16 triangles is only \(1^{\prime\prime}16\). The mean error is \(0^{\prime\prime}70\), and the mean error of individual angles would therefore be only \(0^{\prime\prime}40\). There is no way to check the results by means of diagonal directions or by forming polygons. Yet comparing the two determinations of each of the 48 angles points quite decidedly to a far greater inaccuracy in the results. In 13 cases we find a difference exceeding \(3^{\prime\prime}\), and in 5 of those it exceeds \(5^{\prime\prime}\). Indeed, in one case, in the very first triangle, the Piedmontese officers' determination based on 80 repetitions differs from the Austrian officers' determination based on 48 repetitions by \(9^{\prime\prime}2\). In the face of such large differences one cannot help suspecting that a proper assessment of the actual accuracy of the measurements also depends on other circumstances of which the work tells us nothing.

\par
\SourceLeaf{378}%
We think we ought to add a few remarks. We find that in every measurement the index was always brought back to 0 at the start of each series. We cannot approve this procedure, since it means that however many more series are taken, the same constant error due to the error of graduation must always remain in the result. --- The condition of the air is stated for each of the Piedmontese officers' measurements. Of 414 series of measurements, we count 320 in which calm and 94 in which wind is reported. Such a favourable proportion would hardly have been expected at stations so high up (the highest is 3534 metres above sea level).

The second volume contains the astronomers' work in ten sections. The first two sections contain determinations of differences in longitude by gunpowder signals, relating to the measurement of the arc of longitude. The first trials of this kind were made in September 1821. The signals were given on Rocca Melone and observed at the Milan observatory, 170,000 metres away, and on the nearby Mont Cenis. To determine the time at the latter site, a small observatory had been built in the hospice garden and a transit telescope by \textsc{Fortin} set up in it. The instrument, however, appears to have been of less than outstanding quality, as is expressly remarked in connection with the pivots, an essential part of it. Rocca Melone could not be seen from here. To see the signals, the observers had to go to a spot some distance away, to which they carried the time with an \textsc{Earnshaw} chronometer. The transit telescope observations, too, were usually recorded against this chronometer, by an assistant at a sign from the observer himself. All these circumstances, to be sure, combine to diminish confidence in the. accuracy of the final result, even though the three partial results from the three days of observation agree very well. In addition, time was determined here from stars and in Milan from transits of the Sun. Finally, it seems that the perpendicularity of the optical axis of \textsc{Fortin}'s transit telescope to its axis of rotation was left entirely uncorrected. At any rate, this important matter is never mentioned in connection with these observations.

In similar operations in 1822,

\SourceLeaf{379}%
greater care was taken in every respect. The operations linked Mont Cenis with Mont Colombier by gunpowder signals on Mont Tabor, and Mont Colombier with the French triangulation point Puy d’Usson by gunpowder signals on the mountain Pierre sur autre. At the same time, signals were also given on Mont Colombier itself to link it with the Geneva observatory. The determination of time on Mont Cenis and Mont-Colombier was based on observations with transit telescopes by \textsc{Lenoir}\footnote{Judging by some of the circumstances, the same transit telescope seems to have been used on Mont Cenis in 1821 and 1822, although a different maker is named here.} and \textsc{Grindel}. At the French station it was based on absolute altitudes of stars measured with a repeating circle (see \textit{Conn. des tems} 1829 and our notice of 10 January 1828). On Mont Cenis they had to go three hours' journey from the hospice each time in order to see the signals. Finally, we also find here the determination of the difference in longitude between the observatories in Turin and Milan by gunpowder signals on S. Bernardo di Fenera on three separate occasions \(1823\mathpunct{.}\mathpunct{.}\mathpunct{.}1824\), with all the circumstances as favourable as they can be in operations of this kind.

The third section contains the determinations of latitude of the observatories on Mont Cenis, on Mont Colombier and in Turin, the first two with repeating circles by \textsc{Troughton} and \textsc{Reichenbach}, the last with the \textsc{Reichenbach} meridian circle. The latter observations do not show quite the degree of agreement to which one is usually accustomed with these instruments. The authors themselves pointed this out. and leave open whether such anomalies are real or depend on some error in handling the instrument that can be cleared up in the future. The reviewer recognizes that, given the many precautions this instrument requires, no one who was away from the site could offer even a plausible conjecture about this. But the way the authors discuss those anomalies prompts him to cite an example from his own experience of how seemingly trifling circumstances can sometimes impair observations. Over a number of years, the excellent agreement of observations with a meridian circle identical to the one at Turin was disturbed only once,

\SourceLeaf{380}%
for a time, and there was a considerable variation in the collimation error, the like of which had \textit{never} occurred before. Its cause was first sought in vain in a number of other circumstances. It turned out to be a little knot in the thread tied around the bladder membrane that kept the spirit level sealed. The knot was just a little too thick and touched the inner surface of the sleeve. When it was cut away, so that the glass tube touched only the slightly protruding tips of the screws, the collimation error became constant again and the earlier excellent agreement of all the observations was restored at once. In the Turin observations under discussion, too, we notice considerable variation in the collimation error. We mean the smaller changes, which appear to be accidental, and leave aside the larger changes of several minutes, which no doubt had a good reason known to the astronomer, though it is unmentioned in the observations. Now that there is such an excellent means of determining the collimation error at any moment without reversing the instrument, the cause of similar anomalies can be found all the more easily.

\begingroup\rightskip=0pt plus 1em
The fourth section describes how Mont Cenis was tied into the triangulation network by a separate triangulation and a short baseline measured on the mountain plateau. It also gives the astronomical determination of the azimuth of the line Mont Cenis --- Bellecombe. This determination was made twice. The results for 1821, 1822, obtained with repeating circles by \textsc{Throughton} and \textsc{Reichenbach}, differ by \(8^{\prime\prime}6\), and the mean of the two was taken, although the later determination seems far more reliable.\par
\endgroup

Similarly, the following two sections contain the astronomical determinations of the azimuths of the lines Mont Colombier --- Mont Granier and Turin new observatory --- Superga. In all three cases the meridian marks of the respective transit telescopes were the basis for these determinations. Finally, the sixth section also gives the operations by which an astronomical determination of azimuth that \textsc{Oriani} had made earlier at the Milan observatory was transferred to the orientation of the side Milan cathedral tower --- Busto in the French triangulation network.

The seventh section then derives the results for the measurement of the arc of longitude from these extensive operations. The measurements were referred

\SourceLeaf{381}%
to the parallel on which the radius of curvature of the meridian equals the radius of a circle whose circumference equals the entire elliptical meridian. With the adopted flattening of 0,00324, the latitude of this parallel is \(45^{0}\,3^{\prime}\,29^{\prime\prime}2\). The geodetic measurements give 475121,06 metres for the entire arc of this parallel between the meridians of Milan (observatory) and Usson, while observations of the gunpowder signals gave \(6^{0}\,1^{\prime}\,41^{\prime\prime}7\) for the difference in longitude. These figures may be regarded as the principal result of the survey. Comparing such an arc of longitude with the result of a survey of an arc of latitude can in theory determine the Earth's flattening. By comparing their result in this way with the arc from Greenwich to Formentera, the authors find a flattening of \(\frac{1}{241}\). How little reliance can be placed on this method is most strikingly apparent when the individual sections are treated in the same way as the whole arc. Comparing the same meridian arc with the section d’Usson --- Colombier, the reviewer thus finds a flattening of \(\frac{1}{169}\), with the second section Colombier --- Mont Cenis \(\frac{1}{226}\), with the fourth, Turin --- Milan, \(\frac{1}{110}\), and with the third, Mont Cenis --- Turin, instead an elongation of \(\frac{1}{82}\). So there is little to be expected from this in determining the Earth's dimensions more precisely. All the more important are the results as fresh confirmation of the irregularity of the Earth's figure, which is most pronounced precisely in northern Italy. These irregularities stand out most clearly when the astronomically determined differences in longitude are compared with those calculated from the geodetic measurements on a plausible hypothesis about the overall figure of the Earth. The authors made this calculation using a flattening of 0,00324 and an equatorial radius of 6376986 metres. The resulting differences in longitude west of Milan, expressed in time, are
\begin{center}
\begin{tabular}{l|r@{\quad}l|r@{\quad}l|r}
&\multicolumn{2}{c|}{astronomical}&\multicolumn{2}{c|}{geodetic}&Difference\\
Turin & \(5^{\prime}\) & \(58^{\prime\prime}85\) & \(6^{\prime}\) & \(0^{\prime\prime}93\) & \(-2^{\prime\prime}08\)\\
Mont Cenis & \(9\) & \(0,20\) & \(8\) & \(59,49\) & \(+0,71\)\\
Colombier & \(13\) & \(44,23\) & \(13\) & \(43,84\) & \(+0,39\)\\
D’Usson & \(24\) & \(6,78\) & \(24\) & \(8,02\) & \(-1,24\)
\end{tabular}
\end{center}

\SourceLeaf{382}%
\hspace*{\parindent}The more unmistakable the anomalous pattern here, the more interesting it is to ask whether the astronomically determined azimuths of the sides of the triangles show similar anomalies. In fact, according to a theorem that \textsc{Laplace} stated under particular restrictions, but that is capable of wide generalization, the convergence of the meridians has a necessary relation to the difference in longitude, independent of the figure of the Earth. so that, as one proceeds along a chain of geodetic lines, the irregularities of the one can be calculated \textit{a priori} from those of the other. As we have reported, the astronomical determinations of azimuth at the four principal stations, Milan, Turin, Mont Cenis and Colombier, were made with great care. The authors therefore compared the orientations at the last three stations with those obtained by transferring the Milan orientation by means of the geodetic measurements, using the same dimensions of the Earth's spheroid as before. The differences are
\begin{center}\begin{tabular}{lr}
for Turin & \(-5^{\prime\prime}5\)\\
Mont Cenis & \(-51,2\)\\
Colombier & \(-25,2\)
\end{tabular}\end{center}
Here too, then, one sees extraordinarily large anomalies. If, however, one calculates the anomalies in the differences in longitude from these figures by the theorem mentioned above (dividing by fifteen times the sine of the latitude of Milan and changing the sign), the resulting values are entirely different from those found directly, namely
\begin{center}\begin{tabular}{l|r|r}
& \multicolumn{1}{c|}{Calculated} & \multicolumn{1}{c}{Difference from the}\\
& \multicolumn{1}{c|}{anomaly} & \multicolumn{1}{c}{observed anomaly}\\
Turin & \(+0^{\prime\prime}52\) & \(+2^{\prime\prime}60\)\\
Mont Cenis & \(+4,81\) & \(+4,11\)\\
Colombier & \(+2,34\) & \(+1,95\)
\end{tabular}\end{center}
The authors remark of \textit{these} differences only that they are too large to be attributed to the accumulation of errors in the angle measurements, and thus leave us in the dark about what to make of them. In our view these three numbers are of the greatest importance,

\SourceLeaf{383}%
since they give us an indisputable measure of the accuracy of the operations themselves. Apart from errors in calculation, they can, to within imperceptibly small quantities, be nothing other than the combined errors made in the astronomical determinations of longitude, the determinations of azimuth and the measurements of angles in the triangulation network. These effects cannot, of course, be separated, but the existence of the total error independently of the irregularities in the Earth's figure is undeniable, even if this means substantially revising downwards whatever opinion one may have had of the \textit{absolute} accuracy attained in all three operations. Presumably each contributed its share. although we are inclined to attribute the greater half to the measured angles of the triangles. We do indeed find in this work most of the operations that enter into these comparisons. The angle measurements between Milan and Superga, however, which French engineers made in earlier years, are given only in abridged form and already adjusted, so that one cannot judge their accuracy at all. We do find in the \textit{Connaissance des tems}, 1829, p.\,288, that errors of up to \(6^{\prime\prime}8\) occur in the sums of the angles. The triangle formed by Superga and the old and new observatories in Turin (p.\,254), which is very important for transferring the orientation in connecting the Milan and Turin observatories, likewise appears to have been measured with less than the required accuracy. To clarify this very important matter, at least as far as the two observatories are concerned, it would be highly desirable for the astronomers there to establish a new geodetic connection between them. With two heliotropes and the use of the station at S.\,Bernardo di Fenera, visible from both observatories, this would be extremely easy. If even one of the other former intermediate stations can be seen from there, as there is little reason to doubt, the whole task would require the measurement of only four angles.

The eighth section gives us a very interesting and valuable piece of work, a complete repetition of the survey of an arc of latitude carried out by \textsc{Beccaria} in 1762\,.\,.\,.\,1764. As is well known, the result of this survey could never be brought into agreement with the degrees measured in other countries. The curvature of the arc between the endpoints Mondovi and Andrate

\SourceLeaf{384}%
was much less than it should have been on the assumption of a regular figure of the Earth. The new survey has shown that \textsc{Beccaria} did indeed make an error of \(13^{\prime\prime}41\) in determining this curvature astronomically (a very pardonable error given the imperfection of his instruments). The sign of this error, however, is opposite to the one suspected, so that the anomaly is increased by that very amount. The amplitude calculated from the geodetic measurements using the elements given above is (reduced to \textsc{Beccaria's} endpoints) \(1^{0}\,8^{\prime}\,18^{\prime\prime}91\), the one derived from \textsc{Beccaria's} astronomical observations is \(1^{0}\,7^{\prime}\,44^{\prime\prime}30\), and the new determination is \(1^{0}\,7^{\prime}\,31^{\prime\prime}07\). The new survey was carried out with such good equipment and with such exceptional care that one is forced to regard this large difference of \(47^{\prime\prime}84\) almost entirely as an irregularity of the Earth's figure, the most remarkable fact of this kind to have appeared so far in the annals of higher geodesy. The attraction of the Alpine chains that bound this survey to the north and south is most probably a principal cause of this phenomenon, but it is just as probable that the uneven density of the deeper layers of the Earth, perhaps down to a great depth, plays no smaller part. At any rate, similar differences of very considerable magnitude found between points lying entirely on level ground (e.\,g. an anomaly of \(21^{\prime\prime}9\) between Milan and Parma) can scarcely be explained otherwise. We add that as carefully conducted surveys of arcs become more numerous, the conviction increasingly takes hold that deviations of this kind may be regarded as exceptions only in respect of their magnitude and that they occur everywhere on a larger or smaller scale. The authors have given an interesting comparative survey of the altitudes of the pole determined by astronomical observations and those calculated by geodetic measurements at 34 points scattered over half of Europe and linked by triangles. It must of course be regarded as an imperfect attempt, since it rests for the most part only on unauthenticated, fragmentary notes on the results of the geodetic measurements. Unfortunately, most of these measurements in France, Italy, Austria and Bavaria have still not been published.

This section also contains a new measurement of a short baseline near Turin, which sheds more light on certain circumstances concerning the triangulation carried out there by Mr.~%

\SourceLeaf{385}%
\textsc{von} \textsc{Zach} in 1809.

The following section contains several interesting observations and investigations connected with the state of the atmosphere, namely simultaneous meteorological observations at the hospice on Mont Cenis and in Milan, a barometric determination of the heights of the former station and Mont Colombier, a trigonometric determination of the heights of Mont-blanc (4802,7 metres) and Monte Rosa (4619,6 metres), and finally investigations of terrestrial refraction. The latter is determined from the angles of elevation of three mountains, Rocca Melone, Monte Viso and Monte Rosa, observed from three points (Milan, Turin, Mondovi). The absolute heights of the three stations are taken as given, and the heights of the observed points are eliminated. This is a procedure that can provide little certainty and that, on closer examination, also yielded little agreement. We would therefore attach little weight to the final result for the ratio of the Earth's curvature to the \textit{total} refraction (5,28 to 1). Calculation from six pairs of reciprocal zenith distances between principal triangulation points gives us a much smaller ratio on average, namely 1 to 0,1235, in very close agreement with the results found in the Hanoverian and Livonian surveys of arcs.

The tenth section deals with a much-discussed problem. Given the latitude of one endpoint of a given side of a triangle and the azimuth of that side at that endpoint, find the same quantities for the other endpoint and the difference in longitude on the elliptical spheroid. The derivation merely transforms \textsc{Legendre}'s formulas to introduce the true latitude in place of the so-called reduced latitude. The formulas are accurate through quantities of the third order, insofar as the flattening and the side of the triangle (taking the Earth's radius as the unit) are regarded as quantities of the first order. In applying the formulas to the present measurements, the quantities of the third order were omitted on the grounds that this is sufficiently accurate in practice. This can be conceded only insofar as the results are to be used merely for comparison with the astronomical determinations. For that purpose there is indeed no need to calculate the former with much greater precision than the latter permit. But if one takes a different point of view and calculates the geodetic results as accurately as

\SourceLeaf{386}%
the measurements themselves allow, so that from the results (the geodetic longitudes and latitudes) one can calculate back to the angle measurements with at least the accuracy with which they were made, the abbreviated formulas fall far short of what is needed. For very large triangles one would then even wish to be able to take the terms of the fourth order into account. With a different form of calculation this can be achieved by very flexible methods. This is no place to develop the matter further, and we content ourselves here with pointing out this need of higher geodesy. The work itself offers several cases in which the great advantages of such a treatment can be felt. For example, the intersection observations of the triangulation points Masse, Monte Soglio and Rocca Melone, made at the Turin observatory during the determinations of azimuth, are not used at all. On the assumption just stated, they could easily have provided a very valuable check and improved the accuracy.


\Needspace{10\baselineskip}
\pdfbookmark[0]{Notices. Mémorial du dépôt général de la guerre. 1830.}{en-anzeigen-memorial-1830}\hypertarget{en-anzeigen-memorial-1830}{}\zlabel{en-anzeigen-memorial-1830}
\begin{center}
\rule{.85\textwidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad 29 April 1830.\par
\rule{.85\textwidth}{.3pt}
\end{center}
\hspace*{\parindent}\textit{Mémorial du dépôt général de la guerre, imprimé par ordre du ministre.} Vol.\,I, 1829 (for 1802---1803), 696 pp. Vol.\,III, 1826 (for 1825), 466 pp. Vol.\,IV, 1828 (for 1826), 494 pp. Vol.\,V, 1829 (for 1827---1828), 490 pp., in quarto. With numerous maps and plans. Paris, \textsc{Picquet}.

The military journal named above began in 1802 at the initiative of General \textsc{Andreossy}, then director of the Depot. The aim was gradually to make some of the treasures of this remarkable institution, immeasurably enriched during the Revolutionary Wars, available for the benefit of military science and its auxiliary disciplines, including history, topography, geodesy, statistics and so on. The respite afforded by the peace that had just come was to be put to use for this purpose. The first issues of the journal thus appeared in rapid succession. When war soon broke out again, however, its progress gradually stalled, and with the seventh

\SourceLeaf{387}%
issue (1810) it ceased publication altogether. General \textsc{Guilleminot}, who took over as director of the Depot in 1822, first conceived the idea of continuing the journal on a regular basis. His acting deputy, General \textsc{Delachasse de Verigny}, brought the plan to maturity. It was also decided to make some changes to the format and to reprint, in the quarto format chosen for the continuation, the seven earlier issues. copies of which were out of print. The first two volumes of the new edition are intended for this reprint of the earlier issues. The first lies before us together with three volumes of the continuation. The second is to follow shortly.

The \textit{Dépôt de la guerre} was first established in 1688 under \textsc{Louis} XIV by the minister \textsc{Louvois}. Initially, however, it was only an archive where all official army correspondence was deposited. It attained its present form only gradually, as its scope widened and its organisation was consolidated. It took on its distinctive grandeur only once it became the centre that brought together all the results produced by an independent corps, the engineer-geographers. Some idea of the scale of the institution's activities can be gained from the fact that in 1801 its annual costs were estimated at 110000 francs, excluding staff salaries. In 1793 the latter amounted to 231100 francs.

High expectations are warranted for a journal that can draw on so extraordinarily rich a source. The more the editors focus on publishing important material hitherto inaccessible to the public and leave out what does nothing to advance science, the better those expectations will be met.

We find the earlier articles much further from this ideal than the more recent continuation. Indeed, apart from an essay on the hydrography of part of France and a note on the history of the \textit{Dépôt de la guerre}, the articles in the first volume are of such a kind that they could just as easily have been written had the \textit{Dépôt} never existed. Without denying the interest that several essays could have had thirty years ago and that some still have today, one can

\SourceLeaf{388}%
regard much of the contents only as dissertations in which elementary subjects are treated with more breadth than depth. It would, however, be inappropriate to subject these works. which belong to a time long past, to detailed criticism now.

The new continuation, by contrast, appears far more substantial, and military readers, historians and geographers will find much to learn from it. We mention here only the account of the Battle of Marengo, the history of the campaign in Germany in 1800 (which fills almost the whole fifth volume), and the military description of the Danube basin, all illustrated with a great many maps and plans. There are also the proceedings of a commission specially appointed to consider the most suitable way of representing terrain. They examine the subject from many angles and illustrate it with a considerable number of sample drawings made by different methods. Readers will find it interesting to read, in the correspondence of Count \textsc{de Gisors} with his father, the Duke \textsc{de Belle-Isle}, the conversations that the former had with \textsc{Frederick} the Second on military matters a year before the outbreak of the Seven Years' War. The same goes for a series of previously unpublished letters of \textsc{Louis} XIV, some in his own hand, which are also accompanied by a facsimile. Readers may, however, differ in how far they can see the letters from the point of view the editors wish their French readers to adopt when they remark in the introduction, \textsc{Montesquieu} \textit{regarde comme le devoir de tout écrivain homme de bien de contribuer, autant qu’il est en lui, à donner à ses concitoyens des raisons d’aimer ceux à qui ils doivent obéir. Rien n’entre mieux dans cette noble pensée de} \textsc{Montesquieu}, \textit{que la publication de ces lettres et de celles qui pourront les suivre, et tout le monde reconnaîtra dans les successeurs du grand roi tout ce que son coeur avait de paternel et son âme d’héroïque.} Finally, we must also mention the reports in the 3rd and 4th volumes on the new large map of France, whose production was ordered by a royal ordinance of 6 August 1817. The original plan was to carry out the survey at a scale of 1 to 10000 and the engraving at a scale of 1 to 50000. The total number of sheets was estimated at 611, each 800 millimetres wide and 500 millimetres high, and it was thought that the whole work could be completed in 20 years. This plan was soon abandoned, however, and the scales were reduced for the survey

\SourceLeaf{389}%
to 1 to 40000, and for the engraving to 1 to 80000. On this basis, the number of sheets (of the same size as above) was estimated at 208, the time required at 15 years, the cost of the work, the engraving and the printing of 3000 copies at 4232000 francs, and finally the selling price of each sheet at 7 francs 50 centimes, or 1560 francs for the whole map. The entire work falls within the remit of the Depot, but it is counting on the cooperation of the cadastral service, though the report does not make it entirely clear to what extent. It seems that all the detailed survey work is expected from this authority (which is responsible to another ministry), so that only the trigonometric work and the determination of elevations fall to the engineer-geographers in the survey. This dependence on another authority, with which cooperation seems less than harmonious (the failure of the first plan is attributed to insufficient support from the cadastral service), might prove very detrimental to the rapid progress hoped for in this great undertaking. Once the work is complete, a large compendium is also to be issued, making public both the numerical results for the positions and elevations of the trigonometric points and all the measurements on which they are based. This would of course satisfy all our wishes. But there is reason to fear that the time may still be very far off, and the first-order triangles and triangulation points in particular are of the greatest interest even for more advanced scientific purposes. We therefore cannot suppress the earnest wish that the full publication of the first-order triangles (all of which have already been measured) should be delayed no longer and that these results should be made available at once for the benefit of science. Those interested in higher geodesy would be all the more grateful if future volumes of the Memorial fulfilled these wishes. since the volumes published so far, which are so substantial in other respects, have given them the least attention, and the few theoretical dissertations and auxiliary tables offer no compensation for the lack of \textit{facts} that the Depot could supply so abundantly.
\begin{center}\rule{.3\textwidth}{.3pt}\end{center}


\clearpage
\SourceLeaf{390}
\fancyhead[L]{\small MISCELLANEOUS PAPERS.}
\pdfbookmark[0]{Miscellaneous papers.}{en-verschiedene-aufsaetze}\hypertarget{en-verschiedene-aufsaetze}{}\zlabel{en-verschiedene-aufsaetze}
\pdfbookmark[1]{Determination of the largest ellipse. 1810.}{en-groesste-ellipse-1810}
\begin{center}
{\Large MISCELLANEOUS PAPERS.}\par\bigskip
\rule{.85\textwidth}{.3pt}\par
v.\ \textsc{Zach}. Monatliche Correspondenz für Erd- und Himmelskunde. August 1810.\par
\rule{.85\textwidth}{.3pt}\par\bigskip
DETERMINATION OF THE LARGEST ELLIPSE\par\medskip
TANGENT TO THE FOUR SIDES OF A GIVEN QUADRILATERAL.\par\bigskip
\rule{.15\textwidth}{.3pt}
\end{center}
\hspace*{\parindent}I determine the positions of all points in the plane of the quadrilateral by abscissas and ordinates, first choosing the axis of abscissas and its origin entirely at will. I specify the quadrilateral by the points where its sides are met by the perpendiculars dropped to them from that origin, instead of specifying it by its vertices. Let these perpendiculars be \(a,a^{\prime},a^{\prime\prime},a^{\prime\prime\prime}\), and let their inclinations to the axis of abscissas be \(A,A^{\prime},A^{\prime\prime},A^{\prime\prime\prime}\), so that the coordinates of the four points of intersection just mentioned are
\[
\begin{array}{ll}
a\cos A,&a\sin A\\
a^{\prime}\cos A^{\prime},&a^{\prime}\sin A^{\prime}\\
a^{\prime\prime}\cos A^{\prime\prime},&a^{\prime\prime}\sin A^{\prime\prime}\\
a^{\prime\prime\prime}\cos A^{\prime\prime\prime},&a^{\prime\prime\prime}\sin A^{\prime\prime\prime}
\end{array}
\]

\par
\SourceLeaf{391}%
Let \(r\). be the distance of the centre of the desired ellipse from the origin of the abscissas, and \(\varphi\) the angle that the straight line drawn from the latter point to the former makes with the axis of abscissas. In other words, let \(r\cos\varphi,r\sin\varphi\) be the coordinates of the centre of the ellipse. From this it is easy to find that the perpendicular from this centre to the first side of the quadrilateral has length
\[
=a-r\cos(A-\varphi)
\]
The perpendiculars to the other three sides are expressed in the same way.

If the semimajor axis of the ellipse is denoted by \(\alpha\), the semiminor axis by \(\beta\), and the inclination of the latter to the axis of abscissas by \(\psi\), then clearly \(A-\psi\) is the inclination to the semiminor axis of the perpendicular from the centre to the first side of the quadrilateral. If that side is to be tangent to the ellipse, this perpendicular is expressed, for familiar reasons, by
\[
\BareRoot{[\alpha\alpha\sin(A-\psi)^2+\beta\beta\cos(A-\psi)^2]}
\]
We thus have the equation
\[
a-r\cos(A-\varphi)=\BareRoot{[\alpha\alpha\sin(A-\psi)^2+\beta\beta\cos(A-\psi)^2]}
\]
and three more of the same form, obtained by replacing \(a\) and \(A\) with the symbols for the other sides. If we therefore remove the radical and set, for brevity,
\[
\begin{aligned}
rr-\alpha\alpha-\beta\beta&=t\\
\alpha\alpha-\beta\beta&=u
\end{aligned}
\]
then our four equations are
\begingroup\fontsize{10}{12}\selectfont
\[
\begin{array}{rl}
\mathrm{I.}&2aa+t-4ar\cos(A-\varphi)+rr\cos2(A-\varphi)-u\cos2(A-\psi)=0\\
\mathrm{II.}&2a^{\prime}a^{\prime}+t-4a^{\prime}r\cos(A^{\prime}-\varphi)+rr\cos2(A^{\prime}-\varphi)-u\cos2(A^{\prime}-\psi)=0\\
\mathrm{III.}&2a^{\prime\prime}a^{\prime\prime}+t-4a^{\prime\prime}r\cos(A^{\prime\prime}-\varphi)+rr\cos2(A^{\prime\prime}-\varphi)-u\cos2(A^{\prime\prime}-\psi)=0\\
\mathrm{IV.}&2a^{\prime\prime\prime}a^{\prime\prime\prime}+t-4a^{\prime\prime\prime}r\cos(A^{\prime\prime\prime}-\varphi)+rr\cos2(A^{\prime\prime\prime}-\varphi)-u\cos2(A^{\prime\prime\prime}-\psi)=0
\end{array}
\]
\endgroup
If we multiply the first equation by \(\sin2(A^{\prime\prime}-A^{\prime})\), the second by \(\sin2(A-A^{\prime\prime})\), and the third by \(\sin2(A^{\prime}-A)\), and add the products, we obtain (see Art.\,78 of my \textit{Theoria motus corporum coelestium})

\SourceLeaf{392}%
\[
\begin{aligned}
\mathrm{V.}\quad&2aa\sin2(A^{\prime\prime}-A^{\prime})+2a^{\prime}a^{\prime}\sin2(A-A^{\prime\prime})+2a^{\prime\prime}a^{\prime\prime}\sin2(A^{\prime}-A)\\
&\quad+t[\sin2(A^{\prime\prime}-A^{\prime})+\sin2(A-A^{\prime\prime})+\sin2(A^{\prime}-A)]\\
&\quad-4ar\cos(A-\varphi)\sin2(A^{\prime\prime}-A^{\prime})\\
&\quad-4a^{\prime}r\cos(A^{\prime}-\varphi)\sin2(A-A^{\prime\prime})\\
&\quad-4a^{\prime\prime}r\cos(A^{\prime\prime}-\varphi)\sin2(A^{\prime}-A)=0
\end{aligned}
\]
\par
The sum by which \(t\) is multiplied here can also be expressed as
\[
4\sin(A^{\prime\prime}-A^{\prime})\sin(A^{\prime\prime}-A)\sin(A^{\prime}-A)
\]

Treating equations I, II, IV in a similar way gives an analogous equation VI, which differs from V only in that \(a^{\prime\prime},A^{\prime\prime}\) is replaced by \(a^{\prime\prime\prime},A^{\prime\prime\prime}\). If we eliminate \(t\) from equations V and VI, we readily see that the result is an equation of the form
\[
\mathrm{VII.}\qquad B+Cr\cos\varphi+Dr\sin\varphi=0
\]
where \(B,C,D\) are known quantities. Their values are easy to work out, but we shall soon show how to avoid doing so. Equation VII makes it clear that the centre of every ellipse tangent to the four sides of our quadrilateral lies on a straight line inclined to the axis of abscissas at an angle with tangent \(=-\frac{C}{D}\), and that the point of intersection has abscissa \(-\frac{B}{C}\). The position of this straight line can, however, be determined much more easily by the following considerations. A diagonal of the quadrilateral can be regarded as a vanishing ellipse tangent to the sides of the quadrilateral. Its centre then clearly lies at the midpoint of the diagonal. It follows readily that the straight line above, which is the locus of the centres of all ellipses tangent to the four sides of the quadrilateral, must be the line joining the midpoints of the two diagonals. It can therefore be found easily. I add two remarks on this point.

1) If the two midpoints coincide (in which case the quadrilateral is a parallelogram), this way of determining the

\SourceLeaf{393}%
straight line of course fails. In this case, however, it is easy to show that the common midpoint must also be the centre of the ellipse.

2) If we extend two opposite sides of the quadrilateral until they meet, and do the same for the other two, we may also regard the straight segment between the two points of intersection as a vanishing ellipse tangent to all four sides of the quadrilateral. Its midpoint must therefore lie on the same straight line that joins the midpoints of the two diagonals. To my knowledge, this general property of every quadrilateral has yet to be noted. I shall give a simple direct proof below.

To shorten the calculations still further, I shall now suppose that this straight line itself has been chosen as the axis of abscissas, so that \(\varphi=0\). The origin of the abscissas remains arbitrary as before. This very choice of \(\varphi=0\) makes one of the four fundamental equations unnecessary. To determine the four unknown quantities \(t,u,r,\psi\), we thus have the three equations
\[
\begin{aligned}
2aa+t-4ar\cos A+rr\cos2A-u\cos2(A-\psi)&=0\\
2a^{\prime}a^{\prime}+t-4a^{\prime}r\cos A^{\prime}+rr\cos2A^{\prime}-u\cos2(A^{\prime}-\psi)&=0\\
2a^{\prime\prime}a^{\prime\prime}+t-4a^{\prime\prime}r\cos A^{\prime\prime}+rr\cos2A^{\prime\prime}-u\cos2(A^{\prime\prime}-\psi)&=0
\end{aligned}
\]
together with the condition that the area of the ellipse, to which the product \(\alpha\beta\) is clearly proportional. and therefore also \(4\alpha\alpha\beta\beta\) or \((rr-t)^2-uu\), is to be a maximum.

If we set \(rr-t=\theta\) for brevity, and
\[
\begin{aligned}
b&=2(a-r\cos A)^2\\
b^{\prime}&=2(a^{\prime}-r\cos A^{\prime})^2\\
b^{\prime\prime}&=2(a^{\prime\prime}-r\cos A^{\prime\prime})^2
\end{aligned}
\]
then the equations above become
\[
\begin{aligned}
\theta+u\cos2(A-\psi)&=b\\
\theta+u\cos2(A^{\prime}-\psi)&=b^{\prime}\\
\theta+u\cos2(A^{\prime\prime}-\psi)&=b^{\prime\prime}
\end{aligned}
\]

\SourceLeaf{394}%
from which, after carrying out the requisite calculations, we readily obtain
\[
\begin{aligned}
&4\theta\sin(A^{\prime\prime}-A^{\prime})\sin(A-A^{\prime\prime})\sin(A^{\prime}-A)\\
&\qquad=b\sin2(A^{\prime\prime}-A^{\prime})+b^{\prime}\sin2(A-A^{\prime\prime})+b^{\prime\prime}\sin2(A^{\prime}-A)
\end{aligned}
\]
\[
\begin{aligned}
&4uu\sin(A^{\prime\prime}-A^{\prime})^2\sin(A-A^{\prime\prime})^2\sin(A^{\prime}-A)^2\\
&\qquad=bb\sin(A^{\prime\prime}-A^{\prime})^2\\
&\qquad\quad+b^{\prime}b^{\prime}\sin(A-A^{\prime\prime})^2\\
&\qquad\quad+b^{\prime\prime}b^{\prime\prime}\sin(A^{\prime}-A)^2\\
&\qquad\quad+2b^{\prime}b^{\prime\prime}\cos(A^{\prime\prime}-A^{\prime})\sin(A-A^{\prime\prime})\sin(A^{\prime}-A)\\
&\qquad\quad+2bb^{\prime\prime}\sin(A^{\prime\prime}-A^{\prime})\cos(A-A^{\prime\prime})\sin(A^{\prime}-A)\\
&\qquad\quad+2bb^{\prime}\sin(A^{\prime\prime}-A^{\prime})\sin(A-A^{\prime\prime})\cos(A^{\prime}-A)
\end{aligned}
\]
and hence
\[
\begin{aligned}
&4(\theta\theta-uu)\sin(A^{\prime\prime}-A^{\prime})^2\sin(A-A^{\prime\prime})^2\sin(A^{\prime}-A)^2\\
&\qquad=-bb\sin(A^{\prime\prime}-A^{\prime})^4\\
&\qquad\quad-b^{\prime}b^{\prime}\sin(A-A^{\prime\prime})^4\\
&\qquad\quad-b^{\prime\prime}b^{\prime\prime}\sin(A^{\prime}-A)^4\\
&\qquad\quad+2b^{\prime}b^{\prime\prime}\sin(A-A^{\prime\prime})^2\sin(A^{\prime}-A)^2\\
&\qquad\quad+2bb^{\prime\prime}\sin(A^{\prime\prime}-A^{\prime})^2\sin(A^{\prime}-A)^2\\
&\qquad\quad+2bb^{\prime}\sin(A^{\prime\prime}-A^{\prime})^2\sin(A^{\prime\prime}-A)^2
\end{aligned}
\]
\par
I have included these formulas here because they can sometimes be useful in other cases too. It is easy to see that the expression on the right-hand side is the product of the four factors.
\[
\begin{array}{l}
+\BareRoot{b}.\sin(A^{\prime\prime}-A^{\prime})+\BareRoot{b^{\prime}}.\sin(A-A^{\prime\prime})+\BareRoot{b^{\prime\prime}}.\sin(A^{\prime}-A)\\
-\BareRoot{b}.\sin(A^{\prime\prime}-A^{\prime})+\BareRoot{b^{\prime}}.\sin(A-A^{\prime\prime})+\BareRoot{b^{\prime\prime}}.\sin(A^{\prime}-A)\\
+\BareRoot{b}.\sin(A^{\prime\prime}-A^{\prime})-\BareRoot{b^{\prime}}.\sin(A-A^{\prime\prime})+\BareRoot{b^{\prime\prime}}.\sin(A^{\prime}-A)\\
+\BareRoot{b}.\sin(A^{\prime\prime}-A^{\prime})+\BareRoot{b^{\prime}}.\sin(A-A^{\prime\prime})-\BareRoot{b^{\prime\prime}}.\sin(A^{\prime}-A)
\end{array}
\]
\par
Substituting here the values of \(b,b^{\prime},b^{\prime\prime}\) and setting, for brevity,
\[
a\sin(A^{\prime\prime}-A^{\prime})+a^{\prime}\sin(A-A^{\prime\prime})+a^{\prime\prime}\sin(A^{\prime}-A)=M
\]
we find that
\[
(\theta\theta-uu)\sin(A^{\prime\prime}-A^{\prime})^2\sin(A-A^{\prime\prime})^2\sin(A^{\prime}-A)^2
\]
equals the product of the four factors

\SourceLeaf{395}%
\[
\begin{array}{l}
M\\
M-2(a-r\cos A)\sin(A^{\prime\prime}-A^{\prime})\\
M-2(a^{\prime}-r\cos A^{\prime})\sin(A-A^{\prime\prime})\\
M-2(a^{\prime\prime}-r\cos A^{\prime\prime})\sin(A^{\prime}-A)
\end{array}
\]
We thus clearly have an equation of the form
\[
\gamma+\delta r+\varepsilon rr+\zeta r^3=\theta\theta-uu=4\alpha\alpha\beta\beta
\]
where \(\gamma,\delta,\varepsilon,\zeta\) are given quantities. The condition for a maximum then clearly determines \(r\) from the following quadratic equation
\[
\delta+2\varepsilon r+3\zeta rr=0
\]
\par
The coefficients of this equation are found still more easily by the following consideration. For any ellipse tangent to the four sides of the quadrilateral whose centre has abscissa \(r\), four times the product of the squares of its semimajor and semiminor axes is in general
\[
=\gamma+\delta r+\varepsilon rr+\zeta r^3
\]
and this expression must give \(=0\) when a value corresponding to one of the three vanishing ellipses considered above is substituted for \(r\). These three values are the distances from the origin of the abscissas to the two midpoints of the diagonals of the quadrilateral and to the midpoint of the straight segment joining the intersections of the two pairs of sides of the quadrilateral. I denote these three points by \(C,D,E\) and their abscissas by \(c,d,e\). Thus
\[
r^3+\tfrac{\varepsilon}{\zeta}rr+\tfrac{\delta}{\zeta}r+\tfrac{\gamma}{\zeta}
\]
must clearly be identical to the product \((r-c)(r-d)(r-e)\). Consequently the quadratic equation above is
\[
3rr-2r(c+d+e)+cd+ce+de=0
\]
Its roots are
\[
\tfrac{c+d+e}{3}+\tfrac13\BareRoot{(cc+dd+ee+cd+ce+de)}
\]

\SourceLeaf{396}%
and
\[
\tfrac{c+d+e}{3}-\tfrac13\BareRoot{(cc+dd+ee+cd+ce+de)}
\]

The radical expression \(\BareRoot{(cc+dd+ee+cd+ce+de)}\) can also be written in the form
\[
\BareRoot{[(d-c)^2+(d-c)(e-d)+(e-d)^2]}
\]
It is therefore the third side of a triangle with two sides \(d-c\) and \(e-d\) and included angle \(=120^{0}\). If we construct on \(CD\) an equilateral triangle with apex \(F\), then \(EF\) equals the radical expression, so the two values of \(r\) can readily be constructed. It is easy to show that one of these values must lie between \(c\) and \(d\) and the other between \(d\) and \(e\), and that only the former actually gives the centre of the largest ellipse. For the other value,
\[
\gamma+\delta r+\varepsilon rr+\zeta r^3
\]
will attain a minimum instead of a maximum, or rather will take its greatest \textit{negative} value, to which only an imaginary value of \(\alpha\beta\) can correspond. It is easy to see that this must refer to a hyperbola.

Once the centre of the required ellipse has been found, determining the remaining unknown quantities presents no difficulty. From \(\theta\) and \(r\) we find \(t\). From \(t\) and \(u\) we then find \(\alpha\) and \(\beta\), and from one or more of the equations above we find \(\psi\). This determines both the dimensions and the position of the ellipse completely.

I must also point out that the problem solved here differs slightly from the one recently posed in the \textit{Monatl. Corresp.} There are cases in which the largest ellipse that can be drawn \textit{inside} a quadrilateral does not touch one of its four sides. A closer examination of those cases is beyond my purpose here.

\par\medskip\Needspace{4\baselineskip}
\pdfbookmark[2]{Direct proof of the theorem above concerning quadrilaterals.}{en-ellipse-directer-beweis}
\begin{center}\textit{Direct proof of the theorem above concerning quadrilaterals.}\end{center}
\hspace*{\parindent}Let \(A,B,C,D\) be the four vertices of the quadrilateral. Let \(E\) be the intersection of \(AB\) and \(DC\), let \(F\) be the intersection of \(BC\) and \(AD\), and let \(G,H\) and \(I\)

\SourceLeaf{397}%
be the midpoints of \(AC,BD\) and \(EF\), respectively. Choosing the axis of abscissas and the origin entirely at will, I denote the coordinates of these nine points by \(a,a^{\prime}\quad b,b^{\prime}\quad c,c^{\prime}\quad d,d^{\prime}\) and so on. Since the three points \(A,B,E\) lie on a straight line, their coordinates satisfy the following condition
\[
a(e^{\prime}-b^{\prime})+b(a^{\prime}-e^{\prime})+e(b^{\prime}-a^{\prime})=0
\]
Likewise, since \(ADF,BCF,DCE\) are straight lines, we have
\[
\begin{aligned}
a(f^{\prime}-d^{\prime})+d(a^{\prime}-f^{\prime})+f(d^{\prime}-a^{\prime})&=0\\
b(c^{\prime}-f^{\prime})+c(f^{\prime}-b^{\prime})+f(b^{\prime}-c^{\prime})&=0\\
c(e^{\prime}-d^{\prime})+d(c^{\prime}-e^{\prime})+e(d^{\prime}-e^{\prime})&=0
\end{aligned}
\]

Adding these four equations gives
\[
(a+c)(e^{\prime}+f^{\prime}-b^{\prime}-d^{\prime})+(b+d)(a^{\prime}+c^{\prime}-e^{\prime}-f^{\prime})+(e+f)(b^{\prime}+d^{\prime}-a^{\prime}-c^{\prime})=0
\]
or, since clearly
\[
\begin{array}{lll}
\tfrac12(a+c)=g,&\tfrac12(b+d)=h,&\tfrac12(e+f)=i\\
\tfrac12(a^{\prime}+c^{\prime})=g^{\prime},&\tfrac12(b^{\prime}+d^{\prime})=h^{\prime},&\tfrac12(e^{\prime}+f^{\prime})=i^{\prime}
\end{array}
\]
we get
\[
g(i^{\prime}-h^{\prime})+h(g^{\prime}-i^{\prime})+i(h^{\prime}-g^{\prime})=0
\]
This is the condition for \(G,H,I\) to lie on one straight line.
\par\bigskip\centerline{\rule{.25\textwidth}{.3pt}}


\clearpage
\SourceLeaf{398}
\fancyhead[L]{\small SUPPLEMENTS TO THE GEOMETRY OF POSITION.}
\pdfbookmark[1]{Supplements to Carnot's Geometry of Position. 1810.}{en-carnot-zusaetze}
\begin{center}
{\Large SUPPLEMENTS.}\par\bigskip
TO CARNOT'S GEOMETRY OF POSITION\par\bigskip
TRANSLATED BY SCHUMACHER.\quad 1810.\par\bigskip
\rule{.1\textwidth}{.3pt}
\end{center}
\par\medskip\Needspace{5\baselineskip}
\pdfbookmark[2]{I.}{en-carnot-zusatz-i}
\centerline{\textbf{I.}}\nobreak\smallskip
\{I owe the following analytical treatment of the notable points of a triangle to the kindness of Professor \textsc{Gauss}. \textsc{Schumacher}.\}

Let \(A,A^{\prime},A^{\prime\prime}\) be the three vertices of a triangle and let their respective coordinates be
\[
\begin{array}{ll}
x,&y\\x^{\prime},&y^{\prime}\\x^{\prime\prime},&y^{\prime\prime}
\end{array}
\]
\par
The coordinates of \(B,B^{\prime},B^{\prime\prime}\) that bisect the sides \(A^{\prime}A^{\prime\prime},A^{\prime\prime}A,AA^{\prime}\) are evidently
\[
\begin{array}{ll}
\tfrac12(x^{\prime}+x^{\prime\prime}),&\tfrac12(y^{\prime}+y^{\prime\prime})\\
\tfrac12(x^{\prime\prime}+x),&\tfrac12(y^{\prime\prime}+y)\\
\tfrac12(x+x^{\prime}),&\tfrac12(y+y^{\prime})
\end{array}
\]
\par
On the lines \(AB,A^{\prime}B^{\prime},A^{\prime\prime}B^{\prime\prime}\), extending them forward or backward if necessary, take segments measured from \(A,A^{\prime},A^{\prime\prime}\) proportional to the corresponding vertex-to-midpoint segments, in the ratio \(n:1\). If the segments are taken backward, \(n\) is to be regarded as negative. Let \(C,C^{\prime},C^{\prime\prime}\) be the endpoints of these segments. Their coordinates are

\SourceLeaf{399}%
\[
\begin{array}{ll}
x+n\tfrac12(x^{\prime}+x^{\prime\prime}-2x),&y+n\tfrac12(y^{\prime}+y^{\prime\prime}-2y)\\
x^{\prime}+n\tfrac12(x^{\prime\prime}+x-2x^{\prime}),&y^{\prime}+n\tfrac12(y^{\prime\prime}+y-2y^{\prime})\\
x^{\prime\prime}+n\tfrac12(x+x^{\prime}-2x^{\prime\prime}),&y^{\prime\prime}+n\tfrac12(y+y^{\prime}-2y^{\prime\prime})
\end{array}
\]
or, if we set
\[
\begin{aligned}1-n&=\alpha\\\tfrac12n&=\beta\end{aligned}
\]
they are
\[
\begin{array}{ll}
\alpha x+\beta(x^{\prime}+x^{\prime\prime}),&\alpha y+\beta(y^{\prime}+y^{\prime\prime})\\
\alpha x^{\prime}+\beta(x^{\prime\prime}+x),&\alpha y^{\prime}+\beta(y^{\prime\prime}+y)\\
\alpha x^{\prime\prime}+\beta(x+x^{\prime}),&\alpha y^{\prime\prime}+\beta(y+y^{\prime})
\end{array}
\]
\par
From the points \(C,C^{\prime},C^{\prime\prime}\) drop perpendiculars to \(A^{\prime}A^{\prime\prime},A^{\prime\prime}A,AA^{\prime}\) and find the positions of the three points where these perpendiculars intersect. Let the coordinates of the intersection of the last two perpendiculars be
\[
\xi,\quad\eta
\]
They can be determined by the following theorem.

If
\[
\begin{array}{ll}
a,&b\\a^{\prime},&b^{\prime}\\a^{\prime\prime},&b^{\prime\prime}\\a^{\prime\prime\prime},&b^{\prime\prime\prime}
\end{array}
\]
are the coordinates of four points, and the straight line through the first and second points is perpendicular to the line through the third and fourth, we have
\begingroup\small
\[
\begin{aligned}
\tfrac{b^{\prime}-b}{a^{\prime}-a}&=\text{tangent of the inclination of the first line to the axis of abscissas}\\
\tfrac{b^{\prime\prime\prime}-b^{\prime\prime}}{a^{\prime\prime\prime}-a^{\prime\prime}}&=\text{tangent of the inclination of the second line to the axis of abscissas}
\end{aligned}
\]
\endgroup
and hence, since one inclination is \(90^{0}\) greater than the other, the product of the two tangents is \(=-1\), so
\[
\tfrac{b^{\prime}-b}{a^{\prime}-a}.\tfrac{b^{\prime\prime\prime}-b^{\prime\prime}}{a^{\prime\prime\prime}-a^{\prime\prime}}=-1
\]
In our case, therefore,

\SourceLeaf{400}%
\[
\begin{aligned}
\tfrac{\alpha y^{\prime}+\beta(y^{\prime\prime}+y)-\eta}{\alpha x^{\prime}+\beta(x^{\prime\prime}+x)-\xi}.\tfrac{y^{\prime\prime}-y}{x^{\prime\prime}-x}&=-1\\
\tfrac{\alpha y^{\prime\prime}+\beta(y+y^{\prime})-\eta}{\alpha x^{\prime\prime}+\beta(x+x^{\prime})-\xi}.\tfrac{y-y^{\prime}}{x-x^{\prime}}&=-1
\end{aligned}
\]
Elimination readily gives
\[
\begin{aligned}
\xi&=\tfrac{(y-y^{\prime})(y^{\prime}-y^{\prime\prime})(y^{\prime\prime}-y)(\alpha-\beta)}{y(x^{\prime\prime}-x^{\prime})+y^{\prime}(x-x^{\prime\prime})+y^{\prime\prime}(x^{\prime}-x)}\\
&\quad+\alpha.\tfrac{xy(x^{\prime\prime}-x^{\prime})+x^{\prime}y^{\prime}(x-x^{\prime\prime})+x^{\prime\prime}y^{\prime\prime}(x^{\prime}-x)}{y(x^{\prime\prime}-x^{\prime})+y^{\prime}(x-x^{\prime\prime})+y^{\prime\prime}(x^{\prime}-x)}\\
&\quad+\beta.\tfrac{y(x^{\prime\prime}x^{\prime\prime}-x^{\prime}x^{\prime})+y^{\prime}(xx-x^{\prime\prime}x^{\prime\prime})+y^{\prime\prime}(x^{\prime}x^{\prime}-xx)}{y(x^{\prime\prime}-x^{\prime})+y^{\prime}(x-x^{\prime\prime})+y^{\prime\prime}(x^{\prime}-x)}
\end{aligned}
\]
\par
The value of \(\eta\) follows from that of \(\xi\) by exchanging all \(x,x^{\prime},x^{\prime\prime}\) with the corresponding \(y,y^{\prime},y^{\prime\prime}\), as can also be readily seen in advance.

The coordinates of the intersection of the first and last perpendiculars are readily obtained from \(\xi\) and \(\eta\) by interchanging \(x\) with \(x^{\prime}\) and \(y\) with \(y^{\prime}\). But this does not change the values of \(\xi\) and \(\eta\), since the coordinates of the points \(A,A^{\prime},A^{\prime\prime}\) clearly enter both expressions in the same way. This second intersection therefore clearly coincides with the first, and for the same reason the third intersection also coincides with the first two.

For the centre of gravity, moreover, we evidently have
\[
n=\tfrac23
\]
so
\[
\alpha=\beta=\tfrac13
\]
and therefore
\[
\begin{aligned}\xi&=\tfrac13(x+x^{\prime}+x^{\prime\prime})\\\eta&=\tfrac13(y+y^{\prime}+y^{\prime\prime})\end{aligned}
\]
\par
For the centre of the circumscribed circle we have
\[
n=1
\]
so
\[
\alpha=0,\quad\beta=\tfrac12
\]
\par
For the point of intersection of the perpendiculars from \(A\) and the other vertices themselves, we have
\[
n=0
\]

\SourceLeaf{401}%
or
\[
\alpha=1,\quad\beta=0
\]
\par
The denominator in the expressions for \(\xi,\eta\) is twice the area of the triangle.

\par\medskip\Needspace{5\baselineskip}
\pdfbookmark[2]{II.}{en-carnot-zusatz-ii}
\centerline{\textbf{II.}}\nobreak\smallskip
There is a very simple way to show that the perpendiculars from the vertices of a triangle to the opposite sides meet at one point.

\begingroup\rightskip=0pt plus 1em
Let the given triangle be \(BDF\) and the perpendiculars just mentioned be \(\overline{BI},\overline{DG},\overline{FH}\).\par
\endgroup

Through each vertex of the triangle draw a line parallel to the opposite side. These lines meet at the points \(A,C,E\). Thus \(\overline{FH}\) is also perpendicular to \(\overline{AE}\), \(\overline{GD}\) to \(\overline{CE}\), and \(\overline{BI}\) to \(\overline{AC}\). Moreover,
\[
\begin{aligned}\overline{AB}&=\overline{BC}\\\overline{ED}&=\overline{DC}\\\overline{AF}&=\overline{FE}\end{aligned}
\]
Draw a circle around the triangle \(ACE\). Its centre lies on each of \(\overline{BI}\), \(\overline{DG}\) and \(\overline{FH}\), so the three lines must meet at one point.

\textsc{Puissant}, in his Recueil des propositions de Géométrie, gives an elegant analytical proof and adds a geometrical one that does not have the same merit.

\par\medskip\Needspace{5\baselineskip}
\pdfbookmark[2]{First handwritten remark.}{en-carnot-handschriftlich-i}
\begin{center}[\textit{First handwritten remark.}]\end{center}
\hspace*{\parindent}Let \(\alpha,\beta,\gamma\) be the complex numbers corresponding in their natural order to the three vertices of a triangle, let \(A,B,C\) be its three angles, and let \(u\) be the complex number for the centre of the [circumscribed] circle. Then
\begingroup\footnotesize
\[
\begin{aligned}
2u&=\alpha+\beta+(\beta-\alpha)\operatorname{cotg}C.i=\alpha(1-i\operatorname{cotg}C)+\beta(1+i\operatorname{cotg}C)\\
&\hphantom{=\alpha+\beta+(\beta-\alpha)\operatorname{cotg}C.i}=\beta(1-i\operatorname{cotg}A)+\gamma(1+i\operatorname{cotg}A)\\
&\hphantom{=\alpha+\beta+(\beta-\alpha)\operatorname{cotg}C.i}=\gamma(1-i\operatorname{cotg}B)+\alpha(1+i\operatorname{cotg}B)
\end{aligned}
\]
\endgroup

\SourceLeaf{402}%
\par
If \(t\) is the complex number for the centre of gravity, then \(3t=\alpha+\beta+\gamma\) and hence
\[
\begin{aligned}
3t-2u&=\alpha+(\beta-\gamma)\operatorname{cotg}A.i\\
&=\beta+(\gamma-\alpha)\operatorname{cotg}B.i\\
&=\gamma+(\alpha-\beta)\operatorname{cotg}C.i
\end{aligned}
\]
\par
This \(3t-2u\) is the complex number for the point where the three perpendiculars from the vertices to the opposite sides meet.

Subtracting therefore gives
\[
\begin{aligned}
0&=\alpha-\beta+\{\alpha\operatorname{cotg}B+\beta\operatorname{cotg}A-\gamma(\operatorname{cotg}A+\operatorname{cotg}B)\}.i\\
0&=\beta-\gamma+\{\beta\operatorname{cotg}C+\gamma\operatorname{cotg}B-\alpha(\operatorname{cotg}B+\operatorname{cotg}C)\}.i\\
0&=\gamma-\alpha+\{\gamma\operatorname{cotg}A+\alpha\operatorname{cotg}C-\beta(\operatorname{cotg}C+\operatorname{cotg}A)\}.i
\end{aligned}
\]
\par\medskip\Needspace{5\baselineskip}
\pdfbookmark[2]{Second handwritten remark.}{en-carnot-handschriftlich-ii}
\begin{center}[\textit{Second handwritten remark.}]\end{center}
\hspace*{\parindent}Let \(a,b,c,d\) be four points on the circumference of a circle of radius \(1\) and also the complex numbers corresponding to those points [with the complex number corresponding to the centre taken to be \(0\)]. Let \(p,q,r\) be the intersections of the lines \(\tfrac{ab}{cd},\tfrac{ac}{bd},\tfrac{ad}{bc}\). Finally, let \(p^*\) be the midpoint of the chord at whose endpoints the tangents meet at \(p\), and let \(q^*,r^*\) be defined in the same way. Then, with primed letters always denoting the respective conjugates, we have
\[
\begin{aligned}
p&=\frac{abc+abd-acd-bcd}{ab-cd}=a-\frac{b(a-c)(a-d)}{ab-cd}\\
q&=\frac{abc+acd-abd-bcd}{ac-bd}=a-\frac{c(a-b)(a-d)}{ac-bd}\\
r&=\frac{acd+abd-abc-bcd}{ad-bc}=a-\frac{d(a-b)(a-c)}{ad-bc}
\end{aligned}
\]
\[
p-q=(a-d)(b-c)\frac{abd+acd-abc-bcd}{(ab-cd)(ac-bd)}=\frac{(a-d)(b-c)(ad-bc)r}{(ab-cd)(ac-bd}
\]
\[
p^*=\frac1{p^{\prime}}=\frac{ab-cd}{a+b-c-d}=a-\frac{(a-c)(a-d)}{a+b-c-d}
\]
\begingroup\footnotesize
\[
p^*-q=\frac{(a-d)(b-c)(ad-bc)}{(ac-bd)(a+b-c-d)}=p^*.\frac{(a-d)(b-c)(ad-bc)}{(ab-cd)(ac-bd)}=p^*\frac{p-q}{r}
\]
\endgroup
or \(p^*(q+r-p)=qr\), likewise \(q^*(p+r-q)=pr\), and \(r^*(p+q-r)=pq\)

\SourceLeaf{403}%
\[
\left.\begin{aligned}
\frac{r-q}{p^*-q}&=\frac{(a-b)(d-c)(ab-cd)^2}{(a-d)(b-c)(ad-bc)^2}.pp^{\prime}\\
\frac{r-q}{p^*-r}&=\frac{(a-b)(d-c)(ab-cd)^2}{(a-c)(b-d)(ac-bd)^2}.pp^{\prime}\\
\frac{p^*-r}{p^*-q}&=\frac{(a-c)(b-d)(ac-bd)^2}{(a-d)(b-c)(ad-bc)^2}
\end{aligned}\right\}\ \text{are real numbers}
\]
or \(p^*,q,r\) lie on a straight line perpendicular to \(0p^*p\)
\par\medskip\Needspace{5\baselineskip}
\pdfbookmark[2]{V.}{en-carnot-zusatz-v}
\centerline{\textbf{V.}}\nobreak\smallskip
\{Inscribe in a given circle a polygon whose sides pass through an equal number of given points. \textsc{Schumacher}.\}

Let \(r\) be the radius of the circle and let the coordinates of the vertices of the polygon be
\[
\begin{array}{llll}
r\cos\varphi,&r\cos\varphi^{\prime},&r\cos\varphi^{\prime\prime}&\text{etc.}\\
r\sin\varphi,&r\sin\varphi^{\prime},&r\sin\varphi^{\prime\prime}&\text{etc.}
\end{array}
\]
Finally, let the coordinates of the given points through which the sides of the polygon pass when extended (the sides joining the first and second vertices, the second and third, and so on, respectively) be
\[
\begin{array}{llll}
a\cos A,&a^{\prime}\cos A^{\prime},&a^{\prime\prime}\cos A^{\prime\prime}&\text{etc.}\\
a\sin A,&a^{\prime}\sin A^{\prime},&a^{\prime\prime}\sin A^{\prime\prime}&\text{etc.}
\end{array}
\]
\par
When three points whose coordinates are \(x,y;\ x^{\prime},y^{\prime};\ x^{\prime\prime},y^{\prime\prime}\) lie on a straight line, the condition
\[
xy^{\prime}+x^{\prime}y^{\prime\prime}+x^{\prime\prime}y-x^{\prime}y-x^{\prime\prime}y^{\prime}-xy^{\prime\prime}=0
\]
holds. It follows that
\[
\left.\begin{aligned}
rr\cos\varphi\sin\varphi^{\prime}+ra\cos\varphi^{\prime}\sin A+ar\cos A\sin\varphi\\
-rr\cos\varphi^{\prime}\sin\varphi-ar\cos A\sin\varphi^{\prime}-ra\cos\varphi\sin A
\end{aligned}\right\}=0
\]
or
\[
r\sin(\varphi^{\prime}-\varphi)-a\sin(\varphi^{\prime}-A)+a\sin(\varphi-A)=0
\]
or
\[
r\cos\tfrac12(\varphi^{\prime}-\varphi)=a\cos\tfrac12(\varphi^{\prime}+\varphi-2A)
\]

\SourceLeaf{404}%
\par
If we expand these two cosines, divide by \(\cos\tfrac12\varphi\cos\tfrac12\varphi^{\prime}\), and denote \(\operatorname{tang}\tfrac12\varphi\) .by \(t\) and \(\operatorname{tang}\tfrac12\varphi^{\prime}\) by \(t^{\prime}\)
\[
\text{and}\quad\frac{a\sin A}{r-a\cos A}=\alpha,\quad\frac{r+a\cos A}{r-a\cos A}=\beta,\quad\text{we obtain}
\]
\[
\text{I.}\qquad t=\tfrac{1-\alpha t^{\prime}}{\alpha-\beta t^{\prime}}
\]
\par
In much the same way, if we set
\[
\operatorname{tang}\tfrac12\varphi^{\prime\prime}=t^{\prime\prime}\quad\frac{a^{\prime}\sin A^{\prime}}{r^{\prime}-a^{\prime}\cos A^{\prime}}=\alpha^{\prime},\quad\frac{r+a^{\prime}\cos A^{\prime}}{r-a^{\prime}\cos A^{\prime}}=\beta^{\prime}
\]
we obtain
\[
\text{II.}\qquad t^{\prime}=\tfrac{1-\alpha^{\prime}t^{\prime\prime}}{\alpha^{\prime}-\beta^{\prime}t^{\prime\prime}}\ \text{etc.}
\]
\par
We see from this that we get as many equations as the polygon has sides, and that combining them ultimately yields a quadratic equation for \(t\).
\par\medskip\Needspace{5\baselineskip}
\pdfbookmark[2]{VI.}{en-carnot-zusatz-vi}
\centerline{\textbf{VI.}}\nobreak\smallskip
\textsc{Problem}. Given three circles in position and size, draw a fourth circle tangent to all three.

\textit{Solution}. Draw two mutually perpendicular axes through the centre of one circle and denote the distances from these lines by
\[
\begin{array}{rl}
\text{of the centre of the second circle}\quad .\ .\ .\ .\ .&a,\quad b\\
\text{of the third circle}\quad .\ .\ .\ .\ .&a^{\prime},\quad b^{\prime}\\
\text{of the required circle}\quad .\ .\ .\ .\ .&x,\quad y
\end{array}
\]
\par
Let the distance from the centre of the first circle to the centre of the required circle be \(=z\). Then
\begin{list}{}{\setlength{\leftmargin}{3em}\setlength{\labelwidth}{2.5em}\setlength{\labelsep}{.5em}}
\item[\(z-c\)] is the distance from the centre of the second circle to the centre of the required circle,
\item[\(z-c^{\prime}\)] is the distance from the centre of the third circle to the centre of the required circle,
\end{list}

\SourceLeaf{405}%
where \(c\) is the difference between the radii of the first and second circles and \(c^{\prime}\) the difference between the radii of the first and third.

We have the following equations
\[
\begin{aligned}
xx+yy&=zz\\
(x-a)^2+(y-b)^2&=(z-c)^2\\
(x-a^{\prime})^2+(y-b^{\prime})^2&=(z-c^{\prime})^2
\end{aligned}
\]
If we set
\[
\begin{aligned}x&=z\cos\varphi\\y&=z\sin\varphi\end{aligned}
\]
we obtain from the preceding equations
\[
\begin{aligned}
aa+bb-cc&=2az\cos\varphi+2bz\sin\varphi-2cz\\
a^{\prime}a^{\prime}+b^{\prime}b^{\prime}-c^{\prime}c^{\prime}&=2a^{\prime}z\cos\varphi+2b^{\prime}z\sin\varphi-2c^{\prime}z
\end{aligned}
\]
Divide the first equation by \(a\cos\varphi+b\sin\varphi-c\) and the second by \(a^{\prime}\cos\varphi+b^{\prime}\sin\varphi-c^{\prime}\). Subtracting one from the other then gives
\[
\frac{a^{\prime}a^{\prime}+b^{\prime}b^{\prime}-c^{\prime}c^{\prime}}{a^{\prime}\cos\varphi+b^{\prime}\sin\varphi-c^{\prime}}-\frac{aa+bb-cc}{a\cos\varphi+b\sin\varphi-c}=0
\]
or, if we write
\[
\begin{aligned}a^{\prime}a^{\prime}+b^{\prime}b^{\prime}-c^{\prime}c^{\prime}&=A^{\prime}\\aa+bb-cc&=A\end{aligned}
\]
this becomes
\[
(A^{\prime}a-Aa^{\prime})\cos\varphi+(A^{\prime}b-Ab^{\prime})\sin\varphi=A^{\prime}c-Ac^{\prime}
\]
If we now set
\[
\begin{aligned}A^{\prime}a-Aa^{\prime}&=R\cos M\\A^{\prime}b-Ab^{\prime}&=R\sin M\\A^{\prime}c-Ac^{\prime}&=N\end{aligned}
\]
our equation becomes
\[
R\cos(\varphi-M)=N
\]
where everything except \(\varphi\) is given. From this we get two values for \(\varphi\), and we must choose between them according to how the required circle is to touch the given circles.

\SourceLeaf{406}%
\par\medskip\Needspace{6\baselineskip}
\pdfbookmark[2]{VII.}{en-carnot-zusatz-vii}
\centerline{\textbf{VII.}}\nobreak\smallskip
\begin{center}\textit{Derivation of the basic formulas of spherical trigonometry.}\end{center}
\hspace*{\parindent}If \(a,b,c\) are the sides of a spherical triangle and \(A,B,C\) the opposite angles, then
\[
\cos a=\cos b.\cos c+\sin b.\sin c.\cos A
\]
as \textsc{Lagrange} elegantly proved when both \(b\) and \(c\) are less than \(90^{0}\). The proof can readily be extended to all the other cases.

The following cases are possible.
\[
\text{I.}\quad .\ .\ .\ .\ .\ .\qquad b<90^{0},\quad c<90^{0}
\]
\par
Here the proof applies directly.
\[
\text{II.}\quad .\ .\ .\ .\ .\ .\qquad b>90^{0},\quad c>90^{0}
\]
\par
Extend the sides \(b\) and \(c\) beyond the points \(B\) and \(C\) until they meet at \(A^{\prime}\), and find the value of \(a\) by considering the triangle \(A^{\prime}BC\).
\[
\text{III.}\quad .\ .\ .\ .\ .\ .\qquad b>90^{0},\quad c<90^{0}
\]
\par
Extend the sides \(b\) and \(a\) beyond the points \(A\) and \(B\) until they meet at \(C^{\prime}\). In the triangle \(C^{\prime}AB\), case I then gives
\[
\cos(180^{0}-a)=\cos c.\cos(180^{0}-b)+\sin c.\sin(180^{0}-b).\cos(180^{0}-A)
\]
which is identical to the basic formula.

The case \(b<90^{0}\) and \(c>90^{0}\) is essentially the same.
\par\Needspace{5\baselineskip}
\[
\text{IV.}\quad .\ .\ .\ .\ .\ .\qquad b=90^{0},\quad A=90^{0}
\]
\par
Here \(C\) is the pole of \(AB\), so necessarily \(a=90^{0}\) as well. The formula
\[
\cos a=\cos b.\cos c+\sin b.\sin c.\cos A
\]
is therefore evident. The case \(c=90^{0},\ A=90^{0}\) is essentially the same.

\SourceLeaf{407}%
\[
\text{V.}\quad .\ .\ .\ .\ .\ .\ .\qquad b=90^{0},\quad A\gtrless90^{0}
\]
\par
1) \(c=90^{0}\). Then \(A\) is the pole of \(c\), so \(b=90^{0}\), and \(a=A\). The equation
\[
\cos a=\cos b.\cos c+\sin b.\sin c.\cos A
\]
is evident.

2) \(c<90^{0}\). Extend \(c\) beyond \(B\) until its length is \(90^{0}\). Considering the triangle then gives
\[
\cos a=\cos(90^{0}-c).\cos A+\sin(90^{0}-c).\sin A.\cos90^{0}
\]
or
\[
\cos a=\sin c.\cos A
\]
so the formula is also correct in this case.

3) \(c>90^{0}\). From \(c\), an arc of \(90^{0}\) is cut off at the point \(R\). Considering the triangle \(BRC\) then gives
\[
\cos a=\cos(c-90^{0}).\cos A+\sin(c-90^{0}).\sin A.\cos90^{0}
\]
or
\[
\cos a=\sin c.\cos A
\]
as in the preceding case.

The cases in which \(b<90^{0}\) or \(b>90^{0}\), with \(c=90^{0}\) at the same time, are essentially the same as the preceding two cases.

Listing all the possible cases, we obtain the proof as follows
\begin{center}
\begin{tabular}{ll}
Both sides less than \(90^{0}\)&from I\\
Both sides greater than \(90^{0}\)&from II\\
One greater and the other less than \(90^{0}\)&from III\\
Both \(=90^{0}\)&from IV and V.\,1.\\
One \(=90^{0}\) and the other less&from IV and V.\,2.\\
One \(=90^{0}\) and the other greater&from IV and V.\,3.\\
\end{tabular}
\end{center}
\hspace*{\parindent}We can therefore take the following formula to hold in general
\[
\text{(A)}\quad .\ .\ .\ .\ .\quad\cos a=\cos b.\cos c+\sin b.\sin c.\cos A
\]
and likewise

\SourceLeaf{408}%
\[
\text{(2)}\quad .\ .\ .\ .\ .\quad\cos b=\cos a.\cos c+\sin a.\sin c.\cos B
\]
Dividing (A) by \(\sin c\), multiplying (2) by \(\operatorname{cotg}c\) and adding gives
\[
\frac{\cos a}{\sin c}=\frac{\cos a\cos c^2}{\sin c}+\sin b.\cos A+\sin a.\cos c.\cos B
\]
so
\[
\text{(3)}\quad .\ .\ .\quad\cos a.\sin c=\sin b.\cos A+\sin a.\cos c.\cos B
\]
and likewise
\[
\text{(4)}\quad .\ .\ .\quad\cos c.\sin a=\sin b.\cos C+\sin c.\cos a.\cos B
\]
\par
Multiplying (4) by \(\cos B\) and adding (3) gives
\[
\text{(5)}\quad .\ .\quad\cos a.\sin c.\sin B^2=\sin b.\cos A+\sin b.\cos B.\cos C
\]
and likewise
\[
\text{(6)}\quad .\ .\quad\cos a.\sin b.\sin C^2=\sin c.\cos A+\sin c.\cos B.\cos C
\]
\par
If we multiply (5) by \(\frac{\sin c}{\cos a}\) and subtract (6) multiplied by \(\frac{\sin b}{\cos a}\), we obtain
\[
\text{(7)}\quad .\ .\ .\ .\ .\quad\sin c^2.\sin B^2-\sin b^2.\sin C^2=0
\]
or
\[
\text{(B)}\quad .\ .\ .\ .\ .\ .\quad\sin c.\sin B=\sin b.\sin C
\]
Dividing (A,\,5) by \(\sin b\) and subtracting (B) multiplied by \(\frac{\cos a\sin B}{\sin b}\) gives
\[
\text{(C)}\quad .\ .\ .\ .\quad\cos A=-\cos B.\cos C+\sin B.\sin C.\cos a
\]
Finally, dividing (A,\,4) by \(\sin c\) and subtracting (B) multiplied by \(\frac{\operatorname{cotg}C}{\sin c}\) gives
\[
\text{(D)}\quad .\ .\ .\ .\quad\operatorname{cotg}c.\sin a-\operatorname{cotg}C.\sin B=\cos a.\cos B
\]
\par
From these four basic formulas follow at once the so-called analogies of \textsc{Napier} and the shortcuts available when the spherical triangle is required to be right-angled.

\{Compare this derivation with \textsc{Lagrange}'s in the sixth issue of the \textit{Journal de l’Ecole Polytechnique}.\}

\SourceLeaf{409}%
\par\medskip\Needspace{6\baselineskip}
\pdfbookmark[2]{Handwritten remark on spherical and plane triangles}{en-carnot-handschriftlich-sphaerisch}
[Handwritten remark on reducing the relations between the elements of a spherical triangle to the relations between the elements of plane triangles:]
\begin{center}\textit{Spherical triangle}\end{center}
\[
\begin{array}{cc}\text{Angles}&\text{Sides}\\ A&a\\B&b\\C&c\end{array}
\]
\Needspace{7\baselineskip}
\begin{center}\textit{Plane triangles}\end{center}
\[
\begin{array}{ll}
A&\sin\tfrac12a\\
90^{0}-\tfrac12A+\tfrac12B-\tfrac12C&\sin\tfrac12b\cos\tfrac12c\\
90^{0}-\tfrac12A-\tfrac12B+\tfrac12C&\sin\tfrac12c\cos\tfrac12b
\end{array}
\]
\[
\begin{array}{ll}
180^{0}-A&\cos\tfrac12a\\
\tfrac12A+\tfrac12B+\tfrac12C-90^{0}&\sin\tfrac12b\sin\tfrac12c\\
90^{0}+\tfrac12A-\tfrac12B-\tfrac12C&\cos\tfrac12b\cos\tfrac12c
\end{array}
\]
\[
\begin{array}{ll}
B&\sin\tfrac12b\\
90^{0}-\tfrac12A-\tfrac12B+\tfrac12C&\sin\tfrac12c\cos\tfrac12a\\
90^{0}+\tfrac12A-\tfrac12B-\tfrac12C&\sin\tfrac12a\cos\tfrac12c
\end{array}
\]
\[
\begin{array}{ll}
180^{0}-B&\cos\tfrac12b\\
\tfrac12A+\tfrac12B+\tfrac12C-90^{0}&\sin\tfrac12a\sin\tfrac12c\\
90^{0}-\tfrac12A+\tfrac12B-\tfrac12C&\cos\tfrac12a\cos\tfrac12c
\end{array}
\]
\[
\begin{array}{ll}
C&\sin\tfrac12c\\
90^{0}-\tfrac12A+\tfrac12B-\tfrac12C&\sin\tfrac12b\cos\tfrac12a\\
90^{0}+\tfrac12A-\tfrac12B-\tfrac12C&\sin\tfrac12a\cos\tfrac12b
\end{array}
\]
\[
\begin{array}{ll}
180^{0}-C&\cos\tfrac12c\\
\tfrac12A+\tfrac12B+\tfrac12C-90^{0}&\sin\tfrac12a\sin\tfrac12b\\
90^{0}-\tfrac12A-\tfrac12B+\tfrac12C&\cos\tfrac12a\cos\tfrac12b
\end{array}
\]

\SourceLeaf{410}%
\par
This can also be expressed by the following six equations
\begingroup\footnotesize
\[
\begin{aligned}
\frac{\sin A}{\sin a}=\frac{\sin B}{\sin b}=\frac{\sin C}{\sin c}&=-\frac{\cos\tfrac12(A+B+C)}{2\sin\tfrac12a.\sin\tfrac12b.\sin\tfrac12c}\\
=\frac{\cos\tfrac12(-A+B+C)}{2\sin\tfrac12a.\cos\tfrac12b.\cos\tfrac12c}&=\frac{\cos\tfrac12(A-B+C)}{2\cos\tfrac12a.\sin\tfrac12b.\cos\tfrac12c}=\frac{\cos\tfrac12(A+B-C)}{2\cos\tfrac12a.\cos\tfrac12b.\sin\tfrac12c}
\end{aligned}
\]
\endgroup
or by these
\[
\begin{aligned}
\sin A\sin b\sin c&=\sin B\sin a\sin c=\sin C\sin a\sin b\\
&=-4\cos\tfrac12(+A+B+C).\cos\tfrac12a.\cos\tfrac12b.\cos\tfrac12c\\
&=4\cos\tfrac12(-A+B+C).\cos\tfrac12a.\sin\tfrac12b.\sin\tfrac12c\\
&=4\cos\tfrac12(+A-B+C).\sin\tfrac12a.\cos\tfrac12b.\sin\tfrac12c\\
&=4\cos\tfrac12(+A+B-C).\sin\tfrac12a.\sin\tfrac12b.\cos\tfrac12c
\end{aligned}
\]
This quantity is six times the volume of the pyramid whose vertices are the three vertices of the spherical triangle and the centre of the sphere, with the radius of the sphere taken as \(=1\). Moreover, this quantity is
\[
=4\operatorname{cotang}r.\sin\tfrac12a.\sin\tfrac12b.\sin\tfrac12c
\]
where \(r\) denotes the spherical radius of the circle circumscribed about the triangle. It is also
\[
=4\cos r.\sin\alpha.\sin\tfrac12b.\sin\tfrac12c
\]
where [\(2\alpha,2\beta,2\gamma\) denote the angles between pairs of spherical radii drawn to the vertices \(A,B,C\), opposite the sides \(a,b,c\), or] \(\alpha,\beta,\gamma\) are the angles of the plane triangle \(ABC\), since \(2\sin\tfrac12a,\ 2\sin\tfrac12b,\ 2\sin\tfrac12c\) are its sides and \(4\sin\alpha.\sin\tfrac12b.\sin\tfrac12c\) is therefore twice its area. The same triangle can be regarded as the base of the pyramid above, of height \(\cos r\), which makes the result evident. [Elsewhere, \textsc{Gauss} derives from the sixfold equation above the formulas he used so often:]
\[
\begin{aligned}
\cos\tfrac12A.\sin\tfrac12(b-c)&=\sin\tfrac12(B-C).\sin\tfrac12a\\
\sin\tfrac12A.\sin\tfrac12(b+c)&=\cos\tfrac12(B-C).\sin\tfrac12a\\
\cos\tfrac12A.\cos\tfrac12(b-c)&=\sin\tfrac12(B+C).\cos\tfrac12a\\
\sin\tfrac12A.\cos\tfrac12(b+c)&=\cos\tfrac12(B+C).\cos\tfrac12a
\end{aligned}
\]


\clearpage
\SourceLeaf{411}%
\fancyhead[L]{\small MISCELLANEOUS PAPERS.}
\pdfbookmark[1]{Solution of a geometrical problem.}{en-aufloesung-geometrische-1823}
\begin{center}
\rule{.8\textwidth}{.4pt}\\[4pt]
Astronomische Nachrichten. No. 42. November 1823.\\[4pt]
\rule{.8\textwidth}{.4pt}\\[12pt]
\textit{Solution of a geometrical problem.}
\end{center}
\hspace*{\parindent}\{On p.\,61 of Professor \textsc{Möbius}'s description of the Leipzig Observatory there is a small geometrical problem, as follows.
\begin{quote}
Take any 5 points \(A,B,C,D,E\) in a plane and join each pair by a straight line. The areas of the 5 resulting triangles \(EAB,ABC,BCD,CDE,DEA\) are known, and we are to find from them the area of the pentagon \(ABCDE\).
\end{quote}
Court Councillor \textsc{Gauss}, who spent a few weeks with me this summer, wrote the following solution in it when he saw the book.

Denote the 5 points by \(1,2\ 3,4,5\), the
\begin{center}
\begin{tabular}{lrl}
angles&\(213\)&by \(p\)\\
&\(214\)&— \(q\)\\
&\(215\)&— \(r\)\\\hline
sides&\(12\)&— \(t\)\\
&\(13\)&— \(u\)\\
&\(14\)&— \(v\)\\
&\(15\)&— \(w\)\\\hline
triangles&\(123\)&— \(a\)\\
&\(234\)&— \(b\)\\
&\(345\)&— \(c\)\\
&\(451\)&— \(d\)\\
&\(512\)&— \(e\)\\
&\(124\)&— \(x\)\\
&\(134\)&— \(y\)\\
&\(135\)&— \(z\)\\\hline
pentagon&\(12345\)&— \(\omega\)
\end{tabular}
\end{center}

\SourceLeaf{412}%
\par
We then have the following relations
\[
\left.\begin{aligned}
tu.\sin p&=2a\\ tv.\sin q&=2x\\ tw.\sin r&=2e\\
vw.\sin(r-q)&=2d\\ uw.\sin(r-p)&=2z\\ uv.\sin(q-p)&=2y
\end{aligned}\right\}\quad
\begin{gathered}\text{from these, using the lemma in}\\
\textit{Th. M. C. C.}\\ ad-xz+ey=0\qquad\text{(I)}\end{gathered}
\]
\begingroup\small
\[
\left.\begin{aligned}b+d+x&=\omega\\a+d+y&=\omega\\a+c+z&=\omega\end{aligned}\right\}\quad
\begin{gathered}\text{substituting the resulting values of }x,y,z\text{ into (I)}\\\text{gives}\end{gathered}
\]
\endgroup
\[ad-(\omega-b-d)(\omega-a-c)+e(\omega-a-d)=0\]
or, on expanding
\[\omega\omega-(a+b+c+d+e)\omega+(ab+bc+cd+de+ea)=0\]
\begin{flushright}\textsc{Schumacher}.\}\end{flushright}


\par\bigskip\Needspace{7\baselineskip}
\pdfbookmark[1]{Handbook of Navigation. 1850.}{en-schiffahrtskunde-1850}
\begin{center}\textit{Handbuch der Schiffahrtskunde} by C. \textsc{Rümker}. 1850. Page 76.\par\medskip
\textit{Solution of a geometrical problem.}\end{center}
\hspace*{\parindent}At three points \((1),(2),(3)\), lying on a straight line \(\mathrm{(I)}\) at known distances from one another, \(A\) from \((1)\) to \((2)\) and \(B\) from \((2)\) to \((3)\), the angles \(\vartheta,\vartheta^{\prime},\vartheta^{\prime\prime}\) subtended by two other points \((4),(5)\), whose mutual distance \(=2c\) is also known, have been measured. The positions of the first three points relative to the last two are sought. To leave nothing undetermined, I assume that all three angles are measured with the same sense of increase from \((4)\) to \((5)\), that distances on line \(\mathrm{(I)}\) are counted as positive in a specified direction (so that if, for any reason, the point lying between the other two were given a label other than \((2)\), then \(A\) and \(B\) would have different signs), and that \(c\) is to be taken as positive.

\SourceLeaf{413}%
\par
I take as the axis of abscissas the straight line \(\mathrm{(II)}\), which intersects \((4),(5)\) at their midpoint \((6)\) at right angles. I count abscissas from \((6)\) as positive on the side of \((4),(5)\) where the angle from \((4)\) to \((5)\) appears less than \(180^{0}\), that is, on the right when the angles increase from left to right. Let ordinates be counted as positive in the direction from \((6)\) to \((5)\). On \(\mathrm{(II)}\) I label the points with abscissas
\[c.\operatorname{cotang}\vartheta=n-a,\quad c.\operatorname{cotang}\vartheta^{\prime}=n,\quad c.\operatorname{cotang}\vartheta^{\prime\prime}=n+b\]
as \((1^*),(2^*),(3^*)\). These are the centers of the three circles that pass respectively through \((1),(2),(3)\) and all pass through \((4)\) and \((5)\). The radii of these circles are
\[\frac c{\sin\vartheta}=\BareRoot{(cc+(n-a)^2)},\quad\frac c{\sin\vartheta^{\prime}}=\BareRoot{(cc+nn)},\quad\frac c{\sin\vartheta^{\prime\prime}}=\BareRoot{(cc+(n+b)^2)}\]
or, if we put \(\frac c{\sin\vartheta^{\prime}}=r\), the other two become \(\BareRoot{(rr-2an+aa)},\BareRoot{(rr+2bn+bb)}\). Finally, let \((7)\) be the intersection of \(\mathrm{(I)}\) and \(\mathrm{(II)}\), \(T\) and \(t\) the distances of points \((2)\) and \((2^*)\) from \((7)\), and \(\varphi\) the angle between the corresponding rays of those lines, measured positively from \(\mathrm{(I)}\) to \(\mathrm{(II)}\) in the chosen sense. Thus the abscissa of \((7)=n-t\), so the coordinates of the three observation points are
\[\begin{array}{rcll}(1)&.\ .\ .\ .\ .&n-t+(T-A).\cos\varphi,&(T-A).\sin\varphi\\
(2)&.\ .\ .\ .\ .&n-t+T.\cos\varphi,&T.\sin\varphi\\
(3)&.\ .\ .\ .\ .&n-t+(T+B)\cos\varphi,&(T+B).\sin\varphi\end{array}\]
\par
The three unknown quantities \(t,T,\varphi\) are to be determined from the following equations, where for brevity \(x\) stands for \(\cos\varphi\).
\[\begin{aligned}tt+TT-2tTx&=rr\quad.\ .\ .\ .\ .\ .\ [1]\\
(t-a)^2+(T-A)^2-2(t-a)(T-A)x&=rr-2an+aa\\
(t+b)^2+(T+B)^2-2(t+b)(T+B)x&=rr+2bn+bb\end{aligned}\]
\par
In place of the last two equations I use the following ones, obtained by subtracting each from the first.
\[\begin{aligned}2at+2AT-2an-AA&=(2At+2aT-2aA)x\quad.\ .\ .\ [2]\\
2bt+2BT-2bn+BB&=(2Bt+2bT+2bB)x\quad.\ .\ .\ [3]\end{aligned}\]

\SourceLeaf{414}%
From \(-\frac12b[2]+\frac12a[3]\) and \(\frac12B[2]-\frac12A[3]\), if we write for brevity
\[\begin{gathered}aB-bA=\lambda,\quad ab(A+B)=f,\quad\tfrac12AB(A+B)+\lambda n=g\\
AB(a+b)=F,\quad\tfrac12aBB+\tfrac12bAA=G\end{gathered}\]
we obtain
\[\begin{gathered}\lambda T+G=\lambda(t+f)x,\quad\lambda t-g=(\lambda T-F)x\quad\text{or}\quad\lambda(t-Tx)=g-Fx\end{gathered}\]
and consequently
\[\begin{aligned}\lambda t&=\frac{+g-(F+G)x+fxx}{1-xx}\quad.\ .\ .\ .\ .\ .\ .\ .\ [4]\\
\lambda T&=\frac{-G+(f+g)x-Fxx}{1-xx}\quad.\ .\ .\ .\ .\ .\ .\ .\ [5]\end{aligned}\]
\par
Equation \([1]\) in the form \((t-Tx)^2+TT(1-xx)=rr\) gives
\[\lambda\lambda rr-(g-Fx)^2=\lambda\lambda TT(1-xx)\quad.\ .\ .\ .\ .\ .\ [6]\]
\par
Substituting the value of \(\lambda T\) from \([5]\) into this equation gives the cubic equation
\[\begin{aligned}&2fFx^3-(ff+2fg+FF+2FG+\lambda\lambda rr)xx\\
&\quad+(2fG+2gF+2gG)x+\lambda\lambda rr-gg-GG=0\quad.\ .\ [7]\end{aligned}\]
\par
Once \(x\) has been determined in this way, we find the coordinates of point \((2)\) from the expressions above. If we substitute into them the values just given for \(t-Tx\) and \(T\), they take the following form
\[n-\frac{g-Fx}{\lambda},\qquad\frac{-G+(f+g)x-Fxx}{\lambda\BareRoot{(1-xx)}}\]
and we find the other two points \((1)\) and \((3)\) by adding \(-Ax,-A\BareRoot{(1-xx)}\) and \(+Bx,+B\BareRoot{(1-xx)}\), respectively, to these values.

Since two values of the angle correspond to each cosine, or equivalently since the radical \(\BareRoot{(1-xx)}\) may be taken positive or negative, each admissible root of the equation gives two solutions, namely two positions, symmetric about line \(\mathrm{(II)}\), of the points \((1),(2),(3)\), as is already clear in itself. If \(+1\) or \(-1\) is a root of equation \([7]\), however, the formula above for the ordinate cannot be used, because numerator and denominator then both vanish, and instead we must

\SourceLeaf{415}%
use the following expression from \([6]\)
\[\BareRoot{\left\{rr-\left(\frac{g\mp F}{\lambda}\right)^2\right\}}\]
\par
Here too, then, one root gives us two solutions, namely the symmetric positions of points \((1),(2),(3)\) lying on opposite sides of \(\mathrm{(II)}\) at equal distances from it. For \(x=+1\) the positive direction in \(\mathrm{(I)}\) has the same sense as in \(\mathrm{(II)}\), and for \(x=-1\) it has the opposite sense. The sole exception is the case in which, regardless of sign, \(\lambda r=g-F\) (for \(x=+1\)) or \(=g+F\) (for \(x=-1\)) holds. The two symmetric positions of \(\mathrm{(I)}\) then coincide with one another and with line \(\mathrm{(II)}\) itself.

The roots of equation \([7]\) to be excluded clearly include the imaginary roots and the real roots outside the limits \(-1\) and \(+1\), and also the root \(+1\) or \(-1\) itself if \(\lambda r\) is less than \(g-F\) or \(g+F\), respectively, regardless of sign. It can also be proved that at least one of the three roots always belongs to the class of roots that must be excluded, so there can never be more than four distinct solutions in real coordinates. Strictly speaking, \textit{one quite singular} case is an exception to the former statement, in that no root is excluded. This singular case is the one already mentioned in which, for \(x=\pm1\), the ordinate becomes \(=0\) and in which, as is easily proved, the root in question counts twice. That is, the expression to the left of the equality sign in equation \([7]\) contains the factor \((x\mp1)^2\). The equation therefore has only two distinct roots, and the second may indeed be admissible too. This exception thus leaves the conclusion itself intact.

Finally, some of the solutions in real numbers may still be physically inadmissible. Of the circle drawn with center \((1)\) through \((4)\) and \((5)\), only the appropriate arc is the locus of point \((1)\). It is the arc on the positive side of \((4),(5)\) when \(\vartheta\) is less than \(180^{0}\), and the arc on the negative side when \(\vartheta\) is a reflex angle. The same holds for the other two circles. Our solution so far does not account for this physical condition. Of the various solutions found in real numbers, therefore, only those are admissible in which the values obtained for the abscissas of the three points \((1),(2),(3)\)

\SourceLeaf{416}%
all have the same signs as the sines of \(\vartheta,\vartheta^{\prime},\vartheta^{\prime\prime}\), respectively.

I must also mention that in singular cases the general solution given for the problem either ceases to apply altogether or requires some modification. Here I confine myself to indicating the most important points.

I. If one of the observed angles is \(=0\) or \(=180^{0}\), it is advantageous to take the corresponding observation point as \((1)\) or \((3)\), even if it lies between the other two. If we choose the latter, all parts of the general solution remain valid. We need only regard \(b\) as infinitely large and retain it as a symbol in the calculations. It then drops out of all the results on its own. Clearly, however, the angle cannot be \(0\) or \(180^{0}\) at more than one point. This occurs only when all three lie on the line \((4),(5)\), in which case the problem would be indeterminate.

II. If two of the observed angles are equal, then two of the points \((1^*),(2^*),(3^*)\) coincide, or one of the quantities \(a,b,a+b\) becomes \(=0\), and hence \(fF=0\) as well. The cubic equation then becomes a quadratic equation. It is also easy to see that the first coefficient of the cubic equation vanishes \textit{only} when two angles are equal.

III. The given solution cannot be applied if the quantities \(A,B\) are proportional to \(a,b\), so that \(\lambda=0\). In this case the cubic equation has been brought in improperly and contains a root extraneous to the problem, while the correct root occurs twice. It is clear that the two combinations by which we derived from \([2]\) and \([3]\) the equations \([4]\) and \([5]\) are then \textit{not distinct}. The equations are therefore identical and each on its own gives \(x=\frac A{2a}=\frac B{2b}\). Evidently we must still use one of the two equations \([2],[3]\). Combining it with \([1]\) readily gives \(cx=(t-n)\BareRoot{(1-xx)}\). It follows that line \(\mathrm{(I)}\) passes through either point \((4)\) or point \((5)\), and

\SourceLeaf{417}%
in fact the singular case in question always gives four solutions. Through either \((4)\) or \((5)\) we draw one of the two straight lines for which the cosine of the angle with the axis of abscissas has the value \(\frac A{2a}=\frac B{2b}\). These solutions are real provided that this quantity is no greater than \(1\). At that very value, the four solutions reduce to two.
\par\bigskip\begin{center}\rule{.16\textwidth}{.3pt}\end{center}


\clearpage\SourceLeaf{418}%
\thispagestyle{empty}
\pdfbookmark[0]{General register of coordinates.}{en-coordinaten-verzeichniss}\hypertarget{en-coordinaten-verzeichniss}{}\zlabel{en-coordinaten-verzeichniss}
\begin{center}\Large GENERAL\par\medskip REGISTER OF COORDINATES\par\bigskip
\normalsize COMPILED\par\medskip FROM THE FOLLOWING PARTIAL REGISTERS\end{center}
\smallskip
\begin{list}{}{\setlength{\leftmargin}{2.5em}\setlength{\labelwidth}{2.3em}\setlength{\labelsep}{.2em}\setlength{\itemsep}{3pt}\setlength{\parsep}{0pt}}
\item[No. 1)] General register of 1828. [Degree measurement of 1821. 1822. 1823 and its extension to Jever in 1824. 1825, carried out by C. F. \textsc{Gauss}.]
\item[2)] Eichsfeld 1828. [Measurements by Captain \textsc{Müller} and Lieutenant \textsc{Gauss}.]
\item[3)] Hildesheim 1828. [Measurements by Lieutenant \textsc{Hartmann}.]
\item[4)] Hildesheim 1829. [Measurements by Lieutenant \textsc{Hartmann}.]
\item[5)] Westphalia 1829. Measurements by Lieutenant \textsc{Gauss} and Lieutenant \textsc{Hartmann}.]
\item[6)] Westphalia 1830. [Measurements by Lieutenant \textsc{Hartmann}.]
\item[6*)] \textsc{Hartmann}’s measurements from 1831, insofar as they are not superseded by 12.
\item[7)] Lüneburg. [Measurements by Captain \textsc{Müller} in 1830 and by Lieutenant \textsc{Gauss} in 1830 and 1831.]
\item[8)] Harz 1833. [Measurements by Lieutenant \textsc{Hartmann}.]
\item[9)] Middle Weser 1833. 1834. [Measurements by Captain \textsc{Müller} and Lieutenant \textsc{Gauss}.]
\item[10)] Upper Weser (Göttingen) 1836. Measurements by Captain \textsc{Müller}.]
\item[11)] Aller 1838. Measurements by Captain \textsc{Müller}.]
\item[12)] East Frisia 1841. [Measurements by Captain \textsc{Müller}.]
\item[13)] Bremen 1839. [Measurements by Captain \textsc{Müller}.]
\item[14)] Bremen 1843. 1844. [Measurements by Lieutenant \textsc{Gauss}.]
\end{list}
\begin{center}1844. Dec. 13.\end{center}

\clearpage\SourceLeaf{420}%
\fancyhead[L]{\small REGISTER OF COORDINATES.}
\begin{center}[POSTHUMOUS PAPERS.]\par\bigskip REGISTER OF COORDINATES.\end{center}
\begin{center}\begingroup\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{4pt}
\endgroup\end{center}
\begin{center}According to Mr. \textsc{Spehr}.\end{center}
\begin{center}\begingroup\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{4pt}
%
\endgroup\end{center}
\clearpage
\pdfbookmark[1]{COORDINATES IN THE PARTIAL REGISTERS.}{en-coordinaten-partiell}
\begin{center}\textbf{[COORDINATES IN THE PARTIAL REGISTERS.]}\end{center}
\begin{center}\begingroup\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{4pt}
%
\endgroup\end{center}

The following remarks explain the meaning of the coordinates.

For a general idea of their meaning, the first number can be taken to indicate how far the place in question lies south (with a \(+\) sign) or north (with a \(-\) sign) of the Göttingen Observatory. The second indicates how far it lies west (with \(+\)) or east (with \(-\)).

The curvature of the Earth’s surface has already been taken into account in such a way that, when these coordinates are plotted on a plane, the resulting image is \textit{conformal}, that is, similar in its smallest parts. My geodetic papers already give some details on this, and later papers will develop the subject more fully.

The exact origin of the coordinates at the observatory, incidentally, is the center of the axis of the Reichenbach meridian circle.

The unit chosen for the coordinates is the length that, to the best of the knowledge available in 1821, could be taken as the ten-millionth part of the quadrant of the Earth’s meridian, namely 443,307885 Paris lines. This differs slightly, though very little, from the so-called legal French metre. As is well known, the latter had been set at 443,296 Paris lines. Although further determinations of the ten-millionth part of the Earth’s meridian quadrant have been obtained in later years (since 1821), and indeed have always been distinctly greater than the legal metre just mentioned), I have nevertheless preferred to keep the unit I originally chose, since each individual number can easily be converted to any other unit once the ratio is known.


\clearpage\SourceLeaf{451}%
\fancyhead[L]{\scriptsize REMARKS.}
\pdfbookmark[1]{REMARKS.}{en-bemerkungen-coordinaten}
\begin{center}\textbf{REMARKS.}\end{center}

\indent The dimensions of the Earth found by \textsc{Walbeck} were presumably intended to serve as the basis both for the unit of the coordinates and for the various reductions of the survey.

\textsc{Walbeck} and \textsc{Brummer}. De forma et magnitudine telluris. Aboae 1819 p. 16: ‘The mean degree, or \(\frac{1}{90}\) of the meridian quadrant \(=57009^{t}{,}76\). Ellipticity \(=\frac{1}{302{,}78}\)’ [Handwritten remark by \textsc{Gauss}: mean degree of the meridian] \(=\) ‘\(57009^{t}{,}7584\). Hence the metre \(=443^{l}{,}307885\), ratio \(=37299:37300\) logarithm \(=0{,}00001164\).’

\textsc{Gauss}. Bestimmung des Breitenunterschiedes zwischen den Sternwarten von Göttingen und Altona. Göttingen 1828. Art. 20. — ‘If one calculates my triangles on the assumption that they lie on the surface of an elliptical spheroid with the dimensions that \textsc{Walbeck} derived from all the arc measurements made up to that time, a spheroid which, to the best of our present knowledge, fits the actual shape \textit{as a whole} most closely (flattening \(\frac{1}{302{,}76}\), one three-hundred-and-sixtieth of the Earth’s meridian \(=57009{,}746\) toises), and takes the altitude of the pole at Göttingen \(=51^{\circ}\ 31^{\prime}\ 37^{\prime\prime}85\) as the starting point’..

It therefore appears that \textsc{Gauss} repeatedly calculated with the flattening \(\frac{1}{302{,}76}\) in place of \textsc{Walbeck}’s \(\frac{1}{302{,}78}\). Indeed, the former number also underlies several of the auxiliary tables still in the manuscript estate.

\textsc{Gauss} to \textsc{Schumacher}. Göttingen 1830 April 18 ‘Second auxiliary table, note: ‘In the coordinates I communicated earlier, the unit is \(\frac{1}{10000000}\) of the Earth’s meridian quadrant according to \textsc{Walbeck}’s dimensions. To convert them to coordinates based on \(\frac{1}{10000000}\) of the Earth’s meridian quadrant according to \textsc{Schmidt}’s latest, they must first be multiplied by \(\frac{57009758}{57008551}\) or by \(1+\frac{1}{47245}\).’

\textsc{Gauss}. Bestimmung des Breitenunterschiedes zwischen Göttingen und Altona. Art. 19. ‘The trigonometric connection between the Göttingen and Altona observatories places Altona 115163,725 toises north and 7,211 toises west of Göttingen. These numbers refer to the sites of the meridian circles. They rest on the value of 13841,815 toises for the Hamburg-Hohenhorn triangle side, which in turn rests on the baseline that Prof. \textsc{Schumacher} measured in Holstein in 1820. The comparison of the measuring rods used for this purpose with the standard toise has yet to be completed \textit{definitively}. The distance above will therefore have to be adjusted in the same proportion as the baseline itself, although the change can in any event be only very small.’

Privy Councillor of State \textsc{Andrae} in Copenhagen comments on the revision of the baseline in a letter dated 5 March 1865, printed in the Generalbericht über die mitteleuropäische Gradmessung für das Jahr 1864, pp. 6. 7. ‘The length of the \textit{Braak baseline} given by \textsc{Schumacher}: 3014,5799 toises, which was used in the earlier computations of both the Danish triangulation and the Hanoverian triangulation carried out under \textsc{Gauss}’s direction, could only be regarded as a provisional result of the baseline measurement, because the reduction to sea level and several other corrections had yet to be taken into account. These reductions are considerably larger than the uncertainties of the measurements themselves, which were carried out with great care. A new determination was therefore necessary, and Professor Dr. \textsc{Peters} in Altona was kind enough to make a detailed calculation of all the corrections with the greatest accuracy. The length of the baseline is now as follows:

\SourceLeaf{452}%
\begin{center}
\begin{tabular}{@{}l p{.54\linewidth} r@{}}
\(a.\)&\raggedright Length of 1505 measuring rods without correction \(.\ .\ .\ .\ .\ .\ .\ .\ .\)&\(3010{,}00000\) toises\\
\(b.\)&\raggedright Sum of the gaps measured with the glass wedges and the relevant full and half diameters of the plumbing cylinders \(.\)&\(+3{,}58389\) T.\\
\(c.\)&\raggedright Length of the supplementary rod \(.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\)&\(+1{,}22106\) T.\\
\(d.\)&\raggedright Correction for the inclination of the plumbing cylinders to the plumb line \(.\)&\(-0{,}00008\) T.\\
\(e.\)&\raggedright Correction for the deviation of the rods from the alignment \(.\ .\ .\ .\ .\)&\(-0{,}00051\) T.\\
\(f.\)&\raggedright Correction for errors in the lengths of the measuring rods \(.\ .\ .\ .\ .\ .\ .\)&\(-0{,}10245\) T.\\
\(g.\)&\raggedright Correction for the temperature of the measuring rods differing from \(13^{\circ}\) R.&\(-0{,}19906\) T.\\
\(h.\)&\raggedright Reduction to the surface of the sea \(.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\)&\(-0{,}02264\) T.\\\cline{3-3}
&\raggedright Length of the Braak baseline according to the new calculation \(.\ .\ .\ .\ .\)&\(=3014{,}48021\) toises
\end{tabular}
\end{center}

There is, however, a weak point in this calculation as well, namely the correction for the temperature of the measuring rods listed under \(g\). \textsc{Schumacher} published an illustrated description of the apparatus used to measure the baseline in ‘Schreiben an Dr. \textsc{Olbers} in Bremen etc. etc.’, Altona 1821’. It shows that the temperatures were measured with ordinary inset thermometers, rather than with metal thermometers. This is an unfortunate circumstance in itself, but the situation is much worse because the capacity of the rods to expand was inferred from only a few measurements of their lengths made in the field in the evening and in the morning. The difficulty can, however, be remedied. In 1853, rod No. IV. from \textsc{Schumacher}’s baseline apparatus was taken to Pulkowa for direct comparison with the standards collected there. The expansion of this rod for \(100^{\circ}\) was also obtained on that occasion. If one calculates the value of the coefficients of expansion given by \textsc{Struve} (see ‘Arc du méridien entre le Danube et la mer glaciale’, p. 51), for the correction under \(g\) one obtains \(-0{,}22812\) in place of \(-0{,}19906\).

With this adjustment, which Professor \textsc{Peters} also adopts, the length of the \textit{Braak baseline} is then
\[
=3014{,}451\ \text{toises},
\]
and this value must be regarded as \textit{definitive}. I should add that the expression of the length in these toises rests on comparison with the Pulkowa \textsc{Fortin} standard. Since that standard agrees with \textsc{Bessel}’s toise apart from a negligible difference, the length may also reasonably be regarded as expressed in \textsc{Bessel}’s toises.’

The coordinate register above gives a baseline length of \(5875{,}3614\) in the units used there, or \(3014{,}5757\) toises for an Earth meridian of \(360\times57009{,}746\) toises.

\textsc{Eduard Schmidt. Gauss} to \textsc{Schumacher}: Göttingen 1830 April 30. ‘To increase your confidence in \textsc{Schmidt}’s calculation, I should mention that he calculated the two principal elements of the dimensions of the Earth four times. — — He communicated result (IV) to me in manuscript. It is the same result that underlies my new auxiliary tables, namely flattening \(\frac{1}{297{,}732}\) and \(\frac{\text{Earth’s meridian quadrant}}{90}=57008^{\mathrm{T}}551\).’

\textsc{Bessel}. ‘Ueber einen Fehler in der Berechnung der französischen Gradmessung und seinen Einfluss auf die Bestimmung der Figur der Erde.’ Astronomische Nachrichten No. 438, vol. 19. p. 116. 1841 December 2. ‘Mean degree of the meridian \(=57013{,}109\) toises, semi-major axis \(a=3272077{,}14\) toises, semi-minor axis \(b=3261139{,}33\) toises, \(a:b=299{,}1528:298{,}1528\)’

When using the coordinates given in the registers above, they must therefore be multiplied for the time being by the following correction factor, until the baseline and the connecting triangles as far as \textit{Hamburg — Hohenhorn} have been measured anew:

\SourceLeaf{453}%
\Needspace{6\baselineskip}
\[
\dfrac{3014{,}48021}{3014{,}5757}=\operatorname{num}(\log=-0{,}00001376)
\]
\noindent for the baseline length according to \textsc{Peters} and the dimensions of the Earth stated by \textsc{Gauss} in the ‘Breitenbestimmung’, as given above,
\par

\Needspace{6\baselineskip}
\[
\dfrac{3014{,}451}{3014{,}5757}=\operatorname{num}(\log=-0{,}00001797)
\]
\noindent for the baseline length according to \textsc{Peters} and \textsc{Andrae} and the dimensions of the Earth stated by \textsc{Gauss} in the ‘Breitenbestimmung’, as given above,
\par

\Needspace{6\baselineskip}
\[
\dfrac{3014{,}48021}{3014{,}5757}.\dfrac{57009{,}746}{57009{,}7584}=\operatorname{num}(\log=-0{,}00001386)
\]
\noindent for the baseline length according to \textsc{Peters} and \textsc{Walbeck}’s dimensions of the Earth,
\par

\Needspace{6\baselineskip}
\[
\dfrac{3014{,}451}{3014{,}5757}.\dfrac{57009{,}746}{57009{,}7584}=\operatorname{num}(\log=-0{,}00001806)
\]
\noindent for the baseline length according to \textsc{Peters} and \textsc{Andrae} and \textsc{Walbeck}’s dimensions of the Earth,
\par

\Needspace{6\baselineskip}
\[
\dfrac{3014{,}48021}{3014{,}5757}.\dfrac{57009{,}746}{57008{,}551}=\operatorname{num}(\log=-0{,}00000466)
\]
\noindent for the baseline length according to \textsc{Peters} and \textsc{Schmidt}’s determination IV of the dimensions of the Earth,
\par

\Needspace{6\baselineskip}
\[
\dfrac{3014{,}451}{3014{,}5757}.\dfrac{57009{,}746}{57008{,}551}=\operatorname{num}(\log=-0{,}00000887)
\]
\noindent for the baseline length according to \textsc{Peters} and \textsc{Andrae} and \textsc{Schmidt}’s determination IV of the dimensions of the Earth
\par

\Needspace{6\baselineskip}
\[
\dfrac{3014{,}48021}{3014{,}5757}.\dfrac{57009{,}746}{57013{,}109}=\operatorname{num}(\log=-0{,}00003938)
\]
\noindent for the baseline length according to \textsc{Peters} and \textsc{Bessel}’s dimensions of the Earth,
\par

\Needspace{6\baselineskip}
\[
\dfrac{3014{,}451}{3014{,}5757}.\dfrac{57009{,}746}{57013{,}109}=\operatorname{num}(\log=-0{,}00004359)
\]
\noindent for the baseline length according to \textsc{Peters} and \textsc{Andrae} and \textsc{Bessel}’s dimensions of the Earth.
\par

The dimensions of the Earth calculated by \textsc{Schmidt} and by \textsc{Bessel} presuppose the length that \textsc{Schumacher} gave for his Braak baseline. Recalculating the arc measurements they considered using this corrected baseline length would give somewhat different figures for the dimensions of the Earth. Those figures will have to be replaced before long by better determinations as several new arc measurements are expected to be completed soon.

The coordinates specially included here in print from the partial registers are either the same as in the general register or based on less accurate determinations. they can, however, help explain the following ‘Outlines’. Of the partial registers, only Nos. 1 to 11 are in \textsc{Gauss}’s estate. A new comparison gave me the following corrections:
\begin{center}\small\begin{tabular}{@{}p{.39\linewidth}rrp{.16\linewidth}@{}}
In the general register:&\(-26619{,}9\)&\(-12689{,}5\)&Lauenberge\\
In partial register (3):&\(-26619{,}9\)&\(+12689{,}5\)&Lauenberge
\end{tabular}\end{center}
\begin{center}\begin{tabular}{@{}rrp{.55\linewidth}@{}}
\(-233491{,}171\)&\(+181317{,}782\)&Norden, turret on the tall church. No. 12.\\
\(-249451{,}172\)&\(+162280{,}007\)&Langeoog, F. J. \textsc{Paul}’s house, east gable pole. No. 12.
\end{tabular}\end{center}

To identify the points listed in the coordinate register more easily, one may make good use of ‘\textsc{Papen}’s map of the Kingdom of Hanover’, which is based on this survey.

I added the headings \(+\) south and \(+\) west to make it easier for the calculator to avoid misreading the signs.
\begin{flushright}\textsc{Schering.}\end{flushright}
\begin{center}\rule{.23\linewidth}{.3pt}\end{center}


\clearpage
\SourceLeaf{454}%
\pdfbookmark[0]{Outlines}{en-abrisse}\hypertarget{en-abrisse}{}\zlabel{en-abrisse}
\fancyhead[LO]{OUTLINES}
\fancyhead[RE]{OUTLINES}
\begingroup
\fontsize{10.5}{13}\selectfont
\setlength{\tabcolsep}{3pt}
\setlength{\LTpre}{2pt}
\setlength{\LTpost}{2pt}

\endgroup

\par\Needspace{7\baselineskip}\medskip\begin{small}\noindent\textbf{Source note.} The outlines of 1821--1825, with the tables from the Danish measurements, follow \href{https://gdz.sub.uni-goettingen.de/id/PPN236005081}{\textit{Werke}, Volume~IV (1873), pp.~449--464}. The separate Eichsfeld text on p.~465 is the historical edition’s excerpt from the 1828 measurements by Captain Müller and Lieutenant Gauss. Both are AI-translated from the historical German. The \href{https://github.com/KokunoYumeto/gauss-collected-works/releases/tag/gauss-original-language-2026-10-24}{original-language edition} is available separately.\par\end{small}

\clearpage
\SourceLeaf{470}%
\pdfbookmark[1]{Outlines, Eichsfeld 1828}{en-abrisse-470}
\begingroup
\fontsize{10.5}{12.3}\selectfont
\setlength{\tabcolsep}{3pt}
\setlength{\LTpre}{2pt}
\setlength{\LTpost}{2pt}

\endgroup

\par\medskip\begin{small}\noindent\textbf{Source note.} The survey excerpts beginning with Westphalia in 1829 and ending with the combined measurements of 1843 and 1844 follow \href{https://gdz.sub.uni-goettingen.de/id/PPN236005081}{\textit{Werke}, Volume~IV (1873), pp.~466--480}. The headings retain the surveyors named in the historical edition. The texts are AI-translated from the historical German. The \href{https://github.com/KokunoYumeto/gauss-collected-works/releases/tag/gauss-original-language-2026-10-24}{original-language edition} is available separately.\par\end{small}

\clearpage
\SourceLeaf{486}%
\fancyhead[L]{\small REPORTS ON THE DEGREE SURVEY.}
\pdfbookmark[0]{Report on the results of the trigonometric measurements.}{en-bericht-resultate-1848}\hypertarget{en-bericht-resultate-1848}{}\zlabel{en-bericht-resultate-1848}
\begin{center}\large [REPORT ON THE RESULTS OF THE TRIGONOMETRIC MEASUREMENTS.]\end{center}
\par
— — —

Of the calculations used to pass from the raw measurement data [in the journals, which fill 35 notebooks in fair copy] to the final results [in the coordinate register], I have been able to include only a very small portion, in terms of bulk, among the materials I am submitting here.

Indeed, if it were possible to reconstruct all those calculations completely and in full detail, they might easily fill four or six times as many volumes [as the journals now make up in bound form]. But partly because most of the details of those calculations have not been kept at all, and partly because of the form in which the still very bulky bundles of retained papers are found, reconstructing \textit{all} the calculations completely and in order would amount to almost the same thing as doing my entire work over again. I have therefore confined myself to making an orderly extract of the portion of the intermediate calculations that must be regarded as the most telling and useful, namely the tabulation of all the direction angles established and oriented at the various observation stations, with a line parallel to the Göttingen meridian serving as the zero or starting point. These tables have been arranged together in six notebooks under the title \textit{Outlines}\footnote{The total number will be a little over 450.} In this work I received help in several ways from Professor \textsc{Goldschmidt}, who also made most of the fair copies himself. — — —

To account for the very late completion of this work, I must add that the delay arose chiefly because lengthy investigations often had to be made first to resolve the numerous doubts that arose in making the copies, and even more so in preparing the outlines. — — —

As soon as time, health and strength permit, my first two papers on geodetic problems will be followed by a couple of others that go into the particular subjects more closely.

Göttingen, March 15, 1848.
\begin{flushright}C. F. \textsc{Gauss}.\end{flushright}

\par\Needspace{8\baselineskip}\bigskip
\SourceLeaf{487}%
\pdfbookmark[0]{Plan for the degree survey. May 30, 1819.}{en-entwurf-gradmessung-mai1819}\hypertarget{en-entwurf-gradmessung-mai1819}{}\zlabel{en-entwurf-gradmessung-mai1819}
\begin{center}\large [PLAN FOR THE DEGREE SURVEY.]\end{center}
\par
— — — In a letter to Your — —, I need say nothing about degree surveys in general or the extent to which they constitute one of the most interesting subjects of human knowledge. The great benefits and the new light on still obscure points that may be expected from carrying out more such undertakings depend in part on their being conducted on as large a scale as possible. Isolated degree surveys in Europe covering only a small extent could now, after the great works in France and England, have only a very subordinate value. One or a couple of further surveys of this kind in Europe, over a considerable extent, would certainly be of immense importance for our knowledge of the shape of the Earth.

A glance at the map of Europe and at the state of civilization of its various nations shows that, apart from the great line from the Balearic Islands to the Orkney Islands, similar operations will be feasible in only two more directions, 1) in the Russian Empire and 2) through the Jutland peninsula and the whole of Germany as far as the Mediterranean. According to reports that have reached me, there appear to be some prospects of carrying out a survey in the former empire. For the other, however, there is more than a prospect. The first major step has already actually been taken. The degree survey ordered by the King of Denmark, from the northern tip of Jutland to Lauenburg, has already been under way for two years. The skill and judgment of the Danish astronomer, the excellence of his instruments and the generosity with which the King of Denmark approves everything found necessary or desirable for the perfection of the survey are a guarantee that it will be carried out exactly as the present state of the sciences and arts makes possible and necessary.

The Danish degree survey is to include, in addition to the meridian arc mentioned above, the measurement of an arc of a parallel of latitude from the west coast of Jutland to Copenhagen. Naturally, only the first part of the plan can be discussed here. That arc by itself already spans \(4\frac12\) degrees, and the survey is therefore of respectable extent even when considered on its own. But it appears incomparably more important when regarded as the beginning of that great survey which could be extended as far as the island of Elba, and thus to \(16^{\circ}\). It is probably more than a fanciful hope that sooner or later this undertaking will be carried out to such an extent, especially since some preliminary work has in fact already been done in a few of the intervening lands, particularly in Thuringia and Bavaria. But the continuation of the Danish survey through the Kingdom of Hanover is the first and most essential condition for the eventual realization of that plan. This continuation alone would extend the arc by 2 degrees. If the Gotha observatory were then also linked to the Göttingen observatory by a network of triangles, which would be very desirable in several other respects as well and would be easy to carry out, an arc of 7 degrees would already be realized.

I need only mention briefly that the measurement of a meridian arc from Hamburg to Göttingen would be of great importance in respects other than the purely scientific. If sooner or later it were decided to survey the whole Kingdom of Hanover in accordance with present requirements, the network of triangles established for this purpose would provide the surest foundation for connecting further triangulations to it eastward and westward. And if there were a near prospect of such a general survey, the degree survey could also serve the additional purpose of helping to prepare suitable people for that work.

\par
\SourceLeaf{488}%
I have yet to add that I submitted a detailed memoir on this subject to His — — — a year ago, and that he, recognizing the importance of continuing the Danish surveys, at least immediately secured the possibility of doing so by ordering me to link Lüneburg to the southern points of that survey, some of which consisted of temporary signal points. This was done last autumn, so that the future continuation no longer depends on the survival of the points whose permanence is uncertain.

If Your — — approve of these ideas and consider them worth working to put into effect, I must assume that the intention is to carry out the undertaking as perfectly as possible and in a manner that can stand honorably alongside any other. With that in mind, I would gladly undertake the work if it were entrusted to me, and would regard an interruption of my purely astronomical work, perhaps lasting longer than one summer, as no sacrifice.

As for the expense required to extend the Danish degree survey through the Kingdom of Hanover, it is admittedly impossible to state it in advance with any accuracy, since it depends on various circumstances that cannot be foreseen. The weather, for instance, has a considerable influence on the duration and hence on the cost. I am unaware of the costs of any degree survey having been made public. Even if I could obtain information from the Danish astronomer about the costs of his survey so far, any estimate based on it for similar undertakings in the Kingdom of Hanover would be very uncertain because of the great differences in local conditions. In Hanover, for example, cartage for transporting people and instruments will account for a very substantial share of the total costs, while in Denmark, where cartage is supplied ex officio in natura, these costs almost entirely drop out of the reckoning. Still, all things considered, I believe that the sum of 1500 pounds sterling would suffice to cover all costs, and it goes without saying that an account would then be rendered.

In his degree survey, Professor \textsc{Schumacher} has, in addition to a couple of amanuenses, two officers of captain’s rank as assistants. Their work is to travel through the area beforehand, find suitable points for triangulation stations and, after making preliminary measurements there, propose them to Prof. S. for selection. They then see to the erection of signals wherever necessary at the chosen points and to any other arrangements needed. In short, they make all the preparations so that the astronomer can proceed to the observations at every station without losing much time. Finally, where necessary, they take charge of the auxiliary operations during the observations. The qualities needed in such assistants are therefore less a particularly deep understanding of mathematics or astronomy than a lively zeal for the work, the utmost punctuality, a concern for the highest accuracy, a certain practical aptitude, some knowledge of construction, and some familiarity with the procedures of the authorities in our country with whom one deals in such matters. The Hanoverian survey would likewise need no more staff than the Danish one, and as soon as a decision is made I would make it my immediate concern to find suitable assistants myself. It would naturally be for Your — — to decide whether, \textit{in the respect mentioned above}, it might be advisable to let several more people attend the measurements as volunteers in order to prepare themselves for more exacting geodetic work. — —

Göttingen, May 30, 1819.
\begin{flushright}\textsc{Carl Friedrich Gauss}.\end{flushright}

\par\bigskip
\SourceLeaf{489}%
\pdfbookmark[0]{Plan for the degree survey. 1819.}{en-entwurf-gradmessung-1819}\hypertarget{en-entwurf-gradmessung-1819}{}\zlabel{en-entwurf-gradmessung-1819}
\begin{center}\large [PLAN FOR THE DEGREE SURVEY.]\end{center}
\par
— — —

I have learned from a letter from Professor \textsc{Schumacher} that during the professor’s stay in London, the Danish envoy there, Count \textsc{Bourke}, spoke with Count \textsc{Münster} about the benefit of continuing the Danish degree survey through the Kingdom of Hanover, and that the latter asked me to write to him on the subject. I felt bound to regard this communication as an order. The warm interest Your — — have taken in this scientific matter, and shown as early as last year by taking measures to secure the possibility of such a continuation, obliges me to inform Your — — immediately of this circumstance and assures me that you will kindly receive my request to support the matter in London as far as possible. I have all the less reason to hesitate to make this request, since I am acting solely out of love for science. Without that love and the lively conviction of the great importance of such an undertaking, I would be more inclined, given my personal preferences, to regard a prolonged absence from purely astronomical work as a sacrifice. As Professor \textsc{Schumacher} writes to me, the venerable Sir \textsc{Joseph Banks} too has taken up with great warmth the idea of extending this degree survey farther on the continent and has promised his full cooperation.

Professor \textsc{Schumacher} will himself have told Your — — as he passed through Hanover that the purpose of his journey to England was to take delivery of the famous large zenith sector used in the English degree survey, which is being lent to him for his astronomical observations. Immediately after his return he will begin these observations at Lauenburg, the southern endpoint of his survey. Given the prospect of continuing the Danish degree survey through the Kingdom of Hanover, it would undoubtedly be very desirable for both surveys in many respects if I made \textit{these} observations jointly with him. \textit{Without} this cooperation, it is easy to imagine discrepancies or doubts arising in future that would then be difficult to clear up and that would be forestalled \textit{by} it. Concerns did in fact arise later precisely about the astronomical observations made at Dunkirk, the northern endpoint of the French degree survey. On that account it was found necessary for English and French commissioners to make new observations jointly with the zenith sector in question last autumn. And I hear that as soon as Professor \textsc{Schumacher} has returned it, this very zenith sector is to be shipped to the Balearic Islands for yet another repetition of the observations there. Only by observing with this instrument myself and comparing my experience with what I have learned using \textsc{Repsold}’s meridian circle, and still more with what I will learn using \textsc{Reichenbach}’s circle, would I be able to judge whether it will be necessary or especially desirable to bring in that very zenith sector for the observations in the Kingdom of Hanover. Even if the continuation of the degree survey were never carried out, the experience I would gain with the zenith sector, an instrument unique of its kind, would not be without substantial benefit for my future observations with the meridian instruments of the observatory here. As evidence of how important the observations in Lauenburg are considered, I may add that Dr. \textsc{Olbers} has written to me of his intention to come to Lauenburg to familiarize himself with the instrument and attend the observations.

\par
\SourceLeaf{490}%
I most respectfully leave it to Your — — to consider these reasons and decide on them. I add only that this absence would admittedly put me under some constraint with respect to the two courses I am to give this summer. Given the small number of listeners, however, I could make an arrangement with them to make up the hours that would be missed, partly beforehand and partly afterward. To keep my absence as short as possible, I would make a preliminary verbal agreement with Prof. \textsc{Schumacher} (whom I expect back here any day), so that he could make all the preparations in Lauenburg beforehand and the observations could begin immediately upon my arrival. As the weather at this time of year is not usually unfavorable for observation, I would expect that my absence need last no longer than, say, the trips to spas that some of my colleagues are likely to make around the same time.

I take this opportunity to inform Your — — that the apparatus made by the instrument maker \textsc{Rumpf} for reversing \textsc{Reichenbach}’s transit telescope is now to be mounted in the next few days, and that regular observations with this instrument will then also begin immediately.
\par\nopagebreak[4]
— — —
\par\nopagebreak[4]
Göttingen,\hspace{3em}1819.
\begin{flushright}C. F. \textsc{Gauss}.\end{flushright}

\par\bigskip
\pdfbookmark[0]{Notice on the continuation of the Danish degree surveys. 1820.}{en-anzeige-gradmessung-1820}\hypertarget{en-anzeige-gradmessung-1820}{}\zlabel{en-anzeige-gradmessung-1820}
\begin{center}\large NOTICE BY COURT COUNCILLOR GAUSS ON THE CONTINUATION OF THE DANISH DEGREE SURVEYS THROUGH THE KINGDOM OF HANOVER.\end{center}
\par
— — —

Until now, zenith sectors were regarded as an essential requirement even for the foremost observatories. The newly designed meridian circles, particularly \textsc{Reichenbach}’s, now make those instruments dispensable to some extent. At least, in my experience so far, our meridian circle here, in use since February of this year, does everything a zenith sector could do just as well. It might therefore seem unnecessary to give any more thought to a zenith sector for the degree survey, were there not two important circumstances still to be taken into account.

1) The meridian circle requires a very solid mounting, which it can be given only in a proper observatory, and it is to be regarded as a fixed instrument rather than a portable one. The \textit{most important} observations for which a zenith sector or the meridian circle will be used in connection with the degree survey will be those to be made at this observatory, which must in that respect be regarded as the southern endpoint. And observations of this kind on our side at the northern end are, or may seem, superfluous, since those made by the Danish side at Lauenburg can already serve the purpose. Even so, it might prove necessary as the work proceeds, and in any case it will be of scientific interest, to make similar observations at an intermediate point in the Kingdom of Hanover, for example in Celle or Hanover. This could be done only with the aid of a portable zenith sector.

2) Since the use made of the observations at issue here in a degree survey depends entirely on \textit{comparing} the observations made at the various principal points \textit{with one another}, and the observations at Göttingen and perhaps those at Celle or elsewhere on our side will therefore have to be compared with those made by the Danish side at Lauenburg, Lysabbel (on the island of Alsen) and

\SourceLeaf{491}%
Skagen, it could undermine the confidence that the results should command if those observations had been obtained with instruments that differed not only as individual instruments but even in kind. It will therefore be best to make the observations here with the meridian circle and also with a zenith sector, specifically with the \textit{very same} zenith sector used to observe at all the other places.

The zenith sector used for the Danish determinations at Lauenburg, Lysabbel and Skagen, and also at Copenhagen, in 1819 and 1820 is the same instrument with which the late General \textsc{Mudge} observed during the English degree survey in 1802. English and French scholars jointly made a series of observations with the very same instrument in 1818 at Dunkirk, the northernmost endpoint of the French degree survey. The English government then lent it for the Danish degree survey for 2 years. All these circumstances make it all the more desirable that this instrument should also be used in the Hanoverian degree survey. It will be especially important and instructive to compare it with our Reichenbach meridian circle by means of observations made at the same time and in one place.

There can be no doubt that this instrument will be lent for the Hanoverian degree survey with the same readiness as for the Danish one. — — — I add the following circumstances. This zenith sector, made by \textsc{Ramsdon}, belongs to the Board of Ordnance and is ultimately under the Duke of \textsc{Wellington}, and, following the recent death of General \textsc{Mudge}, indirectly under Lieutenant Colonel \textsc{Colby}.

It follows from the foregoing that the time when the larger operations involved in the degree survey that require special arrangements will begin cannot at present be stated with certainty. In any event, nothing further can be done in the course of the present year beyond some of the astronomical observations at the observatory here (which I have already begun) and at most some preliminary work in the surrounding area.

Göttingen, August 11, 1820.
\begin{flushright}C. F. \textsc{Gauss}.\end{flushright}

\par\bigskip
\pdfbookmark[0]{Memorandum on Court Councillor Gauss’s presence at part of the Danish degree survey.}{en-pm-gradmessung}\hypertarget{en-pm-gradmessung}{}\zlabel{en-pm-gradmessung}
\begin{center}\large MEMORANDUM ON THE PRESENCE OF COURT COUNCILLOR GAUSS AT PART OF THE OPERATIONS OF THE DANISH DEGREE SURVEY.\end{center}
\par
I have previously had the honor of submitting a most respectful report to Your — — on the degree survey ordered in the royal Danish territory and entrusted to the Danish astronomer \textsc{Schumacher}, on its purpose, on the benefits that science is entitled to expect from it, and on the means employed in it. It gives me all the more pleasure that another astronomer, Dr. \textsc{Olbers}, who also witnessed the operations at Lauenburg last year, has just published views of this undertaking that agree entirely with mine in the journal Allgemeine Geographische Ephemeriden (vol. 17, issue 3). My own judgment of the Danish astronomer as a person might perhaps appear biased inasmuch as he previously (1809) completed his training at the university here.

\par\SourceLeaf{492}%
This coming summer he will first make the astronomical observations at the northern tip of Jutland. Then he will repeat last year’s measurements at Lauenburg with new instruments and determine the azimuths, and will measure a baseline several miles long near Hamburg. My presence is desired only for part of the work at Lauenburg and for the measurement of the baseline. My presence is not desired for the operations at the northern tip of Jutland. In asking for my presence during these delicate operations, the Danish government seems to me to have taken the view that joint deliberation would be of help in this undertaking, which is being carried out solely for the benefit of science. By the nature of the matter, this could be achieved only imperfectly or even not at all by correspondence alone. Secondly, since the whole degree survey is to be made known in full to the scholarly world in a work of its own, the presence of a witness to some of the most important operations will help strengthen the authenticity of the survey. Thus in 1798 France invited all states that were not then at war with it to send qualified astronomers to the baseline measurement near Paris. Denmark, Switzerland, Holland, Spain and other states did so. These two considerations apply in the first instance only to the Danish degree surveys taken by themselves. On the assumption that a further continuation through Hanover could be ordered sooner or later, it also seems particularly important that an astronomer from our side should be able to give due weight to the confidence especially merited by the operations to which such a continuation would have to be directly connected.

In view of these considerations I am very glad to comply with the request, which is flattering to me, and I will ask the Danish astronomer to notify me as early as possible of when those operations will take place, so that I can arrange my other affairs accordingly. This will probably cause no difficulty with my lectures, since those operations will not begin until late summer. I shall indeed regret in all likelihood being unable to observe here the great annular eclipse of the Sun on September 7, unique of its kind. I shall console myself, however, with the thought that Prof. \textsc{Harding} can still observe it here and that it will also appear annular in Holstein, where it will be easy to obtain good means for observing this remarkable phenomenon, even if they are not quite equal to those available here. — — —

Göttingen, February 27, 1820.
\begin{flushright}C. F. \textsc{Gauss}.\end{flushright}

\par\bigskip\Needspace{8\baselineskip}
\pdfbookmark[0]{Memorandum on the Hanoverian degree survey.}{en-pm-hannoversche-gradmessung}\hypertarget{en-pm-hannoversche-gradmessung}{}\zlabel{en-pm-hannoversche-gradmessung}
\begin{center}\large MEMORANDUM ON THE HANOVERIAN DEGREE SURVEY.\end{center}
\par
— — — In my earlier report I already explained why several principal instruments are indispensable for this undertaking. As long as it was still uncertain even where they could be obtained, the operations themselves naturally could not begin, apart from some preliminary astronomical work at the observatory here, which I began last summer. In the meantime I have placed orders for the principal instruments required, in particular a larger theodolite of the highest possible perfection and a so-called universal instrument, from the foremost instrument maker now living, von \textsc{Reichenbach} in Munich. He has both accepted the order and promised to deliver these instruments at the beginning of May and in July of this year, respectively.

\par\SourceLeaf{493}%
In the meantime I have tried in several ways to obtain information that will be important for the Hanoverian degree survey in several respects. The survey takes on greater importance because it continues the extensive Danish survey on the one hand and is capable of a much more extensive continuation southward on the other. I am therefore glad to be able to say now that a substantial part of the latter operations, which previously could be described only as possible and desirable, has already in fact been carried out. The Royal Prussian Government intends to have several principal provinces of the Prussian monarchy surveyed and, in accordance with principles now recognized as the only admissible ones, is first laying the foundation for this survey with a large triangulation. It has already had the triangulation \textit{actually} carried out that connects the Prussian Rhine provinces to the older ones and extends through Nassau, Electoral Hesse, Thuringia, and so on, as far as Halle. The Royal Prussian Lieutenant General von \textsc{Müffling} communicated the whole triangulation to me, and after careful examination of my own I was convinced that it had been carried out with such care and accuracy that it can rank alongside the triangulations in the best degree surveys and even surpasses some of them. Some of these triangles pass very close to the southern borders of the Kingdom of Hanover. If, therefore, my own future measurements are duly connected to them, for which Lieutenant General von \textsc{Müffling} has already provided the essential information, the Danish-Hanoverian degree survey will thereby already be extended to the Seeberg observatory near Gotha and to the Inselsberg. To the southwest, a connection with the observatories of Mannheim and Paris will also be achieved by this means and through the Darmstadt and French surveys.

I have also obtained, in several ways and partly direct from the Dépot de la guerre, several important though incomplete pieces of information on the measurements carried out in the Electorate of Hanover during the French occupation in the years 1803—1805 by the French colonel \textsc{Epailly}. Earlier efforts to obtain full particulars by diplomatic means proved fruitless, and I still have some hope of being sent \textit{all} the triangles. If a general triangulation of the entire Kingdom of Hanover is ever decided upon, for which the degree survey from Hamburg to the southern border of the kingdom will provide the soundest basis, access to those measurements of \textsc{Epailly} could undoubtedly prove exceedingly useful. What has been communicated to me at least enables me, in arranging my own triangles, to take account of such a possible use in advance and to prepare for it to some extent. — Among the documents concerning \textsc{Epailly}’s survey that have come into my hands there is also a report by Colonel \textsc{Epailly} himself, addressed to General \textsc{Samson}. This has indeed made me aware in advance of the great \textit{difficulties} of the triangulations, arising from various local circumstances, particularly in the Lüneburg region. The French geodesist himself found those difficulties almost insurmountable even in the ‘pays conquis’, and I can hope to overcome them only with strong support from the government and the authorities concerned.

I have also made suitable arrangements over the course of this winter for various other requirements of the coming surveys. The large \textsc{Reichenbach} theodolite that is expected is intended for the final measurement of the angles with the utmost precision. But finding the stations, reconnoitering the points visible from each of them, and making the preliminary measurements require another theodolite that is easy to transport, quick to set up and easy to handle, quite apart from the fact that the principal instrument must be treated with the greatest care. For that purpose

\SourceLeaf{494}%
the theodolites made by the English instrument maker \textsc{Troughton} are the most convenient and useful. Prof. \textsc{Schumacher} has been kind enough to sell me his for this purpose at the price he paid, as he hopes to obtain another from England by the time he needs one himself again this year. — Some angle measurements will scarcely be practicable except at night, using Argand lamps with parabolic reflectors, which can be made visible at very great distances. To ensure that these are available when needed, I have ordered several such reflectors from a very skilled maker, the court instrument maker \textsc{Körner} in Jena, who has also supplied similar work for the Prussian surveys. He has promised to complete them by Easter. I leave unmentioned several other pieces of apparatus discussed in advance.

With all these arrangements made, I now believe I can begin work this coming spring. If the instrument makers duly keep all their promises, the work can then continue to advance rapidly. In any event, the various preliminary tasks, traveling through the regions, selecting the stations, building signal towers, making preliminary measurements and the like — (I already have the aforementioned theodolite by \textsc{Troughton}) — will first fill several months. Even in the unfavorable event that the larger \textsc{Reichenbach} theodolite we are expecting has still not been delivered by the time the preliminary work has advanced far enough for the measurements themselves to begin, the work need not come to a standstill. If necessary, I could begin with the angle measurements for which the observatory’s other equipment suffices. Indeed, in the very worst case, which I hope will not arise, of the theodolite being delayed still longer, I would make only a change in the order of work. I would use the rest of the summer for the astronomical work with the zenith sector here in Göttingen, which would otherwise be reserved for a later time if the entire summer can be devoted to triangulation.

Göttingen, March 20, 1821.
\begin{flushright}C. F. \textsc{Gauss}.\end{flushright}

\par\bigskip\Needspace{13\baselineskip}
\pdfbookmark[0]{Errata.}{en-druckfehler}\hypertarget{en-druckfehler}{}\zlabel{en-druckfehler}
\begin{center}\large ERRATA.\end{center}
\par\noindent On page 296, for
\begin{center}
\begin{tabular}{c|c|c|c}
\(Q+q\)&\(P+p\)&\(\log m\)&\(k\)\\
&&\(+\)&\\
\(52^{\circ}\ 30^{\prime}\)&\(52^{\circ}\ 32^{\prime}\ 1^{\prime\prime}78428\)&&\(0^{\prime\prime}006\)
\end{tabular}
\end{center}
\noindent read
\begin{center}
\begin{tabular}{c|c|c|c}
\(Q+q\)&\(P+p\)&\(\log m\)&\(k\)\\
&&\(-\)&\\
\(52^{\circ}\ 30^{\prime}\)&\(52^{\circ}\ 32^{\prime}\ 1^{\prime\prime}78428\)&&\(0^{\prime\prime}006\)
\end{tabular}
\end{center}

\clearpage
\SourceLeaf{495}%
\fancyhead[L]{\small CONTENTS.}
\pdfbookmark[0]{Contents.}{en-inhalt}\hypertarget{en-inhalt}{}\zlabel{en-inhalt}
\begin{center}\Large CONTENTS.\par\bigskip GAUSS WORKS VOLUME IV.\par\medskip\large PROBABILITY THEORY AND GEOMETRY.\end{center}
\begingroup\fontsize{10.5}{13}\selectfont\interlinepenalty=10000
\par\medskip\Needspace{5\baselineskip}
\begin{center}PROBABILITY THEORY.\end{center}
\par\medskip\Needspace{5\baselineskip}
\noindent\textit{Memoirs.}\par
\par\noindent\hangindent=1em Theory of the Combination of Observations Subject to the Smallest Errors. First Part \hfill\penalty0\hbox{}\nobreak\hfill\mbox{1821 Feb. 15 Page 1}\par
\par\noindent\hangindent=1em Second Part . . . . . . . . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1823 Feb. 2 — 27}\par
\par\noindent\hangindent=1em Supplement to the Theory of the Combination of Observations Subject to the Smallest Errors . . . . . . . . . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1826 Sept. 16 — 55}\par
\par\medskip\Needspace{5\baselineskip}
\noindent\textit{Notices on His Own Memoirs.}\par
\par\noindent\hangindent=1em Theory of the Combination of Observations Subject to the Smallest Errors. First Part \hfill\penalty0\hbox{}\nobreak\hfill\mbox{1821 Feb. 26 — 95}\par
\par\noindent\hangindent=1em Second Part . . . . . . . . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1823 Feb. 24 — 100}\par
\par\noindent\hangindent=1em Supplement to the Theory of the Combination of Observations, etc. . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1826 Sept. 25 — 104}\par
\par\medskip\Needspace{5\baselineskip}
\noindent\textit{Paper.}\par
\par\noindent\hangindent=1em Determination of the Accuracy of Observations . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1816 Mar. . . — 109}\par
\par\medskip\Needspace{5\baselineskip}
\noindent\textit{Posthumous Papers.}\par
\par\noindent\hangindent=1em Application of Probability Theory to Determining the Balance Sheet for Widows’ Funds . . . . . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1845 Jan. 9 — 119}\par
\par\noindent\hangindent=1em Tables for Determining Life Annuities . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{— 174}\par
\par\noindent\hangindent=1em Construction and Use of These Tables . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{— 184}\par
\par\medskip\Needspace{5\baselineskip}
\begin{center}GEOMETRY.\end{center}
\par\medskip\Needspace{5\baselineskip}
\noindent\textit{Memoirs.}\par
\par\noindent\hangindent=1em General Solution of the Problem of Mapping the Parts of a Given Surface onto Another Given Surface So That the Image Is Similar to What It Represents in the Smallest Parts . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1822 Dec. . . — 189}\par
\par\noindent\hangindent=1em General Investigations on Curved Surfaces . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1827 Oct. 8 — 217}\par
\par\noindent\hangindent=1em Investigations on Topics in Higher Geodesy. First Memoir \hfill\penalty0\hbox{}\nobreak\hfill\mbox{1843 Oct. 23 — 259}\par
\par\noindent\hangindent=1em Second Memoir . . . . . . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1846 Sept. 1 — 301}\par
\endgroup

\par\SourceLeaf{496}%
\begingroup\fontsize{10.5}{13}\selectfont\interlinepenalty=10000
\par\medskip\Needspace{5\baselineskip}
\noindent\textit{Notices on His Own Memoirs.}\par
\par\noindent\hangindent=1em General Investigations on Curved Surfaces . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1827 Nov. 5 Page 341}\par
\par\noindent\hangindent=1em Investigations on Topics in Higher Geodesy. First Memoir \hfill\penalty0\hbox{}\nobreak\hfill\mbox{1843 Nov. 6 — 347}\par
\par\noindent\hangindent=1em Second Memoir . . . . . . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1846 Sept. 28 — 352}\par
\par\medskip\Needspace{5\baselineskip}
\noindent\textit{Notices on Works by Other Authors.}\par
\par\noindent\hangindent=1em \textsc{Mollweide}. De methodo ab Archimede adhibita ad rationem, in qua inter se sunt latus trianguli et radius circuli circumscripti, numeris veritati proxime exprimendam . . . . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1808 January 9 — 357}\par
\par\noindent\hangindent=1em \textsc{Monge}. Géométrie descriptive . . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1813 July 31 — 359}\par
\par\noindent\hangindent=1em J. \textsc{Herschel}. On a Remarkable Application of \textsc{Cotes}’s Theorem \hfill\penalty0\hbox{}\nobreak\hfill\mbox{1814 Feb. 14 — 361}\par
\par\noindent\hangindent=1em \textsc{Mollweide}. On an Obscure Passage in \textsc{Plato}’s Meno . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1814 May 2 — 361}\par
\par\noindent\hangindent=1em \textsc{Kries}. Textbook of Mathematical Geography . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1814 June 13 — 363}\par
\par\noindent\hangindent=1em \textsc{Schwab}. Commentatio in primum elementorum \textsc{Euclidis} librum, qua veritatem geometriae principiis ontologicis niti evincitur, omnesque propositiones, axiomatum geometricorum loco habitae, demonstrantur . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1816 April 20 — 364}\par
\par\noindent\hangindent=1em \textsc{Metternich}. Complete Theory of Parallel Lines . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1816 April 20 — 364}\par
\par\noindent\hangindent=1em \textsc{Müller}. Theory of Parallels . . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1822 Oct. 28 — 368}\par
\par\noindent\hangindent=1em Opérations géodésique et astronomiques pour la mesure d’un arc du parallèle moyen, exécutées en Piemont et Savoie en 1821, 1822, 1823 . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1830 Feb. 27 — 370}\par
\par\noindent\hangindent=1em Mémorial du dépôt général de la guerre, imprimé par ordre du ministre. Paris 1826 . . . 1829 . . . . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1830 April 29 — 381}\par
\par\medskip\Needspace{5\baselineskip}
\noindent\textit{Miscellaneous Papers.}\par
\par\noindent\hangindent=1em Determination of the Largest Ellipse Tangent to the Four Sides of a Given Quadrilateral . . . . . . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1810 August — 385}\par
\par\noindent\hangindent=1em Remarkable Points of a Triangle . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1810 — 393}\par
\par\noindent\hangindent=1em The Quadrilateral Inscribed in a Circle . . . . . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1810 — 397}\par
\par\noindent\hangindent=1em A Circle Tangent to Three Given Circles . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1810 — 399}\par
\par\noindent\hangindent=1em Basic Formulas of Spherical Trigonometry . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1810 — 401}\par
\par\noindent\hangindent=1em The Complete Pentagon and Its Triangles . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1823 Nov. — 406}\par
\par\noindent\hangindent=1em A Geometrical Problem from Navigation . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1850 — 407}\par
\par\medskip\Needspace{5\baselineskip}
\noindent\textit{Degree Survey and Land Surveying.}\par
\par\noindent\hangindent=1em General Register of Coordinates . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1844 Dec. 13 — 413}\par
\par\noindent\hangindent=1em \textsc{Schering}. Remarks . . . . . . . . . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{— 446}\par
\par\noindent\hangindent=1em Outlines of the Directions Established at the Various Stations of the Degree Survey of 1821, 1822, 1823 and Its Continuation to Jever in 1824, 1825 . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{— 449}\par
\par\noindent\hangindent=1em Outlines of the Surveys in Eichsfeld in 1828 . . . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{— 465}\par
\par\noindent\hangindent=1em Outlines of the Surveys in Westphalia in 1829 . . . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{— 466}\par
\par\noindent\hangindent=1em Outlines of the Surveys in East Frisia in 1830. 1881 . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{— 467}\par
\par\noindent\hangindent=1em Outlines of the Surveys in the Lüneburg Region in 1831. 1832 . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{— 470}\par
\par\noindent\hangindent=1em Outlines of the Surveys in the Harz in 1833 . . . . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{— 472}\par
\par\noindent\hangindent=1em Outlines of the Surveys on the Middle Weser in 1833 . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{— 483}\par
\par\noindent\hangindent=1em Outlines of the Surveys on the Upper Weser in 1836 . . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{— 473}\par
\par\noindent\hangindent=1em Outlines of the Surveys in the Aller Region in 1838 . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{— 475}\par
\par\noindent\hangindent=1em Outlines of the Surveys in East Frisia in 1841 . . . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{— 476}\par
\endgroup

\par\SourceLeaf{497}%
\begingroup\fontsize{10.5}{13}\selectfont\interlinepenalty=10000
\par\noindent\hangindent=1em Outlines of the Surveys in the Bremen Region in 1839. 1843. 1844 . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{Page 478}\par
\par\noindent\hangindent=1em Outlines from the Combination of the Surveys of 1843. 1844 . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{— 480}\par
\par\noindent\hangindent=1em Report on the Results of the Trigonometric Measurements . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1848 Mar. 15 — 481}\par
\par\noindent\hangindent=1em Plan for the Degree Survey . . . . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1819 May 30 — 484}\par
\par\noindent\hangindent=1em On the Continuation of the Danish Degree Survey through Hanover . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1820 Aug. 11 — 485}\par
\par\noindent\hangindent=1em On \textsc{Gauss}’s Presence at Part of the Operations of the Danish Degree Survey . . . . . . . . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1820 Feb. 27 — 486}\par
\par\noindent\hangindent=1em Memorandum on the Hanoverian Degree Survey . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1821 Mar. 20 — 487}\par
\endgroup
\par\bigskip\Needspace{7\baselineskip}\begin{center}GÖTTINGEN,\par\medskip PRINTED AT THE DIETERICH UNIVERSITY PRESS\par\medskip\textsc{W. Fr. Kaestner.}\end{center}

\clearpage
\endgroup
\clearpage
\markboth{}{}
\renewcommand{\EdPrefix}{de-}
\pdfbookmark[-1]{Part III. Modern German translation}{de-edition}
\hypertarget{part-de}{}\zlabel{part-de}
\begingroup
\providecommand{\GaussBetaFont}{}
\GaussNewcommand{\varbeta}{\mathord{\text{\GaussGlyph{03D0}{GaussBetaSymbol.pdf}}}}
\setlength{\parindent}{1.2em}\setlength{\parskip}{0pt plus .3pt}
\setlength{\emergencystretch}{1.4em}
\pagestyle{fancy}\fancyhf{}
\fancyhead[L]{\small KOMBINATION VON BEOBACHTUNGEN}
\fancyfoot[C]{\thepage}\GaussNewcommand{\headrulewidth}{.25pt}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{native-#1}{}\label{native-#1}}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{theoria-prior-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\GaussNewcommand{\thefootnote}{*)}
\GaussNewcommand{\HistoricalNote}[1]{\footnote{\csname HistoricalNoteText#1\endcsname}}
\widowpenalty=10000\clubpenalty=10000\displaywidowpenalty=10000
\raggedbottom
\GaussNewcommand{\BareRoot}[2][]{\mathord{{}^{#1}\!\surd}#2}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}}


\frontmatter
\thispagestyle{empty}\begin{center}\vspace*{-.65in}{\Large\bfseries Carl Friedrich Gauss\par}\bigskip{\Large Werke, Band IV\par}\bigskip{\large Theorie der Kombination von Beobachtungen, die den kleinsten Fehlern ausgesetzt ist\par}\medskip{\large Erster Teil, Zweiter Teil und Ergänzung\par}\end{center}\smallskip\begingroup\small\setlength{\baselineskip}{9.9pt}\noindent Aus dem historischen Latein ins Deutsche KI-übersetzt. Die deutschen Bandtitel, die Anzeigen vom 26. Februar 1821, 24. Februar 1823 und 25. September 1826 sowie die Bestimmung der Genauigkeit der Beobachtungen von 1816 sind in modernem Deutsch wiedergegeben. Dieser Reader enthält die historischen Bandtitel, den förmlichen Titel des Ersten Teils und den vollständigen Ersten Teil, Artikel 1--22, mit beiden Anmerkungen des Autors sowie den förmlichen und den wiederholten Titel des vollständigen Zweiten Teils, Artikel 23--40, mit der Anmerkung des Autors. Es folgt die vollständige Ergänzung mit ihrem förmlichen und ihrem wiederholten Titel, den Artikeln 1--25 und allen vier Anmerkungen des Autors. Auch die vollständigen Anzeigen vom 26. Februar 1821, 24. Februar 1823 und 25. September 1826 aus den Göttingischen gelehrten Anzeigen sind enthalten, gefolgt von der vollständigen Bestimmung der Genauigkeit der Beobachtungen von 1816, Artikel 1--8, mit ihrer handschriftlichen Anmerkung und den Zahlentafeln. Es folgt der vollständige nachgelassene Abschnitt I, \textit{Allgemeine Übersicht der Methode}, zur Bilanz für Witwenkassen, unterzeichnet am 9. Januar 1845 und einschließlich der Anmerkung des Autors, in modernem Deutsch. Es folgt der vollständige Abschnitt II, \textit{Untersuchung des gegenwärtigen Zustands der Professorenwitwenkasse zu Göttingen}, mit dem Vorwort, beiden Abteilungen, allen Anmerkungen des Autors und der am 2. November 1845 unterzeichneten abschließenden Bilanz, in modernem Deutsch. Es folgt der vollständige Abschnitt III, der Kommissionsbericht mit allen vier Fußnoten des Autors und der zugehörigen gesonderten Anmerkung, in modernem Deutsch. Es folgt der vollständige, am 19. Oktober 1851 unterzeichnete Bilanzbericht mit allen neun Positionen und den abschließenden Empfehlungen in modernem Deutsch. Es folgen die zugehörige redaktionelle Einleitung und alle 134 Einträge der Mitgliedertafel. Es folgt die vollständige Leibrentenarbeit mit ihrem Titel, allen zehn Tafeln, Erläuterungen, Rechenbeispielen und Scherings Schlussbemerkungen. Es folgt die vollständige Abhandlung über Abbildungen mit beiden Titeln, dem Vorwort, den Artikeln 1--14, der Fußnote des Autors und den Randbemerkungen in modernem Deutsch. Es folgt die vollständige Abhandlung über gekrümmte Flächen von 1827 mit beiden Titeln, allen 29 Artikeln und der Anmerkung des Autors. Es folgt die vollständige erste Abhandlung über Themen der höheren Geodäsie mit beiden Titeln, dem Vorwort, allen 17 Artikeln, beiden Anmerkungen des Autors und den beigefügten Tafeln in modernem Deutsch. Es folgt die vollständige zweite Abhandlung über Themen der höheren Geodäsie mit beiden Titeln, der Einleitung, den Artikeln 18--35 und der beigefügten Tafel in modernem Deutsch. Vollständig enthalten sind die Anzeigen zu gekrümmten Flächen (1827), höherer Geodäsie (1830, 1843, 1846), Mollweide über Archimedes (1808), Monge und Hachette (1813), Herschel, Mollweide und Kries (1814), Parallelen (1816, 1822) und zum französischen Militärjournal (1830). Es folgen die Ellipsenarbeit und die Carnot-Zusätze (1810) sowie die geometrischen Lösungen von 1823 und 1850 und das vollständige allgemeine Koordinatenverzeichnis mit Scherings Bemerkungen in modernem Deutsch. Es folgen die Abrisse (S.~449--480) mit den dänischen Tafeln in modernem Deutsch. Berichte, Entwürfe und Promemorien zur Gradmessung, die Druckfehlerliste, das Inhaltsverzeichnis und der Druckvermerk beschließen den Band. Das Inhaltsverzeichnis bewahrt die ursprünglichen Seitenangaben.\par\medskip\noindent Historischer Autor: Carl Friedrich Gauss. Der Band wurde 1873 von der Königlichen Gesellschaft der Wissenschaften zu Göttingen herausgegeben. Der Erste Teil wurde am 15. Februar 1821 vorgelegt und 1823 veröffentlicht. Historischer Quelltext und Porträt sind gemeinfrei; Übersetzung und Satz sind KI-produziert. Das historische Original wird gesondert bewahrt.\par\endgroup\clearpage

\thispagestyle{empty}\begingroup\fontsize{8.5}{10}\selectfont\raggedright\noindent{\Large\bfseries Übersetzungsquellen und Terminologie\par}\medskip\noindent Der lateinische Text stammt aus Carl Friedrich Gauss, \textit{Werke}, Band IV (Göttingen, 1873), herausgegeben von der Königlichen Gesellschaft der Wissenschaften zu Göttingen. Die originalsprachliche editierbare Transkription und das historische Porträt stehen in der \href{https://github.com/KokunoYumeto/gauss-collected-works/releases/tag/gauss-original-language-2026-10-24}{originalsprachlichen Ausgabe}. Die moderne Quellkodierung und der Satz sind OpenAI GPT-6 Astra, max, zugeschrieben; diese deutsche Übersetzung und ihr Satz sind KI-produziert.\par\medskip\noindent Verwandter englischer Sprachgebrauch für mathematische Argumente wurde in James Caddall Moreheads und Adam Miller Hiltebeitels \textit{General Investigations of Curved Surfaces of 1827 and 1825} (1902), \href{https://www.gutenberg.org/ebooks/36856}{Project Gutenberg 36856, TeX-Ausgabe}, herangezogen. Verwandter deutscher Sprachgebrauch für Größen und mathematische Argumente wurde in H. Masers Übersetzung und Ausgabe \textit{Carl Friedrich Gauss’ Untersuchungen über höhere Arithmetik} (1889), \href{https://archive.org/details/carlfriedrichga00gausgoog}{historische digitalisierte Ausgabe}, herangezogen. Diese Werke sind keine Parallelübersetzungen der Beobachtungstheorie. Die Anzeige vom 26. Februar 1821 (S. 100--105) ist hier in modernem Deutsch wiedergegeben; dem Ersten Teil diente sie auch als Referenz für Fehler- und Wahrscheinlichkeitsterminologie. Menschliche Übersetzungsprosa und Formeln werden aus Morehead--Hiltebeitel oder Maser nicht übernommen. Historische Publikationstitel bleiben im Original. Genaue Versionen und URLs stehen in \texttt{CITATIONS.bib}.\par\medskip\noindent Für den Zweiten Teil wurde verwandter englischer Sprachgebrauch für Ausdrücke, Substitutionen und mathematische Argumente bei Morehead und Hiltebeitel sowie verwandter deutscher Sprachgebrauch für Größen, Substitutionen und Gleichungen bei Maser herangezogen. Dies sind keine Parallelübersetzungen, Belege für den historischen Wortlaut oder Quellen für die Formeln oder den Beweis. Menschliche laufende Prosa und moderne Formeln werden nicht übernommen. Die deutsche Anzeige von 1821 wurde nur für den Ersten Teil herangezogen. Der Zweite Teil wurde am 2. Februar 1823 vorgelegt und 1823 veröffentlicht.\par\medskip\noindent Für die Ergänzung wurde verwandter englischer Sprachgebrauch für Ableitungen, Ausdrücke, Substitutionen und mathematische Argumente bei Morehead und Hiltebeitel sowie verwandter deutscher Sprachgebrauch für Größen, Substitutionen und Gleichungen bei Maser herangezogen. Dies sind keine Parallelübersetzungen oder Belege für den historischen Wortlaut und keine Quellen für die Formeln oder den Beweis. Menschliche laufende Prosa und moderne Formeln werden nicht übernommen. Die deutsche Anzeige von 1821 wurde nur für den Ersten Teil herangezogen. Die Ergänzung wurde am 16. September 1826 vorgelegt und 1828 veröffentlicht.\par\medskip\noindent Die vollständigen deutschen Anzeigen vom 24. Februar 1823 und 25. September 1826 sowie die vollständige \textit{Bestimmung der Genauigkeit der Beobachtungen} aus dem März--April-Heft 1816 der \textit{Zeitschrift für Astronomie} sind hier unmittelbar aus dem historischen deutschen Text in \textit{Werke}, Band IV, in modernes Deutsch übertragen. Die Herausgeber der Zeitschrift, B. von Lindenau und J. G. F. Bohnenberger, sowie die handschriftliche Anmerkung behalten ihre Quellennachweise. Die Stimme des Berichterstatters in den Anzeigen bleibt von Gauss’ Stimme in der Abhandlung über die Genauigkeit unterschieden. Die deutschen Originale werden gesondert bereitgestellt.\par\medskip\noindent Die nachgelassene \textit{Allgemeine Übersicht der Methode} ist unmittelbar aus dem deutschen Text in \textit{Werke}, Band IV, in modernes Deutsch übertragen; das deutsche Original wird gesondert bereitgestellt. Verwandte versicherungsmathematische Terminologie wurde im \href{https://afc.soa.org/}{AFC-Glossar der Society of Actuaries} und im \href{https://service.destatis.de/DE/leibrentenrechner/}{Leibrentenrechner des Statistischen Bundesamtes} herangezogen; \textit{Versur} wurde in \href{https://www.duden.de/rechtschreibung/Versur}{Duden online} nachgeschlagen. Dies sind Terminologiereferenzen, keine Parallelübersetzungen oder Quellen für Gauss\textquotesingle\ Formeln.\par\medskip\noindent Abschnitt II ist ebenfalls unmittelbar aus dem deutschen Text in \textit{Werke}, Band IV, in modernes Deutsch übertragen; das Original wird gesondert bewahrt. Gauss\textquotesingle\ Zitate und Anmerkungen behalten die Zuschreibungen des Quelltexts an Brandes, Universitätsrat O., Meiners, Quetelet, Price und J. A. Kritter, dessen vollständiges Gutachten vom 19. Juli 1794 zitiert wird. Gauss schreibt außerdem Sterblichkeitstafeln Brune und Deparcieux zu. Die genannten modernen versicherungsmathematischen Quellen dienen auch hier allein der Terminologie.\Needspace{8\baselineskip}
\par\medskip\noindent Der vollständige Abschnitt III, \textit{Commissionsbericht}, und die zugehörige \textit{Note zum Commissionsberichte} sind unmittelbar aus dem deutschen Text in \textit{Werke}, Band IV, in modernes Deutsch übertragen. Die Stimme der Kommission, ihr Zitat aus Minister Nebenius' \textit{Über die Herabsetzung der Zinsen der öffentlichen Schulden} (S. 129 und 21) und ihre Verweise auf die drei anderen Witwenkassen behalten die historischen Zuschreibungen.\par\medskip\noindent Historischer Sprachgebrauch für Ehefrauentitel wurde in Johann Christoph Gottscheds \textit{Grundlegung der deutschen Sprachkunst}, Abschnitt 30, in \textit{Ausgewählte Werke}, herausgegeben von Joachim Birke und P. M. Mitchell, Bd. 8 (Walter de Gruyter, Berlin und New York, 1968--1987), \href{https://www.textgridrep.org/browse/nkxb.0}{TextGrid Digitale Bibliothek, 2012}, \texttt{textgrid:nkxd.0}, Revision 0, und in Sabine Kromes \href{https://grammis.ids-mannheim.de/fragen/3050}{\textit{Frau Professor oder Frau Professorin? --- Kongruenz bei Anreden und Titeln}}, IDS grammis, zuletzt geändert am 2. Mai 2024, herangezogen. Dies sind lexikalische Referenzen; der Witwenstand ergibt sich aus dem Pensionszusammenhang der Kasse. TextGrid kennzeichnet seine Annotationen und Metadaten als CC BY 3.0 DE und den zugrunde liegenden historischen Text als gemeinfrei.
\par\medskip\noindent Der vollständige, am 19. Oktober 1851 unterzeichnete Bilanzbericht mit seiner Bilanztafel zum 1. Oktober 1851 ist unmittelbar aus dem deutschen Text in \textit{Werke}, Band IV, in modernes Deutsch übertragen. Der Eintrag \textit{Punktation} in \href{https://www.duden.de/rechtschreibung/Punktation}{Duden online}, Cornelsen Verlag GmbH, diente als lexikalische Referenz; er ist keine Quelle für die Rechtsgeschichte der Kasse oder Gauss' Berechnungen. Der Eintrag \textit{Kopialien} in \href{https://www.duden.de/rechtschreibung/Kopialien}{Duden online}, Cornelsen Verlag GmbH, diente allein als lexikalische Referenz für die historische Bezeichnung der Gebühren für Abschriften. Für den englischen Finanzbegriff wurde der \href{https://de.pons.com/\%C3\%BCbersetzung/englisch-deutsch/redeemable}{englisch-deutsche PONS-Eintrag \textit{redeemable / non-redeemable}}, PONS Langenscheidt GmbH, Stuttgart, herangezogen. Er dient allein der Terminologie und ist keine Quelle für die Bedingungen der tatsächlichen Staatspapiere oder die Berechnungen der Kasse.
\par\medskip\noindent Die zugehörige historische redaktionelle Einleitung und ihre Tafel der 134 ausgeschiedenen Mitglieder sind aus dem deutschen Druck in \textit{Werke}, Band IV, in modernes Deutsch übertragen. Die Aussagen der Redaktion und ihre Zuschreibung der Sterblichkeitstafeln an Brune bleiben vom unterzeichneten Bericht von Gauss unterschieden. Das deutsche Original wird gesondert bewahrt.
\par\medskip\noindent Die vollständige Leibrentenarbeit mit ihrem förmlichen Titel, allen zehn Tafeln, den Erläuterungen, den Rechenbeispielen und den abschließenden Bemerkungen Scherings ist aus dem deutschen Text in \textit{Werke}, Band IV, in modernes Deutsch übertragen; das Original wird gesondert bewahrt. Die historischen redaktionellen Erläuterungen bleiben durch Klammern gekennzeichnet, und Scherings Schlussbemerkungen behalten seine Ichform, unterschieden von den Notizen von Gauss. Für die englischen Bezeichnungen der einfachen und der Verbindungsrenten wurden die \href{https://afc.soa.org/}{AFC Technical Terms der Society of Actuaries} herangezogen. Sie dienen allein der Terminologie; die Zahlungsbedingungen stammen aus dem historischen Text. Moderne Formeln und Zahlenwerte werden nicht übernommen.
\par\medskip\noindent Gauss' vollständige Abhandlung über Abbildungen mit beiden Titeln, dem Vorwort, den Artikeln 1--14, der Fußnote des Autors und den Randbemerkungen ist aus dem deutschen Text in \textit{Werke}, Band IV, in modernes Deutsch übertragen; das Original wird gesondert bewahrt. Die historische englische Übersetzung im \href{https://archive.org/details/philosophicalmax04lond}{\textit{Philosophical Magazine and Annals of Philosophy}}, New Series, Bd. 4 (1828), wurde auf S. 104--113 und 206--215 im maschinenlesbaren OCR-Text herangezogen. Einzelne kurze englische Formulierungen in der Definition einer Fläche und in den Artikeln 4--6, 8--10 und 12--14 folgen dieser Übersetzung. Ihr Übersetzer ist im Anfang nicht genannt. Die Formeln behalten die Schreibweise der deutschen Quelle.
\par\medskip\noindent Für die deutsche Terminologie zu komplexen Größen wurde Ulrich Görtz' \textit{Lineare Algebra I, WS 2020/21}, Fassung vom 21. Februar 2025, \href{https://math.ug/la1-ws2021/sect0017.html}{Abschnitt 4.1, Die komplexen Zahlen}, herangezogen.
\par\medskip\noindent Für die vollständige Abhandlung über gekrümmte Flächen von 1827, Artikel 1--29, wurde die entsprechende englische Übersetzung von James Caddall Morehead und Adam Miller Hiltebeitel in der \href{https://www.gutenberg.org/ebooks/36856}{TeX-Ausgabe des Project Gutenberg 36856} herangezogen. Für die Formeln und die Titelangaben ist der lateinische Text von 1873 maßgeblich. Die \href{https://www.didaktik.mathematik.uni-wuerzburg.de/projekt/mathei/kugelgeo/einfuehr.html}{Einführung in die sphärische Geometrie der Universität Würzburg} diente als Terminologiereferenz.
\par\medskip\noindent Die unsignierte Titelvignette stammt aus dem \href{https://commons.wikimedia.org/w/index.php?oldid=1179960952}{zweiten Abdruck der \textit{Werke} I von 1870}, digitalisiert nach dem Exemplar der University of California Libraries. Dasselbe Motiv steht auf dem \href{https://gdz.sub.uni-goettingen.de/id/PPN236005081}{Göttinger Titelblatt von 1873}. \href{https://creativecommons.org/publicdomain/mark/1.0/}{Public Domain Mark 1.0}.
\par\endgroup\clearpage

\mainmatter
\thispagestyle{empty}\SourceLeaf{002}
\vspace*{1in}
\begin{center}
{\Large\bfseries CARL FRIEDRICH GAUSS WERKE\par}
\vspace{.45in}
{\large\bfseries BAND IV.\par}
\end{center}
\clearpage
\thispagestyle{empty}\SourceLeaf{004}
\begin{center}
{\Large\bfseries CARL FRIEDRICH GAUSS\par}
\vspace{.25in}
{\Huge\bfseries WERKE\par}
\vspace{.3in}
{\large\bfseries VIERTER BAND.\par}
\vspace{.4in}
\includegraphics[height=2.45in]{de_gauss_title_vignette_1870.jpg}
\vspace{.4in}

{\small HERAUSGEGEBEN\par}
\medskip
{\small VON DER\par}
\medskip
{\normalsize KÖNIGLICHEN GESELLSCHAFT DER WISSENSCHAFTEN\par}
\smallskip
{\small ZU\par}
\medskip
{\large GÖTTINGEN\par}
\smallskip
1873.
\end{center}
\clearpage
\thispagestyle{empty}\SourceLeaf{006}
\begin{center}
\vspace*{.25in}
{\Large THEORIE\par}
\vspace{.3in}
{\Large\bfseries DER KOMBINATION VON BEOBACHTUNGEN\par}
\vspace{.2in}
{\large DIE DEN KLEINSTEN FEHLERN AUSGESETZT IST\par}
\vspace{.4in}
{\large ERSTER TEIL\par}
\vspace{.45in}
{\small VON\par}
\vspace{.3in}
{\large CARL FRIEDRICH GAUSS\par}
\vspace{.45in}
{\small DER KÖNIGLICHEN GESELLSCHAFT DER WISSENSCHAFTEN VORGELEGT 1821. FEBR. 15.\par}
\vspace{.4in}
\rule{.9\linewidth}{.3pt}\par
\smallskip
{\small Commentationes societatis regiae scientiarum Gottingensis recentiores. Vol.\,v.\par}
\smallskip
{\small Göttingen \textsc{mdcccxxiii}.\par}
\smallskip
\rule{.9\linewidth}{.3pt}
\end{center}
\clearpage
\SourceLeaf{008}
\begin{center}
{\large THEORIE\par}
\medskip
{\Large\bfseries DER KOMBINATION VON BEOBACHTUNGEN\par}
\medskip
{\large DIE DEN KLEINSTEN FEHLERN AUSGESETZT IST.\par}
\medskip
{\large\textsc{Erster Teil.}\par}
\medskip
\rule{.22\linewidth}{.3pt}
\end{center}
\Article{1}
Mit wie großer Sorgfalt auch Beobachtungen angestellt werden, die sich auf die Größe natürlicher Dinge beziehen, bleiben sie doch stets größeren oder kleineren Fehlern ausgesetzt. Beobachtungsfehler sind meistens nicht einfach, sondern entspringen zugleich mehreren Quellen: Zwei Arten dieser Quellen müssen sorgfältig unterschieden werden. Manche Fehlerursachen sind so beschaffen, dass ihre Wirkung bei jeder Beobachtung von veränderlichen Umständen abhängt, zwischen denen und der Beobachtung selbst kein wesentlicher Zusammenhang angenommen wird: Die daraus entstehenden Fehler heißen unregelmäßige oder zufällige Fehler, und soweit jene Umstände keiner Berechnung unterworfen werden können, gilt dasselbe auch für die Fehler selbst. Hierher gehören die Fehler, die aus der Unvollkommenheit der Sinne entstehen, ebenso wie diejenigen aus unregelmäßigen äußeren Ursachen, z. B. aus der zitternden Bewegung der Luft, die das Sehen ein wenig stört: Auch mehrere Mängel selbst der besten Instrumente sind hierher zu rechnen, z. B. die Rauheit im Inneren der Wasserwaagen, das Fehlen absoluter Festigkeit usw. Andere Fehlerursachen dagegen üben ihrer Natur nach bei allen Beobachtungen derselben Art eine Wirkung aus, die entweder absolut konstant ist oder wenigstens eine Größe hat, die nach einem bestimmten Gesetz allein von Umständen abhängt, welche als wesentlich mit der Beobachtung verbunden angesehen werden. Derartige Fehler heißen konstante oder regelmäßige Fehler.

Im Übrigen ist offensichtlich, dass diese Unterscheidung in gewissem Maße relativ ist und davon abhängt, ob der Begriff der Beobachtungen derselben Art in einem weiteren oder engeren Sinn genommen wird. So erzeugen z. B. unregelmäßige Mängel in der Teilung von Instrumenten zur Messung von \SourceLeaf{009}Winkeln einen konstanten Fehler, wenn es lediglich um die beliebig oft zu wiederholende Beobachtung eines bestimmten Winkels geht, da hierbei immer dieselben fehlerhaften Teilstriche benutzt werden: Dagegen kann der aus jener Quelle entstehende Fehler als zufällig angesehen werden, wenn es ohne nähere Bestimmung um die Messung von Winkeln beliebiger Größe geht, sofern keine Tabelle vorliegt, welche die Größe des Fehlers bei den einzelnen Teilstrichen angibt.

\Article{2}
Die Betrachtung regelmäßiger Fehler ist eigentlich von unserem Vorhaben ausgeschlossen. Es ist nämlich die Aufgabe des Beobachters, alle Ursachen, die konstante Fehler erzeugen können, sorgfältig zu untersuchen und entweder zu beseitigen oder wenigstens ihre Beschaffenheit und Größe mit größtem Eifer zu erforschen, damit ihre Wirkung bei jeder bestimmten Beobachtung angegeben werden kann. Die Beobachtung kann somit von dieser Wirkung befreit werden, womit es auf dasselbe hinausläuft, als wäre der Fehler überhaupt nicht vorhanden gewesen. Ganz anders verhält es sich jedoch mit den unregelmäßigen Fehlern, die ihrer Natur nach keiner Berechnung unterworfen werden können. Diese muss man daher bei den Beobachtungen zwar hinnehmen, ihre Wirkung auf die aus den Beobachtungen abzuleitenden Größen aber durch eine geschickte Kombination der Beobachtungen so weit wie möglich vermindern. Diesem höchst wichtigen Gegenstand sind die folgenden Untersuchungen gewidmet.

\Article{3}
Die Fehler bei Beobachtungen derselben Art, die aus einer bestimmten einfachen Ursache entstehen, sind der Natur der Sache nach in gewisse \textit{Grenzen} eingeschlossen, die sich zweifellos genau angeben ließen, wenn die Beschaffenheit der Ursache selbst \textit{vollständig} durchschaut wäre. Die meisten Ursachen zufälliger Fehler sind so beschaffen, dass nach dem Gesetz der Stetigkeit alle innerhalb jener Grenzen liegenden Fehler als möglich gelten müssen, und eine vollkommene Kenntnis der Ursache würde auch lehren, ob alle diese Fehler gleich wahrscheinlich oder ungleich wahrscheinlich sind. Im letzteren Fall würde sie außerdem lehren, welche relative Wahrscheinlichkeit jedem Fehler zuzuschreiben ist. Dasselbe wird auch für den aus mehreren einfachen Fehlern zusammengesetzten Gesamtfehler gelten: Er wird nämlich in gewisse Grenzen eingeschlossen sein, (deren eine gleich der Summe aller oberen Teilgrenzen, die andere gleich der Summe aller unteren Grenzen sein wird); alle Fehler innerhalb dieser Grenzen werden zwar möglich sein, doch da jeder sich auf unendlich viele verschiedene Arten aus Teilfehlern zusammensetzen lässt, die selbst mehr oder weniger wahrscheinlich sind, werden wir dem einen eine größere, dem anderen eine kleinere Wahrscheinlichkeit zuschreiben müssen, und das Gesetz der rela\SourceLeaf{010}%
tiven Wahrscheinlichkeit wird sich ermitteln lassen, wenn die Gesetze der einfachen Fehler als bekannt vorausgesetzt werden, vorbehaltlich der analytischen Schwierigkeiten beim Zusammenfassen aller Kombinationen.

Es gibt allerdings einige Fehlerursachen, die nur diskrete Fehler und keine nach dem Gesetz der Stetigkeit fortschreitenden Fehler hervorbringen können, wie etwa die Teilungsfehler der Instrumente, (wenn man sie zu den zufälligen Fehlern rechnen will): Denn die Anzahl der Teilstriche ist bei jedem bestimmten Instrument endlich. Dennoch ist offensichtlich, dass, sofern nicht alle Fehlerursachen diskrete Fehler erzeugen, die Gesamtheit aller möglichen Gesamtfehler eine nach dem Gesetz der Stetigkeit fortschreitende Reihe oder mehrere solche unterbrochenen Reihen bilden wird, falls, nachdem alle möglichen diskreten Fehler der Größe nach geordnet sind, der eine oder andere Unterschied zwischen zwei benachbarten Gliedern größer ausfällt als der Unterschied zwischen den Grenzen der Gesamtfehler, soweit diese allein aus stetigen Fehlern hervorgehen. In der Praxis wird der letztere Fall jedoch kaum jemals eintreten, es sei denn, die Teilung leidet an gröberen Mängeln.

\clearpage

\Article{4}
Bezeichnen wir die relative Wahrscheinlichkeit des Gesamtfehlers \(x\) bei einer bestimmten Beobachtungsart durch die Charakteristik \(\varphi x\), so ist dies wegen der Stetigkeit der Fehler so zu verstehen, dass die Wahrscheinlichkeit eines Fehlers zwischen den unendlich nahen Grenzen \(x\) und \(x+\mathrm{d}x\) gleich \(=\varphi x.\mathrm{d}x\) ist. In der Praxis wird es kaum, ja kaum jemals überhaupt möglich sein, diese Funktion a priori anzugeben: Dennoch lassen sich mehrere allgemeine Ergebnisse über sie feststellen, die wir im Folgenden vorlegen werden. Folgendes ist offensichtlich. Die Funktion \(\varphi x\) ist insofern zu den unstetigen Funktionen zu rechnen, als sie für alle Werte von \(x\) außerhalb der Grenzen der möglichen Fehler gleich \(=0\) sein muss; innerhalb dieser Grenzen wird sie dagegen überall einen positiven Wert annehmen (wenn wir den am Ende des vorigen Artikels besprochenen Fall außer Betracht lassen). In den meisten Fällen wird man positive und negative Fehler derselben Größe als gleich wahrscheinlich voraussetzen dürfen, sodass \(\varphi(-x)=\varphi x\) sein wird. Da ferner kleinere Fehler leichter begangen werden als größere, wird der Wert von \(\varphi x\) meistens für \(x=0\) am größten sein und stetig abnehmen, während \(x\) wächst.

Im Allgemeinen wird aber der Wert des Integrals \(\int\varphi x.\mathrm{d}x\), von \(x=a\) bis \(x=b\) erstreckt, die Wahrscheinlichkeit ausdrücken, dass ein noch unbekannter Fehler zwischen den Grenzen \(a\) und \(b\) liegt. Der Wert dieses Integrals von der unteren Grenze aller möglichen Fehler bis zur oberen Grenze wird daher stets \(=1\) sein. Und da \(\varphi x\)
\SourceLeaf{011}für alle Werte von \(x\) außerhalb dieser Grenzen stets \(=0\) ist, wird offensichtlich auch

\textit{der Wert des Integrals \(\int\varphi x.\mathrm{d}x\) von \(x=-\infty\) bis \(x=+\infty\) erstreckt stets \(=1\) sein.}

\Article{5}
Betrachten wir ferner das Integral \(\int x\varphi x.\mathrm{d}x\) zwischen denselben Grenzen, dessen Wert wir \(=k\) setzen wollen. Sind alle einfachen Fehlerursachen so beschaffen, dass kein Grund vorliegt, weshalb von zwei gleich großen, aber mit entgegengesetzten Vorzeichen versehenen Fehlern der eine leichter entstehen sollte als der andere, so wird dies auch für den Gesamtfehler gelten, oder es wird \(\varphi(-x)=\varphi x\) und folglich notwendig \(k=0\) sein. Hieraus schließen wir, dass, wenn \(k\) nicht verschwindet, sondern z. B. eine positive Größe ist, notwendig die eine oder andere Fehlerursache vorhanden sein muss, die entweder nur positive Fehler erzeugen kann oder wenigstens positive Fehler leichter als negative. Diese Größe \(k\), die tatsächlich das Mittel aller möglichen Fehler oder der Mittelwert von \(x\) ist, kann zweckmäßig der konstante Teil des Fehlers genannt werden. Im Übrigen lässt sich leicht beweisen, dass der konstante Teil des Gesamtfehlers gleich der Summe der konstanten Teile ist, welche die aus den einzelnen einfachen Ursachen hervorgehenden Fehler enthalten. Wird die Größe \(k\) als bekannt vorausgesetzt und von jeder Beobachtung abgezogen und der Fehler der so berichtigten Beobachtung mit \(x^{\prime}\), seine Wahrscheinlichkeit aber mit \(\varphi^{\prime} x^{\prime}\) bezeichnet, so wird \(x^{\prime}=x-k\), \(\varphi^{\prime} x^{\prime}=\varphi x\) und folglich \(\int x^{\prime}\varphi^{\prime} x^{\prime}.\mathrm{d}x^{\prime}=\int x\varphi x.\mathrm{d}x-\int k\varphi x.\mathrm{d}x=k-k=0\) sein, d. h. die Fehler der berichtigten Beobachtungen werden keinen konstanten Teil haben, was auch an sich offensichtlich ist.

\Article{6}
Wie das Integral \(\int x\varphi x.\mathrm{d}x\) oder der Mittelwert von \(x\) entweder das Fehlen eines konstanten Fehlers oder dessen Vorhandensein und Größe erkennen lässt, so scheint das Integral
\[
\int xx\varphi x.\mathrm{d}x
\]
von \(x=-\infty\) bis \(x=+\infty\) erstreckt (oder der Mittelwert des Quadrats \(xx\)) am geeignetsten, die Unsicherheit der Beobachtungen im Allgemeinen zu bestimmen und zu messen, sodass von zwei Beobachtungssystemen, die sich hinsichtlich der Wahrscheinlichkeit ihrer Fehler unterscheiden, diejenigen als genauer gelten sollen, bei denen das Integral \(\int xx\varphi x.\mathrm{d}x\) den kleineren Wert erhält. Sollte jemand einwenden, dass diese Art nach Willkür, ohne zwingende Notwendigkeit gewählt worden sei, so werden wir bereitwillig zustimmen.
\SourceLeaf{012}Denn diese Frage enthält der Natur der Sache nach etwas Unbestimmtes, das nur durch einen einigermaßen willkürlichen Grundsatz in Grenzen gefasst werden kann. Die Bestimmung einer Größe durch eine Beobachtung, die einem größeren oder kleineren Fehler ausgesetzt ist, lässt sich nicht unpassend mit einem Spiel vergleichen, bei dem es nur Verluste und keine Gewinne gibt, da jeder zu befürchtende Fehler einem Verlust ähnlich ist. Die Kosten eines solchen Spiels werden nach dem wahrscheinlichen Verlust bemessen, nämlich nach der Summe der Produkte aus den einzelnen möglichen Verlusten und ihren jeweiligen Wahrscheinlichkeiten. Welchem Verlust aber jeder Beobachtungsfehler gleichzusetzen ist, ist keineswegs an sich offensichtlich; vielmehr hängt diese Bestimmung zum Teil von unserer Willkür ab. Den Verlust dem Fehler selbst gleichzusetzen, ist offensichtlich unzulässig; denn würden die positiven Fehler als Verluste genommen, so müssten die negativen Gewinne darstellen. Die Größe des Verlustes muss vielmehr durch eine solche Funktion des Fehlers ausgedrückt werden, die ihrer Natur nach stets positiv ist. Da es unendlich viele derartige Funktionen gibt, scheint die einfachste mit dieser Eigenschaft allen anderen vorzuziehen zu sein, und diese ist unstreitig das Quadrat: So ergibt sich der oben vorgelegte Grundsatz.

Der berühmte \textsc{Laplace} hat die Sache zwar auf ähnliche Weise betrachtet, aber den Fehler selbst, stets positiv genommen, als Maß des Verlustes angenommen. Doch wenn wir uns nicht irren, ist diese Art wenigstens nicht weniger willkürlich als unsere: Ob nämlich ein doppelter Fehler als ebenso erträglich wie ein einfacher, zweimal wiederholter oder als schwerer erträglich angesehen wird und ob es daher angemessener ist, dem doppelten Fehler nur das doppelte oder ein größeres Gewicht beizulegen, ist eine Frage, die weder an sich offensichtlich noch durch mathematische Beweise zu entscheiden ist, sondern allein der freien Wahl überlassen werden muss. Außerdem lässt sich nicht leugnen, dass bei jener Art die Stetigkeit verletzt wird: Und gerade deshalb widerstrebt jene Methode der analytischen Behandlung stärker, während sich die Ergebnisse, zu denen unser Grundsatz führt, durch ihre bewundernswerte Einfachheit und Allgemeinheit empfehlen.

\clearpage

\Article{7}
Setzen wir den Wert des Integrals \(\int xx\varphi x.\mathrm{d}x\) von \(x=-\infty\) bis \(x=+\infty\) erstreckt \(=mm\), so nennen wir die Größe \(m\) den \textit{zu befürchtenden mittleren Fehler} oder einfach den \textit{mittleren Fehler} der Beobachtungen, deren unbestimmte Fehler \(x\) die relative Wahrscheinlichkeit \(\varphi x\) haben. Diese Benennung beschränken wir nicht auf unmittelbare Beobachtungen, sondern dehnen sie auch auf beliebige aus Beobachtungen abgeleitete Bestimmungen aus. Man muss sich jedoch sorgfältig davor hüten, den mittleren Fehler mit dem arithmetischen Mittel aller Fehler zu verwechseln, von dem wir in Art. 5 gesprochen haben.

\SourceLeaf{013}Es seien mehrere Beobachtungsarten oder mehrere aus Beobachtungen gewonnene Bestimmungen miteinander verglichen, denen nicht dieselbe Genauigkeit zuzuschreiben ist. Ihr relatives \textit{Gewicht} ist für uns eine Größe, die \(mm\) umgekehrt proportional ist, während die \textit{Genauigkeit} einfach als \(m\) umgekehrt proportional gilt. Damit ein Gewicht durch eine Zahl ausgedrückt werden kann, muss daher das Gewicht einer bestimmten Beobachtungsart als Einheit angenommen worden sein.

\Article{8}
Enthalten die Beobachtungsfehler einen konstanten Teil, so wird durch dessen Entfernung der mittlere Fehler vermindert, während Gewicht und Genauigkeit zunehmen. Behalten wir die Zeichen aus Art. 5 bei und bezeichnen den mittleren Fehler der berichtigten Beobachtungen mit \(m^{\prime}\), so wird
\[
\begin{aligned}
m^{\prime}m^{\prime}&=\int x^{\prime}x^{\prime}\varphi^{\prime}x^{\prime}.\mathrm{d}x^{\prime}=\int(x-k)^2\varphi x.\mathrm{d}x\\
&=\int xx\varphi x.\mathrm{d}x-2k\int x\varphi x.\mathrm{d}x+kk\int\varphi x.\mathrm{d}x\\
&=mm-2kk+kk=mm-kk.
\end{aligned}
\]
sein. Wäre aber statt des wahren konstanten Teils \(k\) eine andere Größe \(l\) von den Beobachtungen abgezogen worden, so würde das Quadrat des neuen mittleren Fehlers \(=mm-2kl+ll=m^{\prime}m^{\prime}+(l-k)^2\) werden.

\Article{9}
Bezeichnet \(\lambda\) einen bestimmten Koeffizienten und \(\mu\) den Wert des Integrals \(\int\varphi x.\mathrm{d}x\) von \(x=-\lambda m\) bis \(x=+\lambda m\), so ist \(\mu\) die Wahrscheinlichkeit, dass der Fehler einer Beobachtung kleiner als \(\lambda m\) ist (ohne Rücksicht auf das Vorzeichen), und ebenso \(1-\mu\) die Wahrscheinlichkeit eines Fehlers größer als \(\lambda m\). Entspricht also der Wert \(\mu=\tfrac12\) dem Wert \(\lambda m=\rho\), so kann der Fehler ebenso leicht unter \(\rho\) wie über \(\rho\) fallen, weshalb \(\rho\) zweckmäßig der \textit{wahrscheinliche} Fehler genannt werden kann. Die Beziehung zwischen den Größen \(\lambda\), \(\mu\) hängt offensichtlich von der Beschaffenheit der Funktion \(\varphi x\) ab, die meistens unbekannt ist. Es wird daher der Mühe wert sein, diese Beziehung für einige besondere Fälle näher zu betrachten.

I. Sind die Grenzen aller möglichen Fehler \(-a\) und \(+a\) und alle Fehler innerhalb dieser Grenzen gleich wahrscheinlich, so wird \(\varphi x\) zwischen den Grenzen \(x=-a\) und \(x=+a\) konstant und folglich \(=\tfrac{1}{2a}\) sein. Daher ist \(m=a\BareRoot{\tfrac13}\) und ebenso \(\mu=\lambda\BareRoot{\tfrac13}\), solange \(\lambda\) nicht größer als \(\BareRoot{3}\) ist; schließlich \(\rho=m\BareRoot{\tfrac34}=0{,}8660254m\), und die Wahrscheinlichkeit, dass ein Fehler auftritt, der nicht größer als der mittlere Fehler ist, wird \(=\BareRoot{\tfrac13}=0{,}5773503\) sein.

II. Sind wie zuvor \(-a\) und \(+a\) die Grenzen der möglichen Fehler und wird vorausgesetzt, dass die Wahrscheinlichkeit der Fehler selbst vom Fehler \(0\) an nach beiden Seiten in arithmetischer Folge abnimmt, so wird
\SourceLeaf{014}
\[
\begin{aligned}
\varphi x&=\frac{a-x}{aa},\quad\text{für Werte von }x\text{ zwischen }0\text{ und }+a\\[3pt]
\varphi x&=\frac{a+x}{aa},\quad\text{für Werte von }x\text{ zwischen }0\text{ und }-a
\end{aligned}
\]
sein. Hieraus folgt \(m=a\BareRoot{\tfrac16}\), \(\mu=\lambda\BareRoot{\tfrac23}-\tfrac16\lambda\lambda\), solange \(\lambda\) zwischen \(0\) und \(\BareRoot{6}\) liegt; schließlich \(\lambda=\BareRoot{6}-\BareRoot{(6-6\mu)}\), solange \(\mu\) zwischen \(0\) und \(1\) liegt, und folglich
\[
\rho=m(\BareRoot{6}-\BareRoot{3})=0{,}7174389m
\]
Die Wahrscheinlichkeit eines Fehlers, der den mittleren nicht übersteigt, wird in diesem Fall
\[
=\BareRoot{\tfrac32}-\tfrac16=0{,}6498299
\]
sein. III. Setzen wir die Funktion \(\varphi x\) proportional zu \(e^{-\frac{xx}{hh}}\) (was in der Natur allerdings nur näherungsweise wahr sein kann), so muss
\[
\varphi x=\frac{e^{-\frac{xx}{hh}}}{h\BareRoot{\pi}}
\]
sein, wobei \(\pi\) den halben Umfang eines Kreises mit dem Radius \(1\) bezeichnet, woraus wir ferner
\[
m=h\BareRoot{\tfrac12}
\]
ableiten (s. \textit{Disquis. generales circa seriem infinitam} etc. Art. 28). Bezeichnen wir ferner den Wert des Integrals
\[
\frac{2}{\BareRoot{\pi}}\int e^{-zz}\mathrm{d}z
\]
von \(z=0\) an mit \(\Theta z\), so wird
\[
\mu=\Theta(\lambda\BareRoot{\tfrac12})
\]
sein.
\Needspace{14\baselineskip}
Die folgende Tabelle gibt einige Werte dieser Größe an:
\begin{center}
\begin{tabular}{r|l}
\multicolumn{1}{c|}{\(\lambda\)}&\multicolumn{1}{c}{\(\mu\)}\\\hline
\(0{,}6744897\)&\(0{,}5\)\\
\(0{,}8416213\)&\(0{,}6\)\\
\(1{,}0000000\)&\(0{,}68268\mathord{\cdot}95\)\\
\(1{,}0364334\)&\(0{,}7\)\\
\(1{,}2815517\)&\(0{,}8\)\\
\(1{,}6448537\)&\(0{,}9\)\\
\(2{,}5758293\)&\(0{,}99\)\\
\(3{,}2918301\)&\(0{,}999\)\\
\(3{,}8905940\)&\(0{,}9999\)\\
\(\infty\)&\(1\)
\end{tabular}
\end{center}

\clearpage

\SourceLeaf{015}\Article{10}
Obwohl die Beziehung zwischen \(\lambda\) und \(\mu\) von der Beschaffenheit der Funktion \(\varphi x\) abhängt, lassen sich doch einige allgemeine Ergebnisse feststellen. Wie diese Funktion auch beschaffen sei, sofern ihr Wert bei wachsendem Absolutwert von \(x\) stets abnimmt oder wenigstens nicht zunimmt, wird nämlich gewiss
\begin{quote}
\(\lambda\) kleiner oder wenigstens nicht größer als \(\mu\BareRoot{3}\) sein, wenn \(\mu\) kleiner als \(\tfrac23\) ist;

\(\lambda\) nicht größer als \(\frac{2}{3\BareRoot{(1-\mu)}}\) sein, wenn \(\mu\) größer als \(\tfrac23\) ist.
\end{quote}
Für \(\mu=\tfrac23\) fallen beide Grenzen zusammen: \(\lambda\) kann nämlich nicht größer als \(\BareRoot{\tfrac43}\) sein.

Um diesen bemerkenswerten Satz zu beweisen, bezeichnen wir mit \(y\) den Wert des Integrals \(\int\varphi z.\mathrm{d}z\) von \(z=-x\) bis \(z=+x\) erstreckt, sodass \(y\) die Wahrscheinlichkeit dafür ist, dass ein Fehler in den Grenzen \(-x\) und \(+x\) enthalten ist. Ferner setzen wir
\[
x=\psi y,\quad \mathrm{d}\psi y=\psi^{\prime}y.\mathrm{d}y,\quad \mathrm{d}\psi^{\prime}y=\psi^{\prime\prime}y.\mathrm{d}y
\]
Es wird also \(\psi0=0\) sein und ebenso
\[
\psi^{\prime}y=\frac{1}{\varphi x+\varphi(-x)}
\]
weshalb nach Voraussetzung \(\psi^{\prime}y\) von \(y=0\) bis \(y=1\) stets wachsen, wenigstens nirgends abnehmen wird; oder, was dasselbe ist, der Wert von \(\psi^{\prime\prime}y\) wird stets positiv oder wenigstens nicht negativ sein. Ferner haben wir \(\mathrm{d}.y\psi^{\prime}y=\psi^{\prime}y.\mathrm{d}y+y\psi^{\prime\prime}y.\mathrm{d}y\) und folglich
\[
y\psi^{\prime}y-\psi y=\int y\psi^{\prime\prime}y.\mathrm{d}y
\]
wobei die Integration bei \(y=0\) beginnt. Der Wert des Ausdrucks \(y\psi^{\prime}y-\psi y\) wird also stets eine positive, wenigstens nicht negative Größe sein und folglich
\[
1-\frac{\psi y}{y\psi^{\prime}y}
\]
eine positive Größe kleiner als eins sein. Es sei \(f\) ihr Wert für \(y=\mu\), d. h. da \(\psi\mu=\lambda m\) gilt, sei
\[
f=1-\frac{\lambda m}{\mu\psi^{\prime}\mu}\quad\text{oder}\quad\psi^{\prime}\mu=\frac{\lambda m}{(1-f)\mu}
\]
Nach diesen Vorbereitungen betrachten wir die folgende Funktion von \(y\)
\[
\frac{\lambda m}{(1-f)\mu}(y-\mu f)
\]
die wir \(=Fy\) setzen wollen, sowie \(\mathrm{d}Fy=F^{\prime}y.\mathrm{d}y\). Offensichtlich wird
\SourceLeaf{016}
\[
\begin{aligned}
F\mu&=\lambda m=\psi\mu\\[3pt]
F^{\prime}\mu&=\frac{\lambda m}{(1-f)\mu}=\psi^{\prime}\mu
\end{aligned}
\]
sein. Da nun \(\psi^{\prime}y\) bei wachsendem \(y\) stetig zunimmt (wenigstens nicht abnimmt, was stets mitzudenken ist), \(F^{\prime}y\) aber konstant ist, wird die Differenz \(\psi^{\prime}y-F^{\prime}y=\frac{\mathrm{d}(\psi y-Fy)}{\mathrm{d}y}\) für Werte von \(y\) größer als \(\mu\) positiv, für kleinere negativ sein. Hieraus folgt leicht, dass \(\psi y-Fy\) stets eine positive Größe ist und demnach \(\psi y\) stets absolut größer, wenigstens nicht kleiner als \(Fy\) sein wird, gewiss solange der Wert von \(Fy\) positiv ist, d. h. von \(y=\mu f\) bis \(y=1\). Daher wird der Wert des Integrals \(\int(Fy)^2\mathrm{d}y\) von \(y=\mu f\) bis \(y=1\) kleiner als der Wert des Integrals \(\int(\psi y)^2\mathrm{d}y\) zwischen denselben Grenzen sein und somit erst recht kleiner als der Wert dieses Integrals von \(y=0\) bis \(y=1\), der \(=mm\) ist. Der Wert des ersten Integrals ergibt sich aber als
\[
=\frac{\lambda\lambda mm(1-\mu f)^3}{3\mu\mu(1-f)^2}
\]
woraus wir schließen, dass \(\lambda\lambda\) kleiner als \(\frac{3\mu\mu(1-f)^2}{(1-\mu f)^3}\) ist, wobei \(f\) eine zwischen \(0\) und \(1\) liegende Größe ist. Nun nimmt der Wert des Bruchs \(\frac{3\mu\mu(1-f)^2}{(1-\mu f)^3}\), dessen Differential, wenn \(f\) als veränderliche Größe betrachtet wird, \(=\)
\[
-\frac{3\mu\mu(1-f)}{(1-\mu f)^4}.(2-3\mu+\mu f)\mathrm{d}f
\]
ist, stetig ab, während \(f\) vom Wert \(0\) zum Wert \(1\) übergeht, wenn \(\mu\) kleiner als \(\tfrac23\) ist; folglich ist der größtmögliche Wert derjenige, der \(f=0\) entspricht, nämlich \(=3\mu\mu\), sodass in diesem Fall \(\lambda\) gewiss kleiner oder nicht größer als \(\mu\BareRoot{3}\) wird. Q.~E.~P. Ist dagegen \(\mu\) größer als \(\tfrac23\), so wird der Wert jenes Bruchs für \(2-3\mu+\mu f=0\) am größten, d. h. für \(f=3-\tfrac2\mu\), woraus er sich als \(=\frac4{9(1-\mu)}\) ergibt, und somit ist in diesem Fall \(\lambda\) nicht größer als \(\frac2{3\BareRoot{(1-\mu)}}\). Q~E.~S.

So kann z. B. für \(\mu=\tfrac12\) gewiss \(\lambda\) nicht größer als \(\BareRoot{\tfrac34}\) sein, d. h. der wahrscheinliche Fehler kann die Grenze \(0{,}8660254m\) nicht überschreiten, der er im ersten Beispiel von Art. 9 gleich gefunden wurde. Ferner folgt aus unserem Satz leicht, dass \(\mu\) nicht kleiner als \(\lambda\BareRoot{\tfrac13}\) ist, solange \(\lambda\) kleiner als \(\BareRoot{\tfrac43}\) ist, dagegen \(\mu\) nicht kleiner als \(1-\frac4{9\lambda\lambda}\) für einen Wert von \(\lambda\) größer als \(\BareRoot{\tfrac43}\).

\Article{11}
Da mehrere im Folgenden zu behandelnde Aufgaben auch mit dem Wert des Integrals \(\int x^4\varphi x.\mathrm{d}x\) zusammenhängen, wird es der Mühe wert sein, ihn für einige beson\SourceLeaf{017}dere Fälle zu entwickeln. Wir bezeichnen den Wert dieses Integrals von \(x=-\infty\) bis \(x=+\infty\) erstreckt mit \(n^4\).

I. Für \(\varphi x=\tfrac1{2a}\), soweit \(x\) zwischen \(-a\) und \(+a\) enthalten ist, haben wir \(n^4=\tfrac15a^4=\tfrac95m^4\).

II. Im zweiten Fall von Art. 6, wo \(\varphi x=\frac{a\mp x}{aa}\) für Werte von \(x\) zwischen \(0\) und \(\pm a\) gilt, ergibt sich \(n^4=\tfrac1{15}a^4=\tfrac{12}{5}m^4\).

III. Im dritten Fall, wo
\[
\varphi x=\frac{e^{-\frac{xx}{hh}}}{a\BareRoot{\pi}}
\]
gilt, ergibt sich nach den Ausführungen in der oben zitierten Abhandlung \(n^4=\tfrac34h^4=3m^4\).

Im Übrigen lässt sich beweisen, dass der Wert von \(\frac{n^4}{m^4}\) gewiss nicht kleiner als \(\tfrac95\) ist, sofern die Voraussetzung des vorigen Artikels gilt.

\clearpage

\Article{12}
Es bezeichnen \(x,x^{\prime},x^{\prime\prime}\) etc. unbestimmt die voneinander unabhängigen Fehler von Beobachtungen derselben Art, deren relative Wahrscheinlichkeiten durch die vorangestellte Charakteristik \(\varphi\) ausgedrückt werden; ferner sei \(y\) eine gegebene rationale Funktion der Unbestimmten \(x,x^{\prime},x^{\prime\prime}\) etc.: Das mehrfache Integral (I)
\[
\int\varphi x.\varphi x^{\prime}.\varphi x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathrm{d}x.\mathrm{d}x^{\prime}.\mathrm{d}x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}
\]
über alle Werte der Unbestimmten \(x,x^{\prime},x^{\prime\prime}\) erstreckt, für die der Wert von \(y\) innerhalb der gegebenen Grenzen \(0\) und \(\eta\) liegt, drückt die Wahrscheinlichkeit eines Wertes von \(y\) aus, der unbestimmt innerhalb \(0\) und \(\eta\) liegt. Offensichtlich wird dieses Integral eine Funktion von \(\eta\) sein, deren Differential wir \(=\psi\eta.\mathrm{d}\eta\) setzen wollen, sodass das Integral selbst dem Integral \(\int\psi\eta.\mathrm{d}\eta\) von \(\eta=0\) an gleich wird. Auf diese Weise ist zugleich die Charakteristik \(\psi\eta\) als Ausdruck der relativen Wahrscheinlichkeit jedes Wertes von \(y\) anzusehen. Da \(x\) als Funktion der Unbestimmten \(y,x^{\prime},x^{\prime\prime}\) etc. betrachtet werden kann, die wir
\[
=f(y,x^{\prime},x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.})
\]
setzen wollen, wird das Integral (I)
\[
\begin{aligned}
=\int\varphi.f(y,x^{\prime},x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}).\frac{\mathrm{d}f(y,x^{\prime},x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.})}{\mathrm{d}y}.{}\\
\varphi x^{\prime}.\varphi x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathrm{d}y.\mathrm{d}x^{\prime}.\mathrm{d}x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}
\end{aligned}
\]
wobei \(y\) von \(y=0\) bis \(y=\eta\) zu erstrecken ist, die übrigen Unbestimmten aber über alle Werte, denen ein reeller Wert von \(f(y,x^{\prime},x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.})\) entspricht. Hieraus \SourceLeaf{018}folgt
\[
\begin{aligned}
\psi y=\int\varphi.f(y,x^{\prime},x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}).\frac{\mathrm{d}f(y,x^{\prime},x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.})}{\mathrm{d}y}.{}\\
\varphi x^{\prime}.\varphi x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathrm{d}x^{\prime}.\mathrm{d}x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}
\end{aligned}
\]
wobei die Integration, bei der \(y\) als konstant betrachtet werden muss, über alle Werte der Unbestimmten \(x^{\prime},x^{\prime\prime}\) etc. erstreckt wird, die \(f(y,x^{\prime},x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.})\) einen reellen Wert geben.

\Article{13}
Um diese Integration tatsächlich auszuführen, wäre die Kenntnis der Funktion \(\varphi\) erforderlich, die meistens unbekannt ist: Ja selbst wenn diese Funktion bekannt wäre, würde die Integration in den meisten Fällen die Kräfte der Analysis übersteigen. Unter diesen Umständen werden wir zwar die Wahrscheinlichkeit der einzelnen Werte von \(y\) nicht angeben können: Anders verhält es sich aber, wenn nur der Mittelwert von \(y\) gesucht wird, der aus der Integration von \(\int y\psi y.\mathrm{d}y\) über alle Werte von \(y\) entsteht, die es erreichen kann. Da nun offensichtlich für alle Werte, die \(y\) nicht erreichen kann, sei es wegen der Natur der Funktion, die es ausdrückt (z. B. für negative Werte, wenn \(y=xx+x^{\prime}x^{\prime}+x^{\prime\prime}x^{\prime\prime}+\text{etc.}\) wäre), sei es, weil den Fehlern \(x,x^{\prime},x^{\prime\prime}\) etc. selbst bestimmte Grenzen gesetzt sind, \(\psi y=0\) zu setzen ist, bleibt das Ergebnis offensichtlich dasselbe, wenn jene Integration über alle reellen Werte von \(y\) erstreckt wird, nämlich von \(y=-\infty\) bis \(y=+\infty\). Nun ist das Integral \(\int y\psi y.\mathrm{d}y\) zwischen bestimmten Grenzen, nämlich von \(y=\eta\) bis \(y=\eta^{\prime}\) genommen, gleich dem Integral
\[
\begin{aligned}
\int y\varphi.f(y,x^{\prime},x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.})\frac{\mathrm{d}f(y,x^{\prime},x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.})}{\mathrm{d}y}.{}\\
\varphi x^{\prime}.\varphi x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathrm{d}y.\mathrm{d}x^{\prime}.\mathrm{d}x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}
\end{aligned}
\]
wobei die Integration von \(y=\eta\) bis \(y=\eta^{\prime}\) sowie über alle Werte der Unbestimmten \(x^{\prime},x^{\prime\prime}\) etc. erstreckt wird, denen ein reeller Wert von \(f(y,x^{\prime},x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.})\) entspricht; oder, was dasselbe ist, gleich dem Wert des Integrals
\[
\int y\varphi x.\varphi x^{\prime}.\varphi x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathrm{d}x.\mathrm{d}x^{\prime}.\mathrm{d}x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}
\]
wobei in dieser Integration für \(y\) sein durch \(x,x^{\prime},x^{\prime\prime}\) etc. ausgedrückter Wert einzusetzen und die Integration über alle Werte dieser Unbestimmten zu erstrecken ist, denen ein Wert von \(y\) zwischen \(\eta\) und \(\eta^{\prime}\) entspricht. Hieraus schließen wir, dass das Integral \(\int y\psi y.\mathrm{d}y\) über alle Werte von \(y\), von \(y=-\infty\) bis \(y=+\infty\) erstreckt, durch die Integration von
\[
\int y\varphi x.\varphi x^{\prime}.\varphi x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathrm{d}x.\mathrm{d}x^{\prime}.\mathrm{d}x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}
\]
\SourceLeaf{019}über alle reellen Werte von \(x,x^{\prime},x^{\prime\prime}\) etc. erhalten wird, nämlich von \(x=-\infty\) bis \(x=+\infty\), von \(x^{\prime}=-\infty\) bis \(x^{\prime}=+\infty\) etc.

\clearpage

\Article{14}
Ist also die Funktion \(y\) auf die Form einer Summe von Gliedern wie
\[
Ax^\alpha x^{\prime}{}^\beta x^{\prime\prime}{}^\gamma\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}
\]
gebracht, so wird der Wert des Integrals \(\int y\psi y.\mathrm{d}y\) bei Erstreckung über alle Werte von \(y\), also der Mittelwert von \(y\), gleich der Summe der Glieder
\[
A\times\int x^\alpha\varphi x.\mathrm{d}x\times\int x^{\prime}{}^\beta\varphi x^{\prime}.\mathrm{d}x^{\prime}\times\int x^{\prime\prime}{}^\gamma\varphi x^{\prime\prime}.\mathrm{d}x^{\prime\prime}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}
\]
sein, wobei die Integrationen von \(x=-\infty\) bis \(x=+\infty\), von \(x^{\prime}=-\infty\) bis \(x^{\prime}=+\infty\) etc. zu erstrecken sind; oder, was auf dasselbe hinausläuft, gleich der Summe der Glieder, die entstehen, wenn für die einzelnen Potenzen \(x^\alpha,x^{\prime}{}^\beta,x^{\prime\prime}{}^\gamma\) etc. ihre Mittelwerte eingesetzt werden. Die Wahrheit dieses sehr wichtigen Satzes hätte sich auch aus anderen Überlegungen leicht herleiten lassen.

\Article{15}
Wenden wir das im vorigen Artikel Dargelegte auf den besonderen Fall an, in dem
\[
y=\frac{xx+x^{\prime}x^{\prime}+x^{\prime\prime}x^{\prime\prime}+\text{etc.}}{\sigma}
\]
ist, wobei \(\sigma\) die Anzahl der Glieder im Zähler bezeichnet. Der Mittelwert von \(y\) ergibt sich hier sofort \(=mm\), wenn das Zeichen \(m\) in derselben Bedeutung wie oben genommen wird. Der tatsächliche Wert von \(y\) kann in einem bestimmten Fall freilich größer oder kleiner als der Mittelwert ausfallen, ebenso wie der tatsächliche Wert des einzelnen Gliedes \(xx\): Die Wahrscheinlichkeit aber, dass der zufällige Wert von \(y\) nicht merklich vom Mittelwert \(mm\) abweicht, wird sich mit wachsender Anzahl \(\sigma\) immer mehr der Gewissheit nähern. Um dies deutlicher zu machen, wollen wir, da es nicht in unserer Macht steht, die Wahrscheinlichkeit selbst genau zu bestimmen, den zu befürchtenden mittleren Fehler untersuchen, wenn wir \(y=mm\) annehmen. Nach den Grundsätzen von Art. 6 wird dieser Fehler offensichtlich die Quadratwurzel aus dem Mittelwert der Funktion
\[
\left(\frac{xx+x^{\prime}x^{\prime}+x^{\prime\prime}x^{\prime\prime}+\text{etc.}}{\sigma}-mm\right)^2
\]
sein. Um diesen zu ermitteln, genügt es zu bemerken, dass der Mittelwert eines Gliedes wie \(\frac{x^4}{\sigma\sigma}\) \(=\frac{n^4}{\sigma\sigma}\) ist (wenn das Zeichen \(n\) in der Bedeutung von Art. 11 verwendet wird), der Mittelwert eines Gliedes \SourceLeaf{020}wie \(\frac{2xxx^{\prime}x^{\prime}}{\sigma\sigma}\) dagegen \(=\frac{2m^4}{\sigma\sigma}\) wird, woraus sich der Mittelwert jener Funktion sehr leicht ergibt
\[
=\frac{n^4-m^4}{\sigma}
\]

Hieraus lernen wir, dass sich, wenn eine genügend große Menge voneinander unabhängiger zufälliger Fehler \(x,x^{\prime},x^{\prime\prime}\) etc. vorliegt, daraus mit großer Gewissheit ein Näherungswert von \(m\) durch die Formel
\[
m=\BareRoot{\frac{(xx+x^{\prime}x^{\prime}+x^{\prime\prime}x^{\prime\prime}+\text{etc.})}{\sigma}}
\]
gewinnen lässt und dass der bei dieser Bestimmung zu befürchtende mittlere Fehler in Bezug auf das Quadrat \(mm\)
\[
=\BareRoot{\frac{n^4-m^4}{\sigma}}
\]
ist. Da die letztere Formel die Größe \(n\) enthält, wird es, wenn nur irgendeine Vorstellung vom Grad der Genauigkeit dieser Bestimmung gewonnen werden soll, genügen, eine Hypothese über die Funktion \(\varphi\) anzunehmen. Zum Beispiel wird bei der dritten Hypothese von Art. 9, 11 jener Fehler \(=mm\BareRoot{\frac2\sigma}\). Falls dies weniger zusagt, kann ein Näherungswert von \(n^4\) aus den Fehlern selbst mithilfe der Formel
\[
\frac{x^4+x^{\prime}{}^4+x^{\prime\prime}{}^4+\text{etc.}}{\sigma}
\]
gewonnen werden. Allgemein können wir aber behaupten, dass die doppelte Genauigkeit bei dieser Bestimmung die vierfache Menge an Fehlern erfordert oder dass das Gewicht der Bestimmung der Anzahl \(\sigma\) proportional ist.

Ganz ebenso lässt sich, wenn die Beobachtungsfehler einen konstanten Teil enthalten, dessen Näherungswert umso sicherer aus dem arithmetischen Mittel vieler Fehler erschließen, je größer deren Anzahl ist. Dabei wird der bei dieser Bestimmung zu befürchtende mittlere Fehler durch
\[
\BareRoot{\frac{mm-kk}{\sigma}}
\]
ausgedrückt, wenn \(k\) den konstanten Teil selbst und \(m\) den mittleren Fehler der noch nicht vom konstanten Teil befreiten Beobachtungen bezeichnet, oder einfach durch \(\frac{m}{\BareRoot{\sigma}}\), wenn \(m\) den mittleren Fehler der vom konstanten Teil befreiten Beobachtungen bezeichnet (s. Art. 8).

\clearpage

\Article{16}
In Art. 12---15 haben wir angenommen, dass die Fehler \(x,x^{\prime},x^{\prime\prime}\) etc. zu Beobachtungen derselben Art gehören, sodass ihre einzelnen Wahrscheinlichkeiten durch dieselbe Funktion ausge\SourceLeaf{021}drückt werden. Es ist aber von selbst klar, dass sich die allgemeine Untersuchung von Art. 12---14 ebenso leicht auf den allgemeineren Fall erstreckt, in dem die Wahrscheinlichkeiten der Fehler \(x,x^{\prime},x^{\prime\prime}\) etc. durch verschiedene Funktionen \(\varphi x,\varphi^{\prime}x^{\prime},\varphi^{\prime\prime}x^{\prime\prime}\) etc. ausgedrückt werden, das heißt, in dem jene Fehler zu Beobachtungen verschiedener Genauigkeit oder Unsicherheit gehören. Nehmen wir an, \(x\) sei der Fehler einer Beobachtung, deren zu befürchtender mittlerer Fehler \(=m\) ist; ferner seien \(x^{\prime},x^{\prime\prime}\) etc. die Fehler anderer Beobachtungen, deren zu befürchtende mittlere Fehler jeweils \(m^{\prime},m^{\prime\prime}\) etc. sind. Dann wird der Mittelwert der Summe \(xx+x^{\prime}x^{\prime}+x^{\prime\prime}x^{\prime\prime}+\text{etc.}\) gleich \(mm+m^{\prime}m^{\prime}+m^{\prime\prime}m^{\prime\prime}+\text{etc.}\) sein. Steht nun anderweitig fest, dass die Größen \(m,m^{\prime},m^{\prime\prime}\) etc. in einem gegebenen Verhältnis stehen, etwa jeweils den Zahlen \(1,\mu^{\prime},\mu^{\prime\prime}\) etc. proportional sind, so wird der Mittelwert des Ausdrucks
\[
\frac{xx+x^{\prime}x^{\prime}+x^{\prime\prime}x^{\prime\prime}+\text{etc.}}{1+\mu^{\prime}\mu^{\prime}+\mu^{\prime\prime}\mu^{\prime\prime}+\text{etc.}}
\]
\(=mm\) sein. Setzen wir aber einen bestimmten Wert desselben Ausdrucks, wie der Zufall die Fehler \(x,x^{\prime},x^{\prime\prime}\) etc. liefert, gleich \(mm\), so ergibt sich der mittlere Fehler, dem diese Bestimmung weiterhin unterliegt, ähnlich wie im vorigen Artikel
\[
=\frac{\BareRoot{(n^4+n^{\prime}{}^4+n^{\prime\prime}{}^4+\text{etc.}-m^4-m^{\prime}{}^4-m^{\prime\prime}{}^4-\text{etc.})}}{1+\mu^{\prime}\mu^{\prime}+\mu^{\prime\prime}\mu^{\prime\prime}+\text{etc.}}
\]
wobei \(n^{\prime},n^{\prime\prime}\) etc. in Bezug auf die Beobachtungen, zu denen die Fehler \(x^{\prime},x^{\prime\prime}\) etc. gehören, dasselbe bedeuten sollen wie \(n\) in Bezug auf die erste Beobachtung. Wenn es also erlaubt ist, die Zahlen \(n,n^{\prime},n^{\prime\prime}\) etc. den Größen \(m,m^{\prime},m^{\prime\prime}\) etc. proportional anzunehmen, so wird jener zu befürchtende mittlere Fehler
\[
=\frac{\BareRoot{(n^4-m^4)}.\BareRoot{(1+\mu^{\prime}{}^4+\mu^{\prime\prime}{}^4+\text{etc.})}}{1+\mu^{\prime}\mu^{\prime}+\mu^{\prime\prime}\mu^{\prime\prime}+\text{etc.}}
\]

Diese Art, einen Näherungswert von \(m\) zu bestimmen, ist aber nicht die zweckmäßigste. Um dies deutlicher zu zeigen, betrachten wir den allgemeineren Ausdruck
\[
y=\frac{xx+\alpha^{\prime}x^{\prime}x^{\prime}+\alpha^{\prime\prime}x^{\prime\prime}x^{\prime\prime}+\text{etc.}}{1+\alpha^{\prime}\mu^{\prime}\mu^{\prime}+\alpha^{\prime\prime}\mu^{\prime\prime}\mu^{\prime\prime}+\text{etc.}}
\]
dessen Mittelwert ebenfalls \(=mm\) sein wird, wie auch immer die Koeffizienten \(\alpha^{\prime},\alpha^{\prime\prime}\) etc. gewählt werden. Der zu befürchtende mittlere Fehler, wenn wir einen bestimmten Wert von \(y\), wie der Zufall die Fehler \(x,x^{\prime},x^{\prime\prime}\) etc. liefert, gleich \(mm\) annehmen, ergibt sich nach den oben angegebenen Grundsätzen
\[
=\frac{\BareRoot{(n^4-m^4+\alpha^{\prime}\alpha^{\prime}(n^{\prime}{}^4-m^{\prime}{}^4)+\alpha^{\prime\prime}\alpha^{\prime\prime}(n^{\prime\prime}{}^4-m^{\prime\prime}{}^4)+\text{etc.})}}{1+\alpha^{\prime}\mu^{\prime}\mu^{\prime}+\alpha^{\prime\prime}\mu^{\prime\prime}\mu^{\prime\prime}+\text{etc.}}
\]
\SourceLeaf{022}Damit dieser mittlere Fehler möglichst klein wird, müssen wir setzen
\[
\begin{aligned}
\alpha^{\prime}&=\frac{n^4-m^4}{n^{\prime}{}^4-m^{\prime}{}^4}.\mu^{\prime}\mu^{\prime}\\[4pt]
\alpha^{\prime\prime}&=\frac{n^4-m^4}{n^{\prime\prime}{}^4-m^{\prime\prime}{}^4}.\mu^{\prime\prime}\mu^{\prime\prime}\text{ etc.}
\end{aligned}
\]
Offensichtlich lassen sich diese Werte nicht berechnen, wenn nicht außerdem das Verhältnis der Größen \(n,n^{\prime},n^{\prime\prime}\) etc. zu \(m,m^{\prime},m^{\prime\prime}\) etc. anderweitig bekannt ist: Fehlt diese genaue Kenntnis, so scheint es wenigstens am sichersten\footnote{Wir verstehen nämlich die Kenntnis der Größen \(\mu^{\prime},\mu^{\prime\prime}\) etc. nur in dem Fall als erreichbar, in dem nach der Natur der Sache die Fehler \(x,x^{\prime},x^{\prime\prime}\) etc., die den Zahlen \(1,\mu^{\prime},\mu^{\prime\prime}\) etc. proportional sind, als gleich wahrscheinlich anzusehen sind, oder vielmehr, in dem
\[
\varphi x=\mu^{\prime}\varphi^{\prime}(\mu^{\prime}x)=\mu^{\prime\prime}\varphi^{\prime\prime}(\mu^{\prime\prime}x)\text{ etc.}
\]
}, jene diesen proportional anzunehmen (s. Art. 11), woraus sich die Werte
\[
\alpha^{\prime}=\frac1{\mu^{\prime}\mu^{\prime}},\quad\alpha^{\prime\prime}=\frac1{\mu^{\prime\prime}\mu^{\prime\prime}}\text{ etc.}
\]
ergeben. Das heißt, die Koeffizienten \(\alpha^{\prime},\alpha^{\prime\prime}\) etc. sind den relativen Gewichten der Beobachtungen gleichzusetzen, zu denen die Fehler \(x^{\prime},x^{\prime\prime}\) etc. gehören, wobei das Gewicht der Beobachtung, zu der der Fehler \(x\) gehört, als Einheit genommen wird. Bezeichnet nun wie oben \(\sigma\) die Anzahl der vorgelegten Fehler, so erhalten wir den Mittelwert des Ausdrucks
\[
\frac{xx+\alpha^{\prime}x^{\prime}x^{\prime}+\alpha^{\prime\prime}x^{\prime\prime}x^{\prime\prime}+\text{etc.}}{\sigma}
\]
\(=mm\) und den zu befürchtenden mittleren Fehler, wenn wir einen zufällig bestimmten Wert dieses Ausdrucks als den wahren Wert von \(mm\) annehmen,
\[
\frac{\BareRoot{(n^4+\alpha^{\prime}\alpha^{\prime}n^{\prime}{}^4+\alpha^{\prime\prime}\alpha^{\prime\prime}n^{\prime\prime}{}^4+\text{etc.}-\sigma m^4)}}{\sigma}
\]
und folglich, wenn es tatsächlich erlaubt ist, die Größen \(n,n^{\prime},n^{\prime\prime}\) etc. den Größen \(m,m^{\prime},m^{\prime\prime}\) proportional anzunehmen,
\[
\mathord{\cdot}=\BareRoot{\frac{n^4-m^4}{\sigma}}
\]
Diese Formel ist mit derjenigen identisch, die wir oben für den Fall von Beobachtungen derselben Art gefunden haben.

\Article{17}
Ist der Wert einer Größe, die von einer anderen unbekannten Größe abhängt, durch eine Beobach\SourceLeaf{023}tung ohne absolute Genauigkeit bestimmt worden, so wird auch der daraus berechnete Wert der Unbekannten einem Fehler unterliegen; bei dieser Bestimmung bleibt aber nichts der Willkür überlassen. Sind dagegen \textit{mehrere} Größen, die von derselben Unbekannten abhängen, durch nicht absolut genaue Beobachtungen bekannt geworden, so können wir den Wert der Unbekannten entweder aus jeder einzelnen dieser Beobachtungen oder aus einer Kombination mehrerer Beobachtungen ermitteln, was auf unendlich viele verschiedene Arten möglich ist. Obwohl der so erhaltene Wert der Unbekannten immer einem Fehler unterworfen bleibt, ist doch bei der einen Kombination ein größerer, bei der anderen ein kleinerer Fehler zu befürchten. Ebenso verhält es sich, wenn mehrere Größen beobachtet worden sind, die zugleich von mehreren Unbekannten abhängen: Je nachdem, ob die Anzahl der Beobachtungen der Anzahl der Unbekannten gleich, kleiner oder größer ist, wird die Aufgabe bestimmt, unbestimmt oder mehr als bestimmt sein (wenigstens im Allgemeinen gesprochen); im dritten Fall lassen sich die Beobachtungen auf unendlich viele verschiedene Arten zur Bestimmung der Unbekannten kombinieren. Aus einer solchen Vielfalt von Kombinationen die zweckmäßigsten auszuwählen, das heißt diejenigen, die Werte der Unbekannten mit den kleinsten Fehlern liefern, ist gewiss die bei Weitem wichtigste Aufgabe bei der Anwendung der Mathematik auf die Naturphilosophie.

In der Theoria motus corporum coelestium haben wir gezeigt, wie die \textit{wahrscheinlichsten} Werte der Unbekannten zu ermitteln sind, wenn das Gesetz der Wahrscheinlichkeit der Beobachtungsfehler bekannt ist. Da dieses Gesetz seiner Natur nach in fast allen Fällen hypothetisch bleibt, haben wir jene Theorie auf das plausibelste Gesetz angewandt, bei dem die Wahrscheinlichkeit des Fehlers \(x\) der Exponentialgröße \(e^{-hhxx}\) proportional angenommen wird. Daraus ist die Methode hervorgegangen, die wir schon lange bei Rechnungen, besonders astronomischen, und jetzt auch die meisten Rechner unter dem Namen der Methode der kleinsten Quadrate verwenden.

Später hat der berühmte \textsc{Laplace} die Sache auf andere Weise angegriffen und gezeigt, dass dasselbe Prinzip noch immer allen anderen vorzuziehen ist, welches auch das Gesetz der Wahrscheinlichkeit der Fehler sei, sofern nur die Anzahl der Beobachtungen sehr groß ist. Bei einer mäßigen Anzahl von Beobachtungen blieb die Sache aber unberührt, sodass, wenn unser hypothetisches Gesetz verworfen wird, die Methode der kleinsten Quadrate nur deshalb vor anderen zu empfehlen ist, weil sie sich besonders für eine zweckmäßige Gestaltung der Rechnungen eignet.

Wir hoffen daher, dass es den Geometern willkommen sein wird, wenn wir bei dieser neuen Behandlung des Gegenstands zeigen, dass die Methode der kleinsten Quadrate die beste aller Kombinationen liefert. Und zwar nicht näherungsweise, sondern absolut, welches auch das Gesetz der Wahrscheinlichkeit der Fehler und welches die Anzahl der Beobachtungen sei, sofern wir nur den Begriff des \SourceLeaf{024}mittleren Fehlers nicht nach der Auffassung des berühmten \textsc{Laplace}, sondern so festlegen, wie wir es in Art. 5 und 6 getan haben.

Im Übrigen ist hier ausdrücklich vorauszuschicken, dass sich alle folgenden Untersuchungen nur auf unregelmäßige Fehler beziehen, die von einem konstanten Teil frei sind, da es zur vollkommenen Beobachtungskunst gehört, alle Ursachen konstanter Fehler mit größter Sorgfalt zu beseitigen. Welche Hilfsmittel der Rechner, der solche Beobachtungen zu behandeln unternimmt, bei denen ein begründeter Verdacht besteht, dass sie nicht frei von konstanten Fehlern sind, aus der Wahrscheinlichkeitsrechnung selbst schöpfen kann, behalten wir einer besonderen Untersuchung vor, die bei anderer Gelegenheit veröffentlicht werden soll.

\clearpage

\Article{18}
\textsc{Aufgabe.} \textit{Es bezeichne \(U\) eine gegebene Funktion der unbekannten Größen \(V,V^{\prime},V^{\prime\prime}\) etc.; gesucht ist der mittlere Fehler \(M\), der bei der Bestimmung des Wertes von \(U\) zu befürchten ist, wenn für \(V,V^{\prime},V^{\prime\prime}\) etc. nicht die wahren Werte, sondern diejenigen angenommen werden, die aus voneinander unabhängigen Beobachtungen hervorgehen, deren mittlere Fehler jeweils \(m,m^{\prime},m^{\prime\prime}\) etc. sind.}

\textit{Lösung.} Bezeichnen wir die Fehler in den beobachteten Werten von \(V,V^{\prime},V^{\prime\prime}\) etc. mit \(e,e^{\prime},e^{\prime\prime}\) etc., so lässt sich der daraus im Wert von \(U\) entstehende Fehler durch die lineare Funktion
\[
\lambda e+\lambda^{\prime}e^{\prime}+\lambda^{\prime\prime}e^{\prime\prime}+\text{etc.}=E
\]
ausdrücken, wobei \(\lambda,\lambda^{\prime},\lambda^{\prime\prime}\) etc. die Werte der Differentialquotienten \linebreak[4]\(\frac{\mathrm{d}U}{\mathrm{d}V},\frac{\mathrm{d}U}{\mathrm{d}V^{\prime}},\frac{\mathrm{d}U}{\mathrm{d}V^{\prime\prime}}\) etc. für die wahren Werte von \(V,V^{\prime},V^{\prime\prime}\) etc. sind, sofern die Beobachtungen genau genug sind, dass die Quadrate und Produkte der Fehler vernachlässigt werden dürfen. Da die Beobachtungsfehler als frei von konstanten Teilen vorausgesetzt werden, folgt hieraus zunächst, dass der Mittelwert von \(E\) \(=0\) ist. Ferner wird der im Wert von \(U\) zu befürchtende mittlere Fehler die Quadratwurzel aus dem Mittelwert von \(EE\) sein, oder \(MM\) wird der Mittelwert der Summe
\[
\begin{aligned}
\lambda\lambda ee+\lambda^{\prime}\lambda^{\prime}e^{\prime}e^{\prime}+\lambda^{\prime\prime}\lambda^{\prime\prime}e^{\prime\prime}e^{\prime\prime}+\text{etc.}{}\\
{}+2\lambda\lambda^{\prime}ee^{\prime}+2\lambda\lambda^{\prime\prime}ee^{\prime\prime}+2\lambda^{\prime}\lambda^{\prime\prime}e^{\prime}e^{\prime\prime}+\text{etc.}
\end{aligned}
\]
sein. Der Mittelwert von \(\lambda\lambda ee\) wird aber \(\lambda\lambda mm\), der Mittelwert von \(\lambda^{\prime}\lambda^{\prime}e^{\prime}e^{\prime}\) wird \(=\lambda^{\prime}\lambda^{\prime}m^{\prime}m^{\prime}\) etc.; schließlich werden die Mittelwerte der Produkte \(2\lambda\lambda^{\prime}ee^{\prime}\) etc. sämtlich \(=0\). Hieraus schließen wir also
\[
M=\BareRoot{(\lambda\lambda mm+\lambda^{\prime}\lambda^{\prime}m^{\prime}m^{\prime}+\lambda^{\prime\prime}\lambda^{\prime\prime}m^{\prime\prime}m^{\prime\prime}+\text{etc.})}
\]
\SourceLeaf{025}\par
Es empfiehlt sich, dieser Lösung einige Bemerkungen hinzuzufügen.

I. Soweit die Beobachtungsfehler als Größen erster Ordnung betrachtet und Größen höherer Ordnungen vernachlässigt werden, dürfen in unserer Formel für \(\lambda,\lambda^{\prime},\lambda^{\prime\prime}\) etc. auch diejenigen Werte der Quotienten \(\frac{\mathrm{d}U}{\mathrm{d}V}\) etc. angenommen werden, die sich aus den beobachteten Werten der Größen \(V,V^{\prime},V^{\prime\prime}\) etc. ergeben. Ist \(U\) eine lineare Funktion, so wird offensichtlich überhaupt kein Unterschied bestehen.

II. Wollen wir statt der mittleren Fehler der Beobachtungen lieber deren Gewichte einführen, so seien diese, nach einer beliebigen Einheit, jeweils \(p,p^{\prime},p^{\prime\prime}\) etc.; ferner sei \(P\) das Gewicht der Bestimmung des Wertes von \(U\) aus den beobachteten Werten der Größen \(V,V^{\prime},V^{\prime\prime}\) etc. So erhalten wir
\[
P=\frac{1}{\dfrac{\lambda\lambda}{p}+\dfrac{\lambda^{\prime}\lambda^{\prime}}{p^{\prime}}+\dfrac{\lambda^{\prime\prime}\lambda^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}}
\]

III. Ist \(T\) eine andere gegebene Funktion der Größen \(V,V^{\prime},V^{\prime\prime}\) etc. und gilt für deren wahre Werte
\[
\frac{\mathrm{d}T}{\mathrm{d}V}=\kappa,\quad\frac{\mathrm{d}T}{\mathrm{d}V^{\prime}}=\kappa^{\prime},\quad\frac{\mathrm{d}T}{\mathrm{d}V^{\prime\prime}}=\kappa^{\prime\prime}\text{ etc.}
\]
so wird der Fehler bei der Bestimmung des Wertes von \(T\) aus den beobachteten Werten von \(V,V^{\prime},V^{\prime\prime}\) etc. \(=\kappa e+\kappa^{\prime}e^{\prime}+\kappa^{\prime\prime}e^{\prime\prime}+\text{etc.},\ =E^{\prime}\) sein und der dabei zu befürchtende mittlere Fehler \(=\BareRoot{(\kappa\kappa mm+\kappa^{\prime}\kappa^{\prime}m^{\prime}m^{\prime}+\kappa^{\prime\prime}\kappa^{\prime\prime}m^{\prime\prime}m^{\prime\prime}+\text{etc.})}\). Die Fehler \(E,E^{\prime}\) werden aber offensichtlich nicht mehr voneinander unabhängig sein. Der betreffende Mittelwert ist der des Produkts \(EE^{\prime}\). Anders als der Mittelwert des Produkts \(ee^{\prime}\) wird er nicht \(=0\), sondern \(=\kappa\lambda mm+\kappa^{\prime}\lambda^{\prime}m^{\prime}m^{\prime}+\kappa^{\prime\prime}\lambda^{\prime\prime}m^{\prime\prime}m^{\prime\prime}+\text{etc.}\) sein.

IV. Unsere Aufgabe lässt sich auch auf den Fall ausdehnen, in dem die Werte der Größen \(V,V^{\prime},V^{\prime\prime}\) etc. nicht unmittelbar durch Beobachtungen gefunden, sondern auf beliebige Weise aus Kombinationen von Beobachtungen abgeleitet werden, sofern nur die einzelnen Bestimmungen voneinander unabhängig sind, das heißt auf verschiedenen Beobachtungen beruhen: Wenn diese Bedingung nicht erfüllt ist, wäre die Formel für \(M\) fehlerhaft. Wäre zum Beispiel die eine oder andere Beobachtung, die zur Bestimmung des Wertes von \(V\) gedient hat, auch zur Bestimmung des Wertes von \(V^{\prime}\) verwendet worden, so wären die Fehler \(e\) und \(e^{\prime}\) nicht mehr voneinander unabhängig und somit auch der Mittelwert des Produkts \(ee^{\prime}\) nicht \(=0\). Wird aber in einem solchen Fall der Zusammenhang der Größen \(V,V^{\prime}\) mit den einzelnen Beobachtungen, aus denen sie abgeleitet sind, gehörig berücksichtigt, so lässt sich der \SourceLeaf{026}Mittelwert des Produkts \(ee^{\prime}\) mithilfe von Bemerkung III. angeben und damit die Formel für \(M\) vervollständigen.

\Article{19}
Es seien \(V,V^{\prime},V^{\prime\prime}\) etc. Funktionen der Unbekannten \(x,y,z\) etc., die Anzahl der ersteren \(=\pi\), die Anzahl der Unbekannten \(=\rho\); wir nehmen an, dass durch unmittelbare oder mittelbare Beobachtungen die Werte der Funktionen als \(V=L,V^{\prime}=L^{\prime},V^{\prime\prime}=L^{\prime\prime}\) etc. gefunden worden sind, wobei diese Bestimmungen jedoch voneinander unabhängig waren. Ist \(\rho\) größer als \(\pi\), so ist die Ermittlung der Unbekannten offensichtlich eine unbestimmte Aufgabe; der nächste Fall liegt vor, wenn \(\rho\) gleich \(\pi\) ist. Jede der Unbekannten \(x,y,z\) etc. kann auf die Form einer Funktion von \(V,V^{\prime},V^{\prime\prime}\) etc. gebracht oder als darauf gebracht gedacht werden, sodass sich ihre Werte aus den beobachteten Werten der letzteren finden lassen; zugleich kann mithilfe des vorigen Artikels die relative Genauigkeit angegeben werden, die jeder dieser Bestimmungen zukommt. Ist schließlich \(\rho\) kleiner als \(\pi\), so lässt sich jede der Unbekannten \(x,y,z\) etc. auf unendlich viele verschiedene Arten in die Form einer Funktion von \(V,V^{\prime},V^{\prime\prime}\) etc. bringen und ihr Wert somit auf unendlich viele verschiedene Arten ermitteln. Diese Bestimmungen müssten freilich genau übereinstimmen, wenn die Beobachtungen absolute Genauigkeit hätten; da dies nicht der Fall ist, werden verschiedene Verfahren verschiedene Werte liefern, und ebenso werden die aus verschiedenen Kombinationen gewonnenen Bestimmungen eine ungleiche Genauigkeit besitzen.

Wären im zweiten oder dritten Fall die Funktionen \(V,V^{\prime},V^{\prime\prime}\) etc. außerdem so beschaffen, dass \(\pi-\rho+1\) von ihnen oder mehr als Funktionen der übrigen angesehen werden könnten, so wäre die Aufgabe in Bezug auf die letzteren Funktionen noch immer mehr als bestimmt, in Bezug auf die Unbekannten \(x,y,z\) etc. dagegen unbestimmt; deren Werte ließen sich nämlich selbst dann nicht bestimmen, wenn die Werte der Funktionen \(V,V^{\prime},V^{\prime\prime}\) etc. absolut genau gegeben wären: Diesen Fall schließen wir aber von unserer Untersuchung aus.

Sind \(V,V^{\prime},V^{\prime\prime}\) etc. an sich keine \textit{linearen} Funktionen ihrer Unbestimmten, so wird dies erreicht, wenn anstelle der ursprünglichen Unbekannten ihre Differenzen von Näherungswerten eingeführt werden. Diese dürfen als anderweitig bekannt angenommen werden. Die bei den Bestimmungen \(V=L,V^{\prime}=L^{\prime},V^{\prime\prime}=L^{\prime\prime}\) etc. zu befürchtenden mittleren Fehler bezeichnen wir jeweils mit \(m,m^{\prime},m^{\prime\prime}\) etc., die Gewichte der Bestimmungen mit \(p,p^{\prime},p^{\prime\prime}\) etc., sodass \(pmm=p^{\prime}m^{\prime}m^{\prime}=p^{\prime\prime}m^{\prime\prime}m^{\prime\prime}\) etc. gilt. Wir setzen das Verhältnis der mittleren Fehler zueinander als bekannt voraus, sodass die Gewichte, von denen eines nach Belieben angenommen werden kann, bekannt sind. Schließlich setzen wir
\SourceLeaf{027}
\[
\begin{aligned}
(V-L)\BareRoot{p}&=v,\quad(V^{\prime}-L^{\prime})\BareRoot{p^{\prime}}=v^{\prime},\\
(V^{\prime\prime}-L^{\prime\prime})\BareRoot{p^{\prime\prime}}&=v^{\prime\prime}\text{ etc.}
\end{aligned}
\]
Die Sache verhält sich daher offensichtlich so, als hätten unmittelbare Beobachtungen gleicher Genauigkeit, nämlich mit dem mittleren Fehler \(=m\BareRoot{p}=m^{\prime}\BareRoot{p^{\prime}}=m^{\prime\prime}\BareRoot{p^{\prime\prime}}\) etc. oder mit dem zugeteilten Gewicht \(=1\), die Werte
\[
v=0,\quad v^{\prime}=0,\quad v^{\prime\prime}=0\text{ etc.}
\]
geliefert.

\clearpage

\Article{20}
\textsc{Aufgabe.} \textit{Es bezeichnen \(v,v^{\prime},v^{\prime\prime}\) etc. die folgenden linearen Funktionen der Unbestimmten \(x,y,z\) etc.}
\[
\left.\begin{aligned}
v&=ax+by+cz+\text{etc.}+l\\
v^{\prime}&=a^{\prime}x+b^{\prime}y+c^{\prime}z+\text{etc.}+l^{\prime}\\
v^{\prime\prime}&=a^{\prime\prime}x+b^{\prime\prime}y+c^{\prime\prime}z+\text{etc.}+l^{\prime\prime}\text{ etc.}
\end{aligned}\right\}\quad\text{(I)}
\]
\textit{Aus allen Systemen von Koeffizienten \(\kappa,\kappa^{\prime},\kappa^{\prime\prime}\) etc., für die identisch}
\[
\kappa v+\kappa^{\prime}v^{\prime}+\kappa^{\prime\prime}v^{\prime\prime}+\text{etc.}=x-k
\]
\textit{gilt, wobei \(k\) eine bestimmte, das heißt von \(x,y,z\) etc. unabhängige Größe ist, ist dasjenige zu ermitteln, für das \(\kappa\kappa+\kappa^{\prime}\kappa^{\prime}+\kappa^{\prime\prime}\kappa^{\prime\prime}+\text{etc.}\) den kleinsten Wert annimmt.}

\textit{Lösung.} Setzen wir
\[
\left.\begin{aligned}
av+a^{\prime}v^{\prime}+a^{\prime\prime}v^{\prime\prime}+\text{etc.}&=\xi\\
bv+b^{\prime}v^{\prime}+b^{\prime\prime}v^{\prime\prime}+\text{etc.}&=\eta\\
cv+c^{\prime}v^{\prime}+c^{\prime\prime}v^{\prime\prime}+\text{etc.}&=\zeta
\end{aligned}\right\}\quad\text{(II)}
\]
etc.: Dann sind auch \(\xi,\eta,\zeta\) etc. lineare Funktionen von \(x,y,z\) etc., nämlich
\[
\left.\begin{aligned}
\xi&=x\Sigma aa+y\Sigma ab+z\Sigma ac+\text{etc.}+\Sigma al\\
\eta&=x\Sigma ab+y\Sigma bb+z\Sigma bc+\text{etc.}+\Sigma bl\\
\zeta&=x\Sigma ac+y\Sigma bc+z\Sigma cc+\text{etc.}+\Sigma cl\text{ etc.}
\end{aligned}\right\}\quad\text{(III)}
\]
(wobei \(\Sigma aa\) die Summe \(aa+a^{\prime}a^{\prime}+a^{\prime\prime}a^{\prime\prime}+\text{etc.}\) bezeichnet und Entsprechendes für die übrigen gilt), und die Anzahl von \(\xi,\eta,\zeta\) etc. ist der Anzahl der Unbestimmten \(x,y,z\) etc. gleich, nämlich \(=\rho\). Durch Elimination lässt sich daher eine Gleichung der folgenden Art gewinnen\footnote{Warum wir gerade diese Zeichen zur Bezeichnung der aus einer solchen Elimination hervorgehenden Koeffizienten gewählt haben, wird unten klar werden.}
\SourceLeaf{028}
\[
x=A+[\alpha\alpha]\xi+[\alpha\beta]\eta+[\alpha\gamma]\zeta+\text{etc.}
\]
in der eine identische Gleichung entstehen muss, wenn für \(\xi,\eta,\zeta\) etc. ihre Werte aus III eingesetzt werden. Setzen wir also
\[
\left.\begin{aligned}
a[\alpha\alpha]+b[\alpha\beta]+c[\alpha\gamma]+\text{etc.}&=\alpha\\
a^{\prime}[\alpha\alpha]+b^{\prime}[\alpha\beta]+c^{\prime}[\alpha\gamma]+\text{etc.}&=\alpha^{\prime}\\
a^{\prime\prime}[\alpha\alpha]+b^{\prime\prime}[\alpha\beta]+c^{\prime\prime}[\alpha\gamma]+\text{etc.}&=\alpha^{\prime\prime}\text{ etc.}
\end{aligned}\right\}\quad\text{(IV)}
\]
so gilt notwendig identisch
\[
\alpha v+\alpha^{\prime}v^{\prime}+\alpha^{\prime\prime}v^{\prime\prime}+\text{etc.}=x-A\quad\text{(V)}
\]
Diese Gleichung zeigt, dass zu den Systemen von Werten der Koeffizienten \(\kappa,\kappa^{\prime},\kappa^{\prime\prime}\) etc. gewiss auch \(\kappa=\alpha,\kappa^{\prime}=\alpha^{\prime},\kappa^{\prime\prime}=\alpha^{\prime\prime}\) etc. gehören und dass für jedes beliebige System identisch
\[
(\kappa-\alpha)v+(\kappa^{\prime}-\alpha^{\prime})v^{\prime}+(\kappa^{\prime\prime}-\alpha^{\prime\prime})v^{\prime\prime}+\text{etc.}=A-k
\]
gelten muss. Diese Gleichung schließt die folgenden ein
\[
\begin{aligned}
(\kappa-\alpha)a+(\kappa^{\prime}-\alpha^{\prime})a^{\prime}+(\kappa^{\prime\prime}-\alpha^{\prime\prime})a^{\prime\prime}+\text{etc.}&=0\\
(\kappa-\alpha)b+(\kappa^{\prime}-\alpha^{\prime})b^{\prime}+(\kappa^{\prime\prime}-\alpha^{\prime\prime})b^{\prime\prime}+\text{etc.}&=0\\
(\kappa-\alpha)c+(\kappa^{\prime}-\alpha^{\prime})c^{\prime}+(\kappa^{\prime\prime}-\alpha^{\prime\prime})c^{\prime\prime}+\text{etc.}&=0\text{ etc.}
\end{aligned}
\]
Multiplizieren wir diese Gleichungen jeweils mit \([\alpha\alpha],[\alpha\beta],[\alpha\gamma]\) etc. und addieren, so erhalten wir wegen (IV)
\[
(\kappa-\alpha)\alpha+(\kappa^{\prime}-\alpha^{\prime})\alpha^{\prime}+(\kappa^{\prime\prime}-\alpha^{\prime\prime})\alpha^{\prime\prime}+\text{etc.}=0
\]
oder, was dasselbe ist,
\[
\begin{aligned}
&\kappa\kappa+\kappa^{\prime}\kappa^{\prime}+\kappa^{\prime\prime}\kappa^{\prime\prime}+\text{etc.}\\
&=\alpha\alpha+\alpha^{\prime}\alpha^{\prime}+\alpha^{\prime\prime}\alpha^{\prime\prime}+\text{etc.}{}\\
&\quad+(\kappa-\alpha)^2+(\kappa^{\prime}-\alpha^{\prime})^2+(\kappa^{\prime\prime}-\alpha^{\prime\prime})^2+\text{etc.}
\end{aligned}
\]
woraus ersichtlich ist, dass die Summe \(\kappa\kappa+\kappa^{\prime}\kappa^{\prime}+\kappa^{\prime\prime}\kappa^{\prime\prime}+\text{etc.}\) ihren kleinsten Wert annimmt, wenn \(\kappa=\alpha,\kappa^{\prime}=\alpha^{\prime},\kappa^{\prime\prime}=\alpha^{\prime\prime}\) etc. gesetzt wird. Q.~E.~I.

Dieser kleinste Wert selbst lässt sich im Übrigen auf folgende Weise ermitteln. Aus Gleichung (V) folgt
\SourceLeaf{029}
\[
\begin{aligned}
\alpha a+\alpha^{\prime}a^{\prime}+\alpha^{\prime\prime}a^{\prime\prime}+\text{etc.}&=1\\
\alpha b+\alpha^{\prime}b^{\prime}+\alpha^{\prime\prime}b^{\prime\prime}+\text{etc.}&=0\\
\alpha c+\alpha^{\prime}c^{\prime}+\alpha^{\prime\prime}c^{\prime\prime}+\text{etc.}&=0\text{ etc.}
\end{aligned}
\]
Multiplizieren wir diese Gleichungen jeweils mit \([\alpha\alpha],[\alpha\beta],[\alpha\gamma]\) etc. und addieren, so erhalten wir mithilfe der Gleichungen (IV) unmittelbar
\[
\alpha\alpha+\alpha^{\prime}\alpha^{\prime}+\alpha^{\prime\prime}\alpha^{\prime\prime}+\text{etc.}=[\alpha\alpha]
\]

\clearpage

\Article{21}
Haben die Beobachtungen die (näherungsweise richtigen) Gleichungen \(v=0,v^{\prime}=0,v^{\prime\prime}=0\) etc. geliefert, so ist zur Herleitung des Wertes der Unbekannten \(x\) aus ihnen eine Kombination dieser Gleichungen von der Form
\[
\kappa v+\kappa^{\prime}v^{\prime}+\kappa^{\prime\prime}v^{\prime\prime}+\text{etc.}=0
\]
zu verwenden, die \(x\) den Koeffizienten \(1\) gibt und die übrigen Unbekannten \(y,z\) etc. eliminiert; nach Art. 18 ist dieser Bestimmung das Gewicht
\[
=\frac1{\kappa\kappa+\kappa^{\prime}\kappa^{\prime}+\kappa^{\prime\prime}\kappa^{\prime\prime}+\text{etc.}}
\]
zuzuweisen. Aus dem vorigen Artikel folgt daher, dass die geeignetste Bestimmung diejenige sein wird, bei der \(\kappa=\alpha,\kappa^{\prime}=\alpha^{\prime},\kappa^{\prime\prime}=\alpha^{\prime\prime}\) etc. gesetzt wird. Auf diese Weise erhält \(x\) den Wert \(A\), und offensichtlich lässt sich derselbe Wert auch (ohne Kenntnis der Multiplikatoren \(\alpha,\alpha^{\prime},\alpha^{\prime\prime}\) etc.) unmittelbar durch Elimination aus den Gleichungen \(\xi=0,\eta=0,\zeta=0\) etc. herleiten. Das dieser Bestimmung zuzuweisende Gewicht wird \(=\frac1{[\alpha\alpha]}\) sein oder der dabei zu befürchtende mittlere Fehler
\[
=m\BareRoot{p[\alpha\alpha]}=m^{\prime}\BareRoot{p^{\prime}[\alpha\alpha]}=m^{\prime\prime}\BareRoot{p^{\prime\prime}[\alpha\alpha]}\text{ etc.}
\]

Ganz ebenso wird die geeignetste Bestimmung der übrigen Unbekannten \(y,z\) etc. ihnen dieselben Werte geben, die durch Elimination aus denselben Gleichungen \(\xi=0,\eta=0,\zeta=0\) etc. hervorgehen.

Bezeichnen wir die unbestimmte Summe \(vv+v^{\prime}v^{\prime}+v^{\prime\prime}v^{\prime\prime}\text{ etc.}\) oder, was dasselbe ist, diese Summe
\[
p(V-L)^2+p^{\prime}(V^{\prime}-L^{\prime})^2+p^{\prime\prime}(V^{\prime\prime}-L^{\prime\prime})^2+\text{etc.}
\]
\SourceLeaf{030}mit \(\Omega\), so sind offenbar \(2\xi,2\eta,2\zeta\) etc. die partiellen Differentialquotienten der Funktion \(\Omega\), nämlich
\[
2\xi=\frac{\mathrm{d}\Omega}{\mathrm{d}x},\quad2\eta=\frac{\mathrm{d}\Omega}{\mathrm{d}y},\quad2\zeta=\frac{\mathrm{d}\Omega}{\mathrm{d}z}\text{ etc.}
\]
Die aus der geeignetsten Kombination der Beobachtungen hervorgehenden Werte der Unbekannten, die wir zweckmäßig die \textit{plausibelsten Werte} nennen können, werden daher mit denjenigen identisch sein, bei denen \(\Omega\) seinen kleinsten Wert erhält. Nun drückt \(V-L\) unbestimmt die Differenz zwischen dem berechneten und dem beobachteten Wert aus. Die plausibelsten Werte der Unbekannten werden also diejenigen sein, welche die Summe der mit den Beobachtungsgewichten multiplizierten Quadrate der Differenzen zwischen den beobachteten und berechneten Werten der Größen \(V,V^{\prime},V^{\prime\prime}\) etc. zum Minimum machen. Diesen Grundsatz hatten wir in der \textit{Theoria Motus Corporum Coelestium} auf einem ganz anderen Weg begründet. Soll außerdem die relative Genauigkeit der einzelnen Bestimmungen angegeben werden, so müssen durch unbestimmte Elimination aus den Gleichungen (III) die Unbekannten \(x,y,z\) etc. selbst in folgender Form dargestellt werden:
\[
\left.\begin{aligned}
x&=A+[\alpha\alpha]\xi+[\alpha\beta]\eta+[\alpha\gamma]\zeta+\text{etc.}\\
y&=B+[\beta\alpha]\xi+[\beta\beta]\eta+[\beta\gamma]\zeta+\text{etc.}\\
z&=C+[\gamma\alpha]\xi+[\gamma\beta]\eta+[\gamma\gamma]\zeta+\text{etc.}
\end{aligned}\right\}\quad\text{(VII)}
\]
\begin{center}etc.\end{center}
Auf diese Weise werden die plausibelsten Werte der Unbekannten \(x,y,z\) etc. jeweils \(A,B,C\) etc. sein und die diesen Bestimmungen zuzuweisenden Gewichte \(\frac1{[\alpha\alpha]},\frac1{[\beta\beta]},\frac1{[\gamma\gamma]}\) etc. oder die dabei zu befürchtenden mittleren Fehler
\[
\begin{aligned}
\text{für }x\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,&m\BareRoot{p[\alpha\alpha]}=m^{\prime}\BareRoot{p^{\prime}[\alpha\alpha]}=m^{\prime\prime}\BareRoot{p^{\prime\prime}[\alpha\alpha]}\text{ etc.}\\
\text{für }y\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,&m\BareRoot{p[\beta\beta]}=m^{\prime}\BareRoot{p^{\prime}[\beta\beta]}=m^{\prime\prime}\BareRoot{p^{\prime\prime}[\beta\beta]}\text{ etc.}\\
\text{für }z\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,&m\BareRoot{p[\gamma\gamma]}=m^{\prime}\BareRoot{p^{\prime}[\gamma\gamma]}=m^{\prime\prime}\BareRoot{p^{\prime\prime}[\gamma\gamma]}\text{ etc.}
\end{aligned}
\]
\begin{center}etc.\end{center}
in Übereinstimmung mit dem, was wir in der \textit{Theoria Motus Corporum Coelestium} gelehrt haben.

\Article{22}
Es empfiehlt sich, den einfachsten und zugleich häufigsten Fall, bei dem nur eine Unbekannte vorhanden ist und \(V=x,V^{\prime}=x,V^{\prime\prime}=x\) etc. gilt, mit wenigen Worten gesondert zu behandeln. Es wird nämlich \(a=\BareRoot{p},a^{\prime}=\BareRoot{p^{\prime}},a^{\prime\prime}=\BareRoot{p^{\prime\prime}}\) etc., \(l=-L\BareRoot{p},l^{\prime}=-L^{\prime}\BareRoot{p^{\prime}},l^{\prime\prime}=-L^{\prime\prime}\BareRoot{p^{\prime\prime}}\) etc. sein und folglich
\SourceLeaf{031}
\[
\xi=(p+p^{\prime}+p^{\prime\prime}+\text{etc.})x-(pL+p^{\prime}L^{\prime}+p^{\prime\prime}L^{\prime\prime}+\text{etc.})
\]
Hieraus folgt weiter
\[
\begin{aligned}
\relax[\alpha\alpha]&=\frac1{p+p^{\prime}+p^{\prime\prime}+\text{etc.}}\\[6pt]
A&=\frac{pL+p^{\prime}L^{\prime}+p^{\prime\prime}L^{\prime\prime}+\text{etc.}}{p+p^{\prime}+p^{\prime\prime}+\text{etc.}}
\end{aligned}
\]
Ist also aus mehreren Beobachtungen von ungleicher Genauigkeit, deren Gewichte jeweils \(p,p^{\prime},p^{\prime\prime}\) etc. sind, der Wert derselben Größe aus der ersten \(=L\), aus der zweiten \(=L^{\prime}\), aus der dritten \(=L^{\prime\prime}\) etc. gefunden worden, so wird ihr plausibelster Wert
\[
=\frac{pL+p^{\prime}L^{\prime}+p^{\prime\prime}L^{\prime\prime}+\text{etc.}}{p+p^{\prime}+p^{\prime\prime}+\text{etc.}}
\]
sein und das Gewicht dieser Bestimmung \(=p+p^{\prime}+p^{\prime\prime}\text{ etc.}\) Haben alle Beobachtungen dieselbe Genauigkeit, so wird der plausibelste Wert
\[
=\frac{L+L^{\prime}+L^{\prime\prime}+\text{etc.}}{\pi}
\]
sein, also gleich dem arithmetischen Mittel der beobachteten Werte, und das Gewicht dieser Bestimmung \(=\pi\), wenn das Gewicht der Beobachtungen als Einheit angenommen wird.
\par\nobreak\medskip\centerline{\rule{.25\linewidth}{.3pt}}
\clearpage

\clearpage
\pdfbookmark[0]{Theorie der Kombination von Beobachtungen. Zweiter Teil}{de-theoria-posterior}\hypertarget{de-theoria-posterior}{}\zlabel{de-theoria-posterior}
\thispagestyle{empty}
\SourceLeaf{032}
\begin{center}
\vspace*{2em}
{\Large THEORIE\par}
\bigskip
{\Large\bfseries DER KOMBINATION VON BEOBACHTUNGEN\par}
\bigskip
{\large DIE DEN KLEINSTEN FEHLERN AUSGESETZT IST\par}
\bigskip
{\large\textsc{Zweiter Teil}\par}
\bigskip
VON\par
\bigskip
{\large CARL FRIEDRICH GAUSS\par}
\bigskip
{\small DER KÖNIGLICHEN GESELLSCHAFT DER WISSENSCHAFTEN IM JAHR 1823, AM 2. FEBRUAR VORGELEGT.\par}
\bigskip
\rule{.22\linewidth}{.3pt}\par
\bigskip
Commentationes societatis regiae scientiarum Gottingensis recentiores.
\mbox{Vol.~\textsc{v}.}
\par\medskip
Göttingen MDCCCXXIII.
\par\bigskip
\rule{.22\linewidth}{.3pt}
\end{center}
\clearpage
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{de-theoria-posterior-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\SourceLeaf{034}
\begin{center}
{\large THEORIE\par}
\medskip
{\Large\bfseries DER KOMBINATION VON BEOBACHTUNGEN\par}
\medskip
{\large DIE DEN KLEINSTEN FEHLERN AUSGESETZT IST.\par}
\medskip
{\large\textsc{Zweiter Teil.}\par}
\medskip
\rule{.22\linewidth}{.3pt}
\end{center}
\Article{23}
Es bleiben noch mehrere Untersuchungen, durch welche die vorangehende Theorie sowohl erläutert als auch erweitert werden wird.

Vor allem müssen wir untersuchen, ob die Elimination, durch die die Unbestimmten \(x,y,z\) etc. durch \(\xi,\eta,\zeta\) etc. ausgedrückt werden sollen, immer möglich ist. Da die Anzahl der ersteren derjenigen der letzteren gleich ist, ist aus der Theorie der Elimination bei linearen Gleichungen Folgendes über diese Elimination bekannt. Sind \(\xi,\eta,\zeta\) etc. voneinander unabhängig, so wird sie gewiss möglich sein; andernfalls unmöglich. Nehmen wir vorübergehend an, dass \(\xi,\eta,\zeta\) etc. nicht voneinander unabhängig sind. Vielmehr bestehe zwischen ihnen eine Identität
\[
0=F\xi+G\eta+H\zeta+\text{etc.}+K
\]
Wir werden also
\[
\begin{aligned}
F\Sigma aa+G\Sigma ab+H\Sigma ac+\text{etc.}&=0\\
F\Sigma ab+G\Sigma bb+H\Sigma bc+\text{etc.}&=0\\
F\Sigma ac+G\Sigma bc+H\Sigma cc+\text{etc.}&=0
\end{aligned}
\]
etc. haben sowie
\[
F\Sigma al+G\Sigma bl+H\Sigma cl+\text{etc.}=-K
\]
\par\SourceLeaf{035}
Setzen wir ferner
\[
\left.\begin{aligned}
aF+bG+cH+\text{etc.}&=\theta\\
a^{\prime}F+b^{\prime}G+c^{\prime}H+\text{etc.}&=\theta^{\prime}\\
a^{\prime\prime}F+b^{\prime\prime}G+c^{\prime\prime}H+\text{etc.}&=\theta^{\prime\prime}
\end{aligned}\right\}\quad\text{(I)}
\]
etc., so ergibt sich
\[
\begin{aligned}
a\theta+a^{\prime}\theta^{\prime}+a^{\prime\prime}\theta^{\prime\prime}+\text{etc.}&=0\\
b\theta+b^{\prime}\theta^{\prime}+b^{\prime\prime}\theta^{\prime\prime}+\text{etc.}&=0\\
c\theta+c^{\prime}\theta^{\prime}+c^{\prime\prime}\theta^{\prime\prime}+\text{etc.}&=0
\end{aligned}
\]
etc. sowie
\[
l\theta+l^{\prime}\theta^{\prime}+l^{\prime\prime}\theta^{\prime\prime}+\text{etc.}=-K
\]
Multiplizieren wir also die Gleichungen (I) jeweils mit \(\theta,\theta^{\prime},\theta^{\prime\prime}\) etc. und addieren, so erhalten wir:
\[
0=\theta\theta+\theta^{\prime}\theta^{\prime}+\theta^{\prime\prime}\theta^{\prime\prime}+\text{etc.}
\]
Diese Gleichung kann offenbar nur bestehen, wenn zugleich \(\theta=0,\allowbreak\theta^{\prime}=0,\allowbreak\theta^{\prime\prime}=0\) etc. gilt. Hieraus schließen wir zunächst, dass notwendig \(K=0\) sein muss. Sodann zeigen die Gleichungen (I), dass die Funktionen \(v,v^{\prime},v^{\prime\prime}\) etc. so beschaffen sind, dass ihre Werte unverändert bleiben, wenn die Werte der Größen \(x,y,z\) etc. Zuwächse oder Abnahmen erhalten, die jeweils \(F,G,H\) etc. proportional sind; offenbar gilt dasselbe für die Funktionen \(V,V^{\prime},V^{\prime\prime}\) etc. Die Annahme kann also nur in einem Fall bestehen, in dem es selbst aus den genauen Werten der Größen \(V,V^{\prime},V^{\prime\prime}\) etc. unmöglich gewesen wäre, die Werte der Unbekannten \(x,y,z\) etc. zu bestimmen, also in dem die Aufgabe ihrer Natur nach unbestimmt gewesen wäre. Diesen Fall haben wir von unserer Untersuchung ausgeschlossen.
\Article{24}
Mit \(\beta,\beta^{\prime},\beta^{\prime\prime}\) etc. bezeichnen wir Multiplikatoren, die zur Unbestimmten \(y\) dieselbe Beziehung haben wie \(\alpha,\alpha^{\prime},\alpha^{\prime\prime}\) etc. zu \(x\); es sei nämlich
\[
\begin{aligned}
a[\beta\alpha]+b[\beta\beta]+c[\beta\gamma]+\text{etc.}&=\beta\\
a^{\prime}[\beta\alpha]+b^{\prime}[\beta\beta]+c^{\prime}[\beta\gamma]+\text{etc.}&=\beta^{\prime}\\
a^{\prime\prime}[\beta\alpha]+b^{\prime\prime}[\beta\beta]+c^{\prime\prime}[\beta\gamma]+\text{etc.}&=\beta^{\prime\prime}
\end{aligned}
\]
etc., sodass identisch gilt
\[
\beta v+\beta^{\prime}v^{\prime}+\beta^{\prime\prime}v^{\prime\prime}+\text{etc.}=y-B
\]
\par\SourceLeaf{036}
Ebenso seien \(\gamma,\gamma^{\prime},\gamma^{\prime\prime}\) etc. entsprechende Multiplikatoren bezüglich der Unbestimmten \(z\), nämlich
\[
\begin{aligned}
a[\gamma\alpha]+b[\gamma\beta]+c[\gamma\gamma]+\text{etc.}&=\gamma\\
a^{\prime}[\gamma\alpha]+b^{\prime}[\gamma\beta]+c^{\prime}[\gamma\gamma]+\text{etc.}&=\gamma^{\prime}\\
a^{\prime\prime}[\gamma\alpha]+b^{\prime\prime}[\gamma\beta]+c^{\prime\prime}[\gamma\gamma]+\text{etc.}&=\gamma^{\prime\prime}
\end{aligned}
\]
etc., sodass identisch
\[
\gamma v+\gamma^{\prime}v^{\prime}+\gamma^{\prime\prime}v^{\prime\prime}+\text{etc.}=z-C
\]
und so weiter gilt. \Needspace{16\baselineskip}Auf diese Weise werden wir, ebenso wie wir bereits in Art. 20
\[
\Sigma\alpha a=1,\quad\Sigma\alpha b=0,\quad\Sigma\alpha c=0,\quad\text{etc., sowie}\quad\Sigma\alpha l=-A
\]
gefunden hatten, auch
\[
\begin{aligned}
\Sigma\beta a&=0,\quad\Sigma\beta b=1,\quad\Sigma\beta c=0,\quad\text{etc., und}\quad\Sigma\beta l=-B\\
\Sigma\gamma a&=0,\quad\Sigma\gamma b=0,\quad\Sigma\gamma c=1,\quad\text{etc., und}\quad\Sigma\gamma l=-C
\end{aligned}
\]
und so weiter haben. Ebenso wie sich in Art. 20 \(\Sigma\alpha\alpha=[\alpha\alpha]\) ergab, wird ferner
\[
\Sigma\beta\beta=[\beta\beta],\quad\Sigma\gamma\gamma=[\gamma\gamma]\quad\text{etc.}
\]
sein. Multiplizieren wir nun die Werte von \(\alpha,\alpha^{\prime},\alpha^{\prime\prime}\) etc. (Art. 20. IV) jeweils mit \(\beta,\beta^{\prime},\beta^{\prime\prime}\) etc. und addieren, so erhalten wir
\[
\alpha\beta+\alpha^{\prime}\beta^{\prime}+\alpha^{\prime\prime}\beta^{\prime\prime}\quad\text{etc.}=[\alpha\beta],\quad\text{oder}\quad\Sigma\alpha\beta=[\alpha\beta]
\]
Multiplizieren wir dagegen die Werte von \(\beta,\beta^{\prime},\beta^{\prime\prime}\) etc. jeweils mit \(\alpha,\alpha^{\prime},\alpha^{\prime\prime}\) etc. und addieren, so ergibt sich ebenso
\[
\alpha\beta+\alpha^{\prime}\beta^{\prime}+\alpha^{\prime\prime}\beta^{\prime\prime}+\text{etc.}=[\beta\alpha],\quad\text{also}\quad[\alpha\beta]=[\beta\alpha]
\]
Ganz genauso ergibt sich
\[
[\alpha\gamma]=[\gamma\alpha]=\Sigma\alpha\gamma,\quad[\beta\gamma]=[\gamma\beta]=\Sigma\beta\gamma\quad\text{etc.}
\]
\clearpage

\Article{25}
Mit \(\lambda,\lambda^{\prime},\lambda^{\prime\prime}\) etc. bezeichnen wir ferner die Werte der Funktionen \(v,v^{\prime},v^{\prime\prime}\) etc., die sich ergeben, wenn für \(x,y,z\) etc. ihre plausibelsten Werte \(A,B,C\) etc. eingesetzt werden, nämlich
\SourceLeaf{037}
\[
\begin{aligned}
aA+bB+cC+\text{etc.}+l&=\lambda\\
a^{\prime}A+b^{\prime}B+c^{\prime}C+\text{etc.}+l^{\prime}&=\lambda^{\prime}\\
a^{\prime\prime}A+b^{\prime\prime}B+c^{\prime\prime}C+\text{etc.}+l^{\prime\prime}&=\lambda^{\prime\prime}
\end{aligned}
\]
etc.; setzen wir außerdem
\[
\lambda\lambda+\lambda^{\prime}\lambda^{\prime}+\lambda^{\prime\prime}\lambda^{\prime\prime}+\text{etc.}=M
\]
sodass \(M\) der Wert der Funktion \(\Omega\) ist, der den plausibelsten Werten der Unbestimmten entspricht, und somit nach dem, was wir in Art. 20 bewiesen haben, der kleinste Wert dieser Funktion. Dann wird \(a\lambda+a^{\prime}\lambda^{\prime}+a^{\prime\prime}\lambda^{\prime\prime}+\text{etc.}\) der Wert von \(\xi\) sein, der den Werten \(x=A,\allowbreak y=B,\allowbreak z=C\) etc. entspricht, und folglich \(=0\); wir haben also
\[
\Sigma a\lambda=0
\]
und ebenso gilt
\[
\begin{aligned}
&\Sigma b\lambda=0,\quad\Sigma c\lambda=0\quad\text{etc.;}\\
&\text{sowie}\quad\Sigma\alpha\lambda=0,\quad\Sigma\beta\lambda=0,\quad\Sigma\gamma\lambda=0\quad\text{etc.}
\end{aligned}
\]
Multiplizieren wir schließlich die Ausdrücke für \(\lambda,\lambda^{\prime},\lambda^{\prime\prime}\) etc. jeweils mit \(\lambda,\lambda^{\prime},\lambda^{\prime\prime}\) etc. und addieren, so erhalten wir \(l\lambda+l^{\prime}\lambda^{\prime}+l^{\prime\prime}\lambda^{\prime\prime}+\text{etc.}=\lambda\lambda+\lambda^{\prime}\lambda^{\prime}+\lambda^{\prime\prime}\lambda^{\prime\prime}+\text{etc.}\) oder
\[
\Sigma l\lambda=M
\]
\Article{26}
Setzen wir in der Gleichung \(v=ax+by+cz+\text{etc.}+l\) für \(x,y,z\) etc. die Ausdrücke VII aus Art. 21 ein und wenden die aus dem Vorangehenden offensichtlichen Reduktionen an, so ergibt sich
\[
v=\alpha\xi+\beta\eta+\gamma\zeta+\text{etc.}+\lambda
\]
und ebenso gilt identisch
\[
\begin{aligned}
v^{\prime}&=\alpha^{\prime}\xi+\beta^{\prime}\eta+\gamma^{\prime}\zeta+\text{etc.}+\lambda^{\prime}\\
v^{\prime\prime}&=\alpha^{\prime\prime}\xi+\beta^{\prime\prime}\eta+\gamma^{\prime\prime}\zeta+\text{etc.}+\lambda^{\prime\prime}
\end{aligned}
\]
etc. Multiplizieren wir entweder diese Gleichungen oder die Gleichungen I aus Art. 20 jeweils mit \(\lambda,\lambda^{\prime},\lambda^{\prime\prime}\) etc. und addieren, so finden wir die Identität
\[
\lambda v+\lambda^{\prime}v^{\prime}+\lambda^{\prime\prime}v^{\prime\prime}+\text{etc.}=M
\]
\clearpage

\SourceLeaf{038}
\Article{27}
Die Funktion \(\Omega\) lässt sich in unbestimmt vielen Formen darstellen, deren Entwicklung sich lohnen wird. Zunächst erhalten wir durch Quadrieren der Gleichungen I aus Art. 20 und Addieren unmittelbar
\[
\begin{aligned}
\Omega={}&xx\Sigma aa+yy\Sigma bb+zz\Sigma cc+\text{etc.}\\
&+2xy\Sigma ab+2xz\Sigma ac+2yz\Sigma bc+\text{etc.}\\
&+2x\Sigma al+2y\Sigma bl+2z\Sigma cl+\text{etc.}+\Sigma ll
\end{aligned}
\]
Dies ist die \textit{erste} Form.

Multiplizieren wir dieselben Gleichungen jeweils mit \(v,v^{\prime},v^{\prime\prime}\) etc. und addieren, so erhalten wir:
\[
\Omega=\xi x+\eta y+\zeta z+\text{etc.}+lv+l^{\prime}v^{\prime}+l^{\prime\prime}v^{\prime\prime}+\text{etc.}
\]
und daraus, wenn wir für \(v,v^{\prime},v^{\prime\prime}\) etc. die im vorigen Artikel angegebenen Ausdrücke einsetzen,
\[
\Omega=\xi x+\eta y+\zeta z+\text{etc.}-A\xi-B\eta-C\zeta-\text{etc.}+M
\]
oder
\[
\Omega=\xi(x-A)+\eta(y-B)+\zeta(z-C)+\text{etc.}+M
\]
Dies ist die \textit{zweite} Form.

Setzen wir in der zweiten Form für \(x-A,y-B,z-C\) etc. die Ausdrücke VII aus Art. 21 ein, so erhalten wir die \textit{dritte} Form:
\[
\begin{aligned}
\Omega={}&[\alpha\alpha]\xi\xi+[\beta\beta]\eta\eta+[\gamma\gamma]\zeta\zeta+\text{etc.}\\
&+2[\alpha\beta]\xi\eta+2[\alpha\gamma]\xi\zeta+2[\beta\gamma]\eta\zeta+\text{etc.}+M
\end{aligned}
\]
Diesen lässt sich die \textit{vierte} Form hinzufügen, die sich aus der dritten Form und den Formeln des vorigen Artikels von selbst ergibt:
\[
\Omega=(v-\lambda)^2+(v^{\prime}-\lambda^{\prime})^2+(v^{\prime\prime}-\lambda^{\prime\prime})^2+\text{etc.}+M,\quad\text{oder}
\]
\[
\Omega=M+\Sigma(v-\lambda)^2
\]
Diese Form führt uns die Bedingung für ein Minimum unmittelbar vor Augen.
\Article{28}
Es seien \(e,e^{\prime},e^{\prime\prime}\) etc. die Fehler in den Beobachtungen, die \(V=L,\allowbreak V^{\prime}=L^{\prime}\quad V^{\prime\prime}=L^{\prime\prime}\) etc. ergeben haben; die wahren Werte der Funktionen \(V,V^{\prime},V^{\prime\prime}\) etc. seien also jeweils \(L-e,L^{\prime}-e^{\prime},L^{\prime\prime}-e^{\prime\prime}\) etc. und folglich die wahren Werte von \(v,v^{\prime},v^{\prime\prime}\) etc. jeweils \(-e\BareRoot{p},\allowbreak-e^{\prime}\BareRoot{p^{\prime}},\allowbreak-e^{\prime\prime}\BareRoot{p^{\prime\prime}}\) etc. Der wahre Wert von \(x\) ist daher
\SourceLeaf{039}
\[
=A-\alpha e\BareRoot{p}-\alpha^{\prime}e^{\prime}\BareRoot{p^{\prime}}-\alpha^{\prime\prime}e^{\prime\prime}\BareRoot{p^{\prime\prime}}-\text{etc.}
\]
oder für den bei der besten Bestimmung des Wertes von \(x\) begangenen Fehler, den wir zweckmäßig mit \(Ex\) bezeichnen, ergibt sich
\[
=\alpha e\BareRoot{p}+\alpha^{\prime}e^{\prime}\BareRoot{p^{\prime}}+\alpha^{\prime\prime}e^{\prime\prime}\BareRoot{p^{\prime\prime}}+\text{etc.}
\]
Ebenso ist der bei der besten Bestimmung des Wertes von \(y\) begangene Fehler, den wir mit \(Ey\) bezeichnen werden,
\[
=\beta e\BareRoot{p}+\beta^{\prime}e^{\prime}\BareRoot{p^{\prime}}+\beta^{\prime\prime}e^{\prime\prime}\BareRoot{p^{\prime\prime}}+\text{etc.}
\]
Für den mittleren Wert des Quadrats \((Ex)^2\) ergibt sich
\[
=mmp(\alpha\alpha+\alpha^{\prime}\alpha^{\prime}+\alpha^{\prime\prime}\alpha^{\prime\prime}+\text{etc.})=mmp[\alpha\alpha]
\]
und für den mittleren Wert des Quadrats \((Ey)^2\) ergibt sich ebenso \(=mmp[\beta\beta]\) etc., wie wir bereits oben gezeigt haben. Nun können wir auch den mittleren Wert des \textit{Produkts} \(Ex.Ey\) angeben; dafür ergibt sich
\[
=mmp(\alpha\beta+\alpha^{\prime}\beta^{\prime}+\alpha^{\prime\prime}\beta^{\prime\prime}+\text{etc.})=mmp[\alpha\beta]
\]
Dies lässt sich auch in folgender übersichtlicher Form ausdrücken. Die mittleren Werte der Quadrate \((Ex)^2,(Ey)^2\) etc. sind jeweils gleich den Produkten aus \(\frac12mmp\) und den partiellen Ableitungen zweiter Ordnung
\[
\frac{dd\Omega}{d\xi^2},\quad\frac{dd\Omega}{d\eta^2}\quad\text{etc.}
\]
und der mittlere Wert eines Produkts wie \(Ex.Ey\) ist gleich dem Produkt aus \(\frac12mmp\) und der Ableitung \(\frac{dd\Omega}{d\xi.d\eta}\): sofern dabei \(\Omega\) als Funktion der Unbestimmten \(\xi,\eta,\zeta\) etc. betrachtet wird.
\clearpage

\Article{29}
Es bezeichne \(t\) eine gegebene lineare Funktion der Größen \(x,y,z\) etc.; es sei etwa
\[
t=fx+gy+hz+\text{etc.}+k
\]
Der Wert von \(t\), der sich aus den plausibelsten Werten von \(x,y,z\) etc. ergibt, ist dann \(=fA+gB+hC+\text{etc.}+k\); wir bezeichnen ihn mit \(K\). Wird dieser als wahrer Wert von \(t\) angenommen, so entsteht ein Fehler, für den sich
\SourceLeaf{040}
\[
=fEx+gEy+hEz+\text{etc.}
\]
ergibt und den wir mit \(Et\) bezeichnen. Offenbar ist der mittlere Wert dieses Fehlers \(=0\), oder der Fehler ist frei von einem konstanten Anteil. Der mittlere Wert des Quadrats \((Et)^2\) oder der mittlere Wert der Summe
\[
\begin{array}{llll}
ff(Ex)^2&+2fg\,Ex.Ey&+2fh\,Ex.Ez&+\text{etc.}\\
&+gg(Ey)^2&+2gh\,Ey.Ez&+\text{etc.}\\
&&+hh(Ez)^2&+\text{etc. etc.}
\end{array}
\]
ist aber nach dem im vorigen Artikel Dargelegten gleich dem Produkt aus \(mmp\) und der Summe
\[
\begin{array}{llll}
ff[\alpha\alpha]&+2fg[\alpha\beta]&+2fh[\alpha\gamma]&+\text{etc.}\\
&+gg[\beta\beta]&+2gh[\beta\gamma]&+\text{etc.}\\
&&+hh[\gamma\gamma]&+\text{etc. etc.}
\end{array}
\]
oder dem Produkt aus \(mmp\) und dem Wert der Funktion \(\Omega-M\), der sich durch die Einsetzungen
\[
\xi=f,\quad\eta=g,\quad\zeta=h\quad\text{etc.}
\]
ergibt. Bezeichnen wir also diesen bestimmten Wert der Funktion \(\Omega-M\) mit \(\omega\), so ist der zu befürchtende mittlere Fehler, solange wir an der Bestimmung \(t=K\) festhalten, \(=m\BareRoot{p\omega}\) oder das Gewicht dieser Bestimmung ist \(=\frac1\omega\).

Da identisch
\[
\Omega-M=(x-A)\xi+(y-B)\eta+(z-C)\zeta+\text{etc.}
\]
gilt, ist klar, dass \(\omega\) auch gleich dem bestimmten Wert des Ausdrucks
\[
(x-A)f+(y-B)g+(z-C)h+\text{etc.}
\]
oder dem bestimmten Wert von \(t-K\) ist, der sich ergibt, wenn den Unbestimmten \(x,y,z\) etc. diejenigen Werte zugewiesen werden, die den Werten \(\xi,\eta,\zeta\) etc. gleich \(f,g,h\) etc. entsprechen.

Schließlich bemerken wir: Wird \(t\) identisch als Funktion von \(\xi,\eta,\zeta\) etc. dargestellt, so ist sein konstanter Anteil notwendig \(=K\). Gilt also identisch
\[
t=F\xi+G\eta+H\zeta+\text{etc.}+K,\quad\text{so gilt}\quad\omega=fF+gG+hH+\text{etc.}
\]
\SourceLeaf{041}
\Article{30}
Die Funktion \(\Omega\) erreicht, wie wir oben gesehen haben, ihren \textit{absoluten Minimalwert} \(M\), wenn wir \(x=A,\allowbreak y=B,\allowbreak z=C\) etc. oder \(\xi=0,\allowbreak\eta=0,\allowbreak\zeta=0\) etc. setzen. Ist jedoch einer dieser Größen bereits ein \textit{anderer} Wert zugewiesen, z. B. \(x=A+\Delta\), so kann \(\Omega\) bei Veränderung der übrigen Größen einen \textit{relativen Minimalwert} erreichen, der sich offenbar mithilfe der Gleichungen
\[
x=A+\Delta,\quad\frac{d\Omega}{dy}=0,\quad\frac{d\Omega}{dz}=0\quad\text{etc.}
\]
ergibt. Es muss also \(\eta=0,\zeta=0\) etc. gelten, und aus der Beziehung ergibt sich folglich
\[
x=A+[\alpha\alpha]\xi+[\alpha\beta]\eta+[\alpha\gamma]\zeta+\text{etc.},\quad\xi=\frac{\Delta}{[\alpha\alpha]}
\]
Zugleich haben wir
\[
y=B+\frac{[\alpha\beta]\Delta}{[\alpha\alpha]},\quad z=C+\frac{[\alpha\gamma]\Delta}{[\alpha\alpha]}\quad\text{etc.}
\]
Der relative Minimalwert von \(\Omega\) ist dann \(=[\alpha\alpha]\xi\xi+M=M+\frac{\Delta\Delta}{[\alpha\alpha]}\). Umgekehrt schließen wir daraus: Darf der Wert von \(\Omega\) die vorgegebene Grenze \(M+\mu\mu\) nicht überschreiten, so muss der Wert von \(x\) notwendig zwischen den Grenzen \(A-\mu\BareRoot{[\alpha\alpha]}\) und \(A+\mu\BareRoot{[\alpha\alpha]}\) liegen. Es verdient Beachtung, dass \(\mu\BareRoot{[\alpha\alpha]}\) gleich dem zu befürchtenden mittleren Fehler im plausibelsten Wert von \(x\) ist, wenn wir \(\mu=m\BareRoot{p}\) setzen, d. h., wenn \(\mu\) gleich dem mittleren Fehler solcher Beobachtungen ist, denen das Gewicht \(=1\) zugewiesen wird.

Untersuchen wir allgemeiner den Minimalwert von \(\Omega\), der bei einem gegebenen Wert von \(t\) auftreten kann, wobei \(t\) wie im vorigen Artikel die lineare Funktion \(fx+gy+hz+\text{etc.}+k\) bezeichnet und ihr plausibelster Wert \(=K\) ist: Der vorgegebene Wert von \(t\) werde mit \(K+\kappa\) bezeichnet. Aus der Theorie der Maxima und Minima ist bekannt, dass die Lösung des Problems aus den Gleichungen
\[
\begin{aligned}
\frac{d\Omega}{dx}&=\theta\frac{dt}{dx}\\[3pt]
\frac{d\Omega}{dy}&=\theta\frac{dt}{dy}\\[3pt]
\frac{d\Omega}{dz}&=\theta\frac{dt}{dz}\quad\text{etc.}
\end{aligned}
\]
zu suchen ist, oder \(\xi=\theta f,\allowbreak\eta=\theta g,\allowbreak\zeta=\theta h\) etc., wobei \(\theta\) einen noch unbestimmten Multiplikator bezeichnet. Setzen wir daher wie im vorigen Artikel \textit{identisch}
\[
t=F\xi+G\eta+H\zeta+\text{etc.}+K
\]
so haben wir
\SourceLeaf{042}
\[
\begin{aligned}
K+\kappa&=\theta(fF+gG+hH+\text{etc.})+K,\quad\text{oder}\\[3pt]
\theta&=\frac{\kappa}{\omega}
\end{aligned}
\]
wobei \(\omega\) dieselbe Bedeutung wie im vorigen Artikel hat. Da ferner \(\Omega-M\) identisch eine homogene Funktion zweiten Grades der Unbestimmten \(\xi,\eta,\zeta\) etc. ist, ergibt sich von selbst, dass ihr Wert für \(\xi=\theta f,\allowbreak\eta=\theta g,\allowbreak\zeta=\theta h\) etc. zu \(=\theta\theta\omega\) wird und folglich der Minimalwert, den \(\Omega\) für \(t=K+\kappa\) erreichen kann, zu \(=M+\theta\theta\omega=M+\frac{\kappa\kappa}{\omega}\). Umgekehrt muss, wenn \(\Omega\) einen vorgegebenen Wert \(M+\mu\mu\) nicht überschreiten darf, der Wert von \(t\) notwendig zwischen den Grenzen \(K-\mu\BareRoot{\omega}\) und \(K+\mu\BareRoot{\omega}\) liegen; dabei ist \(\mu\BareRoot{\omega}\) gleich dem zu befürchtenden mittleren Fehler bei der plausibelsten Bestimmung von \(t\), wenn für \(\mu\) der mittlere Fehler der Beobachtungen genommen wird, denen das Gewicht \(=1\) zugewiesen wird.

\clearpage

\Article{31}
Ist die Anzahl der Größen \(x,y,z\) etc. etwas größer, so wird die numerische Bestimmung der Werte \(A,B,C\) etc. aus den Gleichungen \(\xi=0,\allowbreak\eta=0.\quad\zeta=0\) etc. durch gewöhnliche Elimination recht mühsam. Deshalb haben wir in Theoria Motus Corporum Coelestium, Art.\ 182, einen besonderen Algorithmus angegeben und in der \textit{Disquisitione de elementis ellipticis Palladis} (Comm. recent. Soc. Gotting Vol.\ I) ausführlich erläutert, durch den diese Arbeit so einfach wird, wie es die Sache erlaubt. Die Funktion \(\Omega\) ist nämlich in eine Form wie diese zu bringen:
\[
\frac{u^{0}u^{0}}{\mathfrak{A}^{0}}+\frac{u^{\prime}u^{\prime}}{\mathfrak{B}^{\prime}}+\frac{u^{\prime\prime}u^{\prime\prime}}{\mathfrak{C}^{\prime\prime}}+\frac{u^{\prime\prime\prime}u^{\prime\prime\prime}}{\mathfrak{D}^{\prime\prime\prime}}+\text{etc.}+M
\]
Hierbei sind die Divisoren \(\mathfrak{A}^{0},\mathfrak{B}^{\prime},\mathfrak{C}^{\prime\prime},\mathfrak{D}^{\prime\prime\prime}\) etc. bestimmte Größen, \(u^{0},u^{\prime},u^{\prime\prime},u^{\prime\prime\prime}\) etc. dagegen lineare Funktionen von \(x,y,z\) etc.; von diesen ist jedoch die zweite, \(u^{\prime}\), frei von \(x\), die dritte, \(u^{\prime\prime}\), frei von \(x\) und \(y\), die vierte, \(u^{\prime\prime\prime}\), frei von \(x,y\) und \(z\) und so fort, sodass die letzte, \(u^{(\pi-1)}\), nur die letzte der Unbestimmten \(x,y,z\) etc. enthält. Schließlich sind die Koeffizienten, mit denen \(x,y,z\) etc. in \(u^{0},u^{\prime},u^{\prime\prime}\) etc. jeweils multipliziert werden, jeweils gleich \(\mathfrak{A}^{0},\mathfrak{B}^{\prime},\mathfrak{C}^{\prime\prime}\) etc. Ist dies ausgeführt, so setzen wir \(u^{0}=0,\allowbreak u^{\prime}=0,\allowbreak u^{\prime\prime}=0,\allowbreak u^{\prime\prime\prime}=0\) etc.; daraus lassen sich die Werte der Unbekannten \(x,y,z\) etc. in umgekehrter Reihenfolge am bequemsten gewinnen. Es scheint nicht nötig, den Algorithmus selbst, durch den diese Umformung der Funktion \(\Omega\) ausgeführt wird, hier noch einmal zu wiederholen.

Die unbestimmte Elimination, mit deren Hilfe die Gewichte dieser Bestimmungen gefunden werden müssen, erfordert aber eine noch weit umfangreichere Rechnung. In der Ta\SourceLeaf{043}%
t lässt sich das Gewicht der Bestimmung der letzten Unbekannten (die allein in die letzte \(u^{(\pi-1)}\) eingeht) nach dem in Theoria Motus Corporum Coelestium Bewiesenen leicht als gleich dem letzten Glied in der Reihe der Divisoren \(\mathfrak{A}^{0},\mathfrak{B}^{\prime},\mathfrak{C}^{\prime\prime}\) etc. finden. Deshalb haben mehrere Rechner, um jene mühsame Elimination zu vermeiden, beim Fehlen anderer Hilfsmittel den Ausweg gewählt, den mehrfach erwähnten Algorithmus mit veränderter Reihenfolge der Größen \(x,y,z\) etc. zu wiederholen, sodass jede nacheinander die letzte Stelle einnahm. Wir hoffen daher, dass es den Geometern willkommen sein wird, wenn wir hier eine neue, aus einer tieferen Untersuchung des Gegenstands gewonnene Methode zur Berechnung der Gewichte der Bestimmungen darlegen, die nichts weiter zu wünschen übrig zu lassen scheint.

\Article{32}
Setzen wir also (I)
\[
\begin{array}{rclllll}
u^{0}&=&\mathfrak{A}^{0}x&+\mathfrak{B}^{0}y&+\mathfrak{C}^{0}z&+\text{etc.}&+\mathfrak{L}^{0}\\
u^{\prime}&=&&\mathfrak{B}^{\prime}y&+\mathfrak{C}^{\prime}z&+\text{etc.}&+\mathfrak{L}^{\prime}\\
u^{\prime\prime}&=&&&\mathfrak{C}^{\prime\prime}z&+\text{etc.}&+\mathfrak{L}^{\prime\prime}\\
\text{etc.}
\end{array}
\]
Daraus ergibt sich identisch
\[
\begin{aligned}
\tfrac12d\Omega&=\xi\,dx+\eta\,dy+\zeta\,dz+\text{etc.}\\[3pt]
&=\frac{u^{0}du^{0}}{\mathfrak{A}^{0}}+\frac{u^{\prime}du^{\prime}}{\mathfrak{B}^{\prime}}+\frac{u^{\prime\prime}du^{\prime\prime}}{\mathfrak{C}^{\prime\prime}}+\text{etc.}\\[3pt]
&=u^{0}\left(dx+\frac{\mathfrak{B}^{0}}{\mathfrak{A}^{0}}dy+\frac{\mathfrak{C}^{0}}{\mathfrak{A}^{0}}dz+\text{etc.}\right)\\
&\qquad+u^{\prime}\left(dy+\frac{\mathfrak{C}^{\prime}}{\mathfrak{B}^{\prime}}dz+\text{etc.}\right)+u^{\prime\prime}(dz+\text{etc.})+\text{etc.}
\end{aligned}
\]
woraus wir schließen (II)
\[
\begin{aligned}
\xi&=u^{0}\\
\eta&=\frac{\mathfrak{B}^{0}}{\mathfrak{A}^{0}}u^{0}+u^{\prime}\\
\zeta&=\frac{\mathfrak{C}^{0}}{\mathfrak{A}^{0}}u^{0}+\frac{\mathfrak{C}^{\prime}}{\mathfrak{B}^{\prime}}u^{\prime}+u^{\prime\prime}\\
&\text{etc.}
\end{aligned}
\]
Wir nehmen an, dass sich daraus die folgenden Formeln ableiten lassen (III)
\SourceLeaf{044}
\[
\begin{aligned}
u^{0}&=\xi\\
u^{\prime}&=A^{\prime}\xi+\eta\\
u^{\prime\prime}&=A^{\prime\prime}\xi+B^{\prime\prime}\eta+\zeta\\
&\text{etc.}
\end{aligned}
\]
Subtrahieren wir nun vom vollständigen Differential der Gleichung
\[
\Omega=\xi(x-A)+\eta(y-B)+\zeta(z-C)+\text{etc.}+M
\]
die Gleichung
\[
\tfrac12d\Omega=\xi\,dx+\eta\,dy+\zeta\,dz+\text{etc.}
\]
so folgt
\[
\tfrac12d\Omega=(x-A)d\xi+(y-B)d\eta+(z-C)d\zeta+\text{etc.}
\]
Dieser Ausdruck muss mit dem folgenden, aus III hervorgehenden identisch sein:
\[
\begin{aligned}
&\frac{u^{0}}{\mathfrak{A}^{0}}.d\xi+\frac{u^{\prime}}{\mathfrak{B}^{\prime}}(A^{\prime}d\xi+d\eta)\\
&\qquad+\frac{u^{\prime\prime}}{\mathfrak{C}^{\prime\prime}}(A^{\prime\prime}d\xi+B^{\prime\prime}d\eta+d\zeta)+\text{etc.}
\end{aligned}
\]
Daraus schließen wir (IV)
\[
\begin{array}{rcllll}
x&=&\dfrac{u^{0}}{\mathfrak{A}^{0}}&+A^{\prime}.\dfrac{u^{\prime}}{\mathfrak{B}^{\prime}}&+A^{\prime\prime}.\dfrac{u^{\prime\prime}}{\mathfrak{C}^{\prime\prime}}&+\text{etc.}+A\\[7pt]
y&=&&\dfrac{u^{\prime}}{\mathfrak{B}^{\prime}}&+B^{\prime\prime}.\dfrac{u^{\prime\prime}}{\mathfrak{C}^{\prime\prime}}&+\text{etc.}+B\\[7pt]
z&=&&&\dfrac{u^{\prime\prime}}{\mathfrak{C}^{\prime\prime}}&+\text{etc.}+C\\[4pt]
\text{etc.}
\end{array}
\]
Setzen wir in diesen Ausdrücken für \(u^{0},u^{\prime},u^{\prime\prime}\) etc. ihre aus III entnommenen Werte ein, so ist die unbestimmte Elimination vollendet. Insbesondere haben wir zur Bestimmung der Gewichte (V)
\[
\begin{aligned}
\relax[\alpha\alpha]&=\frac1{\mathfrak{A}^{0}}+\frac{A^{\prime}A^{\prime}}{\mathfrak{B}^{\prime}}+\frac{A^{\prime\prime}A^{\prime\prime}}{\mathfrak{C}^{\prime\prime}}+\frac{A^{\prime\prime\prime}A^{\prime\prime\prime}}{\mathfrak{D}^{\prime\prime\prime}}+\text{etc.}\\[4pt]
[\varbeta\varbeta]&=\phantom{\frac1{\mathfrak{A}^{0}}+{}}\frac1{\mathfrak{B}^{\prime}}+\frac{B^{\prime\prime}B^{\prime\prime}}{\mathfrak{C}^{\prime\prime}}+\frac{B^{\prime\prime\prime}B^{\prime\prime\prime}}{\mathfrak{D}^{\prime\prime\prime}}+\text{etc.}\\[4pt]
[\gamma\gamma]&=\phantom{\frac1{\mathfrak{A}^{0}}+\frac1{\mathfrak{B}^{\prime}}+{}}\frac1{\mathfrak{C}^{\prime\prime}}+\frac{C^{\prime\prime\prime}C^{\prime\prime\prime}}{\mathfrak{D}^{\prime\prime\prime}}+\text{etc.}\\
&\text{etc.}
\end{aligned}
\]
Die Einfachheit dieser Formeln lässt nichts zu wünschen übrig. Auch für die übrigen
\SourceLeaf{045}%
Koeffizienten \([\alpha\varbeta],[\alpha\gamma],[\varbeta\gamma]\) etc. ergeben sich ebenso einfache Formeln; da sie jedoch seltener gebraucht werden, verzichten wir darauf, sie hier anzugeben.

\clearpage

\Article{33}
Wegen der Bedeutung des Gegenstands und damit alles für die Rechnung bereitliegt, schien es angebracht, hier auch die expliziten Formeln zur Bestimmung der Koeffizienten \(A^{\prime},A^{\prime\prime},A^{\prime\prime\prime}\) etc., \(B^{\prime\prime},B^{\prime\prime\prime}\) etc. etc. anzugeben. Diese Rechnung lässt sich auf zwei Arten ausführen, da sowohl beim Einsetzen der aus III entnommenen Werte von \(u^{0},u^{\prime},u^{\prime\prime}\) etc. in II als auch beim Einsetzen der Werte von \(\xi,\eta,\zeta\) etc. aus II in III Identitäten entstehen müssen. Die erste Art liefert die folgenden Formelsysteme:
\[
\begin{aligned}
\frac{\mathfrak{B}^{0}}{\mathfrak{A}^{0}}+A^{\prime}&=0\\[4pt]
\frac{\mathfrak{C}^{0}}{\mathfrak{A}^{0}}+\frac{\mathfrak{C}^{\prime}}{\mathfrak{B}^{\prime}}.A^{\prime}+A^{\prime\prime}&=0\\[4pt]
\frac{\mathfrak{D}^{0}}{\mathfrak{A}^{0}}+\frac{\mathfrak{D}^{\prime}}{\mathfrak{B}^{\prime}}.A^{\prime}+\frac{\mathfrak{D}^{\prime\prime}}{\mathfrak{C}^{\prime\prime}}.A^{\prime\prime}+A^{\prime\prime\prime}&=0
\end{aligned}
\]
etc., woraus sich \(A^{\prime},A^{\prime\prime},A^{\prime\prime\prime}\) etc. ergeben.
\[
\begin{aligned}
\frac{\mathfrak{C}^{\prime}}{\mathfrak{B}^{\prime}}+B^{\prime\prime}&=0\\[4pt]
\frac{\mathfrak{D}^{\prime}}{\mathfrak{B}^{\prime}}+\frac{\mathfrak{D}^{\prime\prime}}{\mathfrak{C}^{\prime\prime}}.B^{\prime\prime}+B^{\prime\prime\prime}&=0
\end{aligned}
\]
etc., woraus sich \(B^{\prime\prime},B^{\prime\prime\prime}\) etc. ergeben.
\[
\frac{\mathfrak{D}^{\prime\prime}}{\mathfrak{C}^{\prime\prime}}+C^{\prime\prime\prime}=0
\]
etc., woraus sich \(C^{\prime\prime\prime}\) etc. ergeben. Und so fort.

Die andere Art liefert diese Formeln:
\[
\mathfrak{A}^{0}A^{\prime}+\mathfrak{B}^{0}=0
\]
woraus sich \(A^{\prime}\) ergibt.
\[
\begin{array}{rllll}
\mathfrak{A}^{0}A^{\prime\prime}&+\mathfrak{B}^{0}B^{\prime\prime}&+\mathfrak{C}^{0}&=0\\
&\mathfrak{B}^{\prime}B^{\prime\prime}&+\mathfrak{C}^{\prime}&=0
\end{array}
\]
woraus sich \(B^{\prime\prime}\) und \(A^{\prime\prime}\) ergeben.
\SourceLeaf{046}
\[
\begin{array}{rlllll}
\mathfrak{A}^{0}A^{\prime\prime\prime}&+\mathfrak{B}^{0}B^{\prime\prime\prime}&+\mathfrak{C}^{0}C^{\prime\prime\prime}&+\mathfrak{D}^{0}&=0\\
&\mathfrak{B}^{\prime}B^{\prime\prime\prime}&+\mathfrak{C}^{\prime}C^{\prime\prime\prime}&+\mathfrak{D}^{\prime}&=0\\
&&\mathfrak{C}^{\prime\prime}C^{\prime\prime\prime}&+\mathfrak{D}^{\prime\prime}&=0
\end{array}
\]
woraus sich \(C^{\prime\prime\prime},B^{\prime\prime\prime},A^{\prime\prime\prime}\) ergeben. Und so fort.

Beide Arten sind ungefähr gleich bequem, wenn die Gewichte der Bestimmungen sämtlicher Größen \(x,y,z\) etc. gesucht sind; werden dagegen nur eine oder zwei der Größen \([\alpha\alpha],\allowbreak[\varbeta\varbeta],\allowbreak[\gamma\gamma]\) etc. benötigt, so ist offenbar das erste System weit vorzuziehen.

Im Übrigen führt die Verbindung der Gleichungen I mit IV zu denselben Formeln und liefert außerdem zwei Rechnungen zur Ermittlung der plausibelsten Werte \(A,B,C\) etc. selbst, nämlich \textit{erstens}
\[
\begin{aligned}
A&=-\frac{\mathfrak{L}^{0}}{\mathfrak{A}^{0}}-A^{\prime}\frac{\mathfrak{L}^{\prime}}{\mathfrak{B}^{\prime}}-A^{\prime\prime}\frac{\mathfrak{L}^{\prime\prime}}{\mathfrak{C}^{\prime\prime}}-A^{\prime\prime\prime}\frac{\mathfrak{L}^{\prime\prime\prime}}{\mathfrak{D}^{\prime\prime\prime}}-\text{etc.}\\[4pt]
B&=-\frac{\mathfrak{L}^{\prime}}{\mathfrak{B}^{\prime}}-B^{\prime\prime}\frac{\mathfrak{L}^{\prime\prime}}{\mathfrak{C}^{\prime\prime}}-B^{\prime\prime\prime}\frac{\mathfrak{L}^{\prime\prime\prime}}{\mathfrak{D}^{\prime\prime\prime}}-\text{etc.}\\[4pt]
C&=-\frac{\mathfrak{L}^{\prime\prime}}{\mathfrak{C}^{\prime\prime}}-C^{\prime\prime\prime}\frac{\mathfrak{L}^{\prime\prime\prime}}{\mathfrak{D}^{\prime\prime\prime}}-\text{etc.}\\
&\text{etc.}
\end{aligned}
\]
Die andere Rechnung ist mit der gewöhnlichen identisch, bei der \(u^{0}=0,\allowbreak u^{\prime}=0,\allowbreak u^{\prime\prime}=0\) etc. gesetzt wird.

\Article{34}
Was wir in Art.\ 32 dargelegt haben, sind nur Spezialfälle eines allgemeineren Satzes, der wie folgt lautet:

\textsc{Satz.} \textit{Es bezeichne \(t\) die folgende lineare Funktion der Unbestimmten \(x,y,z\) etc.}
\[
t=fx+gy+hz+\text{etc.}+k
\]
\textit{die bei ihrer Umformung in eine Funktion der Unbestimmten \(u^{0},u^{\prime},u^{\prime\prime}\) etc. übergeht in}
\[
t=k^{0}u^{0}+k^{\prime}u^{\prime}+k^{\prime\prime}u^{\prime\prime}+\text{etc.}+K
\]
\textit{Dann ist \(K\) der plausibelste Wert von \(t\) und das Gewicht dieser Bestimmung ist}
\[
=\frac1{\mathfrak{A}^{0}k^{0}k^{0}+\mathfrak{B}^{\prime}k^{\prime}k^{\prime}+\mathfrak{C}^{\prime\prime}k^{\prime\prime}k^{\prime\prime}+\text{etc.}}
\]
\textit{Beweis.} Der erste Teil des Satzes ist klar, weil der plausibelste Wert von \(t\) den Werten \(u^{0}=0,\allowbreak u^{\prime}=0,\allowbreak u^{\prime\prime}=0\) etc. entsprechen muss. Zum Beweis des zwei\SourceLeaf{047}%
ten Teils bemerken wir: Wegen \(\tfrac12d\Omega=\xi\,dx+\eta\,dy+\zeta\,dz+\text{etc.}\) und \(dt=f\,dx+g\,dy+h\,dz+\text{etc.}\) gilt für \(\xi=f.\quad\eta=g,\allowbreak\zeta=h\) etc., unabhängig von den Werten der Differentiale \(dx,dy,dz\) etc.,
\[
d\Omega=2dt
\]
Daraus folgt für dieselben Werte \(\xi=f,\allowbreak\eta=g,\allowbreak\zeta=h\) etc.
\[
\begin{aligned}
&\frac{u^{0}}{\mathfrak{A}^{0}}du^{0}+\frac{u^{\prime}}{\mathfrak{B}^{\prime}}du^{\prime}+\frac{u^{\prime\prime}}{\mathfrak{C}^{\prime\prime}}.du^{\prime\prime}+\text{etc.}\\
&\qquad=k^{0}du^{0}+k^{\prime}du^{\prime}+k^{\prime\prime}du^{\prime\prime}+\text{etc.}
\end{aligned}
\]
Nun sieht man leicht, dass, wenn \(dx,dy,dz\) etc. voneinander unabhängig sind, auch \(du^{0},du^{\prime},du^{\prime\prime}\) etc. voneinander unabhängig sind; daraus schließen wir, dass für \(\xi=f,\allowbreak\eta=g,\allowbreak\zeta=h\) etc. gilt
\[
u^{0}=\mathfrak{A}^{0}k^{0},\quad u^{\prime}=\mathfrak{B}^{\prime}k^{\prime},\quad u^{\prime\prime}=\mathfrak{C}^{\prime\prime}k^{\prime\prime}\quad\text{etc.}
\]
Der denselben Werten entsprechende Wert von \(\Omega\) ist daher
\[
=\mathfrak{A}^{0}k^{0}k^{0}+\mathfrak{B}^{\prime}k^{\prime}k^{\prime}+\mathfrak{C}^{\prime\prime}k^{\prime\prime}k^{\prime\prime}+\text{etc.}+M
\]
woraus nach Art.\ 29 die Richtigkeit unseres Satzes unmittelbar folgt.

Wollen wir im Übrigen die Umformung der Funktion \(t\) unmittelbar, d.\ h. ohne Kenntnis der Einsetzungen IV aus Art.\ 32, ausführen, so stehen die Formeln
\[
\begin{aligned}
f&=\mathfrak{A}^{0}k^{0}\\
g&=\mathfrak{B}^{0}k^{0}+\mathfrak{B}^{\prime}k^{\prime}\\
h&=\mathfrak{C}^{0}k^{0}+\mathfrak{C}^{\prime}k^{\prime}+\mathfrak{C}^{\prime\prime}k^{\prime\prime}\quad\text{etc.,}
\end{aligned}
\]
zur Verfügung, aus denen die Koeffizienten \(k^{0},k^{\prime},k^{\prime\prime}\) etc. nacheinander bestimmt werden; schließlich haben wir
\[
K=k-\mathfrak{L}^{0}k^{0}-\mathfrak{L}^{\prime}k^{\prime}-\mathfrak{L}^{\prime\prime}k^{\prime\prime}-\text{etc.}
\]

\clearpage

\Article{35}
Das folgende Problem verdient eine gesonderte Behandlung, sowohl wegen seines praktischen Nutzens als auch wegen der Eleganz seiner Lösung.

\textit{Die Änderungen der plausibelsten Werte der Unbekannten ermitteln, die durch das Hinzufügen einer neuen Gleichung entstehen, sowie die Gewichte der neuen Bestimmungen.}

Wir behalten die zuvor verwendeten Bezeichnungen bei, sodass die ursprünglichen, auf das Gewicht \(=1\) reduzierten Gleichungen diese sind: \(v=0,\allowbreak v^{\prime}=0,\allowbreak v^{\prime\prime}=0\) etc.; für die unbestimmte Sum\SourceLeaf{048}%
me schreiben wir \(vv+v^{\prime}v^{\prime}+v^{\prime\prime}v^{\prime\prime}\quad\text{etc.}=\Omega\); ferner seien \(\xi,\eta,\zeta\) etc. die partiellen Differentialquotienten
\[
\frac{d\Omega}{2dx},\quad\frac{d\Omega}{2dy},\quad\frac{d\Omega}{2dz}\quad\text{etc.}
\]
und schließlich ergebe sich aus der unbestimmten Elimination
\[
\left.\begin{aligned}
x&=A+[\alpha\alpha]\xi+[\alpha\beta]\eta+[\alpha\gamma]\zeta+\text{etc.}\\
y&=B+[\alpha\beta]\xi+[\beta\beta]\eta+[\beta\gamma]\zeta+\text{etc.}\\
z&=C+[\alpha\gamma]\xi+[\beta\gamma]\eta+[\gamma\gamma]\zeta+\text{etc.}
\end{aligned}\right\}\ (\mathrm{I})
\]
Nehmen wir nun an, es komme eine neue Gleichung \(v^*=0\) hinzu (die näherungsweise richtig ist und das Gewicht \(=1\) hat), und untersuchen wir, wie stark sich dadurch sowohl die plausibelsten Werte der Unbekannten \(A,B,C\) etc. als auch die Koeffizienten \([\alpha\alpha],[\alpha\beta]\) etc. ändern.

Setzen wir \(\Omega+v^*v^*=\Omega^*,\allowbreak\frac{d\Omega^*}{2dx}=\xi^*,\allowbreak\frac{d\Omega^*}{2dy}=\eta^*,\allowbreak\frac{d\Omega^*}{2dz}=\zeta^*\) etc. und nehmen wir an, dass sich daraus durch Elimination ergibt
\[
x=A^*+[\alpha\alpha^*]\xi^*+[\alpha\beta^*]\eta^*+[\alpha\gamma^*]\zeta^*\quad\text{etc.}
\]
Schließlich sei
\[
v^*=fx+gy+hz+\text{etc.}+k
\]
sodass beim Einsetzen der Werte aus (I) für \(x,y,z\) etc. folgt
\[
v^*=F\xi+G\eta+H\zeta+\text{etc.}+K
\]
und setzen wir
\[
Ff+Gg+Hh+\text{etc.}=\omega
\]
Offenbar ist \(K\) der plausibelste Wert der Funktion \(v^*\), soweit er sich aus den ursprünglichen Gleichungen ergibt, ohne Rücksicht auf den Wert \(0\), den die zusätzliche Beobachtung geliefert hat, und \(\frac1\omega\) ist das Gewicht dieser Bestimmung.

Nun haben wir
\[
\xi^*=\xi+fv^*,\quad\eta^*=\eta+gv^*,\quad\zeta^*=\zeta+hv^*\quad\text{etc.}
\]
und daher
\[
\begin{aligned}
&F\xi^*+G\eta^*+H\zeta^*+\text{etc.}+K\\
&\qquad=v^*(1+Ff+Gg+Hh+\text{etc.})
\end{aligned}
\]
oder
\[
v^*=\frac{F\xi^*+G\eta^*+H\zeta^*+\text{etc.}+K}{1+\omega}
\]
\SourceLeaf{049}
\noindent Ebenso ergibt sich
\[
\begin{aligned}
x&=A+[\alpha\alpha]\xi^*+[\alpha\beta]\eta^*+[\alpha\gamma]\zeta^*+\text{etc.}\\
&\qquad-v^*(f[\alpha\alpha]+g[\alpha\beta]+h[\alpha\gamma]+\text{etc.})\\
&=A+[\alpha\alpha]\xi^*+[\alpha\beta]\eta^*+[\alpha\gamma]\zeta^*+\text{etc.}-Fv^*\\
&=A+[\alpha\alpha]\xi^*+[\alpha\beta]\eta^*+[\alpha\gamma]\zeta^*+\text{etc.}\\
&\qquad-\frac{F}{1+\omega}(F\xi^*+G\eta^*+H\zeta^*+\text{etc.}+K)
\end{aligned}
\]
Daraus schließen wir also
\[
A^*=A-\frac{FK}{1+\omega}
\]
was der plausibelste Wert von \(x\) aus \textit{allen} Beobachtungen ist;
\[
[\alpha\alpha^*]=[\alpha\alpha]-\frac{FF}{1+\omega}
\]
und das Gewicht dieser Bestimmung ist daher
\[
=\frac1{[\alpha\alpha]-\dfrac{FF}{1+\omega}}
\]
Auf ganz dieselbe Weise findet man als plausibelsten Wert von \(y\), der auf \textit{allen} Beobachtungen beruht,
\[
B^*=B-\frac{GK}{1+\omega}
\]
und als Gewicht dieser Bestimmung
\[
=\frac1{[\beta\beta]-\dfrac{GG}{1+\omega}}
\]
und so fort. Q.\ E.\ I.

Dieser Lösung seien einige Bemerkungen hinzugefügt.

I. Setzt man diese neuen Werte \(A^*,B^*,C^*\) etc. ein, so erhält die Funktion \(v^*\) den plausibelsten Wert
\[
K-\frac{K}{1+\omega}(Ff+Gg+Hh+\text{etc.})=\frac{K}{1+\omega}
\]
Da ferner unbestimmt gilt
\[
v^*=\frac{F}{1+\omega}.\xi^*+\frac{G}{1+\omega}.\eta^*+\frac{H}{1+\omega}.\zeta^*+\text{etc.}+\frac{K}{1+\omega}
\]
\SourceLeaf{050}%
ergibt sich das Gewicht dieser Bestimmung nach den Grundsätzen von Art.\ 29 als
\[
=\frac{1+\omega}{Ff+Gg+Hh+\text{etc.}}=\frac1\omega+1
\]
Dasselbe folgt unmittelbar aus der Anwendung der am Ende von Art.\ 21 angegebenen Regel: Das System der ursprünglichen Gleichungen hatte die Bestimmung \(v^*=K\) mit dem Gewicht \(=\frac1\omega\) geliefert; danach gab die neue Beobachtung eine andere, von jener unabhängige Bestimmung \(v^*=0\) mit dem Gewicht \(=1\); ihre Verbindung ergibt die Bestimmung \(v^*=\frac{K}{1+\omega}\) mit dem Gewicht \(=\frac1\omega+1\).

II. Da für \(x=A^*,\allowbreak y=B^*,\allowbreak z=C^*\) etc. auch \(\xi^*=0,\allowbreak\eta^*=0,\allowbreak\zeta^*=0\) etc. sein muss, folgt ferner für dieselben Werte
\[
\xi=-\frac{fK}{1+\omega},\quad\eta=-\frac{gK}{1+\omega},\quad\zeta=-\frac{hK}{1+\omega}\quad\text{etc.}
\]
und außerdem wegen der unbestimmt geltenden Gleichung
\(\Omega=\xi(x-A)+\eta(y-B)+\zeta(z-C)+\text{etc.}+M\),
\[
\begin{aligned}
\Omega&=\frac{KK}{(1+\omega)^2}(Ff+Gg+Hh+\text{etc.})+M\\
&=M+\frac{\omega KK}{(1+\omega)^2}
\end{aligned}
\]
schließlich wegen der unbestimmt geltenden Gleichung
\(\Omega^*=\Omega+v^*v^*\),
\[
\Omega^*=M+\frac{\omega KK}{(1+\omega)^2}+\frac{KK}{(1+\omega)^2}=M+\frac{KK}{1+\omega}
\]
III. Vergleichen wir dies mit dem in Art.\ 30 Gelehrten, so bemerken wir, dass die Funktion \(\Omega\) hier den kleinsten Wert annimmt, den sie für den bestimmten Wert der Funktion \(v^*=\frac{K}{1+\omega}\) annehmen kann.

\Article{36}
Für ein anderes, mit dem vorhergehenden verwandtes Problem, nämlich

\textit{Die Änderungen der plausibelsten Werte der Unbekannten untersuchen, die aus einer Änderung des Gewichts einer der ursprünglichen Beobachtungen entstehen, sowie die Gewichte der neuen Bestimmungen}

\noindent geben wir hier nur die Lösung an und lassen der Kürze wegen den Beweis weg, der sich nach dem Muster des vorhergehenden Artikels leicht durchführen lässt.

Nehmen wir an, erst nach Abschluss der Rechnung bemerke man, dass einer der Beobachtungen ein zu kleines oder zu großes Gewicht zugewiesen wurde; dass z.\ B. der ersten Beobachtung, die \(V=L\) ergab, anstelle des in der Rechnung verwendeten Gewichts \(p\) richtiger das Gewicht \(=p^*\) zuzuweisen ist. Dann braucht man nicht die ganze Rechnung zu wiederholen, sondern kann die Korrekturen bequemer mit den folgenden Formeln berechnen.

\SourceLeaf{051}%
Die korrigierten plausibelsten Werte der Unbekannten sind diese:
\[
\begin{aligned}
x&=A-\frac{(p^*-p)\alpha\lambda}{p+(p^*-p)(a\alpha+b\beta+c\gamma+\text{etc.})}\\[7pt]
y&=B-\frac{(p^*-p)\beta\lambda}{p+(p^*-p)(a\alpha+b\beta+c\gamma+\text{etc.})}\\[7pt]
z&=C-\frac{(p^*-p)\gamma\lambda}{p+(p^*-p)(a\alpha+b\beta+c\gamma+\text{etc.})}
\end{aligned}
\]
etc.; die Gewichte dieser Bestimmungen findet man, indem man die Einheit jeweils durch die folgenden Ausdrücke dividiert:
\[
\begin{aligned}
&[\alpha\alpha]-\frac{(p^*-p)\alpha\alpha}{p+(p^*-p)(a\alpha+b\beta+c\gamma+\text{etc.})}\\[7pt]
&[\beta\beta]-\frac{(p^*-p)\beta\beta}{p+(p^*-p)(a\alpha+b\beta+c\gamma+\text{etc.})}\\[7pt]
&[\gamma\gamma]-\frac{(p^*-p)\gamma\gamma}{p+(p^*-p)(a\alpha+b\beta+c\gamma+\text{etc.})}\quad\text{etc.}
\end{aligned}
\]
Diese Lösung umfasst zugleich den Fall, dass man nach Abschluss der Rechnung erkennt, eine der Beobachtungen hätte gänzlich verworfen werden müssen; denn dies ist dasselbe, wie \(p^*=0\) zu setzen. Ebenso bezieht sich der Wert \(p^*=\infty\) auf den Fall, dass die Gleichung \(V=L\), die in der Rechnung als näherungsweise richtig behandelt wurde, tatsächlich absolute Genauigkeit besitzt.

Kommen im Übrigen zu den Gleichungen, auf denen die Rechnung beruhte, \textit{mehrere} neue hinzu, oder erkennt man, dass \textit{mehreren} von ihnen falsche Gewichte zugewiesen wurden, so würde die Berechnung der Korrekturen zu kompliziert; in einem solchen Fall wird es daher besser sein, die Rechnung von Grund auf neu auszuführen.

\clearpage

\Article{37}
In Art.\ 15.\ 16 haben wir eine Methode erläutert, um die Genauigkeit der Beobachtungen näherungsweise zu bestimmen\footnote{Die Untersuchung desselben Gegenstands, die wir in einer früheren Abhandlung (\textit{Bestimmung der Genauigkeit der Beobachtungen. Zeitschrift für Astronomie und verwandte Wissenschaften} Vol.\ I, p.\ 185) vorgelegt hatten, beruhte auf derselben Hypothese über die Beschaffenheit der Funktion, welche die Wahrscheinlichkeit der Fehler ausdrückt, auf die wir in der Theoria motus corporum coelestium die Methode der kleinsten Quadrate gegründet hatten (siehe Art.\ 9, III).}. Diese Methode setzt jedoch voraus, dass eine hinreichend große Zahl der tatsächlich aufgetretenen Fehler genau bekannt ist; diese Bedingung wird, streng genommen, äußerst selten, um nicht zu sagen niemals, erfüllt sein. Hängen nämlich die Größen, deren Näherungswerte durch Beobachtungen bekannt geworden sind, nach einem bekannten Gesetz von einer oder mehreren unbekannten Größen ab, so lassen sich deren plausibelste Werte mit der Methode der kleinsten Quadrate ermitteln. Von den daraus berechneten Werten der Größen, die Gegenstand der Beobachtungen waren, wird dann angenommen, dass sie nur sehr wenig von den
\SourceLeaf{052}%
wahren Werten abweichen. Ihre Unterschiede gegenüber den beobachteten Werten darf man daher mit umso größerem Recht als die wahren Beobachtungsfehler annehmen, je größer die Zahl der Beobachtungen ist. Diesem Verfahren sind alle Rechner gefolgt, die es unternommen haben, die Genauigkeit der Beobachtungen in konkreten Fällen a posteriori zu schätzen: Es ist jedoch offenbar theoretisch falsch; und obwohl es in vielen Fällen für praktische Zwecke ausreichen mag, kann es in anderen zu gewaltigen Fehlern führen. Dieser Gegenstand verdient daher in höchstem Maße eine genauere Untersuchung.

Wir behalten in dieser Untersuchung die seit Art.\ 19 verwendeten Bezeichnungen bei. Das besprochene Verfahren betrachtet die Größen \(A,B,C\) etc. als die wahren Werte von \(x,y,z\) und folglich \(\lambda,\lambda^{\prime},\lambda^{\prime\prime}\) etc. als die wahren Werte der Funktionen \(v,v^{\prime},v^{\prime\prime}\) etc. Haben alle Beobachtungen dieselbe Genauigkeit und wird ihr Gewicht \(p=p^{\prime}=p^{\prime\prime}\) etc. als Einheit genommen, so stellen dieselben Größen bei umgekehrten Vorzeichen unter jener Annahme die Beobachtungsfehler dar. Die Vorschriften von Art.\ 15 liefern dann für den mittleren Beobachtungsfehler \(m\)
\[
=\BareRoot{\frac{\lambda\lambda+\lambda^{\prime}\lambda^{\prime}+\lambda^{\prime\prime}\lambda^{\prime\prime}+\text{etc.}}{\pi}}=\BareRoot{\frac{M}{\pi}}
\]
Ist die Genauigkeit der Beobachtungen nicht dieselbe, so stellen die Größen \(-\lambda,-\lambda^{\prime},-\lambda^{\prime\prime}\) etc. die mit den Quadratwurzeln der Gewichte multiplizierten Beobachtungsfehler dar; die Vorschriften von Art.\ 16 würden auf dieselbe Formel \(\BareRoot{\frac{M}{\pi}}\) führen, die nun den mittleren Fehler solcher Beobachtungen bezeichnet, denen das Gewicht \(=1\) zugewiesen wird. Offenbar würde aber eine genaue Rechnung erfordern, dass man anstelle der Größen \(\lambda,\lambda^{\prime},\lambda^{\prime\prime}\) etc. die Werte der Funktionen \(v,v^{\prime},v^{\prime\prime}\) etc. verwendet, die sich aus den wahren Werten von \(x,y,z\) etc. ergeben, d.\ h. anstelle von \(M\) den Wert der Funktion \(\Omega\), der den wahren Werten von \(x,y,z\) etc. entspricht. Dieser lässt sich zwar nicht angeben; dennoch sind wir sicher, dass er größer ist als \(M\) (das ja der kleinstmögliche Wert ist), ausgenommen den unendlich unwahrscheinlichen Fall, dass die plausibelsten Werte der Unbekannten genau mit den wahren übereinstimmen. Im Allgemeinen können wir daher behaupten, dass das übliche Verfahren einen zu kleinen mittleren Fehler liefert oder den Beobachtungen eine zu große Genauigkeit zuschreibt. Sehen wir nun, was die strenge Theorie lehrt.

\Article{38}
Vor allem ist zu untersuchen, wie \(M\) von den wahren Beobachtungsfehlern abhängt. Bezeichnen wir diese wie in Art.\ 28 mit \(e,e^{\prime},e^{\prime\prime}\) etc. und setzen wir zur größeren Einfachheit
\SourceLeaf{053}
\[
\begin{gathered}
e\BareRoot{p}=\varepsilon,\quad e^{\prime}\BareRoot{p^{\prime}}=\varepsilon^{\prime},\quad e^{\prime\prime}\BareRoot{p^{\prime\prime}}=\varepsilon^{\prime\prime}\quad\text{etc., sowie}\\
m\BareRoot{p}=m^{\prime}\BareRoot{p^{\prime}}=m^{\prime\prime}\BareRoot{p^{\prime\prime}}\quad\text{etc.}=\mu
\end{gathered}
\]
Ferner seien die wahren Werte von \(x,y,z\) etc. jeweils \(A-x^{0},\allowbreak B-y^{0},\allowbreak C-z^{0}\) etc.; ihnen mögen für \(\xi,\eta,\zeta\) etc. die Werte \(-\xi^{0},-\eta^{0},-\zeta^{0}\) etc. entsprechen. Offenbar entsprechen denselben Werten für \(v,v^{\prime},v^{\prime\prime}\) etc. die Werte \(-\varepsilon,-\varepsilon^{\prime},-\varepsilon^{\prime\prime}\) etc., sodass gilt
\[
\begin{aligned}
\xi^{0}&=a\varepsilon+a^{\prime}\varepsilon^{\prime}+a^{\prime\prime}\varepsilon^{\prime\prime}+\text{etc.}\\
\eta^{0}&=b\varepsilon+b^{\prime}\varepsilon^{\prime}+b^{\prime\prime}\varepsilon^{\prime\prime}+\text{etc.}\\
\zeta^{0}&=c\varepsilon+c^{\prime}\varepsilon^{\prime}+c^{\prime\prime}\varepsilon^{\prime\prime}+\text{etc.}
\end{aligned}
\]
etc. sowie
\[
\begin{aligned}
x^{0}&=\alpha\varepsilon+\alpha^{\prime}\varepsilon^{\prime}+\alpha^{\prime\prime}\varepsilon^{\prime\prime}+\text{etc.}\\
y^{0}&=\varbeta\varepsilon+\varbeta^{\prime}\varepsilon^{\prime}+\varbeta^{\prime\prime}\varepsilon^{\prime\prime}+\text{etc.}\\
z^{0}&=\gamma\varepsilon+\gamma^{\prime}\varepsilon^{\prime}+\gamma^{\prime\prime}\varepsilon^{\prime\prime}+\text{etc.}
\end{aligned}
\]
Setzen wir schließlich
\[
\Omega^{0}=\varepsilon\varepsilon+\varepsilon^{\prime}\varepsilon^{\prime}+\varepsilon^{\prime\prime}\varepsilon^{\prime\prime}+\text{etc.}
\]
sodass \(\Omega^{0}\) gleich dem Wert der Funktion \(\Omega\) ist, der den wahren Werten von \(x,y,z\) etc. entspricht. Da unbestimmt gilt
\[
\Omega=M+(x-A)\xi+(y-B)\eta+(z-C)\zeta+\text{etc.}
\]
gilt auch
\[
M=\Omega^{0}-x^{0}\xi^{0}-y^{0}\eta^{0}-z^{0}\zeta^{0}-\text{etc.}
\]
Daraus ist klar, dass \(M\) nach der Entwicklung eine homogene Funktion zweiter Ordnung der Fehler \(e,e^{\prime},e^{\prime\prime}\) etc. ist, die je nach den verschiedenen Werten der Fehler größer oder kleiner werden kann. Solange uns aber die Größe der Fehler unbekannt bleibt, wird es zweckmäßig sein, diese Funktion unbestimmt zu betrachten und vor allem nach den Grundsätzen der Wahrscheinlichkeitsrechnung ihren Mittelwert anzugeben. Diesen finden wir, wenn wir anstelle der Quadrate \(ee,e^{\prime}e^{\prime},e^{\prime\prime}e^{\prime\prime}\) etc. jeweils \(mm,m^{\prime}m^{\prime},m^{\prime\prime}m^{\prime\prime}\) etc. schreiben, die Produkte \(ee^{\prime},ee^{\prime\prime},e^{\prime}e^{\prime\prime}\) etc. dagegen gänzlich weglassen; oder, was dasselbe ist, wenn wir anstelle jedes Quadrats \(\varepsilon\varepsilon,\varepsilon^{\prime}\varepsilon^{\prime},\varepsilon^{\prime\prime}\varepsilon^{\prime\prime}\) etc. den Wert \(\mu\mu\) schreiben und die Produkte \(\varepsilon\varepsilon^{\prime},\varepsilon\varepsilon^{\prime\prime},\varepsilon^{\prime}\varepsilon^{\prime\prime}\) etc. vollständig außer Acht lassen. Auf diese Weise ergibt sich aus dem Glied \(\Omega^{0}\) offenbar \(\pi\mu\mu\); das Glied \(-x^{0}\xi^{0}\) liefert
\[
-(a\alpha+a^{\prime}\alpha^{\prime}+a^{\prime\prime}\alpha^{\prime\prime}+\text{etc.})\mu\mu=-\mu\mu
\]
\SourceLeaf{054}%
und ebenso liefert jeder der übrigen Teile \(-\mu\mu\), sodass der gesamte Mittelwert \(=(\pi-\rho)\mu\mu\) wird, wobei \(\pi\) die Zahl der Beobachtungen und \(\rho\) die Zahl der Unbekannten bezeichnet. Der wahre Wert von \(M\) kann freilich, je nachdem, welche Fehler der Zufall hervorgebracht hat, größer oder kleiner als der Mittelwert ausfallen. Die Abweichung wird jedoch umso weniger ins Gewicht fallen, je größer die Zahl der Beobachtungen ist, sodass man als Näherungswert von \(\mu\) annehmen darf
\[
\BareRoot{\frac{M}{\pi-\rho}}
\]
Der Wert von \(\mu\), der sich aus dem im vorigen Artikel besprochenen fehlerhaften Verfahren ergibt, muss daher im Verhältnis der Größe \(\BareRoot{(\pi-\rho)}\) zu \(\BareRoot{\pi}\) vergrößert werden.

\clearpage

\Article{39}
Um deutlicher zu erkennen, mit welchem Recht der zufällige Wert von \(M\) seinem Mittelwert gleichgesetzt werden darf, ist noch der mittlere Fehler zu untersuchen, der zu befürchten ist, wenn wir \(\frac{M}{\pi-\rho}=\mu\mu\) setzen. Dieser mittlere Fehler ist gleich der Quadratwurzel aus dem Mittelwert der Größe
\[
\left(\frac{\Omega^{0}-x^{0}\xi^{0}-y^{0}\eta^{0}-z^{0}\zeta^{0}-\text{etc.}-(\pi-\rho)\mu\mu}{\pi-\rho}\right)^2
\]
die wir so darstellen werden:
\[
\begin{aligned}
&\left(\frac{\Omega^{0}-x^{0}\xi^{0}-y^{0}\eta^{0}-z^{0}\zeta^{0}-\text{etc.}}{\pi-\rho}\right)^2\\[4pt]
&\quad-\frac{2\mu\mu}{\pi-\rho}(\Omega^{0}-x^{0}\xi^{0}-y^{0}\eta^{0}-z^{0}\zeta^{0}-\text{etc.}-(\pi-\rho)\mu\mu)-\mu^4
\end{aligned}
\]
Da offenbar der Mittelwert des zweiten Glieds \(=0\) ist, kommt es darauf an, dass wir den Mittelwert der Funktion
\[
\Psi=(\Omega^{0}-x^{0}\xi^{0}-y^{0}\eta^{0}-z^{0}\zeta^{0}-\text{etc.})^2
\]
ermitteln. Ist dieser gefunden und mit \(N\) bezeichnet, so ist der gesuchte mittlere Fehler
\[
=\BareRoot{\left(\frac{N}{(\pi-\rho)^2}-\mu^4\right)}
\]
Der entwickelte Ausdruck \(\Psi\) ist offenbar eine homogene Funktion entweder der Fehler \(e,e^{\prime},e^{\prime\prime}\) etc. oder der Größen \(\varepsilon,\varepsilon^{\prime},\varepsilon^{\prime\prime}\) etc.; sein Mittelwert wird gefunden, wenn

\(1^\mathrm{o}\) anstelle der vierten Potenzen \(e^4,e^{\prime4},e^{\prime\prime4}\) etc. deren Mittelwerte eingesetzt werden,

\(2^\mathrm{o}\) anstelle jedes Produkts aus zwei Quadraten, etwa \(eee^{\prime}e^{\prime},\allowbreak eee^{\prime\prime}e^{\prime\prime},\allowbreak e^{\prime}e^{\prime}e^{\prime\prime}e^{\prime\prime}\) etc., die Produkte ihrer Mittelwerte, nämlich \(mmm^{\prime}m^{\prime},\allowbreak mmm^{\prime\prime}m^{\prime\prime},\allowbreak m^{\prime}m^{\prime}m^{\prime\prime}m^{\prime\prime}\) etc., eingesetzt werden,
\par\SourceLeaf{055}%
\(3^\mathrm{o}\) die übrigen Teile aber, die entweder einen Faktor wie \(e^3e^{\prime}\) oder wie \(eee^{\prime}e^{\prime\prime}\) enthalten werden, gänzlich weggelassen werden.

Wir nehmen an, dass die Mittelwerte der vierten Potenzen \(e^4,\allowbreak e^{\prime4},\allowbreak e^{\prime\prime4}\) etc. den vierten Potenzen \(m^4,\allowbreak m^{\prime4},\allowbreak m^{\prime\prime4}\) etc. selbst proportional sind (siehe Art.\ 16), sodass jene sich zu diesen wie \(\nu^4\) zu \(\mu^4\) verhalten und somit \(\nu^4\) den Mittelwert der vierten Potenzen solcher Beobachtungen bezeichnet, deren Gewicht \(=1\) ist. Daher können die vorhergehenden Vorschriften auch so ausgedrückt werden: Anstelle jeder vierten Potenz \(\varepsilon^4,\varepsilon^{\prime4},\varepsilon^{\prime\prime4}\) etc. ist \(\nu^4\) zu schreiben, anstelle jedes Produkts aus zwei Quadraten, etwa \(\varepsilon\varepsilon\varepsilon^{\prime}\varepsilon^{\prime},\allowbreak\varepsilon\varepsilon\varepsilon^{\prime\prime}\varepsilon^{\prime\prime},\allowbreak\varepsilon^{\prime}\varepsilon^{\prime}\varepsilon^{\prime\prime}\varepsilon^{\prime\prime}\) etc., ist \(\mu^4\) zu schreiben; alle übrigen Glieder, die Faktoren wie \(\varepsilon^3\varepsilon^{\prime}\) oder \(\varepsilon\varepsilon\varepsilon^{\prime}\varepsilon^{\prime\prime}\) oder \(\varepsilon\varepsilon^{\prime}\varepsilon^{\prime\prime}\varepsilon^{\prime\prime\prime}\) enthalten werden, sind wegzulassen.

Ist dies richtig verstanden, so wird leicht ersichtlich:

I. Der Mittelwert des Quadrats \(\Omega^{0}\Omega^{0}\) ist \(\pi\nu^4+(\pi\pi-\pi)\mu^4\)

II. Der Mittelwert des Produkts \(\varepsilon\varepsilon x^{0}\xi^{0}\) ist \(=a\alpha\nu^4+(a^{\prime}\alpha^{\prime}+a^{\prime\prime}\alpha^{\prime\prime}+\text{etc.})\mu^4\) oder wegen \(a\alpha+a^{\prime}\alpha^{\prime}+a^{\prime\prime}\alpha^{\prime\prime}+\text{etc.}=1\)
\[
=a\alpha(\nu^4-\mu^4)+\mu^4
\]
Da ebenso der Mittelwert des Produkts \(\varepsilon^{\prime}\varepsilon^{\prime}x^{0}\xi^{0}\) gleich \(=a^{\prime}\alpha^{\prime}(\nu^4-\mu^4)+\mu^4\) ist, der Mittelwert des Produkts \(\varepsilon^{\prime\prime}\varepsilon^{\prime\prime}x^{0}\xi^{0}\) aber gleich \(=a^{\prime\prime}\alpha^{\prime\prime}(\nu^4-\mu^4)+\mu^4\) und so fort, ist klar, dass der Mittelwert des Produkts \((\varepsilon\varepsilon+\varepsilon^{\prime}\varepsilon^{\prime}+\varepsilon^{\prime\prime}\varepsilon^{\prime\prime}+\text{etc.})x^{0}\xi^{0}\) oder \(\Omega^{0}x^{0}\xi^{0}\) gleich dem folgenden Ausdruck ist:
\[
=\nu^4-\mu^4+\pi\mu^4
\]
\begingroup\setlength{\rightskip}{0pt plus 2em}\noindent Denselben Mittelwert haben die Produkte \(\Omega^{0}y^{0}\eta^{0},\allowbreak\Omega^{0}z^{0}\zeta^{0}\) etc. Deshalb ist der Mittelwert des Produkts \(\Omega^{0}(x^{0}\xi^{0}+y^{0}\eta^{0}+z^{0}\zeta^{0}+\text{etc.})\) gleich dem folgenden Ausdruck:\par\endgroup
\[
=\rho\nu^4+\rho(\pi-1)\mu^4
\]

III. Damit die übrigen Entwicklungen nicht zu weitläufig werden, ist eine geeignete Bezeichnung einzuführen. Wir verwenden daher das Zeichen \(\Sigma\) in einem etwas weiteren Sinn, als es oben an verschiedenen Stellen geschehen ist: Es bezeichne die Summe des Glieds, dem es vorangestellt wird, und aller ähnlichen, aber nicht identischen Glieder, die daraus durch sämtliche Vertauschungen der Beobachtungen entstehen. So haben wir z.\ B. \(x^{0}=\Sigma\alpha\varepsilon\), \(x^{0}x^{0}=\Sigma\alpha\alpha\varepsilon\varepsilon+2\Sigma\alpha\alpha^{\prime}\varepsilon\varepsilon^{\prime}\). Stellen wir den Mittelwert des Produkts \(x^{0}x^{0}\xi^{0}\xi^{0}\) nach seinen Teilen zusammen, so haben wir zunächst den Mittelwert des Produkts \(\alpha\alpha\varepsilon\varepsilon\xi^{0}\xi^{0}\)
\[
\begin{aligned}
&=aa\alpha\alpha\nu^4+\alpha\alpha(a^{\prime}a^{\prime}+a^{\prime\prime}a^{\prime\prime}+\text{etc.})\mu^4\\
&=aa\alpha\alpha(\nu^4-\mu^4)+\alpha\alpha\mu^4\Sigma aa
\end{aligned}
\]
\SourceLeaf{056}
Ebenso ist der Mittelwert des Produkts \(\alpha^{\prime}\alpha^{\prime}\varepsilon^{\prime}\varepsilon^{\prime}\xi^{0}\xi^{0}\) gleich \(=a^{\prime}a^{\prime}\alpha^{\prime}\alpha^{\prime}(\nu^4-\mu^4)+\alpha^{\prime}\alpha^{\prime}\mu^4\Sigma aa\) und so fort; daher ist der Mittelwert des Produkts \(\xi^{0}\xi^{0}\Sigma\alpha\alpha\varepsilon\varepsilon\) gleich dem folgenden Ausdruck:
\[
=(\nu^4-\mu^4)\Sigma aa\alpha\alpha+\mu^4\Sigma aa.\Sigma\alpha\alpha
\]
Ferner ist der Mittelwert des Produkts \(\alpha\alpha^{\prime}\varepsilon\varepsilon^{\prime}\xi^{0}\xi^{0}\) gleich \(=2aa^{\prime}\alpha\alpha^{\prime}\mu^4\), der Mittelwert des Produkts \(\alpha\alpha^{\prime\prime}\varepsilon\varepsilon^{\prime\prime}\xi^{0}\xi^{0}\) ebenso gleich \(=2aa^{\prime\prime}\alpha\alpha^{\prime\prime}\mu^4\) etc. Daraus wird leicht geschlossen, dass der Mittelwert des Produkts \(\xi^{0}\xi^{0}\Sigma\alpha\alpha^{\prime}\varepsilon\varepsilon^{\prime}\) gleich dem folgenden Ausdruck ist:
\[
\begin{aligned}
&=2\mu^4\Sigma a\alpha a^{\prime}\alpha^{\prime}=\mu^4((\Sigma a\alpha)^2-\Sigma aa\alpha\alpha)\\
&=\mu^4(1-\Sigma aa\alpha\alpha)
\end{aligned}
\]
Fassen wir dies zusammen, so haben wir den Mittelwert des Produkts \(x^{0}x^{0}\xi^{0}\xi^{0}\)
\[
=(\nu^4-3\mu^4)\Sigma aa\alpha\alpha+2\mu^4+\mu^4\Sigma aa.\Sigma\alpha\alpha
\]

IV. Auf ganz ähnliche Weise findet sich für den Mittelwert des Produkts \(x^{0}y^{0}\xi^{0}\eta^{0}\) der Ausdruck
\[
\begin{aligned}
&=\nu^4\Sigma ab\alpha\varbeta+\mu^4\Sigma a\alpha b^{\prime}\varbeta^{\prime}\\
&\quad+\mu^4\Sigma ab\alpha^{\prime}\varbeta^{\prime}+\mu^4\Sigma a\varbeta b^{\prime}\alpha^{\prime}
\end{aligned}
\]
Es gilt aber
\[
\begin{aligned}
\Sigma a\alpha b^{\prime}\varbeta^{\prime}&=\Sigma a\alpha.\Sigma b\varbeta-\Sigma a\alpha b\varbeta\\
\Sigma ab\alpha^{\prime}\varbeta^{\prime}&=\Sigma ab.\Sigma\alpha\varbeta-\Sigma ab\alpha\varbeta\\
\Sigma a\varbeta b^{\prime}\alpha^{\prime}&=\Sigma a\varbeta.\Sigma b\alpha-\Sigma a\varbeta b\alpha
\end{aligned}
\]
sodass jener Mittelwert wegen \(\Sigma a\alpha=1,\allowbreak\Sigma b\varbeta=1,\allowbreak\Sigma a\varbeta=0,\allowbreak\Sigma b\alpha=0\) den folgenden Ausdruck erhält:
\[
=(\nu^4-3\mu^4)\Sigma ab\alpha\varbeta+\mu^4(1+\Sigma ab.\Sigma\alpha\varbeta)
\]

V. Da auf ganz dieselbe Weise der Mittelwert des Produkts \(x^{0}z^{0}\xi^{0}\zeta^{0}\) gleich dem folgenden Ausdruck ist:
\[
=(\nu^4-3\mu^4)\Sigma ac\alpha\gamma+\mu^4(1+\Sigma ac.\Sigma\alpha\gamma)
\]
und so fort, liefert die Addition für den Mittelwert des Produkts \(x^{0}\xi^{0}(x^{0}\xi^{0}+y^{0}\eta^{0}+z^{0}\zeta^{0}+\text{etc.})\) den Ausdruck
\[
\begin{aligned}
&=(\nu^4-3\mu^4)\Sigma(a\alpha(a\alpha+b\varbeta+c\gamma+\text{etc.}))+(\rho+1)\mu^4\\
&\quad+\mu^4(\Sigma aa.\Sigma\alpha\alpha+\Sigma ab.\Sigma\alpha\varbeta+\Sigma ac.\Sigma\alpha\gamma+\text{etc.})\\
&=(\nu^4-3\mu^4)\Sigma(a\alpha(a\alpha+b\varbeta+c\gamma+\text{etc.}))+(\rho+2)\mu^4
\end{aligned}
\]

VI. Auf ganz dieselbe Weise findet sich für den Mittelwert des Produkts \(y^{0}\eta^{0}(x^{0}\xi^{0}+y^{0}\eta^{0}+z^{0}\zeta^{0}+\text{etc.})\) der Ausdruck
\SourceLeaf{057}
\[
=(\nu^4-3\mu^4)\Sigma(b\varbeta(a\alpha+b\varbeta+c\gamma+\text{etc.}))+(\rho+2)\mu^4
\]
danach für den Mittelwert des Produkts \(z^{0}\zeta^{0}(x^{0}\xi^{0}+y^{0}\eta^{0}+z^{0}\zeta^{0}+\text{etc.})\) der Ausdruck
\[
=(\nu^4-3\mu^4)\Sigma(c\gamma(a\alpha+b\varbeta+c\gamma+\text{etc.}))+(\rho+2)\mu^4
\]
und so fort. Daraus ergibt sich durch Addition für den Mittelwert des Quadrats \((x^{0}\xi^{0}+y^{0}\eta^{0}+z^{0}\zeta^{0}+\text{etc.})^2\) der Ausdruck
\[
=(\nu^4-3\mu^4)\Sigma((a\alpha+b\varbeta+c\gamma+\text{etc.})^2)+(\rho\rho+2\rho)\mu^4
\]

VII. Fassen wir schließlich alles richtig zusammen, so ergibt sich
\[
\begin{aligned}
N&=(\pi-2\rho)\nu^4+(\pi\pi-\pi-2\pi\rho+4\rho+\rho\rho)\mu^4\\
&\quad+(\nu^4-3\mu^4)\Sigma((a\alpha+b\varbeta+c\gamma+\text{etc.})^2)\\
&=(\pi-\rho)(\nu^4-\mu^4)+(\pi-\rho)^2\mu^4\\
&\quad-(\nu^4-3\mu^4)[\rho-\Sigma((a\alpha+b\varbeta+c\gamma+\text{etc.})^2)]
\end{aligned}
\]
Der mittlere Fehler, der bei der Bestimmung von \(\mu\mu\) durch die Formel
\[
\mu\mu=\frac{M}{\pi-\rho}
\]
zu befürchten ist, ist daher
\[
=\BareRoot{\left\{\frac{\nu^4-\mu^4}{\pi-\rho}-\frac{\nu^4-3\mu^4}{(\pi-\rho)^2}.[\rho-\Sigma((a\alpha+b\varbeta+c\gamma+\text{etc.})^2)]\right\}}
\]

\Article{40}
Die Größe \(\Sigma((a\alpha+b\varbeta+c\gamma+\text{etc.})^2)\), die in den gerade gefundenen Ausdruck eingeht, lässt sich im Allgemeinen zwar nicht auf eine einfachere Form zurückführen; dennoch können zwei Grenzen angegeben werden, zwischen denen ihr Wert notwendig liegen muss. \textit{Erstens} lässt sich aus den oben entwickelten Beziehungen leicht beweisen, dass
\[
\begin{aligned}
&(a\alpha+b\beta+c\gamma+\text{etc.})^2+(a\alpha^{\prime}+b\beta^{\prime}+c\gamma^{\prime}+\text{etc.})^2\\
&\quad+(a\alpha^{\prime\prime}+b\beta^{\prime\prime}+c\gamma^{\prime\prime}+\text{etc.})^2+\text{etc.}\\
&=a\alpha+b\beta+c\gamma+\text{etc.}
\end{aligned}
\]
woraus wir schließen, dass \(a\alpha+b\beta+c\gamma+\text{etc.}\) eine positive Größe ist, die kleiner als die Einheit ist (zumindest nicht größer). Dasselbe gilt für die Größe \(a^{\prime}\alpha^{\prime}+b^{\prime}\beta^{\prime}+c^{\prime}\gamma^{\prime}+\text{etc.}\), die der Summe
\[
\begin{aligned}
&(a^{\prime}\alpha+b^{\prime}\beta+c^{\prime}\gamma+\text{etc.})^2+(a^{\prime}\alpha^{\prime}+b^{\prime}\beta^{\prime}+c^{\prime}\gamma^{\prime}+\text{etc.})^2\\
&\quad+(a^{\prime}\alpha^{\prime\prime}+b^{\prime}\beta^{\prime\prime}+c^{\prime}\gamma^{\prime\prime}\text{ etc.})^2+\text{etc.}
\end{aligned}
\]
gleich gefunden wird; ebenso ist \(a^{\prime\prime}\alpha^{\prime\prime}+b^{\prime\prime}\beta^{\prime\prime}+c^{\prime\prime}\gamma^{\prime\prime}+\text{etc.}\) kleiner als die Einheit und so
\SourceLeaf{058}%
fort. Daher ist \(\Sigma((a\alpha+b\beta+c\gamma+\text{etc.})^2)\) notwendig kleiner als \(\pi\). \textit{Zweitens} gilt \(\Sigma(a\alpha+b\beta+c\gamma+\text{etc.})=\rho\), weil \(\Sigma a\alpha=1,\allowbreak\Sigma b\beta=1,\allowbreak\Sigma c\gamma=1\) etc. ist; daraus wird leicht abgeleitet, dass die Quadratsumme \(\Sigma((a\alpha+b\beta+c\gamma+\text{etc.})^2)\) größer als \(\frac{\rho\rho}{\pi}\) oder zumindest nicht kleiner ist. Daher liegt das Glied
\[
\frac{\nu^4-3\mu^4}{(\pi-\rho)^2}.[\rho-\Sigma((a\alpha+b\beta+c\gamma+\text{etc.})^2)]
\]
notwendig zwischen den Grenzen \(-\frac{\nu^4-3\mu^4}{\pi-\rho}\) und \(\frac{\nu^4-3\mu^4}{\pi-\rho}.\frac{\rho}{\pi}\) oder, wenn wir weitere vorziehen, zwischen \(-\frac{\nu^4-3\mu^4}{\pi-\rho}\) und \(+\frac{\nu^4-3\mu^4}{\pi-\rho}\); folglich liegt das Quadrat des mittleren Fehlers, der beim Wert von \(\mu\mu=\frac{M}{\pi-\rho}\) zu befürchten ist, zwischen den Grenzen \(\frac{2\nu^4-4\mu^4}{\pi-\rho}\) und \(\frac{2\mu^4}{\pi-\rho}\), sodass jede beliebige Genauigkeit erreicht werden kann, wenn nur die Zahl der Beobachtungen hinreichend groß ist.

Es ist sehr bemerkenswert, dass unter jener Hypothese (Art.\ 9, III), auf die die Theorie der kleinsten Quadrate früher gegründet war, jenes Glied vollständig wegfällt. Wie in allen Fällen zur Ermittlung eines Näherungswerts für den mittleren Beobachtungsfehler \(\mu\) die Summe \(\lambda\lambda+\lambda^{\prime}\lambda^{\prime}+\lambda^{\prime\prime}\lambda^{\prime\prime}+\text{etc.}=M\) so zu behandeln ist, als wäre sie die Summe von \(\pi-\rho\) zufälligen Fehlern, so wird unter jener Hypothese auch die Genauigkeit dieser Bestimmung selbst gleich derjenigen, die einer Bestimmung aus \(\pi-\rho\) wahren Fehlern zuzuschreiben ist, wie wir in Art.\ 15 gefunden haben.
\par\nobreak\medskip\centerline{\rule{.25\linewidth}{.3pt}}
\clearpage

\clearpage
\pdfbookmark[0]{Ergänzung zur Theorie der Kombination von Beobachtungen}{de-supplementum}\hypertarget{de-supplementum}{}\zlabel{de-supplementum}
\thispagestyle{empty}
\SourceLeaf{060}
\begin{center}
\vspace*{2em}
{\Large ERGÄNZUNG\par}
\bigskip
{\Large DER THEORIE\par}
\bigskip
{\Large\bfseries DER KOMBINATION VON BEOBACHTUNGEN\par}
\bigskip
{\large DIE DEN KLEINSTEN FEHLERN AUSGESETZT IST\par}
\bigskip
VON\par
\bigskip
{\large CARL FRIEDRICH GAUSS\par}
\bigskip
{\small DER KÖNIGLICHEN GESELLSCHAFT DER WISSENSCHAFTEN IM JAHR 1826, AM 16. SEPTEMBER VORGELEGT.\par}
\bigskip
\rule{.7\linewidth}{.3pt}\par
\bigskip
Commentationes societatis regiae scientiarum Gottingensis recentiores.
\mbox{Vol.~\textsc{vi}.}
\par\medskip
Göttingen MDCCCXXVIII.
\par\bigskip
\rule{.7\linewidth}{.3pt}
\end{center}
\clearpage
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{de-supplementum-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\SourceLeaf{062}
\begin{center}
{\large ERGÄNZUNG\par}
\medskip DER THEORIE\par
\medskip {\large DER KOMBINATION VON BEOBACHTUNGEN\par}
\medskip DIE DEN KLEINSTEN FEHLERN AUSGESETZT IST.\par
\medskip\rule{.25\linewidth}{.3pt}
\end{center}
\Article{1}
In der in Band V der Commentationes Recentiores enthaltenen Behandlung der Theorie der Kombination von Beobachtungen haben wir vorausgesetzt, dass jene Größen, deren Werte durch Beobachtungen ohne absolute Genauigkeit gegeben sind, so von gewissen unbekannten Elementen abhängen, dass sie als gegebene Funktionen dieser Elemente dargestellt sind, und dass es im Wesentlichen darauf ankommt, diese Elemente möglichst genau aus den Beobachtungen abzuleiten.

In den meisten Fällen trifft diese Voraussetzung tatsächlich unmittelbar zu. In anderen Fällen stellt sich die Aufgabe jedoch in einer etwas anderen Form dar, sodass es auf den ersten Blick zweifelhaft erscheint, wie sie auf die verlangte Form zurückgeführt werden kann. Nicht selten kommt es nämlich vor, dass die Größen, auf die sich die Beobachtungen beziehen, noch nicht als Funktionen bestimmter Elemente dargestellt sind und auch nicht auf eine solche Form zurückführbar erscheinen, zumindest nicht bequem oder ohne Umwege; während andererseits die Natur der Sache gewisse Bedingungen vorgibt, denen die wahren Werte der beobachteten Größen genau und notwendig genügen müssen.

Bei näherer Betrachtung lässt sich jedoch leicht erkennen, dass sich dieser Fall vom anderen tatsächlich nicht wesentlich unterscheidet, sondern auf ihn zurückgeführt werden kann. Bezeichnen wir nämlich die Anzahl der beobachteten Größen mit \(\pi\), die Anzahl der Bedingungsgleichungen aber mit \(\sigma\) und wählen wir von den ersteren beliebige \(\pi-\sigma\) aus, so hindert uns nichts daran, diese selbst als die Elemente anzunehmen und die übrigen, deren An\SourceLeaf{063}%
zahl \(\sigma\) sein wird, mithilfe der Bedingungsgleichungen als Funktionen jener zu betrachten; so ist die Sache auf unsere Voraussetzung zurückgeführt.

Doch auch wenn dieser Weg in sehr vielen Fällen recht bequem zum angestrebten Ziel führt, lässt sich nicht leugnen, dass er weniger natürlich ist und es sich daher lohnt, die Aufgabe in dieser anderen Form gesondert zu behandeln, umso mehr, als sie eine sehr elegante Lösung zulässt. Da diese neue Lösung sogar zu rascheren Rechnungen führt als die Lösung der Aufgabe in ihrer früheren Form, sobald \(\sigma\) kleiner als \(\frac12\pi\) ist oder, was dasselbe ist, sobald die in der vorhergehenden Abhandlung mit \(\rho\) bezeichnete Anzahl der Elemente größer als \(\frac12\pi\) ist, wird es in einem solchen Fall zweckmäßig sein, die neue Lösung, die wir in der vorliegenden Abhandlung erläutern werden, der früheren vorzuziehen, sofern sich die Bedingungsgleichungen ohne Umwege aus der Natur der Aufgabe gewinnen lassen.

\Article{2}
Bezeichnen wir mit \(v,v^{\prime},v^{\prime\prime}\) etc. die \(\pi\) Größen, deren Werte durch Beobachtung bekannt werden, und hänge eine unbekannte Größe so von ihnen ab, dass sie durch eine gegebene Funktion derselben, etwa \(u\), dargestellt wird; ferner seien \(l,l^{\prime},l^{\prime\prime}\) etc. die Werte der Ableitungen
\[
\frac{\mathrm du}{\mathrm dv},\quad \frac{\mathrm du}{\mathrm dv^{\prime}},\quad \frac{\mathrm du}{\mathrm dv^{\prime\prime}}\ \text{etc.}
\]
die den wahren Werten der Größen \(v,v^{\prime},v^{\prime\prime}\) etc. entsprechen. Wie nun durch Einsetzen dieser wahren Werte in die Funktion \(u\) deren wahrer Wert hervorgeht, so erhält man, wenn man für \(v.\ v^{\prime},v^{\prime\prime}\) etc. Werte einsetzt, die von den wahren jeweils um die Fehler \(e,e^{\prime},e^{\prime\prime}\) etc. abweichen, einen fehlerhaften Wert der Unbekannten, dessen Fehler sich schreiben lässt als
\[
=le+l^{\prime}e^{\prime}+l^{\prime\prime}e^{\prime\prime}+\text{etc.}
\]
sofern, wie wir stets voraussetzen werden, die Fehler \(e,e^{\prime},e^{\prime\prime}\) etc. so klein sind, dass man (bei einer nicht linearen Funktion \(u\)) ihre Quadrate und Produkte vernachlässigen darf. Obwohl die Größe der Fehler \(e,e^{\prime},e^{\prime\prime}\) etc. ungewiss bleibt, lässt sich die einer solchen Bestimmung der Unbekannten anhaftende Unsicherheit dennoch allgemein abschätzen, und zwar durch den bei einer solchen Bestimmung zu befürchtenden mittleren Fehler, der nach den Grundsätzen der vorhergehenden Abhandlung gleich dem folgenden Ausdruck ist:
\[
=\BareRoot{(llmm+l^{\prime}l^{\prime}m^{\prime}m^{\prime}+l^{\prime\prime}l^{\prime\prime}m^{\prime\prime}m^{\prime\prime}+\text{etc.})}
\]
\SourceLeaf{064}%
wobei \(m,m^{\prime},m^{\prime\prime}\) etc. die mittleren Fehler der Beobachtungen bezeichnen, oder, wenn die einzelnen Beobachtungen gleicher Unsicherheit unterliegen,
\[
=m\BareRoot{(ll+l^{\prime}l^{\prime}+l^{\prime\prime}l^{\prime\prime}+\text{etc.})}
\]
Offenbar dürfen in dieser Rechnung für \(l,l^{\prime},l^{\prime\prime}\) etc. mit gleichem Recht auch jene Werte der Ableitungen angenommen werden, die den beobachteten Werten der Größen \(v,v^{\prime},v^{\prime\prime}\) etc. entsprechen.

\clearpage

\Article{3}
Sind die Größen \(v,v^{\prime},v^{\prime\prime}\) etc. völlig voneinander unabhängig, so kann die Unbekannte nur auf eine einzige Weise durch sie bestimmt werden; daher lässt sich jene Unsicherheit dann auf keine Weise vermeiden oder verringern, und hinsichtlich des aus den Beobachtungen abzuleitenden Werts der Unbekannten bleibt nichts der freien Wahl überlassen.

Ganz anders verhält es sich jedoch, wenn zwischen den Größen \(v,v^{\prime},v^{\prime\prime}\) etc. eine gegenseitige Abhängigkeit besteht, die, wie wir voraussetzen wollen, durch \(\sigma\) Bedingungsgleichungen
\[
X=0,\quad Y=0,\quad Z=0\ \text{etc.}
\]
ausgedrückt wird, wobei \(X,Y,Z\) etc. gegebene Funktionen der Unbestimmten \(v,v^{\prime},v^{\prime\prime}\) etc. bezeichnen. In diesem Fall lässt sich unsere Unbekannte auf unendlich viele verschiedene Arten durch Kombinationen der Größen \(v,v^{\prime},v^{\prime\prime}\) etc. bestimmen, da offenbar anstelle der Funktion \(u\) jede andere Funktion \(U\) genommen werden kann, die so beschaffen ist, dass \(U-u\) identisch verschwindet, wenn \(X=0,\ Y=0,\ Z=0\) etc. gesetzt wird.

Bei der Anwendung auf einen bestimmten Fall ergäbe sich hieraus hinsichtlich des Werts der Unbekannten kein Unterschied, wenn die Beobachtungen absolute Genauigkeit hätten; soweit sie aber Fehlern unterworfen bleiben, wird offenbar im Allgemeinen eine andere Kombination einen anderen Wert der Unbekannten liefern. Beispielsweise haben wir nun anstelle des Fehlers
\[
le+l^{\prime}e^{\prime}+l^{\prime\prime}e^{\prime\prime}+\text{etc.}
\]
den die Funktion \(u\) hervorgebracht hatte,
\[
Le+L^{\prime}e^{\prime}+L^{\prime\prime}e^{\prime\prime}+\text{etc.}
\]
wenn wir die Funktion \(U\) nehmen und die Werte der Ableitungen \(\frac{\mathrm dU}{\mathrm dv},\frac{\mathrm dU}{\mathrm dv^{\prime}},\frac{\mathrm dU}{\mathrm dv^{\prime\prime}}\) etc. jeweils mit \(L,L^{\prime},L^{\prime\prime}\) etc. bezeichnen. Obwohl wir die Fehler selbst nicht angeben können, lassen sich dennoch die bei den verschiedenen Kombinationen von Beobachtungen zu be%
\SourceLeaf{065}%
fürchtenden mittleren Fehler miteinander vergleichen; die beste Kombination ist diejenige, bei der dieser mittlere Fehler möglichst klein wird. Da er gleich dem folgenden Ausdruck wird:
\[
=\BareRoot{(LLmm+L^{\prime}L^{\prime}m^{\prime}m^{\prime}+L^{\prime\prime}L^{\prime\prime}m^{\prime\prime}m^{\prime\prime}+\text{etc.})}
\]
muss darauf hingearbeitet werden, dass die Summe \(LLmm+L^{\prime}L^{\prime}m^{\prime}m^{\prime}+L^{\prime\prime}L^{\prime\prime}m^{\prime\prime}m^{\prime\prime}+\text{etc.}\) ihren kleinsten Wert annimmt.

\Article{4}
Da die unendliche Vielfalt der Funktionen \(U\), die nach der im vorhergehenden Artikel ausgesprochenen Bedingung an die Stelle von \(u\) treten können, hier nur insofern zu betrachten ist, als sich daraus verschiedene Systeme von Werten der Koeffizienten \(L,L^{\prime},L^{\prime\prime}\) etc. ergeben, ist vor allem der Zusammenhang zu untersuchen, der zwischen sämtlichen zulässigen Systemen bestehen muss. Bezeichnen wir die festen Werte der partiellen Ableitungen
\begingroup\GaussNewcommand{\arraystretch}{2}
\[
\begin{array}{ccc l}
\dfrac{\mathrm dX}{\mathrm dv},&\dfrac{\mathrm dX}{\mathrm dv^{\prime}},&\dfrac{\mathrm dX}{\mathrm dv^{\prime\prime}}&\text{etc.}\\[5pt]
\dfrac{\mathrm dY}{\mathrm dv},&\dfrac{\mathrm dY}{\mathrm dv^{\prime}},&\dfrac{\mathrm dY}{\mathrm dv^{\prime\prime}}&\text{etc.}\\[5pt]
\dfrac{\mathrm dZ}{\mathrm dv},&\dfrac{\mathrm dZ}{\mathrm dv^{\prime}},&\dfrac{\mathrm dZ}{\mathrm dv^{\prime\prime}}&\text{etc. etc.}
\end{array}
\]
\endgroup
die sie annehmen, wenn man für \(v,v^{\prime},v^{\prime\prime}\) etc. die wahren Werte einsetzt, jeweils mit
\[
\begin{array}{ccc l}
a,&a^{\prime},&a^{\prime\prime}&\text{etc.}\\
b,&b^{\prime},&b^{\prime\prime}&\text{etc.}\\
c,&c^{\prime},&c^{\prime\prime}&\text{etc. etc.}
\end{array}
\]
so ist klar: Denkt man sich den Größen \(v,v^{\prime},v^{\prime\prime}\) etc. solche Zuwächse \(\mathrm dv,\mathrm dv^{\prime},\mathrm dv^{\prime\prime}\) etc. erteilt, durch die \(X,Y,Z\) etc. unverändert bleiben, sodass jede \(=0\) bleibt, das heißt Zuwächse, die den Gleichungen
\[
\begin{aligned}
0&=a\mathrm dv+a^{\prime}\mathrm dv^{\prime}+a^{\prime\prime}\mathrm dv^{\prime\prime}+\text{etc.}\\
0&=b\mathrm dv+b^{\prime}\mathrm dv^{\prime}+b^{\prime\prime}\mathrm dv^{\prime\prime}+\text{etc.}\\
0&=c\mathrm dv+c^{\prime}\mathrm dv^{\prime}+c^{\prime\prime}\mathrm dv^{\prime\prime}+\text{etc. etc.}
\end{aligned}
\]
genügen, so muss auch \(u-U\) unverändert bleiben, und folglich gilt
\[
0=(l-L)\mathrm dv+(l^{\prime}-L^{\prime})\mathrm dv^{\prime}+(l^{\prime\prime}-L^{\prime\prime})\mathrm dv^{\prime\prime}+\text{etc.}
\]
\SourceLeaf{066}%
Hieraus wird leicht geschlossen, dass die Koeffizienten \(L,L^{\prime},L^{\prime\prime}\) etc. durch Formeln der folgenden Art dargestellt werden müssen:
\[
\begin{aligned}
L&=l+ax+by+cz+\text{etc.}\\
L^{\prime}&=l^{\prime}+a^{\prime}x+b^{\prime}y+c^{\prime}z+\text{etc.}\\
L^{\prime\prime}&=l^{\prime\prime}+a^{\prime\prime}x+b^{\prime\prime}y+c^{\prime\prime}z+\text{etc.}
\end{aligned}
\]
etc., wobei \(x,y,z\) etc. feste Multiplikatoren bezeichnen. Umgekehrt ist klar, dass bei beliebiger Annahme eines Systems fester Multiplikatoren \(x,y,z\) etc. stets eine solche Funktion \(U\) angegeben werden kann, der Werte von \(L,L^{\prime},L^{\prime\prime}\) etc. entsprechen, die mit diesen Gleichungen übereinstimmen, und die nach der im vorhergehenden Artikel ausgesprochenen Bedingung an die Stelle von \(u\) treten kann; dies lässt sich sogar auf unendlich viele verschiedene Arten erreichen. Am einfachsten ist es, \(U=u+xX+yY+zZ+\text{etc.}\) zu setzen; allgemeiner darf man \(U=u+xX+yY+zZ+\text{etc.}+u^{\prime}\) setzen, wobei \(u^{\prime}\) eine solche Funktion der Unbestimmten \(v,v^{\prime},v^{\prime\prime}\) etc. bezeichnet, die für \(X=0,\ Y=0,\ Z=0\) etc. stets verschwindet und deren Wert in dem vorliegenden bestimmten Fall ein Maximum oder Minimum wird. Für unseren Zweck ergibt sich daraus jedoch kein Unterschied.

\clearpage

\Article{5}
Es wird nun leicht sein, den Multiplikatoren \(x,y,z\) etc. solche Werte zu geben, dass die Summe
\[
LLmm+L^{\prime}L^{\prime}m^{\prime}m^{\prime}+L^{\prime\prime}L^{\prime\prime}m^{\prime\prime}m^{\prime\prime}+\text{etc.}
\]
ihren kleinsten Wert annimmt. Offenbar braucht man dazu die absoluten Größen der mittleren Fehler \(m,m^{\prime},m^{\prime\prime}\) etc. nicht zu kennen; ihr Verhältnis zueinander genügt. Wir führen daher an ihrer Stelle die Gewichte der Beobachtungen \(p,p^{\prime},p^{\prime\prime}\) etc. ein, das heißt Zahlen, die den Quadraten \(mm,m^{\prime}m^{\prime},m^{\prime\prime}m^{\prime\prime}\) etc. umgekehrt proportional sind, wobei das Gewicht einer beliebig gewählten Beobachtung als Einheit angenommen wird. Die Größen \(x,y,z\) etc. sind daher so zu bestimmen, dass das Polynom in den Unbestimmten
\[
\begin{gathered}
\frac{(ax+by+cz+\text{etc.}+l)^2}{p}+\frac{(a^{\prime}x+b^{\prime}y+c^{\prime}z+\text{etc.}+l^{\prime})^2}{p^{\prime}}\\[4pt]
{}+\frac{(a^{\prime\prime}x+b^{\prime\prime}y+c^{\prime\prime}z+\text{etc.}+l^{\prime\prime})^2}{p^{\prime\prime}}+\text{etc.}
\end{gathered}
\]
seinen kleinsten Wert annimmt, was, wie wir voraussetzen wollen, bei \textit{bestimmten} Werten \(x^{0},y^{0},z^{0}\) etc. geschieht.

Führen wir die folgenden Bezeichnungen ein:
\SourceLeaf{067}
\[
\begin{aligned}
\frac{aa}{p}+\frac{a^{\prime}a^{\prime}}{p^{\prime}}+\frac{a^{\prime\prime}a^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}&=[aa]\\[4pt]
\frac{ab}{p}+\frac{a^{\prime}b^{\prime}}{p^{\prime}}+\frac{a^{\prime\prime}b^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}&=[ab]\\[4pt]
\frac{ac}{p}+\frac{a^{\prime}c^{\prime}}{p^{\prime}}+\frac{a^{\prime\prime}c^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}&=[ac]\\[4pt]
\frac{bb}{p}+\frac{b^{\prime}b^{\prime}}{p^{\prime}}+\frac{b^{\prime\prime}b^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}&=[bb]\\[4pt]
\frac{bc}{p}+\frac{b^{\prime}c^{\prime}}{p^{\prime}}+\frac{b^{\prime\prime}c^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}&=[bc]\\[4pt]
\frac{cc}{p}+\frac{c^{\prime}c^{\prime}}{p^{\prime}}+\frac{c^{\prime\prime}c^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}&=[cc]
\end{aligned}
\]
\begin{center}etc. sowie\end{center}
\[
\begin{aligned}
\frac{al}{p}+\frac{a^{\prime}l^{\prime}}{p^{\prime}}+\frac{a^{\prime\prime}l^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}&=[al]\\[4pt]
\frac{bl}{p}+\frac{b^{\prime}l^{\prime}}{p^{\prime}}+\frac{b^{\prime\prime}l^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}&=[bl]\\[4pt]
\frac{cl}{p}+\frac{c^{\prime}l^{\prime}}{p^{\prime}}+\frac{c^{\prime\prime}l^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}&=[cl]
\end{aligned}
\]
\begin{center}etc.\end{center}
so erfordert die Bedingung für ein Minimum offenbar, dass
\[
\left.\begin{aligned}
0&=[aa]x^{0}+[ab]y^{0}+[ac]z^{0}+\text{etc.}+[al]\\
0&=[ab]x^{0}+[bb]y^{0}+[bc]z^{0}+\text{etc.}+[bl]\\
0&=[ac]x^{0}+[bc]y^{0}+[cc]z^{0}+\text{etc.}+[cl]\\
&\text{etc.}
\end{aligned}\right\}\ (1)
\]
Nachdem hieraus die Größen \(x^{0},y^{0},z^{0}\) etc. durch Elimination abgeleitet worden sind, setzen wir
\[
\left.\begin{aligned}
ax^{0}+by^{0}+cz^{0}+\text{etc.}+l&=L\\
a^{\prime}x^{0}+b^{\prime}y^{0}+c^{\prime}z^{0}+\text{etc.}+l^{\prime}&=L^{\prime}\\
a^{\prime\prime}x^{0}+b^{\prime\prime}y^{0}+c^{\prime\prime}z^{0}+\text{etc.}+l^{\prime\prime}&=L^{\prime\prime}\\
\text{etc.}\quad&
\end{aligned}\right\}\ (2)
\]
Danach ist diejenige Funktion der Größen \(v,v^{\prime},v^{\prime\prime}\) etc. zur Bestimmung unserer Unbekannten am besten geeignet und mit der geringsten Unsicherheit behaftet, deren partielle Ableitungen in dem vorliegenden bestimmten Fall jeweils die Werte \(L,L^{\prime},L^{\prime\prime}\) etc. haben; das Gewicht dieser Bestimmung, das wir mit \(P\) bezeichnen wollen, ist dann
\SourceLeaf{068}
\[
=\frac{1}{\dfrac{LL}{p}+\dfrac{L^{\prime}L^{\prime}}{p^{\prime}}+\dfrac{L^{\prime\prime}L^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}}\quad(3)
\]
oder \(\frac1P\) ist der Wert des oben angegebenen Polynoms für dasjenige System von Werten der Größen \(x,y,z\) etc., das die Gleichungen (1) erfüllt.

\Article{6}
Im vorhergehenden Artikel haben wir gezeigt, wie man diejenige Funktion \(U\) erkennt, die zur geeignetsten Bestimmung unserer Unbekannten dient; sehen wir nun, welchen \textit{Wert} die Unbekannte auf diese Weise erhält. Dieser Wert werde mit \(K\) bezeichnet; er ergibt sich also, wenn man in \(U\) die beobachteten Werte der Größen \(v,v^{\prime},v^{\prime\prime}\) etc. einsetzt; durch dieselbe Einsetzung erhalte die Funktion \(u\) den Wert \(k\); schließlich sei \(\kappa\) der wahre Wert der Unbekannten, der sich somit aus den wahren Werten der Größen \(v,v^{\prime},v^{\prime\prime}\) etc. ergeben würde, wenn wir diese entweder in \(U\) oder in \(u\) einsetzen könnten. Hieraus folgt also
\[
\begin{aligned}
k&=\kappa+le+l^{\prime}e^{\prime}+l^{\prime\prime}e^{\prime\prime}+\text{etc.}\\
K&=\kappa+Le+L^{\prime}e^{\prime}+L^{\prime\prime}l^{\prime\prime}+\text{etc.}
\end{aligned}
\]
und daher
\[
K=k(L-l)e+(L^{\prime}-l^{\prime})e^{\prime}+(L^{\prime\prime}-l^{\prime\prime})e^{\prime\prime}+\text{etc.}
\]
Setzen wir in dieser Gleichung für \(L-l,\ L^{\prime}-l^{\prime},\ L^{\prime\prime}-l^{\prime\prime}\) etc. die Werte aus (2) ein und setzen außerdem
\[
\left.\begin{aligned}
ae+a^{\prime}e^{\prime}+a^{\prime\prime}e^{\prime\prime}+\text{etc.}&=\mathfrak A\\
be+b^{\prime}e^{\prime}+b^{\prime\prime}e^{\prime\prime}+\text{etc.}&=\mathfrak B\\
ce+c^{\prime}e^{\prime}+c^{\prime\prime}e^{\prime\prime}+\text{etc.}&=\mathfrak C
\end{aligned}\right\}\ (4)
\]
etc., so haben wir
\[
K=k+\mathfrak A x^{0}+\mathfrak B y^{0}+\mathfrak C z^{0}\ \text{etc.}\qquad(5)
\]
Die Werte der Größen \(\mathfrak A,\mathfrak B,\mathfrak C\) etc. können wir zwar nicht nach den Formeln (4) berechnen, da die Fehler \(e,e^{\prime},e^{\prime\prime}\) etc. unbekannt bleiben; es ist jedoch unmittelbar klar, dass jene nichts anderes sind als die Werte der Funktionen \(X,Y,Z\) etc., die entstehen, wenn man für \(v,v^{\prime},v^{\prime\prime}\) etc. die beobachteten Werte einsetzt. Auf diese Weise liefert das System der Gleichungen (1), (3), (5) die vollständige Lösung unseres Problems, da sich unsere Bemerkung am Ende von Art. 2. darüber, dass die Berechnung der Größen \(l,l^{\prime},l^{\prime\prime}\) etc. auf die beobachteten Werte der Grö\SourceLeaf{069}%
ßen \(v,v^{\prime},v^{\prime\prime}\) etc. zu gründen ist, offenbar mit gleichem Recht auf die Berechnung der Größen \(a,a^{\prime},a^{\prime\prime}\) etc. \(b,b^{\prime},b^{\prime\prime}\) etc. etc. erstrecken lässt.

\clearpage

\Article{7}
Anstelle der Formel (3), die das Gewicht der plausibelsten Bestimmung ausdrückt, lassen sich mehrere andere angeben, deren Entwicklung sich lohnen wird.

Zunächst bemerken wir: Werden die Gleichungen (2) jeweils mit \(\frac ap,\ \frac{a^{\prime}}{p^{\prime}},\ \frac{a^{\prime\prime}}{p^{\prime\prime}}\) etc. multipliziert und addiert, so ergibt sich
\[\relax
[aa]x^{0}+[ab]y^{0}+[ac]z^{0}+\text{etc.}=\frac{aL}{p}+\frac{a^{\prime}L^{\prime}}{p^{\prime}}+\frac{a^{\prime\prime}L^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}
\]
Die linke Seite wird \(=0\); die rechte Seite bezeichnen wir entsprechend mit \([aL]\); wir haben daher
\[\relax
[aL]=0,\quad\text{und auf ganz gleiche Weise}\quad[bL]=0,\ [cL]=0\ \text{etc.}
\]
Multiplizieren wir ferner die Gleichungen (2) der Reihe nach mit \(\frac Lp,\ \frac{L^{\prime}}{p^{\prime}},\ \frac{L^{\prime\prime}}{p^{\prime\prime}}\) etc. und addieren sie, so finden wir
\[
\frac{lL}{p}+\frac{l^{\prime}L^{\prime}}{p^{\prime}}+\frac{l^{\prime\prime}L^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}=\frac{LL}{p}+\frac{L^{\prime}L^{\prime}}{p^{\prime}}+\frac{L^{\prime\prime}L^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}
\]
woraus wir einen \textit{zweiten} Ausdruck für das Gewicht erhalten,
\[
P=\frac{1}{\dfrac{lL}{p}+\dfrac{l^{\prime}L^{\prime}}{p^{\prime}}+\dfrac{l^{\prime\prime}L^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}}
\]
Multiplizieren wir schließlich die Gleichungen (2) der Reihe nach mit \(\frac lp,\ \frac{l^{\prime}}{p^{\prime}},\ \frac{l^{\prime\prime}}{p^{\prime\prime}}\) etc. und addieren sie, so gelangen wir zu einem \textit{dritten} Ausdruck für das Gewicht
\[
P=\frac{1}{[al]x^{0}+[bl]y^{0}+[cl]z^{0}+\text{etc.}+[ll]}
\]
wenn wir entsprechend den übrigen Bezeichnungen
\[
\frac{ll}{p}+\frac{l^{\prime}l^{\prime}}{p^{\prime}}+\frac{l^{\prime\prime}l^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}=[ll]
\]
setzen. Hieraus lässt sich mithilfe der Gleichungen (1) leicht zu einem \textit{vierten Ausdruck} übergehen, den wir folgendermaßen angeben:
\[
\begin{aligned}
\frac1P=[ll]&-[aa]x^{0}x^{0}-[bb]y^{0}y^{0}-[cc]z^{0}z^{0}-\text{etc.}\\
&-2[ab]x^{0}y^{0}-2[ac]x^{0}z^{0}-2[bc]y^{0}z^{0}-\text{etc.}
\end{aligned}
\]
\SourceLeaf{070}
\Article{8}
Die bisher entwickelte allgemeine Lösung ist vor allem dem Fall angepasst, dass \textit{eine} von den beobachteten Größen abhängige Unbekannte zu bestimmen ist. Sind jedoch die plausibelsten Werte mehrerer von denselben Beobachtungen abhängiger Unbekannter gesucht, oder ist noch ungewiss, welche Unbekannten vorzugsweise aus den Beobachtungen abzuleiten sind, so empfiehlt es sich, die Beobachtungen auf andere Weise vorzubereiten; diese Weise wollen wir nun entwickeln.

Wir betrachten die Größen \(x,y,z\) etc. als Unbestimmte, setzen
\[
\left.\begin{aligned}\relax
[aa]x+[ab]y+[ac]z+\text{etc.}&=\xi\\
[ab]x+[bb]y+[bc]z+\text{etc.}&=\eta\\
[ac]x+[bc]y+[cc]z+\text{etc.}&=\zeta
\end{aligned}\right\}\ (6)
\]
etc. und nehmen an, dass hieraus durch Elimination
\[
\left.\begin{aligned}\relax
[\alpha\alpha]\xi+[\alpha\beta]\eta+[\alpha\gamma]\zeta+\text{etc.}&=x\\
[\beta\alpha]\xi+[\beta\beta]\eta+[\beta\gamma]\zeta+\text{etc.}&=y\\
[\gamma\alpha]\xi+[\gamma\beta]\eta+[\gamma\gamma]\zeta+\text{etc.}&=z
\end{aligned}\right\}\ (7)
\]
etc. folgt.

Vor allem ist hier zu bemerken, dass symmetrisch angeordnete Koeffizienten notwendig gleich sind, beispielsweise
\[
\begin{aligned}\relax
[\beta\alpha]&=[\alpha\beta]\\
[\gamma\alpha]&=[\alpha\gamma]\\
[\gamma\beta]&=[\beta\gamma]\\
\text{etc.}&
\end{aligned}
\]
Dies folgt zwar unmittelbar aus der allgemeinen Theorie der Elimination bei linearen Gleichungen, wird aber unten auch ohne diese Theorie direkt bewiesen werden.

Wir haben daher
\[
\left.\begin{aligned}
x^{0}&=-[\alpha\alpha].[al]-[\alpha\varbeta].[bl]-[\alpha\gamma].[cl]-\text{etc.}\\
y^{0}&=-[\alpha\varbeta].[al]-[\varbeta\varbeta].[bl]-[\varbeta\gamma].[cl]-\text{etc.}\\
z^{0}&=-[\alpha\gamma].[al]-[\varbeta\gamma].[bl]-[\gamma\gamma].[cl]-\text{etc.}
\end{aligned}\right\}\ (8)
\]
\begin{center}etc.\end{center}
woraus wir, wenn wir
\SourceLeaf{071}
\[
\left.\begin{aligned}\relax
[\alpha\alpha]\mathfrak A+[\alpha\beta]\mathfrak B+[\alpha\gamma]\mathfrak C+\text{etc.}&=A\\
[\alpha\beta]\mathfrak A+[\beta\beta]\mathfrak B+[\beta\gamma]\mathfrak C+\text{etc.}&=B\\
[\alpha\gamma]\mathfrak A+[\beta\gamma]\mathfrak B+[\gamma\gamma]\mathfrak C+\text{etc.}&=C
\end{aligned}\right\}\ (9)
\]
etc. setzen,
\[
K=k-A[al]-B[bl]-C[cl]-\text{etc.}
\]
erhalten; oder wenn wir außerdem
\[
\left.\begin{aligned}
aA+bB+cC+\text{etc.}&=p\varepsilon\\
a^{\prime}A+b^{\prime}B+c^{\prime}C+\text{etc.}&=p^{\prime}\varepsilon^{\prime}\\
a^{\prime\prime}A+b^{\prime\prime}B+c^{\prime\prime}C+\text{etc.}&=p^{\prime\prime}\varepsilon^{\prime\prime}
\end{aligned}\right\}\ (10)
\]
etc. setzen, gilt
\[
K=k-l\varepsilon-l^{\prime}\varepsilon^{\prime}-l^{\prime\prime}\varepsilon^{\prime\prime}-\text{etc.}\qquad(11)
\]
\clearpage

\Article{9}
Der Vergleich der Gleichungen (7), (9) zeigt, dass die Hilfsgrößen \(A,B,C\) etc. die Werte der Unbestimmten \(x,y,z\) etc. sind, die diesen Werten der Unbestimmten \(\xi,\eta,\zeta\) etc. entsprechen: \(\xi=\mathfrak A,\ \eta=\mathfrak B,\ \zeta=\mathfrak C\) etc. Daraus ist ersichtlich, dass
\[
\left.\begin{aligned}\relax
[aa]A+[ab]B+[ac]C+\text{etc.}&=\mathfrak A\\
[ab]A+[bb]B+[bc]C+\text{etc.}&=\mathfrak B\\
[ac]A+[bc]B+[cc]C+\text{etc.}&=\mathfrak C
\end{aligned}\right\}\ (12)
\]
etc. gilt. Multiplizieren wir daher die Gleichungen (10) jeweils mit \(\frac ap,\ \frac{a^{\prime}}{p^{\prime}},\ \frac{a^{\prime\prime}}{p^{\prime\prime}}\) etc.\(\cdot\) und addieren sie, so erhalten wir
\[
\left.\begin{aligned}
\mathfrak A&=a\varepsilon+a^{\prime}\varepsilon^{\prime}+a^{\prime\prime}\varepsilon^{\prime\prime}+\text{etc.}\\
\text{und auf ganz gleiche Weise}\quad&\\
\mathfrak B&=b\varepsilon+b^{\prime}\varepsilon^{\prime}+b^{\prime\prime}\varepsilon^{\prime\prime}+\text{etc.}\\
\mathfrak C&=c\varepsilon+c^{\prime}\varepsilon^{\prime}+c^{\prime\prime}\varepsilon^{\prime\prime}+\text{etc.}
\end{aligned}\right\}\ (13)
\]
etc. Da nun \(\mathfrak A\) der Wert der Funktion \(X\) ist, wenn für \(v,v^{\prime},v^{\prime\prime}\) etc. die beobachteten Werte eingesetzt werden, sieht man leicht: Wendet man auf jene jeweils die Korrekturen \(-\varepsilon,\ -\varepsilon^{\prime},\ -\varepsilon^{\prime\prime}\) etc. an, so erhält die Funktion \(X\) den Wert \(0\); ebenso werden die Funktionen
\SourceLeaf{072}
\(Y,Z\) etc. dadurch auf einen verschwindenden Wert gebracht. Ebenso folgt aus der Gleichung (11), dass \(K\) der Wert der Funktion \(u\) ist, der sich aus derselben Einsetzung ergibt.

Die Anwendung der Korrekturen \(-\varepsilon,-\varepsilon^{\prime},-\varepsilon^{\prime\prime}\) etc. auf die Beobachtungen nennen wir \textit{Ausgleichung der Beobachtungen}; damit sind wir offenbar zu einem Schluss von größter Bedeutung geführt worden: Die auf die angegebene Weise ausgeglichenen Beobachtungen genügen sämtlichen Bedingungsgleichungen genau und liefern für jede beliebig von den Beobachtungen abhängige Größe gerade denjenigen Wert, der sich aus der geeignetsten Kombination der unveränderten Beobachtungen ergeben würde. Da es also unmöglich ist, die Fehler selbst \(e,e^{\prime},e^{\prime\prime}\) etc. aus den Bedingungsgleichungen zu ermitteln, deren Anzahl dazu nicht ausreicht, haben wir wenigstens die \textit{plausibelsten Fehler} erhalten; so dürfen wir die Größen \(\varepsilon,\varepsilon^{\prime},\varepsilon^{\prime\prime}\) etc. bezeichnen.

\Article{10}
Da die Anzahl der Beobachtungen als größer als die Anzahl der Bedingungsgleichungen vorausgesetzt wird, lassen sich neben dem System der plausibelsten Korrekturen \(-\varepsilon,-\varepsilon^{\prime},-\varepsilon^{\prime\prime}\) etc. unendlich viele andere finden, die den Bedingungsgleichungen genügen; es lohnt sich zu untersuchen, wie sich diese zu jenem verhalten. Es mögen daher \(-E,-E^{\prime},-E^{\prime\prime}\) etc. ein solches, vom plausibelsten verschiedenes System bilden; dann haben wir
\[
\begin{aligned}
aE+a^{\prime}E^{\prime}+a^{\prime\prime}E^{\prime\prime}+\text{etc.}&=\mathfrak A\\
bE+b^{\prime}E^{\prime}+b^{\prime\prime}E^{\prime\prime}+\text{etc.}&=\mathfrak B\\
cE+c^{\prime}E^{\prime}+c^{\prime\prime}E^{\prime\prime}+\text{etc.}&=\mathfrak C
\end{aligned}
\]
etc. Multiplizieren wir diese Gleichungen jeweils mit \(A,B,C\) etc. und addieren sie, so erhalten wir mithilfe der Gleichungen (10)
\[
p\varepsilon E+p^{\prime}\varepsilon^{\prime}E^{\prime}+p^{\prime\prime}\varepsilon^{\prime\prime}E^{\prime\prime}+\text{etc.}=A\mathfrak A+B\mathfrak B+C\mathfrak C+\text{etc.}
\]
Auf ganz gleiche Weise liefern aber die Gleichungen (13)
\[
p\varepsilon\varepsilon+p^{\prime}\varepsilon^{\prime}\varepsilon^{\prime}+p^{\prime\prime}\varepsilon^{\prime\prime}\varepsilon^{\prime\prime}+\text{etc.}=A\mathfrak A+B\mathfrak B+C\mathfrak C+\text{etc.}\quad(14)
\]
Aus der Verbindung dieser beiden Gleichungen ergibt sich leicht
\[
\begin{aligned}
&pEE+p^{\prime}E^{\prime}E^{\prime}+p^{\prime\prime}E^{\prime\prime}E^{\prime\prime}+\text{etc.}\\
&=p\varepsilon\varepsilon+p^{\prime}\varepsilon^{\prime}\varepsilon^{\prime}+p^{\prime\prime}\varepsilon^{\prime\prime}\varepsilon^{\prime\prime}+\text{etc.}
\\&\qquad+p(E-\varepsilon)^2+p^{\prime}(E^{\prime}-\varepsilon^{\prime})^2+p^{\prime\prime}(E^{\prime\prime}-\varepsilon^{\prime\prime})^2+\text{etc.}
\end{aligned}
\]
\SourceLeaf{073}
Die Summe \(pEE+p^{\prime}E^{\prime}E^{\prime}+p^{\prime\prime}E^{\prime\prime}E^{\prime\prime}+\text{etc.}\) wird also notwendig \textit{größer} sein als die Summe \(p\varepsilon\varepsilon+p^{\prime}\varepsilon^{\prime}\varepsilon^{\prime}+p^{\prime\prime}\varepsilon^{\prime\prime}\varepsilon^{\prime\prime}+\text{etc.}\). Dies lässt sich als folgender Satz aussprechen:

\textsc{Satz.} \textit{Die Summe der jeweils mit den Gewichten der Beobachtungen multiplizierten Quadrate der Korrekturen, durch welche die Beobachtungen mit den Bedingungsgleichungen in Einklang gebracht werden können, wird ein Minimum, wenn die plausibelsten Korrekturen angenommen werden.}

Dies ist gerade das Prinzip der kleinsten Quadrate, aus dem sich auch die Gleichungen (12), (10) leicht unmittelbar ableiten lassen. Für diese kleinste Summe, die wir im Folgenden mit \(S\) bezeichnen wollen, liefert uns übrigens die Gleichung (14) den Ausdruck \(\mathfrak A A+B\mathfrak B+C\mathfrak C+\text{etc.}\)

\clearpage

\Article{11}
Da die Bestimmung der plausibelsten Fehler von den Koeffizienten \(l,l^{\prime},l^{\prime\prime}\) etc. unabhängig ist, stellt sie offenbar die bequemste Vorbereitung für jede beliebige Verwendung der Beobachtungen dar. Ferner ist ersichtlich, dass hierzu keine \textit{unbestimmte} Elimination oder Kenntnis der Koeffizienten \([\alpha\alpha],[\alpha\beta]\) etc. nötig ist; es ist lediglich erforderlich, die Hilfsgrößen \(A,B,C\) etc., die wir im Folgenden \textit{Korrelate} der Bedingungsgleichungen \(X=0,\ Y=0,\ Z=0\) etc. nennen werden, aus den Gleichungen (12) durch bestimmte Elimination zu ermitteln und in die Formeln (10) einzusetzen.

Obwohl diese Methode nichts zu wünschen übrig lässt, wenn nur die plausibelsten Werte der von den Beobachtungen abhängigen Größen gesucht sind, scheint es sich dennoch anders zu verhalten, wenn außerdem das Gewicht einer Bestimmung gewünscht wird. Denn hierzu scheint, je nachdem, welchen der vier oben angegebenen Ausdrücke man verwenden will, die Kenntnis der Größen \(L,L^{\prime},L^{\prime\prime}\) etc. oder wenigstens der Größen \(x^{0},y^{0},z^{0}\) etc. erforderlich zu sein. Daher wird es nützlich sein, die Elimination genauer zu untersuchen; daraus wird sich uns auch ein leichterer Weg zur Ermittlung der Gewichte eröffnen.

\Article{12}
Der Zusammenhang der in dieser Untersuchung auftretenden Größen wird durch die Einführung der Funktion zweiten Grades in den Unbestimmten
\[
\begin{aligned}&[aa]xx+2[ab]xy+2[ac]xz+\text{etc.}\\&\qquad+[bb]yy+2[bc]yz+\text{etc.}+[cc]zz+\text{etc.}\end{aligned}
\]
die wir mit \(T\) bezeichnen wollen, beträchtlich verdeutlicht. Zunächst ist unmittelbar ersichtlich, dass diese Funktion gleich
\SourceLeaf{074}
\[
\begin{aligned}&\frac{(ax+by+cz+\text{etc.})^2}{p}+\frac{(a^{\prime}x+b^{\prime}y+c^{\prime}z+\text{etc.})^2}{p^{\prime}}\\&\qquad+\frac{(a^{\prime\prime}x+b^{\prime\prime}y+c^{\prime\prime}z+\text{etc.})^2}{p^{\prime\prime}}+\text{etc.}\quad(15)\end{aligned}
\]
wird.

Ferner ist klar, dass
\[
T=x\xi+y\eta+z\zeta+\text{etc.}\qquad(16)
\]
gilt; werden hierin wiederum \(x,y,z\) etc. mithilfe der Gleichungen (7) durch \(\xi,\eta,\zeta\) etc. ausgedrückt, so ist
\[
\begin{aligned}
T={}&[\alpha\alpha]\xi\xi+2[\alpha\beta]\xi\eta+2[\alpha\gamma]\xi\zeta+\text{etc.}\\&+[\beta\beta]\eta\eta+2[\beta\gamma]\eta\zeta+\text{etc.}\\
&+[\gamma\gamma]\zeta\zeta+\text{etc.}
\end{aligned}
\]

Die oben entwickelte Theorie enthält zwei Systeme bestimmter Werte der Größen \(x,y,z\) etc. sowie \(\xi,\eta,\zeta\) etc.; dem ersten, bei dem \(x=x^{0},y=y^{0},z=z^{0}\) etc. und \(\xi=-[al],\ \eta=-[bl],\ \zeta=-[cl]\) etc. gelten, entspricht der folgende Wert von \(T\):
\[
T=[ll]-\frac1P
\]
Dies wird entweder aus dem dritten Ausdruck für das Gewicht \(P\) im Vergleich mit der Gleichung (16) oder aus dem vierten unmittelbar ersichtlich; dem zweiten, bei dem \(x=A,y=B,z=C\) etc. sowie \(\xi=\mathfrak A,\ \eta=\mathfrak B,\ \zeta=\mathfrak C\) etc. gelten, entspricht der Wert \(T=S\), wie entweder aus den Formeln (10) und (15) oder aus (14) und (16) hervorgeht.

\clearpage

\Article{13}
Die Hauptaufgabe besteht nun in einer Transformation der Funktion \(T\), ähnlich derjenigen, die wir in Theoria Motus Corporum Coelestium, Art. 182, und ausführlicher in Disquisitione de elementis ellipticis Palladis dargestellt haben. Wir setzen nämlich~(17)
\[
\begin{aligned}\relax
[bb,1]&=[bb]-\frac{[ab]^2}{[aa]}\\[4pt]
[bc,1]&=[bc]-\frac{[ab][ac]}{[aa]}\\[4pt]
[bd,1]&=[bd]-\frac{[ab][ad]}{[aa]}\\
\text{etc.}&\\
[cc,2]&=[cc]-\frac{[ac]^2}{[aa]}-\frac{[bc,1]^2}{[bb,1]}\\[4pt]
[cd,2]&=[cd]-\frac{[ac][ad]}{[aa]}-\frac{[bc,1][bd,1]}{[bb,1]}\\
\text{etc.}&\\
[dd,3]&=[dd]-\frac{[ad]^2}{[aa]}-\frac{[bd,1]^2}{[bb,1]}-\frac{[cd,2]^2}{[cc,2]}
\end{aligned}
\]
\SourceLeaf{075}
etc. etc. Setzen wir dann\footnote{Im Vorangehenden konnten für die verschiedenen Systeme von Größen, die auf die ersten drei Bedingungsgleichungen zu beziehen sind, jeweils drei Buchstaben genügen; hier erschien es jedoch angebracht, einen vierten hinzuzufügen, damit die Regel des Algorithmus deutlicher hervortritt. Da auf die Buchstaben \(a,b,c;\ A,B,C;\ \mathfrak A,\mathfrak B,\mathfrak C\) in der natürlichen Reihenfolge von selbst \(d,D,\mathfrak D\) folgen, in der Reihe \(x,y,z\) aber das Alphabet erschöpft ist, haben wir \(w\) angefügt und ebenso an die Reihe \(\xi,\eta,\zeta\) den Buchstaben \(\varphi\).}
\[
\begin{aligned}\relax
[bb,1]y+[bc,1]z+[bd,1]w+\text{etc.}&=\eta^{\prime}\\
[cc,2]z.+[cd,2]w+\text{etc.}&=\zeta^{\prime\prime}\\
[dd,3]w+\text{etc.}&=\varphi^{\prime\prime\prime}
\end{aligned}
\]
\begin{center}etc., so ist\end{center}
\[
T=\frac{\xi\xi}{[aa]}+\frac{\eta^{\prime}\eta^{\prime}}{[bb,1]}+\frac{\zeta^{\prime\prime}\zeta^{\prime\prime}}{[cc,2]}+\frac{\varphi^{\prime\prime\prime}\varphi^{\prime\prime\prime}}{[dd,3]}+\text{etc.}
\]
und die Größen \(\eta^{\prime},\zeta^{\prime\prime},\varphi^{\prime\prime\prime}\) etc. hängen von \(\xi,\eta,\zeta,\varphi\) etc. durch die folgenden Gleichungen ab:
\[
\begin{aligned}
\eta^{\prime}&=\eta-\frac{[ab]}{[aa]}\xi\\[5pt]
\zeta^{\prime\prime}&=\zeta-\frac{[ac]}{[aa]}\xi-\frac{[bc,1]}{[bb,1]}\eta^{\prime}\\[5pt]
\varphi^{\prime\prime\prime}&=\varphi-\frac{[ad]}{[aa]}\xi-\frac{[bd,1]}{[bb,1]}\eta^{\prime}-\frac{[cd,2]}{[cc,2]}\zeta^{\prime\prime}\\
\text{etc.}&
\end{aligned}
\]

Alle für unseren Zweck erforderlichen Formeln lassen sich nun leicht daraus entnehmen. Zur Bestimmung der Korrelate \(A,B,C\) etc. setzen wir nämlich (18)
\[
\begin{aligned}
\mathfrak B^{\prime}&=\mathfrak B-\frac{[ab]}{[aa]}\mathfrak A\\[5pt]
\mathfrak C^{\prime\prime}&=\mathfrak C-\frac{[ac]}{[aa]}\mathfrak A-\frac{[bc,1]}{[bb,1]}\mathfrak B^{\prime}\\[5pt]
\mathfrak D^{\prime\prime\prime}&=\mathfrak D-\frac{[ad]}{[aa]}\mathfrak A-\frac{[bd,1]}{[bb,1]}\mathfrak B^{\prime}-\frac{[cd,2]}{[cc,2]}\mathfrak C^{\prime\prime}
\end{aligned}
\]
etc.; dann werden \(A,B,C,D\) etc. durch die folgenden Formeln ermittelt, und zwar in umgekehrter Reihenfolge, beginnend mit der letzten,
\[
\left.\begin{aligned}\relax
[aa]A+[ab]B+[ac]C+[ad]D+\text{etc.}&=\mathfrak A\\
[bb,1]B+[bc,1]C+[bd,1]D+\text{etc.}&=\mathfrak B^{\prime}\\
[cc,2]C+[cd,2]D+\text{etc.}&=\mathfrak C^{\prime\prime}\\
[dd,3]D+\text{etc.}&=\mathfrak D^{\prime\prime\prime}
\end{aligned}\right\}\ (19)
\]
\begin{center}etc.\end{center}
\SourceLeaf{076}
Für die Summe \(S\) haben wir hingegen die neue Formel (20)
\[
S=\frac{\mathfrak A\mathfrak A}{[aa]}+\frac{\mathfrak B^{\prime}\mathfrak B^{\prime}}{[bb,1]}+\frac{\mathfrak C^{\prime\prime}\mathfrak C^{\prime\prime}}{[cc,2]}+\frac{\mathfrak D^{\prime\prime\prime}\mathfrak D^{\prime\prime\prime}}{[dd,3]}\quad\text{etc.}
\]
Wird schließlich das Gewicht \(P\) gesucht, das der plausibelsten Bestimmung der durch die Funktion \(u\) ausgedrückten Größe zuzuweisen ist, so setzen wir (21)
\[
\begin{aligned}\relax
[bl,1]&=[bl]-\frac{[ab][al]}{[aa]}\\[5pt]
[cl,2]&=[cl]-\frac{[ac][al]}{[aa]}-\frac{[bc,1][bl,1]}{[bb,1]}\\[5pt]
[dl,3]&=[dl]-\frac{[ad][al]}{[aa]}-\frac{[bd,1][bl,1]}{[bb,1]}-\frac{[cd,2][cl,2]}{[cc,2]}
\end{aligned}
\]
etc.; danach ist (22)
\[
\frac1P=[ll]-\frac{[al]^2}{[aa]}-\frac{[bl,1]^2}{[bb,1]}-\frac{[cl,2]^2}{[cc,2]}-\frac{[dl,3]^2}{[dd,3]}-\text{etc.}
\]

Die Formeln (17)\(.\ .\ .\ .\)(22), deren Einfachheit nichts zu wünschen übrig zu lassen scheint, liefern eine in jeder Hinsicht vollständige Lösung unseres Problems.

\Article{14}
Nachdem wir die Hauptprobleme erledigt haben, werden wir noch einige Nebenfragen berühren, die diesen Gegenstand weiter erhellen.

Zunächst ist zu untersuchen, ob die Elimination. durch die \(x,y,z\) etc. aus \(\xi,\eta,\zeta\) etc. zu ermitteln sind, jemals unmöglich werden kann. Dies wird offenbar eintreten, wenn die Funktionen \(\xi,\eta,\zeta\) etc. voneinander nicht unabhängig sind. Nehmen wir also vorübergehend an, eine von ihnen werde bereits durch die übrigen bestimmt, sodass die identische Gleichung
\[
\alpha\xi+\beta\eta+\gamma\zeta+\text{etc.}=0
\]
gilt, wobei \(\alpha,\beta,\gamma\) etc. bestimmte Zahlen bezeichnen. Somit ist
\[
\begin{aligned}
\alpha[aa]+\beta[ab]+\gamma[ac]+\text{etc.}&=0\\
\alpha[ab]+\beta[bb]+\gamma[bc]+\text{etc.}&=0\\
\alpha[ac]+\beta[bc]+\gamma[cc]+\text{etc.}&=0
\end{aligned}
\]
\Needspace{23\baselineskip}
etc.; setzen wir daher
\SourceLeaf{077}
\[
\begin{aligned}
\alpha a+\beta b+\gamma c+\text{etc.}&=p\theta\\
\alpha a^{\prime}+\beta b^{\prime}+\gamma c^{\prime}+\text{etc.}&=p^{\prime}\theta^{\prime}\\
\alpha a^{\prime\prime}+\beta b^{\prime\prime}+\gamma c^{\prime\prime}+\text{etc.}&=p^{\prime\prime}\theta^{\prime\prime}
\end{aligned}
\]
\Needspace{12\baselineskip}
etc., so folgt von selbst
\[
\begin{aligned}
a\theta+a^{\prime}\theta^{\prime}+a^{\prime\prime}\theta^{\prime\prime}+\text{etc.}&=0\\
b\theta+b^{\prime}\theta^{\prime}+b^{\prime\prime}\theta^{\prime\prime}+\text{etc.}&=0\\
c\theta+c^{\prime}\theta^{\prime}+c^{\prime\prime}\theta^{\prime\prime}+\text{etc.}&=0
\end{aligned}
\]
etc. sowie
\[
p\theta\theta+p^{\prime}\theta^{\prime}\theta^{\prime}+p^{\prime\prime}\theta^{\prime\prime}\theta^{\prime\prime}+\text{etc.}=0
\]
Da alle \(p,p^{\prime},p^{\prime\prime}\) etc. ihrer Natur nach positive Größen sind, kann diese Gleichung offenbar nur bestehen, wenn \(\theta=0,\ \theta^{\prime}=0,\ \theta^{\prime\prime}=0\) etc. gilt.

Betrachten wir nun die Werte der totalen Differentiale \(\mathrm dX,\mathrm dY,\mathrm dZ\) etc., die denjenigen Werten der Größen \(v,v^{\prime},v^{\prime\prime}\) etc. entsprechen, auf die sich die Beobachtungen beziehen. Diese Differentiale, nämlich
\[
\begin{aligned}
&a\mathrm dv+a^{\prime}\mathrm dv^{\prime}+a^{\prime\prime}\mathrm dv^{\prime\prime}+\text{etc.}\\
&b\mathrm dv+b^{\prime}\mathrm dv^{\prime}+b^{\prime\prime}\mathrm dv^{\prime\prime}+\text{etc.}\\
&c\mathrm dv+c^{\prime}\mathrm dv^{\prime}+c^{\prime\prime}\mathrm dv^{\prime\prime}+\text{etc.}
\end{aligned}
\]
etc., hängen nach dem eben erreichten Schluss so voneinander ab, dass sie, jeweils mit \(\alpha,\beta,\gamma\) etc. multipliziert, eine identisch verschwindende Summe ergeben; oder, was dasselbe ist, jedes von ihnen, dessen zugehöriger Multiplikator \(\alpha,\beta,\gamma\) etc. nicht verschwindet, verschwindet von selbst, sobald alle übrigen als verschwindend vorausgesetzt werden. Daher ist mindestens eine der Bedingungsgleichungen \(X=0,\ Y=0,\ Z=0\) etc. als \textit{überflüssig} anzusehen, da sie von selbst erfüllt ist, sobald die übrigen erfüllt sind.

Betrachtet man die Sache jedoch genauer, so zeigt sich, dass dieser Schluss für sich genommen nur für einen unendlich kleinen Veränderungsbereich der Unbestimmten gilt. Genau genommen sind nämlich zwei Fälle zu unterscheiden: der eine, in dem eine der Bedingungsgleichungen \(X=0,\ Y=0,\ Z=0\) etc. schlechthin und allgemein bereits in den übrigen enthalten ist, was sich in jedem Fall leicht vermeiden lässt; der andere, in dem gleichsam zufällig bei denjenigen konkreten Werten der Größen \(v,v^{\prime},v^{\prime\prime}\) etc., auf die sich die Beobachtungen bezie\SourceLeaf{078}%
hen, eine der Funktionen \(X,Y,Z\) etc., etwa die erste, \(X\), einen größten oder kleinsten Wert (oder allgemeiner einen stationären Wert) hinsichtlich aller Änderungen annimmt, die wir an den Größen \(v,v^{\prime},v^{\prime\prime}\) etc. unter Wahrung der Gleichungen \(Y=0,\ Z=0\) etc. vornehmen könnten. Da jedoch in unserer Untersuchung die Veränderlichkeit der Größen nur innerhalb so enger Grenzen betrachtet wird, dass sie wie eine unendlich kleine behandelt werden kann, hat dieser zweite Fall (der in der Praxis kaum jemals vorkommen wird) dieselbe Wirkung wie der erste: Eine der Bedingungsgleichungen ist nämlich als überflüssig zu verwerfen. Wir können sicher sein, dass die Elimination notwendig möglich ist, wenn alle beibehaltenen Bedingungsgleichungen in dem hier gemeinten Sinn voneinander unabhängig sind. Eine ausführlichere Untersuchung müssen wir jedoch einer anderen Gelegenheit vorbehalten; dieser Gegenstand ist ihrer wegen seiner theoretischen Feinheit eher als wegen seines praktischen Nutzens nicht unwürdig.

\clearpage

\Article{15}
In der vorhergehenden Abhandlung, Art. 37 und folgende, haben wir eine Methode angegeben, mit der sich die Genauigkeit der Beobachtungen nachträglich möglichst genau bestimmen lässt. Sind nämlich die Näherungswerte von \(\pi\) Größen durch Beobachtungen gleicher Genauigkeit bekannt geworden und werden sie mit denjenigen Werten verglichen, die durch Rechnung aus den plausibelsten Werten der \(\rho\) Elemente hervorgehen, von denen jene Größen abhängen, so sind die Quadrate der Unterschiede zu addieren und ihre Summe durch \(\pi-\rho\) zu dividieren. Der so erhaltene Quotient kann dann als Näherungswert des Quadrats des dieser Art von Beobachtungen anhaftenden mittleren Fehlers angesehen werden. Haben die Beobachtungen ungleiche Genauigkeit, so sind diese Regeln nur insofern abzuändern, als die Quadrate vor der Addition mit den Gewichten der Beobachtungen multipliziert werden müssen und der auf diese Weise erhaltene mittlere Fehler auf Beobachtungen zu beziehen ist, deren Gewicht als Einheit angenommen wurde.

In der vorliegenden Behandlung stimmt jene Summe offenbar mit der Summe \(S\) überein und der Unterschied \(\pi-\rho\) mit der Anzahl der Bedingungsgleichungen \(\sigma\). Daher erhalten wir für den mittleren Fehler von Beobachtungen, deren Gewicht \(=1\) ist, den Ausdruck \(\BareRoot{\frac S\sigma}\); diese Bestimmung verdient umso größeres Vertrauen, je größer die Anzahl \(\sigma\) ist.

Es wird jedoch der Mühe wert sein, dies auch unabhängig von der vorhergehenden Untersuchung festzustellen. Dazu wird es zweckmäßig sein, einige neue Bezeichnungen einzuführen. Es sollen nämlich den folgenden Werten der Unbestimmten \(\xi,\eta,\zeta\) etc.,
\SourceLeaf{079}
\[
\xi=a,\quad\eta=b,\quad\zeta=c\quad\text{etc.}
\]
diese Werte von \(x,y,z\) etc. entsprechen,
\[
x=\alpha,\quad y=\beta,\quad z=\gamma\quad\text{etc.}
\]
sodass
\[
\begin{aligned}
\alpha&=a[\alpha\alpha]+b[\alpha\beta]+c[\alpha\gamma]+\text{etc.}\\
\beta&=a[\alpha\beta]+b[\beta\beta]+c[\beta\gamma]+\text{etc.}\\
\gamma&=a[\alpha\gamma]+b[\beta\gamma]+c[\gamma\gamma]+\text{etc.}
\end{aligned}
\]
etc. gilt. Ebenso nehmen wir an, dass den Werten
\[
\xi=a^{\prime},\quad\eta=b^{\prime},\quad\zeta=c^{\prime}\quad\text{etc.}
\]
diese entsprechen,
\[
x=\alpha^{\prime},\quad y=\beta^{\prime},\quad z=\gamma^{\prime}\quad\text{etc.}
\]
und diesen,
\[
\xi=a^{\prime\prime},\quad\eta=b^{\prime\prime},\quad\zeta=c^{\prime\prime}\quad\text{etc.}
\]
die folgenden,
\[
x=\alpha^{\prime\prime},\quad y=\beta^{\prime\prime},\quad z=\gamma^{\prime\prime}\quad\text{etc.}
\]
und so weiter.

Unter diesen Voraussetzungen liefert die Verbindung der Gleichungen (4) und (9)
\[
\begin{aligned}
A&=\alpha e+\alpha^{\prime}e^{\prime}+\alpha^{\prime\prime}e^{\prime\prime}+\text{etc.}\\
B&=\beta e+\beta^{\prime}e^{\prime}+\beta^{\prime\prime}e^{\prime\prime}+\text{etc.}\\
C&=\gamma e+\gamma^{\prime}e^{\prime}+\gamma^{\prime\prime}e^{\prime\prime}+\text{etc.}
\end{aligned}
\]
etc. Da somit \(S=\mathfrak A A+\mathfrak B B+\mathfrak C C+\text{etc.}\) gilt, ergibt sich offenbar
\[
\begin{aligned}
S={}&(ae+a^{\prime}e^{\prime}+a^{\prime\prime}e^{\prime\prime}+\text{etc.})(\alpha e+\alpha^{\prime}e^{\prime}+\alpha^{\prime\prime}e^{\prime\prime}+\text{etc.})\\
&+(be+b^{\prime}e^{\prime}+b^{\prime\prime}e^{\prime\prime}+\text{etc.})(\beta e+\beta^{\prime}e^{\prime}+\beta^{\prime\prime}e^{\prime\prime}+\text{etc.})\\
&+(ce+c^{\prime}e^{\prime}+c^{\prime\prime}e^{\prime\prime}+\text{etc.})(\gamma e+\gamma^{\prime}e^{\prime}+\gamma^{\prime\prime}e^{\prime\prime}+\text{etc.})+\text{etc.}
\end{aligned}
\]
\Article{16}
Die Durchführung der Beobachtungen, durch die wir Werte der Größen \(v,v^{\prime},v^{\prime\prime}\) etc. erhalten, die mit zufälligen Fehlern \(e,e^{\prime},e^{\prime\prime}\) etc. behaftet sind, können wir als
\SourceLeaf{080}
ein Experiment betrachten, das zwar die Größe jedes einzelnen begangenen Fehlers nicht erkennen lässt, aber bei Anwendung der oben erläuterten Regeln den Wert der Größe \(S\) liefert, der nach der eben gefundenen Formel eine gegebene Funktion jener Fehler ist. Bei einem solchen Experiment können die zufälligen Fehler natürlich teils größer, teils kleiner ausfallen; je mehr Fehler jedoch zusammentreffen, desto größer ist die Hoffnung, dass der Wert der Größe \(S\) in einem einzelnen Experiment nur wenig von seinem Mittelwert abweicht. Es kommt also wesentlich darauf an, den Mittelwert der Größe \(S\) festzustellen. Nach den in der vorhergehenden Abhandlung dargestellten Grundsätzen, deren Wiederholung hier überflüssig wäre, finden wir diesen Mittelwert
\[
\begin{aligned}
&=(a\alpha+b\beta+c\gamma+\text{etc.})mm\\&\qquad+(a^{\prime}\alpha^{\prime}+b^{\prime}\beta^{\prime}+c^{\prime}\gamma^{\prime}+\text{etc.})m^{\prime}m^{\prime}\\
&\qquad+(a^{\prime\prime}\alpha^{\prime\prime}+b^{\prime\prime}\beta^{\prime\prime}+c^{\prime\prime}\gamma^{\prime\prime}+\text{etc.})m^{\prime\prime}m^{\prime\prime}+\text{etc.}
\end{aligned}
\]
\Needspace{20\baselineskip}

Bezeichnen wir den mittleren Fehler von Beobachtungen, deren Gewicht \(=1\) ist, mit \(\mu\), sodass \(\mu\mu=pmm=p^{\prime}m^{\prime}m^{\prime}=p^{\prime\prime}m^{\prime\prime}m^{\prime\prime}\) etc. gilt, so lässt sich der eben gefundene Ausdruck wie folgt darstellen:
\[
\begin{aligned}
&\left(\frac{a\alpha}{p}+\frac{a^{\prime}\alpha^{\prime}}{p^{\prime}}+\frac{a^{\prime\prime}\alpha^{\prime\prime}}{p^{\prime\prime}}\ \text{etc.}\right)\mu\mu
\\&\qquad+\left(\frac{b\beta}{p}+\frac{b^{\prime}\beta^{\prime}}{p^{\prime}}+\frac{b^{\prime\prime}\beta^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}\right)\mu\mu\\
&\qquad+\left(\frac{c\gamma}{p}+\frac{c^{\prime}\gamma^{\prime}}{p^{\prime}}+\frac{c^{\prime\prime}\gamma^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}\right)\mu\mu+\text{etc.}
\end{aligned}
\]
Die Summe \(\frac{a\alpha}{p}+\frac{a^{\prime}\alpha^{\prime}}{p^{\prime}}+\frac{a^{\prime\prime}\alpha^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}\) ergibt jedoch
\[
=[aa].[\alpha\alpha]+[ab].[\alpha\beta]+[ac].[\alpha\gamma]+\text{etc.}
\]
und ist daher \(=1\), wie aus dem Zusammenhang der Gleichungen (6) und (7) leicht ersichtlich ist. Ebenso ist
\[
\begin{aligned}
\frac{b\beta}{p}+\frac{b^{\prime}\beta^{\prime}}{p^{\prime}}+\frac{b^{\prime\prime}\beta^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}&=1\\[5pt]
\frac{c\gamma}{p}+\frac{c^{\prime}\gamma^{\prime}}{p^{\prime}}+\frac{c^{\prime\prime}\gamma^{\prime\prime}}{p^{\prime\prime}}+\text{etc.}&=1
\end{aligned}
\]
und so weiter.

Damit wird schließlich der Mittelwert von \(S\) \(=\sigma\mu\mu\); soweit also der zufällige Wert von \(S\) als sein Mittelwert angenommen werden darf, ist \(\mu=\BareRoot{\frac S\sigma}\).

\clearpage

\Article{17}
Wie viel Vertrauen dieser Bestimmung beizumessen ist, muss anhand des mittleren Fehlers beurteilt werden, der entweder bei der Bestimmung selbst oder bei ihrem Quadrat zu befürchten ist; im letzteren Fall ist dieser mittlere Fehler die Quadratwurzel
\SourceLeaf{081}
aus dem Mittelwert des Ausdrucks
\[
\left(\frac S\sigma-\mu\mu\right)^2
\]
Seine Entwicklung ergibt sich aus einer ähnlichen Schlussweise wie derjenigen, die in der vorhergehenden Abhandlung, Art. 39 ff., dargelegt wurde. Diese Überlegungen lassen wir hier der Kürze halber aus und geben nur die Formel selbst an. Der bei der Bestimmung des Quadrats \(\mu\mu\) zu befürchtende mittlere Fehler wird nämlich ausgedrückt durch
\[
\BareRoot{\left(\frac{2\mu^4}{\sigma}+\frac{\nu^4-3\mu^4}{\sigma\sigma}\cdot N\right)}
\]
wobei \(\nu^4\) den Mittelwert der vierten Potenzen der Fehler bezeichnet. deren Gewicht \(=1.\) ist, und \(N\) die Summe
\[
\begin{aligned}
&(a\alpha+b\beta+c\gamma+\text{etc.})^2+(a^{\prime}\alpha^{\prime}+b^{\prime}\beta^{\prime}+c^{\prime}\gamma^{\prime}+\text{etc.})^2\\
&\qquad+(a^{\prime\prime}\alpha^{\prime\prime}+b^{\prime\prime}\beta^{\prime\prime}+c^{\prime\prime}\gamma^{\prime\prime}+\text{etc.})^2\text{etc.}
\end{aligned}
\]
Diese Summe lässt sich im Allgemeinen nicht auf eine einfachere Form bringen; doch lässt sich, ähnlich wie in Art. 40 der vorhergehenden Abhandlung gezeigt wurde, ihr Wert stets zwischen \(\pi\) und \(\frac{\sigma\sigma}{\pi}\) einschließen. Unter der Hypothese, auf der die Theorie der kleinsten Quadrate von Anfang an beruhte, fällt der diese Summe enthaltende Term weg, da \(\nu^4=3\mu^4\) gilt; und dem durch die Formel \(\BareRoot{\frac S\sigma}\) bestimmten mittleren Fehler ist dieselbe Genauigkeit beizumessen, als wäre dieser mittlere Fehler aus \(\sigma\) genau bekannten Fehlern nach Art. 15 und 16 der vorhergehenden Abhandlung hergeleitet worden.

\Article{18}
Für die Ausgleichung der Beobachtungen sind, wie wir oben gesehen haben, zwei Dinge erforderlich: Erstens müssen die Korrelate der Bedingungsgleichungen, das heißt die Zahlen \(A,B,C\) etc., die den Gleichungen (12) genügen, abgeleitet werden; zweitens müssen diese Zahlen in die Gleichungen (10) eingesetzt werden. Eine auf diese Weise hervorgehende Ausgleichung kann als \textit{vollkommen} oder \textit{vollständig} bezeichnet werden, um sie von einer \textit{unvollkommenen} oder \textit{unvollständigen} Ausgleichung zu unterscheiden. Mit Letzterer bezeichnen wir Ausgleichungen, die zwar aus denselben Gleichungen (10) hervorgehen, dabei aber von eingesetzten Werten der Größen \(A,B,C\) etc. ausgehen, die den Gleichungen (12) nicht genügen, also nur einigen von ihnen oder gar keiner. Änderungen der Beobachtungen, die sich nicht durch die Formeln (10) erfassen lassen, sind sowohl von der vorliegenden Untersuchung als auch von der Bezeichnung “Ausgleichungen” ausgeschlossen. Da, soweit die Gleichungen (10) gelten, die Gleichungen (13) den Gleichungen (12) völlig gleichwertig sind, lässt sich der Unterschied auch so ausdrücken: \SourceLeaf{082}
Vollständig ausgeglichene Beobachtungen genügen allen Bedingungsgleichungen \(X=0,\allowbreak Y=0,\allowbreak Z=0\) etc.; unvollständig ausgeglichene Beobachtungen genügen entweder keiner oder zumindest nicht allen. Eine Ausgleichung also, die allen Bedingungsgleichungen genügt, ist notwendig vollständig.

\Article{19}
Da aus dem Begriff der Ausgleichung selbst folgt, dass die Kombination zweier Ausgleichungen wiederum eine Ausgleichung bildet, ist leicht einzusehen, dass es keinen Unterschied macht, ob die Regeln zur Bestimmung einer vollkommenen Ausgleichung unmittelbar auf die ursprünglichen Beobachtungen angewandt werden oder auf Beobachtungen, die bereits unvollständig ausgeglichen worden sind.

Es mögen nämlich \(-\theta,-\theta^{\prime},-\theta^{\prime\prime}\) etc. ein System unvollständiger Ausgleichungen bilden, das aus den Formeln (I) hervorgegangen ist:
\[
\begin{aligned}
\theta p&=A^{0}a+B^{0}b+C^{0}c+\text{etc.}\\
\theta^{\prime}p^{\prime}&=A^{0}a^{\prime}+B^{0}b^{\prime}+C^{0}c^{\prime}+\text{etc.}\\
\theta^{\prime\prime}p^{\prime\prime}&=A^{0}a^{\prime\prime}+B^{0}b^{\prime\prime}+C^{0}c^{\prime\prime}+\text{etc.}\\
&\text{etc.}
\end{aligned}
\]
Da vorausgesetzt wird, dass die durch diese Ausgleichungen veränderten Beobachtungen nicht allen Bedingungsgleichungen genügen, seien \(\mathfrak A^*,\mathfrak B^*,\mathfrak C^*\) etc. die Werte, die \(X,Y,Z\) etc. beim Einsetzen jener Beobachtungen annehmen. Zu suchen sind Zahlen \(A^*,B^*,C^*\) etc., die den Gleichungen (II) genügen:
\[
\begin{aligned}
\mathfrak A^*&=A^*[aa]+B^*[ab]+C^*[ac]+\text{etc.}\\
\mathfrak B^*&=A^*[ab]+B^*[bb]+C^*[bc]+\text{etc.}\\
\mathfrak C^*&=A^*[ac]+B^*[bc]+C^*[cc]+\text{etc.}
\end{aligned}
\]
etc. Ist dies geschehen, so wird eine vollständige\textperiodcentered\ Ausgleichung der so veränderten Beobachtungen durch die neuen Änderungen \(-\kappa,-\kappa^{\prime},-\kappa^{\prime\prime}\) etc. bewirkt, wobei \(\kappa,\kappa^{\prime},\kappa^{\prime\prime}\) etc. nach den Formeln (III) zu berechnen sind:
\[
\begin{aligned}
\kappa p&=A^*a+B^*b+C^*c+\text{etc.}\\
\kappa^{\prime}p^{\prime}&=A^*a^{\prime}+B^*b^{\prime}+C^*c^{\prime}+\text{etc.}\\
\kappa^{\prime\prime}p^{\prime\prime}&=A^*a^{\prime\prime}+B^*b^{\prime\prime}+C^*c^{\prime\prime}+\text{etc.}
\end{aligned}
\]
Untersuchen wir nun, wie diese Korrekturen mit der vollständigen Ausgleichung der ursprünglichen\SourceLeaf{083}
Beobachtungen zusammenhängen. Zunächst ist offenbar
\[
\begin{aligned}
\mathfrak A^*&=\mathfrak A-a\theta-a^{\prime}\theta^{\prime}-a^{\prime\prime}\theta^{\prime\prime}-\text{etc.}\\
\mathfrak B^*&=\mathfrak B-b\theta-b^{\prime}\theta^{\prime}-b^{\prime\prime}\theta^{\prime\prime}-\text{etc.}\\
\mathfrak C^*&=\mathfrak C-c\theta-c^{\prime}\theta^{\prime}-c^{\prime\prime}\theta^{\prime\prime}-\text{etc.}
\end{aligned}
\]
etc. Setzen wir in diesen Gleichungen für \(\theta,\theta^{\prime},\theta^{\prime\prime}\) etc. die Werte aus (I) sowie für \(\mathfrak A^*,\mathfrak B^*,\mathfrak C^*\) etc. die Werte aus (II) ein, so erhalten wir
\[
\begin{aligned}
\mathfrak A&=(A^{0}+A^*)[aa]+(B^{0}+B^*)[ab]+(C^{0}+C^*)[ac]+\text{etc.}\\
\mathfrak B&=(A^{0}+A^*)[ab]+(B^{0}+B^*)[bb]+(C^{0}+C^*)[bc]+\text{etc.}\\
\mathfrak C&=(A^{0}+A^*)[ac]+(B^{0}+B^*)[bc]+(C^{0}+C^*)[cc]+\text{etc.}
\end{aligned}
\]
etc.; daraus folgt, dass die Korrelate der Bedingungsgleichungen, die den Gleichungen (12) genügen, gegeben sind durch
\[
A=A^{0}+A^*,\quad B=B^{0}+B^*,\quad C=C^{0}+C^*\ \text{etc.}
\]
Daraus wiederum folgt aus den Gleichungen (10), I und III,
\[
\varepsilon=\theta+\kappa,\quad\varepsilon^{\prime}=\theta^{\prime}+\kappa^{\prime}\quad\varepsilon^{\prime\prime}=\theta^{\prime\prime}+\kappa^{\prime\prime}\ \text{etc.}
\]
das heißt: Die vollständige Ausgleichung der Beobachtungen ist dieselbe, ob sie unmittelbar berechnet wird oder mittelbar, ausgehend von einer unvollständigen Ausgleichung.

\Article{20}
Ist die Anzahl der Bedingungsgleichungen sehr groß, so kann die unmittelbare Elimination zur Bestimmung der Korrelate \(A,B,C\) etc. so langwierig werden, dass die Geduld des Rechnenden dafür nicht ausreicht. Dann kann es häufig zweckmäßig sein, mithilfe des Lehrsatzes im vorhergehenden Artikel durch sukzessive Annäherungen eine vollständige Ausgleichung zu ermitteln. Man teile die Bedingungsgleichungen in zwei oder mehrere Klassen ein und bestimme zunächst eine Ausgleichung, durch die den Gleichungen der ersten Klasse genügt wird, während die übrigen außer Betracht bleiben. Danach behandle man die durch diese Ausgleichung geänderten Beobachtungen so, dass nur die Gleichungen der zweiten Klasse berücksichtigt werden. Allgemein gesprochen wird die Anwendung des zweiten Ausgleichungssystems die Übereinstimmung mit den Gleichungen der ersten Klasse stören; wenn also nur zwei Klassen gebildet wurden, kehren wir zu den Gleichungen der ersten Klasse zurück und ermitteln ein drittes System, das ihnen genügt. Dann unterziehen wir die dreimal korrigierten Beobachtungen einer vierten Ausgleichung,
\SourceLeaf{084}
bei der nur die Gleichungen der zweiten Klasse berücksichtigt werden. Auf diese Weise erhalten wir abwechselnd, bald die erste, bald die zweite Klasse berücksichtigend, stetig abnehmende Ausgleichungen; und wenn die Einteilung sachkundig vorgenommen wurde, werden wir nach wenigen Iterationen stabile Werte erreichen. Sind mehr als zwei Klassen gebildet worden, verhält es sich ähnlich: Die einzelnen Klassen gehen nacheinander in die Rechnung ein, nach der letzten geht wieder die erste in die Rechnung ein und so weiter. Doch soll es hier genügen, dieses Verfahren angedeutet zu haben; seine Wirksamkeit wird sicherlich in hohem Maße von einer sachkundigen Anwendung abhängen.

\Article{21}
Es bleibt noch, den Beweis des in Art. 8 vorausgesetzten Lemmas zu ergänzen; der Deutlichkeit halber werden wir dabei jedoch andere, diesem Gegenstand besser angepasste Bezeichnungen verwenden.

Seien also \(x^{0},x^{\prime},x^{\prime\prime},x^{\prime\prime\prime}\) etc. Unbestimmte, und es werde angenommen, dass sich aus den Gleichungen
\[
\begin{aligned}
n^{00}x^{0}+n^{01}x^{\prime}+n^{02}x^{\prime\prime}+n^{03}x^{\prime\prime\prime}+\text{etc.}&=X^{0}\\
n^{10}x^{0}+n^{11}x^{\prime}+n^{12}x^{\prime\prime}+n^{13}x^{\prime\prime\prime}+\text{etc.}&=X^{\prime}\\
n^{20}x^{0}+n^{21}x^{\prime}+n^{22}x^{\prime\prime}+n^{23}x^{\prime\prime\prime}+\text{etc.}&=X^{\prime\prime}\\
n^{30}x^{0}+n^{31}x^{\prime}+n^{32}x^{\prime\prime}+n^{33}x^{\prime\prime\prime}+\text{etc.}&=X^{\prime\prime\prime}\\
\text{etc.}&
\end{aligned}
\]
durch Elimination die folgenden Gleichungen ergeben:
\[
\begin{aligned}
N^{00}X^{0}+N^{01}X^{\prime}+N^{02}X^{\prime\prime}+N^{03}X^{\prime\prime\prime}+\text{etc.}&=x^{0}\\
N^{10}X^{0}+N^{11}X^{\prime}+N^{12}X^{\prime\prime}+N^{13}X^{\prime\prime\prime}+\text{etc.}&=x^{\prime}\\
N^{20}X^{0}+N^{21}X^{\prime}+N^{22}X^{\prime\prime}+N^{23}X^{\prime\prime\prime}+\text{etc.}&=x^{\prime\prime}\\
N^{30}X^{0}+N^{31}X^{\prime}+N^{32}X^{\prime\prime}+N^{33}X^{\prime\prime\prime}+\text{etc.}&=x^{\prime\prime\prime}\\
\text{etc.}&
\end{aligned}
\]

Setzen wir nun in die erste und zweite Gleichung des zweiten Systems die Werte der Größen \(X,X^{\prime},X^{\prime\prime},X^{\prime\prime\prime}\) etc. aus dem ersten System ein, so erhalten wir
\[
\begin{aligned}
x^{0}={}&N^{00}(n^{00}x^{0}+n^{01}x^{\prime}+n^{02}x^{\prime\prime}+n^{03}x^{\prime\prime\prime}+\text{etc.})\\
&+N^{01}(n^{10}x^{0}+n^{11}x^{\prime}+n^{12}x^{\prime\prime}+n^{13}x^{\prime\prime\prime}+\text{etc.})\\
&+N^{02}(n^{20}x^{0}+n^{21}x^{\prime}+n^{22}x^{\prime\prime}+n^{23}x^{\prime\prime\prime}+\text{etc.})\\
&+N^{03}(n^{30}x^{0}+n^{31}x^{\prime}+n^{32}x^{\prime\prime}+n^{33}x^{\prime\prime\prime}+\text{etc.})\quad\text{etc.}
\end{aligned}
\]
\SourceLeaf{085}
und außerdem
\[
\begin{aligned}
x^{\prime}={}&N^{10}(n^{00}x^{0}+n^{01}x^{\prime}+n^{02}x^{\prime\prime}+n^{03}x^{\prime\prime\prime}+\text{etc.})\\
&+N^{11}(n^{10}x^{0}+n^{11}x^{\prime}+n^{12}x^{\prime\prime}+n^{13}x^{\prime\prime\prime}+\text{etc.})\\
&+N^{12}(n^{20}x^{0}+n^{21}x^{\prime}+n^{22}x^{\prime\prime}+n^{23}x^{\prime\prime\prime}+\text{etc.})\\
&+N^{13}(n^{30}x^{0}+n^{31}x^{\prime}+n^{32}x^{\prime\prime}+n^{33}x^{\prime\prime\prime}+\text{etc.})\quad\text{etc.}
\end{aligned}
\]

Da jede dieser Gleichungen offensichtlich eine identische Gleichung sein muss, können wir sowohl in der ersten als auch in der zweiten für \(x^{0},x^{\prime},x^{\prime\prime},x^{\prime\prime\prime}\) etc. beliebige bestimmte Werte einsetzen. In die erste setzen wir
\[
x^{0}=N^{10},\quad x^{\prime}=N^{11},\quad x^{\prime\prime}=N^{12},\quad x^{\prime\prime\prime}=N^{13}\quad\text{etc.}
\]
in die zweite hingegen
\[
x^{0}=N^{00},\quad x^{\prime}=N^{01},\quad x^{\prime\prime}=N^{02},\quad x^{\prime\prime\prime}=N^{03}\quad\text{etc.}
\]
Nach dieser Substitution ergibt die Subtraktion
\[
\begin{aligned}
N^{10}-N^{01}={}&(N^{00}N^{11}-N^{10}N^{01})(n^{01}-n^{10})\\
&+(N^{00}N^{12}-N^{10}N^{02})(n^{02}-n^{20})\\
&+(N^{00}N^{13}-N^{10}N^{03})(n^{03}-n^{30})\\
&+\text{etc.}\\
&+(N^{01}N^{12}-N^{11}N^{02})(n^{12}-n^{21})\\
&+(N^{01}N^{13}-N^{11}N^{03})(n^{13}-n^{31})\\
&+\text{etc.}\\
&+(N^{02}N^{13}-N^{12}N^{03})(n^{23}-n^{32})\\
&+\text{etc. etc.}
\end{aligned}
\]
Diese Gleichung kann auch in der Form
\[
N^{10}-N^{01}=\Sigma(N^{0\alpha}N^{1\beta}-N^{1\alpha}N^{0\beta})(n^{\alpha\beta}-n^{\beta\alpha})
\]
dargestellt werden, wobei \(\alpha\beta\) alle Kombinationen ungleicher Indizes bezeichnen.

Hieraus folgt, dass, wenn
\[
\begin{aligned}
&n^{01}=n^{10},\quad n^{02}=n^{20},\quad n^{03}=n^{30}\\
&n^{12}=n^{21},\quad n^{13}=n^{31},\quad n^{23}=n^{32},\quad\text{etc.}
\end{aligned}
\]
oder allgemeiner \(n^{\alpha\beta}=n^{\beta\alpha}\) gilt, auch
\[
N^{10}=N^{01}
\]
\SourceLeaf{086}
gelten wird. Da die Reihenfolge der Unbestimmten in den vorgelegten Gleichungen beliebig ist, gilt unter jener Voraussetzung offenbar allgemein
\[
N^{\alpha\beta}=N^{\beta\alpha}
\]

\Article{22}
Da die in dieser Abhandlung dargestellte Methode besonders häufig und bequem bei Rechnungen der höheren Geodäsie angewandt wird, hoffen wir, dass die Leser eine Erläuterung der Regeln anhand einiger Beispiele aus diesem Gebiet begrüßen werden.

Die Bedingungsgleichungen zwischen den Winkeln eines Dreieckssystems sind hauptsächlich aus drei Quellen zu gewinnen.

\par\noindent\textbf{I.} Die Summe der Horizontalwinkel, die um denselben Scheitel einen vollen Horizontumlauf bilden, muss vier rechten Winkeln gleich sein.

\par\noindent\textbf{II.} Die Summe der drei Winkel in jedem Dreieck ist einer gegebenen Größe gleich, denn wenn das Dreieck auf einer gekrümmten Fläche liegt, lässt sich der Überschuss dieser Summe über zwei rechte Winkel so genau berechnen, dass er als absolut genau gelten kann.

\par\noindent\textbf{III.} Die dritte Quelle ist das Verhältnis der Seiten in Dreiecken, die eine geschlossene Kette bilden. Ist eine Reihe von Dreiecken so verbunden, dass das zweite Dreieck eine Seite \(a\) mit dem ersten und eine andere, \(b\), mit dem dritten gemeinsam hat; ebenso das vierte Dreieck eine Seite \(c\) mit dem dritten und eine Seite \(d\) mit dem fünften, und so fort bis zum letzten Dreieck, dessen gemeinsame Seite mit dem vorhergehenden Dreieck \(k\) und dessen weitere gemeinsame Seite mit dem ersten Dreieck wiederum \(l\) ist, so sind die Werte der Verhältnisse \(\frac al,\allowbreak\frac ba,\allowbreak\frac cb,\allowbreak\frac dc\ .\ .\ .\ .\ \frac lk\) nach bekannten Methoden jeweils aus den beiden Winkeln aufeinanderfolgender Dreiecke bekannt, die den gemeinsamen Seiten gegenüberliegen. Da das Produkt dieser Brüche \(=1\) sein muss, ergibt sich eine Bedingungsgleichung zwischen den Sinus dieser Winkel (wobei diese Winkel, falls die Dreiecke auf einer gekrümmten Fläche liegen, jeweils um den dritten Teil des sphärischen oder sphäroidischen Exzesses zu vermindern sind).

In komplizierteren Dreiecksnetzen kommt es jedoch häufig vor, dass mehr Bedingungsgleichungen zweiter und dritter Art auftreten, als beibehalten werden dürfen, weil ein Teil davon bereits in den übrigen enthalten ist. Seltener ist der Fall, dass den Bedingungsgleichungen zweiter Art ähnliche Gleichungen für Figuren mit mehr Seiten hinzugefügt werden müssen, nämlich nur dann; wenn \SourceLeaf{087}
Vielecke gebildet werden, die durch Messungen nicht in Dreiecke zerlegt sind. Auf diese Dinge, die dem gegenwärtigen Gegenstand zu fern liegen, werden wir bei anderer Gelegenheit ausführlicher eingehen. Einen Hinweis dürfen wir jedoch nicht übergehen: Soll unsere Theorie rein und streng angewandt werden, setzt sie voraus, dass die durch \(v,v^{\prime},v^{\prime\prime}\) etc. bezeichneten Größen tatsächlich entweder unmittelbar beobachtet oder aus Beobachtungen so hergeleitet sind, dass sie voneinander unabhängig bleiben, oder wenigstens als unabhängig angesehen werden können. In der üblichen Praxis beobachtet man die Winkel der Dreiecke selbst; sie können daher als \(v,v^{\prime},v^{\prime\prime}\) etc. angesetzt werden. Wir müssen jedoch beachten, dass bei einem System, das zusätzlich Dreiecke enthält, deren Winkel nicht unmittelbar beobachtet wurden, sondern als Summen oder Differenzen tatsächlich beobachteter Winkel entstehen, diese nicht zu den beobachteten Größen gezählt werden dürfen; vielmehr muss ihre zusammengesetzte Form in den Rechnungen beibehalten werden. Anders verhält es sich bei einer Beobachtungsweise ähnlich derjenigen des berühmten \textsc{Struve} (Astronomische Nachrichten II, S. 431), bei der die Richtungen der einzelnen Seiten, die von demselben Scheitel ausgehen, durch Vergleich mit ein und derselben willkürlichen Richtung bestimmt werden. Dann sind eben diese Winkel als \(v,v^{\prime},v^{\prime\prime}\) etc. anzusetzen; dadurch treten alle Dreieckswinkel in Differenzenform auf, und die Bedingungsgleichungen erster Art, denen von Natur aus von selbst genügt wird, entfallen als überflüssig. Die Beobachtungsweise, die ich selbst bei der in den vorangegangenen Jahren abgeschlossenen Triangulation befolgt habe, unterscheidet sich zwar sowohl von der ersten als auch von der zweiten; in ihrer Wirkung lässt sie sich jedoch der zweiten gleichsetzen. Daher müssen an jeder Station die von dort ausgehenden Seitenrichtungen, die von einer gleichsam willkürlich gewählten Anfangsrichtung aus gezählt werden, als Größen \(v,v^{\prime},v^{\prime\prime}\) etc. angesetzt werden. Wir werden nun zwei Beispiele durcharbeiten: eines gehört zur ersten, das andere zur zweiten Beobachtungsweise.

\Article{23}
Das Werk des verehrten \textsc{de Krayenhof}, \textit{Précis historique des opérations trigonométriques faites en Hollande}, liefert uns das erste Beispiel. Wir werden denjenigen Teil des Dreiecksnetzes der Ausgleichung unterwerfen, der zwischen den neun Punkten Harlingen, Sneek, Oldeholtpade, Ballum, Leeuwarden, Dockum, Drachten, Oosterwolde und Gröningen liegt. Zwischen diesen Punkten bilden sich neun Dreiecke, die in jenem Werk mit den Nummern 121, 122, 123, 124, 125, 127, 128, 131 und 132 bezeichnet sind. Ihre Winkel, von uns durch die vorangestellten Indizes unterschieden, wurden nach der Tabelle auf S. 77–81 wie folgt beobachtet:
\SourceLeaf{088}
\begin{center}
\begin{tabular}{r l l r r r}
\multicolumn{6}{c}{Dreieck 121.}\\[5pt]
0.&Harlingen&. . . . .&\(50^{0}\)&\(58^{\prime}\)&\(15^{\prime\prime}238\)\\
1.&Leeuwarden&. . .&82&47&15,351\\
2.&Ballum&. . . . . . .&46&14&27,202
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{r l l r r r}
\multicolumn{6}{c}{Dreieck 122.}\\[5pt]
3.&Harlingen&. . . . .&51&5&39,717\\
4.&Sneek&. . . . . . . .&70&48&33,445\\
5.&Leeuwarden&. . .&58&5&48,707
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{r l l r r r}
\multicolumn{6}{c}{Dreieck 123.}\\[5pt]
6.&Sneek&. . . . . . . .&49&30&40,051\\
7.&Drachten&. . . . . .&42&52&59,382\\
8.&Leeuwarden&. . .&87&36&21,057
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{r l l r r r}
\multicolumn{6}{c}{Dreieck 124.}\\[5pt]
9.&Sneek&. . . . . . . .&45&36&7,492\\
10.&Oldeholtpade&. . .&67&52&0,048\\
11.&Drachten&. . . . .&66&31&56,513
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{r l l r r r}
\multicolumn{6}{c}{Dreieck 125.}\\[5pt]
12.&Drachten&. . . . . .&53&55&24,745\\
13.&Oldeholtpade&. . .&47&48&52,580\\
14.&Oosterwolde&. . .&78&15&42,347
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{r l l r r r}
\multicolumn{6}{c}{Dreieck 127.}\\[5pt]
15.&Leeuwarden&. . .&59&24&0,645\\
16.&Dockum&. . . . . .&76&34&9,021\\
17.&Ballum&. . . . . . .&44&1&51,040
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{r l l r r r}
\multicolumn{6}{c}{Dreieck 128.}\\[5pt]
18.&Leeuwarden&. . .&72&6&32,043\\
19.&Drachten&. . . . . .&46&53&27,163\\
20.&Dockum&. . . . . .&61&0&4,494
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{r l l r r r}
\multicolumn{6}{c}{Dreieck 131.}\\[5pt]
21.&Dockum&. . . . . .&57&1&55,292\\
22.&Drachten&. . . . . .&83&33&14,515\\
23.&Gröningen&. . . . .&39&24&52,397
\end{tabular}
\end{center}
\SourceLeaf{089}
\begin{center}
\begin{tabular}{r l l r r r}
\multicolumn{6}{c}{Dreieck 132.}\\[5pt]
24.&Oosterwolde&. . .&\(81^{0}\)&\(54^{\prime}\)&\(17^{\prime\prime}447\)\\
25.&Gröningen&. . . . .&31&52&46,094\\
26.&Drachten&. . . . .&66&12&57.246
\end{tabular}
\end{center}

Die Betrachtung der Verknüpfung dieser Dreiecke zeigt, dass unter den 27 Winkeln, deren Näherungswerte durch Beobachtung bekannt geworden sind, 13 Bedingungsgleichungen bestehen: nämlich zwei der ersten, neun der zweiten und zwei der dritten Art. Es ist jedoch nicht nötig, hier alle diese Gleichungen in ihrer endlichen Form anzuschreiben, da für die Rechnungen nur die in der allgemeinen Theorie mit \(\mathfrak A,a,a^{\prime},a^{\prime\prime}\) usw., \(\mathfrak B,b,b^{\prime},b^{\prime\prime}\) usw. bezeichneten Größen erforderlich sind. Daher schreiben wir an ihrer Stelle sogleich die oben mit (13) bezeichneten Gleichungen an, die diese Größen vor Augen stellen; statt der Zeichen \(\varepsilon,\varepsilon^{\prime},\varepsilon^{\prime\prime}\) usw. schreiben wir hier einfach \((0),(1).\ (2)\) usw.

Auf diese Weise entsprechen den beiden Bedingungsgleichungen erster Art die folgenden Gleichungen:
\[
\begin{aligned}
(1)+(5)+(8)+(15)+(18)&=-2^{\prime\prime}197\\
(7)+(11)+(12)+(19)+(22)+(26)&=-0^{\prime\prime}436
\end{aligned}
\]

Wir finden der Reihe nach die sphäroidischen Exzesse der neun Dreiecke: \(1^{\prime\prime}749;\allowbreak1^{\prime\prime}147;\allowbreak1^{\prime\prime}243;\allowbreak1^{\prime\prime}698;\allowbreak0^{\prime\prime}873;\allowbreak1^{\prime\prime}167;\allowbreak1^{\prime\prime}104;\allowbreak2^{\prime\prime}161;\allowbreak1^{\prime\prime}403\). Somit lautet die erste Bedingungsgleichung zweiter Art wie folgt\footnote{. In diesem Beispiel ziehen wir es vor, die Indizes durch arabische Ziffern auszudrücken.}: \(v^{(0)}+v^{(1)}+v^{(2)}-180^{0}\,0^{\prime}\,1^{\prime\prime}749=0\), und die übrigen ergeben sich entsprechend; daraus erhalten wir die folgenden neun Gleichungen:
\[
\begin{aligned}
(0)+(1)+(2)&=-3^{\prime\prime}958\\
(3)+(4)+(5)&=+0{,}722\\
(6)+(7)+(8)&=-0{,}753\\
(9)+(10)+(11)&=+2{,}355\\
(12)+(13)+(14)&=-1{,}201\\
(15)+(16)+(17)&=-0{,}461\\
(18)+(19)+(20)&=+2{,}596\\
(21)+(22)+(23)&=+0{,}043\\
(24)+(25)+(26)&=-0{,}616
\end{aligned}
\]
Die Bedingungsgleichungen dritter Art lassen sich bequemer in logarithmischer Form darstellen; die erste lautet daher
\SourceLeaf{090}
\[
\begin{aligned}
&\log\sin(v^{(0)}-0^{\prime\prime}583)-\log\sin(v^{(2)}-0^{\prime\prime}583)\\
&\quad-\log\sin(v^{(3)}-0^{\prime\prime}382)+\log\sin(v^{(4)}-0^{\prime\prime}382)\\
&\quad-\log\sin(v^{(6)}-0^{\prime\prime}414)+\log\sin(v^{(7)}-0^{\prime\prime}414)\\
&\quad-\log\sin(v^{(16)}-0^{\prime\prime}389)+\log\sin(v^{(17)}-0^{\prime\prime}389)\\
&\quad-\log\sin(v^{(19)}-0^{\prime\prime}368)+\log\sin(v^{(20)}-0^{\prime\prime}368)=0
\end{aligned}
\]
Es scheint überflüssig, die andere Gleichung in endlicher Form anzuschreiben. Diesen beiden Gleichungen entsprechen die folgenden, wobei jeder einzelne Koeffizient auf die siebte Stelle der Briggschen Logarithmen bezogen ist:
\[
\begin{aligned}
&17{,}068(0)-20{,}174(2)-16{,}993(3)+7{,}328(4)\\
&\quad-17{,}976(6)+22{,}672(7)-5{,}028(16)+21{,}780(17)\\
&\quad-19{,}710(19)+11{,}671(20)=-371\\[5pt]
&17{,}976(6)-0{,}880(8)-20{,}617(9)+8{,}564(10)\\
&\quad-19{,}082(13)+4{,}375(14)+6{,}798(18)-11{,}671(20)\\
&\quad+13{,}657(21)-25{,}620(23)-2{,}995(24)+33{,}854(25)=+370
\end{aligned}
\]

Da kein Grund angegeben ist, den Beobachtungen ungleiche Gewichte beizulegen, setzen wir \(p^{(0)}=p^{(1)}=p^{(2)}\text{etc.}=1\). Bezeichnen wir die Korrelate der Bedingungsgleichungen in der Reihenfolge, in der wir die ihnen entsprechenden Gleichungen angegeben haben, mit \(A,\allowbreak B,\allowbreak C,\allowbreak D,\allowbreak E,\allowbreak F,\allowbreak G,\allowbreak H,\allowbreak I,\allowbreak K,\allowbreak L,\allowbreak M,\allowbreak N\), so ergeben sich zu ihrer Bestimmung die folgenden Gleichungen:
\[
\begin{aligned}
-2^{\prime\prime}197&=5A+C+D+E+H+I+5{,}917N\\
-0{,}436&=6B+E+F+G+I+K+L+2{,}962M\\
-3{,}958&=A+3C-3{,}106M\\
+0{,}722&=A+3D-9{,}665M\\
-0{,}753&=A+B+3E+4{,}696M+17{,}096N\\
+2{,}355&=B+3F-12{,}053N\\
-1{,}201&=B+3G-14{,}707N\\
-0{,}461&=A+3H+16{,}752M\\
+2{,}596&=A+B+3I-8{,}039M-4{,}874N\\
+0{,}043&=B+3K-11{,}963N\\
-0{,}616&=B+3L+30{,}859N\\
-371&=+2{,}962B-3{,}106C-9{,}665D+4{,}696E\\
&\quad+16{,}752H-8{,}039I+2902{,}27M-459{,}33N\\
+370&=+5{,}917A+17{,}096E-12{,}053F-14{,}707G\\
&\quad-4{,}874I-11{,}963K+30{,}859L-459{,}33M+3385{,}96N
\end{aligned}
\]
\SourceLeaf{091}

Durch Elimination erhalten wir:
\[
\begin{array}{r@{\;}c@{\;}l|r@{\;}c@{\;}l}
A&=&-0{,}598&H&=&+0{,}659\\
B&=&-0{,}255&I&=&+1{,}050\\
C&=&-1{,}234&K&=&+0{,}577\\
D&=&+0{,}086&L&=&-1{,}351\\
E&=&-0{,}477&M&=&-0{,}109792\\
F&=&+1{,}351&N&=&+0{,}119681\\
G&=&+0{,}271&&&
\end{array}
\]
Schließlich ergeben sich die wahrscheinlichsten Fehler aus den Formeln
\[
\begin{aligned}
(0)&=C+17{,}068M\\
(1)&=A+C\\
(2)&=C-20{,}174M\\
(3)&=D-16{,}993M
\end{aligned}
\]
usw., woraus wir die folgenden Zahlenwerte erhalten; zum Vergleich fügen wir, mit umgekehrten Vorzeichen, die Korrekturen hinzu, die der verehrte \textsc{de Krayenhof} an den Beobachtungen angebracht hat:
\[
\begin{array}{r@{\;}c@{\;}r|r||r@{\;}c@{\;}r|r}
&&&\text{\textsc{de Kr.}}&&&&\text{\textsc{de Kr.}}\\[4pt]
(0)&=&-3^{\prime\prime}108&-2^{\prime\prime}090&(14)&=&+0^{\prime\prime}795&+2^{\prime\prime}400\\
(1)&=&-1{,}832&+0{,}116&(15)&=&+0{,}061&+1{,}273\\
(2)&=&+0{,}981&-1{,}982&(16)&=&+1{,}211&+5{,}945\\
(3)&=&+1{,}952&+1{,}722&(17)&=&-1{,}732&-7{,}674\\
(4)&=&-0.719&+2{,}848&(18)&=&+1{,}265&+1{,}876\\
(5)&=&-0{,}512&-3{,}848&(19)&=&+2{,}959&+6{,}251\\
(6)&=&+3{,}648&-0{,}137&(20)&=&-1{,}628&-5{,}530\\
(7)&=&-3{,}221&+1{,}000&(21)&=&+2{,}211&+3{,}486\\
(8)&=&-1{,}180&-1{,}614&(22)&=&+0{,}322&-3{,}454\\
(9)&=&-1{,}116&0&(23)&=&-2{,}489&0\\
(10)&=&+2{,}376&+5.928&(24)&=&-1{,}709&+0{,}400\\
(11)&=&+1{,}096&-3{,}570&(25)&=&+2{,}701&+2.054\\
(12)&=&+0{,}016&+2{,}414&(26)&=&-1{,}606&-3{,}077\\
(13)&=&-2{,}013&-6{,}014&&&&
\end{array}
\]
\SourceLeaf{092}

{\rightskip=0pt plus 1em Die Summe der Quadrate unserer Ausgleichungen ergibt sich zu \(=97{,}8845\). Daher beträgt der mittlere Fehler, soweit er sich aus den 27 beobachteten Winkeln ableiten lässt,\par}
\[
=\BareRoot{\frac{97{,}8845}{13}}=2^{\prime\prime}7440
\]

Die Summe der Quadrate der Änderungen, die der verehrte \textsc{de Krayenhof} selbst an den beobachteten Winkeln angebracht hat, ergibt sich zu \(=341{,}4201\).

\Article{24}
Ein zweites Beispiel liefern die Dreiecke zwischen fünf Punkten der hannoverschen Triangulation: Falkenberg, Breithorn, Hauselberg, Wulfsode und Wilsede. Beobachtet wurden die Richtungen\footnote{Die Bezugsrichtungen, auf die sich die einzelnen Richtungen beziehen, gelten hier als beliebig, obwohl sie tatsächlich mit den Meridianlinien der Stationen zusammenfallen. Die Beobachtungen werden später vollständig veröffentlicht; vorerst findet sich die Figur in \textit{Astronomische Nachrichten}, Bd. I, S. 441.}:
\begin{center}
\begin{tabular}{r l l r r r}
\multicolumn{6}{c}{Bei der Station \textit{Falkenberg}}\\[5pt]
0.&Wilsede&. . . . .&\(187^{0}\)&\(47^{\prime}\)&\(30^{\prime\prime}311\)\\
1.&Wulfsode&. . . .&225&9&39,676\\
2.&Hauselberg&. . .&266&13&56,239\\
3.&Breithorn&. . . .&274&14&43,634
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{r l l r r r}
\multicolumn{6}{c}{Bei der Station \textit{Breithorn}}\\[5pt]
4.&Falkenberg&. . .&94&33&40,755\\
5.&Hauselberg&. . .&122&51&23,054\\
6.&Wilsede&. . . . .&150&18&35,100
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{r l l r r r}
\multicolumn{6}{c}{Bei der Station \textit{Hauselberg}}\\[5pt]
7.&Falkenberg&. . .&86&29&6,872\\
8.&Wilsede&. . . . .&154&37&9,624\\
9.&Wulfsode&. . . .&189&2&56,376\\
10.&Breithorn&. . . .&302&47&37,732
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{r l l r r r}
\multicolumn{6}{c}{Bei der Station \textit{Wulfsode}}\\[5pt]
11.&Hauselberg&. . .&9&5&36,593\\
12.&Falkenberg&. . .&45&27&33,556\\
13.&Wilsede&. . . . .&118&44&13,159
\end{tabular}
\end{center}
\SourceLeaf{093}
\begin{center}
\begin{tabular}{r l l r r r}
\multicolumn{6}{c}{Bei der Station \textit{Wilsede}}\\[5pt]
14.&Falkenberg&. . .&\(7^{0}\)&\(51^{\prime}\)&\(1^{\prime\prime}027\)\\
15.&Wulfsode&. . . .&298&29&49,519\\
16.&Breithorn&. . . .&330&3&7,392\\
17.&Hauselberg&. . .&334&25&26,746
\end{tabular}
\end{center}

Aus diesen Beobachtungen lassen sich sieben Dreiecke bilden.
\begin{center}
\begin{tabular}{l l r r r}
\multicolumn{5}{c}{Dreieck I.}\\[5pt]
Falkenberg&. . . . . .&\(8^{0}\)&\(0^{\prime}\)&\(47^{\prime\prime}395\)\\
Breithorn&. . . . . . .&28&17&42,299\\
Hauselberg&. . . . . .&143&41&29,140
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{l l r r r}
\multicolumn{5}{c}{Dreieck II.}\\[5pt]
Falkenberg&. . . . . .&86&27&13,323\\
Breithorn&. . . . . . .&55&44&54,345\\
Wilsede&. . . . . . . .&37&47&53.635
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{l l r r r}
\multicolumn{5}{c}{Dreieck III.}\\[5pt]
Falkenberg&. . . . . .&41&4&16,563\\
Hauselberg&. . . . . .&102&33&49,504\\
Wulfsode&. . . . . . .&36&21&56,963
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{l l r r r}
\multicolumn{5}{c}{Dreieck IV.}\\[5pt]
Falkenberg&. . . . . .&78&26&25,928\\
Hauselberg&. . . . . .&68&8&2,752\\
Wilsede&. . . . . . . .&35&25&34,281
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{l l r r r}
\multicolumn{5}{c}{Dreieck V.}\\[5pt]
Falkenberg&. . . . . .&37&22&9,365\\
Wulfsode&. . . . . . .&73&16&39,603\\
Wilsede&. . . . . . . .&69&21&11,508
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{l l r r r}
\multicolumn{5}{c}{Dreieck VI.}\\[5pt]
Breithorn&. . . . . . .&27&27&12,046\\
Hauselberg&. . . . \hspace{.5em} .&148&10&28,108\\
Wilsede&. . . . . . . .&4&22&19,354
\end{tabular}
\end{center}
\SourceLeaf{094}
\begin{center}
\begin{tabular}{l l r r r}
\multicolumn{5}{c}{Dreieck VII.}\\[5pt]
Hauselberg&. . . . . .&\(34^{0}\)&\(25^{\prime}\)&\(46^{\prime\prime}752\)\\
Wulfsode&. . . . . . .&109&38&36,566\\
Wilsede&. . . . . . . .&35&55&37,227
\end{tabular}
\end{center}

Somit liegen sieben Bedingungsgleichungen zweiter Art vor (Gleichungen erster Art entfallen offenbar). Um sie herzuleiten, sind zunächst die sphäroidischen Exzesse der sieben Dreiecke zu berechnen. Dazu muss die absolute Größe wenigstens einer Seite bekannt sein: Die Seite zwischen Wilsede und Wulfsode ist 22377,94 Meter lang. Die sphäroidischen Exzesse der Dreiecke I, II, III, IV, V, VI und VII lauten daher der Reihe nach: I\(.\,.\,.\;0^{\prime\prime}202\); II\(.\,.\,.\;2^{\prime\prime}442\); III\(.\,.\,.\;1^{\prime\prime}257\); IV\(.\,.\,.\;1^{\prime\prime}919\); V\(.\,.\,.\;1^{\prime\prime}957\); VI\(.\,.\,.\;0^{\prime\prime}321\); VII\(.\,.\,.\;1^{\prime\prime}295\).

Bezeichnen wir nun die Richtungen in der oben angegebenen Reihenfolge und mit den dort zugeordneten Indizes durch \(v^{(0)},v^{(1)},v^{(2)},v^{(3)}\) usw., so lauten die Winkel des Dreiecks I
\[
v^{(3)}-v^{(2)},\quad v^{(5)}-v^{(4)},\quad 360^{0}+v^{(7)}-v^{(10)}
\]
und somit lautet die erste Bedingungsgleichung
\[
-v^{(2)}+v^{(3)}-v^{(4)}+v^{(5)}+v^{(7)}-v^{(10)}+179^{0}\,59^{\prime}\,59^{\prime\prime}798=0
\]
Entsprechend liefern die sechs übrigen Dreiecke weitere Gleichungen. Eine kurze Prüfung zeigt jedoch, dass diese sieben Gleichungen nicht unabhängig sind: Die zweite ist identisch mit der Summe der ersten, vierten und sechsten; ebenso ist die Summe der dritten und fünften identisch mit der Summe der vierten und siebten. Daher lassen wir die zweite und fünfte weg. Anstelle der verbleibenden Bedingungsgleichungen in endlicher Form schreiben wir die entsprechenden Gleichungen aus dem System (13) an und verwenden dabei (0), (1), (2) usw. für die Zeichen \(\varepsilon,\varepsilon^{\prime}\) usw.:
\[
\begin{aligned}
-1^{\prime\prime}368&=-(2)+(3)-(4)+(5)+(7)-(10)\\
+1{,}773&=-(1)+(2)-(7)+(9)-(11)+(12)\\
+1{,}042&=-(0)+(2)-(7)+(8)+(14)-(17)\\
-0{,}813&=-(5)+(6)-(8)+(10)-(16)+(17)\\
-0{,}750&=-(8)+(9)-(11)+(13)-(15)+(17)
\end{aligned}
\]

Aus dem Dreieckssystem ließen sich \textit{acht} Bedingungsgleichungen dritter Art gewinnen, denn es lassen sich sowohl Dreiergruppen aus den vier Dreiecken I, II, IV und VI als auch Dreiergruppen aus den folgenden
\SourceLeaf{095}
III, IV, V und VII zu diesem Zweck miteinander kombinieren. Eine kurze Prüfung zeigt jedoch, dass \textit{zwei} genügen, eine aus jeder dieser Gruppen, da die übrigen bereits in diesen und den vorhergehenden Bedingungsgleichungen enthalten sein müssen. Die sechste Bedingungsgleichung lautet daher
\[
\begin{aligned}
&\log\sin(v^{(3)}-v^{(2)}-0^{\prime\prime}067)-\log\sin(v^{(5)}-v^{(4)}-0^{\prime\prime}067)\\
&+\log\sin(v^{(14)}-v^{(17)}-0^{\prime\prime}640)-\log\sin(v^{(2)}-v^{(0)}-0^{\prime\prime}640)\\
&+\log\sin(v^{(6)}-v^{(5)}-0^{\prime\prime}107)-\log\sin(v^{(17)}-v^{(16)}-0^{\prime\prime}107)=0
\end{aligned}
\]
und die siebte
\[
\begin{aligned}
&\log\sin(v^{(2)}-v^{(1)}-0^{\prime\prime}419)-\log\sin(v^{(12)}-v^{(11)}-0^{\prime\prime}419)\\
&+\log\sin(v^{(14)}-v^{(17)}-0^{\prime\prime}640)-\log\sin(v^{(2)}-v^{(0)}-0^{\prime\prime}640)\\
&+\log\sin(v^{(13)}-v^{(11)}-0^{\prime\prime}432)-\log\sin(v^{(17)}-v^{(15)}-0^{\prime\prime}432)=0
\end{aligned}
\]
denen die entsprechenden Gleichungen aus dem System (13) entsprechen
\[
\begin{aligned}
+25={}&+4{,}31(0)-153{,}88(2)+149{,}57(3)+39{,}11(4)-79{,}64(5)\\
&+40{,}53(6)+31{,}90(14)+275{,}39(16)-307{,}29(17)\\
-3={}&+4{,}31(0)-24{,}16(1)+19{,}85(2)+36{,}11(11)-28{,}59(12)\\
&-7{,}52(13)+31{,}90(14)+29{,}06(15)-60{,}96(17)
\end{aligned}
\]

Wenn wir nun jeder Richtung dieselbe Sicherheit zuweisen und \(p^{(0)}=p^{(1)}=p^{(2)}\ \text{etc.}=1\) setzen, und die Korrelate der sieben Bedingungsgleichungen in der hier eingehaltenen Reihenfolge mit \(A,B,C,D,E,F,G\) bezeichnen, so sind diese aus den folgenden Gleichungen zu bestimmen:
\[
\begin{aligned}
-1{,}368={}&+6A-2B-2C-2D+184{,}72F-19{,}85G\\
+1{,}773={}&-2A+6B+2C+2E-153{,}88F-20{,}69G\\
+1{,}042={}&-2A+2B+6C-2D-2E+181{,}00F+108{,}40G\\
-0{,}813={}&-2A-2C+6D+2E-462{,}51F-60{,}96G\\
-0{,}750={}&+2B-2C+2D+6E-307{,}29F-133{,}65G\\
+25={}&+184{,}72A-153{,}88B+181{,}00C-462{,}51D-307{,}29E\\
&+224868F+16694{,}1G\\
-3={}&-19{,}85A-20{,}69B+108{,}40C-60{,}96D-133{,}65E\\
&+16694{,}1F+8752{,}39G
\end{aligned}
\]

Durch Elimination erhalten wir
\SourceLeaf{096}
\[
\begin{aligned}
A&=-0{,}225\\
B&=+0{,}344\\
C&=-0{,}088\\
D&=-0{,}171\\
E&=-0{,}323\\
F&=+0{,}000215915\\
G&=-0{,}00547462
\end{aligned}
\]

Die wahrscheinlichsten Fehler ergeben sich nun aus den Formeln:
\[
\begin{aligned}
(0)&=-C+4{,}31F+4{,}31G\\
(1)&=-B-24{,}16G\\
(2)&=-A+B+C-153{,}88F+19{,}85G
\end{aligned}
\]
usw.; daraus folgen die Zahlenwerte
\[
\begin{array}{r@{\;}l@{\qquad}|@{\qquad}r@{\;}l}
(0)=&+0^{\prime\prime}065&(9)=&+0^{\prime\prime}021\\
(1)=&-0{,}212&(10)=&+0{,}054\\
(2)=&+0{,}339&(11)=&-0{,}219\\
(3)=&-0{,}193&(12)=&+0{,}501\\
(4)=&+0{,}233&(13)=&-0{,}282\\
(5)=&-0{,}071&(14)=&-0{,}256\\
(6)=&-0{,}162&(15)=&+0{,}164\\
(7)=&-0{,}481&(16)=&+0{,}230\\
(8)=&+0{,}406&(17)=&-0{,}139
\end{array}
\]

Die Summe der Quadrate dieser Fehler ergibt sich zu \(=1{,}2288\); daher beträgt der mittlere Fehler einer Richtung, soweit er sich aus den 18 beobachteten Richtungen ableiten lässt,
\[
=\BareRoot{\frac{1{,}2288}{7}}=0^{\prime\prime}4190
\]

\Article{25}
Um auch den anderen Teil unserer Theorie durch ein Beispiel zu veranschaulichen, untersuchen wir die Genauigkeit, mit der die Seite Falkenberg–Breithorn mithilfe ausgeglichener Beobachtungen aus der Seite Wilsede–Wulfsode bestimmt wird. Die Funktion \(u\), durch die sie in diesem Fall ausgedrückt wird, lautet
\SourceLeaf{097}
\[
u=22877^{\mathrm m}94\times\frac{\sin(v^{(13)}-v^{(12)}-0^{\prime\prime}652).\sin(v^{(14)}-v^{(16)}-0^{\prime\prime}814)}{\sin(v^{(1)}-v^{(0)}-0^{\prime\prime}652).\sin(v^{(6)}-v^{(4)}-0^{\prime\prime}814)}
\]

Ihr Wert ergibt sich aus den verbesserten Werten der Richtungen \(v^{(0)},v^{(1)}\) usw. zu
\[
=26766^{\mathrm m}68
\]

Die Differentiation dieses Ausdrucks ergibt, wenn die Differentiale \(\mathrm dv^{(0)},\allowbreak\mathrm dv^{(1)}\) usw. in Bogensekunden ausgedrückt gedacht werden,
\[
\begin{aligned}
\mathrm du={}&0^{\mathrm m}16991(\mathrm dv^{(0)}-\mathrm dv^{(1)})+0^{\mathrm m}08836(\mathrm dv^{(4)}-\mathrm dv^{(6)})\\
&-0^{\mathrm m}03899(\mathrm dv^{(12)}-\mathrm dv^{(13)})+0^{\mathrm m}16731(\mathrm dv^{(14)}-\mathrm dv^{(16)})
\end{aligned}
\]

Hieraus ergibt sich ferner
\[
\begin{aligned}\relax
[al]&=-0{,}08836\\
[bl]&=+0{,}13092\\
[cl]&=-0{,}00260\\
[dl]&=+0{,}07895\\
[el]&=+0{,}03899\\
[fl]&=-40{,}1315\\
[gl]&=+10{,}9957\\
[ll]&=+0{,}13238
\end{aligned}
\]

Schließlich ergibt sich nach den oben dargelegten Methoden, wenn wir den Meter als Einheit der linearen Maße annehmen,
\[
\frac1P=0{,}08329,\quad\text{oder}\quad P=12{,}006
\]
woraus sich für den Wert der Seite Falkenberg–Breithorn ein zu erwartender mittlerer Fehler von \(=0{,}2886m\) Metern ergibt (wobei \(m\) der zu erwartende mittlere Fehler der beobachteten Richtungen, ausgedrückt in Bogensekunden, ist); nehmen wir daher den oben ermittelten Wert von \(m\) an,
\[
=0^{\mathrm m}1209
\]

Im Übrigen zeigt die Betrachtung des Dreieckssystems unmittelbar, dass der Punkt Hauselberg vollständig daraus hätte weggelassen werden können, ohne die Verbindung zwischen den Seiten Wilsede–Wulfsode und Falkenberg–Breithorn zu beeinträchtigen. Es widerspricht jedoch einer guten Methode, deshalb Beobachtungen zu \textit{unterdrücken}, die sich auf den Punkt Hauselberg beziehen\SourceLeaf{098}\footnote{Der größte Teil dieser Beobachtungen war bereits gemacht worden, bevor der Punkt Breithorn gefunden und in das System aufgenommen wurde.}, da sie sicherlich zur Erhöhung der Genauigkeit beitragen können. Um deutlicher zu zeigen, wie groß der dadurch erzielte Genauigkeitszuwachs ist, haben wir die Rechnung wiederholt und alles ausgeschlossen, was sich auf den Punkt Hauselberg bezieht; dabei entfallen acht der oben angegebenen 18 Richtungen, und die wahrscheinlichsten Fehler der übrigen ergeben sich wie folgt:
\[
\begin{array}{r@{\;}l@{\qquad}|@{\qquad}r@{\;}l}
(0)=&+0^{\prime\prime}327&(12)=&+0^{\prime\prime}206\\
(1)=&-0{,}206&(13)=&-0{,}206\\
(3)=&-0{,}121&(14)=&+0{,}327\\
(4)=&+0{,}121&(15)=&+0{,}206\\
(6)=&-0{,}121&(16)=&+0{,}121
\end{array}
\]
Der Wert der Seite Falkenberg–Breithorn ergibt sich dann zu \(=26766^{\mathrm m}63\) und weicht somit nur wenig von dem oben ermittelten Wert ab; die Gewichtsrechnung ergibt jedoch
\[
\frac1P=0{,}13082\quad\text{oder}\quad P=7{,}644
\]
und somit beträgt der zu erwartende mittlere Fehler \(=0{,}36169m\) Meter \(=0^{\mathrm m}1515\). Daraus ist ersichtlich, dass durch Hinzunahme der Beobachtungen; die sich auf den Punkt Hauselberg beziehen, das Gewicht der Bestimmung der Seite Falkenberg–Breithorn im Verhältnis von 7,644 zu 12,006, also von der Einheit zu 1.571, zugenommen hat.
\par\medskip\begin{center}\rule{.28\textwidth}{.3pt}\end{center}

\clearpage
\fancyhead[L]{\small ANZEIGEN.}
\SourceLeaf{100}
\pdfbookmark[0]{Anzeigen}{de-anzeigen}\hypertarget{de-anzeigen}{}\zlabel{de-anzeigen}
\begin{center}
{\Large\bfseries ANZEIGEN.}\par
\vspace{1.8em}
\rule{.88\textwidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad 26. Februar 1821.\par
\rule{.88\textwidth}{.3pt}
\end{center}
\pdfbookmark[1]{26. Februar 1821}{de-anzeige-1821-02-26}

Am 15. Februar wurde der Königlichen Gesellschaft von Herrn Hofrat \textsc{Gauss} eine Vorlesung übergeben mit dem Titel
\begin{center}
\textit{Theoria Combinationis observationum erroribus minimis obnoxiae, pars prior,}
\end{center}
\noindent die eine der wichtigsten Anwendungen der Wahrscheinlichkeitsrechnung zum Gegenstand hat. Alle Beobachtungen, die sich auf die Bestimmung von Größen in der sinnlich wahrnehmbaren Welt beziehen, können niemals \textit{absolute} Genauigkeit besitzen, wie genau sie auch angestellt und wie vortrefflich die verwendeten Instrumente auch sein mögen; sie bleiben stets Näherungen, die größeren oder kleineren Fehlern unterliegen. Hier sind nicht solche Fehler gemeint, deren Quellen genau bekannt sind und deren Größe sich bei bestimmten Beobachtungen jedes Mal berechnen lässt. Denn solche Fehler können und sollen von den beobachteten Größen abgezogen werden; das ist dasselbe, als wären sie gar nicht vorhanden. Ganz anders verhält es sich mit den als zufällig anzusehenden Fehlern, die aus der begrenzten Schärfe der Sinne, aus verschiedenen unvermeidlichen und keiner Regel folgenden Unvollkommenheiten der Instrumente sowie aus äußeren Störungen herrühren, die unregelmäßig (jedenfalls für uns) wirken – etwa aus dem Wallen der Atmosphäre beim Sehen oder aus dem Mangel an absoluter Festigkeit beim Aufstellen der Instrumente. Diese zufälligen Fehler, die
\SourceLeaf{101}
sich nicht der Rechnung unterwerfen lassen, können nicht \textit{beseitigt} werden; durch sorgfältige Aufmerksamkeit und durch Vervielfachung der Beobachtungen kann der Beobachter sie nur \textit{vermindern}. Nachdem der Beobachter das Seine getan hat, ist es jedoch Sache des Geometers, die Unsicherheit der Beobachtungen und der daraus durch Rechnung abgeleiteten Größen nach strengen mathematischen Grundsätzen zu beurteilen. Vor allem muss er dort, wo sich mit den Beobachtungen zusammenhängende Größen durch verschiedene Kombinationen aus ihnen ableiten lassen, diejenige Art vorschreiben, bei der die geringstmögliche Unsicherheit zu befürchten ist.

Obwohl zufällige Fehler als solche keinem Gesetz folgen und ohne Ordnung auftreten – in einer Beobachtung größer, in einer anderen kleiner –, steht doch fest: Bei einer bestimmten Beobachtungsart und als fest angesehenen Eigenheiten des Beobachters und seiner Instrumente liegen die aus jeder einzelnen Fehlerquelle hervorgehenden Fehler nicht nur innerhalb gewisser Grenzen; auch jeder mögliche Fehler zwischen diesen Grenzen hat seine bestimmte relative Wahrscheinlichkeit. Je nach ihrer Größe sind solche Fehler also häufiger oder seltener zu erwarten. Wer die Beschaffenheit einer solchen Fehlerquelle genau und vollständig verstünde, könnte diese Grenzen und den Zusammenhang zwischen der Wahrscheinlichkeit der einzelnen Fehler und ihrer Größe bestimmen, ähnlich wie sich bei einem Glücksspiel, sobald seine Regeln bekannt sind, die Grenzen möglicher Gewinne und Verluste und deren relative Wahrscheinlichkeiten berechnen lassen. Dasselbe gilt für den Gesamtfehler, der aus dem Zusammenwirken der einzelnen Fehlerquellen hervorgeht. Diese Begriffe beschränken sich nicht auf unmittelbare Beobachtungen, sondern gelten auch für mittelbare Größenbestimmungen, die aus Beobachtungen abgeleitet werden. In der Praxis werden uns allerdings fast immer die Mittel fehlen, das Gesetz der Fehlerwahrscheinlichkeiten \textit{a priori} anzugeben.

Wie wir im Allgemeinen die Unzulässigkeit einer bestimmten Beobachtungsart beurteilen wollen, hängt teilweise von unserem Ermessen ab. Wir können allein die Größe der äußersten möglichen Fehler zum Maßstab nehmen oder zusätzlich die größere oder geringere Wahrscheinlichkeit der einzelnen möglichen Fehler berücksichtigen. Letzteres scheint angemessener. Diese Berücksichtigung lässt sich jedoch auf vielfache Weise
\SourceLeaf{102}
vornehmen. Bisher haben die Rechner als Maßstab den sogenannten wahrscheinlichen (nicht \textit{wahrscheinlichsten}) Fehler verwendet: Es ist derjenige Fehler, jenseits dessen alle möglichen Fehler zusammengenommen gerade ebenso viel Wahrscheinlichkeit haben wie alle diesseits davon. \textit{Viel vorteilhafter} wird es jedoch sein, zu diesem Zweck anstelle des wahrscheinlichen Fehlers den \textit{mittleren} zu verwenden, sofern dieser an sich noch schwankende Begriff richtig bestimmt wird. Man ordne jedem Fehler ein von seiner Größe abhängiges Moment zu, multipliziere das Moment jedes möglichen Fehlers mit dessen Wahrscheinlichkeit und addiere die Produkte. Als mittlerer Fehler ist dann derjenige anzusehen, dessen Moment diesem Aggregat gleich ist. Welche Funktion der Fehlergröße wir als Moment wählen, bleibt wiederum unserem \textit{Ermessen} überlassen, sofern die Funktion stets positiv ist und für größere Fehler größere Werte annimmt als für kleinere. Der Verfasser hat die einfachste solche Funktion gewählt, nämlich das Quadrat. Diese Wahl ist außerdem mit mehreren höchst wesentlichen Vorteilen verbunden, die keine andere bietet. Sonst könnte auch jede andere Potenz mit geradem Exponenten verwendet werden; je größer der Exponent gewählt wird, desto näher kommt man dem Prinzip, bei dem allein die äußersten Fehler als Maßstab der Genauigkeit dienen. Gegen die Art, wie ein großer Geometer den Begriff des mittleren Fehlers gefasst hat – indem er die Momente den Fehlern gleichsetzt, wenn diese positiv sind, und bei negativen Fehlern die entgegengesetzten Größen verwendet –, lässt sich einwenden, dass dies der mathematischen Stetigkeit zuwiderläuft, ebenso willkürlich gewählt ist wie jede andere Art und weit weniger einfache und befriedigende Ergebnisse liefert. Auch scheint es an sich natürlicher, das Moment der Fehler stärker wachsen zu lassen als die Fehler selbst, denn gewiss lässt man sich lieber den einfachen Fehler zweimal als den doppelten einmal gefallen.

Diese Erläuterungen mussten vorausgeschickt werden, wenn hier auch nur etwas vom Inhalt der Untersuchung angeführt werden sollte, deren ersten Teil die gegenwärtige Abhandlung bildet.

Wenn die Größen, deren Werte durch Beobachtungen gefunden werden, auf bekannte Weise mit einer gleichen Anzahl unbekannter Größen zusammenhängen, lassen sich die Werte der unbekannten Größen\SourceLeaf{103} im Allgemeinen durch Rechnung aus den Beobachtungen ableiten. Natürlich sind diese Werte nur näherungsweise richtig, soweit es auch die Beobachtungen waren. Die Wahrscheinlichkeitsrechnung hat hier lediglich die Unsicherheit dieser Bestimmungen zu beurteilen und setzt dabei die Unsicherheit der Beobachtungen voraus. Gibt es mehr unbekannte Größen als Beobachtungen, lassen sich jene aus diesen überhaupt nicht bestimmen. Gibt es dagegen weniger unbekannte Größen als Beobachtungen, so ist die Aufgabe überbestimmt: Es gibt dann unendlich viele Kombinationen, mit denen sich die unbekannten Größen aus den Beobachtungen ableiten lassen. Wären die Beobachtungen absolut genau, müssten all diese Kombinationen zwar zu denselben Ergebnissen führen; unter den gegebenen Umständen ergeben sie jedoch Ergebnisse, die mehr oder weniger voneinander abweichen. Aus dieser unendlichen Mannigfaltigkeit von Kombinationen die zweckmäßigste auszuwählen – also diejenige, bei der die Unsicherheit der Ergebnisse so klein wie möglich wird –, ist unstreitig eine der wichtigsten Aufgaben bei der Anwendung der Mathematik auf die Naturwissenschaften.

Der Verfasser der gegenwärtigen Abhandlung, der diese Aufgabe 1797 erstmals nach den Grundsätzen der Wahrscheinlichkeitsrechnung untersuchte, erkannte bald, dass sich die \textit{wahrscheinlichsten} Werte der unbekannten Größen nicht ermitteln lassen, wenn die Funktion, welche die Fehlerwahrscheinlichkeit darstellt, unbekannt ist. Solange sie unbekannt ist, bleibt nichts anderes, als eine solche Funktion hypothetisch anzunehmen. Am natürlichsten erschien es ihm, zunächst den umgekehrten Weg einzuschlagen und die Funktion zu suchen, die vorausgesetzt werden muss, damit sich daraus für den einfachsten aller Fälle eine allgemein anerkannte gute Regel ergibt: nämlich, dass das arithmetische Mittel aus mehreren Werten, die durch gleich zuverlässige Beobachtungen für ein und dieselbe unbekannte Größe gefunden wurden, als der wahrscheinlichste gelten muss. Daraus ergab sich, dass die Wahrscheinlichkeit eines Fehlers \(x\) proportional zu einer Exponentialgröße der Form \(e^{-hhxx}\) anzunehmen ist und dass dann gerade die Methode allgemein notwendig wird, zu der er bereits einige Jahre zuvor durch andere Überlegungen gelangt war. Diese Methode, die er später, besonders seit 1801, bei allerlei astronomischen Rechnungen fast täglich anwenden konnte und zu der inzwischen auch \textsc{Legendre} gelangt war,
\SourceLeaf{104}
ist heute unter dem Namen Methode der kleinsten Quadrate allgemein gebräuchlich. Ihre Begründung durch die Wahrscheinlichkeitsrechnung sowie die Bestimmung der Genauigkeit der Ergebnisse selbst und weitere damit zusammenhängende Untersuchungen sind ausführlich in der \textit{Theoria Motus Corporum Coelestium} entwickelt.

Der Marquis \textsc{Delaplace}, der diesen Gegenstand später von einem neuen Gesichtspunkt aus betrachtete – indem er nicht die wahrscheinlichsten Werte der unbekannten Größen suchte, sondern die zweckmäßigste Kombination der Beobachtungen –, gelangte zu dem bemerkenswerten Ergebnis, dass die Methode der kleinsten Quadrate die zweckmäßigste Kombination ist, wenn man die Anzahl der Beobachtungen als unendlich groß betrachtet, und zwar unabhängig von der Funktion, welche die Fehlerwahrscheinlichkeit ausdrückt.

Daran zeigt sich, dass beide Begründungsarten noch etwas zu wünschen übrig lassen. Die erste hängt ganz von der hypothetischen Form der Fehlerwahrscheinlichkeit ab. Verwirft man diese Form, so sind die mit der Methode der kleinsten Quadrate gefundenen Werte der unbekannten Größen tatsächlich nicht mehr die wahrscheinlichsten – ebenso wenig wie die arithmetischen Mittel in dem zuvor angeführten einfachsten Fall. Die zweite Begründungsart lässt uns völlig im Dunkeln darüber, was bei einer mäßigen Zahl von Beobachtungen zu tun ist. Dann hat die Methode der kleinsten Quadrate nicht länger den Rang eines von der Wahrscheinlichkeitsrechnung gebotenen Gesetzes, sondern empfiehlt sich nur durch die Einfachheit der damit verbundenen Rechenoperationen.

Der Verfasser hat diese Untersuchung in der gegenwärtigen Abhandlung erneut aufgenommen. Er ging von einem ähnlichen Gesichtspunkt wie \textsc{Delaplace} aus, bestimmt den zu befürchtenden mittleren Fehler jedoch auf andere Weise, die ihm schon an sich natürlicher erscheint. Er hofft, dass die Freunde der Mathematik mit Vergnügen sehen werden, wie die Methode der kleinsten Quadrate auf der hier gegebenen neuen Grundlage allgemein als die zweckmäßigste Kombination der Beobachtungen erscheint: nicht näherungsweise, sondern mit mathematischer Genauigkeit, unabhängig davon, welche Funktion die Fehlerwahrscheinlichkeit beschreibt und ob die Zahl der Beobachtungen groß oder klein ist.

Mit dem Hauptgegenstand hängt eine Vielzahl weiterer bemerkenswerter Untersuch\-\SourceLeaf{105}ungen eng zusammen. Ihr Umfang zwang den Verfasser jedoch, die Entwicklung der meisten einer künftigen zweiten Vorlesung vorzubehalten. Von denjenigen, die bereits im gegenwärtigen ersten Teil vorkommen, sei es uns erlaubt, hier nur ein Ergebnis anzuführen. Ist die Funktion unbekannt, die die relative Wahrscheinlichkeit jedes einzelnen Fehlers ausdrückt, lässt sich natürlich auch nicht bestimmen, wie wahrscheinlich es ist, dass der Fehler zwischen gegebenen Grenzen liegt. Wenn aber größere Fehler stets eine geringere (zumindest keine größere) Wahrscheinlichkeit haben als kleinere, muss die Wahrscheinlichkeit, dass der Fehler zwischen den Grenzen \(-x\) und \(+x\) liegt, dennoch notwendig größer (zumindest nicht kleiner) sein als \(\frac{x}{m}\surd\frac13\), sofern \(x\) kleiner ist als \(m\surd\frac34\), und nicht kleiner als \(1-\frac{4mm}{9xx}\), sofern \(x\) größer ist als \(m\surd\frac34\). Dabei bezeichnet \(m\) den bei den Beobachtungen zu befürchtenden mittleren Fehler. Für \(x=m\surd\frac34\) stimmen, wie man sieht, beide Ausdrücke überein.
\par\bigskip\centerline{\rule{.88\textwidth}{.3pt}}

\Needspace{24\baselineskip}
\par\bigskip
\begin{center}
\rule{.88\textwidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad 24. Februar 1823.\par
\rule{.88\textwidth}{.3pt}
\end{center}
\pdfbookmark[1]{24. Februar 1823}{de-anzeige-1823-02-24}

Eine am 2. Februar der Königlichen Societät von Herrn Hofrat \textsc{Gauss} überreichte Vorlesung mit dem Titel
\begin{center}
\textit{Theoria combinationis observationum erroribus minimis obnoxiae, pars posterior,}
\end{center}
\noindent steht in unmittelbarem Zusammenhang mit einer früheren, von der in diesen Blättern [26. Februar 1821] eine Anzeige gegeben wurde. Wir erinnern daran nur kurz: Ihr Zweck war, die sogenannte Methode der kleinsten Quadrate auf neue Weise zu begründen. Auf dieser Grundlage erscheint die Methode als die zweckmäßigste Art, Beobachtungen zu kombinieren: nicht näherungsweise, sondern mit mathematischer Schärfe; nicht nur beschränkt auf den Fall einer sehr großen Anzahl von Beobachtungen und nicht abhängig von einem hypothetischen Gesetz für die Wahrscheinlichkeit der Beobachtungsfehler, sondern in vollkommener Allgemeinheit. Der gegenwärtige zweite Teil der Untersuchung führt diese Lehre nun in einer Reihe eng damit verbundener Lehrsätze und Aufgaben weiter aus. Es entspräche der Einrich\SourceLeaf{106}%
tung dieser Blätter nicht, diesen Untersuchungen hier Schritt für Schritt zu folgen; auch ist das unnötig, da die Abhandlung selbst bereits im Druck ist. Wir begnügen uns daher damit, die Gegenstände einiger Untersuchungen anzuführen, die sich leichter für sich herausheben lassen.

Die Werte der unbekannten Größen, die der Methode der kleinsten Quadrate entsprechen und die man die \textit{sichersten Werte} nennen kann, werden durch eine bestimmte Elimination gefunden; die diesen Bestimmungen beizulegenden Gewichte durch eine unbestimmte Elimination, wie es bereits aus der \textit{Theoria motus Corporum Coelestium} bekannt ist. Hier wird auf neue Weise \textit{a priori} bewiesen, dass diese Elimination unter den gegebenen Voraussetzungen stets möglich ist. Zugleich wird eine bemerkenswerte Symmetrie unter den Koeffizienten nachgewiesen, die bei der unbestimmten Elimination hervorgehen.

So leicht und übersichtlich diese Eliminationsgeschäfte im Allgemeinen sind, so lässt sich doch nicht leugnen, dass ihre tatsächliche numerische Ausführung bei einer beträchtlichen Anzahl unbekannter Größen beschwerlich wird. Was die \textit{bestimmte} Elimination betrifft, die zur Ermittlung der sichersten Werte der unbekannten Größen ausreicht, so hat der Verfasser ein Verfahren, durch das sich die wirkliche Rechnung so weit verkürzen lässt, wie es die Natur der Sache zulässt, bereits in der \textit{Theoria Motus Corporum Coelestium} angedeutet und in einer Abhandlung im ersten Band der \textit{Commentt. Rec. Soc. R. Gott.} mit dem Titel \textit{Disquisitio de elementis ellipticis Palladis} ausführlich entwickelt. Dieses Verfahren hat zugleich den Vorteil, dass sich das Gewicht der Bestimmung der einen unbekannten Größe, die man im Rechengang zuletzt behandelt hat, von selbst ergibt. Da die Reihenfolge der unbekannten Größen völlig willkürlich ist und man also jede beliebige als letzte behandeln kann, reicht dieses Verfahren in allen Fällen aus, in denen nur das Gewicht einer einzigen unbekannten Größe verlangt wird; die beschwerliche unbestimmte Elimination wird dann vermieden.

Die inzwischen unter rechnenden Astronomen so allgemein gewordene Gewohnheit, die Methode der kleinsten Quadrate auf schwierige astronomische Rechnungen anzuwenden, etwa auf die vollständige Bestimmung von Kometenbahnen, bei denen die Zahl der unbekannten Größen bis auf sechs steigt, hat jedoch den Bedarf deutlich gemacht, die Gewichte der sichersten Werte \textit{aller} unbekannten Größen auf \SourceLeaf{107}%
eine bequemere Art als durch die unbestimmte Elimination zu finden.
Da die Bemühungen einiger Geometer\footnote{Zum Beispiel die von \textsc{Plana}. Siehe \textit{Zeitschrift für Astronomie und verwandte Wissenschaften}, Bd. 6, S. 258.} keinen Erfolg hatten, half man sich nur dadurch, dass man den oben erwähnten Algorithmus so oft ausführte, wie es unbekannte Größen gab, und dabei jedes Mal deren Reihenfolge änderte, sodass jede einmal den letzten Platz erhielt. Es scheint uns jedoch, dass dieses kunstlose Verfahren im Vergleich zur unbestimmten Elimination hinsichtlich der Kürze der Rechnung nichts gewinnt. Der Verfasser hat diesen wichtigen Gegenstand daher eigens untersucht und einen neuen Algorithmus zur Bestimmung der Gewichte der Werte \textit{aller} unbekannten Größen mitgeteilt, der die ganze Geschmeidigkeit und Kürze zu besitzen scheint, die der Gegenstand seiner Natur nach zulässt.

Der sicherste Wert einer Größe, die eine gegebene Funktion der unbekannten Größen der Aufgabe ist, wird gefunden, indem man für diese die durch die Methode der kleinsten Quadrate erhaltenen sichersten Werte einsetzt. Eine bisher nicht behandelte Aufgabe ist jedoch, wie das Gewicht zu bestimmen sei, das dieser Bestimmung beizulegen ist. Die hier gegebene Lösung verdient umso mehr die Aufmerksamkeit der rechnenden Astronomen, als sich zeigt, dass mehrere von ihnen dabei früher nicht richtig vorgegangen sind.

Bekanntlich bildet die Summe der Quadrate der Unterschiede zwischen den unmittelbar beobachteten Größen und denjenigen Werten, die sich für sie als Funktionen der unbekannten Größen durch Einsetzen der sichersten Werte der Letzteren ergeben, ein absolutes Minimum. (Sind die Beobachtungen unterschiedlich zuverlässig, müssen die Quadrate vor dem Addieren zunächst mit den jeweiligen Gewichten multipliziert werden.) Sobald man daher einer unbekannten Größe einen Wert zuweist, der von ihrem sichersten Wert abweicht, fällt ein ähnliches Aggregat stets größer aus als das erwähnte Minimum, gleichgültig, wie man die übrigen unbekannten Größen bestimmt. Die übrigen unbekannten Größen lassen sich jedoch nur auf eine einzige Weise so bestimmen, dass die Vergrößerung des Aggregats möglichst klein ist oder das Aggregat selbst zu einem relativen Minimum wird. Diese vom Ver\SourceLeaf{108}%
fasser hier durchgeführte Untersuchung führt zu einigen interessanten Wahrheiten, die die ganze Lehre in noch vielseitigeres Licht rücken.
Es kommt zuweilen vor, dass man erst dann, wenn man eine umfangreiche Rechnung über eine Reihe von Beobachtungen vollständig durchgeführt hat, von einer neuen Beobachtung erfährt, die man gern noch einbezogen hätte. In vielen Fällen kann es wünschenswert sein, deshalb nicht die gesamte Eliminationsarbeit von vorn beginnen zu müssen, sondern die Änderung bestimmen zu können, die durch die Hinzunahme der neuen Beobachtung bei den sichersten Werten und ihren Gewichten entsteht. Der Verfasser hat daher diese Aufgabe eigens behandelt, ebenso wie die verwandte Aufgabe, bei der man sich nachträglich veranlasst sieht, einer bereits verwendeten Beobachtung ein anderes als das ihr zugewiesene Gewicht zu geben und die Änderungen der Endergebnisse zu erhalten, ohne die Rechnung von vorn zu wiederholen.

In einer eigenen Abhandlung in der \textit{Zeitschrift für Astronomie und verwandte Wissenschaften} [März und April 1816] hatte der Verfasser gezeigt, wie sich der \textit{wahrscheinliche} Fehler einer Beobachtungsgattung – bislang das gebräuchliche Maß ihrer Unsicherheit – aus einer hinreichenden Anzahl wirklicher Beobachtungsfehler näherungsweise finden lässt. Dieses Verfahren und überhaupt der Gebrauch des wahrscheinlichen Fehlers hängen jedoch von der hypothetischen Form der Wahrscheinlichkeit der einzelnen Fehler ab, und mussten davon abhängen. Im ersten Teil der gegenwärtigen Abhandlung wird zwar gezeigt, wie sich aus denselben Daten näherungsweise der mittlere Fehler der Beobachtungen – als zweckmäßiges Maß ihrer Ungenauigkeit – bestimmen lässt. Dennoch bleibt die Schwierigkeit, dass man nur selten oder fast nie mit aller Genauigkeit die wahre Größe einer Anzahl wirklicher Beobachtungsfehler kennen kann. In der Praxis hat man daher stets die Unterschiede zwischen den Ergebnissen der Beobachtungen und den Resultaten der Rechnung zugrunde gelegt, die sich aus den durch die Methode der kleinsten Quadrate ermittelten sichersten Werten der unbekannten Größen ergeben, von denen die Beobachtungen abhängen. Da man aber nicht berechtigt ist, die sichersten Werte für die wahren Werte selbst zu halten, erkennt man leicht, dass dieses Verfahren den wahrscheinlichen wie den mittleren Fehler stets \textit{zu klein} ergeben muss und den Beobachtungen sowie den daraus gezo\SourceLeaf{109}%
genen Ergebnissen daher eine größere Genauigkeit zuschreibt, als sie tatsächlich besitzen. Freilich fällt diese Ungenauigkeit wenig ins Gewicht, wenn die Zahl der Beobachtungen die Zahl der unbekannten Größen um ein Vielfaches übersteigt. Doch verlangt einerseits die Würde der Wissenschaft, vollständig und genau zu überblicken, wie viel man auf diese Weise fehlzugehen riskiert; andererseits sind nach diesem fehlerhaften Verfahren tatsächlich schon oft Rechenergebnisse in wichtigen Fällen aufgestellt worden, in denen jene Voraussetzung nicht erfüllt war. Der Verfasser hat diesen Gegenstand daher eigens untersucht und ein höchst bemerkenswertes, sehr einfaches Ergebnis erhalten. Um den nach dem genannten fehlerhaften Verfahren gefundenen mittleren Fehler in den richtigen umzuwandeln, muss man ihn lediglich mit
\[
\surd\frac{\pi-\rho}{\pi}
\]
multiplizieren, wobei \(\pi\) die Anzahl der Beobachtungen und \(\rho\) die Anzahl der unbekannten Größen bezeichnet.

Die letzte Untersuchung betrifft noch die Bestimmung des Genauigkeitsgrades, der dieser Bestimmung des mittleren Fehlers selbst beizulegen ist; ihre Ergebnisse muss man jedoch in der Abhandlung selbst nachlesen.
\par\bigskip
\begin{center}
\rule{.88\textwidth}{.3pt}\par
\end{center}

\Needspace{24\baselineskip}
\par\bigskip
\begin{center}
\rule{.88\textwidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad 25. September 1826.\par
\rule{.88\textwidth}{.3pt}
\end{center}
\pdfbookmark[1]{25. September 1826}{de-anzeige-1826-09-25}

Am 16. September überreichte Herr Hofrat \textsc{Gauss} der Königlichen Societät eine Vorlesung mit dem Titel:
\begin{center}
\textit{Supplementum Theoriae combinationis observationum erroribus minimis obnoxiae.}
\end{center}
\noindent Allen früheren Arbeiten zur Anwendung der Wahrscheinlichkeitsrechnung auf die zweckmäßigste Nutzung von Beobachtungen, besonders auch der Behandlung dieses Gegenstands im fünften Band der \textit{Commentationes recentiores}, liegt hinsichtlich der Form der Hauptaufgabe eine bestimmte Voraussetzung zugrunde, die den meisten in der Praxis vorkommenden Fällen durchaus entspricht. Sie besteht darin, dass die be\SourceLeaf{110}%
obachteten Größen in bekannter Weise von gewissen unbekannten Größen (Elementen) abhängen, das heißt bekannte Funktionen dieser Elemente sind. Damit die Aufgabe überhaupt zu dieser Klasse gehört, muss die Anzahl der Elemente kleiner sein als die der beobachteten Größen, sodass die beobachteten Größen ihrerseits voneinander abhängig sind.

Dennoch ist die angenommene Voraussetzung in vielen Fällen nicht unmittelbar erfüllt: Die beobachteten Größen sind noch nicht in der Form bekannter Funktionen gewisser unbekannter Elemente gegeben, und man sieht nicht sofort, wie sie sich in diese Form bringen lassen. Stattdessen wird ihr gegenseitiger Zusammenhang – der natürlich irgendwie gegeben sein muss – durch bestimmte Bedingungsgleichungen ausgedrückt, denen die wahren Werte dieser Größen der Natur der Sache nach notwendig genau genügen müssen. Bei näherer Betrachtung erkennt man bald, dass sich dieser Fall nicht wesentlich vom anderen unterscheidet, sondern nur in der Form, und sich theoretisch tatsächlich leicht auf jenen zurückführen lässt. In der Anwendung bleibt dies jedoch häufig ein unnatürlicher Umweg, der erheblich beschwerlichere Rechnungen mit sich bringt als eine eigene, der ursprünglichen Gestalt der Aufgabe besonders angepasste Lösung. Eine solche Lösung ist Gegenstand der vorliegenden Abhandlung. Die Lösung der Aufgabe, die die Abhandlung als selbstständiges, von der früheren Abhandlung unabhängiges Ganzes gibt, ist ihrerseits so geschmeidig, dass es in manchen Fällen sogar vorteilhaft sein kann, sie dort anzuwenden, wo die der älteren Methode zugrunde liegende Voraussetzung bereits erfüllt ist.

Die Hauptaufgabe stellt sich nun folgendermaßen dar. Wenn eine andere Größe in irgendeiner Weise von den Größen \(v,\,v^{\prime},\,v^{\prime\prime}\) usw. abhängt, zwischen denen ein durch eine oder mehrere Bedingungsgleichungen gegebener Zusammenhang besteht, und zum Beispiel durch die Funktion \(u\) ausgedrückt werden kann, lässt sie sich ebenso auf unendlich viele andere Arten aus jenen Größen bestimmen oder statt durch \(u\) durch unendlich viele andere Funktionen ausdrücken. Selbstverständlich ergeben alle diese Funktionen dasselbe Resultat, sofern man die wahren Werte von \(v,\,v^{\prime},\,v^{\prime\prime}\) usw. einsetzt, die allen Bedingungsgleichungen genügen. Hat man jedoch nur Näherungswerte von \(v,\,v^{\prime},\,v^{\prime\prime}\) usw., wie sie Beobachtungen mit beschränkter Genauigkeit stets nur liefern können, so \SourceLeaf{111}%
können auch die daraus abgeleiteten Größen keine absolute Richtigkeit beanspruchen. Im Allgemeinen werden die verschiedenen für \(u\) verwendeten Funktionen ungleiche, vor allem aber ungleich zuverlässige Ergebnisse liefern. Die Aufgabe besteht darin, aus der unendlichen Mannigfaltigkeit der Funktionen, durch die sich die unbekannte Größe ausdrücken lässt, diejenige auszuwählen, bei deren Ergebnis die kleinstmögliche Unzuverlässigkeit zu befürchten ist.

Die Abhandlung gibt eigentlich \textit{zwei} Lösungen dieser Aufgabe. Die erste erreicht das Ziel auf dem kürzesten Weg, wenn tatsächlich nur eine unbekannte, in vorgeschriebener Weise von den Beobachtungen abhängige Größe abzuleiten ist. Die nähere Betrachtung dieser Lösung führt zugleich zu dem bemerkenswerten Satz, dass man für die unbekannte Größe genau denselben Wert erhält wie aus der zweckmäßigsten Kombination der Beobachtungen, wenn man an den Beobachtungen gewisse nach bestimmten Regeln berechnete Änderungen vornimmt und sie dann in eine beliebige Funktion einsetzt, welche die unbekannte Größe ausdrückt. Diese Änderungen erfüllen nicht nur alle Bedingungsgleichungen; unter allen denkbaren Systemen, die dies tun, haben sie auch die Eigenschaft, dass die Summe ihrer Quadrate – sofern die Beobachtungen als gleich zuverlässig vorausgesetzt werden – möglichst klein ist. Damit ergibt sich zugleich eine neue Begründung der Methode der kleinsten Quadrate. Diese von der Funktion \(u\) völlig unabhängige \textit{Ausgleichung} der Beobachtungen stellt eine zweite Lösungsart dar, die gegenüber der ersten einen großen Vorzug hat, wenn mehr als eine unbekannte Größe auf zweckmäßigste Weise aus den Beobachtungen abzuleiten ist: Dadurch werden die Beobachtungen im Voraus für \textit{jede} von ihnen zu machende Anwendung vorbereitet. Bei dieser zweiten Lösung musste noch eine besondere Anleitung hinzukommen, wie sich der bei jeder einzelnen Anwendung erreichte Genauigkeitsgrad bestimmen lässt. Zu all dem enthält die Abhandlung vollständige und möglichst einfache Vorschriften, die sich natürlich hier nicht auszugsweise wiedergeben lassen. Ebenso können wir uns hier nicht auf Einzelheiten der weiteren Untersuchungen einlassen, die nach der Entwicklung der Hauptaufgaben ausgeführt wurden und eng mit dem Gegenstand zusammenhängen. Nur einen bemerkenswerten Satz führen wir an: \SourceLeaf{112}%
Die Vorschriften zur vollständigen Ausgleichung der Beobachtungen ergeben stets dasselbe Resultat, ob sie auf die ursprünglichen Beobachtungen selbst oder auf Beobachtungen angewandt werden, die vorläufig bereits \textit{unvollständig} ausgeglichen wurden – sofern man diesen Begriff in der näher bestimmten Bedeutung der Abhandlung versteht. Als Spezialfall ist darunter auch derjenige begriffen, in dem mit den Beobachtungen bereits eine zwar vorschriftsmäßig durchgeführte, aber nur einen Teil der Bedingungsgleichungen berücksichtigende Ausgleichung vorgenommen worden war.

Der letzte Teil der Abhandlung besteht aus einigen sorgfältig ausgearbeiteten Beispielen für die Anwendung der Methode. Sie stammen teils aus den geodätischen Messungen des Generals von \textsc{Krayenhoff}, teils aus der vom Verfasser selbst im Königreich Hannover durchgeführten Triangulierung. Sie können sowohl die Anwendung dieser Theorie weiter erläutern als auch manche Umstände solcher Messungen überhaupt in helleres Licht rücken.

Die trigonometrischen Messungen gehören ganz besonders in das Gebiet, in dem die Wahrscheinlichkeitsrechnung Anwendung findet, und insbesondere in derjenigen Form, die in der vorliegenden Abhandlung entwickelt wird. Gerade hier ist es die Regel, mehr zu messen, als unbedingt notwendig ist, sodass die Messungen einander vielfach kontrollieren. Nur wenn man die strengen Grundsätze der Wahrscheinlichkeitsrechnung anwendet, kann man aus diesem Umstand den möglichen Vorteil voll ziehen und den Ergebnissen die größte Genauigkeit geben, deren sie fähig sind. Außerdem bieten diese Grundsätze ein Mittel, sowohl die Genauigkeit der Messungen selbst als auch die Zulässigkeit der darauf gegründeten Resultate zu bestimmen. Schließlich dienen sie dazu, unter mehreren möglichen Anordnungen eines Dreieckssystems die zweckmäßigste auszuwählen. All dies geschieht nach festen, zuverlässigen Regeln unter Ausschluss jeder Willkür. Doch sind eine sichere Beurteilung und die bestmögliche Nutzung der Messungen nur möglich, wenn sie in unverfälschter Authentizität und Vollständigkeit vorliegen. Daher wäre sehr zu wünschen, dass alle umfangreicheren Messungen dieser Art, die besondere Genauigkeit beanspruchen, stets mit der erforderlichen Ausführlichkeit veröffentlicht würden. Allzu häufig geschieht das Gegenteil, und es werden nur die Endresultate der einzelnen gemesse\SourceLeaf{113}%
nen Winkel mitgeteilt. Sind solche Endresultate nach richtigen Grundsätzen gebildet worden, indem sämtliche einzelnen Beobachtungsreihen beitragen durften, die nicht mit Sicherheit einen völlig unzulässigen Fehler enthalten, ist der Nachteil zwar bei weitem nicht so groß wie dann, wenn man nur diejenigen Reihen beibehält, die am besten zu den naheliegenden Prüfmitteln passen: den Winkelsummen in jedem Dreieck und den Summen der Horizontalwinkel um jeden Punkt. Wird dieses völlig verwerfliche Verfahren angewandt – sei es aus Unkenntnis der wahren Grundsätze einer richtigen Theorie oder aus dem geheimen Wunsch, den Messungen den Anschein größerer Genauigkeit zu verleihen –, geht der Maßstab für eine gerechte Beurteilung der Beobachtungen und der daraus abzuleitenden Ergebnisse verloren. Die übliche Prüfung anhand der Winkelsummen in einzelnen Dreiecken und an den Punkten, an denen die gemessenen Winkel den ganzen Horizont umfassen, scheint dann eine Messgenauigkeit zu beweisen, die möglicherweise weit davon entfernt ist, tatsächlich erreicht zu werden. Gibt es weitere Prüfmittel durch Seitenverhältnisse in geschlossenen Polygonen oder durch Diagonalrichtungen, so verraten diese mit Gewissheit, dass viel größere Fehler vorhanden sind. Umgekehrt muss der Versuch, die Beobachtungen hinsichtlich der Prüfmittel ohne die zuverlässigen Vorschriften der Wahrscheinlichkeitsrechnung auszugleichen, wenn die zuletzt genannte Voraussetzung gilt, immer ein Herumtappen im Dunkeln bleiben; er führt zu größeren, oft viel größeren Korrekturen, als nötig sind. Dadurch kann leicht ein \textit{zu} ungünstiges Urteil über die Messungen entstehen. Diese Bemerkungen zeigen, wie wichtig sowohl eine hinreichend ausführliche Veröffentlichung als auch eine auf strengen Grundsätzen beruhende mathematische Kombination geodätischer Messungen ist. Sie gelten aber offenbar mehr oder weniger für Beobachtungen jeder Art – astronomische, physikalische und so weiter –, die sich auf quantitative Größen beziehen, sofern die Vielfalt der dabei auftretenden Umstände Mittel zu wechselseitigen Kontrollen bietet.
\par\medskip\centerline{\rule{.3\linewidth}{.3pt}}

\clearpage
\fancyhead[L]{\small BESTIMMUNG DER GENAUIGKEIT DER BEOBACHTUNGEN}
\pdfbookmark[0]{Bestimmung der Genauigkeit der Beobachtungen}{de-genauigkeit}\hypertarget{de-genauigkeit}{}\zlabel{de-genauigkeit}
\SourceLeaf{114}
\begin{center}
\rule{.8\linewidth}{.3pt}\par\smallskip
{\small Zeitschrift für Astronomie, herausgegeben von B. von \textsc{Lindenau} und J. G. F. \textsc{Bohnenberger}.\par
Band I. Heft für März und April 1816.\par}
\smallskip\rule{.8\linewidth}{.3pt}\par\bigskip
{\large\itshape Bestimmung der Genauigkeit der Beobachtungen.\par}
\end{center}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{de-genauigkeit-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\Article{1}
Bei der Begründung der sogenannten Methode der kleinsten Quadrate wird angenommen, dass sich die Wahrscheinlichkeit eines Beobachtungsfehlers \(\Delta\) durch die Formel
\[
\frac{h}{\surd\pi}.e^{-hh\Delta\Delta}
\]
ausdrückt, wobei \(\pi\) den halben Kreisumfang, \(e\) die Basis der hyperbolischen Logarithmen und \(h\) eine Konstante bezeichnet, die man nach Art. 178 der \textit{Theoria Motus Corporum Coelestium} als Maß für die Genauigkeit der Beobachtungen ansehen kann. Bei der Anwendung der Methode der kleinsten Quadrate zur Bestimmung der wahrscheinlichsten Werte der Größen, von denen die Beobachtungen abhängen, braucht man den Wert von \(h\) überhaupt nicht zu kennen; auch das \textit{Verhältnis} der Genauigkeit der Ergebnisse zu der Genauigkeit der Beobachtungen ist von \(h\) unabhängig. Dennoch ist die Kenntnis dieser Größe selbst stets interessant und lehrreich. Ich will daher zeigen, wie man durch die Beobachtungen selbst zu einer solchen Kenntnis gelangen kann.

\Article{2}
Zunächst stelle ich einige den Gegenstand erläuternde Bemerkungen voran. Der Kürze halber bezeichne ich den Wert des Integrals
\SourceLeaf{115}
\[
\int\frac{2e^{-tt}\,\mathrm{d}t}{\surd\pi}
\]
von \(t=0\) an gerechnet mit \(\theta t\). Einige einzelne Werte werden einen Eindruck vom Verlauf dieser Funktion geben. Man hat
\[
\begin{array}{r@{\;=\;}l@{\;=\;}l}
0{,}5000000&\theta\,0{,}4769363&\theta\rho\\
0{,}6000000&\theta\,0{,}5951161&\theta\,1{,}247790\rho\\
0{,}7000000&\theta\,0{,}7328691&\theta\,1{,}536618\rho\\
0{,}8000000&\theta\,0{,}9061939&\theta\,1{,}900032\rho\\
0{,}8427008&\theta\,1&\theta\,2{,}096716\rho\\
0{,}9000000&\theta\,1{,}1630872&\theta\,2{,}438664\rho\\
0{,}9900000&\theta\,1{,}8213864&\theta\,3{,}818930\rho\\
0{,}9990000&\theta\,2{,}3276754&\theta\,4{,}880475\rho\\
0{,}9999000&\theta\,2{,}7510654&\theta\,5{,}768204\rho\\
1&\multicolumn{2}{l}{\theta\infty}
\end{array}
\]

Die Wahrscheinlichkeit, dass der Fehler einer Beobachtung zwischen den Grenzen \(-\Delta\) und \(+\Delta\) liegt oder, ohne Rücksicht auf sein Vorzeichen, nicht größer als \(\Delta\) ist, beträgt
\[
=\int\frac{he^{-hhxx}\,\mathrm{d}x}{\surd\pi}
\]
wenn man das Integral von \(x=-\Delta\) bis \(x=+\Delta\) erstreckt; sie ist also doppelt so groß wie dasselbe Integral, wenn man es von \(x=0\) bis \(x=\Delta\) nimmt, mithin
\[
=\theta h\Delta
\]

Die Wahrscheinlichkeit, dass der Fehler nicht kleiner als \(\frac\rho h\) ist, beträgt folglich \(=\frac12\), also ebenso viel wie die Wahrscheinlichkeit des Gegenteils. Wir wollen diese Größe \(\frac\rho h\) den \textit{wahrscheinlichen Fehler} nennen und mit \(r\) bezeichnen. Dagegen beträgt die Wahrscheinlichkeit, dass der Fehler \(2{,}438664r\) übersteigt, nur \(\frac1{10}\); die Wahrscheinlichkeit, dass der Fehler \(3{,}818930r\) übersteigt, nur \(\frac1{100}\) usw.

\Article{3}
Nehmen wir nun an, dass bei \(m\) tatsächlich angestellten Beobachtungen die Fehler \(\alpha,\,\beta,\,\gamma,\,\delta\) usw. begangen worden sind, und untersuchen wir, was sich daraus hinsichtlich der Werte von \(h\) und \(r\) schließen lässt. Macht man zwei \SourceLeaf{116}%
Annahmen, indem man den wahren Wert von \(h\) einmal \(=H\) und einmal \(=H^{\prime}\) setzt, so verhalten sich die Wahrscheinlichkeiten, mit denen man unter diesen Voraussetzungen die Fehler \(\alpha,\,\beta,\,\gamma,\,\delta\) usw. erwarten würde, zueinander wie

\[
\begin{gathered}
He^{-HH\alpha\alpha}.He^{-HH\beta\beta}.He^{-HH\gamma\gamma}.\text{ u.\,s.\,w.}\\
\text{zu}\quad H^{\prime}e^{-H^{\prime}H^{\prime}\alpha\alpha}.H^{\prime}e^{-H^{\prime}H^{\prime}\beta\beta}.H^{\prime}e^{-H^{\prime}H^{\prime}\gamma\gamma}.\text{ u.\,s.\,w.}
\end{gathered}
\]
das heißt wie
\[
H^m e^{-HH(\alpha\alpha+\beta\beta+\gamma\gamma+\text{ u.\,s.\,w.})}\quad\text{zu}\quad
H^{\prime}{}^m e^{-H^{\prime}H^{\prime}(\alpha\alpha+\beta\beta+\gamma\gamma+\text{ u.\,s.\,w.})}
\]
Im selben Verhältnis stehen folglich \textit{nach} dem Eintritt jener Fehler auch die Wahrscheinlichkeiten, dass \(H\) oder \(H^{\prime}\) der wahre Wert von \(h\) war (\textit{T. M. C. C.}, Art. 176); oder die Wahrscheinlichkeit jedes Wertes von \(h\) ist der Größe
\[
h^m e^{-hh(\alpha\alpha+\beta\beta+\gamma\gamma+\text{ u.\,s.\,w.})}
\]
proportional. Der \textit{wahrscheinlichste} Wert von \(h\) ist folglich derjenige, für den diese Größe ein Maximum wird; nach den bekannten Regeln findet man ihn zu
\[
=\surd\frac{m}{2(\alpha\alpha+\beta\beta+\gamma\gamma+\text{ u.\,s.\,w.})}
\]
Der wahrscheinlichste Wert von \(r\) ist folglich
\[
\begin{aligned}
&=\rho\surd\frac{2(\alpha\alpha+\beta\beta+\gamma\gamma+\text{ u.\,s.\,w.})}{m}\\[4pt]
&=0{,}6744897\surd\frac{\alpha\alpha+\beta\beta+\gamma\gamma+\text{ u.\,s.\,w.}}{m}
\end{aligned}
\]
Dieses Ergebnis gilt allgemein, mag \(m\) groß oder klein sein.

\Article{4}
Es ist leicht einzusehen, dass man umso weniger berechtigt ist, von dieser Bestimmung von \(h\) und \(r\) eine große Genauigkeit zu erwarten, je kleiner \(m\) ist. Entwickeln wir daher den Genauigkeitsgrad, der dieser Bestimmung beizulegen ist, für den Fall, dass \(m\) eine große Zahl ist. Der Kürze halber bezeichnen wir den gefundenen wahrscheinlichen Wert von \(h\)
\[
\surd\frac{m}{2(\alpha\alpha+\beta\beta+\gamma\gamma+\text{ u.\,s.\,w.})}
\]
mit \(H\) und bemerken, dass sich die Wahrscheinlichkeit, \(H\) sei der
\SourceLeaf{117}%
wahre Wert von \(h\), zu der Wahrscheinlichkeit, der wahre Wert sei \(=H+\lambda\), verhält wie
\[
H^m e^{-\frac m2}:(H+\lambda)^m e^{-\frac{m(H+\lambda)^2}{2HH}}
\]
oder wie
\[
1:e^{-\frac{\lambda\lambda m}{HH}(1-\frac13.\frac\lambda H+\frac{1\,\lambda\lambda}{4HH}-\frac15.\frac{\lambda^3}{H^3}\, .\,.\,.\,.)}
\]
Das zweite Glied ist gegenüber dem ersten nur dann noch merklich, wenn \(\frac\lambda H\) ein kleiner Bruch ist. Daher dürfen wir uns erlauben, anstelle des angegebenen Verhältnisses dieses zu verwenden:
\[
1:e^{-\frac{\lambda\lambda m}{HH}}
\]
Dies bedeutet eigentlich: Die Wahrscheinlichkeit, dass der wahre Wert von \(h\) zwischen \(H+\lambda\) und \(H+\lambda+\mathrm{d}\lambda\) liegt, ist sehr nahe
\[
=Ke^{-\frac{\lambda\lambda m}{HH}}\mathrm{d}\lambda
\]
wobei \(K\) eine Konstante ist, die so bestimmt werden muss, dass das Integral
\[
\int Ke^{-\frac{\lambda\lambda m}{HH}}\mathrm{d}\lambda
\]
zwischen den zulässigen Grenzen von \(\lambda\) genommen gleich \(=1\) wird. Hier darf man statt solcher Grenzen, da wegen der Größe von \(m\)
\[
e^{-\frac{\lambda\lambda m}{HH}}
\]
offenbar unmerklich wird, sobald \(\frac\lambda H\) kein kleiner Bruch mehr ist, die Grenzen \(-\infty\) und \(+\infty\) nehmen; dadurch ergibt sich
\[
K=\frac1H\surd\frac m\pi
\]
Folglich ist die Wahrscheinlichkeit, dass der wahre Wert von \(h\) zwischen \(H-\lambda\) und \(H+\lambda\) liegt,
\[
=\theta\bigl(\tfrac\lambda H\surd m\bigr)
\]
also beträgt diese Wahrscheinlichkeit \(=\frac12\), wenn
\[
\frac\lambda H\surd m=\rho\quad\text{ist.}
\]
\SourceLeaf{118}%
Die Chancen stehen also eins zu eins dafür, dass der wahre Wert von \(h\)
\[
\text{zwischen}\quad H\bigl(1-\tfrac\rho{\surd m}\bigr)\quad\text{und}\quad H\bigl(1+\tfrac\rho{\surd m}\bigr)
\]
liegt oder dass der wahre Wert von \(r\)
\[
\text{zwischen}\quad\frac{R}{1-\frac\rho{\surd m}}\quad\text{und}\quad\frac{R}{1+\frac\rho{\surd m}}
\]
fällt, wobei \(R\) den im vorigen Artikel gefundenen wahrscheinlichsten Wert von \(r\) bezeichnet. Diese Grenzen kann man die \textit{wahrscheinlichen Grenzen der wahren Werte von \(h\) und \(r\)} nennen; offensichtlich können wir für die wahrscheinlichen Grenzen des wahren Wertes von \(r\) hier auch
\[
R\bigl(1-\tfrac\rho{\surd m}\bigr)\quad\text{und}\quad R\bigl(1+\tfrac\rho{\surd m}\bigr)
\]
setzen.

\Article{5}
In der vorangehenden Untersuchung sind wir davon ausgegangen, dass \(\alpha,\,\beta,\,\gamma,\,\delta\) usw. bestimmte, gegebene Größen seien, und haben die Wahrscheinlichkeit gesucht, dass der wahre Wert von \(h\) oder \(r\) zwischen gewissen Grenzen liegt. Man kann die Frage auch von einer anderen Seite betrachten: Unter der Voraussetzung, dass die Beobachtungsfehler einem bestimmten Wahrscheinlichkeitsgesetz folgen, lässt sich die Wahrscheinlichkeit bestimmen, mit der die Summe der Quadrate von \(m\) Beobachtungsfehlern zwischen gewisse Grenzen fällt. Für großes \(m\) hat \textsc{Laplace} diese Aufgabe bereits gelöst, ebenso wie diejenige, die Wahrscheinlichkeit dafür zu finden, dass die Summe von \(m\) Beobachtungsfehlern selbst zwischen gewisse Grenzen fällt. Diese Untersuchung lässt sich leicht weiter verallgemeinern; hier begnüge ich mich damit, das Ergebnis anzugeben.

Es bezeichne \(\varphi x\) die Wahrscheinlichkeit des Beobachtungsfehlers \(x\), sodass \(\int\varphi x.\mathrm{d}x=1\) gilt, wenn das Integral von \(x=-\infty\) bis \(x=+\infty\) erstreckt wird. Zwischen denselben Grenzen wollen wir allgemein den Wert des Integrals
\[
\int\varphi x.x^n\mathrm{d}x
\]
\SourceLeaf{119}
mit \(K^{\mathrm n}\) bezeichnen.\footnote{Oder vielmehr soll das Integral \(\int\varphi x.x^n\mathrm{d}x\) zwischen den Grenzen \(x=0\) und \(x=\infty\) mit
\[\tfrac12K^{\mathrm n}\]
bezeichnet werden. [Handschriftliche Bemerkung]} Ferner sei \(S^{\mathrm n}\) die Summe
\[
\alpha^n+\beta^n+\gamma^n+\delta^n+\text{ u.\,s.\,w.}
\]
wobei \(\alpha,\,\beta,\,\gamma,\,\delta\) usw. für \(m\) beliebige Beobachtungsfehler stehen; sämtliche Glieder dieser Summe sollen auch bei ungeradem \(n\) positiv genommen werden.

Dann ist \(mK^{\mathrm n}\) der wahrscheinlichste Wert von \(S^{\mathrm n}\), und die Wahrscheinlichkeit dafür, dass der wahre Wert von \(S^{\mathrm n}\) zwischen den Grenzen \(mK^{\mathrm n}-\lambda\) und \(mK^{\mathrm n}+\lambda\) liegt, beträgt
\[
=\theta\frac{\lambda}{\surd[2m(K^{2\mathrm n}-K^{\mathrm n}K^{\mathrm n})]}
\]
Folglich sind die wahrscheinlichen Grenzen von \(S^{\mathrm n}\)
\[
mK^{\mathrm n}-\rho\surd[2m(K^{2\mathrm n}-K^{\mathrm n}K^{\mathrm n})]\quad\text{und}\quad
mK^{\mathrm n}+\rho\surd[2m(K^{2\mathrm n}-K^{\mathrm n}K^{\mathrm n})]
\]
Dieses Ergebnis gilt allgemein für jedes Gesetz der Beobachtungsfehler. Wenden wir es auf den Fall an, dass
\[
\varphi x=\frac h{\surd\pi}e^{-hhxx}
\]
gesetzt wird, so erhalten wir
\[
K^{\mathrm n}=\frac{\Pi\,\frac12(n-1)}{h^n\surd\pi}
\]
wobei die Charakteristik \(\Pi\) im Sinne der \textit{Disquisitiones generales circa seriem infinitam} (Comm. nov. soc. Gotting. T. II.), M. 5, Art. 28 der angeführten Abhandlung, genommen ist. Also
\[
\begin{aligned}
K&=1,&K^{\prime}&=\frac1{h\surd\pi},&K^{\prime\prime}&=\frac1{2hh},&K^{\prime\prime\prime}&=\frac1{h^3\surd\pi}\\[5pt]
K^{\mathrm{IV}}&=\frac{1.3}{4h^4},&K^{\mathrm{V}}&=\frac{1.2}{h^5\surd\pi},&K^{\mathrm{VI}}&=\frac{1.3.5}{8h^6},&K^{\mathrm{VII}}&=\frac{1.2.3}{h^7\surd\pi}\text{ u.\,s.\,w.}
\end{aligned}
\]
Der wahrscheinlichste Wert von \(S^{\mathrm n}\) ist demnach
\[
\frac{m\Pi\,\frac12(n-1)}{h^n\surd\pi}
\]
und die wahrscheinlichen Grenzen des wahren Wertes von \(S^{\mathrm n}\) sind
\SourceLeaf{120}
\[
\frac{m\Pi\,\frac12(n-1)}{h^n\surd\pi}\Bigl\{1-\rho\surd\Bigl(\frac2m.\Bigl(\frac{\Pi(n-\frac12).\surd\pi}{(\Pi\,\frac12(n-1))^2}-1\Bigr)\Bigr)\Bigr\}
\]
und
\[
\frac{m\Pi\,\frac12(n-1)}{h^n\surd\pi}\Bigl\{1+\rho\surd\Bigl(\frac2m.\Bigl(\frac{\Pi(n-\frac12).\surd\pi}{(\Pi\,\frac12(n-1))^2}-1\Bigr)\Bigr)\Bigr\}
\]
Setzt man also wie oben
\[
\frac\rho h=r
\]
sodass \(r\) den wahrscheinlichen Beobachtungsfehler bezeichnet, so ist der wahrscheinlichste Wert von
\[
\rho\BareRoot[n]{\frac{S^{\mathrm n}\surd\pi}{m\Pi\,\frac12(n-1)}}
\]
offenbar \(=r\); die wahrscheinlichen Grenzen des Wertes dieser Größe sind
\[
r\Bigl\{1-\frac\rho n\surd\Bigl(\frac2m.\Bigl(\frac{\Pi(n-\frac12).\surd\pi}{(\Pi\,\frac12(n-1))^2}-1\Bigr)\Bigr)\Bigr\}
\]
und
\[
r\Bigl\{1+\frac\rho n\surd\Bigl(\frac2m.\Bigl(\frac{\Pi(n-\frac12).\surd\pi}{(\Pi\,\frac12(n-1))^2}-1\Bigr)\Bigr)\Bigr\}
\]
Somit kann man ebenfalls mit gleichen Chancen wetten, dass \(r\) zwischen den Grenzen
\[
\begin{aligned}
&\rho\BareRoot[n]{\frac{S^{\mathrm n}\surd\pi}{m\Pi\,\frac12(n-1)}}\\[3pt]
&\quad\Bigl\{1-\frac\rho n\surd\Bigl(\frac2m.\Bigl(\frac{\Pi(n-\frac12).\surd\pi}{(\Pi\,\frac12(n-1))^2}-1\Bigr)\Bigr)\Bigr\}
\end{aligned}
\]
und
\[
\begin{aligned}
&\rho\BareRoot[n]{\frac{S^{\mathrm n}\surd\pi}{m\Pi\,\frac12(n-1)}}\\[3pt]
&\quad\Bigl\{1+\frac\rho n\surd\Bigl(\frac2m.\Bigl(\frac{\Pi(n-\frac12).\surd\pi}{(\Pi\,\frac12(n-1))^2}-1\Bigr)\Bigr)\Bigr\}
\end{aligned}
\]
liegt. Für \(n=2\) lauten diese Grenzen
\[
\rho\surd\frac{2S^{\prime\prime}}{m}\bigl\{1-\tfrac\rho{\surd m}\bigr\}\quad\text{und}\quad
\rho\surd\frac{2S^{\prime\prime}}{m}\bigl\{1+\tfrac\rho{\surd m}\bigr\}
\]
und stimmen vollständig mit den oben (Art. 4) gefundenen überein. Allgemein hat man für gerades \(n\) die Grenzen
\[
\begin{aligned}
&\rho\surd2.\BareRoot[n]{\frac{S^{\mathrm n}}{m.1.3.5.7\, .\,.\,.\,.\,(n-1)}}\\[4pt]
&\quad\Bigl\{1-\frac\rho n\surd\Bigl(\frac2m.\Bigl(\frac{(n+1).(n+3)\, .\,.\,.\,(2n-1)}{1.3.5\, .\,.\,.\,(n-1)}-1\Bigr)\Bigr)\Bigr\}
\end{aligned}
\]
und
\[
\begin{aligned}
&\rho\surd2.\BareRoot[n]{\frac{S^{\mathrm n}}{m.1.3.5.7\, .\,.\,.\,.\,(n-1)}}\\[4pt]
&\quad\Bigl\{1+\frac\rho n\surd\Bigl(\frac2m.\Bigl(\frac{(n+1).(n+3)\, .\,.\,.\,(2n-1)}{1.3.5\, .\,.\,.\,(n-1)}-1\Bigr)\Bigr)\Bigr\}
\end{aligned}
\]
und für ungerades \(n\) folgende:
\[
\begin{aligned}
&\rho\BareRoot[n]{\frac{S^{\mathrm n}\surd\pi}{m.1.2.3\, .\,.\,.\,\frac12(n-1)}}\\[4pt]
&\quad\Bigl\{1-\frac\rho n\surd\Bigl(\frac1m.\Bigl(\frac{1.3.5.7\, .\,.\,.\,(2n-1)\pi}{(2.4.6\, .\,.\,.\,(n-1))^2}-2\Bigr)\Bigr)\Bigr\}
\end{aligned}
\]
und
\[
\begin{aligned}
&\rho\BareRoot[n]{\frac{S^{\mathrm n}\surd\pi}{m.1.2.3\, .\,.\,.\,\frac12(n-1)}}\\[4pt]
&\quad\Bigl\{1+\frac\rho n\surd\Bigl(\frac1m.\Bigl(\frac{1.3.5.7\, .\,.\,.\,(2n-1)\pi}{(2.4.6\, .\,.\,.\,(n-1))^2}-2\Bigr)\Bigr)\Bigr\}
\end{aligned}
\]

\SourceLeaf{121}
\Article{6}
Ich füge noch die Zahlenwerte für die einfachsten Fälle hinzu:
\begin{center}Wahrscheinliche Grenzen von \(r\)\end{center}
\[
\begin{array}{r@{\quad}l}
\mathrm{I}.&0{,}8453473\quad\dfrac{S^{\prime}}m.\bigl(1\mp\dfrac{0{,}5095841}{\surd m}\bigr)\\[10pt]
\mathrm{II}.&0{,}6744897\BareRoot[2]{\dfrac{S^{\prime\prime}}m}.\bigl(1\mp\dfrac{0{,}4769363}{\surd m}\bigr)\\[10pt]
\mathrm{III}.&0{,}5771897\BareRoot[3]{\dfrac{S^{\prime\prime\prime}}m}.\bigl(1\mp\dfrac{0{,}4971987}{\surd m}\bigr)\\[10pt]
\mathrm{IV}.&0{,}5125017\BareRoot[4]{\dfrac{S^{\prime\prime\prime\prime}}m}.\bigl(1\mp\dfrac{0{,}5507186}{\surd m}\bigr)\\[10pt]
\mathrm{V}.&0{,}4655532\BareRoot[5]{\dfrac{S^{\mathrm V}}m}.\bigl(1\mp\dfrac{0{,}6355080}{\surd m}\bigr)\\[10pt]
\mathrm{VI}.&0{,}4294972\BareRoot[6]{\dfrac{S^{\mathrm{VI}}}m}.\bigl(1\mp\dfrac{0{,}7557764}{\surd m}\bigr)
\end{array}
\]
Man sieht auch hier, dass Verfahren II von allen am vorteilhaftesten ist. Hundert Beobachtungsfehler, nach dieser Formel behandelt, ergeben nämlich ein ebenso zuverlässiges Resultat wie
\begin{center}
114 nach I,\quad109 nach III,\quad133 nach IV,\quad178 nach V,\quad251 nach VI.
\end{center}
Die Formel I hat jedoch den Vorzug der mit Abstand bequemsten Rechnung. Da sie nicht viel ungenauer als II ist, kann man sie verwenden, wenn man die Summe der Fehlerquadrate weder ohnehin schon kennt noch kennen möchte.

\Article{7}
Noch bequemer, wenn auch beträchtlich ungenauer, ist folgendes Verfahren. Man ordne sämtliche \(m\) Beobachtungsfehler ihrem absoluten Betrag nach und nenne den mittleren Wert \(M\), wenn ihre Anzahl ungerade ist, oder bei gerader Anzahl das arithmetische Mittel der beiden mittleren Werte. Es lässt sich zeigen—doch kann dies hier nicht weiter ausgeführt werden—, dass bei einer großen Zahl von Beobachtungen \(r\) der wahrscheinlichste Wert von \(M\) ist und die wahrscheinlichen Grenzen von \(M\)
\[
r\bigl(1-e^{\rho\rho}\surd\tfrac\pi{8m}\bigr)\quad\text{und}\quad r\bigl(1+e^{\rho\rho}\surd\tfrac\pi{8m}\bigr)
\]
betragen; oder die wahrscheinlichen Grenzen des Wertes von \(r\) sind
\SourceLeaf{122}
\[
\begin{gathered}
M\bigl(1-e^{\rho\rho}\surd\tfrac\pi{8m}\bigr)\quad\text{und}\quad M\bigl(1+e^{\rho\rho}\surd\tfrac\pi{8m}\bigr),\\[4pt]
\text{oder in Zahlen}\quad M\bigl(1\mp\tfrac{0{,}7520974}{\surd m}\bigr)
\end{gathered}
\]
Dieses Verfahren ist also nur wenig genauer als die Anwendung der Formel VI; man müsste 249 Beobachtungsfehler heranziehen, um ebenso weit zu kommen wie mit 100 Beobachtungsfehlern nach Formel II.

\Article{8}
Die Anwendung einiger dieser Methoden auf die Fehler aus \textsc{Bode}s astronomischem Jahrbuch für 1818, S. 234, bei 48 Beobachtungen der Rektaszensionen des Polarsterns durch \textsc{Bessel} ergab
\[
S^{\prime}=60^{\prime\prime}46,\quad S^{\prime\prime}=110^{\prime\prime}600,\quad S^{\prime\prime\prime}=250^{\prime\prime}341118
\]
Daraus ergaben sich die wahrscheinlichsten Werte von \(r\):
\begin{center}
\begin{tabular}{r@{\;}c@{\;}l@{\quad}l@{\;}l}
nach Formel I&.\,.\,.\,.&\(1^{\prime\prime}065,\)&wahrscheinliche Unsicherheit \(=\)&\(\pm0^{\prime\prime}078\)\\
II&.\,.\,.\,.&\(1{,}024\)&&\(\pm0{,}070\)\\
III&.\,.\,.\,.&\(1{,}001\)&&\(\pm0{,}072\)\\
nach Art. 7&.\,.\,.\,.\,.&\(1{,}045\)&&\(\pm0{,}113\)
\end{tabular}
\end{center}
eine Übereinstimmung, wie sie kaum zu erwarten war. \textsc{Bessel} selbst gibt \(1^{\prime\prime}067\) an und scheint daher nach Formel I gerechnet zu haben.
\begin{center}\rule{.24\linewidth}{.3pt}\end{center}

\clearpage
\fancyhead[L]{\small ANWENDUNG DER WAHRSCHEINLICHKEITSRECHNUNG}
\pdfbookmark[0]{Nachlass. Anwendung der Wahrscheinlichkeitsrechnung auf die Bestimmung der Bilanz für Witwenkassen}{de-witwen}\hypertarget{de-witwen}{}\zlabel{de-witwen}
\SourceLeaf{124}
\begin{center}
{\Large NACHLASS.\par}\bigskip
{\large [ANWENDUNG DER WAHRSCHEINLICHKEITSRECHNUNG\par}
\medskip{\Large AUF DIE BESTIMMUNG DER BILANZ\par}\medskip
{\large FÜR WITWENKASSEN ]\par}
\medskip\rule{.15\linewidth}{.3pt}\par\bigskip
{\large [I.]\par}
\pdfbookmark[1]{I. Allgemeine Übersicht über die Methode}{de-witwen-I}
\textit{[Allgemeine Übersicht über die Methode.]}\par
\textit{[Auszug aus einem Votum bei der schriftlichen Abstimmung im Universitätssenat.]}\par
\end{center}
Das vorstehende [hier eingeklammerte] Votum von Herrn Prof. D.: [Das Königliche Universitätskuratorium scheint zu befürchten, dass die Kasse bei der großen Zahl der jetzt vorhandenen Witwen über kurz oder lang nicht mehr imstande sein werde, die inzwischen auf 250 Thl. angewachsenen Pensionen zu bestreiten. Es verlangt daher einen Bericht darüber, ob es einen begründeten Anlass zu einer solchen Besorgnis gibt und mit welchen Mitteln die möglicherweise drohende Gefahr abgewendet werden könne. .\,.\,.\,] trifft den eigentlichen \textit{Kern der Frage} so genau, dass ich der ersten Hälfte dieses Votums nur wörtlich zustimmen kann. Wenn bezweifelt wird, ob die Kasse der ihr obliegenden Verpflichtung dauerhaft nachkommen kann, dann ist dies wahrlich der ungeeignetste Zeitpunkt, \textit{größere} Anforderungen an sie zu stellen.

\indent Ich kann mich noch an die öffentliche Meinung über diese Anstalt vor bis zu 40 Jahren erinnern. Schon damals galt sie als ein herrliches Kleinod der Universität, einzigartig in ihrer Art, und zwar gerade wegen ihrer Besonderheiten. \textit{Völlige} Freiheit, ob man beitreten wollte oder nicht, ja sogar mit einem vergleichsweise geringen Opfer wieder einzutreten, nachdem man ausgetreten war; ein sehr geringer Beitrag. Und damals betrug die Pension nur 150 oder 160 Thl. Nicht die Höhe der Pension war das Anziehende, sondern die \textit{großzügige Art, wie} demjenigen, der Göttinger Professor werden konnte, eine sichere Unterstützung für eine hinterbliebene Witwe angeboten wurde, mit der Aussicht, sie unter weiser Verwaltung nach und nach noch erhöht zu erhalten. Wer mehr wünschte, beteiligte sich daneben noch an einer anderen Witwenkasse. Nun ist die Pension auf 250 Thl. gestiegen, und die großzügige Art ist bis heute dieselbe geblieben. Gebe Gott, dass es niemals nötig werde, daran \textit{irgendetwas} zu ändern! Zwangsweise prozentuale Abzüge vom Gehalt, um durch Drehen am Stundenzeiger das zu erreichen, was nur das allmähliche Vorrücken des Minutenzeigers gewähren kann, wären nicht nur viel zu unwirksam, um den Zweck zu erreichen, sondern würden den edlen Charakter der Anstalt völlig zerstören.

\par\SourceLeaf{125}
Ich bin daher der Meinung, sämtliche Änderungsvorschläge von Herrn Universitätsrat O. für den Augenblick ganz auf sich beruhen zu lassen; in dem P. M., für das wir ihm zu lebhaftem Dank verpflichtet sind, ist gezeigt worden, dass keine unmittelbare Gefahr besteht. Selbst wenn in den nächsten Jahren durch weitere hinzukommende Witwen an die Stelle des letzten, noch immer erfreulichen Überschusses ein gewisses Defizit treten sollte, darf man nicht vergessen, dass die angesammelten Überschüsse zum Teil gerade dazu bestimmt sind, solche durch vorübergehende Umstände entstandenen Schwankungen aufzufangen.

Eine \textit{gründliche} Untersuchung halte ich aber in Übereinstimmung mit dem Reskript und den von Seiner Magnifizenz geäußerten Ansichten durchaus für notwendig. Selbst bei der zuversichtlichsten Einschätzung des Zustands der Gesellschaft wird eine solche Untersuchung jedenfalls zumindest später notwendig werden müssen, schon aus folgendem Grund.

Wenn ich meine \textit{Meinung} äußern darf, \textit{bevor} eine gründliche, auf strenger Berechnung beruhende Untersuchung stattgefunden hat, glaube ich, dass die derzeit große Zahl der Witwen als anomal betrachtet werden muss. Es ist wahr, dass die Zahl der teilnehmenden Professoren in einem gewissen Verhältnis zur Zahl der Witwen stehen muss und dass die erstere Zahl jetzt viel größer ist als früher. Die \textit{jetzt} hohe Zahl der Witwen steht damit aber in keinerlei Zusammenhang. Bleibt die Zahl der teilnehmenden Professoren von nun an stets so groß, dann ist dies \textit{ein sehr ernsthaft zu erwägender Punkt}, aber wegen der fernen Zukunft, nicht wegen der Gegenwart; erst nach 20 oder 30 und mehr Jahren können die Folgen \textit{davon} sehr deutlich werden.

Unter dieser Voraussetzung ist mit Wahrscheinlichkeit anzunehmen, dass die Zahl der Witwen vielleicht schon nach wenigen Jahren wieder abnehmen, vielleicht erheblich abnehmen wird und dass daher die angesammelten Überschüsse von 8149 Thl. wieder anwachsen, vielleicht erheblich anwachsen werden. \textit{Ob aber die Zahl der Witwen beispielsweise innerhalb von \textup{10} Jahren auf oder unter \textup{15} abnehmen wird, ist viel ungewisser.} Angenommen, die Überschüsse wären auf 15000 Thl. oder mehr angewachsen, die Zahl der Witwen bliebe aber hartnäckig bei 16 stehen: Was soll dann geschehen? Einerseits will man die Überschüsse nicht unbegrenzt anwachsen lassen, andererseits steht das \textit{Statut} einer Erhöhung der Pension entgegen. Dann \textit{muss} gründlich geprüft werden, ob und \textit{in welchem Maß} man das \textit{Statut ändern} darf, ohne die Gesellschaft zu gefährden.

Dem Vertrauen, mit dem Seine Magnifizenz und einige der Herren Kollegen mich ehren, indem sie wünschen, dass ich eine solche Prüfung übernehme, will ich mich nicht entziehen. Dabei soll nämlich eine auf Sterblichkeitsgesetzen und der Wahrscheinlichkeitsrechnung beruhende Bilanz zwischen dem Vermögen der Anstalt und ihren Verpflichtungen gezogen werden. Ich muss jedoch Folgendes vorausschicken.

Erstens haben diejenigen Herren eine sehr falsche Vorstellung von der Langwierigkeit solcher Rechnungen, die glauben, sie könnten innerhalb von vier Wochen abgeschlossen werden. Ich kann mich daher umso weniger auf eine bestimmte Frist festlegen, je kleiner der Teil meiner Zeit sein wird, den ich darauf verwenden kann.

Zweitens lassen sich die Rechnungen ohne die nötigen \textit{Daten}, von denen derzeit \textit{überhaupt nichts} vorliegt, gar nicht gründlich durchführen. Worin die erforderlichen Daten bestehen, werde ich weiter unten angeben; ohne sie kann ich mich auf gar nichts einlassen. Ob, auf welche Weise und wie bald sie sich zusammenbringen lassen, muss ich ganz der Kirchendeputation überlassen.

Drittens enthält die besondere Einrichtung unserer Witwenkasse mehrere Elemente, die vom Sterblichkeitsgesetz unabhängig sind und sich einer Berechnung nicht unterwerfen lassen. Deshalb wird dem Endergebnis notwendigerweise eine gewisse Unvollkommenheit anhaften; ich hoffe jedoch, dass sich Ersatzmittel finden lassen, durch deren Verwendung diese Unvollkommenheit unerheblich sein wird.

Ich will nun versuchen, kurz anzudeuten, worauf es bei dieser Arbeit ankommt.

\par\SourceLeaf{126}
Die Verpflichtungen der W. K. zerfallen in drei Hauptrubriken.

I. Verpflichtungen gegenüber den jetzt vorhandenen Witwen und gegebenenfalls deren Kindern,

II. Verpflichtungen gegenüber denjenigen Professoren, die jetzt Teilnehmer der W. K.-Gesellschaft sind.

III. Verpflichtungen gegenüber den künftig beitretenden Professoren.

Ad I. Die Verpflichtung gegenüber jeder einzelnen Witwe ohne minderjährige Kinder hat genau den Wert einer Leibrente für sie und lässt sich daher genau berechnen, wenn man ihr gegenwärtiges Alter kennt und für Sterbetafel und Zinssatz eine bestimmte Wahl trifft. Dass ein Unternehmer, der diese Verpflichtung zu diesem Preis übernähme, in jedem einzelnen Fall eine Art Glücksspiel spielt, versteht sich von selbst (ich werde daher im Folgenden, wo dieser Hinweis immer wieder nötig wäre, darauf verzichten, da dies jedem mit einiger mathematischer Bildung bekannt ist). Ein Unternehmer aber, der mit einer \textit{sehr großen Zahl} von Personen denselben Vertrag abschlösse, hätte bei richtiger Berechnung mit moralischer Gewissheit nur Schwankungen zu erwarten, die im Verhältnis zum Ganzen unerheblich sind.

Sind Kinder vorhanden, muss die Rechnung abgeändert werden, behält aber dieselbe Gültigkeit wie im vorigen Fall. Natürlich muss auch das Alter der Kinder bekannt sein.

Schließlich wäre bei unserer Witwenkasse, die sich wiederverheiratende Witwen ausschließt, streng genommen noch eine weitere Abänderung nötig, die scheinbar\footnote{Es gehört nicht hierher, zu begründen, warum ich diese Einrichtung nur für \textit{scheinbar} vorteilhaft halte. Ich bin aber gern bereit, jedem, der sich dafür interessiert, die Gründe zu nennen.} zum Vorteil der Witwenkasse ist, sich aber natürlich nicht im Voraus berechnen lässt und jedenfalls praktisch \(=0\) zu setzen ist.

Damit lässt sich auch der Gesamtbetrag von I. in Geld bewerten; einen diesem Betrag gleichen Teil des Kapitalvermögens der Kasse muss man als dadurch gebunden betrachten.

Ad II. Ebenso ließe sich auch die Verpflichtung gegenüber jedem einzelnen Professor, der jetzt verheiratetes Mitglied der Gesellschaft ist, in Geld bewerten, wenn es in unserer Gesellschaft genauso wäre wie in denjenigen freiwilligen Gesellschaften, bei denen der jährliche Beitrag oder das Eintrittsgeld nach dem Alter des eintretenden Ehepaars festgelegt wird. Eine solche Gesellschaft unterscheidet sich von unserer aber in Folgendem.

A. Bei jener erlischt der Vertrag, wenn die Frau vor dem Mann stirbt. Soll er bei einer Wiederverheiratung erneuert werden, ist es ein ganz neuer Vertrag, der nach dem Alter der zweiten Frau festzulegen ist. Bei uns gibt es auch unverheiratete Mitglieder, die eine Braut beliebigen Alters wählen können, und ebenso Witwer, die sich möglicherweise wieder verheiraten. All dies lässt sich jetzt aber gar nicht im Voraus berechnen. Ich würde jedoch annehmen, dass es sich ungefähr ausgleichen würde, wenn man für die jetzt verheirateten Mitglieder nach ihrem eigenen Alter und dem ihrer gegenwärtigen Frauen rechnete und dann für die übrigen, derzeit nicht verheirateten Mitglieder den Mittelwert jener ersten Ergebnisse zugrunde legte. Möglicherweise werden bei einigen jetzt verheirateten Mitgliedern einmal nicht ihre gegenwärtigen Frauen, sondern zweite oder dritte Frauen die Witwenpension beziehen; dagegen wird aber zweifellos ein Teil der jetzt nicht verheirateten Mitglieder in diesem Stand bleiben. Ich sehe zumindest nicht, was man hier mehr tun könnte, als die beiden Arten von Möglichkeiten, von denen die einen zum Nachteil und die anderen zum Vorteil der Kasse sind, sich gegenseitig aufheben zu lassen.

B. Außerdem besteht noch der Unterschied, dass Kinder, die vielleicht jetzt noch gar nicht geboren sind, später möglicherweise an den Leistungen teilhaben. Auch das lässt sich daher auf diese Weise nicht veranschlagen; ich glaube jedoch, dass sich für diese Unvollkommenheit ein völlig ausreichender Ersatz finden lässt, den ich hier aber nicht näher entwickeln will, um nicht allzu ausführlich zu werden.

\par\SourceLeaf{127}
Daraus wird deutlich, dass sich auch die Verbindlichkeit II. mit ziemlicher Zuverlässigkeit in Geld bewerten lässt und dass zur Durchführung dieser Rechnungen für I. und II. Geburtsjahr und Geburtstag folgender Personen beschafft werden müssen:
\begin{quote}
der einzelnen jetzt lebenden Witwen,\par
ihrer Kinder unter 20 Jahren, soweit solche vorhanden sind, wie bei Frau Hofr. M., Frau G. J. R. M. und Frau Prof. H.,\par
der jetzt verheirateten Mitglieder,\par
ihrer Ehefrauen.
\end{quote}
\noindent\hspace*{\parindent}Ad III. Am bedenklichsten muss aber das Vorhaben erscheinen, den gegenwärtigen Geldwert der Verbindlichkeit der Kasse gegenüber den künftigen Teilnehmern \textit{in saecula saeculorum} in Zahlen auszudrücken, selbstverständlich nach den jetzigen Statuten und bei der jetzigen Höhe der Pensionen und Beiträge. Und doch ist es \textit{notwendig}, dass man sich davon wenigstens eine ungefähre Vorstellung machen kann. Denn es geht ja gerade darum, \textit{dass die Stabilität} nicht einer Witwenkasse, deren Einrichtungen demnächst je nach den Umständen geändert werden sollen, sondern \textit{unserer Witwenkasse nach ihren jetzigen Einrichtungen beurteilt werden soll.} Dabei wird man natürlich nicht vergessen, dass die Rechnung von gewissen Elementen abhängig bleibt, die sich teils schon jetzt nur annähernd abschätzen lassen, teils im Lauf der Zeit sehr erhebliche Veränderungen erfahren können. Von diesen Elementen nenne ich zwei: die Höhe des Zinssatzes und die Zahl der im Jahresdurchschnitt neu hinzutretenden Mitglieder.

Bei einer Anstalt, die nur zu einem sehr kleinen Teil auf laufenden Beiträgen, hauptsächlich aber auf Kapitalerträgen beruht und beruhen soll, steht die Höhe des Zinssatzes offenbar in einem genauen (umgekehrten) Verhältnis zur Höhe des erforderlichen Kapitals. Wenn beispielsweise zu einem bestimmten Zeitpunkt die Schenkung eines Kapitals von 70000 Thl. gerade ausreichte, um bei einem Zinssatz von 4 p.c. eine Gesellschaft zu erhalten, die im Durchschnitt jedes Jahr gleich viele neue Mitglieder aufnimmt, würde das Sinken des Zinssatzes auf \(3\frac12\) p.c. eine Erhöhung des Kapitals auf 80000 Thl. erfordern. Ich halte diesen Umstand gerade \textit{im Hinblick auf die Schwierigkeit der Beurteilung} für den unerheblichsten. Die Beurteilung kann nicht mehr tun, als die Größe dieses Einflusses klar darzustellen. Daraus folgt von selbst, dass bereits dafür gesorgt werden muss, dass das Kapital im Jahresdurchschnitt einen angemessenen Zuwachs erhält, um dem im Lauf der Zeit allmählich, aber unfehlbar eintretenden Sinken des Zinssatzes zu begegnen.

Ebenso einleuchtend ist, dass die Höhe des erforderlichen Kapitals der durchschnittlichen Zahl der jährlich neu beitretenden Mitglieder (\textit{ceteris paribus}) genau proportional sein wird. Zunächst können wir nur unsere eigenen Erfahrungen zugrunde legen, die seit 100 Jahren vorliegen und bei denen natürlich die neueren und neuesten Zeiten unser Urteil vorzugsweise leiten müssen. Seine Magnifizenz bemerkt mit Recht, dass die aus gestiegenen wissenschaftlichen Bedürfnissen und Anforderungen hervorgegangene Vergrößerung der Zahl der Professoren einen wesentlichen Einfluss auf das Bestehen solcher Professorenwitwenkassen haben muss, die hauptsächlich auf Kapital gegründet sind. Es ist daher sehr wohl möglich, dass die Göttinger Ergebnisse etwa aus den letzten 30 oder 40 Jahren keinen ganz richtigen Maßstab für die Zukunft, besonders für die Zukunft späterer Jahrhunderte, bilden können. Doch diese Ungewissheit liegt in der Natur der Veränderlichkeit aller menschlichen Dinge; ihre Folgen treten \textit{allmählich} hervor, und man begegnet ihnen nur mit einer Wachsamkeit, die niemals einschläft. In unserem Fall berechnet man also das Kapital, das zur dauerhaften Erfüllung der Verbindlichkeit III. erforderlich ist, nach unseren besten gegenwärtigen Kenntnissen, vergisst nicht, dass gerade wegen jener Ungewissheit ein etwas größeres Kapital vorhanden sein muss, \textit{wiederholt} die Rechnung fortlaufend in bestimmten, nicht allzu großen
\SourceLeaf{128}
Zeitabständen, etwa alle 5 oder 10 Jahre, zieht dabei stets die neu hinzugekommenen Erfahrungen heran und betrachtet den Überschuss erst dann als teilweise verfügbar, wenn er sich wirklich \textit{vergrößert} hat.

Aber auch abgesehen von diesen beiden Umständen, oder mit anderen Worten: Selbst wenn man einen bestimmten Zinssatz und eine bestimmte durchschnittliche Zahl der jährlich neu beitretenden Mitglieder zugrunde legt, scheint die Schwierigkeit der Abschätzung doch fast unüberwindlich. Denn die verschiedensten Altersverhältnisse zwischen den Ehegatten kommen vor, von der Wiederverheiratung Verwitweter gar nicht erst zu reden. In dieser Hinsicht scheint der Gutachter also ungefähr auf derselben Stufe zu stehen wie jemand, der im Voraus den Plan einer der vielen Witwenkassen hätte prüfen sollen, die ohne strenge Berücksichtigung des Lebensalters der eintretenden Ehepaare errichtet wurden und fast alle zugrunde gegangen sind. (Wenn Herr Universitätsrat K. glaubt, es werde auch bei all diesen Kassen an \textit{Berechnungen} nicht gefehlt haben, hat er zweifellos recht; wenn er daraus aber auf die Grundlosigkeit der \textit{Wahrscheinlichkeitsrechnung} schließen will, hat er unrecht. Gewiss gibt es viele Wörter, mit denen verschiedene Personen verschiedene Bedeutungen verbinden, und ebenso solche, die wissenschaftlich eine sehr bestimmte Bedeutung haben, unter denen man im Alltag aber oft sehr Verschiedenes zusammenfasst. So verhält es sich mit dem Ausdruck Wahrscheinlichkeitsrechnung. Im strengen Sinn verstanden, kann von ihrer Anwendung in allen Fällen, in denen die nötigen Grundlagen fehlen, gar nicht die Rede sein. Bei der Einrichtung all der gescheiterten Witwenkassen wurde von der strengen Wahrscheinlichkeitsrechnung \textit{überhaupt kein} Gebrauch gemacht, sondern nur von vagen Einschätzungen. Das spreche ich hier nur als Tatsache aus, nicht als Vorwurf, denn eine Grundlage in der Wahrscheinlichkeitsrechnung war schon deshalb tatsächlich unmöglich, weil alle nötigen Voraussetzungen dafür fehlten.) Im vorliegenden Fall ist es zwar unmöglich, aus den einzelnen Elementen nach der Wahrscheinlichkeitsrechnung ein Endergebnis zu ermitteln, gerade weil diese Elemente fehlen. Wohl aber bietet die hundertjährige Erfahrung der Kasse selbst einen reichen Schatz als Grundlage, wenn man sie auf die richtige Weise nutzt. Diese Erfahrungen müssen daher erst gesammelt und geordnet werden. Ich setze voraus, dass ein Buch angelegt wird, in dem seit der ersten Gründung der Gesellschaft sämtliche Mitglieder ohne Ausnahme in der zeitlichen Reihenfolge ihres Eintritts verzeichnet werden, zusammen mit allen Angaben, die für den fraglichen Zweck erheblich sind. Diese Erfahrungen würden allerdings noch viel ergiebigeres Material bieten, wenn für sämtliche beteiligten Personen auch Geburtsjahr und Geburtstag aufgezeichnet wären: für den eintretenden Professor, für seine Frau, falls er schon verheiratet ist oder wenn und sooft er sich nach dem Eintritt verheiratet, und schließlich für die minderjährigen Kinder, die beim Tod des Mitglieds leben. All diese Angaben fehlen aber und ließen sich jetzt in den meisten Fällen nur noch für das Mitglied selbst ergänzen; aus diesen vereinzelten Angaben ließe sich jedoch wenig oder gar kein Nutzen ziehen. Dennoch bleibt das, was sich zweifellos noch jetzt zusammentragen lässt, höchst wertvoll. Ich meine für jedes einzelne Mitglied:

1. \textit{Terminus a quo} und \textit{ad quem} der geleisteten Beiträge.

2. \textit{Terminus a quo} und \textit{ad quem} der bezogenen Witwenpension, in den Fällen, in denen eine solche eintrat.

3. \textit{Terminus a quo} und \textit{ad quem} der bezogenen Waisenpension, wenn nach dem Tod des Vaters oder der Mutter noch minderjährige Kinder vorhanden waren.

Die \textit{Höhe} der Geldbeträge, die von den Mitgliedern beigetragen und von den Witwen und Waisen bezogen wurden, braucht aber gar nicht mit herausgeschrieben zu werden.

Dies wäre also die \textit{dritte Voraussetzung}, deren Beschaffung vor Beginn aller Berechnungen unerlässlich ist. Ich kenne die Einrichtung des Archivs der Witwenkasse überhaupt nicht und weiß daher nicht, ob vielleicht bereits eigens angelegte Bücher vorhanden sind, denen sich dieses Material mit Sicherheit, Vollständigkeit
\SourceLeaf{129}
und Leichtigkeit entnehmen lässt. Jedenfalls könnten aber die zweifellos aufbewahrten 105 Jahresrechnungen dazu dienen. Erst nachdem ich selbst die vorhandenen Unterlagen näher eingesehen habe, könnte ich mich dazu äußern, ob und in welchem Maß ich meine eigene Mithilfe bei dieser Auswertung zusagen kann.

Für jeden einzelnen Teilnehmer, der in diesem Buch aufzuführen ist, lässt sich aus den nach Rubriken geordneten Daten berechnen, wie viel er der Gesellschaft und wie viel diese seinen Hinterbliebenen bei den gegenwärtigen Sätzen geleistet haben und welchen auf den Zeitpunkt seines Eintritts zurückgerechneten Geldwert dies bei einem bestimmten Zinssatz gehabt hätte. Natürlich ist dies bei den einzelnen Personen sehr verschieden, bei einigen positiv, bei anderen negativ. Nach den ewigen Gesetzen ist aber der \textit{Mittelwert} aus einer großen Anzahl ein Element, das wiederum als Mittelwert für die Zukunft zugrunde gelegt werden kann, wenn kein Grund besteht, wesentliche Änderungen der allgemeinen Verhältnisse vorauszusetzen. Schon diese Tabelle selbst kann darüber einen lehrreichen Hinweis geben, wenn man das Ganze gruppiert und etwa den Mittelwert der ersten Hälfte mit dem der zweiten oder das erste, zweite und dritte Drittel miteinander vergleicht. So wird sich herausstellen, wie groß der Geldwert der Verbindlichkeit der Gesellschaft ist, die ihr durch den Eintritt eines neuen Mitglieds \textit{durchschnittlich} zuwächst. Wenn man zugleich nach dem oben schon Bemerkten eine plausible Annahme über die durchschnittliche Zahl der jährlich Hinzutretenden getroffen hat, lässt sich für einen bestimmten Zinssatz berechnen, wie groß das Kapital sein muss, dessen Zinsertrag diese für immer fortlaufende Verbindlichkeit III. decken kann. Alle drei Kapitalbeträge für I., II. und III. zusammengenommen und mit dem tatsächlichen Vermögen der Gesellschaft verglichen, werden dann so genau, wie es die Natur des Gegenstands zulässt, zeigen, ob bei der jetzigen Einrichtung ihre Stabilität \textit{mehr} als gesichert ist oder nur eben ausreicht oder ob sich daraus ihre Instabilität ergibt und deshalb entschieden früher oder später ihr Untergang erwartet werden muss. Dementsprechend wären dann in den verschiedenen Fällen die geeigneten Maßnahmen zu erwägen und einzuleiten.

Dies sind die Grundzüge des Plans, nach dem meiner Meinung nach eine gründliche Prüfung und die Aufstellung einer Bilanz ausgeführt werden könnten und müssten. Es ist eine bedeutende Arbeit, die ich aber gern übernehmen werde, wenn es gewünscht wird. Dass ich diese Skizze hier nur ungefeilt und flüchtig niedergeschrieben vorlege, wird man mit der Kürze der Zeit entschuldigen. Wird eine solche Arbeit jetzt ausgeführt, bleibt es jedenfalls, wie schon oben bemerkt, dringend wünschenswert, dass künftig in bestimmten Zeitabständen immer wieder eine neue Bilanz gezogen wird. Das würde dann viel leichter als beim ersten Mal, wenn ein solches Buch, wie ich es oben erwähnt habe, wenigstens von jetzt an mit allen \textit{Datumsrubriken} angelegt, regelmäßig vervollständigt und fortgeführt würde.

Ich will nun auch noch mein Votum zu ein paar anderen Punkten beifügen, die in den anderen Abstimmungen berührt worden sind.

Ich bin nicht dafür, die Bestimmung der Statuten aufzuheben, die unbesoldete Professoren ausschließt. Die Universität als Körperschaft müsste im Hinblick auf die Witwenkasse stets dringend wünschen, dass Fälle, in denen einem bei Schule oder Kirche Angestellten der Professortitel verliehen wird, sehr selten bleiben. Von einem solchen Fall abgesehen, wird jemand, der weder Besoldung noch Vermögen hat, nicht leicht so unbesonnen sein, eine Ehe einzugehen, sodass die ganze Bestimmung überhaupt selten, vielleicht nie, eine Wirkung haben wird. Möglicherweise könnte aber ein unbesoldeter Professor, der sich dem Tod nahe fühlt und eine Braut hat, die er sonst vor Erlangung einer Besoldung gewiss noch nicht geheiratet hätte, falls ihm der Eintritt in die Witwenkasse offenstünde, dadurch versucht werden, der Witwenkasse durch eine rasche Trauung eine Last aufzubürden.

Solange \textit{bona fide} gehandelt wird, müssen vielmehr die unbesoldeten Professoren jene Klausel als
\SourceLeaf{130}
eine gerechte, zu ihrem Vorteil gereichende Bestimmung betrachten. Sie erspart ihnen die Alternative, entweder schon während der Zeit, in der sie nichts von der Universität erhalten, zur Witwenkasse beitragen zu müssen oder später, wenn sie eine Besoldung erhalten, noch für die ganze Zeit ihres unbesoldeten Professorenstandes doppelt nachzahlen zu müssen.

Meine zweite Bemerkung betrifft den Zinssatz. Hier kann ich dem, was im P. M. des U. R. O. gesagt ist, nicht ganz zustimmen. Vielmehr erscheint mir die Rechnung, nach der der jetzige Zinssatz mit \(4\tfrac1{10}\) Prozent ermittelt wurde, zum Teil als illusorisch. Ich erläutere das an einem Beispiel. Die österreichischen \(4\tfrac12\)-Prozent-Papiere stehen nach dem heutigen Kurszettel bei \(103\tfrac58\). Beim Kauf von einem Bankier wird man alles eingerechnet gewiss \textit{mehr als} 104 tatsächlich zahlen müssen; ich will aber nur bei 104 bleiben. Man erhält also für sein eingezahltes Geld tatsächlich nur \(4\tfrac{17}{32}\) oder nicht ganz \(4\tfrac13\) Prozent Zinsen. Es dauert somit mindestens 12 Jahre, bis man überhaupt sagen kann, dass man tatsächlich 4 Prozent Zinsen erhalten hat. Nun werden aber von diesen Papieren jedes Jahr \textit{sehr große} Summen ausgelost und zum Nennwert zurückgezahlt. Erfolgt die Auslosung schon nach 2 Jahren, hat man tatsächlich nur insgesamt \(4\tfrac23\) Prozent oder für ein Jahr \(2\tfrac13\) Prozent Zinsen erhalten, ohne die Kosten zu rechnen, die mit jeder Einziehung verbunden sind. Für den Besitzer eines solchen Papiers ist es auch immer ein gefährlicher Umstand, dass er einen sehr bedeutenden Verlust erleiden kann, wenn die ihn betreffende Auslosung ihm nicht bekannt wird und er dadurch die rechtzeitige Einziehung versäumt. Für die Witwenkasse wird der Bankier, von dem die Papiere gekauft wurden, wohl immer die nötige Wachsamkeit ausüben, weil ihm selbst jedes anfallende Geschäft einen Gewinn einbringt. Aber die eigentliche Verantwortung für jeden durch ein mögliches Übersehen entstandenen Verlust wird er doch kaum übernehmen. In dieser Hinsicht will ich daher nicht unterlassen, hiermit mitzuteilen, dass bei der Auslosung von \textit{anderthalb Millionen Gulden} der fraglichen Papiere, die heute vor acht Tagen in Wien stattgefunden hat, auch eine der Obligationen der Witwenkasse gezogen wurde: die auf Seite IX. der Rechnung unter Nr. 52 aufgeführte Litr. P Nr. 15472. Dass ich diese Mitteilung machen kann, verdanke ich nur dem zufälligen Umstand, dass ich heute, wo gerade diese Rechnung in meinen Händen ist, die Nachricht von der erfolgten Auslosung in einer Zeitung fand und mir daher die Bezeichnung der ausgelosten Nummer notierte, um sie zu Hause mit der Kapitalliste der Witwenkasse vergleichen zu können. Mit dieser Mitteilung will ich nun diese lange Darlegung beschließen.

\noindent 9. Januar 1845.\hfill\textsc{Gauss.}

\clearpage
\pdfbookmark[1]{II. Untersuchung des gegenwärtigen Zustands der Professorenwitwenkasse zu Göttingen}{de-witwen-II}
\begin{center}
{\large [II.]\par}\medskip
\textit{Untersuchung des gegenwärtigen Zustands der Professorenwitwenkasse zu Göttingen.}\par\medskip
\textit{Vorwort.}\par
\end{center}
\noindent\hspace*{\parindent}In dem Votum, das ich am 8. Januar dieses Jahres in der Witwenkassenangelegenheit abgegeben habe, habe ich die wesentlichen Elemente der Methode angedeutet, die ich für die einzig geeignete halte, um zu einem so gründlichen Urteil zu gelangen, wie es die Natur des Gegenstands zulässt. Die dort bezeichneten, allerdings sehr langwierigen Rechnungen habe ich jetzt abgeschlossen; ihre Ergebnisse sind in der zweiten Abteilung dieser Denkschrift enthalten.

Da ich jedoch bei den meisten Mitgliedern des Kollegiums, dem diese Schrift vorgelegt wird, keine nähere Vertrautheit mit den Grundsätzen solcher Rechnungen voraussetzen kann, dachte ich, sie würden den Gegenstand gern auch noch von anderen Seiten und unter allgemeinverständlicheren Gesichtspunkten betrachtet sehen. Auch wenn sich auf diese Weise keine eigentlich \textit{präzisen}
\SourceLeaf{131}
Ergebnisse gewinnen lassen, sondern nur allgemeine Überschläge und Anhaltspunkte, ist es doch wichtig, diese im Einklang mit den Ergebnissen einer strengeren Methode zu finden; jedenfalls wird dadurch alles in ein helleres Licht gerückt. Außerdem hängen diese Erläuterungen eng mit der Überprüfung eines entscheidenden Punkts des bestehenden Regulativs zusammen. Diese Prüfung halte ich für unumgänglich notwendig, und dabei darf nichts im Dunkeln bleiben. Ich habe daher diese Entwicklungen im ersten Teil dieses Aufsatzes so ausführlich und, wie ich hoffe, so klar dargestellt, dass man ihnen leicht folgen kann.

\Needspace{5\baselineskip}\pdfbookmark[2]{Erste Abteilung}{de-witwen-II-1}
\begin{center}\textit{Erste Abteilung.}\end{center}
\noindent\hspace*{\parindent}Dass der Zustand der Witwenkasse im Senat zur Sprache kam und darüber Verhandlungen stattfanden, in deren Folge das Universitätskuratorium eine gründliche Untersuchung dieses Zustands anordnete, war zunächst durch die im Herbst des vorigen Jahres aufgekommenen Besorgnisse veranlasst. Sie wurden besonders durch den raschen, alle früheren Erfahrungen weit übersteigenden Anstieg der Witwenzahl erregt (seit dem Tod des Geheimen Justizrats M. auf zweiundzwanzig) und durch einen vorübergehenden Mangel an Bargeld für die vollständige Zahlung der Pensionen am gewohnten Tag noch verstärkt.

Dass diese und andere Umstände eine gewisse Beunruhigung hervorriefen, ist umso weniger verwunderlich, als man sich daran gewöhnt hatte, den Zustand der Kasse als höchst blühend anzusehen. Bis Ostern 1829 hatte die jährliche Pension 210 Thl. betragen; durch vier Erhöhungen um jeweils 10 Thl. innerhalb des kurzen Zeitraums von \(6\tfrac12\) Jahren war sie bis Michaelis 1835 auf 250 Thl. gestiegen. Man hielt deshalb damals den Zeitpunkt, an dem die Pensionen auf 300 Thl. angewachsen sein würden, für so nahe, dass man bereits Pläne erwog, wie danach der Überschuss am besten zu verwenden wäre\footnote{Zwei wohlmeinende, inzwischen bereits verstorbene Mitglieder der Kirchendeputation regten an: der eine die Abschaffung der jährlichen Beiträge, der andere die Erweiterung der Waisenpensionen bis hin zur Einrichtung lebenslanger Pensionen für die unverheirateten Professorentöchter.}. Doch gerade von dieser Zeit an begannen sich die Verhältnisse ungünstiger zu entwickeln; zu den Ende 1835 vorhandenen zwölf Pensionierten kamen innerhalb von 9 Jahren zwölf neue Witwen hinzu, während nur zwei Pensionen erloschen.

Die oben erwähnte vorübergehende Unzulänglichkeit des Bargeldbestands ist im Übrigen ein Umstand von geringer Bedeutung, selbst wenn sie eine kurzfristige verzinsliche Anleihe nötig gemacht hätte. Der Jahresrechnung 1844—1845 zufolge scheint dies damals jedoch nicht der Fall gewesen zu sein. Solche Fälle können bei der solidesten Kasse ebenso wie bei der solidesten Privatperson mit vielfältigem Geldverkehr vorkommen, und zwar umso öfter, je mehr man sich bemüht, größere Geldsummen nicht lange ungenutzt liegen zu lassen.

Auch die 1844 so stark gestiegene Zahl der Witwen war für sich genommen noch kein Beweis für eine nahe Gefahr. Man durfte mit Wahrscheinlichkeit erwarten, dass diese Zahl bald wieder abnehmen würde; tatsächlich sind von März bis Juni dieses Jahres drei Witwen gestorben. Es ist auch nicht unwahrscheinlich, dass in nicht langer Zeit eine weitere Abnahme eintreten könnte. Allerdings bietet eine Rechnung von heute auf morgen nur eine sehr unzureichende Beruhigung, und für ein beträchtliches, dauerhaftes Sinken der Witwenzahl gibt es durchaus keinen Grund.

Nicht die zeitweilige Größe der Witwenzahl ist es, die der Einrichtung Gefahr droht, sondern etwas ganz anderes, nämlich
\SourceLeaf{132}
\begin{quote}\textit{die unklare Fassung desjenigen Teils des Regulativs, durch den die Progression der Pensionssätze bestimmt werden soll}\end{quote}
in Verbindung mit
\begin{quote}\raggedright\textit{der gegenwärtig so stark vergrößerten Zahl der Professoren, die an der Witwenkasse teilnehmen.}\end{quote}
\noindent\hspace*{\parindent}Die große Bedeutung des letzteren Umstands ist bereits in meinem oben erwähnten Votum angedeutet. Die Bedeutung einer großen Zahl von Beteiligten ist je nach der Beschaffenheit einer Witwenkasse sehr verschieden. Für eine Witwenkasse, die sich durch die Beiträge der Mitglieder (oder durch die Eintrittsgelder oder durch beides zusammen) vollständig selbst erhält, ist eine sehr große Teilnehmerzahl nur vorteilhaft, vorausgesetzt, dass die Kasse auf einer richtigen Berechnung beruht. Eine doppelt so große Gesellschaft \textit{dieser} Art hat unter sonst gleichen Umständen eine doppelt so große Witwenzahl zu erwarten wie eine Gesellschaft der einfachen Größe. Sie hat aber auch genau die doppelten Einnahmen und kann deshalb jeder einzelnen Witwe genau ebenso viel gewähren, jedoch mit größerer Sicherheit gegen die wechselnden Schwankungen, die bei der größeren Gesellschaft im Verhältnis zum Ganzen geringer sind als bei der kleineren.

Ganz anders verhält es sich dagegen mit einer Einrichtung zur Witwenversorgung, die eine rein unentgeltliche Unterstützung bietet und deren Mittel ein für alle Mal eine gegebene Größe haben (durch einen bestimmten Kapital- oder Grundbesitz). Auch hier wird jede Erweiterung des Teilnehmerkreises eine im gleichen Verhältnis vermehrte Witwenzahl zur Folge haben. Jede einzelne Witwe wird deshalb aus den gegebenen Mitteln nicht mehr so viel erhalten können wie vorher bei beschränktem Teilnehmerkreis. Allerdings wird die Vergrößerung der Witwenzahl, die der vergrößerten Teilnehmerzahl entspricht, erst nach mehreren Jahrzehnten ihre \textit{volle} Stärke erreichen und sich bis dahin im natürlichen Lauf der Dinge allmählich entwickeln. Um die Vorstellung festzuhalten, nehmen wir an, der Umfang einer solchen Gesellschaft (die eine rein unentgeltliche Unterstützung bietet) habe sich innerhalb einer gewissen Zeit verdoppelt. Man wird sich dann bald auf eine größere Witwenzahl und damit, wenn das Vermögen selbst nicht angegriffen werden soll, auf eine Verminderung der jeder einzelnen Witwe zu gewährenden Pension einstellen müssen; diese Herabsetzung wird allmählich bis auf die Hälfte fortschreiten. Hätte eine solche Gesellschaft aber ein Statut, nach dem den Witwen trotz ihrer steigenden Zahl fortwährend gleichbleibende Pensionen gezahlt werden \textit{müssen}, so würde sie notwendig zugrunde gehen. Es gibt jedoch zwei Fälle, in denen dieser Verlauf eine Veränderung erfahren wird oder erfahren kann. \textit{Erstens}, wenn die Mittel der Kasse vor der Erweiterung des Teilnehmerkreises mehr als ausreichten, um die bestehenden Pensionen zu bestreiten, sodass das Vermögen fortwährend zunehmen und bis dahin etwa auch der Pensionssatz von Zeit zu Zeit erhöht werden konnte. Hier wird die Wirkung des erweiterten Umfangs offenbar vom \textit{Wie viel?} abhängen. Hatte die Kasse vorher einen großen jährlichen Überschuss und ist die Vergrößerung der Teilnehmerzahl nicht sehr bedeutend, so kann sie die Gefahr vielleicht überstehen. Die Vermögenszunahme wird nur immer langsamer und langsamer werden, und möglicherweise reichen die Kräfte der Kasse, wenn sich die Folge jener Ursache erst ganz entwickelt hat, noch aus, um auch der größeren Witwenzahl die volle Pension zu gewähren. War dagegen der jährliche Überschuss anfangs nicht groß, die Vermehrung der Teilnehmerzahl aber sehr erheblich, so wird der jährliche Überschuss bald in ein Defizit übergehen. Der Ruin der Kasse wird dann zwar etwas später eintreten, als wenn Mittel und Ansprüche ursprünglich im Gleichgewicht gewesen wären, aber doch ebenso unfehlbar. \textit{Zweitens} darf man bei einer Kasse, deren Teilnehmerzahl überhaupt gering ist und auch nach ihrer Vergrößerung noch als klein gelten muss, keinen so regelmäßigen Verlauf erwarten wie bei größeren Kassen. Die in der Natur der Sache liegenden, bei kleinen Zahlen aber \textit{verhältnismäßig} viel größeren Schwankungen können die Regelmäßigkeit in der Folge der Erscheinungen
\SourceLeaf{133}
abschwächen, ja ganz verdunkeln, ohne die Richtigkeit des Satzes im Geringsten zu beeinträchtigen, dass nach Mittelzahlen aus hinreichend langen Zeiträumen auf die doppelte Teilnehmerzahl auch die doppelte Witwenzahl folgen muss. Aus jenem Grund kann es aber geschehen, dass bei einer kleinen Gesellschaft die verhältnismäßig vergrößerte Witwenzahl länger ausbleibt als bei einer großen; sie kann jedoch ebenso gut viel früher eintreten. Bei einer kleinen Gesellschaft kann es vorkommen, dass die Witwenzahl während einer beträchtlichen Anzahl von Jahren nach der Vergrößerung der Teilnehmerzahl nur ganz unbedeutend zunimmt, beinahe unverändert bleibt, ja sogar wieder etwas zurückgeht. Das wäre jedoch im Grunde alles andere als wünschenswert, falls sich die Verwaltung dadurch in eine trügerische Sicherheit wiegen ließe und im Vertrauen auf den augenblicklich noch steigenden Vermögensstand eine weitere \textit{Erhöhung} der Pension beschlösse, zu einer Zeit, in der eine gründliche, über den nächsten Tag hinausblickende Überlegung vielleicht schon die Notwendigkeit einer \textit{Beschränkung} erkannt hätte. Denn es bedarf keines Beweises, dass notwendig werdende Beschränkungen umso größer ausfallen müssen, je länger man sie aufgeschoben hat.

Was über reine Unterstützungskassen gesagt wurde, lässt sich nun leicht auf solche Kassen anwenden, die zwischen ihnen und den vollständig durch Beiträge selbst erhaltenen Kassen stehen. Eine solche gemischte Kasse ist die Professorenwitwenkasse, obwohl sie wegen der Geringfügigkeit der Beiträge jenen viel näher steht als diesen. Auf der Grundlage jährlicher Beiträge von 10 Thl. könnte den Hinterbliebenen der Beteiligten, wie aus den in der zweiten Abteilung zu erörternden Berechnungen folgt, höchstens eine Pension von 44 Thl. oder von 48 Thl. gewährt werden, je nachdem, ob ein Zinsfuß von \(3\tfrac12\) oder von 4 Prozent vorausgesetzt wird. Dabei ist für mögliche Verluste sowie für Verwaltungs- und andere Kosten noch nichts abgezogen. Was darüber hinaus gewährt wird, also nach dem seit 1835 bestehenden Pensionssatz jährlich 202 bis 206 Thl., ist als Leistung einer rein unentgeltlichen Unterstützung zu betrachten. Hinsichtlich der Wirkungen der steigenden Teilnehmerzahl gilt dafür genau dasselbe, was oben für solche Kassen entwickelt wurde.

Dadurch erhält der Umstand, dass die Zahl der Teilnehmer an unserer Witwenkasse jetzt um die Hälfte größer ist als im Durchschnitt vor 20 bis 30 Jahren, allerdings ein ernstes Gewicht. Um dieses richtig einschätzen zu können, muss zugleich sorgfältig bedacht werden, dass die in letzter Zeit so groß gewordene Witwenzahl, oder richtiger die Zahl der Pensionen (nach dem \textit{Durchschnitt} der letzten \textit{acht} Jahre \(=20\)), keineswegs eine Folge der jetzigen großen Teilnehmerzahl ist. Sie wäre vielmehr ebenso groß, wenn die Teilnehmerzahl auch nicht so stark vermehrt worden wäre. Das geht daraus hervor, dass die Ehemänner der Witwen, die in den letzten acht Jahren den Bestand gebildet haben (beziehungsweise die Väter der Waisen, die Pension bezogen haben), fast sämtlich schon vor dem Anstieg der Teilnehmerzahl, ja meistens schon sehr lange davor, der Gesellschaft angehört haben. Vielmehr muss bei einer Gesellschaft mit wachsendem Umfang die jeweilige Witwenzahl mit der Teilnehmerzahl mehrere Jahrzehnte zuvor verglichen werden und nicht mit der gleichzeitigen Teilnehmerzahl. Danach liegt nun folgende Schlussfolgerung sehr nahe: Ebenso wie aus dem früheren Zustand der Gesellschaft, deren Teilnehmerzahl vor 20 bis 30 Jahren zwischen 31 und 38 schwankte, jetzt eine durchschnittliche Witwenzahl von 20 hervorgegangen ist, kann ganz wohl wiederum nach einigen Jahrzehnten aus dem jetzigen Umfang der Gesellschaft — mit 51 Beteiligten — eine Witwenzahl von 30 erwachsen, und zwar ohne jede Gewähr, dass diese Zahl eine unüberschreitbare Höchstzahl sei. Damit wird nicht gesagt, dass dies gewiss tatsächlich geschehen \textit{werde}, sondern nur, dass es nach den bisherigen Präzedenzfällen geschehen könne, ohne dass man es gerade als etwas Außerordentliches ansehen dürfte. Jedenfalls zeigt schon eine solche grobe Überschlagsrechnung, dass die Witwenkasse bei den möglichen Wechselfällen ein viel höheres Spiel spielt, als bisher geglaubt worden sein mag.

\par\SourceLeaf{134}
Gerade dadurch erhält nun aber die Unklarheit\footnote{Wer an dieser Bezeichnung einer seit einem halben Jahrhundert geltenden Anordnung Anstoß nimmt, möge sein Urteil zurückstellen, bis er die erste Abteilung ganz gelesen hat.} des Regulativs bei derjenigen Bestimmung, durch die die Höhe und das Fortschreiten des Pensionssatzes geregelt werden sollen, einen sehr bedenklichen Charakter. Die eigenen Worte des Reskripts des Universitätskuratoriums vom 20. November 1794, durch das diese Regelung genehmigt wurde, lauten:
\begin{quote}
— — — — Zweitens genehmigen wir, dass jedes Mal, wenn sich das Vermögen der Kasse um 5000 Thl. vermehrt hat und die anderen Einnahmen des Witwenfonds keine Verminderung erfahren haben und auch die Anzahl der Pensionen nicht über 15 gestiegen ist, jede Pension um 10 Thl. erhöht werden soll.
\end{quote}
\noindent\hspace*{\parindent}Mangelhaft ist diese Bestimmung darin, dass sich nicht ganz unzweideutig erkennen lässt, \textit{was} an einer Pensionserhöhung eigentlich von den vorangehenden Bedingungen abhängig sein soll: ihr Fortbestehen oder bloß ihr Anfang; mit anderen Worten (wobei ich nur die letzte Bedingung betrachte),
\begin{quote}
ob eine Erhöhung, die dem Statut gemäß zu einer Zeit eingetreten ist, als die Witwenzahl höchstens 15 betrug, wieder aufhören oder wenigstens zweckmäßig verändert werden soll, sobald später die Anzahl der Pensionen jene festgelegte Zahl überschreitet,
\end{quote}
oder aber,
\begin{quote}
ob eine einmal eingetretene Erhöhung unabhängig von der späteren Überschreitung dieser Zahl dennoch unabänderlich fortdauern soll.
\end{quote}
\noindent\hspace*{\parindent}Dass die obige Formulierung der Vorschrift natürlicher zur zweiten Auslegung führt als zur ersten, wenn man ohne jede Rücksicht auf die Folgerungen aus ihrem Inhalt nur den Wortlaut betrachtet, will ich umso weniger bestreiten, als der sprachliche Gesichtspunkt bei meiner gegenwärtigen, hauptsächlich auf den inneren Gehalt der Anordnung selbst gerichteten Untersuchung ganz untergeordnet ist. Ich kann jedoch nicht umhin, zum Vergleich auch die Fassung hierherzusetzen, in der \textsc{Brandes} die Verfügung in seinem bekannten Werk über die Universität Göttingen anführt. Da \textsc{Brandes} 1794 im Ministerium als Referent für die Universitätsangelegenheiten tätig war, gehört seine Auffassung jedenfalls zur Sache, auch wenn sie vom juristischen Gesichtspunkt aus, der meiner Untersuchung ebenfalls fremd ist, die im offiziellen Reskript einmal gebrauchte Wortfassung nicht außer Kraft setzen kann. An der angegebenen Stelle, S. 254, heißt es:
\begin{quote}
Ferner wurde damals beschlossen, dass jedes Mal, wenn das Kapitalvermögen der Kasse um 5000 Thl. angewachsen sei, jede Pension um 10 Thl. vermehrt werden solle, \textit{solange} die Zahl der Pensionierten nicht über 15 hinausgeht, was noch nie der Fall war.
\end{quote}
\noindent\hspace*{\parindent}Danach scheint \textsc{Brandes} den Vorbehalt hinsichtlich der 15 Pensionen eher im Sinn der \textit{ersten} Interpretation verstanden, ihn aber wegen des zuletzt von ihm angeführten Umstands für praktisch ganz unerheblich gehalten zu haben. Dadurch lässt sich vielleicht auch erklären, dass bei der Wortfassung des Reskripts nicht für die größtmögliche Genauigkeit gesorgt wurde.

\textsc{Brandes} hätte jedoch wahrscheinlich ganz anders geurteilt, wenn er vorher die Tatsachen genau geprüft hätte. \textsc{Brandes} kann mit der Angabe »was noch nie der Fall war« nicht den siebenjährigen Zeitraum von der Einführung der Bestimmung bis zur Abfassung seines Buches gemeint haben, da der Erfahrung aus einem so kurzen Zeitraum überhaupt kein Gewicht beigelegt werden könnte. Er muss vielmehr die gesamte seit der Stiftung der Kasse vergangene Zeit gemeint haben. Dann ist seine Behauptung aber sachlich unrichtig. Die Zahl der aus der Kasse bezahlten Pensionen war tatsächlich schon einmal über 15 gestiegen, nämlich während der ersten sechs Monate des Jahres 1778, als 16 Pensionen bestanden; derselbe Fall wäre sogar schon
\SourceLeaf{135}
zwei Jahre früher eingetreten, wenn die erst 1794 eingeführte Verlängerung der Waisenpensionen bis zum Alter von 20 Jahren schon damals gegolten hätte. Dieser Umstand erhält jedoch ein sehr ernstes Gewicht, wenn man gemäß der oben gemachten Bemerkung bedenkt, dass 20—30 Jahre vor jener Zeit, nämlich von 1747—1757, die durchschnittliche Teilnehmerzahl nur 21—22 betrug, 1794—1802 dagegen 35—36.

Über 15 ist die Zahl der Pensionen danach erst wieder Ostern 1837 gestiegen; seitdem ist sie stets darüber geblieben. Die Kasse hat den vollen Pensionsbetrag einschließlich aller seit 1794 eingetretenen aufeinanderfolgenden Erhöhungen weitergezahlt und damit wenigstens \textit{implizit} — denn ob die Kirchendeputation vorher darüber verhandelt hat, ist mir nicht bekannt — die zweite Interpretation des zweifelhaften Punkts angenommen.

Wollen wir nun aber unter Beiseitelassung sprachlicher und formell juristischer Rücksichten zwischen den beiden Interpretationen nur nach ihren inneren Gründen entscheiden, so drängt sich zunächst sofort die Frage auf: Wenn es wirklich unbedenklich ist, eine erhöhte Pension auch für 16 Beziehende ungeschmälert \textit{fortbestehen} zu lassen, warum soll es dann verboten sein, sie auch bei 16 Beziehenden \textit{anfangen} zu lassen? Die Gefahr, wenn eine besteht, ist im einen Fall doch genau so groß wie im anderen. Dieses Argument wird noch schlagender, wenn man zu größeren Zahlen übergeht. Denn eine erhöhte Pension bei 17 Beziehenden (und wie viel mehr bei 18, 19 und so weiter) fortbestehen zu lassen, ist doch ganz offenbar für die Kasse gefährlicher, als die Erhöhung bei 16 anfangen zu lassen. Nimmt man die zweite Interpretation an, so ist aber jenes erlaubt und dieses verboten.

Zu welchen Folgerungen eine streng konsequente Durchführung der zweiten Interpretation führt, lässt sich leicht überblicken.

Im gedruckten Regulativ von 1838 wird die fragliche Anordnung in §. 10 mit den Worten eingeleitet: Die Witwenpension \textit{wird} teils nach dem Vermögensstand der Kasse, teils nach der Zahl der Witwen \textit{bestimmt}. Nach der Einleitung zur ersten Veröffentlichung des Regulativs (1833) soll dieses die Verpflichtungen und Rechte der Teilnehmer feststellen. Ein neues Mitglied tritt bei, indem es ein ihm zur Kenntnisnahme der Pflichten und Rechte vorgelegtes Exemplar unterschreibt. Man muss daher annehmen, dass das Regulativ diese \textit{vollständig} enthält und dass die Kasse gegenüber den Mitgliedern oder deren Hinterbliebenen keine Rechte geltend machen kann, die nicht in diesem Regulativ enthalten sind.

Nun findet sich darin aber kein einziges Wort, das ein Recht vorbehält, den Pensionssatz gegebenenfalls wieder herabzusetzen, es sei denn, man nimmt die erste Interpretation jener Bestimmung des Pensionssatzes nach der Witwenzahl an. Anderenfalls muss man bei strenger Konsequenz einräumen, dass die Kasse verpflichtet sei, sämtliche Erhöhungen, die bei einer Pensionszahl unter 16 eingetreten sind, ungeschmälert weiterzuzahlen, die Zahl der Witwen (und Waisen) möge später (zum Beispiel infolge des insgesamt erweiterten Teilnehmerkreises) \textit{so hoch anwachsen, wie sie wolle.}

Das ist aber geradezu ungereimt, sofern man nicht annimmt, dass die Regierung die Gewähr leisten müsse; dies zu beurteilen liegt außerhalb meiner Zuständigkeit.

Bei jedem bestimmten Zinsfuß kann eine Kapitalzunahme von 5000 Thl. die Pensionserhöhung um 10 Thl. nur für eine bestimmte Zahl von Pensionierten decken; bei einem Zinsfuß von 3 Prozent\footnote{Als der Vorschlag zu der fraglichen Regelung im Juli 1794 eingebracht wurde, rechnete man in unzweideutigen Worten nur mit dieser Verzinsung und nicht mit 4 Prozent. Danach ist also die folgende Stelle im Aufsatz des Herrn Universitätsrats O. vom 15. Dezember 1844, S. 5:
\begin{quote}\raggedright
‘Bei der im Jahr 1794 getroffenen Bestimmung .\,.\,.\,.\,. ist wahrscheinlich eine Berechnung zugrunde gelegt worden,\par
‘nach der die Zinsen des auf 5000 Thl. erhöhten Fonds bei 4 Prozent 200 Thl. betra-\par
‘gen, davon \(\tfrac14\) wieder zum Kapital zu schlagen, \(\tfrac34\) aber unter die Witwen zu verteilen\par
‘seien, was dann bei 15 Witwen für jede 10 Thl. betragen würde’
\end{quote}
zu berichtigen. Von einer solchen Berechnung, von 4 Prozent Zinsen und von der Zurücklegung eines Viertels davon findet sich in den bald näher zu betrachtenden Verhandlungen von 1794 \textit{gar nichts}.} für höchstens
\SourceLeaf{136}
15, bei einem Zinsfuß von \(3\tfrac12\) Prozent für höchstens 17 und bei einem Zinsfuß von 4 Prozent für höchstens 20 Pensionierte; der Zinsertrag jener Kapitalvermehrung wird, wenn diese Zahlen erreicht sind, dadurch vollständig aufgezehrt. Steigt also die Zahl der zu Pensionierenden über die jeweiligen Grenzen, so ist zur Bestreitung aller übrigen Pensionen nichts vorhanden außer 1) dem Überschuss, den die jährlichen Einnahmen der Kasse vor den Erhöhungen des Kapitals und der Pensionssätze erbracht hatten, oder vielmehr erbracht hätten, wenn die jeweilige festgelegte Pensionszahl (15; 17; 20) damals bestanden hätte\footnote{In Wirklichkeit hatten die Einnahmen damals (1794) schon für 18 Pensionierungen nicht ganz ausgereicht, obwohl zu jener Zeit noch ein jährlicher Zuschuss von 150 Thl. aus der Kirchenkasse gezahlt wurde, der später aufgehört hat. Die obige Überschlagsrechnung erfährt jedoch eine Veränderung, weil die Progressionsregel vor allem infolge von Unregelmäßigkeiten während der westphälischen Regierung nicht genau befolgt wurde. Hätte man sich ganz streng daran gehalten, so hätten die Pensionssätze seit 1815 stets schon bei einem geringeren Kapitalstand erhöht werden müssen, als es tatsächlich geschah, — und das jetzige Kapitalvermögen wäre um vielleicht 5000 Thl. ärmer.}. 2) Der etwaigen seit jener Zeit bewirkten Steigerung der Apothekenpacht. 3) Dem vergrößerten Ertrag der Mitgliederbeiträge infolge ihrer gewachsenen Zahl. Diese unsicheren und schwachen Hilfsquellen wären jedoch bei weiterem Überschreiten jener festgelegten Zahlen bald erschöpft, und zwar umso schneller, je höher der Pensionssatz selbst bereits angewachsen ist. Diese letzte Bemerkung ist insofern von großer Bedeutung, als daraus mit größter Klarheit hervorgeht, dass die Gefahr aus einer konsequenten Befolgung der zweiten Interpretation umso größer wird, je mehr Pensionserhöhungen bis zum Überschreiten der festgelegten Zahl bereits stattgefunden haben.

Wenn oben bemerkt wurde, dass im gedruckten Regulativ keinerlei Vorbehalt zu finden ist, mit dem ein früher oder später aus dieser Ursache folgendes Ausbluten der Kasse aufgehalten werden könnte, so darf ich nicht verschweigen, dass in die Quittungsformulare, mit denen sich die Witwen ihre Pensionen auszahlen lassen, der Vorbehalt aufgenommen wurde, die Pension sei auf .\,.\,.\,.\,. Rthl. für jetzt und \textit{solange die Umstände der Kasse es gestatten werden} festgesetzt. Wahrscheinlich kennen nur wenige Mitglieder der Witwenkasse diese Klausel; mir selbst ist sie jedenfalls erst ganz vor Kurzem bekannt geworden, obwohl ich 38 Jahre Teilnehmer gewesen bin. Sie ist jedoch nicht dazu bestimmt, wie ich anfangs vermutete, möglichen Gefahren aus der Progressionsregelung vorzubeugen; denn sie steht mit genau denselben Worten auch schon in den gedruckten Quittungsformularen vor 1794. Solche ganz allgemein gefassten Vorbehalte mögen in mancher Hinsicht ihr Gutes haben. Im gewöhnlichen Lauf der Dinge bleiben sie aber, wenn keine außerordentlichen Anlässe eintreten, so lange ohne Anwendung, bis die höchste Not dazu zwingt. Es ist kein Entscheidungskriterium, kein Maßstab angegeben, an dem man erkennen kann, ob die Umstände der Kasse die Zahlung gestatten oder nicht gestatten. Wartet man so lange, bis man schon wiederholt gezwungen ist, zur Zahlung der Pensionen auch das Kapital anzugreifen, so hat man sehr wahrscheinlich bereits viel zu lange gewartet; dann wird sich bewähren, was [S. 128, Z. 12] bemerkt wurde. Jedenfalls besteht für die Bewahrung des Rufs der Kasse als solide Einrichtung ein großer Unterschied zwischen einem Rückgang des Pensionssatzes infolge einer ganz bestimmten, feststehenden Regel (wie bei der ersten Interpretation) und einer Kürzung der Pensionen, zu der sich die Kasse schließlich gezwungen sieht, weil sie die Verpflichtungen nicht mehr erfüllen kann, die sie nach dem
\SourceLeaf{137}
Statut (in der zweiten Interpretation) eigentlich \textit{unbedingt} übernommen hat.

Die vorstehenden Ausführungen sollten die lebenswichtige Bedeutung der Progressionsregelung bei einer Gesellschaft mit erheblich wachsender Teilnehmerzahl und damit die Wahrheit meiner auf S. [127] aufgestellten Behauptung darlegen. Um diesen Gegenstand jedoch von allen Seiten zu beleuchten, muss der Entstehung des betreffenden Statutsartikels Schritt für Schritt nachgegangen werden. Ich habe dazu die betreffenden Akten sorgfältig gelesen und wiederholt gelesen und gebe daraus einen Auszug, soweit sie jenen Statutsartikel betreffen. Dabei werde ich hier und da auch einige an sich untergeordnete Nebenumstände hervorheben müssen, wenn sie dazu beitragen können, den Verlauf dieser Verhandlungen verständlicher zu machen. Vorab bemerke ich, dass 1794 der jährliche Beitrag 5 Thl. Gold betrug, die Witwenpension 110 Thl. Kassenmünze und dass vater- und mutterlose Waisen bis zum vollendeten \(12^{\text{ten}}\) Jahr Anspruch auf die Pension hatten.

In einem an die Universität gerichteten Ministerialreskript vom 30. Juni 1794 wurde unter Hinweis auf ein schon einige Zeit zuvor vom König an die Witwenkasse gegebenes Geschenk von 1000 Thl.\footnote{Kassenmünze. Nach der Rechnung für 1793 wurde es am 18. April 1793 eingezahlt.} die Bewilligung eines zweiten Geschenks von 500 Thl. Gold mitgeteilt. Dabei wurde hinzugefügt, dass diese Geschenke eine baldige Pensionserhöhung ermöglichen sollten und man deshalb erwarte, dass die Teilnehmer auch ihrerseits zu diesem Zweck beitragen und bereit sein würden, die jährlichen Beiträge von 5 Thl. Gold auf 10 Thl. Kassenmünze zu erhöhen. Nach den Berechnungen in einem beiliegenden P. M. sei es nicht zweifelhaft, dass schon jetzt ohne Weiteres eine Pensionserhöhung so eingeführt werden könne, dass die sechs ältesten Witwen statt der bisherigen 110 Thl. künftig 150 Thl. und alle übrigen jeweils 130 Thl. erhielten. Zum Schluss wurde angeboten, falls nicht sämtliche Kapitalien der Witwenkasse vollkommen sicher angelegt seien, ihre sichere Unterbringung zu 3 Prozent bei öffentlichen oder städtischen Kassen zu veranlassen. Ein ähnliches Angebot war bereits einmal bei den Bemerkungen zur Jahresrechnung für 1792 gemacht worden.

Die beigefügte Anlage, deren Verfasser nicht genannt ist, im Einzelnen durchzugehen, ist für meinen Zweck nicht nötig. Ein paar Nebenumstände will ich jedoch hervorheben.

I. Die Kapitalien der Witwenkasse seien, heißt es, zu unterschiedlichen Zinsfüßen ausgeliehen, einige\footnote{Damals beinahe der dritte Teil des Kapitalvermögens.} zu 3 Prozent, andere höher. Da der Zinsfuß für sämtliche Kapitalien aber leicht auf 3 Prozent zurückgehen könne und bei Überschlagsrechnungen mit möglichst sicheren Summen gerechnet werden müsse, wolle man bei den Berechnungen auch nicht mehr als 3 Prozent voraussetzen.

Daraus und aus dem eben angeführten Schluss des Reskripts erklärt sich, warum auch in den Verhandlungen bei der Universität für jeden künftigen Kapitalzuwachs ohne weitere Bemerkung nur mit 3 Prozent gerechnet wurde. Nur für die schon vorhandenen und bereits angelegten Kapitalien wurden die Zinsen mit \(3\tfrac12\) Prozent angesetzt. Vergleiche dazu die Anmerkung zu S. [131.]

II. Um zu überschlagen, auf welche Witwenzahl die Rechnung gestellt werden müsse, fährt der Verfasser fort:

‘Will man nun nach den bisherigen Erfahrungen annehmen, dass 3 bestehende Ehen eine Witwe zu er-\par
\noindent ‘nähren haben, so würden die 26 verheirateten Professoren (unter einer Gesamtzahl von 36) etwa 9 Witwen\par
\noindent ‘zu unterhalten haben. Da es aber größere Sicherheit bietet, den äußersten Fall zugrunde zu legen,\par
\noindent ‘setze man lieber für \(2\tfrac12\) Ehen \textit{eine} Witwe an, sodass die bestehenden\par
\noindent ‘26 Professorenehen — 10 Witwen zu unterhalten hätten.’
\par\SourceLeaf{138}
Bei den vonseiten der Universität gemachten Überschlagsrechnungen hielt man jene 3 oder \(2\tfrac12\) Ehen auf eine Witwe für zu viel und legte das Verhältnis von 2 Ehen auf eine Witwe zugrunde.

Ich habe die Stelle des P. M. hier nur deshalb angeführt, weil dadurch verständlich wird, dass man sich mit dem Verhältnis von zwei Ehen auf eine Witwe so leicht zufriedengab. Sehr wahrscheinlich entspricht aber auch dieses den Verhältnissen der Professorenwitwenkasse noch nicht; vielmehr sollten noch weniger Ehen auf eine Witwe gerechnet werden. Näheres zur Sache selbst wird weiter unten folgen. Der Verlauf des Geschäfts erinnert jedoch (wenn es erlaubt ist, hier einen Vergleich aus einem niedrigeren Bereich heranzuziehen) unwillkürlich an Käufer, die bei unvollkommener eigener Warenkenntnis glauben, ein gutes Geschäft gemacht zu haben, wenn sie weit unter dem zuerst verlangten Preis eingekauft haben, obwohl sie bei näherem Hinsehen noch immer zu teuer bezahlt haben. Ich brauche nicht daran zu erinnern, dass ich diesen Vergleich nicht über Gebühr ausgedehnt wissen will; denn der unbekannte Antragsteller hat die Verhältnisse \(3:1\) und \(2\tfrac12:1\) ohne Zweifel in gutem Glauben an ihre Zulässigkeit vorgebracht.

Als der damalige Prorektor F. am 6. Juli das Reskript im Senat in Umlauf setzte, fügte er den beiden darin enthaltenen Beratungsgegenständen (Erhöhung der Beiträge und Erhöhung der Pensionen) noch einen dritten hinzu: den Vorschlag, die Waisenpensionen bis zum vollendeten \(20^{\text{sten}}\) Lebensjahr zu verlängern. Er überließ es den Senatsmitgliedern, sich dazu gleich schriftlich oder in der für den 12. Juli angesetzten Senatsversammlung zu äußern.

Dieses Rundschreiben ist von 17 Senatsmitgliedern unterzeichnet; von den dabei abgegebenen Äußerungen sind hier nur wenige zu erwähnen.

Der damalige Kurator der Witwenkasse, P., stellt vor allem den Grundsatz auf, die Kasse sei den gegenwärtigen Witwen ebenso viel schuldig wie den künftigen, sie sei aber auch den künftigen Witwen genau so viel schuldig wie den gegenwärtigen. Diese (an sich tatsächlich sehr vage) Formulierung erläutert er so, dass jede künftige Witwe, die weniger erhalte als eine andere früher erhalten habe, (seiner Meinung nach) wirklich geschädigt werde. Der erste Grundsatz müsse daher sein, die Pensionshöhe so zu bestimmen, dass sie nach höchster Wahrscheinlichkeit niemals wieder vermindert zu werden brauche. In dieser Hinsicht hält P. die Berechnung in der Anlage des Reskripts aber nicht für sicher genug. Man dürfe nicht \(2\tfrac12\) Ehen auf 1 Witwe rechnen, sondern nur 2, müsse also das Maximum der Witwen nicht auf 10—12, sondern auf 14—15 festsetzen und folglich auch geringere Pensionshöhen annehmen.

\textsc{Kaestner} hält die Frage für zu verwickelt und schwierig, als dass ohne eine \textit{ausführliche} und \textit{genaue} Untersuchung etwas festgesetzt werden könne. Auch er sei der Ansicht, dass nur \textit{höchstens} 2 Ehen auf 1 Witwe gerechnet werden dürften. Da er schon lange aus der Witwenkasse ausgeschieden sei (er war von 1755—1773 Teilnehmer gewesen), habe er in der Sache keine Stimme (als Senior der philosophischen Fakultät war er allerdings Mitglied der Kirchendeputation). Er rate aber, keinen Beschluss zu fassen, ohne vorher einen Sachverständigen, etwa den p. \textsc{Kritter}, zu befragen.

G. wünscht ebenfalls, die Mittel der Kasse durch genaue Berechnungen zu ermitteln, und weist anhand der hannoverschen, bremischen und anderer Witwengesellschaften auf die \textit{schrecklichen} Folgen einer übereilten Bewilligung zu großer Pensionen hin.

Die übrigen Voten stimmen teils den vorigen zu, teils entwickeln sie Bedenken wegen der Beitragserhöhung oder der Verlängerung der Waisenpensionen; dies braucht hier nicht auszugsweise wiedergegeben zu werden.

In der Senatssitzung vom 12. Juli, an der einschließlich des Prorektors 12 Professoren teilnahmen, erklärten sich 9 unbedingt \textit{für} die Erhöhung der Beiträge, 2 mit dem Zusatz, dass sie die Erhöhung für zu groß hielten. Einer, der sich bei der schriftlichen Abstimmung nachdrücklich dagegen ausgesprochen hatte, wollte sich der Mehrheit anschließen. — F.s Vorschlag zur Verlängerung der Waisenpensionen wurde bis zu einer genaueren Prüfung der Kassenverhältnisse noch zurückgestellt. — Wegen der
\SourceLeaf{139}
Erhöhung der Witwenpensionen beschloss man, ein Gutachten von \textsc{Kritter} einzuholen\footnote{Es scheint nicht, dass etwas darüber festgelegt worden wäre, \textit{in welchem Maß} \textsc{Kritter}s Rat in Anspruch genommen werden sollte. \textsc{Kaestner} war bei der Versammlung nicht anwesend.}. Doch sprach man sich bereits \textit{gegen} die im Reskript vorgeschlagene höhere Pension für die sechs ältesten Witwen aus, da diese schon durch V.s Vermächtnis bevorzugt seien.

Die Befragung des p. \textsc{Kritter}, die durch ein als Entwurf bei den Akten liegendes Schreiben P.s geschah, war tatsächlich nur sehr beschränkt. Nach einer bloß in ganz allgemeinen Umrissen gehaltenen Übersicht der Haupteinrichtungen der Witwenkasse werden \textsc{Kritter} nur zwei Fragen vorgelegt: I) Nach welchem Grundsatz und Verhältnis in einer solchen Gesellschaft das Maximum der Witwen bestimmt werden müsse, und II) um wie viel dieses Maximum der auszuzahlenden Witwenpensionen noch vergrößert werden müsse, wenn bei Nichtvorhandensein einer Witwe oder nach deren früherem Tod der Pensionsanspruch auf etwa vorhandene Waisen übergehe und fortdauere, bis das jüngste Kind das Alter von 20 Jahren erreicht habe. Die damalige Gesamtzahl der Beteiligten und die Zahl der Verheirateten unter ihnen werden genau wie in der oben angeführten Anlage des Reskripts mit 36 und 26 angegeben. Zugleich wird bemerkt, dass diese Zahlen und ihr Verhältnis veränderlich und schwerlich einer Wahrscheinlichkeitsregel zu unterwerfen seien. Zum Schluss folgt das Angebot, weitere Daten aus den bisherigen Erfahrungen über das Verhältnis der Teilnehmer zu den Witwen sogleich mitzuteilen, falls der Befragte sie noch benötigen sollte.

\textsc{Kritter}s Antwort, oder sein »Gutachten«, vom 19. Juli lege ich in vollständiger Abschrift bei\footnote{Gutachten über einige mir vorgelegte Fragen zur Göttinger Universitätswitwenkasse.

Ad I. Das Kollegium der Herren Professoren in Göttingen besteht seit der Errichtung der Universität schon über 50 Jahre, sodass bereits vor 10 Jahren die höchste Witwenzahl vorhanden sein konnte, die nach den Gesetzen der Sterblichkeit auf etwa 22 oder 24 verheiratete Professoren kommen musste, nämlich 12 Witwen. Dies hat sich auch nach der mir mitgeteilten Liste über den Anwachs der jährlich vermehrten Witwenzahl gezeigt und hätte sich noch besser gezeigt, wenn das Kollegium der Herren Professoren aus 100 Personen hätte bestehen können. Da diese Zahl aber der Natur der Sache nach nur ungefähr den \(4^{\text{ten}}\) Teil von 100 ausmachte, war es auch natürlich, dass die Witwenzahl von 1775 bis 1780 mehr als 12 und von 1781 bis 1792 weniger als 12 betrug, weil bei kleinen Zahlen die Ordnung der Sterblichkeit nicht so eintreten kann wie bei großen. Dennoch muss man annehmen, dass die höchste Witwenzahl im Durchschnitt von etwa 10 Jahren beständig etwa halb so groß sein werde wie die Zahl der verheirateten Herren Professoren.

Ad II. Da nun gewünscht wird, dass die hinterlassenen Waisenfamilien einer verstorbenen Witwe oder auch eines verstorbenen Witwers bis zum vollendeten \(20^{\text{sten}}\) Jahr eine gleiche Pension wie eine Witwe erhalten möchten, kann ich darüber nur nach der Erfahrung bei der bremischen Witwenkasse etwas bestimmen. Die bremische Gesellschaft hatte ungefähr den \(6^{\text{ten}}\) Teil mehr an Witwenpensionen zu erwarten, als sie beschloss, Waisenfamilien wie eine Witwe zu pensionieren und damit bis zum vollendeten \(18^{\text{ten}}\) Jahr des jüngsten Kindes fortzufahren. Da die Waisenfamilien der Herren Professoren aber bis zum vollendeten \(20^{\text{sten}}\) Jahr des jüngsten Kindes in diesen Genuss kommen sollen, müssen doch wohl auf 12 Witwenpensionen mehr als 2 Waisenpensionen gerechnet werden.

Ich halte es deshalb für ratsam, zu 12 als dem Maximum der Witwenzahl noch wenigstens 2 hinzuzunehmen, sodass der Divisor, durch den die jährlichen Einkünfte aus den Fonds der Kasse und aus anderen Quellen geteilt werden, auf 14 gesetzt wird. Da jetzt nur 10 Witwen vorhanden sind, darf man die gesamten jährlichen Einnahmen der Kasse nicht unter diese 10 verteilen, weil die später hinzukommenden Witwen sonst benachteiligt würden; man muss vielmehr durch 14 teilen. Dann wird innerhalb von 10 Jahren der Fonds auf etwa 25 Witwenanteile verstärkt sein, deren Zinsen für eine Pension mehr als zuvor ausreichen werden, sodass man, wenn das wirkliche Maximum der Witwen- und Waisenpensionen eintritt, 15 Pensionen bezahlen kann. Sollte noch etwas übrig bleiben, könnte vor allem armen Witwen etwas hinzugezahlt werden.

Mögliche Unglücksfälle bei den angelegten Kapitalien, Zinsverluste und andere Ausgaben müssten doch wohl ebenfalls berücksichtigt werden.

Göttingen, den 19. Juli 1794.\hfill J. A. \textsc{Kritter}.}.

\clearpage
\par\SourceLeaf{140}
Da dieses Gutachten und die ihm gegebene Auslegung die eigentliche Grundlage der Einrichtung bilden, die den Hauptgegenstand der 1. Abteilung meiner Denkschrift ausmacht, nämlich der Progressionsnorm, werde ich es weiter unten einer ausführlichen und genauen Prüfung unterziehen und beschränke mich deshalb hier vorerst auf folgende Bemerkungen.

Aus den Akten geht nicht hervor, weshalb \textsc{Kritter} am Anfang seines Gutachtens von 22—24 verheirateten Professoren spricht, da P. in seinem Schreiben ausdrücklich 26 und nur diese Zahl genannt hatte. Ich vermute aber, dass \textsc{Kritter} jene Zahlen 22—24 als für eine \textit{frühere} Zeit gültig angenommen hat. Meines Wissens sind jedoch keine vollständigen Register über die persönlichen Verhältnisse der Mitglieder der Witwenkasse so geführt worden, dass sich daraus für jeden beliebigen Zeitpunkt die Anzahl der \textit{Verheirateten} entnehmen ließe. Entweder hat \textsc{Kritter} jene Zahlen also nur aus der Zahl aller Teilnehmer in früherer Zeit durch eine ungefähre Schätzung \textit{erschlossen}, oder sie beruhen auf besonderen Mitteilungen, die sich dann der Natur der Sache nach nur auf Zeitpunkte beziehen können, die nicht viele Jahre zurücklagen und noch im Gedächtnis lebendig waren.

\textsc{Kritter}s Antwort auf die erste Frage besteht dann kurz darin, dass man für die \textit{Zeit}, zu der das Maximum eingetreten sei, eine Witwe auf etwa zwei bestehende Ehen rechnen könne, also für jene 22—24 Ehen 12 Witwen. Dies habe sich, wie er angibt, nach dem Durchschnitt der letzten 17 Jahre insofern bestätigt, als es bald mehr, bald weniger als 12 Witwen gegeben habe. Dass dann die der damaligen Zahl von 26 Ehen entsprechende Witwenzahl um eine größer sein würde, ist nicht ausdrücklich gesagt, aber darin enthalten. Auf die zweite Frage gibt er an, dass man nach den Erfahrungen der Bremer Witwenkasse, wo die Waisenpensionierung nur bis zum \(18^{\text{ten}}\) Lebensjahr dauere, mit einer Vergrößerung der Pensionenzahl um den sechsten Teil rechne; bei der hiesigen Kasse, wo die Dauer 2 Jahre länger sein solle, müsse man also wohl etwas mehr annehmen. — Bei den 24 Ehen kommen wir demnach auf etwas mehr als 14, bei den 26 Ehen, nachdem ihre Wirkung vollständig eingetreten ist, auf 15 nach \textsc{Kritter}s Worten oder auf etwas mehr als \(15\tfrac12\), das heißt auf beinahe 16, nach den von ihm ausgesprochenen Grundsätzen.

Ob man, \textit{ganz abgesehen von der näheren Prüfung des Inhalts des Gutachtens}, eine solche Behandlung des Gegenstands eine \textit{ausführliche} und \textit{genaue} Untersuchung nennen könne, wie \textsc{Kaestner} sie für notwendig gehalten hatte, lasse ich hier auf sich beruhen. P. entwarf nun aber auf der Grundlage dieses Gutachtens ein P. M., worin er zeigt, dass die vom Kuratorium vorgeschlagene Erhöhung der Pensionen, wenn sie ohne weitere besondere Erhöhung für die sechs ältesten Witwen für alle einheitlich auf 130 Rth. festgesetzt werde, ohne jede Gefahr für die Kasse auch dann erfolgen könne, wenn die jährlichen Beiträge nicht erhöht würden. Werde aber die Erhöhung der Beiträge in der vom Kuratorium angegebenen Weise angenommen, so könne auch die Verlängerung der Waisenpensionen umso sicherer eingeführt werden, weil unter den gegebenen Umständen nicht zu erwarten sei, dass diese Änderung bald wirksam werde. P. schließt schließlich seinen Vortrag, dem ich \textit{bis hierher} ohne Bedenken meinen vollen Beifall gebe, mit folgendem kurzen Zusatz. Da hier \textit{zum ersten Mal} der Gegenstand meiner eigenen Untersuchung, nämlich die Progressionsnorm, auf den Schauplatz tritt, schreibe ich ihn vollständig und getreu mit P.s eigenen Worten ab:

\begin{quote}
‘Bei der allgemeinen Erhöhung der Pensionen auf 130 Rth. scheint mir nicht die geringste Gefahr zu bestehen:
\end{quote}
\SourceLeaf{141}
\begin{quote}
Vielmehr scheint es mir noch
\begin{list}{}{\setlength{\leftmargin}{1.8em}\setlength{\labelwidth}{1.4em}\setlength{\labelsep}{.4em}}
\item[3)] möglich und dienlich, dass es jetzt zur dauernden Norm gemacht werden dürfe, die Witwenpensionen jedes Mal um 10 Thl. zu erhöhen, sobald sich das Grundvermögen um 5000 Thl. vermehrt hat und die Zahl der Witwen noch nicht über das Maximum von 15 gestiegen ist. Es ist klar, dass man dies tun kann, denn eine Erhöhung von 10 Thl. für 15 Witwen beträgt 150 Thl., und 5000 Thl. zu 3 Prozent bringen ebenso viel Zinsen. Dass aber der nächste Erhöhungstermin bald eintreten kann, auch wenn unsere Kasse keine außerordentlichen Zuflüsse erhält, lässt sich wenigstens als sehr wahrscheinlich berechnen. Da wir gegenwärtig nur 10 Witwen zu pensionieren haben, müssen, wenn der neue Zuschlag zu den Beiträgen bewilligt wird, jedes Jahr über 1000 Thl. in der Kasse bleiben; folglich müssen 5000 Thl. schon in 5 Jahren zum Grundvermögen hinzugekommen sein, wenn sich die Zahl der Witwen inzwischen nicht vermehrt. Nimmt man aber auch den höchst unwahrscheinlichen Fall an, dass die Zahl jedes Jahr um eine Witwe zunähme, bis sie das Maximum von 15 erreicht hätte, so könnte es doch kaum 10 Jahre dauern.
\end{list}
Gut wäre es wenigstens, wenn dieser Umstand im Bericht an die Königliche Regierung erwähnt würde.’
\end{quote}

\noindent\hspace*{\parindent}Da das Nötige über den wesentlichen Inhalt dieses Artikels weiter unten bei der Prüfung des \textsc{Kritter}schen Gutachtens und der daran geknüpften Folgerungen sowie an anderen Stellen vorkommen wird, sollen hier nur ein paar Nebenumstände berührt werden.

I. Auffallend ist aus der Feder des Kurators der Witwenkasse die \textit{unrichtige} Angabe der Witwen- oder vielmehr Pensionenzahl. Damals gab es nicht 10 Witwen und auch nicht 10 Pensionen, sondern 8 Witwen und, unter Hinzurechnung der Kinder des am 8. Juni 1794 verstorbenen Professors B., zusammen 9 Pensionen. Diese Unrichtigkeit lässt sich auch nicht etwa damit erklären, dass der Kurator damals noch nichts vom Wegfall der zuletzt auswärts (in Halle) verstorbenen Witwe (M.) gewusst habe. Denn es findet sich, dass der Betrag der Pension für das letzte halbe Jahr (Michaelis 1793 bis Ostern 1794) gegen eine von P. mitunterzeichnete und auf den 3. Mai 1794 datierte Quittung der Erbin ausgezahlt worden ist.

II. Die Schlusszeile (‘Gut wäre es wenigstens usw.’) lässt uns hinsichtlich der Frage etwas im Dunkeln, wofür der abgeschriebene Artikel eigentlich gelten soll: für einen förmlichen, zur Beschlussfassung gestellten Antrag oder nur für eine hingeworfene Idee. Weder im Reskript noch in den vorhergehenden Verhandlungen war von einer bestimmten, für alle künftigen Zeiten geltenden Normierung der veränderlichen Pensionshöhe die Rede gewesen. Es war dies also ein \textit{vierter}, zu den bereits beratenen neu hinzukommender Gegenstand, und zwar einer, der den drei anderen an Wichtigkeit keineswegs nachstand und die sorgfältigste Prüfung von allen Seiten erforderte. Wer einen eigens auf ein solches Ziel gerichteten Antrag einbringt, ist sich doch der Wichtigkeit der Sache bewusst; diese tritt aber durch die Bezeichnung einer solchen Lebensfrage als ‘dieser Umstand’ schwerlich genügend hervor. Bei einer Äußerung hingegen, die nur den Charakter eines gelegentlich hingeworfenen Gedankens hat, ist man schon nachsichtiger gegenüber einer durch Unachtsamkeit unterlaufenen Unrichtigkeit und gegenüber einer noch mangelhaften Formulierung. Man lasse sich hierbei durch die Nummerierung mit (3) nicht irremachen. P. \textit{zählt} in seinem Aufsatz nicht die Vorschläge, sondern die Folgerungen, die er aus den vorausgeschickten überschlägigen Rechnungen ableitet. Seine Nr. 1 enthält \textit{die} Folgerung, dass sich alle gegen die Verlängerung der Waisenpensionen vorgebrachten oder noch vorzubringenden Einwände erledigen, wenn man die vorgeschlagene Erhöhung der Beiträge annimmt; und seine Nr. 2 die Folgerung, dass die allgemeine Erhöhung der Pensionen auf 130 Rth. zwar ohne Weiteres sofort erfolgen könne, die besondere Erhöhung auf 150 Rth. für die sechs ältesten Witwen hingegen weder gerecht noch ratsam sei.

\par\SourceLeaf{142}
Unter solchen Umständen tritt die Bedeutung des Amts des Vorsitzenden einer beratenden Körperschaft hervor. Er muss die einzelnen Fragen scharf voneinander trennen, jede an ihren richtigen Platz stellen und in klarer, jede Zweideutigkeit ausschließender Formulierung zur Beratung und Abstimmung bringen.

Im vorliegenden Fall oblag diese Aufgabe F. als dem damaligen Prorektor. Am 22. Juli ließ er das Reskript, das \textsc{Kritter}sche Gutachten und P.s P. M. unter sämtlichen Professoren umlaufen, mit einer Aufforderung, die ich hier vollständig in F.s eigenen Worten wiedergebe:
\begin{quote}
Sie möchten sich schriftlich dazu erklären, ob Sie P.s ganzem Vorschlag zustimmen, oder zu den einzelnen Fragen, nämlich 1) in welchem Maß die Erhöhung der Pensionen gerecht und ratsam erscheine? 2) Ob die Verlängerung der Pensionsdauer nach dem Tod der Eltern bis zum \(20^{\text{sten}}\) Lebensjahr des jüngsten Kindes gewünscht werde? 3) Ob die von der Königlichen Regierung vorgeschlagene Erhöhung der jährlichen Beiträge auf 10 Thl. C. M. genehmigt werde, ohne Bedingung oder unter der Bedingung von Nr. 2.
\end{quote}
\noindent\hspace*{\parindent}Man sieht, dass der letzte Artikel von P.s P. M. (oben S. [136]) mit keinem Wort erwähnt ist. Ich selbst habe nun zwar keinen Zweifel, dass F. ihn (vielleicht ohne die große Wichtigkeit ‘dieses Umstandes’ genügend zu würdigen) als einen bereits in seiner Nr. 1 enthaltenen Anhang betrachtet haben mag. Ebenso wenig zweifle ich aber daran, dass diese Nichterwähnung, besonders im Gegensatz zu der präzisen logischen Form, in der F. seine dritte Frage vorlegt, viel dazu beigetragen hat, jene Hauptfrage für viele, vielleicht für die meisten Abstimmenden in den Hintergrund zu rücken. Ich habe deshalb geglaubt, diese an sich geringfügigen Nebenumstände hier mitberühren zu müssen, weil dadurch die sonst so auffallende Erscheinung verständlicher wird, dass von 41 Abstimmenden auch nicht ein einziger auf eine Diskussion jener Hauptfrage eingegangen ist (wenn man nicht E.s Votum S. [139] dafür gelten lassen will); ja, dass die meisten Abstimmenden sie überhaupt nicht und eigentlich nur zwei sie überhaupt ganz unzweideutig erwähnt haben.

Diese schriftlichen Verhandlungen (vom 22. Juli bis zum 6. August) sind sehr umfangreich, und manche einzelnen Voten sehr ausführlich. Sie drehen sich aber fast ausschließlich um F.s Fragen 2 und 3, die, besonders die letzte, vielfachen Widerspruch fanden, sowie um einige neue Vorschläge, die im Lauf der Verhandlung eingebracht wurden. Dazu gehört namentlich der Vorschlag, die bisherige Freiheit aufzuheben, der Witwenkasse erst später gegen doppelte Nachzahlung der Beiträge beitreten zu können; einige Abstimmende unterstützten diesen Vorschlag, andere wiesen ihn nachdrücklich zurück. Ich werde nur einige wenige dieser Voten anführen, die mit meinem Gegenstand näher zusammenhängen.

R. erklärt sich im Allgemeinen gegen alle Veränderungen, will aber den Beschlüssen der Mehrheit zustimmen. P.s Art. 3 erwähnt er zwar überhaupt nicht, wohl aber die ihm zugrunde liegende Grundsatzfrage. Dabei tritt er der Behauptung, die P. bei der früheren Abstimmung aufgestellt hatte (oben S. [133] Z. [21]), sehr entschieden entgegen.

Er könne sich, sagt er, nicht von der Richtigkeit des Grundsatzes überzeugen, dass man bei einer Erhöhung der jetzigen Witwenpension darauf achten müsse, dass später nicht etwa die Notwendigkeit entstehe, sie zu vermindern und den künftigen Witwen weniger zu geben, als die jetzigen erhalten. Dieser Grundsatz wäre allerdings richtig, wenn die Existenz der Kasse, wie bei anderen Witwenkassen, allein auf den Beiträgen beruhte. Da aber die Professorenwitwenkasse eine Zuwendung sei, die Beiträge fast mit nichts zu veranschlagen seien und die Teilnahme an der Zuwendung für jeden Professor eine Bedingung seiner Berufung sei, gelte weit natürlicher der Grundsatz
\begin{quote}
Jede Witwe erhält die höchstmögliche Pension, die das Vermögen zu ihren Lebzeiten gestattet.
\end{quote}
\par\SourceLeaf{143}
Bei diesem Grundsatz habe niemand Grund, sich zu beklagen, ob das Vermögen steige oder falle. Sage man, die künftigen Witwen könnten weniger erhalten, wenn das Vermögen sinke, so antworte er (R.), die jetzigen Witwen könnten weniger als die künftigen erhalten, wenn das Vermögen steige; dieser letztere Fall sei wahrscheinlicher als der erstere.

R. hält also, wie man sieht, P.s Behauptung, die künftige Witwe werde geschädigt, wenn sie weniger erhalte als eine frühere erhalten hat, unausgesprochen die Erwiderung entgegen, dass man dann mit genau demselben Recht behaupten könne, die jetzige Witwe werde geschädigt, wenn sie weniger erhalte als eine künftige.

\textsc{Sch.} wiederholt den eben angeführten Grundsatz (‘Jede Witwe erhält die höchstmögliche usw.’) mit dem Zusatz: ‘H. H. R., scheint mir, hat diesen Satz zur Evidenz gebracht, worauf ich mich beziehe. \textit{Er liegt auch Nr. 3 von P.s Vorschlag zugrunde}’. Nachdem \textsc{Sch.} außerdem hervorgehoben hat, dass die Kasse eine Zuwendung, ein Teil des Gehalts und die Teilnahme daran mit einer Art von Zwang, wenn auch einem milden und gerechten, verbunden sei, fährt er fort:
\begin{quote}
Aus diesem Unterschied ergibt sich unter anderem, dass der Satz ‘wir sind den gegenwärtigen Witwen \textit{so viel} schuldig wie den künftigen und umgekehrt’ hier nicht anwendbar sei, wenn \textit{so viel} den Geldbetrag ausdrücken solle. Die Kasse hat etwas Aktienartiges, das unter der Macht der jeweiligen Umstände steht und steigt und fällt.

Erhöhung der Witwenpensionen: Ihre Höhe (\textit{wie auch die der Verminderung}) hat Herr C. R. P. durch eine unveränderliche Regel bestimmt.
\end{quote}
\noindent Ich habe diese zwei Stellen wörtlich abgeschrieben, weil daraus und namentlich aus den beiden von mir doppelt unterstrichenen ganz unwidersprechlich hervorgeht, dass \textsc{Sch.} P.s Art. Nr. 3 im Sinn der ersten Interpretation (oben S. [129]) aufgefasst hat. Mehrere andere, die danach abstimmten, wie B., H., O., R., T., haben \textsc{Sch.}s Votum zugestimmt, wenn auch ohne die einzelnen Fragen zu benennen. Andererseits erkennt man in dem [auf folgender S.] anzuführenden Votum F.s die zweite Interpretation, die auch seit 1837 in der Praxis befolgt worden ist. Ich meine daher, dass die Formulierung der Progressionsnorm, die, wie der Vergleich zeigt, unverändert in das Reskript vom 20. November 1794 übernommen worden ist, sehr wohl eine \textit{unklare} genannt werden kann.

Außer \textsc{Sch.} hat nur noch M. unsere Frage (P.s 3) ausdrücklich und unzweideutig erwähnt. Er sagt aber nichts weiter darüber, als dass das von P. empfohlene \textit{Festsetzen} einer Norm für das künftige Steigen der Pension besonders wichtig scheine. Man könnte sagen, genau genommen liege darin nur eine Billigung des Zwecks, aber noch nicht bestimmt eine Billigung des von P. vorgeschlagenen Mittels und ebenso wenig eine Erklärung, in welchem Sinn M. Letzteres aufgefasst habe. Ohne darauf jedoch Gewicht zu legen, will ich nicht unerwähnt lassen, dass \textsc{Meiners} in seinem bekannten Werk über die Verfassung und Verwaltung deutscher Universitäten S. 95 die bestehende Progressionsnorm ebenso wie \textsc{Brandes} (siehe oben S. [129]) mit den Worten anführt: \textit{so lange} die Zahl der Witwen nicht über 15 hinausgehe.

Von P. selbst liegt zu unserer Frage nichts weiter vor als der oben S. [136] mitgeteilte Art. 3. Darf ich noch einen Augenblick bei der Frage verweilen, in welchem Sinn P. selbst ihn verstanden hat, so mache ich darauf aufmerksam, dass die Worte ‘Es ist klar, dass man dies tun kann’ nur auf zwei Arten ausgelegt werden können. Entweder war P.s Meinung, eine solche Erhöhung
\begin{quote}
solle nur so lange gelten, wie die Zahl 15 noch nicht überschritten sei, danach aber entweder wieder wegfallen oder in angemessener Weise abgeändert werden
\end{quote}
\noindent oder P. hat das Überschreiten der Zahl 15 für unmöglich, wenigstens aber für so sehr unwahrscheinlich gehalten, dass es ganz unnötig sei, einen solchen Fall zu berücksichtigen.

\par\SourceLeaf{144}
Eine feine Kritik des Wortlauts könnte vielleicht Gründe finden, die für die erste Hypothese sprächen. Dabei will ich mich aber umso weniger aufhalten, da ich selbst diese Hypothese nicht für zulässig halten kann, und zwar hauptsächlich deshalb, weil P. sonst mit seinen eigenen Grundsätzen (oben S. [133]) in Widerspruch stünde. Ich glaube vielmehr, dass er, verleitet durch das \textsc{Kritter}sche Gutachten — oder, wie man auch sagen kann und wie ich bald ausführlich zeigen werde, durch seine unrichtige Auffassung dieses Gutachtens — die Zahl von 15 Pensionen als eine unübersteigliche oder fast unübersteigliche Schranke betrachtet habe, unter deren Schutz er seinen Plan mit voller Sicherheit machen könne.

Einen Widerschein ähnlichen Vertrauens finde ich in E.s Votum. Es zeichnet sich dadurch aus, dass es als einziges die fatalistische Zahl 15 erwähnt; sein wesentlicher Inhalt, soweit er hierher gehört, ist folgender.

Die beiden Fragen F.s, 1 und 2, sagt E., müssten allein anhand des wirklichen Vermögens und seines Ertrags im Vergleich mit \textit{den erprobten}, von H. P. sehr einleuchtend vorgelegten Grundsätzen entschieden werden. Es könne sein, dass die verlängerte Dauer der Waisenpensionen dazu führe, dass die höchste Witwenzahl von 15 überschritten werden müsse. Das dürfe aber, weil es mit der Sicherheit der Kasse unverträglich sei, keinesfalls je geschehen. Er halte es deshalb für ratsam, die Verlängerung der Waisenpensionen nur mit der ausdrücklichen Beschränkung zu bewilligen, \textit{so lange die Anzahl der Pensionen dadurch nicht über 15 gesteigert werde}. Diese Einschränkung scheine umso notwendiger, weil sich die Berechnung der Verhältnisse der Kinder nicht auf eine \textit{so gewisse} Erfahrung stützen könne wie die beobachtete Proportion der Witwen. Ich verstehe dies so: E., dessen Auffassung von P.s Plan offenbar derjenigen von \textsc{Sch.} genau entgegengesetzt ist, halte es nach der \textsc{Kritter}-P.schen Theorie zwar für gewiss, dass die Anzahl der Witwen niemals über die berechnete Zahl (also 13) hinausgehen könne. Es sei aber nicht ebenso gewiss, dass nicht mehr als 2 Waisenpensionen hinzukommen könnten. Für den Fall, dass dies doch geschehe und dadurch die Gesamtzahl der Pensionen über 15 getrieben würde, müsse die Beschränkung der Waisenpensionen vorbehalten bleiben.

Ähnliche Bedenken, dass die Anzahl der Waisenpensionen zu niedrig angesetzt sein könnte, hatten auch einige andere Abstimmende geäußert. Ihnen ist jedoch weder im abschließenden Beschluss gefolgt worden, noch haben sie sich bisher durch die Erfahrung bestätigt. Tatsächlich haben seit der Errichtung der Witwenkasse bis jetzt noch niemals mehr als zwei Waisenpensionen gleichzeitig bestanden. Dabei will ich aber nicht unerwähnt lassen, dass während eines kurzen Teils des Jahres 1776 die Anzahl auf 3 gestiegen wäre, wenn die Erstreckung der Waisenpensionen bis zum vollendeten \(20^{\text{sten}}\) Lebensjahr schon damals gegolten hätte.

Ganz anders verhält es sich jedoch mit der \textit{Witwenzahl}. Die vermeintliche Gewissheit, dass diese nicht über 13 steigen könne, ist durch die neueren Erfahrungen zerstört worden: Sie ist bereits einmal auf 22 gestiegen, und sogar der Durchschnitt während der letzten 8 Jahre hat etwas über 19 betragen. Schon lange vor 1794 war die Anzahl der Witwen, ebenfalls ohne die Waisenpensionen mitzuzählen, einmal auf 14 gestiegen und hatte während eines fünfjährigen Zeitraums (1774—1779) den Durchschnitt von 13 gehalten. Diese Tatsache, die wohl dem Kurator, freilich aber nicht den abstimmenden Professoren bekannt sein konnte, hätte schon damals die Unrichtigkeit der Annahme von P. und E. beweisen können, wenn man sie aus dem allein zulässigen, oben S. [130] Z. [4] angedeuteten Gesichtspunkt betrachtet hätte.

Da aber die Annahme der Zahl 13 als höchste Witwenzahl auf dem \textsc{Kritter}schen Gutachten beruht, in dem die Hälfte der Zahl der bestehenden Ehen als maßgebend für das Maximum der Witwenzahl aufgestellt wird, scheint der Schluss natürlich, dass darin Fehler sein könnten. Ich bin deshalb an dem Punkt angelangt, an dem ich dieses Gutachten selbst der Kritik unterziehen muss.
\par\SourceLeaf{145}\noindent
Um diese vollkommen verständlich zu machen, muss ich einige Entwicklungen vorausschicken. Mir dabei zu folgen, könnte mancher vielleicht beschwerlich finden, wenn noch nicht von vornherein abzusehen ist, worauf sie hinauslaufen werden. Es wird deshalb, scheint mir, angemessen sein, die hauptsächlichen Einwände gegen das \textsc{Kritter}sche Gutachten und die daraus gezogenen Folgerungen gleich hier an die Spitze zu stellen.
\begin{list}{}{\setlength{\leftmargin}{2em}\setlength{\labelwidth}{1.5em}\setlength{\labelsep}{.5em}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}}
\item[1)] Ob das Verhältnis von 1 Witwe zu 2 bestehenden Ehen auf die hiesige Professorenwitwenkasse anwendbar ist, steht nicht fest. Vielmehr ist es, wie schon oben S. [133] Z. [5] bemerkt, wahrscheinlich, dass man nach den Verhältnissen dieser Kasse mit etwas mehr Witwen rechnen müsse.
\item[2)] \textsc{Kritter}s Behauptung [Z. 10 des Abdrucks], auch wenn sie unabhängig von dem vorausgesetzten Verhältnis \(2:1\) vorgetragen wird, nämlich man könne annehmen, dass ein Durchschnitt von 10 Jahren immer schon genüge, das wahre, für die Verhältnisse der Kasse gültige Verhältnis sehr nahe anzugeben, ist durchaus falsch. Die Unrichtigkeit dieses Satzes lässt sich auch ohne Berufung auf Erfahrungen bereits aus theoretischen Gründen nachweisen.
\item[3)] Weit wichtiger als diese beiden Einwände ist der Umstand, dass P. das \textsc{Kritter}sche Gutachten falsch ausgelegt hat. Denn das, was P. unter dem Maximum der Witwenzahl verstand, und das, was man mit diesem Wort bezeichnet, wenn ein bestimmtes Normalverhältnis zwischen bestehenden Ehen und Witwen aufgestellt wird, und was auch in \textsc{Kritter}s Gutachten eigentlich gemeint ist,
\begin{center}\textit{sind zwei sehr verschiedene Dinge.}\end{center}
Hinzu kommt noch der ebenso wichtige Umstand,
\item[4)] dass die numerischen Ergebnisse, die für eine Gesellschaft von einem bestimmten, stets annähernd gleichbleibenden Umfang zulässig waren, wesentlich abgeändert werden müssen, wenn dieser Umfang sich bedeutend erweitert, wie dies oben schon ausführlich behandelt worden ist.
\end{list}
\par\medskip\centerline{\rule{.25\linewidth}{.3pt}}\medskip

\noindent\hspace*{\parindent}Ich beginne mit der (fingierten) Annahme, dass durch den Zusammenschluss einer sehr großen Zahl von Ehepaaren aus den verschiedensten Altersstufen eine Gesellschaft gebildet worden sei. Alljährlich wird eine Anzahl von Ehen durch den Tod des einen oder des anderen Ehepartners aufgelöst. Dieser Abgang werde dadurch ersetzt, dass jährlich eine bestimmte Zahl neuer Ehepaare hinzukommt, und zwar so viele, dass der Bestand der Gesellschaft insgesamt unverändert bleibe. Von den Witwen, die im Lauf eines Jahres durch den Tod des Ehemanns entstehen, wird, da die Gesellschaft als sehr groß vorausgesetzt wird, ein verhältnismäßig sehr kleiner Teil schon während desselben Jahres wieder sterben. Dadurch verändert sich die Anzahl der am Jahresende tatsächlich vorhandenen Witwen etwas. Am Ende des zweiten Jahres werden ungefähr ebenso viele neue Witwen hinzugekommen sein; dagegen wird ein Teil der Witwen aus dem ersten Jahr bereits wieder gestorben sein, sodass die Witwenzahl am Ende des zweiten Jahres nicht ganz doppelt so groß sein wird wie am Ende des ersten. Am Ende des dritten Jahres sind wieder ungefähr ebenso viele neue Witwen hinzugekommen; dagegen wird der zu Beginn des dritten Jahres vorhandene Bestand einen fast doppelt so großen Abgang erlitten haben, wie ihn die Bilanz des zweiten Jahres ergeben hatte. Man sieht, dass die Witwenzahl auf diese Weise zwar fortwährend wächst, aber immer langsamer, bis sie schließlich so groß geworden ist, dass der jährliche Abgang durch den Tod der Witwen dem Zugang durch den Tod von Ehemännern aus der Gesellschaft das Gleichgewicht hält. Dann wird also der Beharrungszustand eintreten: Die Witwenzahl hat ihr Maximum erreicht und bleibt von da an unverändert.

Fügen wir den obigen Voraussetzungen noch hinzu, dass sowohl die Anzahl der in jedem Jahr
\SourceLeaf{146}
neu hinzukommenden Ehepaare als auch das Verhältnis, in dem in einer solchen Gruppe die verschiedenen Altersstufen gemischt sind, Jahr für Jahr gleich bleiben und ebenso die Sterbefälle genau den Sterblichkeitstafeln entsprechen, so wird jener Beharrungszustand seinen Namen in aller Strenge verdienen. Sowohl die Anzahl der Ehepaare in der Gesellschaft wird völlig unverändert bleiben als auch die Anzahl der Witwen, nachdem diese einmal ihren höchsten Wert erreicht hat. Ferner ist klar: Stellt man sich eine zweite ähnliche Gesellschaft vor, in der die neu Beitretenden in genau demselben Verhältnis gemischt sind wie in der ersten, die aber doppelt so viele Ehepaare umfasst, so wird auch die höchste Witwenzahl doppelt so groß sein. Allgemein ausgedrückt wird das Verhältnis der bestehenden Ehen zur Witwenzahl nach Eintritt des Beharrungszustands nicht vom Umfang der Vereinigung abhängen, sofern dieser nur als konstant bleibend betrachtet wird, sondern allein vom Verhältnis, in dem die verschiedenen Altersstufen der neu Beitretenden gemischt sind. Wäre dieses letztere Verhältnis vollständig bekannt, so ließe sich das erstere a priori durch Rechnung bestimmen. Der Beharrungszustand wird übrigens, wenn nicht früher, jedenfalls dann eintreten, wenn die ursprünglichen Teilnehmer alle gestorben sind. Wenn man die äußersten Fälle berücksichtigen will, könnte sich dies möglicherweise bis 80 Jahre nach dem ersten Zusammenschluss verzögern. Man kann jedoch annehmen, dass der wirkliche Zustand bereits nach 45—50 Jahren dem Beharrungszustand sehr nahe gekommen sein wird\footnote{\textsc{Kritter} begnügt sich in seinem Gutachten schon mit 40 Jahren.}. Um die Vorstellungen bestimmter zu machen, will ich beispielshalber konkrete Zahlen nennen. Da diese jedoch nur zur Erläuterung des sonst abstrakten Vortrags dienen sollen, erheben sie keinen Anspruch auf vollkommen genaue Angemessenheit. Die Gesellschaft bestehe aus 2600 Ehepaaren, zu denen jährlich 130 neue hinzukommen, während durchschnittlich ebenso viele ausscheiden, und zwar 70 durch den Tod des Mannes, 60 durch den Tod der Frau. Von den 70 Witwen, die im Lauf eines Jahres entstehen, stirbt eine schon im selben Jahr, sodass am Ende des ersten Jahres 69 Witwen vorhanden sind. Von diesen sind am Ende des zweiten Jahres weitere 2 gestorben; dagegen sind wieder 69 neue Witwen hinzugekommen, sodass insgesamt 136 vorhanden sind. Von diesen sterben im dritten Jahr 4, und da wieder 69 neue hinzukommen, beträgt die Gesamtzahl am Ende des dritten Jahres 201. Auf diese Weise immer langsamer fortschreitend mag die Witwenzahl nach 10 Jahren 600, nach 20 Jahren 1000, nach 30 Jahren 1200, nach 40 Jahren 1280, nach 45 Jahren 1294 und nach 50 Jahren 1298 betragen; später kommen noch ein paar hinzu und ergeben das wirkliche Maximum von 1300. Hier hätten wir also das Verhältnis der bestehenden Ehen zur höchsten Witwenzahl wie zwei zu eins.

In einer wirklichen Gesellschaft, in der die geforderten Bedingungen nicht in ihrer genauen Strenge, sondern nur durchschnittlich gelten, kann es natürlich nicht so regelmäßig zugehen wie in der fingierten. In jener werden jährlich nicht genau 130 neue Ehepaare beitreten, sondern in einem Jahr etwas mehr, in einem anderen etwas weniger. Ebenso werden die verschiedenen Altersstufen der neu Beitretenden in einem Jahr etwas anders gemischt sein als in einem anderen oder als in der idealen Gesellschaft angenommen. So wird etwa das Durchschnittsalter der Männer oder das der Frauen oder der durchschnittliche Unterschied zwischen beiden einmal etwas größer, ein anderes Mal etwas kleiner sein. Schließlich werden auch bei einer gegebenen Personenzahl die Sterbefälle nicht \textit{genau} den Sterblichkeitstafeln folgen. Vielmehr werden diese in einem Jahr etwas zu wenig, in einem anderen etwas zu viel angeben. All dies wird dazu führen, dass die Witwenzahl in der wirklichen Gesellschaft zu einer Zeit etwas größer sein wird als in der idealen, zu einer anderen etwas kleiner. Ein eigentlicher Beharrungszustand \textit{im strengsten Sinn} wird in jener niemals eintreten, sondern ein Schwanken um einen Mittel%
\SourceLeaf{147}%
zustand. Zu der Zeit also, zu der die Witwenzahl in der idealen Gesellschaft das Maximum 1300 ganz oder fast ganz erreicht hätte, wird es in der wirklichen ein Auf- und Abschwanken über und unter diese Zahl geben. Zu einer Zeit können 1350, wohl auch 1360 vorhanden sein, zu einer anderen 1250, wohl auch nur 1240. Es ist aber ganz unmöglich, hier genaue Grenzen zu setzen und von irgendeiner Zahl, welche man auch wähle, mit Bestimmtheit zu behaupten, diese könne zwar noch erreicht werden, die nächsthöhere aber nicht mehr. Die Wahrscheinlichkeitsrechnung lehrt in ihrem heutigen Zustand, solche Schwankungen auf ein bestimmtes Maß zurückzuführen. Dieses wird jedoch nicht vom Extrem hergenommen, sondern aus der Berücksichtigung aller Zwischenstufen und ihrer relativen Wahrscheinlichkeit. Natürlich ist hier keineswegs der Ort, diese Theorie weiterzuverfolgen. Ihre Anwendbarkeit auf konkrete Fälle hängt außerdem davon ab, dass man entweder eine mathematisch genaue Kenntnis der bedingenden Elemente hat, wie es etwa bei Glücksspielen gewöhnlich der Fall ist, oder dass genügend reichhaltige Erfahrungen verfügbar sind. Bei Gegenständen wie Witwenkassen trifft beides nicht zu, sodass a priori für eine solche Bemessung nichts getan werden kann. Die Theorie lehrt aber doch, aus den Schwankungen, die in einem Fall vorgekommen sind, auf diejenigen zu schließen, die man mit gleichem Recht in einem qualitativ gleichen, aber quantitativ verschiedenen anderen Fall erwarten muss. Ihrer absoluten Größe nach werden die Schwankungen in einer großen Gesellschaft größer sein als in einer kleinen; bei ihrer relativen Größe wird es sich umgekehrt verhalten. Hätte also etwa eine Gesellschaft der obigen Art zu einer Zeit bis zu 60 Witwen mehr, zu einer anderen bis zu 60 weniger gezählt als der Durchschnitt von 1300, und wäre dabei die Zahl 1360 oder eine ihr nahekommende mit einiger Andauer vorgekommen und ebenso die Zahl 1240 oder eine ihr nahe liegende, so dürfte man schließen, dass in einer anderen Gesellschaft, die bei sonst ähnlichen Verhältnissen durchschnittlich nur 26 Ehepaare zählt, die Normalwitwenzahl ebenso leicht um 6 vermehrt oder vermindert erscheinen könne. Etwas anders ausgedrückt: Ebenso gut wie die Witwenzahl in der großen Gesellschaft zwischen 1360 und 1240 kann sie in der kleinen zwischen 7 und 19 auf- und abschwanken. Das \textit{absolute} Schwanken ist, wenn der Umfang der großen Gesellschaft 100 Mal größer ist als der Umfang der kleinen, in der großen zehnmal so groß wie in der kleinen. Beim \textit{relativen} Schwanken, das in der großen Gesellschaft nach den obigen Zahlen \(4\tfrac8{13}\) Prozent betragen würde und in der kleinen \(46\tfrac2{13}\) Prozent, ist das Verhältnis genau umgekehrt.

\Needspace{24\baselineskip}
So viel zur Sache. Was die Bezeichnung betrifft, habe ich eben für die Zahlen der Beispiele 1300 und 13 statt der weitschweifigen Umschreibung ‘Durchschnittszahl der Witwen nach Eintritt des Beharrungszustands’ die Bezeichnung ‘Normalwitwenzahl’ gebraucht, die man leicht als nicht unpassend gelten lassen wird. Meines Wissens ist sie aber nicht \textit{üblich}. Es ist vielmehr ganz gewöhnlich, jenen Begriff kurz als \textit{höchste Witwenzahl} zu bezeichnen. Dabei sieht man von den unregelmäßigen Schwankungen völlig ab und berücksichtigt nur den Beharrungszustand im Allgemeinen im Gegensatz zur vorhergegangenen Zeit. Für jemanden, der einigermaßen sachkundig ist, wird ein Missverständnis hierbei nicht leicht möglich sein. Jedenfalls ist aber so viel gewiss und aus dem Gutachten, wenn man es nur mit einiger Aufmerksamkeit liest, sofort zu erkennen, dass \textsc{Kritter} darin die höchste Witwenzahl in \textit{diesem} und nur in diesem Sinn verstanden hat. P. hingegen dachte sich dabei etwas ganz anderes, nämlich die Zahl, über die die Anzahl der Witwen nach höchster Wahrscheinlichkeit niemals hinausgehen können sollte. Beide Zahlen zu vermengen ist ungefähr dasselbe, als wenn man den Durchschnittspreis einer Handelsware mit ihrem höchsten Preis verwechselte. Damit ist der oben S. [140] unter 3 gemachte Einwand hinreichend bewiesen. Eine Frage nach der höchsten Witwenzahl in P.s Sinn des Wortes ist jedoch eine solche, auf die sich überhaupt keine bestimmte Antwort geben lässt.

\par\SourceLeaf{148}\noindent
Aus den früheren Erfahrungen jedoch [S. 139 unten] hätte man unter Berücksichtigung des Umstands, dass die Gesellschaft in den ersten Jahrzehnten einen viel kleineren Umfang hatte als 1794 und dass jene Erfahrungen aus einer Zeit stammten, in der der entsprechende Beharrungszustand als noch nicht ganz erreicht angesehen werden muss, schließen können, dass man künftig eine die Durchschnittszahl 13 weit überschreitende Witwenzahl für sehr wohl möglich halten müsse. (Man darf nicht übersehen, dass bei allem, was ich hier gesagt habe, die nach \textsc{Kritter}s Gutachten wegen der Waisenpensionen noch erforderliche Vergrößerung um \(\tfrac16\) noch nicht mit einbegriffen ist.)

Die S. [140] Nr. 2 beanstandete Behauptung \textsc{Kritter}s ist zwar durch die Erfahrung hinreichend widerlegt. Es ist jedoch nicht überflüssig, zur eigentlichen, etwas versteckt liegenden Quelle des Irrtums zurückzugehen. Bei jeder Anwendung der Rechnung, sowohl auf Gegenstände der Natur als auch auf gesellschaftliche Verhältnisse, treten die Erfahrungsdaten selten in der reinen Gestalt auf, in der man sie eigentlich braucht. Fast immer sind sie mehr oder weniger mit Störungen oder Schwankungen behaftet, die in ihrem Wechsel keiner Regel folgen. Wie jeder weiß, sucht man dann den daraus entstehenden Nachteil dadurch, dass man aus vielen einzelnen Ergebnissen das Mittel nimmt, wenn schon nicht aufzuheben, so doch möglichst zu vermindern. Man rechnet damit, dass sich bei einer solchen Verwendung einer großen Zahl von Fällen die zufälligen Schwankungen größtenteils ausgleichen, und legt dem Mittelwert eine umso größere Zuverlässigkeit bei, je mehr Einzelergebnisse einbezogen werden. Das ist im Allgemeinen auch vollkommen richtig. Durch konsequente Weiterentwicklung und umsichtige Nutzung dieses Prinzips sind besonders in den Naturwissenschaften nicht selten die lohnendsten Früchte, selbst glänzende Ergebnisse, gewonnen worden. Die Sicherheit des Grundprinzips beruht jedoch auf einer wesentlichen Bedingung, die häufig genug auch von Fachgelehrten außer Acht gelassen wird: Die regellosen Störungen oder Schwankungen, die den einzelnen Beobachtungen oder Erfahrungen anhaften, müssen voneinander ganz unabhängig sein. Zu beurteilen, ob eine solche Unabhängigkeit vorliegt oder nicht, kann bisweilen sehr schwierig und ohne tiefes Eindringen in die Sachverhältnisse unmöglich sein. Bleiben darüber Zweifel bestehen, so wird auch das Gewicht, das den Endergebnissen beizulegen ist, unsicher sein.

Ginge es etwa um eine meteorologische Größe, zum Beispiel die Menge des jährlich an einem bestimmten Ort fallenden Regens, so ist diese bekanntlich in verschiedenen Jahren sehr ungleich. Den durch die allgemeinen örtlichen Verhältnisse bestimmten Normalwert wird man aber an einem Durchschnitt von zehn Jahren mit viel größerer Sicherheit erkennen, als wenn man sich nur an ein einzelnes Jahr halten wollte. Der Grund ist, dass zwischen den Abweichungen vom Normalwert in den einzelnen Jahren kein besonderer Zusammenhang besteht. Vielmehr kann, wie auch die Erfahrung bestätigt, eine große negative Abweichung ebenso leicht in einem Jahr vorkommen, das unmittelbar auf ein Jahr mit großer positiver Abweichung folgt, wie in jedem anderen.

Bei den gezählten Witwen aus aufeinanderfolgenden Jahren fehlt jedoch jene wesentliche Bedingung, gerade weil der Übergang von einer Zahl zu einer erheblich anderen nur allmählich geschehen kann. Ist zum Beispiel in der oben zur Erläuterung angeführten größeren Gesellschaft, in der der \textit{durchschnittliche} jährliche Zugang mit 69 angenommen ist und nach erreichtem Beharrungszustand der jährliche Abgang ebenso groß ist, der Bestand einmal auf 1240 gesunken oder liegt derzeit die negative Abweichung \(-60\) vor, so ist es im höchsten, an Unmöglichkeit grenzenden Grad unwahrscheinlich, dass im folgenden Jahr eine positive Abweichung vom Normalwert eintreten wird. In einer kleinen Gesellschaft wie der unsrigen sind die im folgenden Jahr gezählten Witwen sehr oft noch genau dieselben Personen wie im vorangegangenen. Selbst nach 10 Jahren wird in der Regel nur der kleinere Teil durch andere ersetzt sein. Eine Durchschnittszahl aus 10 aufeinanderfolgenden Jahren ist daher noch kein Mittel aus 10 voneinander ganz unab%
\SourceLeaf{149}%
hängigen Erfahrungen und kann über die eigentliche Normalzahl noch nicht viel sicherer Aufschluss geben als die Erfahrung eines einzelnen Jahres. Um das erhöhte Gewicht schätzen zu können, das einem Durchschnittswert beizulegen ist, kommt es wesentlich darauf an, aus wie vielen voneinander ganz unabhängigen Gruppen die Erfahrungen stammen. Da nun die durchschnittliche Dauer einer Witwenschaft etwa 20 Jahre beträgt, würde bei einer empirischen Bestimmung der Normalzahl selbst ein vierzigjähriger Durchschnitt noch keine sehr sichere Gewähr dafür bieten, dass die Schwankungen ausgeschaltet sind. Dass die Witwenzahl vierzig Jahre hintereinander ständig unter dem Normalwert bleibt, der den allgemeinen Verhältnissen der Gesellschaft entspricht, ist im Grunde ebenso wenig als eine ganz außergewöhnliche Erscheinung anzusehen, wie wenn ein Pharaospieler zweimal hintereinander gewinnt. Die Lehre, die man daraus ziehen muss, ist, dass umgekehrt in dieser Hinsicht auch 40 ununterbrochen magere Jahre ebenso leicht möglich sind wie 40 ununterbrochen fette.

Das Zahlenverhältnis zwischen bestehenden Ehen und Witwen, das in \textsc{Kritter}s Gutachten für die Professorenwitwenkasse mit \(2:1\) vorausgesetzt wird, kann bei Gesellschaften aus verschiedenen Lebenskreisen sehr verschieden sein. Vergleichen wir zum Beispiel eine Witwenkassengesellschaft wie die unsrige mit der Gesamtheit aller bestehenden Ehen und Witwen in einem ganzen Land zunächst nur hinsichtlich des allgemeinen, [S. 140 oben] angegebenen Bestimmungsgrunds, so sieht man leicht, dass in jener verhältnismäßig mehr Witwen auf eine bestimmte Zahl von Ehen gerechnet werden müssen als in dieser. Bei der großen Masse der Einwohner eines Landes finden die Eheschließungen durchschnittlich in einem früheren Alter statt, und der durchschnittliche Altersunterschied zwischen Mann und Frau ist geringer als bei Universitätsprofessoren\footnote{Aus unserer Witwenkasse liegen mir Altersdaten nur für 62 Ehepaare vor; danach beträgt der durchschnittliche Unterschied 9 Jahre. Für die Gesamtheit der Einwohner eines ganzen Landes wird man schwerlich auch nur einen halb so großen durchschnittlichen Unterschied annehmen können.}. Dazu kommt, dass manche Mitglieder schon verheiratet in unsere Witwenkasse eintreten, während in den Listen eines ganzen Staates sämtliche Ehepaare gleich von ihrer Heirat an mitgerechnet werden. Die Wirkung dieser beiden Ursachen ist jedoch nur gering im Vergleich zum Einfluss eines anderen Umstands, der oben S. [140 ff.] bei der abstrakten Behandlung noch beiseitegelassen wurde: Witwen können nicht allein durch Tod, sondern auch durch Wiederverheiratung aus dem Bestand ausscheiden. In einer Witwenkasse, in der eine Witwe bei Wiederverheiratung jeden weiteren Anspruch auf die Pension verliert, kommen Wiederverheiratungen gewöhnlich selten vor. Insbesondere zählt unsere Witwenkasse in der gesamten Zeit ihres Bestehens nur einen einzigen solchen Fall. Für ein ganzes Land hingegen nimmt man aufgrund der Erfahrung an, dass von der Gesamtzahl der Witwen jährlich etwa der dreißigste Teil durch Wiederverheiratung ausscheidet. Dadurch wird das Verhältnis der bestehenden Ehen zu den Witwen wesentlich verändert. Schließlich hat auch in einem Land, dessen Bevölkerung schon seit längerer Zeit zunimmt, diese Zunahme einen wesentlichen Einfluss auf das Verhältnis der \textit{gleichzeitig bestehenden} Ehen und Witwen: Auf eine Witwe kommen dann mehr bestehende Ehen, als ohne diesen Umstand vorhanden wären.

Als Erfahrungssatz wird gewöhnlich aufgestellt, dass für ein ganzes Land vier bestehende Ehen auf eine Witwe zu rechnen seien. Die von \textsc{Quetelet} für Belgien angegebenen Zahlen stimmen mit diesem Verhältnis fast genau überein. Für das ganze Königreich Hannover ergeben die Zählungen von 1833—1842 eine etwas kleinere Zahl, nämlich 3,74 bestehende Ehen auf eine Witwe. Unterscheidet man aber die einzelnen Landesteile, so zeigen sich sehr große Unterschiede; zum Beispiel kommen
\SourceLeaf{150}
\begin{center}
\begin{tabular}{l@{\;}r}
in der Landdrostei Stade .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & 4,21\\
in der Landdrostei Aurich .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & 3,28\\
in der Berghauptmannschaft Clausthal .\,.\,.\,. & 2,56
\end{tabular}
\end{center}
\noindent bestehende Ehen auf eine Witwe.

{\rightskip=0pt plus 1em
In der zweiten Hälfte des vorigen Jahrhunderts hat man manche Witwenkassen zugrunde gehen sehen, weil sie auf der nach den obigen Bemerkungen ganz falschen Voraussetzung beruhten\footnote{Manche allerdings auch infolge \textit{noch} gröberer Fehler.}, dass das Verhältnis der bestehenden Ehen zu den Witwen, das sich aus Zählungen für ein ganzes Land ergibt, auch für Witwenkassen als maßgebend betrachtet werden dürfe. \textsc{Kritter} war einer von denen, die nicht müde wurden, solche falschen Grundsätze zu bekämpfen. Wo er aber in seinen Schriften bestimmte eigene Angaben macht, heißt es \textit{entweder} nur, dass man \textit{zum allerwenigsten} eine Witwe auf zwei Ehen rechnen müsse (zum Beispiel \textsc{Kritter}s Vorstellung des bisherigen Erfolgs u. s. w. S. 22); \textit{oder} er verwahrt sich ausdrücklich (Prufung eines Aufsatzes in der Berliner Monatsschrift S. 28) dagegen, das Verhältnis \(2:1\) anders als unter der Voraussetzung anzunehmen, dass der sechste Teil aller Witwen sich wieder verheiratet und ihre Pensionen damit erlöschen; \textit{oder} er gibt Zahlen an, die erheblich \textit{mehr} Witwen ergeben als die halbe Zahl der bestehenden Ehen; zum Beispiel:\par}

\begin{quote}
in der eben angeführten Schrift S. 27 wird eine Rechnung angestellt, nach der auf 3293 Ehepaare 1831 Witwen kommen,

Prüfung einer kleinen Schrift u. s. w. S. 17, wo auf 100 Ehemänner 60 Witwen gerechnet werden.
\end{quote}
\noindent Eben dieses Verhältnis ist angegeben in
\begin{quote}
Sammlung dreier Aufsätze über die Calenbergische, Preussische und Dänische Witwenversorgungsanstalten S. 30—35.

Sammlung wichtiger Erfahrungen u. s. w. S. 35, wo \textsc{Kritter} auf 450 Ehemänner 280 Witwen rechnet.
\end{quote}
\noindent\hspace*{\parindent}Im Übrigen hat \textsc{Kritter} seine Angaben nirgends auf wirkliche unmittelbare Erfahrungen gestützt (solche Erfahrungen von genügender Art waren damals aus Deutschland auch schwerlich zu beschaffen), sondern auf die Sterblichkeitstafeln und auf gewisse Voraussetzungen über die durchschnittlichen Altersverhältnisse der in die Gesellschaft Eintretenden. Diese Voraussetzungen sind jedenfalls nicht ungünstiger gewählt, als die Verhältnisse bei unserer Professorenwitwenkasse tatsächlich sind.

{\rightskip=0pt plus 1em
Wirkliche Erfahrungen aus einem großen und mit unserer Witwenkasse wohl ungefähr vergleichbaren Kreis finde ich in \textsc{Price}, Observations on reversionary payments, S. 79. 269. 276 (nach der dritten Ausgabe dieses Werks von 1773). Dort wird für die Gesamtheit der Pfarrer und Professoren in Schottland im Durchschnitt von 17 Jahren die Zahl der bestehenden Ehen mit 667 und die der Witwen mit 380 angegeben, also sehr nahe im Verhältnis von 7 zu 4. Zugleich wird bemerkt, dass diese Berufsgruppen dort durchschnittlich im Alter von 27 Jahren in den Genuss des Einkommens aus ihren Stellen kamen, also gewiss früher, als es durchschnittlich bei den Professoren deutscher Universitäten angenommen werden darf. Auch waren bei jenen Witwen die Wiederverheiratungen nicht so selten wie bei den Witwen Göttinger Professoren.\par}

Aus den eigenen unmittelbaren Erfahrungen unserer Gesellschaft lässt sich das für sie gültige Normalverhältnis, auch abgesehen von ihrem geringen Umfang, schon deshalb nicht ableiten, weil die Entwicklung der Anzahl der in ihr bestehenden Ehen eine unbekannte Größe ist. Diese Anzahl ist nämlich aus der gesamten hundertjährigen Dauer der Einrichtung nur für zwei Zeitpunkte bekannt: für den gegenwärtigen Augenblick und nach P.s Angabe (oben S. 132) für den Zeitpunkt der Verhandlungen
\SourceLeaf{151}
von 1794. Hätte man für sämtliche 204 Professoren, die der Witwenkasse bisher beigetreten sind, regelmäßig aufgezeichnet, ob und während welchen Teils ihrer Mitgliedschaft sie verheiratet waren, zugleich mit der genauen Altersangabe für sie selbst und ihre Frauen, so könnte dies mithilfe der Sterblichkeitstafeln zu einer sehr genauen indirekten Bestimmung des fraglichen Verhältnisses genutzt werden. Von all dem ist aber meines Wissens nichts geschehen. Je mehr dies jetzt beklagt werden muss, desto zuversichtlicher darf wohl gehofft werden, dass geeignete Maßnahmen, die wenigstens von jetzt an zu treffen sind, demjenigen, der nach weiteren 100 Jahren ein Gutachten abgeben wird, dieselbe Klage ersparen werden.

So viel über \textsc{Kritter}s Gutachten oder vielmehr über den Teil davon, der mit dem Gegenstand meiner gegenwärtigen Kritik in unmittelbarem Zusammenhang steht. Auf den zweiten Teil des Gutachtens, der die durch die Waisenpensionen entstehende Vergrößerung der Ausgaben betrifft, werde ich in der zweiten Abteilung dieser Denkschrift zurückkommen. Dass in jenem ersten Teil von \textsc{Kritter}s Gutachten nur die Oberfläche des Gegenstands berührt ist, wird, meine ich, durch die vorstehenden Ausführungen hinreichend gezeigt sein. Überlegungen oder Vermutungen darüber, wie es dazu kam, dass \textsc{Kritter} ein so oberflächliches, nicht einmal mit seinen sonstigen öffentlichen Äußerungen übereinstimmendes Gutachten abgab, würden mich hier zu weit führen. Dennoch möchte ich glauben, dass, wenn man, statt sich darauf zu beschränken, zwei Einzelfragen zu stellen,
\begin{quote}
von denen zudem die eine im Sinne des Fragestellers überhaupt keine bestimmte Antwort zuließ, den p. \textsc{Kritter} in irgendeiner Form an den weiteren Beratungen hätte teilnehmen lassen oder ihn wenigstens unter vollständiger Mitteilung aller Sachverhältnisse über die Angemessenheit des Plans zu Rate gezogen hätte, den man auf sein Gutachten gründen zu können glaubte,
\end{quote}
\noindent die Frage der Regelung aller künftigen Pensionserhöhungen nicht so, wie geschehen, über das Knie gebrochen worden wäre\footnote{Die Zahl der im Lauf meines obigen Berichts angeführten oder angedeuteten Beispiele laxer Geschäftsbehandlung hätte leicht noch vergrößert werden können; ich hielt das jedoch für ebenso unnötig wie unerfreulich.}. Das ist aber unterblieben. \textsc{Kritter} erhielt aus der Witwenkasse für sein Gutachten ein Honorar von 4 Thl. 24 mgr., so wie P. im Ministerialreskript vom 20. November 1794 eine Belobigung seiner gut ausgearbeiteten Denkschrift erhielt.

In diesem Reskript wurden die Vorschläge genehmigt. Hinsichtlich der Erhöhung der Pensionen wurde jedoch bestimmt, dass, wenn wider Erwarten \textit{unglückliche Umstände} künftig eine Verminderung der Pensionen nötig machen sollten, die dann vorhandenen Witwen diese hinnehmen müssten. Auch wurde für die künftig nach der Progressionsregelung vorzunehmenden Pensionserhöhungen die jeweilige Ratifikation vorbehalten. \textsuperscript{.} Es scheint bemerkenswert, dass hier nur an eine Notwendigkeit gedacht wird, die aus unglücklichen Umständen entsteht, nicht aber an diejenige, die möglicherweise aus einer zu großen Witwenzahl hervorgehen könnte. Hat man einen solchen Fall für unmöglich gehalten, oder hat man die Regelung im selben Sinn wie \textsc{Sch.} aufgefasst und es als selbstverständlich betrachtet, dass in einem solchen Fall die Pension wieder herabgehen müsse? Bei der Ratifikation der ersten Erhöhung (1799 Mai 23) wurde derselbe Vorbehalt wiederholt. Dabei wurde aber nur allgemein von Umständen gesprochen, die eine erneute Verminderung nötig machen könnten, ohne sie als unglückliche zu bezeichnen. Bei den späteren Ratifikationen ist, soweit ich habe feststellen können, der Vorbehalt nicht wiederholt worden.

\par\SourceLeaf{152}
Es bleibt mir nun noch, einige Punkte, die zum Teil schon oben berührt wurden, etwas näher zu betrachten.

Man hat oben gesehen, dass P. und R. über ein Grundprinzip ganz entgegengesetzte Ansichten hatten (S. [133] und [137]. Wenn Letzterer S. [138, oben] von einem Steigen und \textit{Sinken} des \textit{Fonds} spricht, so vermute ich, dass er eigentlich nur den \textit{Ertrag} des Fonds meinte. Denn soweit die Einrichtung eine Zuwendung darstellt, scheint es mir die strenge Pflicht ihrer Verwaltung zu sein, dafür zu sorgen, dass die Substanz, aus der die Zuwendung fließt, unversehrt erhalten bleibt. Schon wegen der Verluste, die bei der Ausleihe von Kapital von Zeit zu Zeit trotz aller Vorsicht nicht zu vermeiden sind, lässt sich dies nur dann mit Sicherheit erreichen, wenn man sich neben der Erhaltung auch eine gewisse allmähliche Vermehrung zum Ziel setzt. Dabei möge man immer lieber etwas zu viel als zu wenig tun. Auf diese Weise wird die \textit{Gesamtheit} der späteren Empfänger gegenüber der Gesamtheit der früheren nicht zu kurz kommen, sondern eher besser dastehen. Die gegenwärtigen Empfänger können ihnen dies umso eher gönnen, da sie selbst die Früchte einer ähnlichen Zurückhaltung \textit{ihrer} Vorgänger genießen. Außerdem verlangt die Gerechtigkeit, dass man sich bemüht, die unvermeidlichen und bei einer kleinen Gesellschaft verhältnismäßig sehr großen Schwankungen der Empfängerzahl durch geeignete Maßnahmen so weit wie möglich auszugleichen. Dagegen scheint mir P.s Forderung, dass niemals ein künftiger \textit{einzelner} Empfänger weniger erhalten solle, als irgendein früherer erhalten hat, bei einer Gesellschaft, die, wie \textsc{Sch.} sehr richtig bemerkt hat, immer etwas Aktienmäßiges behalten wird, rechtlich nicht begründet. Jedenfalls aber, und das ist der entscheidende Punkt, kann eine solche Forderung, wenn sie als unbedingt gelten soll, überhaupt nicht ohne die offenkundigste Ungerechtigkeit gegenüber den gegenwärtigen Empfängern erfüllt werden. Es liegt auf der Hand: Je größer die Sicherheit sein soll, dass jener Fall niemals eintreten müsse, desto weniger darf man den jetzigen Empfängern geben. Man müsste die äußersten Fälle für die mögliche Empfängerzahl berücksichtigen; davon waren P.s Ansätze, wie oben gezeigt wurde, weit entfernt. Noch viel deutlicher zeigt sich dies an den weiter unten S. [150] aufgestellten Überschlägen auf Grundlage einer vergrößerten Teilnehmerzahl. Schon 1794 hätte man diese Möglichkeit zu den künftig nicht bloß möglichen, sondern sogar wahrscheinlichen Fällen rechnen können. Denn damals betrug die Gesamtzahl aller Universitätsprofessoren 45\footnote{Einer von ihnen, K., starb noch vor Abschluss der Beratungen am 1794 August 21. Jetzt (im Herbst 1845) sind es 57. Die Zahl der verheirateten Mitglieder der Witwenkasse ist aber in einem viel stärkeren Verhältnis gestiegen, von 26 im Jahr 1794 auf 42 im Jahr 1845.}, fünfzig Jahre früher nur 25. Welche Grenzen die ständig wachsenden Bedürfnisse der Zeit finden werden, lässt sich im Voraus unmöglich festsetzen.

Der zweite Punkt betrifft die Auslegung der Progressionsregelung im Sinne von \textsc{Sch.}. Wenn \textsc{Sch.} sagt [S. 138, Z. 19], P. habe das Maß der Erhöhung und ebenso der Verminderung durch eine unveränderliche Regel bestimmt, so setzt dies zwar notwendig die erste Auslegung S. [129] voraus; dennoch räumt \textsc{Sch.} damit zu viel ein. Eine unveränderliche Regel für die Verminderung lag darin nur insofern, als bestimmt wurde, \textit{wann} eine Verminderung eintreten müsse (nämlich nach jener Auslegung unmittelbar nach Überschreiten der Zahl von 15 Pensionen), aber noch nicht für die \textit{Größe} der Verminderung. Diese Unvollständigkeit hätte, wie mir scheint, nach der damaligen Sachlage am angemessensten durch eine Bestimmung in folgender Fassung ergänzt werden können:
\begin{quote}
Jedes Mal, wenn das Kapitalvermögen um 5000 Rthl. gestiegen ist, tritt eine Erhöhung der Pensionen ein, die für jede einzelne Pension 10 Rthl. beträgt, wenn und solange nicht mehr als 15 Pen%
\SourceLeaf{153}sionen bestehen, sonst aber insgesamt 150 Rthl., die gleichmäßig auf die einzelnen Pensionen zu verteilen sind. Dasselbe gilt für jede folgende Erhöhung.
\end{quote}
\noindent Auf diese Weise hätte man nicht einmal den \textit{Beginn} einer Erhöhung davon abhängig machen müssen, dass die Zahl der Pensionen nicht über 15 hinausgeht. In dieser Hinsicht hätte sich diese Art der Bestimmung sogar als vorteilhafter für die Witwen erwiesen. Denn bei einer andauernden kleinen Überzahl würde der Verlust, der aus der Verpflichtung entsteht, die bisherige Erhöhungssumme mit mehreren teilen zu müssen, bald durch eine neue Erhöhung ausgeglichen oder mehr als ausgeglichen, während in einem solchen Fall eine neue Erhöhung nach P.s Regelung und in der zweiten Auslegung überhaupt nicht zulässig ist.

Im Übrigen möchte ich glauben, dass die obige geänderte Fassung, wenn damals jemand daran gedacht hätte, sie vorzuschlagen, auch P. hätte zufriedenstellen müssen. Denn entweder war seine Voraussetzung, 15 sei die höchste mögliche Pensionenzahl, richtig oder sie war unrichtig: Im ersten Fall blieb die Änderung ganz wirkungslos und war somit gleichgültig, im zweiten war sie notwendig.

Die Folge einer solchen Regelung wäre gewesen, dass man sich daran gewöhnt haben würde, die Pension als aus zwei Teilen zusammengesetzt zu betrachten: einem unveränderlichen Teil und einer Zulage, die von Zeit zu Zeit mit dem Kapitalvermögen wachsen, möglicherweise aber dabei auch wieder etwas zurückgehen könnte. Letzteres geschähe dann jedoch nach einer wirklich unveränderlichen einfachen Regel, anhand derer jede Witwe die Kontrolle leicht selbst führen könnte. Auf den Unterschied zwischen einem solchen regelgemäßen Zurückgehen und demjenigen, das nach der Quittungsklausel infolge des Unvermögens der Kasse eintritt, habe ich schon oben S. [131] aufmerksam gemacht.

Drittens scheint es wohl der Mühe wert, die Ursachen anzugeben, denen der rasche und ununterbrochene wirtschaftliche Aufschwung der Witwenkasse über einen Zeitraum von mehr als vierzig Jahren zuzuschreiben ist. Ich finde, dass dieser Aufschwung besonders durch das Zusammenwirken zweier Umstände begünstigt wurde: Mit dem einen hatte man 1794 überhaupt nicht gerechnet, mit dem anderen hätte man zumindest nicht rechnen dürfen.

Die erste Ursache ist der Anstieg des Zinsfußes, der schon wenige Jahre nach jenem Zeitpunkt begann. Wie ich nachgewiesen habe, glaubte man damals, mit Sicherheit nur auf 3 Prozent rechnen zu dürfen. Schon 1799 bemerkte jedoch das Kuratorium im oben bereits angeführten Reskript vom 23. Mai, dass Gelegenheiten zu einer sicheren Anlage zu 4 Prozent keineswegs selten seien, und bot sogar seine eigene Mitwirkung dabei an. Etwas später stieg der Zinsfuß allgemein auf 5 Prozent und blieb für den größten Teil der Kapitalien der Witwenkasse über eine lange Reihe von Jahren auf dieser Höhe.

Die zweite Ursache ist, dass die Zahl der Pensionen während jenes langen Zeitraums \textit{unter} dem zu erwartenden Mittelwert (15) geblieben ist. Ja, man muss sagen: \textit{beträchtlich} unter dem zu erwartenden Mittelwert, wenn man dafür nach dem plausibleren Überschlag S. [145] die Zahl 17 annimmt (nämlich \(\tfrac{4}{7}\times26\) Witwen mit einem Zuschlag von \(\tfrac{1}{6}\) wegen der Waisen). Dass man diese Erscheinung keineswegs als etwas sehr Außerordentliches betrachten soll, wurde schon oben S. [144, Z. 7] erwähnt. Ebenso wenig wäre es aber etwas Außerordentliches gewesen, wenn genau das Gegenteil eingetreten und etwa schon 20—25 Jahre nach jenem Zeitpunkt von 1794 der Mittelwert auf der anderen Seite beträchtlich und andauernd überschritten worden wäre. In einem solchen Fall wäre an die Stelle des raschen Anstiegs des Kassenvermögens ein sehr langsamer getreten, vielleicht sogar ein Stillstand oder die Notwendigkeit, auf die Quittungsklausel zurückzugreifen, falls zugleich ein starker Rückgang des Zinsfußes hinzugekommen wäre.

Eine höhere Witwenzahl ist nun schon seit einer Reihe von Jahren eingetreten, S. [126, Z. 23] und
\SourceLeaf{154}
S. [128, Z. 29]. Der Zinsfuß ist jedoch, obwohl er von seiner früheren Höhe stark zurückgegangen ist, noch immer hoch genug, dass die Kasse jener höheren Pensionenzahl gewachsen bleibt. Überhaupt hat diese hohe Zahl, selbst wenn sie noch um eine oder ein paar Pensionen mehr gestiegen wäre, an sich und insofern man darin nur ein ungewöhnlich hohes Schwanken über den Mittelwert 15 oder 17 erkennt, bei Weitem nicht eine so schwerwiegende Bedeutung wie \textit{der} Umstand, zu dem ich jetzt übergehe
\begin{quote}
dass der Mittelwert der Pensionenzahl, ob man nun 15 oder 17 für den plausibelsten hält, nur so lange gilt, wie die Genossenschaft keinen größeren Umfang erreicht als 1794, und dass diese Gültigkeit jetzt ganz aufgehört hat, da ihr Umfang, gemessen an der Zahl der verheirateten Mitglieder, um mehr als 60 Prozent größer ist als damals.
\end{quote}
\noindent\hspace*{\parindent}Für die Zeit zwischen 1794 und 1845 lässt sich dieser Maßstab nicht anwenden, weil die Zahl der verheirateten Mitglieder nicht bekannt ist. Soweit sich aber aus der Entwicklung der Gesamtzahl aller Mitglieder schließen lässt, war der Umfang der Genossenschaft im Ganzen und abgesehen von einigen Schwankungen bis etwa 1831 nicht größer, sondern eher etwas geringer als 1794. Erst seit wenigen Jahren ist die Vergrößerung \textit{sehr bedeutend} geworden. Der erweiterte Umfang der Genossenschaft steht daher mit der hohen Witwenzahl in letzter Zeit überhaupt nicht in einem ursächlichen Zusammenhang, wie bereits oben [S. 128] bemerkt wurde.

Der vierte hier noch zu betrachtende Punkt und gleichsam der Schlussstein der ersten Abteilung ist, einen Überschlag über die künftige Entwicklung der Witwenzahl im Allgemeinen zu machen, soweit sich ein solcher auf dem bisher eingeschlagenen Weg gewinnen lässt. Die Gesamtzahl der Professoren beträgt jetzt 57; davon nehmen 51 an der Witwenkasse teil, und unter diesen sind 42 verheiratet. Macht man zunächst den Überschlag nach der Hypothese, die den Verhältnissen der hiesigen Professorenwitwenkasse am meisten angemessen scheint, dass auf 7 bestehende Ehen 4 Witwen zu rechnen sind, so ergibt die Rechnung 24 Witwen. Das bedeutet, dass nach Erreichen des Beharrungszustands durch die Gesellschaft von jenem Umfang die durchschnittliche Witwenzahl 24 sein wird. Wegen der Waisenpensionen müsste nach \textsc{Kritter}s Gutachten noch ein Sechstel hinzugerechnet werden. Ich will jedoch nur ein Achtel ansetzen, die durchschnittliche Pensionenzahl im Beharrungszustand also \(=27\) setzen. Allerdings ist der Beharrungszustand erst nach 45—50 Jahren zu erwarten. Man würde sich aber sehr täuschen, wenn man diesen großen zeitlichen Abstand für einen starken Grund zur Beruhigung hielte. Denn schon lange vorher ist man dem Grenzzustand so nahe gekommen, dass der Unterschied nicht mehr viel bedeutet. Man vergleiche die oben S. [141] für einen allmählichen Anstieg der Witwenzahl angegebenen Ansätze: Ohne Anspruch auf strenge Genauigkeit können sie doch einigermaßen eine Vorstellung vom Verlauf geben. Bedenkt man dabei, dass der frühere Umfang der Gesellschaft bereits 17 Pensionen als Normalzahl (beim Verhältnis \(7:4\)) ergeben hatte, und dass es hier also nur um die allmähliche Entwicklung der auf 10 geschätzten Vergrößerung geht, so wird man mich leicht verstehen, wenn ich behaupten muss, dass man schon nach etwa 25 Jahren auf 25 Pensionen als \textit{Mittelzahl} gefasst sein müsse. Hinzu kommt nun noch die Erweiterung des Spielraums wegen der Schwankungen, denen sich unmöglich scharfe Grenzen setzen lassen. So viel ist aber gewiss: Ein Schwanken von 7 Pensionen über und unter dem Mittelwert muss als etwas keineswegs Außerordentliches in den Überschlag aufgenommen werden, da frühere Beispiele ein verhältnismäßig mindestens ebenso großes Schwanken tatsächlich belegen. Das Ergebnis dieser Überlegungen ist also, dass man um das Jahr 1870 die Pensionenzahl zwischen 18 und 32 erwarten muss, ohne im Voraus bestimmen zu können, \textit{wo} innerhalb dieses weiten Spielraums; dass das Erreichen des einen oder anderen Extrems nicht als etwas sehr Außerordentliches gelten darf; schließlich, dass diese Zahlen später noch ein
\SourceLeaf{155}
wenig vergrößert werden müssen, sodass nach längerer Zeit der Spielraum mit 20—34 zu bezeichnen ist. Das ist alles, was die Wahrscheinlichkeitsrechnung lehren kann, \textit{solange man die Gesellschaft gleichsam nur als Gesamtheit betrachtet.} Vielleicht meint mancher, das sei wenig! Ich sähe das doch anders. Es ist sehr wichtig, das Maß der Erwartungen zu kennen, zu denen man berechtigt ist, und sich nicht einer unbegründeten Sicherheit zu überlassen. Betrachten wir die beiden Extreme. Es ist \textit{möglich}, dass die Pensionenzahl nach 25 Jahren noch nicht über 18 gestiegen ist und sich auch noch geraume Zeit länger auf dieser oder einer nur wenig größeren Höhe hält. Sie kann auch vorher von ihrer jetzigen Höhe (19) zunächst noch zurückgehen und so von jetzt bis 1870 im Durchschnitt nicht unbeträchtlich unter 18 liegen. Auf diese Weise kann die Kasse Kräfte sammeln, mit denen sie, wenn sich erst nach langer Zeit das Blatt wendet, auch den extremen Fällen auf der anderen Seite die Spitze bieten kann. Das Schlimmste wäre eigentlich, wenn diese günstigen Voraussetzungen sich noch weiter verwirklichten. Ich meine: wenn in dieser Zwischenzeit die Pensionenzahl zunächst noch einmal unter 16 sänke und die Kasse dadurch nach der bestehenden Satzung noch mit einer neuen Pensionserhöhung von 10, 20, vielleicht gar 30 Rthl. belastet würde. — Wäre umgekehrt, was ebenso möglich ist, die Pensionenzahl schon nach 25 Jahren auf oder nahe an 32 gestiegen, so genügt ein grober Überschlag, um sich zu überzeugen, dass die Kasse, abgesehen von ganz außerordentlichen Zuflüssen, solchen Anforderungen nicht gewachsen sein wird, sondern, vermutlich schon früher, ihr Unvermögen wird erklären müssen.

Dass die Überschläge etwas günstiger ausfallen, wenn man statt des Verhältnisses \(7:4\) das von \(2:1\) annimmt, versteht sich von selbst. Man hätte dann nach 25 Jahren einen Spielraum von 16—28 Pensionen und nach noch längerer Zeit einen solchen von 18—30 zu erwarten.

Schließlich muss ich noch bemerken, dass dabei stillschweigend vorausgesetzt ist, der Umfang der Genossenschaft bleibe künftig auf seiner gegenwärtigen Höhe. Nimmt er weiter zu, muss man sich auf verhältnismäßig noch größere Zahlen gefasst machen. Verringert er sich dagegen wieder, darf man auch von den obigen Ergebnissen einen gewissen Abzug machen. Nach der Natur der Sache ist es aber wohl wenig wahrscheinlich, dass eine \textit{bedeutende} Verringerung anders als nach längerer Zeit eintreten könnte.

\Needspace{5\baselineskip}\pdfbookmark[2]{Zweite Abteilung}{de-witwen-II-2}
\begin{center}\textit{Zweite Abteilung.}\end{center}
\noindent\hspace*{\parindent}
Da ich die bei der Aufstellung der Bilanz der Witwenkasse einzuschlagenden Wege bereits in meinem Votum vom 8. Januar dieses Jahres ausführlich beschrieben und bei der Durchführung der Arbeit keinen Anlass zu Änderungen gefunden habe, kann ich mich auf einen Verweis darauf beschränken. Ich will hier nur bemerken, dass das Wesen der Methode darin besteht, den gegenwärtigen Geldwert der Verpflichtungen der Kasse unter den drei Rubriken zu ermitteln
\begin{quote}
Verpflichtungen gegenüber den jetzigen 19 Witwen,\par
Verpflichtungen gegenüber den Witwen (und Waisen) der jetzigen 51 Teilnehmer,\par
Verpflichtungen gegenüber den Witwen und Waisen der künftig Beitretenden,
\end{quote}
\noindent wobei für die zweite und dritte Rubrik der gegenwärtige Geldwert der Gegenleistungen durch die Beiträge abzuziehen ist. Zunächst schicke ich einige allgemeine Erläuterungen voraus.

Als Zeitpunkt, auf den alle künftigen Leistungen durch Diskontierung bezogen werden, ist der 1. Oktober 1845 gewählt. Dabei wird vorausgesetzt, dass die Witwen und Teilnehmer ihre bis dahin fällig gewordenen Pensionen beziehungsweise Beiträge bereits empfangen beziehungsweise geleistet haben.
\par\SourceLeaf{156}
Für die Rechnung habe ich die höchst wertvollen Sterblichkeitstafeln verwendet, die \textsc{Brune} aus den bei der preußischen Witwenkasse an 31500 Ehepaaren gemachten Erfahrungen abgeleitet hat. Nur für das Sterben der Männer im höchsten Lebensalter sind diese Tafeln mangelhaft, da die Unterlagen der Witwenkasse dafür keine hinreichenden Daten enthielten. Daher habe ich es vorgezogen, das Sterben der Männer über 80 Jahren nach denselben Verhältnissen zu berechnen, die die Tafeln für das weibliche Geschlecht angeben. Um die Veränderungen zu berechnen, die der Wert der Witwenpensionen durch die Berücksichtigung minderjähriger Kinder erfährt, sofern solche vorhanden sind, habe ich für diese die Sterblichkeitstafeln von \textsc{Deparcieux} verwendet. Im Übrigen hat die Wahl der Tafeln sowohl für die Sterblichkeit der Kinder als auch für die der Männer im höchsten Lebensalter nur einen sehr geringen Einfluss auf die Rechenergebnisse.

Alle Ergebnisse hängen wesentlich vom zugrunde gelegten Zinsfuß ab. Um hier nichts zu wünschen übrig zu lassen, habe ich daher sämtliche Rechnungen sowohl mit einem Zinsfuß von 4 Prozent als auch mit einem von \(3\tfrac{1}{2}\) Prozent durchgeführt, obwohl sich die Arbeit dadurch genau verdoppelte. Die Geldbeträge sind stets in Gold zu verstehen. Die Rechnung wurde durchgehend bis auf Bruchteile des Talers genau geführt; diese Bruchteile sind jedoch in der vorliegenden Abschrift weggelassen. Daraus kann sich bei den Summen hier und da ein Unterschied von einer oder ein paar Einheiten ergeben. Diesen geringfügigen Umstand bemerke ich hier nur, damit jemand, der etwa die eine oder andere Summe nachrechnet, solche Unterschiede nicht für Zeichen einer ungenauen Rechnung hält. Sie sind vielmehr gerade umgekehrt eine Folge der größeren Genauigkeit, die bei der Rechnung eingehalten wurde.

\Needspace{6\baselineskip}\pdfbookmark[3]{I. Berechnung des Geldwerts der Witwenpensionen}{de-witwen-II-2-I}
\par\medskip\noindent I.\quad Berechnung des auf den 1. Oktober 1845 zurückgerechneten Geldwerts der Witwenpensionen.\par\smallskip
Die Gesamtzahl aller seit Errichtung der Witwenkasse bis jetzt eingetretenen Pensionierungen beträgt 68. Um meine Arbeit möglichst leicht überschaubar zu machen, habe ich sie fortlaufend nummeriert. Die Ansätze in der folgenden Tabelle geben die Summen an, die den einzelnen Witwen ausgezahlt werden müssten, wenn ihre Ansprüche abgefunden werden sollten, oder umgekehrt die Summen, die die Witwen einzahlen müssten, wenn sie eine solche Berechtigung, wie sie ihnen jetzt zusteht, erst kaufen wollten. Der Rechnung liegt der jetzige Pensionssatz von 250 Rthl. zugrunde, mit Ausnahme der Nr. 58, bei der er 200 Rthl. beträgt. Die Witwen 50. 53. 58. 64. 68 haben Kinder unter 20 Jahren, die bei der Rechnung genau berücksichtigt sind, ebenso wie der Umstand, dass die Pensionen immer noch für den vollen Monat ausgezahlt werden, in dem ein Abgang erfolgt.

\begin{center}
\footnotesize\setlength{\tabcolsep}{3pt}
\begin{tabular}{r|c|r|r||r|c|r|r}
\multicolumn{2}{c|}{}&\multicolumn{2}{c||}{\shortstack{Gegenwärtiger Wert\\der Pension.}}&\multicolumn{2}{c|}{}&\multicolumn{2}{c}{\shortstack{Gegenwärtiger Wert\\der Pensionen.}}\\\cline{3-4}\cline{7-8}
Nr.& &\(3\tfrac{1}{2}\) Prozent&4 Prozent&Nr.& &\(3\tfrac{1}{2}\) Prozent&4 Prozent\\\hline
29&L.&957 Thl.&941 Thl.&58&G.&3172 Thl.&3000 Thl.\\
31&S.&1756 ,, &1708 ,, &59&W.&2850 ,, &2732 ,, \\
41&W.&1122 ,, &1101 ,, &60&S.&2606 ,, &2507 ,, \\
44&F.&2543 ,, &2448 ,, &62&B.&1648 ,, &1605 ,, \\
50&H.&3987 ,, &3759 ,, &63&G.&2113 ,, &2045 ,, \\
51&S.&735 ,, &725 ,, &64&M.&4170 ,, &3932 ,, \\
52&P.&2352 ,, &2270 ,, &65&H.&3026 ,, &2894 ,, \\
53&M.&2789 ,, &2676 ,, &66&H.&1916 ,, &1859 ,, \\
55&H.&2813 ,, &2698 ,, &68&M.&4175 ,, &3936 ,, \\\cline{5-8}
57&S.&1798 ,, &1748 ,, &\multicolumn{2}{c}{Summe}&46529 Thl.&44582 Thl.
\end{tabular}
\end{center}

\SourceLeaf{157}
\Needspace{6\baselineskip}\pdfbookmark[3]{II. Bewertung der Verpflichtungen gegenüber gegenwärtigen Teilnehmern}{de-witwen-II-2-II}
\par\medskip{\raggedright\noindent II.\quad Bewertung des jetzigen Geldwerts der Verpflichtungen der Witwenkasse gegenüber ihren gegenwärtigen Teilnehmern.\par}\smallskip
Wie die Witwen habe ich auch alle Teilnehmer der Witwenkasse in der Reihenfolge ihres Beitritts fortlaufend nummeriert. Ich folge ganz dem an der angeführten Stelle vorgezeichneten Weg und habe zuerst die 42 verheirateten Teilnehmer zu betrachten. Zunächst ist, was gleichsam den Kern der Untersuchung bildet, nach den Grundsätzen der Wahrscheinlichkeitsrechnung und den Sterblichkeitstafeln der gegenwärtige Geldwert sowohl der Beiträge zu ermitteln, zu denen sie verpflichtet sind, als auch der Pensionen, die ihre jetzigen Ehefrauen erhalten werden, falls sie ihre Männer überleben. Ich fasse hier auf einer Seite die Ergebnisse einer langen Arbeit in einer Tabelle zusammen.

\begin{center}
\scriptsize\setlength{\tabcolsep}{1pt}
\begin{tabular}{r|c|r|r|r|r||r|c|r|r|r|r}
&\shortstack{Jetzige\\verhei-\\ratete\\Teil-\\nehmer}&\multicolumn{2}{c|}{Zinsfuß \(3\tfrac{1}{2}\) Prozent}&\multicolumn{2}{c||}{Zinsfuß 4 Prozent}&&\shortstack{Jetzige\\verhei-\\ratete\\Teil-\\nehmer}&\multicolumn{2}{c|}{Zinsfuß \(3\tfrac{1}{2}\) Prozent}&\multicolumn{2}{c}{Zinsfuß 4 Prozent}\\\cline{3-6}\cline{9-12}
Nr.&&\multicolumn{2}{c|}{\shortstack{Jetziger Geldwert\\der}}&\multicolumn{2}{c||}{\shortstack{Jetziger Geldwert\\der}}&Nr.&&\multicolumn{2}{c|}{\shortstack{Jetziger Geldwert\\der}}&\multicolumn{2}{c}{\shortstack{Jetziger Geldwert\\der}}\\
&&Pensionen&Beiträge&Pensionen&Beiträge&&&Pensionen&Beiträge&Pensionen&Beiträge\\\hline
&&Thl.&Thl.&Thl.&Thl.&&&Thl.&Thl.&Thl.&Thl.\\
109&L.&1752&59&1634&58&174&H.&1175&120&1053&114\\
135&O.&1509&85&1386&83&175&R.&1154&142&1007&134\\
138&C.&1846&70&1706&68&177&W.&1117&131&991&124\\
139&U.&937&109&854&104&180&T.&1064&132&944&125\\
140&H.&1451&106&1310&101&183&V.&943&148&824&139\\
141&L.&1091&93&1004&90&184&B.&1023&146&893&137\\
147&R.&1441&105&1301&101&187&W.&917&134&817&127\\
149&G.&1717&101&1545&97&188&S.&867&134&774&127\\
151&O.&1051&130&933&123&189&H.&1138&129&1011&122\\
153&B.&865&109&790&104&190&H.&936&142&825&134\\
155&K.&925&114&840&109&191&D.&892&123&804&117\\
156&S.&853&114&776&109&192&R.&943&139&848&131\\
160&H.&1376&123&1221&117&193&G.&1047&148&907&140\\
161&B.&876&120&795&114&195&D.&981&140&866&132\\
164&W.&1359&122&1209&117&197&R.&916&154&791&145\\
167&S.&995&140&878&132&198&W.&1072&144&936&136\\
168&K.&1345&135&1173&128&199&F.&1127&127&1005&120\\
169&Z.&1118&134&988&127&200&L.&861&153&749&144\\
170&R.&1541&99&1397&96&201&W.&1073&145&935&137\\
171&C.&1193&105&1084&101&203&B.&932&127&835&121\\
173&F.&1120&127&998&121&204&E.&787&146&729&138\\\cline{6-12}
\multicolumn{6}{r}{Summe}&\multicolumn{2}{c|}{Thaler}&47324&5203&42366&4945
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}Den Gesamtwert der Witwenpensionen vergrößere ich wegen der Waisenpensionen um seinen sechsten Teil, nicht so sehr deshalb, weil \textsc{Kritter} in seinem Gutachten dieses Verhältnis angenommen hat, sondern weil es sich sehr nahe aus meiner eigenen Erörterung der Erfahrungen bei unserer Witwenkasse ergibt [S. 154]. Danach wird der Gesamtwert der Beiträge abgezogen. Daraus ergibt sich der reine Wert der Verpflichtung der Kasse gegenüber den 42 verheirateten Mitgliedern. Für die 9 jetzt Unverheirateten wird schließlich ohne Weiteres pro rata ein Betrag hinzugerechnet. Diese Rechnungen sehen dann folgendermaßen aus:
\begin{center}
\footnotesize\setlength{\tabcolsep}{3pt}
\begin{tabular}{l r|r}
&Zinsfuß \(3\tfrac{1}{2}\) Prozent&Zinsfuß 4 Prozent\\
\shortstack[l]{Witwenpensionen der 42\\verheirateten Mitglieder}&47324 Thl.&42366 Thl.\\
Waisenpensionen . . . . . . . . . . . . . . . . . . . . . .&7887 ,, &7061 ,, \\[5pt]
Pensionen . . . . . . . . . . . . . . . . . . . . . . . . . . .&55211 ,, &49427 ,, \\
Beiträge . . . . . . . . . . . . . . . . . . . . . . . . . . . .&5203 ,, &4945
\end{tabular}
\end{center}
\SourceLeaf{158}
\begin{center}
\footnotesize\setlength{\tabcolsep}{3pt}
\begin{tabular}{l r|r}
&Zinsfuß \(3\tfrac{1}{2}\) Prozent&Zinsfuß 4 Prozent\\
\shortstack[l]{Reine Verpflichtung der Kasse gegen\\42 verheiratete Mitglieder}&50008 Thl.&44482 Thl.\\
\shortstack[l]{Danach verhältnismäßig gegen\\9 unverheiratete Mitglieder . . . .}&10716 ,, &9532 ,, \\[5pt]
\shortstack[l]{Gesamtwert der zweiten Rubrik\\ . . . . . . . . . . . . . . . . . . . . . . . .}&60724 ,, &54014 ,,
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}Dass einer solchen Bewertung nicht ganz dieselbe Zuverlässigkeit zuerkannt werden kann wie der Berechnung der Verpflichtungen unter der ersten Rubrik, habe ich bereits in meinem mehrfach erwähnten Gutachten vorausgeschickt. Bei unserer Witwenkasse liegen nämlich mehrere Umstände vor, deren Wirkung überhaupt nicht im Voraus berechnet werden kann. Weil für die frühere Zeit eine Buchführung fehlt, wie sie S. [145, unten] erwähnt ist, lässt sich diese Wirkung nicht einmal schätzen. Als den einflussreichsten dieser Umstände bezeichne ich die Wiederverheiratung von Mitgliedern nach dem Tod ihrer Ehefrauen. Dass die Frauen vor den Männern sterben, gehört nämlich bereits zu den in der Rechnung berücksichtigten Möglichkeiten. Jede Wiederverheiratung ist daher eine außerhalb der Rechnung liegende, neu hinzukommende Belastung des Kassenkontos. Auf der anderen Seite kommt diesem Konto jeder sonstige Abgang eines verheirateten Mitglieds, etwa durch eine Berufung an einen anderen Ort, als eine nicht veranschlagte Entlastung zugute. In dieselbe Kategorie gehört auch, dass solche verwitweten Mitglieder, die nicht wieder heiraten, nach dem Tod ihrer Frauen doch wenigstens eine Zeit lang ihre Beiträge weiterzuzahlen pflegen; dies ist allerdings von geringer Bedeutung. Schließlich ist die Rechnung für die derzeit unverheirateten Teilnehmer nach dem Durchschnittsergebnis für die Verheirateten vielleicht etwas zu hoch. Der jeweilige Bestand der unverheirateten Mitglieder wird gewöhnlich so zusammengesetzt sein, dass man mit Wahrscheinlichkeit annehmen kann, der eine oder andere werde überhaupt nicht heiraten. Dies wird jedoch zumindest teilweise wieder dadurch aufgewogen, dass man, je später die Heirat erfolgt, umso eher damit rechnen muss, dass die Frau ihren Mann überlebt und lange im Witwenstand bleibt.

Obwohl es unmöglich ist, die Wirkung dieser verschiedenen Umstände im Voraus in Zahlen zu veranschlagen, darf man doch für wahrscheinlich halten, dass sie sich größtenteils gegenseitig ausgleichen.

\Needspace{6\baselineskip}\pdfbookmark[3]{III. Bewertung der Verpflichtungen gegenüber künftigen Mitgliedern}{de-witwen-II-2-III}
\par\medskip\noindent III.\quad Bewertung des jetzigen Geldwerts der Verpflichtungen der Kasse gegenüber allen künftig beitretenden Mitgliedern.\par\smallskip
Für diese dritte Rubrik bieten die bisherigen Erfahrungen der Kasse ein sehr wertvolles Hilfsmittel; ohne diese Erfahrungen wäre eine Veranschlagung sogar ganz unmöglich. Mein Verfahren ist folgendes.

Ich habe für jeden Teilnehmer, der bis Michaelis 1804 beigetreten ist, bis einschließlich Nr. 108\footnote{Dass ich genau so weit und nicht weiter gegangen bin, geschah mit Vorbedacht. Es würde mich aber zu weit führen, die Gründe hier ausführlich darzulegen.}, sowohl den Wert der Beiträge als auch den Wert der von seinen Hinterbliebenen bezogenen Pensionen auf den Zeitpunkt seines Beitritts zurückgerechnet und nach zwei verschiedenen Zinsfüßen diskontiert. Dabei habe ich jedoch folgende Änderungen vorgenommen, die für den beabsichtigten Gebrauch dieser Rechnungen notwendig waren:

1) Die jährlichen Beiträge und die Pensionen wurden nicht so angesetzt, wie sie tatsächlich gezahlt wurden, sondern nach ihrer jetzigen Höhe, nämlich 10 Rthl. für jene und 250 Rthl. für diese.

2) Die Waisenpensionen, die bis 1794 nur bis zur Vollendung des 12\textsuperscript{ten} Lebensjahres des jüngsten Kindes gezahlt wurden, sind so berechnet, als hätten sie noch 8 Jahre länger gedauert. Durch Nachfor%
\SourceLeaf{159}schung im Gerichtsarchiv ist ermittelt worden, dass die betreffenden jüngsten Kinder tatsächlich alle das Alter von 20 Jahren erreicht haben. Es kann jedoch sein, dass auf diese Weise noch immer etwas zu wenig angesetzt ist. Möglicherweise waren beim Tod des einen oder anderen verwitweten Professors oder einer Professorenwitwe noch Kinder zwischen 12 und 20 Jahren vorhanden, die nach der jetzigen Einrichtung pensionsberechtigt gewesen und deshalb in meine Rechnung hätten aufgenommen werden müssen: Zumindest haben die Gerichtsakten nicht in allen Fällen das Gegenteil mit Sicherheit ergeben. Jedenfalls hätte dadurch aber keine erhebliche Vergrößerung der Gesamtsumme entstehen können.

3) Unter jenen 108 Teilnehmern sind 7, deren Witwen auch jetzt noch leben. Für sie habe ich zu den bisher bezogenen Pensionszahlungen noch den künftigen Betrag hinzugefügt, der oben bereits nach der Wahrscheinlichkeitsrechnung bewertet wurde. Diesen habe ich zuvor vom Zeitpunkt 1845 Oktober 1 auf den Zeitpunkt des Beitritts der jeweiligen Ehemänner zurückdiskontiert. Ohne dieses Verfahren hätte ich nicht nur diese Teilnehmer ausschließen, sondern folgerichtig statt der Teilnehmer 1—108 mich auf die 1—60 beschränken müssen; dies kann ich hier jedoch nicht weiter ausführen.

Um Raum zu sparen, führe ich hier nicht die Ergebnisse der 108 Rechnungen einzeln an, sondern nur ihren Gesamtbetrag. Es ergibt sich
\begin{center}
\footnotesize\setlength{\tabcolsep}{3pt}
\begin{tabular}{l r|r}
&\multicolumn{2}{c}{nach dem Zinsfuß}\\
&\(3\tfrac{1}{2}\) Prozent&4 Prozent\\\cline{2-3}
Summe der diskontierten Beiträge . . . . .&13909,00 Thl.&13115,94 Thl.\\
—\quad —\quad —\quad Witwenpensionen&67915,80 ,, &59019,67 ,, \\
—\quad —\quad —\quad Waisenpensionen&10945,04 ,, &9878,34 ,, \\
Summe aller diskontierten Pensionen . . .&78860,84 ,, &68898,01 ,,
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}Hieraus folgt zunächst, dass der (zurückgerechnete) Betrag der Waisenpensionen sehr nahe dem sechsten Teil des (zurückgerechneten) Betrags der Witwenpensionen gleichzusetzen ist. Tatsächlich ist jener bei einem Zinsfuß von \(3\tfrac{1}{2}\) Prozent etwas kleiner, bei einem Zinsfuß von 4 Prozent dagegen etwas größer als dieses \(\tfrac{1}{6}\). Es ließe sich leicht nachweisen, dass diese kleine Verschiedenheit des Ergebnisses je nach Zinsfuß vollkommen in der Natur der Sache begründet ist. Da der Umfang der Erfahrungen jedoch zu klein ist, um dem Ergebnis überhaupt eine bis ins Kleinste gehende Genauigkeit zuschreiben zu können, habe ich mich in der obigen Rechnung S. [152] ohne Weiteres an das einfache Verhältnis \(1:6\) gehalten.

Man kann ferner sagen, dass die Gesamtrechte aller jener 108 Teilnehmer, nach der jetzigen Höhe der Pensionen und Beiträge bewertet und auf die Zeitpunkte ihrer jeweiligen Eintritte zurückgerechnet, den Geldwert hatten
\begin{center}
\begin{tabular}{l}
von 64951,84 Talern bei dem Zinsfuß von \(3\tfrac{1}{2}\) Prozent\\
\phantom{von }55782,07 Talern bei dem Zinsfuß von 4 Prozent
\end{tabular}
\end{center}
\noindent oder, soweit so umfangreiche Erfahrungen maßgebend sein können, dass der Eintritt in die Kasse für jeden Einzelnen im Durchschnitt einen Geldwert von 601,40 Talern oder 516,50 Talern hat, je nachdem man \(3\tfrac{1}{2}\) oder 4 Prozent Zinsen ansetzt.

Mancher, der mit Gegenständen dieser Art wenig vertraut ist, wird sich vielleicht über die Kleinheit dieses Ergebnisses wundern. Das Auffallende verschwindet jedoch größtenteils, wenn man bedenkt, dass dabei die Zurückrechnung auf den Eintrittszeitpunkt jedes Einzelnen zugrunde liegt und jede Geldsumme durch die Diskontierung über eine beträchtliche Anzahl von Jahren enorm vermindert erscheint. Ich will dies am Beispiel von \textsc{Heyne} erläutern, der 48 Jahre Beiträge geleistet hat und dessen Witwe 21 Jahre und 11 Monate Pension bezogen hat. Nach meinen Berechnungsgrundlagen ergibt sich damit die Summe der Beiträge zu 480 Rthl. und die Summe der Pensionsbezüge zu 5479 Rthl. 4 Ggr., mithin der
\SourceLeaf{160}
\textit{reine} Gewinn der Familie durch die Aufnahme in die Kasse (nicht so, wie er tatsächlich war, sondern wie er bei der jetzigen Höhe der Beiträge und Pensionen gewesen wäre) zu 4999 Rthl. 4 Ggr. Führt man diese Summen aber durch Diskontierung mit 4 Prozent auf den Zeitpunkt des Beitritts, Michaelis 1763, zurück, so verringern sich
\begin{center}
\begin{tabular}{l l r l r l}
die Beiträge&auf&211&Rthl.&23&Ggr.\\
die Pensionsbezüge&auf&527&,,&10&,,
\end{tabular}
\end{center}
\noindent und damit jener große Gewinn, nach seinem Geldwert zu diesem Zeitpunkt, auf die geringe Summe von 315 Rthl. 11 Ggr. Eine Überprüfung der Rechnung würde haargenau zeigen, dass dieses kleine Kapital, jährlich durch zusätzliche 10 Rthl. und die Zinsen zu 4 Prozent vermehrt und so fortwährend wachsend, am Ende des Jahres 1812 eine solche Größe erreicht hätte, dass von da an die weiteren Zinsen und teilweise die Entnahme von Kapital die Pension genau bis Ende November 1834 deckten.

Aus diesem Grund sowie aus anderen, deren Darlegung mich hier zu weit führen würde, ist der mittlere Geldwert der Aufnahme in die Gesellschaft in dem hier gemeinten Sinn überhaupt nicht mit dem durchschnittlichen Geldwert der Ansprüche aller Mitglieder vergleichbar, die zu einem bestimmten Zeitpunkt gleichzeitig der Gesellschaft angehören und von denen immer ein großer Teil schon sehr lange in der Gesellschaft ist.

\Needspace{12\baselineskip}
Träte nun jedes Jahr \textit{ein} neues Mitglied ein, dessen Berechtigung im Durchschnitt zu dem obigen Geldwert angesetzt werden müsste, so ist klar, dass zur Deckung dieser immer neu geborenen Ansprüche die Zinsen eines eisernen Kapitals erforderlich und ausreichend wären, dessen Höhe
\begin{center}
\begin{tabular}{l}
bei dem Zinsfuß von \(3\tfrac{1}{2}\) Prozent zu 17182,86Talern\\
bei dem Zinsfuß von 4 Prozent zu 12912,50 Talern
\end{tabular}
\end{center}
\noindent angesetzt werden müsste.

Bis hierher ruht die Rechnung auf einer sicheren Grundlage. Zu ihrer Vollendung fehlt nun aber noch ein wesentliches Element, für das jede im Voraus gewagte Schätzung der Natur der Sache nach nur sehr unsichere Gültigkeit haben kann: Ich meine die durchschnittliche Zahl der künftig jedes Jahr neu beitretenden Teilnehmer. Befragt man die Erfahrung, so zeigt sich in neuerer Zeit eine sehr starke Vergrößerung dieses Elements. Für die ersten achtzig Jahre des Bestehens der Anstalt kann man die durchschnittliche Zahl der jährlich Beitretenden mit nahezu \(1\tfrac{1}{2}\) ansetzen; allein in den letzten 20 Jahren sind insgesamt 64 Beitritte\footnote{Dabei ist G. mitgezählt, dessen Witwe Pension bezieht, der selbst aber eigentlich nicht aufgenommen worden war. Muss man jedoch voraussetzen, dass die Verwaltung in einem ähnlichen künftigen Fall wieder einen ähnlichen Beschluss fassen wird, so dürfen solche Fälle, auch wenn sie selten sind, nicht unberücksichtigt bleiben, sondern müssen in einer längeren Reihe von Erfahrungen als \textit{auch} mögliche Fälle mitgezählt werden.} erfolgt, davon 23 im Jahrzehnt 1825—1835 und 41 im Jahrzehnt 1835—1845. Der Durchschnitt aus den letzten 20 Jahren wäre demnach \(3\tfrac{1}{5}\), oder, wenn man G. nicht mitzählen will, \(3\tfrac{3}{20}\). Für die letzten 10 Jahre allein beträgt dieser Durchschnitt \(4\tfrac{1}{10}\), und für die letzten 5 Jahre allein, in denen 27 neue Mitglieder eingetreten sind, sogar \(5\tfrac{2}{5}\). Daran erkennt man, wie misslich es ist, hieraus eine Vorhersage für die Zukunft abzuleiten. Ich würde jedoch nicht wagen, die künftige jährliche Durchschnittszahl niedriger als \(2\tfrac{1}{2}\) anzusetzen. Dieses Verhältnis könnte auch als durchaus stimmig mit der jetzigen Teilnehmerzahl 51 angesehen werden, insofern die bisherigen Erfahrungen 20 Jahre oder etwas mehr als durchschnittliche Dauer der Teilnahme ergeben haben. Unter dieser Annahme ergibt sich also der gegenwärtige Geldwert
\SourceLeaf{161}
der Verpflichtungen der Kasse gegenüber allen künftigen Teilnehmern, also der Verpflichtungen unter der dritten Rubrik:
\begin{center}
\begin{tabular}{l}
zu 42957 Talern bei \(3\tfrac{1}{2}\) Prozent Zinsfuß\\
zu 32281 Talern bei 4 Prozent Zinsfuß.
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}Wollte man die jährlichen Beitritte aber im Durchschnitt mit 3 ansetzen, so müsste man für diese Rubrik je nach dem Zinsfuß 8591 oder 6456 Taler \textit{mehr} veranschlagen.

\Needspace{12\baselineskip}
Fassen wir schließlich die Ergebnisse der bisherigen Ansätze zusammen, so ergibt sich aus den drei Rubriken
\begin{center}
\footnotesize\setlength{\tabcolsep}{3pt}
\begin{tabular}{l r|r}
&\(3\tfrac{1}{2}\) Prozent&4 Prozent\\
\shortstack[l]{Verpflichtungen gegenüber den jetzigen\\Witwen . . . . . . . . . . . . . . . . .}&46529 Thl.&44582 Thl.\\
\shortstack[l]{Verpflichtungen gegenüber den Hinterbliebenen\\der jetzigen Teilnehmer}&60724 ,, &54014 ,, \\
\shortstack[l]{Verpflichtungen gegenüber den künftigen\\Teilnehmern . . . . . . . . . . . . .}&42957 ,, &32281 ,, \\\cline{2-3}
\shortstack[l]{Gesamtsumme aller Verpflichtungen\\ . . . . . . . . . . . . . . . . . . . . . . . .}&150210 Thl.&130877 Thl.
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}Von den Nebenkosten will ich hier nur die folgenden Rubriken nach dem Durchschnitt der letzten 15 Jahre in Rechnung stellen (alles auf Gold umgerechnet):
\begin{center}
\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{l r}
Bau- und Reparaturkosten, jährlich . . . . .&43 Rthl.\\
Prozesskosten nach Abzug der Erstattungen&39 ,, \\
Kosten der Rechnungsführung . . . . . . . . .&124 ,, \\\cline{2-2}
\multicolumn{1}{r}{Zusammen . . . . . .}&206 Rthl.
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}Die Bau- und Reparaturkosten sind nach diesem Durchschnitt vielleicht zu niedrig angesetzt. In dem oben S. [132] angeführten P. M. werden sie für einen Zeitraum von 24 Jahren (1768—1792) mit 1844 Talern Kassenmünze (1975 Thl. 17 Ggr. Gold) angesetzt, was somit einen jährlichen Durchschnittsbetrag von 82 Talern ergeben würde: Ich will jedoch bei dem obigen Mittel bleiben. Diese 206 Taler jährlicher Ausgaben entsprechen einem Kapitalbedarf von 5886 oder 5150 Talern, je nach dem Zinsfuß.

Es darf nicht übersehen werden, dass das allen Rechnungen zugrunde liegende Interusurienprinzip nur insoweit gilt, als alle Zinsen rechtzeitig eingehen und sofort wieder verwendet werden. In der Praxis ist dies aber nicht ausführbar; vielmehr liegt immer ein bald kleinerer, bald größerer Teil des Vermögens ungenutzt. Den mittleren Betrag dieser Geldsumme könnte man der Kürze halber Betriebsfonds nennen, obwohl diese Bezeichnung genau genommen nur auf den Teil des baren Geldwerts passt, der bereitgehalten werden muss, damit die Kasse ihren eigenen Zahlungsverpflichtungen pünktlich nachkommen kann. Dazu muss aber auch das Geld gerechnet werden, das zeitweise ungenutzt liegt, wenn sich nicht sofort eine Gelegenheit zu sicherer und vorteilhafter Anlage bietet, sowie die ausstehenden Rückstände. Wie viel dies alles im tatsächlichen Durchschnitt ausmacht, lässt sich den Jahresrechnungen nur unvollkommen entnehmen, da diese nur angeben, \textit{was} im Laufe des Jahres eingenommen und ausgegeben wurde, aber nicht an welchem Datum (dass dies \textit{zum Teil} aus den \textit{Belegen}, und auch aus diesen nicht ohne Ungewissheit, ergänzt werden \textit{könnte}, kommt hier nicht in Betracht). Ich habe jedoch versucht, diesen Betrag aus den Rechnungsabschlüssen der letzten 11 Jahre\footnote{Früher stellten die Rechnungen den Vermögensstand überhaupt nicht auf.} so gut wie möglich abzuleiten, und danach 2636 Taler als mittleren Betrag des nicht zinstragenden Vermögensteils gefunden.

\Needspace{10\baselineskip}
Ich lasse nun die Zusammenfassung dieser verschiedenen Posten folgen:
\SourceLeaf{162}
\begin{center}
\fontsize{8}{9.6}\selectfont\setlength{\tabcolsep}{3pt}
\begin{tabular}{l r|r}
&\(3\tfrac{1}{2}\) Prozent&4 Prozent\\
\shortstack[l]{Verpflichtungen gegenüber Witwen, jetzigen\\und künftigen Teilnehmern}&150210 Thl.&130877 Thl.\\
\shortstack[l]{Fonds zur Bestreitung der Bau-, Prozess-\\und Rechnungskosten . .}&5886 ,, &5150 ,, \\
Unverzinslicher Fonds . . . . . . . . . . . . . . . . . . . . . . . . . . . . . .&2636 ,, &2636 ,, \\\cline{2-3}
\multicolumn{1}{r}{Gesamtsumme . . . . .}&158732 Thl.&138663 Thl.
\end{tabular}
\end{center}

\noindent\hspace*{\parindent}Dem ist nun der Kapitalbetrag der Einnahmequellen der Witwenkasse gegenüberzustellen. Da die Beiträge der Mitglieder beim ersten obigen Ansatz bereits abgezogen waren, sind hier nur noch das Geldvermögen und die Apothekenpacht zu veranschlagen.

Das Vermögen ist im letzten Rechnungsabschluss, also für 1845 Juli 1, mit 116369 Thl. 17 Ggr. 4 Pf. ausgewiesen. Um es jedoch auf den 1. Oktober entsprechend der oben S. [149] angeführten Rechnungsgrundlage umzurechnen, muss der zu Michaelis 1845 fällig gewordene halbjährliche Betrag der Witwenpensionen von 2350 Thl. abgezogen werden. Hinzuzufügen sind dagegen die Beiträge der Mitglieder für das Jahr 1844—1845, nämlich volle Beiträge von 480 Thl. und Teilzahlungen von 18 Thl. 17 Ggr. 4 Pf., ferner die zu Michaelis 1845 fällig gewordene halbjährliche Apothekenpacht von 500 Thl. Um nichts zu übergehen, müssten auch noch die während der drei Monate vom 1. Juli bis zum 1. Oktober eingegangenen Zinsen hinzugerechnet werden, deren Betrag mir unbekannt ist. Es wird aber wohl nicht viel fehlen, wenn ich dafür den vierten Teil der Zinseinnahmen des letzten Jahres nach Abzug der Einziehungskosten mit 1163 Talern in Rechnung stelle. Danach setze ich das Vermögen der Kasse am 1. Oktober 1845 unter Weglassung der Bruchteile mit 116171 Talern an.

Die Apothekenpacht in ihrer jetzigen Höhe von 1000 Thl. entspricht einem Kapitalvermögen von 28571 Thl. oder 25000 Thl., je nach der Höhe des vorausgesetzten Zinsfußes. Das effektive Vermögen der Kasse beträgt folglich:
\begin{center}
144742 Thl. oder 141171 Thl., je nachdem man \(3\tfrac{1}{2}\) oder 4 Prozent annimmt.
\end{center}
\noindent\hspace*{\parindent}Daraus ergibt sich schließlich die \textit{Bilanz} der Kasse
\begin{center}
\begin{tabular}{l}
als ein \textit{Defizit} von 13990 Thl. für Zinsfuß \(3\tfrac{1}{2}\) Prozent\\
als ein \textit{Überschuss} von 2508 Thl. für Zinsfuß 4 Prozent
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}Dass der unter der zweiten Voraussetzung entstehende Überschuss bei Weitem kleiner ist als die bei den einzelnen Bestandteilen der Rechnung verbleibenden Unsicherheiten, braucht wohl kaum bemerkt zu werden: Ein einziger Todesfall kann die ganze Bilanz leicht auf einmal um 3000—3500 Rthl. zum Nachteil der Kasse verändern. Außerdem darf aber auch nicht übersehen werden, dass ich für mögliche Verluste durch Zahlungsunfähigkeit der Schuldner überhaupt nichts angesetzt habe: Ich habe dies unterlassen, weil jede Schätzung im Voraus äußerst unsicher bleiben muss. Es wäre interessant, alle seit der Gründung eingetretenen Verluste zusammenzustellen; bei der Form der Jahresrechnungen, zumal in früheren Zeiten, wäre dies aber nicht ohne einen sehr großen Zeitaufwand ausführbar. Ich selbst habe mich, um doch einigermaßen eine Vorstellung davon zu erhalten, mit einer Zusammenstellung der letzten 14 Jahre begnügen müssen. Sie hat (falls ich nichts übersehen habe) einen Gesamtverlust von 1729 Thl. 14 Ggr. 1 Pf., also einen durchschnittlichen jährlichen Verlust \(=123\) Thl. 13 Ggr. ergeben. Kapitalisiert beträgt dies je nach dem Zinsfuß 3530 Thl. oder 3088 Thl. Dürfte man diesen Durchschnitt als maßgebend betrachten, so würde sich die \textit{Bilanz} für \textit{beide} Zinsfüße als ein \textit{Defizit} ergeben, nämlich
\begin{center}
\begin{tabular}{l}
von 17520 Thl. bei dem Zinsfuß von \(3\tfrac{1}{2}\) Prozent\\
von\phantom{ 17} 580 Thl. bei dem Zinsfuß von 4 Prozent.
\end{tabular}
\end{center}
\noindent Göttingen 1845 November 2.\hfill C. F. \textsc{Gauss}.

\clearpage
\par\bigskip\SourceLeaf{163}
\Needspace{8\baselineskip}\pdfbookmark[1]{III. Kommissionsbericht}{de-witwen-III}
\begin{center}
[III.]\par\medskip
[\textit{Kommissionsbericht.}]
\end{center}
\noindent\hspace*{\parindent}Die für die Angelegenheit der Witwenkasse ernannte Kommission beehrt sich, hiermit das Ergebnis ihrer Beratung vorzulegen.

Zuerst stellte sich die Frage, welcher Zinssatz den zu treffenden Maßnahmen zugrunde gelegt werden soll.

Zwar ist das Kapital der Witwenkasse gegenwärtig größtenteils noch zu einem höheren Zinssatz als \(3\tfrac{1}{2}\) Prozent angelegt; bei angemessener Würdigung der Verhältnisse muss der durchschnittliche Zinssatz jedoch auf jeden Fall als unter 4 Prozent liegend betrachtet werden. In Anbetracht der folgenden Gründe:

1) dass der Zinssatz in allen Ländern Europas trotz einzelner Schwankungen ganz unverkennbar die Tendenz zeigt, weiter zu sinken\footnote{Einer der aufgeklärtesten Staatsmänner, namentlich in Finanzfragen, der großherzoglich badische Minister \textsc{Nebenius}, sagt in seinem bekannten Werk Über die Herabsetzung der Zinsen der öffentlichen Schulden, S. 129: ‘Das allmähliche weitere Sinken des Zinssatzes, das bei länger anhaltendem Frieden nicht ausbleiben kann, wird zuletzt überall, hier etwas früher, dort etwas später, die Senkung auf drei Prozent herbeiführen oder sie wenigstens als eine Maßnahme erscheinen lassen, die nur vom Entschluss der Regierung abhängt’; und an anderer Stelle, S. 21: ‘Auf eine Zeit größerer Betriebsamkeit bei produktiven Unternehmungen, die das Sinken des Zinssatzes eine Zeit lang aufhält, folgt umso gewisser ein rasches Sinken des Zinssatzes.’};

2) dass jede wesentlich vom Zinssatz abhängige Anstalt, wenn sie nicht als gänzlich unsicher gelten soll, auf einem etwas niedrigeren als dem augenblicklich bestehenden Zinssatz beruhen muss;

3) dass uns auch die Regelungen von 1794 insofern mit gutem Beispiel vorangegangen sind, als damals wenigstens die Absicht bestand, die Kasse für einen Zinssatz von 3 Prozent abzusichern;

\noindent hält es die Kommission nicht für zulässig, einen höheren Zinssatz als \(3\tfrac{1}{2}\) Prozent zugrunde zu legen. Deshalb hält sie es für unumgänglich notwendig, sich die Deckung des bei diesem Zinssatz entstehenden Defizits von 17520 Talern zum Ziel zu setzen.

Glaubte man, die bei den bisherigen Einrichtungen gegenwärtig noch entstehenden jährlichen Überschüsse {\GaussNewcommand{\thefootnote}{**)}\footnote{Die Jahresrechnung 1844—1845 ergibt keinen Überschuss; denn
\par\noindent für 1844 Juli 1 war das Geldvermögen mit 116375 Thl. 14 Ggr. 6 Pf. ausgewiesen,
\par\noindent für 1845 Juli 1 dagegen nur mit . . . . . . . . . . . . . . . . . 116369 ,, 17 ,, 4 ,,
\par\noindent Da es im laufenden Jahr jedoch drei Witwen weniger gibt, ist in diesem Jahr wieder mit einem Überschuss zu rechnen, der wahrscheinlich auch noch einige Zeit anhalten wird.}} seien schon an sich Schritte zur Deckung des Defizits, und dieses werde getilgt sein, sobald sich das jetzige Vermögen um 17520 Taler vergrößert habe, so würde eine solche Meinung nur auf einer Begriffsverwirrung und einem gänzlichen Verkennen der Bedeutung des Defizits beruhen. Im Ergebnis der Rechnung, mit der die Größe des Defizits ermittelt wurde, sind die gegenwärtig noch entstehenden jährlichen Ersparnisse dem Sinn dieser Rechnung nach bereits vollständig mitberücksichtigt. Diese als Schritte zur Deckung anzusehen, wäre dasselbe, als würde man sie zweimal in Rechnung stellen {\GaussNewcommand{\thefootnote}{***)}\footnote{Da dem Vernehmen nach hier und da ähnliche Ansichten geäußert worden sind, dieser Bericht aber nicht der Ort zu ihrer Widerlegung wäre, ist der Anlage noch eine nähere Beleuchtung des Gegenstandes beigefügt worden. Für alle, die die Denkschrift schon mit der nötigen Aufmerksamkeit gelesen und erwogen haben, wird sie allerdings ganz überflüssig sein.}}. Die Genossenschaft möge sich also keine Illusion über die Wahrheit
\SourceLeaf{164}
machen: Die Deckung des Defizits kann und muss einzig und allein durch zweckmäßige Änderungen der bisherigen Einrichtungen bewirkt werden.

Es versteht sich von selbst, dass schwache Mittel auch nur schwache Wirkungen hervorbringen können. Dazu würde gehören, die bisher freiwillige Teilnahme für alle künftig ernannten Professoren verpflichtend zu machen und die Freiheit aufzuheben, jederzeit wieder auszutreten. Dass eine solche Maßnahme nur eine sehr geringe Wirkung haben könnte, zeigt der Umstand, dass nach einem Durchschnitt über 50 Jahre die mittlere Anzahl der nicht beitragenden, obwohl zur Teilnahme berechtigten Professoren nur \(=4{,}4\) betrug. Die dadurch der Kasse bei bisheriger Beitragshöhe jährlich entgehende Einnahme betrug also \(=44\) Taler. Dies entspricht somit je nach dem Zinssatz einem dauernden Kapital von 1100 oder 1257 Rthl. Dies wird jedoch, wenn auch nicht ganz, so doch größtenteils durch die Strafgelder aufgewogen, die nach der bestehenden, sehr zweckmäßigen Einrichtung bei verspätetem Beitritt zu entrichten sind. Sie waren zum Teil sehr beträchtlich, wie die folgenden Beispiele zeigen. Doppelte Nachzahlungen haben geleistet:
\begin{center}
L. für 12 Jahre,\quad R. für 13 Jahre,\quad L. für 19 Jahre,\quad S. für 25 Jahre,\quad \mbox{C. für 30 Jahre.}
\end{center}
\noindent\hspace*{\parindent}Die Kommission ist daher der Meinung, dass ein so geringer und zweifelhafter Vorteil, wie er für die Kasse aus der Umwandlung des Instituts in eine Zwangsanstalt entstehen könnte, gegenüber der Zerstörung des bisherigen liberalen Charakters dieser Stiftung nicht ins Gewicht fallen darf.

Ein paar andere Mittel von ebenfalls nur schwacher oder unsicherer Wirkung werden am Schluss dieses Berichts erwähnt werden.

Als tatsächlich wirksame Mittel können demnach nur die folgenden betrachtet werden:

1) Erhöhung der Beiträge.

2) Herabsetzung der Pensionen.

3) Verbindung beider Mittel.

\Needspace{10\baselineskip}
Die in der Denkschrift aufgestellte Bilanzrechnung ermöglicht es, genau anzugeben, in welchem Maß diese Mittel angewandt werden müssen, wenn der Zweck erreicht, das heißt die Bilanz um 17520 Rthl. verbessert werden soll. Einzelheiten dazu wären hier nicht am Platz; das Endergebnis ist aber:

1) Soll das Defizit allein durch höhere Beiträge gedeckt werden, so müssen diese allgemein, das heißt für \textit{alle} jetzigen und künftigen Mitglieder, auf \(4\tfrac{1}{4}\) Louis d'or erhöht werden.

2) Soll die Herabsetzung der Pensionen allein die Deckung bewirken, so müssen diese auf 223 Rthl. verringert werden (wobei die Pension der Professorenwitwe G. bei 200 Rthl. bliebe).

3) Bei einer Verteilung der Last auf Beitragende und Pensionierte käme es darauf an, welches Teilungsverhältnis man wählte: Sollten zum Beispiel Erstere \(\tfrac{2}{3}\) und Letztere \(\tfrac{1}{3}\) übernehmen, so müssten die Beiträge \(3\tfrac{1}{2}\) Louis d'or und die Pensionen 241 Rthl. betragen. Sollen die Beiträge nur auf 3 Louis d'or erhöht werden, so können, wenn das Defizit wirklich gedeckt sein soll, nur 235 Rthl. Pension gezahlt werden.

Bei allen diesen Rechnungen ist vorausgesetzt, dass die gewählten Änderungen von Michaelis 1845 an wirksam werden und dass im zweiten oder dritten Fall die Pensionskürzungen sämtliche Witwen, die gegenwärtigen wie die künftigen, treffen. Sollten ohne jede Beitragserhöhung und ohne Pensionskürzung für die gegenwärtigen Witwen die künftigen Witwen allein die Last tragen, so könnte diesen nur eine Pension von \(213\tfrac{1}{4}\) Rthl. gewährt werden.

\par\SourceLeaf{165}
Sollen die Änderungen für jetzt aber auf das äußerste zulässige Minimum beschränkt bleiben, so ist die Kommission der Meinung, dass dies auf möglichst schonende Weise durch den folgenden Plan geschehen kann, den sie deshalb unter dieser Bedingung zur Annahme empfiehlt.

I.\quad Die jährlichen Beiträge werden auf 3 Louis d'or erhöht.

II.\quad Die Pensionen bleiben für jetzt bei 250 Rthl., solange die Zahl der Witwen\footnote{Der Kürze wegen werden hier immer nur Witwen genannt; es versteht sich aber von selbst, dass stets eine Waisenpension wie eine Witwenpension gezählt werden muss.} ohne die Professorenwitwe G. nicht über 18 hinausgeht; dies ist die gegenwärtige Anzahl. Andernfalls wird die Pension so festgesetzt, dass zum festen Teil von 200 Rthl. noch die Dividende hinzukommt, die auf jede einzelne Witwe entfällt, wenn man 900 Rthl. (als 18 mal 50 Rthl.) gleichmäßig unter die vorhandenen Witwen verteilt. Bei der höchsten bisher vorgekommenen Witwenzahl, nämlich 21 (ohne die Professorenwitwe G.), würde die Pension also noch 242 Rthl. 20 Ggr. 7 Pf. Gold betragen.

Man erkennt leicht, dass das Defizit bei dieser Einrichtung noch nicht vollständig gedeckt ist: Tatsächlich ergibt die Rechnung, dass, wenn der Beginn der Wirksamkeit vom 1. Oktober 1845 an vorausgesetzt wird, noch 2963 Rthl. ungedeckt bleiben. Beginnt der erhöhte Beitrag später, bleibt also verhältnismäßig mehr ungedeckt. Wenn jedoch der gegenwärtig noch bestehende höhere Zinsertrag vorerst ohne erhebliche Schmälerung anhält und sonst keine bedeutenden Verluste eintreten, könnte man hoffen, dass jener Defizitrest nach einer mäßigen Anzahl von Jahren von selbst gedeckt sein wird. Nimmt die Gesellschaft diesen Plan an, darf sie sich jedoch nicht verhehlen, dass die Witwenkasse bei einer so knappen Bemessung der Mittel im Verhältnis zu den Verpflichtungen einem schwer beladenen Schiff gleicht, das in seichtem Fahrwasser fährt und seine Sicherheit nur im fortwährenden wachsamen Loten findet.

Die Kommission hält es daher für unumgänglich notwendig, dass mit der obigen Regelung noch verbunden wird

III.\quad eine sorgfältige neue Bilanzrechnung, die in angemessenen Zeitabständen (etwa alle 10 oder 5 Jahre) zu wiederholen ist, und dass je nach ihren Ergebnissen gegebenenfalls weitere Abhilfe vorbehalten bleibt. Als notwendige vorbereitende Maßnahme wäre von jetzt an eine genaue Buchführung über die für die Witwenkasse maßgeblichen persönlichen Verhältnisse aller Beteiligten einzuführen, wie bereits an mehreren Stellen der Denkschrift angedeutet.

Die Kommission hält es nicht für nötig, die Vorteile dieser Regelung hier ausführlich darzulegen, und macht nur auf Folgendes aufmerksam. Zeigt sich nach der ersten oder zweiten Revision, dass sich die Bilanz nicht nur verbessert, sondern viel stärker verbessert hat, als man hoffen konnte, so wird man die Pensionen weiter von 250 Rthl. auf 260 Rthl. erhöhen dürfen, falls die Witwenzahl unter 18 liegt, oder bei hoher Witwenzahl die gesamte Zusatzdividende von 900 Rthl. auf 1080 Rthl. (das heißt 18 mal 60 Rthl.). Zeigt sich bei der Revision dagegen eine Verschlechterung der Bilanz, wird man sich einige weitere Anstrengung gefallen lassen müssen, sich aber zugleich umso mehr dazu beglückwünschen, 1846 nicht die Hände in den Schoß gelegt zu haben. In beiden Fällen wird man aber die weiteren Maßnahmen im Bewusstsein ihrer Sicherheit oder ihrer Notwendigkeit treffen können.

Dass mit Annahme dieser Regelung der Anfang des §. 10 des Regulativs von selbst entfällt, der in seiner unklaren Fassung als eine Hauptquelle des jetzigen Übels betrachtet werden muss, braucht nicht eigens erwähnt zu werden.

Bei der Anwendung der in diesem Plan enthaltenen Regelung darf die Witwenkasse keinen
\SourceLeaf{166}
Unterschied zwischen den jetzigen Witwen und den künftig hinzukommenden machen; denn nur unter der Voraussetzung einer völlig gleichen Behandlung ist es möglich geworden, das Defizit auf den mäßigen Rest von 2963 Rthl. zu senken. Außerdem würden sich die neuen Witwen benachteiligt fühlen, wenn den früheren eine besondere Bevorzugung \textit{aus der Kasse} gewährt würde. Denn die Möglichkeit, bei so milden Änderungen der Pensionen zu bleiben, beruht allein auf der Beitragserhöhung, an der die Ehemänner der neuen Witwen teilgenommen haben werden, die der früheren aber nicht. Da es andererseits jedoch wünschenswert erscheint, jeder Unzufriedenheit der gegenwärtigen Witwen vorzubeugen, auch wenn sie nicht im Recht begründet wäre, schlägt die Kommission vor,
\begin{quote}
dass die Universität an das h. Kuratorium die Bitte richtet, den gegenwärtigen Witwen, soweit sie dann noch am Leben sind, für die Zeit, in der die Pension infolge der obigen Regelung unter 250 Rthl. sinkt, den an 250 Rthl. fehlenden Betrag aus der Universitätskasse ergänzen zu lassen.
\end{quote}
\noindent\hspace*{\parindent}Eine solche Bitte ließe sich mit naheliegenden Gründen unterstützen. Auch ist leicht zu erkennen, dass eine solche Beihilfe der Universitätskasse keine große Last auferlegen könnte. Es wäre sogar nicht unmöglich, dass der Fall einer Beihilfe \textit{niemals} einträte. Sollte sie aber schon bald erforderlich werden, weil eine neue Witwe hinzukommt, bevor eine der bisherigen ausgeschieden ist, so wird der Zuschuss für jede einzelne Witwe voraussichtlich doch für geraume Zeit nur wenige Taler betragen können. In späterer Zukunft, zum Beispiel nach 30 Jahren, könnte, wenn wir beispielhaft einen der äußersten Fälle annehmen, dass nämlich bis dahin überhaupt keine Pensionserhöhung zulässig geworden und die Zahl der Witwen auf 30 gestiegen wäre, der Zuschuss für eine Witwe 20 Rthl. betragen. Dann werden aber wahrscheinlich nur noch wenige der jetzigen Witwen am Leben sein.

Die Kommission glaubt, hier noch ein paar andere Einrichtungen erwähnen zu müssen, die als Mittel zur Verbesserung der Bilanz zur Sprache gekommen sind, ohne jedoch einen Antrag darauf richten zu wollen.

Zunächst ist die Frage aufgekommen, ob eine gewisse Verbesserung der Bilanz dadurch erreicht werden könnte, dass den künftig eintretenden außerordentlichen Professoren nur der Anspruch auf eine geringere Witwenpension eingeräumt würde. Sie würden damit eine zweite Klasse von Beteiligten bilden, aus der sie bei ihrer Beförderung auf eine ordentliche Professur von selbst in die erste aufrücken. Die Beiträge der Mitglieder zweiter Klasse sollten dagegen bei ihrer bisherigen Höhe von 2 Louis d'or bleiben. Den jetzigen außerordentlichen Professoren sollte die Wahl gelassen werden, ob sie in der ersten Klasse bleiben oder in die zweite übertreten wollten, jedoch so, dass im letzteren Fall ein Rücktritt in die erste Klasse nicht zulässig wäre, solange sie außerordentliche Professoren blieben.

Zur richtigen Würdigung dieses Gedankens ist zunächst sorgfältig zu bedenken, dass in dem oben S. [160] aufgestellten Hauptplan die Verringerung des Defizits von 17520 Rthl. auf 2963 Rthl. wesentlich davon abhängt, dass die Beiträge \textit{aller} Mitglieder, der jetzigen wie der künftigen, von 2 auf 3 Louis d'or erhöht werden. Dieser Hauptplan kann somit überhaupt nicht bestehen, wenn diese Voraussetzung eine wesentliche Einbuße erleidet, ohne dass dafür anderswo ein vollständiger und sicherer Ersatz eintritt. Damit ist eine Art, die Pension der zweiten Klasse niedriger festzusetzen, die sich sonst durch ihre Einfachheit empfehlen würde, von selbst als unzulässig ausgeschlossen: nämlich den Witwen zweiter Klasse nur den festen Teil der Pension, also 200 Rthl., zu gewähren oder sie völlig der Professorenwitwe G. gleichzustellen. Tatsächlich ist nämlich leicht zu erkennen, dass dadurch sehr wahrscheinlich \textit{die Kasse} überhaupt keinen Ersatz für jene Einbuße an Beiträgen erhalten würde. Nur die Witwen erster Klasse würden etwas besser gestellt, da die Zusatzdividende unter eine geringere Anzahl von Beteiligten verteilt würde.

\SourceLeaf{167}
Eher könnte es als zulässig erscheinen, für die Witwen zweiter Klasse neben der gleichmäßigen Beteiligung an der Zusatzdividende den festen Teil der Pension niedriger als 200 Rthl., zum Beispiel auf 150 Rthl., festzusetzen. Bedenkt man jedoch,

dass die Einbuße an Beiträgen sofort beginnt, sobald die zweite Klasse gebildet ist, und dann mit jeder Ernennung weiterer außerordentlicher Professoren fortwährend zunimmt;

dass sich jetzt unter den 51 Mitgliedern der Witwenkasse 20 außerordentliche Professoren befinden und folglich, wenn auch künftig ein ähnliches Verhältnis bestehen bleibt, von der im Hauptplan vorausgesetzten Beitragserhöhung ein Teil ausbleibt, der nach und nach bis auf \(\tfrac{2}{5}\) anwächst; während dagegen

der Ersatz durch die künftig anfallenden niedrigeren Pensionen aller Wahrscheinlichkeit nach erst nach langer Zeit beginnen und bei der sehr geringen Sterblichkeit in dem Alter, in dem die Mehrzahl der außerordentlichen Professoren gewöhnlich steht, durchschnittlich auch selten sein wird,

so bleibt es sehr fraglich, ob die Festsetzung des festen Pensionsteils auf 150 Rthl. für die zweite Klasse ausreichen würde, der Kasse auch nur den vollen Ersatz für den Verlust durch die niedrigeren Beiträge zu gewähren. Noch viel weniger dürfte man aber annehmen, eine solche Maßnahme gereiche der Kasse entschieden zum \textit{Vorteil}. [Dazu wäre man nur berechtigt, wenn man entweder die Beiträge in der zweiten Klasse ebenso hoch wie in der ersten beließe oder die Pension noch erheblich unter 150 Rthl. senkte. Beides würde jedoch so sehr als Härte erscheinen, dass sich die Kommission nicht dafür aussprechen kann.]

Eine andere Maßnahme, durch die der Kasse bisweilen ein gewisser Vorteil entstehen könnte, wäre die Aufhebung der Bestimmung im 10. Artikel des Regulativs, nach der die Witwenpension bei einer Wiederverheiratung der Witwe vollständig erlischt. Der Zweck dieser Vorschrift kann nur gewesen sein, der Kasse einen Gewinn zu verschaffen, weil man annahm, solche Fälle würden öfter vorkommen. Dieser Zweck wird aber so gut wie ganz verfehlt, da Wiederverheiratungen der Witwen unter diesen Umständen erfahrungsgemäß fast unerhört sind. (Schon in der Denkschrift ist bemerkt worden, dass in mehr als 100 Jahren nur ein solcher Fall vorgekommen ist.) Zweifellos zweckmäßiger ist die bei anderen Witwenkassen bestehende Einrichtung, dass die Witwenpension während einer zweiten Ehe nur ruht, aber wieder auflebt, wenn die Wiederverheiratete zum zweiten Mal Witwe wird. Man vergleiche die Statuten der Hof- und Civil-Diener Witwenkasse §. 25, der Prediger-Witwenkasse §. 24 und der Schullehrer-Witwenkasse §. 22. Der Fall, dass der zweite Ehemann wieder ein hiesiger Professor ist, müsste wohl ausgenommen werden, da es unzulässig scheint, einer Witwe (oder einer Familie) aus unserer Witwenkasse zwei Pensionen zu gewähren. Dagegen dürfte es ratsam sein, auf weitere Beschränkungen des Wiederauflebens zu verzichten und namentlich die volle Professorenwitwenpension auch dann wieder zu gewähren, wenn die Witwe durch ihre zweite Heirat, etwa mit einem Prediger oder anderen Staatsbediensteten, eine Pension aus einer \textit{anderen} öffentlichen Kasse erhielte. Man muss nämlich bedenken, dass von einer Änderung des bisherigen Zustands nur insoweit eine Wirkung erwartet werden kann, als die Änderung nicht durch Ausnahmebestimmungen wieder aufgehoben wird. Dass bei Kindern unter 20 Jahren aus der ersten Ehe die Waisenpension auch während der zweiten Ehe im bisherigen Umfang fortdauern müsste, versteht sich im Übrigen von selbst.

\Needspace{5\baselineskip}
\pdfbookmark[2]{Anmerkung zum Kommissionsbericht.}{de-witwen-iii-note}
\begin{center}\textit{Anmerkung zum Kommissionsbericht.}\end{center}
\noindent\hspace*{\parindent}Werden die Ausdrücke Bilanz und Defizit im Zusammenhang mit dem Finanzhaushalt eines Staates gebraucht, so versteht man unter Ersterer den Vergleich der Ausgaben und Einnahmen, wie sie für ein Jahr oder für eine kleine Anzahl von Jahren, die eine Finanzperiode bilden, nach voraussichtlicher Veran%
\SourceLeaf{168}schlagung erwartet werden. Unter Defizit versteht man den Unterschied, wenn sich für die Ausgaben eine größere Summe als für die Einnahmen ergibt. In einem solchen Zusammenhang sind Überschüsse und Defizit einander unmittelbar entgegengesetzt, und das eine schließt das andere von selbst aus.

Von einer solchen Rechnung unterscheidet sich die für die Witwenkasse in der zweiten Abteilung der Denkschrift durchgeführte Rechnung in zwei wesentlichen Punkten.

1) Letztere vergleicht nicht Ausgaben und Einnahmen für ein Jahr oder für einige Jahre, sondern umfasst beide für die ganze unbegrenzte Zukunft, soweit und so genau, wie es möglich ist, diese im Voraus zu veranschlagen.

2) Sie summiert nicht die Geldbeträge selbst in der Höhe, in der sie ausgegeben oder eingenommen werden (was wegen der Unbegrenztheit auch sinnlos wäre), sondern ihre Werte, die nach einem bestimmten Zinssatz auf den Anfangszeitpunkt abgezinst oder zurückgeführt sind. In diesem Sinn lässt sich auch eine unbegrenzt fortlaufende Reihe von Ausgaben oder Einnahmen zu einem bestimmten endlichen Ergebnis summieren. Diese Möglichkeit leuchtet leicht ein, wenn man bedenkt, dass eine Geldsumme durch Abzinsung über einen sehr langen Zeitraum ganz außerordentlich zusammenschrumpft: Eine nach 422 Jahren zu leistende Zahlung von 7000 Rthl. hat beispielsweise bei einem Zinssatz von \(3\tfrac{1}{2}\) Prozent jetzt nur den Wert von \textit{einem Pfennig}. Noch leichter gelangt man zum selben Ergebnis, wenn man bedenkt, dass der jetzige Geldwert einer jährlich ohne Ende in gleicher Höhe zu leistenden Zahlung nichts anderes ist als die Kapitalsumme, die bei dem gewählten Zinssatz jährlich einen ebenso großen Zins abwirft.

Nun ist zwar schon von selbst klar: Wenn nach den tatsächlichen Grundlagen einer solchen Rechnung die Ausgaben später größer sein werden als jetzt, die neben den Kapitalzinsen noch bestehenden Einnahmen in der Rechnung dagegen nicht als steigend angenommen werden dürfen, dann ergibt die Rechnung ein Defizit, falls jetzt die Einnahmen gegenüber den Ausgaben keinen Überschuss ergeben. Umgekehrt lässt sich aber nicht ohne Weiteres behaupten, dass in der Gesamtrechnung \textit{kein} Defizit bestehen werde, wenn jetzt die Einnahmen gegenüber den Ausgaben Überschüsse ergeben. Dazu sind nämlich nicht nur Überschüsse überhaupt, sondern Überschüsse von hinreichender Größe erforderlich. Hat eine richtige Gesamtbilanzrechnung als Endergebnis ein Defizit ergeben, so steht damit fest, dass die jetzigen jährlichen Überschüsse zu klein sind, um die künftig bevorstehenden Ausfälle zu decken. Die richtige Rechnung hat die gegenwärtigen zeitweiligen Überschüsse schon als Bestandteile der Bilanz mitberücksichtigt; sie dürfen der Anstalt nicht \textit{zweimal} als Einnahme angerechnet werden.

Ebenso falsch wie die Einbildung, dass jetzige zeitweilige Überschüsse ein jetzt bestehendes Defizit vermindern werden, ist die Vorstellung, dieses Defizit sei getilgt, sobald das Vermögen um den Betrag des Defizits gewachsen ist. Ein solcher Schluss ist nur in dem einzigen Fall zulässig, dass die Vermögensvermehrung \textit{sofort} erfolgt, und zwar durch \textit{fremde} Zuflüsse, die nicht schon in der Bilanz enthalten sind. Angenommen zum Beispiel, das Vermögen der Witwenkasse habe sich nach 20 Jahren (etwa teilweise durch neue Zuflüsse, die aber nicht fortdauernder Art wären) um 17520 Rthl. vermehrt: Dann wird das Defizit auch dann dennoch nicht beseitigt sein, sondern möglicherweise sogar größer sein als jetzt. Die Bilanz am 1. Oktober 1865 wird sich nämlich aus dem Vergleich des dann vorhandenen Kassenvermögens mit dem auf \textit{diesen} Zeitpunkt abgezinsten Betrag aller von da an bevorstehenden Ausgaben ergeben. Dieser Betrag wird viel größer sein als der entsprechende Betrag für den 1. Oktober 1845, und zwar aus dem einfachen Grund, dass 1865 die Zeit der viel höheren jährlichen Ausgaben um so viel näher gerückt sein wird. Ja, höchstwahrscheinlich werden diese dann bereits in beträchtlichem Umfang eingetreten sein.

\clearpage
\SourceLeaf{169}
\Needspace{9\baselineskip}
\pdfbookmark[1]{[IV.] Bilanz zwischen den Verpflichtungen und den Mitteln der Professorenwitwenkasse zu Göttingen.}{de-witwen-iv}
\begin{center}
[IV.]\par\medskip
\textit{Bilanz zwischen den Verpflichtungen und den Mitteln der Professorenwitwenkasse zu Göttingen.}
\end{center}
\noindent\hspace*{\parindent}Auf den Wunsch hin, den mir die Universitätskirchendeputation vor einigen Monaten mitgeteilt hat, habe ich die Bilanz der Professorenwitwenkasse neu berechnet und diese Arbeit jetzt abgeschlossen. Ich werde meinen Bericht so aufbauen, dass ich zuerst die nötigen allgemeinen Erläuterungen vorausschicke, dann die Bilanzrechnung selbst in knapper, leicht übersichtlicher Form aufstelle, anschließend die einzelnen Rechnungsposten näher erläutere und zuletzt die Vorschläge für die unmittelbar bevorstehende Periode anschließe.
\begin{center}\rule{.26\textwidth}{.3pt}\end{center}
\noindent\hspace*{\parindent}Die Aufstellung der Bilanz für eine Anstalt wie unsere Witwenkasse muss sich offensichtlich auf einen bestimmten \textit{Zeitpunkt} beziehen. Dass ich dafür diesmal den 1. Oktober 1851 gewählt habe, wird keiner ausführlichen Rechtfertigung bedürfen. Die erste Bilanzrechnung war auf den 1. Oktober 1845 bezogen. Aus naheliegenden Gründen muss der Abstand zwischen zwei aufeinanderfolgenden Prüfungen eine volle Anzahl von Jahren umfassen, damit das Ergebnis deutlicher hervortritt. Sollte sich infolge der neuen Prüfung schließlich eine Änderung der bisherigen Vereinbarungen als angemessen erweisen, wird man den Beschluss offensichtlich viel lieber auf den neuesten Zustand als auf den vor einem Jahr bestehenden stützen wollen. Die jetzigen Statuten schreiben zwar alle fünf Jahre eine neue Revision vor; der Zeitpunkt, zu dem mich die Aufforderung erreichte, ließ aber keine andere Wahl mehr zu. Durch diese Verlängerung des fünfjährigen Zeitraums auf einen sechsjährigen ist außerdem nicht nur nichts verloren, sondern vielmehr eine noch etwas deutlichere Ausprägung der Zustandsänderung gewonnen worden.

Das Wesen der gesamten Bilanzrechnung, sowohl der jetzigen als auch der von 1845, besteht darin, dass einerseits die Verpflichtungen der Anstalt und andererseits ihre Mittel auf den gleichwertigen Kapitalwert zurückgeführt werden, und zwar für alle Zukunft, nicht für das nächste Jahr oder einige Jahre. Nur so lässt sich einer Anstalt, die nur zum kleinsten Teil auf Beiträgen und größtenteils auf ihrem Vermögensbesitz beruht und deren Teilnehmerzahl in den letzten Jahrzehnten so stark gewachsen ist, die Tragfähigkeit für alle Zukunft sichern.

Obwohl diesmal ebenso wie 1845 alle Rechnungen doppelt durchgeführt sind, nämlich nach einem Zinssatz von \(3\tfrac{1}{2}\) und einem von 4 Prozent, habe ich es für hinreichend gehalten, hier nur die Ergebnisse nach Ersterem anzugeben. Ein Teil des Vermögens bringt tatsächlich nur \(3\tfrac{1}{2}\) Prozent; bei einem anderen, jetzt höher verzinsten Teil ist eine Zinssenkung in nicht allzu ferner Zeit nicht unwahrscheinlich. Jedenfalls gebietet die Vorsicht, bei solchen Rechnungen immer einen etwas niedrigeren Zinssatz zugrunde zu legen, als gegenwärtig üblich ist.

Als Sterblichkeitstafeln habe ich, soweit die Rechnungen davon abhängen, auch diesmal die von \textsc{Brune} benutzt, die zuverlässigsten, die es überhaupt gibt.

Sämtliche Rechnungselemente, die sich nur aus den Erfahrungen bei der Witwenkasse selbst ableiten lassen und deshalb zuverlässiger werden, wenn diese Erfahrungen einen längeren Zeitraum umfassen, habe ich für die jetzige Bilanzrechnung neu bestimmt, indem ich die früheren Erfahrungen mit den neu hinzugekommenen verbunden habe. Bei den einzelnen Positionen wird dies näher angegeben werden.

Schließlich bemerke ich noch, dass bei allen Geldangaben Goldwährung gemeint ist. Die Originalrechnungen sind zwar durchweg auf Bruchteile eines Talers genau geführt, diese Bruchteile sind im vorliegenden Auszug aber weggelassen. Daraus erklären sich einige scheinbare kleine
\SourceLeaf{170}
Abweichungen bei den angegebenen Summen, die hier und da eine oder ein paar Einheiten betragen können.

\Needspace{210pt}
\begin{center}
\textit{Bilanzrechnung der Witwenkasse für den 1. Oktober 1851.}\par\smallskip
\footnotesize\setlength{\tabcolsep}{1pt}
\begin{minipage}[t]{.48\linewidth}
\centering
Verpflichtungen.\par
\begin{tabular}{l r}
&Taler\\
\shortstack[l]{Kapitalwert des festen\\Teils der Pensionen}&\\
\shortstack[l]{1. für die jetzt vorhandenen\\Witwen . .}&28786\\
\shortstack[l]{2. für Witwen und Waisen\\der jetzigen Mitglieder\\. . . . . . . . . . . . . . . . . . .}&58463\\
\shortstack[l]{3. für Witwen und Waisen\\der künftig beitretenden\\Mitglieder . . . . . . . . . . . .}&40712\\
\shortstack[l]{4. Kapitalwert des variablen\\Teils der Pensionen nach\\jetziger Regelung . .}&25715\\
\shortstack[l]{5. Kapitalwert der sonstigen\\Ausgaben . . .}&12907\\\cline{1-2}
\multicolumn{1}{r}{Summe Taler}&166581
\end{tabular}
\end{minipage}\hfill\vrule\hfill
\begin{minipage}[t]{.48\linewidth}
\centering
Mittel.\par
\begin{tabular}{l r}
&Taler\\
Kapitalwert&\\
\shortstack[l]{6. des Ertrags der Apotheke\\. . . . . . . . .}&28571\\
\shortstack[l]{7. der Beiträge der jetzigen\\Mitglieder . . .}&8961\\
\shortstack[l]{8. der Beiträge aller künftig\\eintretenden Mitglieder\\. . . . . . . . . . . . . . . . . . .}&13596\\
\shortstack[l]{9. Geldvermögen der\\Witwenkasse . . . . . .}&122290\\\cline{1-2}
\multicolumn{1}{r}{Summe Taler}&173419
\end{tabular}\par\medskip
Das Ergebnis der Bilanzrechnung ist also ein \textit{Überschuss} von 6837 Talern.
\end{minipage}
\end{center}

\noindent\hspace*{\parindent}Zu den einzelnen Positionen der vorstehenden Bilanzrechnung gebe ich die folgenden näheren Erläuterungen.

Zu (1). Der Kapitalwert des festen Teils der Witwenpensionen für sämtliche 15 jetzt lebenden Witwen (zu 200 Thaler für jede) ist die Summe der jetzigen Kapitalwerte dieser Pensionen, für jede einzelne Witwe nach ihrem Lebensalter berechnet, unter Berücksichtigung möglicher Waisenpensionen, wo jetzt minderjährige Kinder vorhanden sind. Ich führe diese Werte einzeln auf: Die Witwen sind nach der vollständigen Reihenfolge seit der Gründung der Anstalt nummeriert.
\begin{center}
\footnotesize\setlength{\tabcolsep}{3pt}
\begin{tabular}{r|l|r l||r|l|r l||r|l|r l}
31&\textsc{Sch.}&1066&Thaler&55&H.&1834&Thaler&65&H.&2003&Thaler\\
44&F.&1622&&58&G.&2730&&66&H.&1172&\\
50&H.&2849&&59&W.&1862&&68&M.&2923&\\
52&P.&1479&&62&B.&1003&&69&D.&2897&\\
53&M.&1812&&63&G.&1309&&70&L.&2224&
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}Die Zahlen (2) und (7) sind mit folgendem Verfahren ermittelt worden, dessen Begründung in der Denkschrift von 1845 zu finden ist. Unter den 53 Mitgliedern, die gegenwärtig die Genossenschaft bilden, sind derzeit 47 verheiratet. Für jedes von ihnen ist nach dem Alter des Mannes und der Frau der jetzige Kapitalwert sowohl der vom Mann zu leistenden Beiträge (zu 15 Thaler jährlich) als auch des festen Teils der Witwenpension berechnet worden, die der Frau zusteht, falls sie den Mann überlebt (zu 200 Thaler). So verstanden ergibt sich die Summe der Beiträge zu 7947 Thaler, die Summe der Pensionen zu 45364 Thaler. Um die 6 jetzt unverheirateten Mitglieder mit zu berücksichtigen, werden diese Zahlen mit \(\tfrac{53}{47}\) multipliziert, woraus die Beiträge \(=8961\) Thaler und die Pensionen \(=51155\) Thaler hervorgehen: Die erste Zahl ist die obige Position (7). Die zweite ergibt, wegen der Waisenpension um \(\tfrac{1}{7}\) erhöht, 58463 Thaler, die Position (2).

Die Begründung dafür, bei den Waisenpensionen den Bruch \(\tfrac{1}{7}\) anstelle des 1845 verwendeten Bruchs \(\tfrac{1}{6}\) anzunehmen, wird bei der Erläuterung der Positionen (3) und (8) gegeben werden.

Ich führe noch die Ergebnisse der obigen Rechnung für die einzelnen 47 verheirateten Mitglieder auf. Die Nummerierung folgt der Reihenfolge des Eintritts in die Anstalt; die Zahlen der dritten Spalte sind die Beiträge, die der vierten die Pensionen.

\SourceLeaf{171}
\begin{center}
\footnotesize\setlength{\tabcolsep}{2pt}
\begin{tabular}{r|l|r|r||r|l|r|r||r|l|r|r}
135&O.&102 Thl.&1179 Thl.&170&R.&124 Thl.&1261 Thl.&199&F.&167 Thl.&937 Thl.\\
138&C.&82&1402&171&C.&132&955&200&L.&211&748\\
139&U.&137&730&173&F.&168&931&201&W.&194&749\\
140&H.&134&1199&174&H.&163&1354&202&M.&201&991\\
141&L.&113&833&175&R.&195&996&203&B.&167&751\\
147&R.&133&1188&176&L.&190&1122&204&E.&201&697\\
149&G.&127&1439&177&W.&176&936&205&H.&195&790\\
151&O.&173&870&180&T.&177&887&206&H.&188&854\\
153&B.&154&1271&185&W.&198&919&207&W.&200&783\\
155&K.&145&727&186&H.&169&1134&208&E.&175&1278\\
156&v. S.&146&662&187&W.&180&748&209&B.&154&1051\\
160&H.&161&1173&189&H.&172&953&211&S.&195&1164\\
161&B.&156&682&192&R.&188&782&212&T.&181&895\\
164&W.&159&1155&193&G.&206&896&213&W.&200&811\\
167&S.&190&835&195&D.&191&822&214&B.&188&915\\
169&Z.&180&943&196&B.&207&968&&&&
\end{tabular}
\end{center}

\noindent\hspace*{\parindent}Zum Verständnis der Positionen (3) und (8) dient Folgendes. Das älteste der jetzigen Mitglieder trägt die Nummer 135: Die ersten 134 sind sämtlich verstorben oder auf andere Weise ausgeschieden. Für jedes dieser 134 ausgeschiedenen Mitglieder ist berechnet worden: der Betrag der von ihm geleisteten Beiträge und, wo Hinterbliebene Pensionen erhalten haben, der Betrag der Witwenpensionen und der Waisenpensionen. Alle diese Zahlungen sind jedoch nicht mit ihren tatsächlichen Beträgen angesetzt worden, sondern nach den gegenwärtig bestehenden Sätzen, nämlich 15 Thaler als jährlicher Beitrag und 200 Thaler als jetziger Betrag der festen Pension. Außerdem sind sämtliche gezahlten oder empfangenen Gelder durch Diskontierung auf den Zeitpunkt des Eintritts des betreffenden Mitglieds zurückgeführt worden. Hinsichtlich der Änderungen, die an diesen Rechnungen noch bei denjenigen der 134 Mitglieder vorgenommen werden mussten, deren Witwen noch leben, verweise ich auf meine Denkschrift von 1845.

So verstanden beträgt für alle diese 134 Mitglieder
\begin{center}
\begin{tabular}{l r l}
die Summe aller Beiträge . . . . . .&25506&Thaler\\
die Summe aller Witwenpensionen&66771&,,\\
die Summe aller Waisenpensionen&9604&,,
\end{tabular}
\end{center}
\noindent woraus sich folgende Durchschnittswerte ergeben: für die Beiträge 190,35 Thaler, für die Witwenpensionen 498,29 Thaler, für die Waisenpensionen 71,67 Thaler. Im Jahr 1845, als die bis dahin ausgeschiedenen Mitglieder in ununterbrochener Folge nur bis zu Nr. 108 reichten, hatte ich für sie eine ganz ähnliche Rechnung ausgeführt. Für die Durchschnittswerte hatte sie, in dieselbe Form gebracht, ergeben: 193,18 Thaler; 503,08 Thaler; 81,07 Thaler. Man erkennt daraus mit Befriedigung, dass sich die bisherigen Erfahrungen schon sehr gut zur Feststellung von Durchschnittswerten eignen und damit eine wertvolle Grundlage zur Abschätzung des künftigen Bedarfs geben. Nach dem neuen Ergebnis ist das Verhältnis der Waisenpension zur Witwenpension im Durchschnitt sehr nahe \(\tfrac{1}{7}\); dies ist zur Feststellung der Position (2) benutzt worden (man vergleiche den Schluss von S. [165]).

Den allmählichen Leistungen jedes neu eintretenden Mitglieds einerseits und den Pensionsbezügen seiner Hinterbliebenen andererseits sind nach den Durchschnittswerten die Summen 190,35 und 569,96 Thaler gleichwertig, die zum Zeitpunkt des Eintritts einmal in die Kasse eingezahlt beziehungsweise aus ihr ausgezahlt werden. Wenn jedes Jahr ein neues Mitglied einträte, brauchte man sich daher nur diese beiden Zahlungen jedes Jahr wiederholt zu denken und sie dann zu kapitalisieren, das heißt, der Kasse ein für alle Mal die Kapitalsumme 5439 Thaler als Einnahme zuzuweisen und die anderen 16285 Thaler als Ausgabe anzurechnen, um den Verpflichtungen und Berechtigungen aller künftig beitretenden Mitglieder Rechnung zu tragen. Diese Summen müssen aber noch mit derjenigen Zahl multipliziert werden, die die Durch%
\SourceLeaf{172}schnittszahl der jährlich neu beitretenden Mitglieder ausdrückt. In der Denkschrift von 1845 habe ich dafür \(2\tfrac{1}{2}\) angenommen, ohne zu verschweigen, dass diese Größe sehr ungewiss ist. Alles wohl erwogen, habe ich geglaubt, auch diesmal dieselbe Zahl beibehalten zu müssen; so haben sich die in der Bilanzrechnung angesetzten Positionen (8) und (3) ergeben.

\par
Die Position (4) ist die kapitalisierte jährliche Ausgabe von 900 Thalern, aus der der variable Teil der Witwenpension zu bestreiten ist. Diese Summe wird unter allen berechtigten Witwen zu gleichen Teilen verteilt, wenn ihre Anzahl 18 oder mehr beträgt; ist die Anzahl kleiner, so erhält jede 50 Thaler. Daraus geht hervor, dass die Kasse im letzteren Fall (der auch jetzt vorliegt) eine Ersparnis erzielt, die in der Bilanz nicht mitgerechnet ist und für eine etwas längere Zeit auch gar nicht im Voraus berechnet werden kann. Jedenfalls ist dies aber nur ein vorübergehender Vorteil, der später, wenn sich die Folgen der jetzigen großen Ausdehnung der Genossenschaft erst entwickelt haben werden, selten oder vielleicht niemals wieder vorkommen wird.

Als Durchschnittswerte der Nebenausgaben habe ich angenommen
\begin{center}
\small\setlength{\tabcolsep}{2pt}
\begin{tabular}{r r l r l r l p{196pt}}
&28&Thl.&4&Ggr&—&Pf.&für Prozesskosten, soweit nicht erstattet,\\
&61&,,&8&,,&9&,,&für Baukosten\\
&133&,,&9&,,&5&,,&für Rechnungsführung und Gebühren für Abschriften\\
&136&,,&6&,,&3&,,&für Verluste\\
Zusammen&359&Thl.&4&Ggr.&5&Pf.&
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}Diese Ansätze beruhen auf den Erfahrungen der letzten 21 oder 20 Jahre. Der Rechnung von 1845 konnten nur Erfahrungen von 15 oder 14 Jahren zugrunde gelegt werden, die die Gesamtsumme 323 Thl. 13 Ggr. ergeben hatten. Die erste Zahl erbringt kapitalisiert 10262 Thl. 10 Ggr. Dieser Betrag bildet zusammen mit 2644 Thl. 4 Ggr. (als mittlerem Wert des nicht ertragbringenden Vermögensteils nach einem 17-jährigen Durchschnitt) die Position (5). Für die zweite Zahl war übrigens in der Rechnung von 1845 nach einem 11-jährigen Durchschnitt der nahezu gleiche Wert 2635 Thl. 18 Ggr. 4 Pf. angenommen worden.

Die Position (6) entsteht durch die Kapitalisierung der jährlichen Einnahme aus dem Pachtzins der Universitätsapotheke (1000 Thaler).

\par
Die Position (9) bedarf ebenfalls noch einiger Erläuterungen. In der Jahresrechnung für 1850—1851 ist das Geldvermögen der Kasse zum 1. Juli 1851 mit 125076 Thl. 1 Ggr. 11 Pf. angesetzt; davon entfallen auf die verzinslichen Kapitalien 123372 Thl. 2 Ggr. 7 Pf. Der Rest besteht aus dem Bargeldbestand, den Rückständen und einem dem Universitätsapotheker bewilligten zinslosen Vorschuss. Die Kapitalien sind etwa zur Hälfte als Hypothekendarlehen an private Schuldner, im Übrigen in unkündbaren Staatspapieren angelegt. Diese sind in der neuesten Jahresrechnung, ebenso wie schon in mehreren früheren, ohne Weiteres zum Nennwert angesetzt. Im Jahr 1845 waren diese Ansätze dagegen nach den Ankaufspreisen gemacht worden; ich habe sie in meiner damaligen Rechnung unverändert beibehalten, weil die Wertschwankungen der Staatspapiere damals viel geringer waren als in den letzten 3 bis 4 Jahren. Jetzt, da ein beträchtlicher Teil der zum Vermögen der Witwenkasse gehörenden Staatspapiere so weit unter dem Nennwert steht, halte ich es für notwendig, die Papiere in der Bilanzrechnung zu dem derzeitigen tatsächlichen Wert anzusetzen, zu dem sie sich verkaufen lassen. Dazu habe ich die Börsenkurse in Frankfurt und Hannover vom 1. Oktober verwendet, weil ein bestimmtes Datum gewählt werden musste. Es sind die folgenden
\begin{center}
\footnotesize\setlength{\tabcolsep}{2pt}
\begin{tabular}{l r|l r}
Österreichische \(4\tfrac{1}{2}\) Metalliques . .&\(67\tfrac{1}{8}\)&Hannoversche 5 Proz. . . .&\(104\tfrac{1}{2}\)\\
— \(4\tfrac{1}{2}\) bei Goll . . . .&\(69\tfrac{3}{4}\)&— 4 Proz. . . .&102\\
— \(4\tfrac{1}{2}\) bei Bethmann&\(71\tfrac{3}{4}\)&— \(3\tfrac{1}{2}\) Courant&\(98\tfrac{1}{4}\)\\
Badische \(3\tfrac{1}{2}\) . . . . . . . . . . . . . .&\(87\tfrac{3}{4}\)&— \(3\tfrac{1}{2}\) Gold . .&\(97\tfrac{3}{4}\)
\end{tabular}
\end{center}
\SourceLeaf{173}\noindent\hspace*{\parindent}Den Goldkurs habe ich mit 1 Louisd’or \(=\) 9 fl. 38 kr. und \(=5\tfrac{1}{2}\) Thaler Courant angenommen. Einige Kurse sind seitdem übrigens noch etwas, wenn auch nur wenig, gefallen.

Das Ergebnis dieser Umrechnungen ist, dass dieselben verzinslichen Kapitalien, die nach dem Nennwert mit 123372 Thaler angesetzt sind, nach dem derzeitigen Börsenkurswert nur 119044 Thl. 23 Ggr. erbringen. Dieser Summe füge ich noch die 800 Thaler hinzu, für die das frühere Müllersche Haus verkauft worden ist. Mit den anderen Posten (Bargeldbestand usw.) ergibt sich so für das Geldvermögen der Witwenkasse zum 1. Juli 1851
\begin{center}121548 Thaler 22 Ggr.\end{center}
\noindent\hspace*{\parindent}Um, soweit ich dazu imstande bin, die Umrechnung auf den 1. Oktober 1851 abzuschätzen, ziehe ich von dieser Summe die zu Michaelis fällig gewordenen Witwenpensionen mit . 1787 Thl. 12 Ggr. ab und füge hinzu
\begin{center}
\small\setlength{\tabcolsep}{2pt}
\begin{tabular}{l r l r l}
\shortstack[l]{den Betrag der Beiträge für das Jahr 1850 bis 1851\\. . . . . . . . . . . . . . . . . . . . . .}&780&,,&&\\
\shortstack[l]{den halbjährlichen Pachtzins für die Apotheke\\. . . . . . . . . . . . . . . . . . . . . . . . . . .}&500&,,&&\\
\shortstack[l]{und einen vierteljährlichen Betrag der Zinseinnahmen,\\auf Grundlage der letztjährigen Einnahmen nach Abzug\\der Einziehungskosten . . . . . . . . . . . . . . . . . . . . . .}&1248&,,&10&,,
\end{tabular}
\end{center}
\noindent woraus sich dann die obige Position (9) ergibt.

\begin{center}\rule{.28\linewidth}{.3pt}\end{center}

\par
Angesichts des bedeutenden Plus, mit dem die Bilanzrechnung abschließt, erscheint eine Erhöhung der Pension für die bevorstehende Periode zulässig. Über die Höhe der Erhöhung habe ich Folgendes zu bemerken.

Fragt man, um wie viel der variable Teil der Witwenpension unter Beibehaltung aller übrigen Einrichtungen erhöht werden muss, damit Soll und Haben in der Bilanz vollkommen gleich werden, so ergibt eine einfache Rechnung diese Erhöhung \(=\) 13 Thl. 7 Ggr. Wählt man eine kleinere Erhöhung, so schließt die veränderte Bilanz noch immer mit einem Plus, bei einer größeren Erhöhung dagegen mit einem Minus. Würde also der variable Teil der Pension von jetzt an auf 60 Thaler festgesetzt, sodass jede berechtigte Witwe zusammen 260 Thaler erhielte, solange ihre Anzahl 18 nicht überschreitet, andernfalls aber neben dem festen Teil von 200 Thaler noch den entsprechenden Anteil an der Gesamtsumme 1080 Thaler, so würde die auf dieselbe Art wie oben geführte Bilanzrechnung noch mit einem Plus von 1695 Thalern abschließen. Man ist zu dieser Maßnahme also nicht nur vollkommen berechtigt, sondern hat auch die Aussicht, dass nach wenigen Jahren eine weitere Erhöhung möglich sein wird, sofern keine \textit{großen} Verluste eintreten, der Vorteil des höheren Zinsfußes fortbesteht und bei der jetzt noch nicht erreichten Witwenzahl 18 von der in Rechnung gestellten jährlichen Summe vorerst jedes Jahr etwas übrig bleibt.

Mit einem Minus von 877 Thalern würde die Bilanz dagegen schließen, wenn die Erhöhung auf 15 Thaler, und mit einem Minus von 3448 Thalern, wenn sie auf 20 Thaler festgesetzt würde. Ein so geringes Minus wie das im ersten Fall würde sich aus den eben angeführten Gründen schon nach kurzer Zeit ausgleichen. Die Festsetzung des variablen Teils der Pension auf 65 Thaler (also bei mehr als 18 Witwen die Verteilung der Summe von 1170 Thalern) wäre daher an sich überhaupt nicht bedenklich. Vielleicht würde man aber nicht gern von dem bisher stets beachteten Brauch abweichen, nach dem die halbjährliche Pensionssumme immer eine ganze Anzahl Pistolen betragen hat (wobei diese kleine Bequemlichkeit allerdings von selbst wegfallen wird, sobald die Zahl der Witwen über 18 gestiegen ist). Den variablen Teil aber schon jetzt auf 70 Thaler zu setzen, hielte ich schon aus \SourceLeaf{174}Prinzip nicht für ratsam, auch wenn ich unter den jetzigen günstigen Umständen gern die Hoffnung teile, dass sich das Minus von 3448 Thalern schon in den kommenden Jahren bedeutend vermindern würde.

\medskip
Ich glaube, der Universitätskirchendeputation im Vorstehenden ausreichend Material zusammengetragen zu haben, auf dessen Grundlage mit bewusster Sicherheit ein Beschluss gefasst werden kann. Ich bin aber gern zu weiteren Erläuterungen bereit, wenn diese für nötig gehalten werden sollten.

Göttingen, den 19. Oktober 1851.\hfill C. F. \textsc{Gauss}.
\begin{center}\rule{.28\linewidth}{.3pt}\end{center}

\clearpage
\Needspace{75pt}
\pdfbookmark[1]{Berechnung der Mittelwerte der Beiträge und Pensionen}{de-witwen-mittelwerthe}
\begin{center}[\textit{Berechnung der Mittelwerte der Beiträge und Pensionen.}\end{center}
\noindent\hspace*{\parindent}Die Anzahl der Mitglieder, die in ununterbrochener Reihenfolge nach der Nummerierung ihrer Beitrittszeit bis zum 1. Oktober 1851 verstorben oder auf andere Weise aus der Professorenwitwenkasse ausgeschieden sind, beträgt 134. Für jedes dieser 134 ausgeschiedenen Mitglieder ist in der folgenden Tabelle zusammengestellt: das Jahr, an dessen 1. Okt. (und nur ausnahmsweise an dessen 1. Apr. bei Nr. 134) der Beitritt erfolgte, die Anzahl der Jahre und Monate, während derer die Beiträge oder die Witwen- und Waisenpensionen ein- oder ausgezahlt wurden, ebenso die bis zu dem Zeitpunkt verstrichenen Jahre und Monate, von dem an die Pension gerechnet wird. Aus diesen Daten sind die Werte in den danebenstehenden Spalten bestimmt worden. Sie sind zum Zeitpunkt des Eintritts bei einem Zinsfuß von \(3\tfrac{1}{2}\) Proz. und 4 Proz. den jährlich mit 10 Thl. eingezahlten Beiträgen und den mit 250 Thl. ausgezahlten Witwen- und Waisenpensionen gleichwertig. Die Ansätze von 10 Thl. und 250 Thl. hat \textsc{Gauss} wohl deshalb gewählt, weil der größte Teil der Tafel hierfür schon im Jahr 1845 berechnet war. Für die am 1. Okt. 1851 noch lebenden Witwen der Mitglieder Nr. 86. 103. 104. 109. 112. 114. 122 und 134 ist der Kapitalwert der nach diesem Zeitpunkt noch fälligen Pensionsbezüge mithilfe der Sterblichkeitstafeln von \textsc{Brune} bestimmt worden, unter der Voraussetzung, dass die Zahlung am Ende jedes Jahres, aber nur bis zum Schluss des Sterbemonats erfolgt. Die aus dieser Zusammenstellung unmittelbar hervorgehenden mittleren Kapitalwerte der Beiträge und Pensionen sind in der Bilanzrechnung von 1851 verwendet worden, nachdem durch Multiplikation mit einem Korrekturfaktor berücksichtigt worden ist, dass die Pensionen nicht jährlich, sondern halbjährlich gezahlt werden. Für die Waisenpensionen ist hier angenommen, dass sie bis zum Schluss des Monats galten, in dem das Kind sein 20\textsuperscript{ste} Lebensjahr vollendet hatte.

Die handschriftliche Tafel enthält, anders als der vorliegende Abdruck, keine Überschriften der einzelnen Spalten.]

\clearpage
\SourceLeaf{175}
\begin{center}
\fontsize{7.2}{9.3}\selectfont\setlength{\tabcolsep}{1pt}
\begin{adjustbox}{max width=\linewidth}\begin{tabular}{|r|r|l|r|r|r|r|r|r|r|r|r|r|r|}
\hline
\shortstack{Nr.\\des\\Mitgl.}&\shortstack{Nr.\\der\\Witwe}&Name&\shortstack{Jahr\\des\\Eintr.}&\shortstack{Beitrag\\gez.}&Witwe&Waise&\shortstack{Beginn\\der\\Pens.\\nach\\Eintr.}&\multicolumn{6}{c|}{\shortstack{Auf den Zeitpunkt des Eintritts nach dem\\Zinsfuß von \(3\tfrac{1}{2}\) Proz.\qquad von 4 Proz. abgezinste}}\\
&&&&J. M.&J. M.&J. M.&J. M.&Beiträge&Witw.P&Wais.P&Beiträge&Witw.P&Wais.P\\\hline
1&16&Gebauer&1742&30&5. 9&&30. 9&183.92&391.82&&172.92&333.20&\\
2&1&Treuer&1742&0&18. 7&&0. 5&0&3325.27&&0&3181.63&\\
3&&Gesner&1742&18&&&&131.90&&&126.59&&\\
4&&Hollmann&1742&39&&&&211.02&&&195.84&&\\
5&&Heumann&1742&18&&&&131.90&&&126.59&&\\
6&&Crusius&1742&4&&&&36.73&&&36.30&&\\
7&&Oporin&1742&10&&&&83.17&&&81.11&&\\
8&2&Reinharth&1742&0&1. 6&&1&0&346.14&&0&342.26&\\
9&5&Kohler&1742&12&23. 8&&12. 9&96.63&2565.58&&93.85&2292.07&\\
10&18&Richter&1742&30&7&&31&183.92&526.20&&172.92&444.85&\\[3pt]
11&&v. Haller&1742&2&&&&19.00&&&18.86&&\\
12&&v. Segner&1742&12&&&&96.63&&&93.85&&\\
13&11&Feuerlein&1742&23&6. 8&&24&156.20&640.78&&148.57&560.68&\\
14&20&Ayrer&1742&31&24&&32&187.36&1335.21&&175.88&1086.57&\\
15&3&Penther&1742&7&52&&7. 3&61.14&4631.51&&60.02&4091.28&\\
16&&Kahle&1742&5&&&&45.15&&&44.52&&\\
17&8&Brendel&1742&15&24. 7&&15. 9&115.17&2371.13&&111.18&2084.67&\\
18&&Wähner&1742&17&&&&126.51&&&121.66&&\\
19&&Ribov&1742&16&&&&120.94&&&116.52&&\\
20&&Böhmer&1742&54&&&&241.13&&&219.93&&\\[3pt]
21&&Claproth&1742&5&&&&45.15&&&44.52&&\\
22&4&Kortholt&1742&9&&15. 3&9&76.08&&2139.12&74.35&&1976.36\\
23&6&Wahl&1743&11&14. 2&&12. 3&90.02&1807.60&&87.60&1647.63&\\
24&7&v. Mosheim&1747&7&25.11&&8. 9&61.14&3118.70&&60.02&2829.65&\\
25&&Pütter&1747&60&&&&249.45&&&226.23&&\\
26&27&Michaelis&1751&39&16. 2&&40. 3&211.02&762.94&&195.84&605.26&\\
27&14&Achenwall&1751&20&&18. 5&21. 0&142.12&&1627.44&135.90&&1410.52\\
28&&Weber, A.&1751&11&&&&90.02&&&87.60&&\\
29&&Förtsch&1751&21&&&&146.98&&&140.29&&\\
30&9&Mayer, Tob.&1751&10&18. 2&&10. 9&83.17&2293.04&&81.11&2089.04&\\[3pt]
31&10&Röderer&1751&11&&13. 0&12&90.02&&1704.54&87.60&&1559.24\\
32&19&Vogel&1754&19&33.10&&20&137.10&2468.73&&131.34&2095.65&\\
33&24&Walch&1755&29&3. 9&&29. 9&180.36&310.41&&169.84&265.91&\\
34&&Busching&1754&6&&&&53.29&&&52.42&&\\
35&23&Meister&1755&26&24. 4&&27&168.90&1599.74&&159.83&1332.82&\\
36&17&Matthiae&1755&17&27. 8&&18&126.51&2360.69&&121.66&2042.62&\\
37&21&Murray&1755&20&&15.10&20. 9&142.12&&1469.05&135.90&&1281.09\\
38&&Kuhlenkamp&1755&20&&&&142.12&&&135.90&&\\
39&15&Hamberger&1755&17&8.10&&17. 9&126.51&1016.16&&121.66&912.02&\\
40&&Kästner&1755&18&&&&131.90&&&126.59&&\\[3pt]
41&&Heilmann&1758&5&&&&45.15&&&44.52&&\\
42&&Büttner&1759&10&&&&83.17&&&81.11&&\\
43&34&Claproth, J.&1759&45&16. 1&&45. 9&224.95&629.01&&207.20&486.04&\\
44&30&Gatterer&1759&39&7. 0&&40. 0&211.02&386.09&&195.84&312.54&\\
45&&Klotz&1762&2&&&&19.00&&&18.86&&\\\hline
\end{tabular}\end{adjustbox}
\end{center}
\clearpage
\SourceLeaf{176}
\begin{center}
\fontsize{7.2}{9.3}\selectfont\setlength{\tabcolsep}{1pt}
\begin{adjustbox}{max width=\linewidth}\begin{tabular}{|r|r|l|r|r|r|r|r|r|r|r|r|r|r|}
\hline
\shortstack{Nr.\\des\\Mitgl.}&\shortstack{Nr.\\der\\Witwe}&Name&\shortstack{Jahr\\des\\Eintr.}&\shortstack{Beitrag\\gez.}&Witwe&Waise&\shortstack{Beginn\\der\\Pens.\\nach\\Eintr.}&\multicolumn{6}{c|}{\shortstack{Auf den Zeitpunkt des Eintritts nach dem\\Zinsfuß von \(3\tfrac{1}{2}\) Proz.\qquad von 4 Proz. abgezinste}}\\
&&&&J. M.&J. M.&J. M.&J. M.&Beiträge&Witw.P&Wais.P&Beiträge&Witw.P&Wais.P\\\hline
46&12&Köhler, J.T.&1763&5&19. 0&&5. 6&45.15&2835.95&&44.52&2646.37&\\
47&39&Heyne&1763&48&21.11&&49. 3&230.91&694.88&&211.95&522.26&\\
48&&Less&1763&27&&&&172.85&&&163.30&&\\
49&13&Schröder&1764&7&21. 0&&7. 9&61.14&2814.56&&60.02&2588.00&\\
50&26&Murray, J.A.&1764&26&14.11&&27. 0&168.90&1132.47&&159.83&960.00&\\[3pt]
51&&Dieze&1764&19&&&&137.10&&&131.34&&\\
52&&Gatzert&1764&1&&&&9.66&&&9.62&&\\
53&37&Wrisberg&1764&43&25.10&&43. 9&220.63&933.65&&203.71&715.73&\\
54&&Zachariae&1765&9&&&&76.08&&&74.35&&\\
55&25&Miller&1766&22&4. 6&&23. 0&151.67&463.95&&144.51&409.87&\\
56&&Beckmann, J.&1766&44&&&&222.83&&&205.49&&\\
57&40&Richter&1767&44&18. 7&&45. 3&222.83&711.21&&205.49&548.26&\\
58&&Feder&1768&28&&&&176.67&&&166.63&&\\
59&&Pepin&1769&5&&&&45.15&&&44.52&&\\
60&&Schlözer&1769&39&&&&211.02&&&195.84&&\\[3pt]
61&29&Lichtenberg&1770&28&49. 3&&28. 9&176.67&2168.49&&166.63&1730.50&\\
62&22&Erxleben&1770&6&37. 2&&7. 3&53.29&4016.23&&52.42&3608.27&\\
63&35&Spangenberg&1771&33&1. 9&11. 6&33. 9&193.90&130.46&688.23&181.48&110.12&563.90\\
64&&Baldinger&1772&9&&&&76.08&&&74.35&&\\
65&38&Meiners&1772&37&15. 6&&38&205.70&798.55&&191.43&641.24&\\
66&32&Eyring&1773&29&23. 0&&30&180.36&1391.30&&169.84&1145.15&\\
67&33&Gmelin&1775&29&23. 2&&29. 6&180.36&1422.06&&169.84&1172.95&\\
68&&Koppe&1776&7&&&&61.14&&&60.02&&\\
69&&Blumenbach&1776&63&&&&253.00&&&228.87&&\\
70&51&Stromeyer&1776&54&17. 4&&54. 0&241.13&500.51&&219.93&370.77&\\[3pt]
71&&Spittler&1779&17&&&&126.51&&&121.66&&\\
72&41&Waldeck&1782&32&32. 4&&33. 3&190.69&1527.32&&178.74&1219.01&\\
73&&Reuss&1783&54&&&&241.13&&&219.93&&\\
74&&Böhmer, J.F.&1784&35&&&&200.01&&&186.65&&\\
75&&Meister&1784&44&&&&222.83&&&205.49&&\\
76&&v. Martens&1784&23&&&&156.20&&&148.57&&\\
77&&Planck&1784&49&&&&232.77&&&213.41&&\\
78&&Möckert&1784&7&&&&61.14&&&60.02&&\\
79&36&Runde&1784&22&14. 8&&22. 9&151.67&1293.70&&144.51&1119.91&\\
80&56&Tychsen&1784&50&10. 2&&50. 6&234.56&370.95&&214.82&283.52&\\[3pt]
81&&Sextro&1784&2&&&&19.00&&&18.86&&\\
82&&Volborth&1784&7&&&&61.14&&&60.02&&\\
83&&Brandis&1787&2&&&&19.00&&&18.86&&\\
84&&Grellmann&1787&14&&&&109.20&&&105.63&&\\
85&&Buhle&1787&8&&&&68.74&&&67.33&&\\
86&66&Heeren&1787&54&?&&54. 9&241.13&456.65&&219.93&337.14&\\
87&&Hugo&1788&56&&&&244.10&&&222.20&&\\
88&47&Eichhorn&1788&39&7.10&&39. 0&211.02&440.96&&195.84&358.01&\\
89&&Arnemann&1789&12&&&&96.63&&&93.85&&\\
90&&Seyffer&1789&14&&&&109.20&&&105.63&&\\\hline
\end{tabular}\end{adjustbox}
\end{center}
\clearpage
\SourceLeaf{177}
\begin{center}
\fontsize{7.2}{9.3}\selectfont\setlength{\tabcolsep}{1pt}
\begin{adjustbox}{max width=\linewidth}\begin{tabular}{|r|r|l|r|r|r|r|r|r|r|r|r|r|r|}
\hline
\shortstack{Nr.\\des\\Mitgl.}&\shortstack{Nr.\\der\\Witwe}&Name&\shortstack{Jahr\\des\\Eintr.}&\shortstack{Beitrag\\gez.}&Witwe&Waise&\shortstack{Beginn\\der\\Pens.\\nach\\Eintr.}&\multicolumn{6}{c|}{\shortstack{Auf den Zeitpunkt des Eintritts nach dem\\Zinsfuß von \(3\tfrac{1}{2}\) Proz.\qquad von 4 Proz. abgezinste}}\\
&&&&J. M.&J. M.&J. M.&J. M.&Beiträge&Witw.P&Wais.P&Beiträge&Witw.P&Wais.P\\\hline
91&28&Bürger&1789&4&&17. 1&4. 9&36.73&&2695.53&36.30&&2532.99\\
92&&Schrage&1790&1&&&&9.66&&&9.62&&\\
93&46&Stäudlin&1790&36&4. 0&&36. 3&202.90&263.87&&189.08&218.97&\\
94&&Marezoll&1790&2&&&&19.00&&&18.86&&\\
95&45&Osiander&1792&29&5. 2&&29. 9&180.36&417.84&&169.84&356.78&\\
96&&Berg&1794&6&&&&53.29&&&52.42&&\\
97&&Althof&1794&3&&&&28.02&&&27.75&&\\
98&&v. Ammon&1794&10&&&&83.17&&&81.11&&\\
99&&Leist&1795&12&&&&96.63&&&93.85&&\\
100&49&Sartorius&1797&31&1.11&2. 7&31. 3&187.36&155.45&193.87&175.88&132.77&163.80\\[3pt]
101&&Mayer&1799&29&&&&180.36&&&169.84&&\\
102&48&Bouterweck&1799&29&&4. 1&29. 3&180.36&&342.13&169.84&&293.58\\
103&44&Fiorillo&1799&22&?&&22. 3&151.67&2465.51&&144.51&2051.41&\\
104&31&Schönemann&1799&2&?&&3. 0&19.00&5469.38&&18.86&4911.00&\\
105&&Martin&1803&1&&&&9.66&&&9.62&&\\
106&61&Himly&1803&33&8. 0&&33. 9&193.90&538.16&&181.48&447.97&\\
107&&Thibaut&1804&1&&&&9.66&&&9.62&&\\
108&60&Schrader&1804&32&13. 5&&32. 6&190.69&867.28&&178.74&717.98&\\
109&70&Langenbeck&1804&46&?&&46. 9&227.01&559.31&&208.85&427.74&\\
110&&Pätz&1805&1&&&&9.66&&&9.62&&\\[3pt]
111&&Herbart&1805&3&&&&28.02&&&27.75&&\\
112&55&Harding&1805&29&?&&29. 3&180.36&1610.43&&169.84&1316.31&\\
113&&Benecke&1805&16&&&&120.94&&&116.52&&\\
114&62&Bunsen&1805&31&?&&31. 9&187.36&1183.66&&175.88&969.77&\\
115&57&Stromeyer&1806&29&14. 9&&29. 3&180.36&1039.03&&169.84&871.57&\\
116&&Artaud&1806&28&&&&176.67&&&166.63&&\\
117&&Gauss&1807&38&&&&208.41&&&193.68&&\\
118&54&Hempel&1807&26&&8. 8&26. 9&168.90&&733.41&159.83&&630.52\\
119&&Lüder&1809&3&&&&28.02&&&27.75&&\\
120&&Bergmann&1810&34&&&&197.01&&&184.11&&\\[3pt]
121&42&Wunderlich&1810&5&25. 2&&5. 9&45.15&3394.86&&44.52&3129.00&\\
122&52&Planck&1810&21&?&&21. 6&146.98&2113.17&&140.29&1793.60&\\
123&&Salfeld&1810&3&&&&28.02&&&27.75&&\\
124&&Hausmann&1811&37&&&&205.70&&&191.43&&\\
125&&Pott&1814&15&&&&115.17&&&111.18&&\\
126&67&Bauer&1814&29&1. 6&&29. 0&180.36&132.10&&169.84&114.14&\\
127&&Heise&1814&3&&&&28.02&&&27.75&&\\
128&43&v. Crell&1814&2&14. 5&&2. 0&19.00&2606.64&&18.86&2495.03&\\
129&&Schulze&1814&18&&&&131.90&&&126.59&&\\
130&&Dissen&1814&15&&&&115.17&&&111.18&&\\[3pt]
131&&Eichhorn&1817&11&&&&90.02&&&87.60&&\\
132&&Schweppe&1818&3&&&&28.02&&&27.75&&\\
133&64&Müller&1819&21&6. 2&3. 3&21. 3&146.98&657.08&294.08&140.29&583.26&255.08\\
134&63&Göschen&1822&15. 6&?&&15. 9&118.66&2153.55&&113.85&1859.85&\\\hline
\end{tabular}\end{adjustbox}
\end{center}

\clearpage
\SourceLeaf{178}
\thispagestyle{empty}
\pdfbookmark[0]{Tafeln zur Bestimmung des Zeitwerts von einfachen Leibrenten und von Verbindungsrenten}{de-tafeln-leibrenten}\hypertarget{de-tafeln-leibrenten}{}\zlabel{de-tafeln-leibrenten}
\vspace*{.9in}
\begin{center}
{\Large TAFELN}\par\vspace{30pt}
{\large ZUR BESTIMMUNG DES ZEITWERTS}\par\vspace{30pt}
{\Large VON EINFACHEN LEIBRENTEN}\par\vspace{25pt}
UND\par\vspace{25pt}
{\Large VON VERBINDUNGSRENTEN.}
\end{center}
\clearpage
\clearpage
\SourceLeaf{179}
\fancyhead[L]{\small NACHLASS.}
\begin{center}
\fontsize{7.2}{10}\selectfont\setlength{\tabcolsep}{1pt}

\end{center}

\clearpage
\SourceLeaf{181}
\begin{center}
Verbindungsrenten.\par\smallskip
Alter des Mannes seitlich. Altersunterschied der Frau oben.\par\smallskip
Zinsfuß \(3\tfrac{1}{2}\) Prozent\par\medskip
\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{1.3pt}
%
\end{center}
\clearpage
\SourceLeaf{182}
\begin{center}
Verbindungsrenten.\par\smallskip
Alter des Mannes seitlich. Altersunterschied der Frau oben.\par\smallskip
Zinsfuß \(3\tfrac{1}{2}\) Prozent.\par\medskip
\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{1.3pt}
%
\end{center}

\clearpage
\SourceLeaf{183}
\begin{center}
Verbindungsrenten.\par\smallskip
Alter des Mannes seitlich. Altersunterschied der Frau oben.\par\smallskip
Zinsfuß \(3\tfrac{1}{2}\) Prozent.\par\medskip
\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{1.3pt}
%
\end{center}
\clearpage
\SourceLeaf{184}
\begin{center}
Verbindungsrenten.\par\smallskip
Alter des Mannes seitlich. Altersunterschied der Frau oben.\par\smallskip
Zinsfuß \(3\tfrac{1}{2}\) Prozent.\par\medskip
\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{1.3pt}
%
\end{center}

\clearpage
\SourceLeaf{185}
\begin{center}
Verbindungsrenten.\par\smallskip
Alter des Mannes seitlich. Altersunterschied der Frau oben.\par\smallskip
Zinsfuß \(4\) Prozent.\par\medskip
\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{1.3pt}
%
\end{center}
\clearpage
\SourceLeaf{186}
\begin{center}
Verbindungsrenten.\par\smallskip
Alter des Mannes seitlich. Altersunterschied der Frau oben.\par\smallskip
Zinsfuß \(4\) Prozent.\par\medskip
\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{1.3pt}
%
\end{center}

\clearpage
\SourceLeaf{187}
\begin{center}
Verbindungsrenten.\par\smallskip
Alter des Mannes seitlich. Altersunterschied der Frau oben.\par\smallskip
Zinsfuß \(4\) Prozent.\par\medskip
\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{1.3pt}
%
\end{center}
\clearpage
\SourceLeaf{188}
\begin{center}
Verbindungsrenten.\par\smallskip
Alter des Mannes seitlich. Altersunterschied der Frau oben.\par\smallskip
Zinsfuß \(4\) Prozent.\par\medskip
\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{1.3pt}
%
\end{center}

\clearpage
\SourceLeaf{189}
\pdfbookmark[1]{Aufbau und Gebrauch der Tafeln.}{de-witwen-einrichtung}
\begin{center}AUFBAU UND GEBRAUCH DER TAFELN.\end{center}
\noindent\hspace*{1.2em} [Den Zahlenangaben dieser Tafeln liegen die von \textsc{Brune} im 16. Band des \textsc{Crelle}schen Journals für Mathematik zusammengestellten Beobachtungen zu den von 1776 bis 1834 nacheinander in die Königlich Preußische Allgemeine Witwenverpflegungsanstalt aufgenommenen 31500 Ehepaaren zugrunde. Angegeben sind hier die Logarithmen der Anzahl der Frauen (\(\log fm\)) und der Männer (\(\log FM\)), die von 10000 Personen, die das 20. Lebensjahr vollendet hatten, bis zum Ende des in der Mitte angegebenen Altersjahres (\(m\) oder \(M\)) gelangten. Dabei wird jedoch insofern von \textsc{Brune} abgewichen, als das Sterben der Männer über 80 Jahren nach demselben Verhältnis berechnet ist, das nach jenen Beobachtungen für das weibliche Geschlecht gilt; denn, wie in der Bilanzrechnung von 1845 erwähnt, enthält die Registratur der Preußischen Witwenkasse keine ausreichenden Daten, um das Sterben der Männer im hohen Alter unmittelbar zu bestimmen. Neben den Logarithmen der Lebenden stehen unter der Überschrift decr. die absoluten Werte der Unterschiede dieser Logarithmen (\(\log gm=\log\frac{f(m-1)}{fm}\) und \(\log Gm=\log\frac{F(M-1)}{FM}\)), ausgedrückt in Einheiten der siebten Dezimalstelle. Mithilfe der so erhaltenen Sterblichkeitstafel hat \textsc{Gauss} die einfachen Leibrenten und die Verbindungsrenten bei einem Zinssatz von \(3\tfrac{1}{2}\) Prozent und 4 Prozent berechnet.

Die sowohl in Logarithmen als auch in Zahlen (\(\varphi m,\Phi M\)) angegebenen Werte der einfachen Leibrenten beziehen sich auf das Ende des in der Mitte angegebenen Lebensjahres der Frau (\(m\)) oder des Mannes (\(M\)) als gegenwärtigen Zeitpunkt. Vorausgesetzt wird, dass am Ende jedes folgenden Jahres die Geldeinheit gezahlt wird, sofern die betreffende Person diesen Zeitpunkt erlebt, sodass also
\[
\begin{aligned}
\varphi m\mathord{.}fm&=\rho f(m+1)+\rho\rho f(m+2)+\rho^3f(m+3)+.\ .\ .\\
\Phi M\mathord{.}FM&=\rho F(M+1)+\rho\rho F(M+2)+\rho^3F(M+3)+.\ .\ .
\end{aligned}
\]
gilt, wenn \(\rho\) den Abzinsungsfaktor (\(=\tfrac{200}{207}\) bei \(3\tfrac{1}{2}\) Prozent und \(=\tfrac{25}{26}\) bei 4 Prozent) bezeichnet.

Die Tafel der Verbindungsrenten enthält die Logarithmen der Werte \(\psi(m,M)\). Diese entsprechen für den Zeitpunkt des seitlich angegebenen Alters (\(M\)) des Mannes den Werten solcher Renten, bei denen am Ende jedes folgenden Jahres die Geldeinheit gezahlt wird, sofern der Mann (gegenwärtiges Alter \(=M\)) und die Frau (Altersunterschied \(=m-M\)) gleichzeitig leben. Sie sind also durch die folgende Formel bestimmt:
\[
\begin{aligned}
\psi(m,M)\mathord{.}fm\mathord{.}Fm&=\rho f(m+1)\mathord{.}F(M+1)\\
&\quad+\rho\rho f(m+2)\mathord{.}F(M+2)\\
&\quad+\rho^3f(m+3)\mathord{.}F(M+3)+.\ .
\end{aligned}
\]
\SourceLeaf{190}
\Needspace{5\baselineskip}
\pdfbookmark[2]{Werte von Leibrenten und Lebensversicherungen für Männer.}{de-witwen-maenner}
\begin{center}\textit{Werte von Leibrenten und Lebensversicherungen für Männer.}\end{center}
\noindent\hspace*{1.2em} Die Tafel für die Leibrenten der Männer hat \textsc{Gauss} dazu benutzt, den Einfluss genau zu berechnen, den die Bestimmung der Statuten hätte, nach der ein lebendes Mitglied nicht wieder austreten dürfte. Er findet, dass sich dadurch für die 42 verheirateten Mitglieder der Bilanzrechnung vom 1. Okt. 1845 der Zeitwert der Beiträge um 898 Taler bei \(3\tfrac{1}{2}\) Prozent und um 665 Taler bei 4 Prozent erhöhen würde. Außerdem hat er mithilfe dieser Tafel einige Berechnungen der Werte von Lebensversicherungen ausgeführt und dabei für das gegenwärtige Alter eines Mannes von \(M\) Jahren \(\rho-(1-\rho)\Phi M\) als Zeitwert der am Ende des Todesjahres auszuzahlenden Geldeinheit angesetzt.]

\Needspace{6\baselineskip}
\pdfbookmark[2]{Wert der bestehenden Witwenpension Pm.}{de-witwen-pension-pm}
\begin{center}\textit{Wert der bestehenden Witwenpension \(Pm\).}\end{center}
\noindent \(m\)\quad gegenwärtiges Alter der Witwe.\par
\noindent \(\varphi m\)\quad Wert der Pension bei jährlicher Zahlung nur an noch Lebende.\par
\noindent \(\rho\)\quad Abzinsungsfaktor (\(=\tfrac{25}{26}\) für 4 Prozent, \(=\tfrac{200}{207}\) für \(3\tfrac{1}{2}\) Prozent), oder der Zinssatz in dem Sinne verstanden, dass \(\rho\) nach einem Jahr auf 1 anwächst.\par
\noindent \(fx\)\quad Lebende des Alters \(x\) nach den Angaben der Sterblichkeitstafel.

[Die Bilanz wird für den 1. Oktober eines bestimmten Jahres berechnet; dieser Zeitpunkt wird hier überall kurz der gegenwärtige genannt. Nach dem Regulativ vom 11. Oktober 1833 und den späteren Verfügungen zur Professorenwitwenkasse wird die Pension in halbjährlichen, am 1. April und am 1. Oktober jedes Jahres fälligen Raten ausgezahlt. Bei Witwen erlischt sie mit dem Sterbemonat, der noch voll bezahlt wird. Unter Berücksichtigung dessen gilt für den wahrscheinlichen gegenwärtigen Wert \(Pm\) einer Witwenpension, die jährlich die Geldeinheit auszahlt:]
\[
\begin{aligned}
fm\mathord{.}Pm&=\tfrac{1}{12}\rho^{\frac{1}{2}}\{fm+f(m+\tfrac{1}{12})+f(m+\tfrac{2}{12})+.\ .+f(m+\tfrac{5}{12})\}\\
&\quad+\tfrac{1}{12}\rho\{f(m+\tfrac{6}{12})+f(m+\tfrac{7}{12})+.\ .\ .\ .+f(m+\tfrac{11}{12})\}\\
&\quad+\text{usw.}
\end{aligned}
\]
\noindent oder
\[
fm\mathord{.}Pm=\tfrac{1}{2}\rho^{\frac{1}{2}}f(m+\tfrac{5}{24})+\tfrac{1}{2}\rho f(m+\tfrac{17}{24})+\tfrac{1}{2}\rho^{\frac{3}{2}}f(m+\tfrac{29}{24})+\text{usw.}
\]
\noindent wofür man ansetzen kann
\[
=\rho^{\frac{3}{4}}f(m+\tfrac{11}{24})+\rho^{\frac{7}{4}}f(m+\tfrac{35}{24})+\text{usw.}
\]
\noindent Die Tafel gibt
\[
fm\mathord{.}\varphi m=\rho f(m+1)+\rho\rho f(m+2)+.\ .\ .
\]
\noindent also
\[
\begin{aligned}
Pm&=\rho^{-\frac{1}{4}}\mathord{.}\frac{f(m-\tfrac{13}{24})}{fm}\mathord{.}\varphi(m-\tfrac{13}{24})\\
&=\rho^{-\frac{1}{4}}\mathord{.}g(m+\tfrac{11}{48})^{\frac{13}{24}}\mathord{.}\varphi(m-\tfrac{13}{24})
\end{aligned}
\]
\relax
[wenn man die Werte von \(\log f(m-1)-\log fm\), die in der obigen Tafel unter decr. in Einheiten der siebten Dezimalstelle stehen, mit \(\log\mathord{.}gm\) bezeichnet. Eine für die Berechnung von Hilfstafeln etwas bequemere Formel erhält man, wenn man für jede ganze Zahl \(n\) und jeden echten Bruch \(k\) anstelle von \(f(n+k)\) die Größe \((k-1)fn+kf(n+1)\) setzt, nämlich:]
\SourceLeaf{191}
\[
Pm=A+B\mathord{.}\varphi m
\]
\noindent wobei
\[
48A=19\rho^{\frac{1}{2}}+7\rho,\qquad48B=5\rho^{-\frac{1}{2}}+17+19\rho^{\frac{1}{2}}+7\rho
\]
\noindent und hinreichend genau
\[
A=\tfrac{13}{24}\rho^{\frac{33}{52}},\qquad B=\rho^{\frac{7}{24}}
\]
\noindent für \(3\tfrac{1}{2}\) Proz.\quad \(\log\tfrac{1}{\rho}=0.0149403\)\quad Genau
\[
A=0.52998474,\qquad\log B=9.9956901
\]
\noindent die Näherungsformel ergibt
\[
A=0.5299694,\qquad\log B=9.9956424
\]
\noindent Gerechnet worden war nach \(\tfrac{13}{24}+\varphi m=P^{0}\)\par
\noindent man kann also setzen
\[
\begin{aligned}
P&=\rho^{\frac{7}{24}}P^{0}-\tfrac{13}{24}(\rho^{\frac{7}{24}}-\rho^{\frac{3}{4}})\\
&=P^{0}-\tfrac{7}{24}(1-\rho)P^{0}-\tfrac{143}{576}(1-\rho)
\end{aligned}
\]
\noindent also für \(3\tfrac{1}{2}\) Proz.\quad \(P=P^{0}-\tfrac{49}{4968}P^{0}-\tfrac{1091}{119232}\)\par
\noindent für 4 Proz.\quad \(P=P^{0}-\tfrac{7}{624}P^{0}-\tfrac{11}{1152}\)

\Needspace{14\baselineskip}
Beispiel: Nr. 65. H.\ . 4 Proz.\quad \(m=53.784\)
\begin{center}
\fontsize{8}{13}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{ll}
\(\log\varphi(m-\tfrac{13}{24})\ .\ .\ .\ .\ .\)&1.05488\\
\(\text{comp.}\log\rho^{\frac{1}{4}}\ .\ .\ .\ .\ .\ .\)&0.00426\\
\(\log g(m+\tfrac{11}{49})^{\frac{13}{28}}\ .\ .\ .\ .\)&0.00440\\\cline{2-2}
&1.06354\\
\(P=\)&11.5755
\end{tabular}\qquad
\begin{tabular}{ll}
\(\log\varphi m\ .\ .\ .\ .\)&1.04830\\
\(\log\rho^{\frac{7}{24}}\ .\ .\)&\(-0.00497\)\\
\(B\varphi m\ .\ .\ .\ .\)&11.0492\\
\(\tfrac{13}{24}\rho^{\frac{3}{4}}\ .\ .\ .\ .\ .\)&0.5260\\\cline{2-2}
&11.5752
\end{tabular}\par\medskip
Verbesserung des früheren Wertes \(P^{0}\)\par\smallskip
\(P^{0}-\tfrac{1}{99}\tfrac{105}{104}P^{0}-\tfrac{11}{1152}\)\par\smallskip
\begin{tabular}{r}
\(\tfrac{13}{24}+\varphi m=11.7179\)\\
\(-0.1314\ 5\)\\
\(-0.0095\ 5\)\\\hline
11.5769
\end{tabular}
\end{center}

\Needspace{5\baselineskip}
\pdfbookmark[2]{Bestehende Ehe.}{de-witwen-stehende-ehe}
\begin{center}\textit{Bestehende Ehe.}\end{center}
\noindent\hspace*{1.2em} Alter des Mannes \(M\), der Frau \(m\) zum Zeitpunkt des 1. Okt. In der Sterblichkeitstafel: lebende Männer des Alters \(x=Fx\), Wert der Witwenpension \(=R-Q\).

[Nach den Statuten beginnt die Pension mit dem Ablauf des Gnadenquartals, wird in halbjährlichen, am 1. April und am 1. Oktober jedes Jahres fälligen Raten ausgezahlt und erlischt mit dem Ende des Sterbemonats. Für den Zeitwert \(R-Q\) einer gegebenenfalls eintretenden Witwenpension, die jährlich die Geldeinheit beträgt, gilt demnach
\[
\begin{aligned}
(R-Q)\mathord{.}fm\mathord{.}Fm&=\tfrac{1}{12}\rho\{Fm-F(m+\tfrac{1}{4})\}\\
&\qquad\{f(m+\tfrac{6}{12})+f(m+\tfrac{7}{12})+f(m+\tfrac{8}{12})\}\\
&\quad+\tfrac{1}{12}\rho\{Fm-F(m+\tfrac{2}{4})\}\\
&\qquad\{f(m+\tfrac{9}{12})+f(m+\tfrac{10}{12})+f(m+\tfrac{11}{12})\}\\
&\quad+\tfrac{1}{12}\rho^{\frac{3}{2}}\{Fm-F(m+\tfrac{3}{4})\}\\
&\qquad\{f(m+\tfrac{12}{12})+f(m+\tfrac{13}{12})+f(m+\tfrac{14}{12})\}\\
&\quad+\tfrac{1}{12}\rho^{\frac{3}{2}}\{Fm-F(m+\tfrac{4}{4})\}\\
&\qquad\{f(m+\tfrac{15}{12})+f(m+\tfrac{16}{12})+f(m+\tfrac{17}{12})\}\\
&\quad+\text{usw.}
\end{aligned}
\]
\noindent oder:]
\[
\begin{aligned}
R\mathord{.}fm&=\tfrac{1}{2}\rho f(m+\tfrac{17}{24})+\tfrac{1}{2}\rho^{\frac{3}{2}}f(m+\tfrac{29}{24})+\tfrac{1}{2}\rho\rho f(m+\tfrac{41}{24})+.\ .\\
&=\rho^{\frac{5}{4}}f(m+\tfrac{23}{24})+\rho^{\frac{9}{4}}f(m+\tfrac{47}{24})+.\ .
\end{aligned}
\]
\[
R=\tfrac{1}{24}\rho^{\frac{5}{4}}+\rho^{\frac{7}{24}}\varphi m
\]
\[
\begin{aligned}
Q\mathord{.}fm\mathord{.}Fm&=\rho^{\frac{5}{4}}f(m+\tfrac{23}{24})\mathord{.}F(M+\tfrac{5}{8})\\
&\quad+\rho^{\frac{9}{4}}f(m+\tfrac{47}{24})F(M+\tfrac{13}{8})+.\ .
\end{aligned}
\]
\SourceLeaf{192}
\Needspace{5\baselineskip}
\pdfbookmark[2]{Wert der noch zu zahlenden Beiträge S.}{de-witwen-beitraege}
\begin{center}\textit{Wert der noch zu zahlenden Beiträge \(S\).}\end{center}
\noindent\hspace*{1.2em} [Regulativ vom 11. Oktober 1833 und 24. November 1846. Jeder Teilnehmer an der Witwenkasse hat den Beitrag jährlich nachschüssig am 17. September an den Rechnungsführer zu entrichten; diese Beiträge werden von Michaelis zu Michaelis gerechnet. — Stirbt ein Mitglied der Witwenkasse in der ersten Hälfte des Beitragsjahres, also in den Monaten von Oktober bis einschließlich März, so brauchen die Erben den Beitrag für das betreffende Jahr nicht mehr einzuzahlen; stirbt ein Mitglied dagegen in der zweiten Hälfte des Jahres, so haben die Erben am 17. September des Sterbejahres noch den vollen Beitrag zu entrichten. — Die Kündigung durch einen Teilnehmer muss durch eine schriftliche Erklärung vor dem 17. September des von Michaelis zu Michaelis laufenden Beitrittsjahres erfolgen. Der an diesem Tag fällige Jahresbeitrag muss jedoch noch einmal voll bezahlt werden. Wer diese Frist nicht einhält, muss noch für das ganze folgende Beitrittsjahr zahlen, bleibt dann aber bis dahin auch Mitglied.

Für den Zeitwert \(S\) der jährlich als Beitrag zu zahlenden Geldeinheit erhält man daher:]
\[
S\mathord{.}fm\mathord{.}Fm=\rho\mathord{.}fm\mathord{.}F(M+\tfrac{1}{2})+\rho\rho\mathord{.}f(m+1)\mathord{.}F(M+\tfrac{3}{2})+.\ .
\]
\noindent Bezeichnet man also
\[
\psi(m,M)\mathord{.}fm\mathord{.}Fm=\rho f(m+1)F(m+1)+\rho\rho f(m+2)F(m+2)+.\ .\ .
\]
\noindent so ist
\[
\begin{aligned}
Q&=\frac{f(m-\tfrac{1}{24})}{fm}\mathord{.}\frac{F(M-\tfrac{3}{8})}{FM}\mathord{.}\rho^{\frac{1}{4}}\psi(m-\tfrac{1}{24},M-\tfrac{3}{8})\\[5pt]
S&=\frac{f(m-1)}{fm}\mathord{.}\frac{F(M-\tfrac{1}{2})}{FM}\mathord{.}\psi(m-1,M-\tfrac{1}{2})
\end{aligned}
\]
\noindent Schreibt man außerdem
\[
\begin{aligned}
\frac{f(m-1)}{fm}&=gm\\[5pt]
\frac{F(M-1)}{FM}&=GM
\end{aligned}
\]
\noindent so ergibt sich
\[
\begin{aligned}
R&=\tfrac{1}{24}\rho^{\frac{5}{4}}+\rho^{\frac{7}{24}}\varphi m\\
Q&=g(m+\tfrac{23}{48})^{\frac{1}{24}}\mathord{.}G(M+\tfrac{5}{16})^{\frac{3}{8}}\mathord{.}\rho^{\frac{1}{4}}\mathord{.}\psi(m-\tfrac{1}{24},M-\tfrac{3}{8})\\
S&=gm\mathord{.}G(M+\tfrac{1}{4})^{\frac{1}{2}}\mathord{.}\psi(m-1,M-\tfrac{1}{2})
\end{aligned}
\]
\SourceLeaf{193}
\Needspace{17\baselineskip}
Beispiel: Nr. 138 Conradi.\quad \(M=65.02,\quad m=46.08\)
\begin{center}
\fontsize{9}{14}\selectfont\setlength{\tabcolsep}{5pt}
\begin{tabular}{lrr}
&4 Proz.&\(3\tfrac{1}{2}\) Proz.\\
\(\log\varphi m\ .\ .\ .\ .\)&1.12875&1.15233\\
\(\tfrac{7}{24}\log\rho\ .\ .\ .\ .\)&\(-497\)&\(-436\)\\
&13.2979&14.0594\\
\(\tfrac{1}{24}\rho^{\frac{5}{4}}\ .\ .\ .\ .\)&0.0397&399\\\cline{2-3}
\(R=\)&13.3376&14.0993\\\cline{2-3}
für \(Q,\ \log\psi\ .\ .\ .\)&0.80912&0.82183\\
\(\log gG\ .\ .\)&\(+897\)&\(+897\)\\
\(\tfrac{1}{4}\log\rho\ .\ .\ .\)&\(-426\)&\(-374\)\\
\(Q=\)&6.5137&6.7150\\
\(R-Q=\)&6.8239&7.3843\\\hline
für \(S,\ \log\psi\ .\ .\ .\)&0.81325&0.82606\\
\(\log gG\ .\ .\)&\(+1744\)&\(+1744\)\\
\(S=\)&6.7716&6.9743\\\hline
\end{tabular}
\end{center}
\[
\begin{aligned}
\log\rho&=-0.0170333393\quad\text{für 4 Proz.}\\
\log\rho&=-0.0149403498\quad\text{für }3\tfrac{1}{2}\text{ Proz.}
\end{aligned}
\]
\begin{center}
\fontsize{9}{14}\selectfont\setlength{\tabcolsep}{4pt}
\begin{tabular}{c|c}
für \(Q\)&für \(S\)\\
\(\psi(46.04;64.65)\ .\ .\ 18.61\)&\(\psi(45.08;64.52)\ .\ .\ 19.44\)\\
18.61&19.44\\
\begin{tabular}{r||r|r}64&0.82079&0.83374\\65&0.80284&0.81540\end{tabular}&\begin{tabular}{r|r}0.82251&0.83552\\0.80470&0.81732\end{tabular}\\
\(g(46.56)\ .\ .\ .\ 25\)&\(g(46.08)\ .\ .\ .\ 588\)\\
\(G(65.33)\ .\ .\ .\ 872\)&\(G(65.27)\ .\ .\ .\ 1156\)
\end{tabular}
\end{center}

\noindent\hspace*{1.2em} Bei der Aufstellung dieser Tafeln hat \textsc{Gauss} seine fünfstellige Tafel zur Berechnung des Logarithmus der Summe von Größen benutzt, die nicht selbst, sondern nur durch ihre Logarithmen gegeben sind. Deshalb hat er bei jedem Zinssatz und jedem Altersunterschied mit der Bestimmung der Rentenwerte für die höchsten Lebensjahre begonnen. Die einzelnen Zahlenangaben können aus diesem Grund um einzelne Einheiten der fünften Dezimalstelle der Logarithmen ungenau sein, auch abgesehen von der Verbesserung, die die Sterblichkeitstafel seitdem bereits durch erweiterte Beobachtungen der Preußischen Witwenkasse erfahren hat.

Einige Rechenfehler, auf die ich durch die Bildung der Quotienten zwischen den \(3\tfrac{1}{2}\)- und 4-prozentigen Rentenwerten und der Unterschiede aufeinanderfolgender Quotienten aufmerksam geworden bin, habe ich beim Abdruck berichtigt. In Einheiten der fünften Dezimalstelle des Logarithmus betragen diese Fehler an den Stellen, an denen sie entstehen: \(+20\) für das 77. Lebensjahr der Frau in ihren Leibrentenwerten bei 4 Prozent, ferner für das 71. und 93. Lebensjahr des Mannes und die jeweiligen Altersunterschiede der Frau von \(+1\) und 0 Jahren bei \(3\tfrac{1}{2}\) Prozent; \(+10\) für das 76. Lebensjahr des Mannes in seinem Leibrentenwert bei \(3\tfrac{1}{2}\) Prozent und ebenso viel für das 79. Lebensjahr des Mannes und den Altersunterschied der Frau von \(-9\) Jahren bei 4 Prozent; \(-10\) für das 28., 68., 91., 94. und 94. Lebensjahr des Mannes und die jeweiligen Altersunterschiede von \(-8\), \(-13\), \(-11\), \(-2\), und \(-14\) Jahren bei den jeweiligen Prozentsätzen \(4.4.3\tfrac{1}{2}.4\) und \(3\tfrac{1}{2}\). Diese und einige andere kleinere Rechenfehler haben die Bestimmung der Rentenwerte für die unmittelbar jüngeren Altersjahre etwas beeinflusst. Dieser Einfluss verschwindet allmählich und im äußersten Fall erst am Ende des zweiten Jahrzehnts. Die Zahlenwerte der einfachen Leibrenten sind aus den Logarithmen abgeleitet und mussten nach deren angegebener Berichtigung hier ebenfalls entsprechend geändert werden.

Die bei der Anwendung der Tafeln zu verwendenden Formeln und die zugehörigen Rechenbeispiele sind den verstreuten Notizen auf einzelnen Blättern entnommen und hier durch einige Einschübe erläutert
\begin{flushright}\textsc{Schering.}\end{flushright}
\begin{center}\rule{.3\linewidth}{.3pt}\end{center}

\clearpage
\SourceLeaf{194}
\thispagestyle{empty}
\pdfbookmark[0]{Allgemeine Lösung der Aufgabe, die Teile einer gegebenen Fläche auf eine andere abzubilden}{de-abbildung}\hypertarget{de-abbildung}{}\zlabel{de-abbildung}
\vspace*{.35in}
\begin{center}
{\large ALLGEMEINE LÖSUNG DER AUFGABE}\par\bigskip
{\Large DIE TEILE EINER GEGEBENEN FLÄCHE}\par\bigskip
AUF EINE ANDERE GEGEBENE FLÄCHE SO ABZUBILDEN\par\bigskip
DASS DIE ABBILDUNG DEM ABGEBILDETEN\par\bigskip
IN DEN KLEINSTEN TEILEN ÄHNLICH WIRD\par\vspace{28pt}
VON\par\vspace{28pt}
{\large CARL FRIEDRICH GAUSS}\par\vspace{30pt}
{\small ALS ANTWORT AUF DIE VON DER KÖNIGLICHEN GESELLSCHAFT DER WISSENSCHAFTEN\par
IN KOPENHAGEN FÜR MDCCCXXII GESTELLTE PREISFRAGE.}\par\bigskip
\end{center}
\begin{flushright}‘Von diesen aus wird der Weg zu Größerem gebahnt.’\end{flushright}
\vfill
\begin{center}
\rule{.8\linewidth}{.3pt}\par\smallskip
Astronomische Abhandlungen herausgegeben von H. C. \textsc{Schumacher}.\par
Drittes Heft. Altona 1825.\par\smallskip
\rule{.8\linewidth}{.3pt}
\end{center}
\clearpage
\SourceLeaf{196}
\fancyhead[L]{\small ALLGEMEINE LÖSUNG DER AUFGABE}
\pdfbookmark[1]{Vorrede, Dezember 1822}{de-abbildung-vorrede}
Der Verfasser dieser Abhandlung glaubte, die zweimalige Wahl der Aufgabe, die ihren Gegenstand bildet, als Beweis für die Wichtigkeit ansehen zu müssen, die die Königliche Gesellschaft ihr beimisst. Das ermutigte ihn, ihr seine schon vor längerer Zeit gefundene Lösung vorzulegen; sonst hätte ihn die späte Kenntnis der Preisfrage davon abgehalten. Er bedauert, dass dieser Umstand ihn gezwungen hat, sich fast ausschließlich auf das Wesentliche und auf Hinweise zu einigen naheliegenden Anwendungen bei Kartenprojektionen und in der höheren Geodäsie zu beschränken. Ohne den nahen Abgabetermin hätte er gern einige Nebenfragen weiterentwickelt und die vielfältigen Anwendungen in der höheren Geodäsie ausführlich ausgearbeitet; dies muss er sich nun für eine andere Zeit und einen anderen Ort vorbehalten.

Im Dezember 1822.
\begin{center}\rule{.3\linewidth}{.3pt}\end{center}
\clearpage
\SourceLeaf{198}
\begin{center}
{\large ALLGEMEINE LÖSUNG DER AUFGABE}\par\bigskip
DIE TEILE EINER GEGEBENEN FLÄCHE\par\medskip
AUF EINE ANDERE GEGEBENE FLÄCHE SO ABZUBILDEN\par\medskip
DASS DIE ABBILDUNG DEM ABGEBILDETEN\par\medskip
IN DEN KLEINSTEN TEILEN ÄHNLICH WIRD.\par\bigskip
\rule{.25\linewidth}{.3pt}
\end{center}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{de-abbildung-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\Article{1}
Die Natur einer gekrümmten Fläche wird durch eine Gleichung zwischen den Koordinaten \(x,y,z\) jedes ihrer Punkte bestimmt. Aufgrund dieser Gleichung kann jede dieser drei veränderlichen Größen als Funktion der beiden anderen betrachtet werden. Noch allgemeiner ist es, zwei weitere veränderliche Größen \(t,u\) einzuführen und jede der Größen \(x,y,z\) als Funktion von \(t\) und \(u\) darzustellen; dabei gehören, zumindest allgemein gesprochen, bestimmte Werte von \(t\) und \(u\) stets zu einem bestimmten Punkt der Oberfläche und umgekehrt.

\Article{2}
Für eine zweite gekrümmte Fläche sollen \(X,Y,Z,T,U\) entsprechende Bedeutungen haben wie jeweils \(x,y,z,t,u\) für die erste.

\Article{3}
Die erste Fläche auf die zweite \textit{abzubilden} heißt, eine Regel festzulegen, nach der jedem Punkt der ersten Fläche ein bestimmter Punkt der zweiten entsprechen soll. Das geschieht, indem \(T\) und \(U\) bestimmten Funktionen der beiden veränderlichen Größen \(t\) und \(u\) gleichgesetzt werden.
\SourceLeaf{199}
Soll die Abbildung bestimmte Bedingungen erfüllen, so dürfen diese Funktionen nicht mehr beliebig sein. Da dadurch auch \(X,Y,Z\) zu Funktionen von \(t\) und \(u\) werden, müssen diese Funktionen neben der Bedingung, die die Natur der zweiten Fläche vorschreibt, auch die Bedingung erfüllen, die für die Abbildung gelten soll.

\Article{4}
Die Aufgabe der Königlichen Gesellschaft der Wissenschaften verlangt, dass die Abbildung dem Abgebildeten in den kleinsten Teilen ähnlich sein soll. Zunächst ist diese Bedingung analytisch auszudrücken.

Durch Differentiation der Funktionen von \(t,u\), durch die \(x,\allowbreak y,\allowbreak z,\allowbreak X,\allowbreak Y,\allowbreak Z\) ausgedrückt werden, mögen die folgenden Gleichungen entstehen:
\[
\begin{aligned}
\mathrm{d}x&=a\,\mathrm{d}t+a^{\prime}\,\mathrm{d}u\\
\mathrm{d}y&=b\,\mathrm{d}t+b^{\prime}\,\mathrm{d}u\\
\mathrm{d}z&=c\,\mathrm{d}t+c^{\prime}\,\mathrm{d}u\\
\mathrm{d}X&=A\,\mathrm{d}t+A^{\prime}\,\mathrm{d}u\\
\mathrm{d}Y&=B\,\mathrm{d}t+B^{\prime}\,\mathrm{d}u\\
\mathrm{d}Z&=C\,\mathrm{d}t+C^{\prime}\,\mathrm{d}u
\end{aligned}
\]
\noindent Die vorgeschriebene Bedingung verlangt erstens, dass alle unendlich kleinen Linien, die von einem Punkt der ersten Fläche ausgehen und in ihr liegen, den entsprechenden Linien der zweiten Fläche proportional sind, und zweitens, dass die ersteren untereinander dieselben Winkel bilden wie die letzteren.

Ein solches Linienelement auf der ersten Fläche ist
\[
\begin{aligned}
={}&\BareRoot{\bigl((aa+bb+cc)\mathrm{d}t^2+2(aa^{\prime}+bb^{\prime}+cc^{\prime})\mathrm{d}t\mathord{.}\mathrm{d}u}\\
&\qquad+(a^{\prime}a^{\prime}+b^{\prime}b^{\prime}+c^{\prime}c^{\prime})\mathrm{d}u^2\bigr)
\end{aligned}
\]
\noindent und das entsprechende auf der zweiten Fläche
\[
\begin{aligned}
={}&\BareRoot{\bigl((AA+BB+CC)\mathrm{d}t^2+2(AA^{\prime}+BB^{\prime}+CC^{\prime})\mathrm{d}t\mathord{.}\mathrm{d}u}\\
&\qquad+(A^{\prime}A^{\prime}+B^{\prime}B^{\prime}+C^{\prime}C^{\prime})\mathrm{d}u^2\bigr).
\end{aligned}
\]
\noindent Sollen beide unabhängig von \(\mathrm{d}t\) und \(\mathrm{d}u\) in einem bestimmten Verhältnis zueinander stehen, so müssen offenbar die drei Größen
\[
aa+bb+cc,\quad aa^{\prime}+bb^{\prime}+cc^{\prime},\quad a^{\prime}a^{\prime}+b^{\prime}b^{\prime}+c^{\prime}c^{\prime}
\]
\noindent jeweils den folgenden drei Größen proportional sein:
\SourceLeaf{200}
\[
AA+BB+CC,\quad AA^{\prime}+BB^{\prime}+CC^{\prime},\quad A^{\prime}A^{\prime}+B^{\prime}B^{\prime}+C^{\prime}C^{\prime}
\]
\noindent Wenn den Endpunkten eines zweiten Elements auf der ersten Fläche die Werte
\[
t,u\quad\text{und}\quad t+\delta t,u+\delta u
\]
\noindent entsprechen, so ist der Kosinus des Winkels, den es mit dem ersten Element bildet,
\[
=\frac{\begin{gathered}(a\,\mathrm{d}t+a^{\prime}\,\mathrm{d}u)(a\delta t+a^{\prime}\delta u)+(b\,\mathrm{d}t+b^{\prime}\,\mathrm{d}u)(b\delta t+b^{\prime}\delta u)\\+(c\,\mathrm{d}t+c^{\prime}\,\mathrm{d}u)(c\delta t+c^{\prime}\delta u)\end{gathered}}{\begin{gathered}\BareRoot{((a\,\mathrm{d}t+a^{\prime}\,\mathrm{d}u)^2+(b\,\mathrm{d}t+b^{\prime}\,\mathrm{d}u)^2+(c\,\mathrm{d}t+c^{\prime}\,\mathrm{d}u)^2)}\\\mathord{.}((a\delta t+a^{\prime}\delta u)^2+(b\delta t+b^{\prime}\delta u)^2+(c\delta t+c^{\prime}\delta u)^2)\end{gathered}}
\]
\noindent und für den Kosinus des Winkels zwischen den entsprechenden Elementen auf der zweiten Fläche ergibt sich ein ganz ähnlicher Ausdruck, wenn nur \(a,b,c,a^{\prime},b^{\prime},c^{\prime}\) durch \(A,B,C,A^{\prime},B^{\prime},C^{\prime}\) ersetzt werden. Offenbar werden beide Ausdrücke gleich, wenn die obige Proportionalität gilt. Damit ist die zweite Bedingung bereits in der ersten enthalten, was auch bei einigem Nachdenken von selbst klar wird.

Der analytische Ausdruck der Bedingung unserer Aufgabe lautet demnach, dass
\[
\frac{AA+BB+CC}{aa+bb+cc}=\frac{AA^{\prime}+BB^{\prime}+CC^{\prime}}{aa^{\prime}+bb^{\prime}+cc^{\prime}}=\frac{A^{\prime}A^{\prime}+B^{\prime}B^{\prime}+C^{\prime}C^{\prime}}{a^{\prime}a^{\prime}+b^{\prime}b^{\prime}+c^{\prime}c^{\prime}}
\]
\noindent gelten muss. Dies wird eine endliche Funktion von \(t\) und \(u\) sein, die wir \(=mm\) setzen wollen. Dann drückt \(m\) das Verhältnis aus, in dem die linearen Größen auf der ersten Fläche in ihrer Abbildung auf der zweiten vergrößert oder verkleinert werden (je nachdem, ob \(m\) größer oder kleiner als 1 ist). Dieses Verhältnis wird im Allgemeinen von Stelle zu Stelle verschieden sein: Im besonderen Fall, dass \(m\) konstant ist, besteht auch in den endlichen Teilen eine vollkommene Ähnlichkeit, und wenn darüber hinaus \(m=1\) ist, besteht eine vollkommene Gleichheit, und die eine Fläche lässt sich auf die andere abwickeln.

\Article{5}
Der Kürze halber setzen wir
\[
\begin{aligned}
(aa+bb+cc)\mathrm{d}t^2+2(aa^{\prime}+bb^{\prime}+cc^{\prime})\mathrm{d}t\mathord{.}\mathrm{d}u&\\
+(a^{\prime}a^{\prime}+b^{\prime}b^{\prime}+c^{\prime}c^{\prime})\mathrm{d}u^2&=\omega
\end{aligned}
\]
\noindent und bemerken, dass die Differentialgleichung \(\omega=0\) \textit{zwei} Integrationen zulässt. Zerlegt man nämlich das Trinom \(\omega\) in zwei Faktoren, die in
\SourceLeaf{201}
\(\mathrm{d}t\) und \(\mathrm{d}u\) linear sind, so muss entweder der eine oder der andere Faktor \(=0\) werden, was zwei verschiedene Integrationen ergibt. Die eine Integration wird der Gleichung
\[
\begin{aligned}
0={}&(aa+bb+cc)\mathrm{d}t\\
&+\bigl\{aa^{\prime}+bb^{\prime}+cc^{\prime}+i\BareRoot{\bigl((aa+bb+cc)(a^{\prime}a^{\prime}+b^{\prime}b^{\prime}+c^{\prime}c^{\prime})}\\
&\qquad-(aa^{\prime}+bb^{\prime}+cc^{\prime})^2\bigr)\bigr\}\mathrm{d}u
\end{aligned}
\]
\noindent entsprechen (wobei \(i\) der Kürze halber für \(\BareRoot{-1}\) geschrieben ist, da man sich leicht davon überzeugt, dass der irrationale Teil des Ausdrucks imaginär werden muss); die andere entspricht einer ganz ähnlichen Gleichung, in der nur \(i\) durch \(-i\) ersetzt wird. Lautet also das Integral der ersten Gleichung
\[
p+iq=\text{Const.}
\]
\noindent wobei \(p\) und \(q\) reelle Funktionen von \(t\) und \(u\) bezeichnen, so lautet das andere Integral
\[
p-iq=\text{Const.}
\]
\noindent und aus der Natur der Sache folgt, dass
\[
(\mathrm{d}p+i\,\mathrm{d}q)\mathord{.}(\mathrm{d}p-i\,\mathrm{d}q)\quad\text{oder}\quad\mathrm{d}p^2+\mathrm{d}q^2
\]
\noindent ein Faktor von \(\omega\) sein muss, oder dass
\[
\omega=n(\mathrm{d}p^2+\mathrm{d}q^2)
\]
\noindent gelten muss, wobei \(n\) eine endliche Funktion von \(t\) und \(u\) ist.

Wir wollen nun das Trinom, in das
\[
\mathrm{d}X^2+\mathrm{d}Y^2+\mathrm{d}Z^2
\]
\noindent übergeht, wenn für \(\mathrm{d}X,\mathrm{d}Y,\mathrm{d}Z\) die durch \(T,U,\mathrm{d}T,\mathrm{d}U\) ausgedrückten Werte eingesetzt werden, mit \(\Omega\) bezeichnen und annehmen, dass wie zuvor die beiden Integrale der Gleichung \(\Omega=0\) lauten:
\[
\begin{aligned}
P+iQ&=\text{Const.}\\
P-iQ&=\text{Const.}
\end{aligned}
\]
\noindent und
\[
\Omega=N(\mathrm{d}P^2+\mathrm{d}Q^2)
\]
\noindent wobei \(P,Q,N\) reelle Funktionen von \(T\) und \(U\) bezeichnen.
\par\indent\SourceLeaf{202}%
Diese Integrationen lassen sich (wenn man von den allgemeinen Schwierigkeiten der Integration absieht) offenbar vor der Lösung unserer Hauptaufgabe ausführen.

Werden nun für \(T,U\) solche Funktionen von \(t,u\) eingesetzt, die die Bedingung unserer Hauptaufgabe erfüllen, so geht \(\Omega\) in \(mm\omega\) über, und es ergibt sich
\[
\frac{(\mathrm{d}P+i\,\mathrm{d}Q)\mathord{.}(\mathrm{d}P-i\,\mathrm{d}Q)}{(\mathrm{d}p+i\,\mathrm{d}q)\mathord{.}(\mathrm{d}p-i\,\mathrm{d}q)}=\frac{mmn}{N}
\]
\noindent Man sieht aber leicht, dass der Zähler auf der ersten Seite dieser Gleichung nur dann durch den Nenner teilbar sein kann, wenn
\[
\begin{aligned}
&\text{entweder }\mathrm{d}P+i\,\mathrm{d}Q\text{ durch }\mathrm{d}p+i\,\mathrm{d}q,\text{ und }\mathrm{d}P-i\,\mathrm{d}Q\text{ durch }\mathrm{d}p-i\,\mathrm{d}q,\\
&\text{oder }\mathrm{d}P+i\,\mathrm{d}Q\text{ durch }\mathrm{d}p-i\,\mathrm{d}q,\text{ und }\mathrm{d}P-i\,\mathrm{d}Q\text{ durch }\mathrm{d}p+i\,\mathrm{d}q
\end{aligned}
\]
\noindent die angegebenen Teilbarkeiten gelten. Im ersten Fall verschwindet demnach \(\mathrm{d}P+i\,\mathrm{d}Q\), wenn \(\mathrm{d}p+i\,\mathrm{d}q=0\), oder \(P+iQ\) wird konstant, wenn \(p+iq\) als konstant angenommen wird; das heißt, \(P+iQ\) ist nur eine Funktion von \(p+iq\) und ebenso \(P-iQ\) eine Funktion von \(p-iq\). Im anderen Fall ist \(P+iQ\) eine Funktion von \(p-iq\) und \(P-iQ\) eine Funktion von \(p+iq\). Es ist leicht einzusehen, dass diese Folgerungen auch umgekehrt gelten, nämlich dass, wenn für \(P+iQ,P-iQ\) Funktionen von \(p+iq,p-iq\) (entweder jeweils in der angegebenen oder in umgekehrter Reihenfolge) angenommen werden. die endliche Teilbarkeit von \(\Omega\) durch \(\omega\) und damit die oben als notwendig erkannte Proportionalität vorliegt.

Man überzeugt sich außerdem leicht davon, dass, wenn zum Beispiel
\[
\begin{aligned}
P+iQ&=f(p+iq)\\
P-iQ&=f^{\prime}(p-iq)
\end{aligned}
\]
\noindent gesetzt werden, die Beschaffenheit der Funktion \(f^{\prime}\) schon durch die von \(f\) bestimmt ist. Wenn nämlich unter den konstanten Größen, die diese enthalten kann, nur reelle vorkommen, muss die andere Funktion \(f^{\prime}\) mit \(f\) ganz identisch sein, damit reellen Werten von \(p,q\) stets reelle Werte von \(P,Q\) entsprechen. Andernfalls unterscheidet sich \(f^{\prime}\) von \(f\) nur darin, dass in den imaginären Elementen von \(f\) anstelle von \(i\) überall das entgegengesetzte \(-i\) gesetzt werden muss.

Man erhält sodann
\SourceLeaf{203}
\[
\begin{aligned}
P&=\tfrac{1}{2}f(p+iq)+\tfrac{1}{2}f^{\prime}(p-iq)\\
iQ&=\tfrac{1}{2}f(p+iq)-\tfrac{1}{2}f^{\prime}(p-iq)
\end{aligned}
\]
\noindent oder, was dasselbe ist: Wenn die Funktion \(f\) ganz beliebig gewählt wird (nach Wunsch auch mit konstanten imaginären Elementen), setzt man \(P\) gleich dem reellen Teil und \(iQ\) (bei der zweiten Lösung \(-iQ\)) gleich dem imaginären Teil von \(f(p+iq)\). Daraus werden dann durch Elimination \(T\) und \(U\) als Funktionen von \(t\) und \(u\) dargestellt. Damit ist die gestellte Aufgabe ganz allgemein und vollständig gelöst.

\Article{6}
Bezeichnet \(p^{\prime}+iq^{\prime}\) eine beliebige fest gewählte Funktion von \(p+iq\) (wobei \(p^{\prime},q^{\prime}\) reelle Funktionen von \(p,q\) sind), so sieht man leicht, dass auch
\[
p^{\prime}+iq^{\prime}=\text{Const.}\quad\text{und}\quad p^{\prime}-iq^{\prime}=\text{Const.}
\]
\noindent die Integrale der Differentialgleichung \(\omega=0\) darstellen. Tatsächlich sind diese jeweils mit den obigen Gleichungen
\[
p+iq=\text{Const.}\quad\text{und}\quad p-iq=\text{Const.}
\]
\noindent völlig gleichbedeutend. Ebenso sind die Integrale der Differentialgleichung \(\Omega=0\)
\[
P^{\prime}+iQ^{\prime}=\text{Const.}\quad\text{und}\quad P^{\prime}-iQ^{\prime}=\text{Const.}
\]
\noindent mit den obigen Gleichungen
\[
P+iQ=\text{Const.}\quad\text{und}\quad P-iQ=\text{Const.}
\]
\noindent völlig gleichbedeutend, wenn \(P^{\prime}+iQ^{\prime}\) eine beliebige fest gewählte Funktion von \(P+iQ\) bezeichnet (wobei \(P^{\prime},Q^{\prime}\) reelle Funktionen von \(P,Q\) sind). Daraus folgt, dass in der allgemeinen Lösung unserer Aufgabe, die wir im vorhergehenden Artikel gegeben haben, auch \(p^{\prime},q^{\prime}\) an die Stelle von \(p,q\) und entsprechend \(P^{\prime},Q^{\prime}\) an die Stelle von \(P,Q\) treten können. Eine solche Änderung macht die Lösung zwar nicht allgemeiner, doch kann für die Anwendung bisweilen die eine Form für den einen und die andere für einen anderen Zweck bequemer sein.
\SourceLeaf{204}
\Article{7}
Bezeichnet man die Funktionen, die durch Differentiation der beliebigen Funktionen \(f,f^{\prime}\) entstehen, mit \(\varphi\) beziehungsweise \(\varphi^{\prime}\), sodass \(\mathrm{d}\mathord{.}f\upsilon=\varphi\upsilon\mathord{.}\mathrm{d}\upsilon\), \(\mathrm{d}\mathord{.}f^{\prime}\upsilon=\varphi^{\prime}\upsilon\mathord{.}\mathrm{d}\upsilon\), dann folgt aus unserer allgemeinen Lösung
\[
\frac{\mathrm{d}P+i\,\mathrm{d}Q}{\mathrm{d}p+i\,\mathrm{d}q}=\varphi(p+iq),\qquad
\frac{\mathrm{d}P-i\,\mathrm{d}Q}{\mathrm{d}p-i\,\mathrm{d}q}=\varphi^{\prime}(p-iq)
\]
\noindent also
\[
\frac{mmn}{N}=\varphi(p+iq)\mathord{.}\varphi^{\prime}(p-iq)
\]
\noindent Das Vergrößerungsverhältnis bestimmt sich daher durch die Formel
\[
m=\BareRoot{\Bigl\{\frac{\mathrm{d}p^2+\mathrm{d}q^2}{\omega}\mathord{.}\frac{\Omega}{\mathrm{d}P^2+\mathrm{d}Q^2}\mathord{.}\varphi(p+iq)\mathord{.}\varphi^{\prime}(p-iq)\Bigr\}}
\]

\Article{8}
Wir wollen nun unsere allgemeine Lösung noch an einigen Beispielen erläutern. So lässt sich am besten zeigen, wie man die Lösung anwendet und welcher Art einige weitere dabei zu berücksichtigende Umstände sind.

Zunächst seien beide Flächen Ebenen. Dann können wir
\[
\begin{aligned}
x&=t,&y&=u,&z&=0\\
X&=T,&Y&=U,&Z&=0
\end{aligned}
\]
\noindent setzen. Die Differentialgleichung
\[
\omega=\mathrm{d}t^2+\mathrm{d}u^2=0
\]
\noindent liefert hier die beiden Integrale
\[
t+iu=\text{Const.},\quad t-iu=\text{Const.}
\]
\noindent Ebenso lauten die beiden Integrale der Gleichung \(\Omega=\mathrm{d}T^2+\mathrm{d}U^2=0\)
\[
T+iU=\text{Const.},\quad T-iU=\text{Const.}
\]
\noindent Die beiden allgemeinen Lösungen der Aufgabe sind demnach
\[
\begin{aligned}
\mathrm{I.}\quad&T+iU=f(t+iu),\quad T-iU=f^{\prime}(t-iu)\\
\mathrm{II.}\quad&T+iU=f(t-iu),\quad T-iU=f^{\prime}(t+iu).
\end{aligned}
\]
\par\indent\SourceLeaf{205}%
Dieses Ergebnis lässt sich auch so ausdrücken. Wenn das Zeichen \(f\) für eine beliebige Funktion steht, nimmt man den Realteil von \(f(x+iy)\) für \(X\) und den Imaginärteil unter Weglassung des Faktors \(i\) entweder für \(Y\) oder für \(-Y\).

Verwendet man die Zeichen \(\varphi,\varphi^{\prime}\) in der Bedeutung von Artikel 7 und setzt
\[
\varphi(x+iy)=\xi+i\eta,\quad\varphi^{\prime}(x-iy)=\xi-i\eta
\]
\noindent wobei \(\xi\) und \(\eta\) offenbar reelle Funktionen von \(x\) und \(y\) sind, so erhält man in der \textit{ersten} Lösung
\[
\begin{aligned}
\mathrm{d}X+i\,\mathrm{d}Y&=(\xi+i\eta)(\mathrm{d}x+i\,\mathrm{d}y)\\
\mathrm{d}X-i\,\mathrm{d}Y&=(\xi-i\eta)(\mathrm{d}x-i\,\mathrm{d}y)
\end{aligned}
\]
\noindent und folglich
\[
\begin{aligned}
\mathrm{d}X&=\xi\,\mathrm{d}x-\eta\,\mathrm{d}y\\
\mathrm{d}Y&=\eta\,\mathrm{d}x+\xi\,\mathrm{d}y
\end{aligned}
\]
\noindent Setzt man nun
\[
\begin{aligned}
\xi&=\sigma\mathord{.}\cos\gamma,&\eta&=\sigma\mathord{.}\sin\gamma\\
\mathrm{d}x&=\mathrm{d}s\mathord{.}\cos g,&\mathrm{d}y&=\mathrm{d}s\mathord{.}\sin g\\
\mathrm{d}X&=\mathrm{d}S\mathord{.}\cos G,&\mathrm{d}Y&=\mathrm{d}S\mathord{.}\sin G
\end{aligned}
\]
\noindent sodass \(\mathrm{d}s\) ein Linienelement in der ersten Ebene, \(g\) seine Neigung gegen die Abszissenachse, \(\mathrm{d}S\) das entsprechende Linienelement in der zweiten Ebene und \(G\) seine Neigung gegen die Abszissenachse bezeichnet, so liefern die obigen Gleichungen
\[
\begin{aligned}
\mathrm{d}S\mathord{.}\cos G&=\sigma\mathord{.}\mathrm{d}s\mathord{.}\cos(g+\gamma)\\
\mathrm{d}S\mathord{.}\sin G&=\sigma\mathord{.}\mathrm{d}s\mathord{.}\sin(g+\gamma)
\end{aligned}
\]
\noindent und folglich, wenn man. was zulässig ist, \(\sigma\) als positiv betrachtet,
\[
\mathrm{d}S=\sigma\mathord{.}\mathrm{d}s,\quad G=g+\gamma
\]
\noindent Man sieht also (in Übereinstimmung mit Artikel 7), dass \(\sigma\) das Vergrößerungsverhältnis des Elements \(\mathrm{d}s\) in seiner Abbildung \(\mathrm{d}S\) angibt und. wie es sein soll, von \(g\) unabhängig ist. Ebenso zeigt die Unabhängigkeit des Winkels \(\gamma\) von \(g\), dass alle von einem Punkt ausgehenden Linienelemente in der ersten Ebene
\SourceLeaf{206}
durch Elemente in der zweiten Ebene abgebildet werden, die miteinander dieselben Winkel bilden wie jene, und zwar, wie wir hinzufügen können, \textit{im gleichen Sinn}.

Wählt man für \(f\) eine lineare Funktion, sodass \(f\upsilon=A+B\upsilon\) gilt, wobei die konstanten Koeffizienten die Form
\[
A=a+bi,\quad B=c+ei
\]
\noindent haben, so erhält man
\[
\varphi\upsilon=B=c+ei
\]
\noindent und somit
\[
\sigma=\BareRoot{(cc+ee)},\quad\gamma=\mathrm{Arc.}\,\mathrm{tang}\frac{e}{c}
\]
\noindent Das Vergrößerungsverhältnis ist folglich in allen Punkten konstant, und die Abbildung ist dem Abgebildeten in jeder Hinsicht ähnlich.

Für jede andere Funktion \(f\) ist das Vergrößerungsverhältnis, wie sich leicht zeigen lässt, veränderlich. Die Ähnlichkeit kann daher nur in den kleinsten Teilen bestehen.

Sind für eine bestimmte Anzahl gegebener Punkte der ersten Ebene die entsprechenden Positionen in der Abbildung vorgegeben, so lässt sich mit der üblichen Interpolationsmethode leicht die einfachste algebraische Funktion \(f\) finden, die diese Bedingung erfüllt. Bezeichnet man die Werte von \(x+iy\) an den gegebenen Punkten mit \(a,b,c\) usw. und die entsprechenden Werte von \(X+iY\) mit \(A,B,C\) usw., so muss man
\[
\begin{aligned}
f\upsilon={}&\frac{(\upsilon-b)(\upsilon-c).\ .\ .}{(a-b)(a-c).\ .\ .}\mathord{.}A
+\frac{(\upsilon-a)(\upsilon-c).\ .\ .}{(b-a)(b-c).\ .\ .}\mathord{.}B\\
&+\frac{(\upsilon-a)(\upsilon-b).\ .\ .}{(c-a)(c-b).\ .\ .}\mathord{.}C+\text{etc.}
\end{aligned}
\]
\noindent setzen. Das ist eine algebraische Funktion von \(\upsilon\), deren Grad um eins kleiner ist als die Anzahl der vorgegebenen Punkte. Bei zwei Punkten wird die Funktion linear, sodass vollständige Ähnlichkeit besteht.

Dieses Verfahren ist in der Geodäsie nützlich. Kennt man die richtige Lage einer Anzahl von Punkten, so lässt sich damit eine Karte verbessern, die auf mittelmäßigen Messungen beruht und in den feinen Einzelheiten gut, im Ganzen aber etwas verzerrt ist. Es versteht sich jedoch, dass man bei einer solchen Umformung nicht weit über das Gebiet hinausgehen darf, das diese Punkte umschließen.

Führt man die \textit{zweite} Lösung auf dieselbe Weise durch, so zeigt sich als einziger Unterschied, dass die Ähnlichkeit seitenverkehrt ist. Die Elemente in der Abbildung bilden miteinander zwar ebenso große Winkel wie im Abgebildeten, aber im entgegengesetzten Sinn, sodass
\SourceLeaf{207}
dort rechts liegt, was hier links liegt. Dieser Unterschied ist jedoch unwesentlich und verschwindet, wenn man in einer der Ebenen die zuvor als obere betrachtete Seite zur unteren macht. Diese letzte Bemerkung gilt immer, wenn eine der beiden Flächen eine Ebene ist. Deshalb können wir uns in den folgenden Beispielen dieser Art auf die erste Lösung beschränken.

\Article{9}
Als zweites Beispiel wollen wir nun die Abbildung der Fläche eines geraden Kegels in der Ebene betrachten. Für die Kegelfläche nehmen wir die Gleichung
\[
xx+yy-kkzz=0
\]
\noindent an, wobei wir außerdem
\[
\begin{aligned}
x&=kt\cos u\\
y&=kt\sin u\\
z&=t
\end{aligned}
\]
\noindent und wie zuvor \(X=T,Y=U,Z=0\) setzen.

Die Differentialgleichung
\[
\omega=(kk+1)\mathrm{d}t^2+kktt\,\mathrm{d}u^2=0
\]
\noindent liefert hier die beiden Integrale
\[
\log t\pm i\BareRoot{\frac{kk}{kk+1}}\mathord{.}u=\text{Const.}
\]
\noindent Damit erhalten wir die Lösung
\[
\begin{aligned}
X+iY&=f(\log t+i\BareRoot{\frac{kk}{kk+1}}\mathord{.}u)\\
X-iY&=f^{\prime}(\log t-i\BareRoot{\frac{kk}{kk+1}}\mathord{.}u)
\end{aligned}
\]
\noindent Das heißt, wenn \(f\) eine beliebige Funktion bezeichnet, nehmen wir für \(X\) den Realteil von
\[
f(\log t+i\BareRoot{\frac{kk}{kk+1}}\mathord{.}u)
\]
\noindent und für \(Y\) den Imaginärteil unter Weglassung des Faktors \(i\).
\par\indent\SourceLeaf{208}%
Setzt man für \(f\) zum Beispiel eine Exponentialgröße an, nämlich
\[
f\upsilon=he^{\upsilon}
\]
\noindent wobei \(h\) konstant ist und \(e\) die Basis der hyperbolischen Logarithmen bezeichnet, so erhält man die einfachste Abbildung
\[
X=ht\cos\BareRoot{\frac{kk}{kk+1}}\mathord{.}u,\quad
Y=ht\sin\BareRoot{\frac{kk}{kk+1}}\mathord{.}u
\]

Die Anwendung der Formeln aus Artikel 7 ergibt hier
\[
n=(kk+1)tt,\quad N=1
\]
\noindent und, da \(\varphi\upsilon=\varphi^{\prime}\upsilon=he^{\upsilon}\),
\[
\varphi(\log t+i\BareRoot{\frac{kk}{kk+1}}\mathord{.}u)\mathord{.}\varphi^{\prime}(\log t-i\BareRoot{\frac{kk^{\prime}}{kk+1}}\mathord{.}u)=hhtt
\]
\noindent folglich
\[
m=\frac{h}{\BareRoot{(kk+1)}}
\]
\noindent also einen konstanten Wert. Setzt man außerdem
\[
h=\BareRoot{(kk+1)}
\]
\noindent so wird die Abbildung eine vollkommene Abwicklung.

\Article{10}
Drittens soll die Oberfläche einer Kugel mit dem Radius \(=a\) in der Ebene abgebildet werden. Wir setzen hier
\[
\begin{aligned}
x&=a\cos t\mathord{.}\sin u\\
y&=a\sin t\mathord{.}\sin u\\
z&=a\cos u
\end{aligned}
\]
\noindent woraus wir erhalten
\[
\omega=aa\sin u^2\,\mathrm{d}t^2+aa\,\mathrm{d}u^2
\]
\noindent Aus der Differentialformel \(\omega=0\) folgt daher
\[
\mathrm{d}t\mp i\mathord{.}\frac{\mathrm{d}u}{\sin u}=0
\]
\noindent und durch Integration ergibt sich
\[
t\pm i\log\mathrm{cotang}\tfrac{1}{2}u=\text{Const.}
\]
\par\indent\SourceLeaf{209}%
Wenn wir also mit dem Zeichen \(f\) wieder eine beliebige Funktion bezeichnen, müssen wir \(X\) dem Realteil und \(iY\) dem Imaginärteil von
\[
f(t+i\log\mathrm{cotang}\tfrac{1}{2}u)
\]
\noindent gleichsetzen. Wir wollen einige Sonderfälle dieser allgemeinen Lösung anführen.

Wählt man für \(f\) eine lineare Funktion, indem man \(f\upsilon=k\upsilon\) setzt, so erhält man
\[
X=kt,\quad Y=k\log\mathrm{cotang}\tfrac{1}{2}u
\]
\noindent Auf die Erde angewandt, stimmt dies offensichtlich mit der \textsc{Mercator}-Projektion überein, wenn \(t\) die geografische Länge und \(90^{0}-u\) die Breite bezeichnet. Für das Vergrößerungsverhältnis ergeben die Formeln aus Artikel 7 hier
\[
m=\frac{k}{a\sin u}
\]

Wählt man für \(f\) eine imaginäre Exponentialfunktion und zunächst die einfachste \(f\upsilon=ke^{i\upsilon}\), so erhält man
\[
f(t+i\log\mathrm{cotang}\tfrac{1}{2}u)=ke^{\log\mathrm{tang}\frac{1}{2}u+it}=k\,\mathrm{tang}\tfrac{1}{2}u(\cos t+i\sin t)
\]
\noindent und
\[
X=k\,\mathrm{tang}\tfrac{1}{2}u\mathord{.}\cos t,\quad
Y=k\,\mathrm{tang}\tfrac{1}{2}u\mathord{.}\sin t
\]
\noindent Das ist, wie man leicht sieht, die stereografische Polarprojektion.

Setzt man allgemeiner \(f\upsilon=ke^{i\lambda\upsilon}\), so erhält man
\[
X=k\,\mathrm{tang}\tfrac{1}{2}u^{\lambda}\mathord{.}\cos\lambda t,\quad
Y=k\,\mathrm{tang}\tfrac{1}{2}u^{\lambda}\mathord{.}\sin\lambda t
\]
\noindent Für das Vergrößerungsverhältnis erhalten wir hier
\[
n=aa\sin u^2,\quad N=1,\quad\varphi\upsilon=i\lambda ke^{i\lambda\upsilon}
\]
\noindent und daraus
\[
m=\frac{\lambda k\,\mathrm{tang}\frac{1}{2}u^{\lambda}}{a\sin u}
\]

Man sieht, dass die Abbildung aller Punkte mit konstantem \(u\) auf einem einzigen Kreis liegt und die Abbildung aller Punkte mit konstantem \(t\) auf einer einzigen Geraden. Die Kreise zu den verschiedenen Werten von \(u\) sind konzentrisch. Dies ergibt eine sehr zweckmäßige Kartenprojektion, wenn nur ein Teil der Kugeloberfläche abzubilden ist. Dann wählt man \(\lambda\) am besten so, dass das Vergrößerungsverhältnis für die
\SourceLeaf{210}
äußersten Werte von \(u\) gleich groß wird und dadurch zur Mitte hin seinen kleinsten Wert erreicht. Sind diese äußersten Werte von \(u\) durch \(u^{0}\) und \(u^{\prime}\) gegeben, so muss man folglich setzen
\[
\lambda=\frac{\log\sin u^{\prime}-\log\sin u^{0}}{\log\mathrm{tang}\frac{1}{2}u^{\prime}-\log\mathrm{tang}\frac{1}{2}u^{0}}
\]
\noindent Die Blätter Nr. 19---26 der Sternkarten von Professor \textsc{Harding} sind nach dieser Projektion gezeichnet.

\Article{11}
Die allgemeine Lösung für das im vorigen Artikel behandelte Beispiel lässt sich noch in einer anderen Form angeben. Wegen ihrer Eleganz glauben wir, sie hier hinzufügen zu sollen.

Aus dem in Artikel 6 Dargelegten folgt, da
\[
\mathrm{tang}\tfrac{1}{2}u(\cos t+i\sin t)
\]
\noindent eine Funktion von
\[
t+i\log\mathrm{cotang}\tfrac{1}{2}u
\]
\noindent ist und
\[
\mathrm{tang}\tfrac{1}{2}u(\cos t+i\sin t)=\frac{\sin u\cos t+i\sin u\sin t}{1+\cos u}=\frac{x+iy}{a+z}
\]
\noindent dass sich die allgemeine Lösung auch durch
\[
X+iY=f\frac{x+iy}{a+z},\quad X-iY=f^{\prime}\frac{x-iy}{a+z}
\]
\noindent darstellen lässt. Das heißt, \(X\) muss dem Realteil und \(iY\) dem Imaginärteil von \(f\frac{x+iy}{a+z}\) gleichgesetzt werden, wobei \(f\) eine beliebige Funktion bezeichnet. Anstelle von \(f\frac{x+iy}{a+z}\) kann man, wie man leicht sieht, auch eine beliebige Funktion von \(\frac{y+iz}{a+x}\) oder von \(\frac{z+ix}{a+y}\) nehmen.

\Article{12}
Als viertes Beispiel wollen wir die Abbildung der Oberfläche eines Rotationsellipsoids in der Ebene betrachten. Seien \(a\) und \(b\) die beiden Haupthalbachsen des Ellipsoids, sodass sich die Koordinaten durch
\[
\begin{aligned}
x&=a\cos t\sin u\\
y&=a\sin t\sin u\\
z&=b\cos u
\end{aligned}
\]
\SourceLeaf{211}%
\noindent angeben lassen. Daraus ergibt sich
\[
\omega=aa\sin u^2\,\mathrm{d}t^2+(aa\cos u^2+bb\sin u^2)\mathrm{d}u^2
\]
\noindent und die Differentialformel \(\omega=0\) liefert, wenn wir der Kürze halber \(\BareRoot{(1-\frac{bb}{aa})}=\varepsilon\) setzen, sofern für die Halbachse entlang der Rotationsachse \(b<a\) gilt,
\[
0=\mathrm{d}t\mp i\,\mathrm{d}u\mathord{.}\BareRoot{(\mathrm{cotang}\,u^2+1-\varepsilon\varepsilon)}
\]

Setzt man hier
\[
\BareRoot{(1-\varepsilon\varepsilon)}\mathord{.}\mathrm{tang}\,u=\mathrm{tang}\,w
\]
\noindent wobei bei der Anwendung auf das Erdsphäroid \(90^{0}-w\) die geografische Breite und \(t\) die Länge bezeichnet, so nimmt diese Gleichung die Form
\[
0=\mathrm{d}t\mp i\,\mathrm{d}w\mathord{.}\frac{1-\varepsilon\varepsilon}{(1-\varepsilon\varepsilon\cos w^2)\sin w}
\]
\noindent an. Durch Integration erhält man
\[
\text{Const.}=t\pm i\log\mathord{.}\Bigl\{\mathrm{cotang}\tfrac{1}{2}w\mathord{.}\Bigl(\frac{1-\varepsilon\cos w}{1+\varepsilon\cos w}\Bigr)^{\frac{1}{2}\varepsilon}\Bigr\}
\]
\noindent Ist \(f\) eine beliebige Funktion, so nimmt man daher für \(X\) den Realteil und für \(iY\) den Imaginärteil von
\[
f\Bigl(t+i\log\Bigl\{\mathrm{cotang}\tfrac{1}{2}w\mathord{.}\Bigl(\frac{1-\varepsilon\cos w}{1+\varepsilon\cos w}\Bigr)^{\frac{1}{2}\varepsilon}\Bigr\}\Bigr)
\]
\noindent --- Wählt man für \(f\) eine lineare Funktion, also \(f\upsilon=k\upsilon\), so erhält man
\[
X=kt,\quad Y=k\log\mathrm{cotang}\tfrac{1}{2}w-\tfrac{1}{2}k\varepsilon\log\frac{1+\varepsilon\cos w}{1-\varepsilon\cos w}
\]
\noindent und damit eine zur \textsc{Mercator}-Projektion analoge Projektion.

Wählt man dagegen für \(f\) eine imaginäre Exponentialfunktion \(f\upsilon=ke^{i\lambda\upsilon}\), so erhält man
\[
\begin{aligned}
X&=k\mathord{.}\mathrm{tang}\tfrac{1}{2}w^{\lambda}\mathord{.}\Bigl(\frac{1+\varepsilon\cos w}{1-\varepsilon\cos w}\Bigr)^{\frac{1}{2}\varepsilon\lambda}\mathord{.}\cos\lambda t,\\
Y&=k\,\mathrm{tang}\tfrac{1}{2}w^{\lambda}\mathord{.}\Bigl(\frac{1+\varepsilon\cos w}{1-\varepsilon\cos w}\Bigr)^{\frac{1}{2}\varepsilon\lambda}\mathord{.}\sin\lambda t
\end{aligned}
\]
\noindent Setzt man \(\lambda=1\), so ergibt sich eine zur stereografischen Polarprojektion analoge Projektion. Im Allgemeinen ergibt sich eine sehr zweckmäßige Projektion zur Abbildung eines Teils der Erdoberfläche, wenn ihre Abplattung berücksichtigt werden soll.

Was über den anderen Fall mit \(b>a\) zu sagen ist, lässt sich zwar leicht unmittelbar aus dem Vorhergehenden ableiten. Behält man dieselben
\SourceLeaf{212}
Bezeichnungen bei, so wird \(\varepsilon\) imaginär, aber \((\frac{1+\varepsilon\cos w}{1-\varepsilon\cos w})^{\frac{1}{2}\varepsilon}\) wieder reell. Der Vollständigkeit wegen wollen wir die Formeln für diesen Fall jedoch eigens angeben und gleich zu Beginn \(\BareRoot{(\frac{bb}{aa}-1)}=\eta\) setzen. Dann ist \(w\) aus der Gleichung
\[
\BareRoot{(1+\eta\eta)}\mathord{.}\mathrm{tang}\,u=\mathrm{tang}\,w
\]
\noindent zu bestimmen, und die Differentialgleichung
\[
0=\mathrm{d}t\mp i\,\mathrm{d}w\mathord{.}\frac{1+\eta\eta}{(1+\eta\eta\cos w^2)\sin w}
\]
\noindent liefert das Integral
\[
\text{Const.}=t\pm i(\log\mathrm{cotang}\tfrac{1}{2}w+\eta\,\mathrm{Arc}\,\mathrm{tang}.\,\eta\cos w)
\]
\noindent sodass man \(X\) mit dem Realteil und \(iY\) mit dem Imaginärteil von
\[
f(t+i(\log\mathrm{cotang}\tfrac{1}{2}w+\eta\,\mathrm{Arc}\,\mathrm{tang}.\,\eta\cos w))
\]
\noindent gleichsetzen muss. Die Gegenstücke zu den beiden obigen speziellen Anwendungen ergeben sich unmittelbar daraus. Bei der ersten ist
\[
X=kt,\qquad Y=k\log\mathrm{cotang}\tfrac{1}{2}w+\eta k\,\mathrm{Arc}\,\mathrm{tang}.\,\eta\cos w
\]
\noindent und bei der anderen
\[
\begin{aligned}
X&=k\,\mathrm{tang}\tfrac{1}{2}w^{\lambda}\mathord{.}e^{-\eta\lambda\,\mathrm{Arc}\,\mathrm{tang}.\,\eta\cos w}\mathord{.}\cos\lambda t\\
Y&=k\,\mathrm{tang}\tfrac{1}{2}w^{\lambda}\mathord{.}e^{-\eta\lambda\,\mathrm{Arc}\,\mathrm{tang}.\,\eta\cos w}\mathord{.}\sin\lambda t
\end{aligned}
\]
\noindent zu setzen.

\Article{13}
Als letztes Beispiel wollen wir die allgemeine Abbildung der Oberfläche eines Rotationsellipsoids auf der Kugeloberfläche betrachten. Für das Ellipsoid behalten wir die Bezeichnungen aus dem vorigen Artikel bei. Der Radius der Kugel sei \(=A\), und wir setzen
\[
\begin{aligned}
X&=A\cos T\sin U\\
Y&=A\sin T\sin U\\
Z&=A\cos U
\end{aligned}
\]
\SourceLeaf{213}%
\noindent Wendet man hier die allgemeine Lösung aus Artikel 5 an, so findet man für eine beliebige Funktion \(f\), dass man \(T\) dem Realteil und \(i\log\mathrm{cotang}\tfrac{1}{2}U\) dem Imaginärteil von
\[
f(t+i\log\{\mathrm{cotang}\tfrac{1}{2}w\mathord{.}(\frac{1-\varepsilon\cos w}{1+\varepsilon\cos w})^{\frac{1}{2}\varepsilon}\})
\]
\noindent gleichsetzen muss\footnote{Wir übergehen hier sowohl die zweite Lösung aus Artikel 5, die sich von der obigen nur durch den Austausch von \(-T\) gegen \(+T\) unterscheiden und einer seitenverkehrten Abbildung entsprechen würde, als auch den Fall eines länglichen Ellipsoids. Dessen Behandlung ergibt sich nach dem, was im vorigen Artikel dargelegt wurde, unmittelbar aus der Behandlung des abgeplatteten Ellipsoids.}.

Die einfachste Lösung erhält man, indem man \(f\upsilon=\upsilon\) setzt. Daraus folgt
\[
T=t,\qquad \mathrm{tang}\tfrac{1}{2}U=\mathrm{tang}\tfrac{1}{2}w\mathord{.}(\frac{1+\varepsilon\cos w}{1-\varepsilon\cos w})^{\frac{1}{2}\varepsilon}
\]
\noindent Das ergibt eine für die höhere Geodäsie sehr brauchbare Transformation, deren Verwendung wir hier jedoch nur in wenigen Punkten kurz andeuten können. Wir betrachten die Punkte auf der Oberfläche des Ellipsoids und der Kugel als einander entsprechend, wenn sie dieselbe Länge haben und ihre Breiten \(90^{0}-w\) beziehungsweise \(90^{0}-U\) durch die angegebene Gleichung zusammenhängen. Dann entspricht einem System verhältnismäßig kleiner Dreiecke, die auf der Oberfläche des Sphäroids von kürzesten Linien gebildet werden, ein System von Dreiecken auf der Kugeloberfläche. Die Dreiecke, die für die wirkliche Messung infrage kommen, sind stets verhältnismäßig klein. Die Winkel auf der Kugel sind den entsprechenden Winkeln auf dem Sphäroid \textit{genau} gleich. Die Seiten weichen von Großkreisbögen so wenig ab, dass sie in den meisten Fällen, in denen keine äußerste Genauigkeit verlangt wird, als mit ihnen zusammenfallend betrachtet werden können. Wo die höchste Genauigkeit erforderlich ist, lässt sich die Abweichung vom Großkreis mit einfachen Formeln leicht in der nötigen Genauigkeit berechnen. Nachdem man eine Dreiecksseite auf die Kugeloberfläche richtig übertragen hat, kann man daher das ganze System anhand der Winkel so berechnen, als läge es auf der Kugel selbst, nötigenfalls mit der eben angedeuteten Anpassung. Für alle Punkte des Systems kann man die Werte von \(T\) und \(U\) bestimmen und von den letzteren auf die entsprechenden Werte von \(w\) zurückgehen, am einfachsten mit einer sehr leicht zu erstellenden Hilfstafel.

\par\indent\SourceLeaf{214}%
Ein Dreiecksnetz erstreckt sich immer nur über einen recht begrenzten Teil der Erdoberfläche. Der erwähnte Zweck lässt sich daher noch besser erreichen, wenn man die allgemeine Lösung etwas weiter verallgemeinert und von \(f\upsilon=\upsilon\) zu \(f\upsilon=\upsilon+\text{Const.}\) übergeht. Offensichtlich wäre nichts gewonnen, wenn man dieser Konstanten einen reellen Wert gäbe. Denn dann würden sich \(T\) und \(t\) nur um diese Konstante unterscheiden, und damit wären allein die Ausgangspunkte der Längen verschieden. Ganz anders verhält es sich, wenn man der Konstanten einen imaginären Wert gibt. Setzt man sie \(=-i\log k\), so ergibt sich
\[
T=t,\qquad \mathrm{tang}\tfrac{1}{2}U=k\,\mathrm{tang}\tfrac{1}{2}w\mathord{.}(\frac{1+\varepsilon\cos w}{1-\varepsilon\cos w})^{\frac{1}{2}\varepsilon}
\]
\par\indent Um den zweckmäßigsten Wert von \(k\) zu bestimmen, müssen wir zuerst das Vergrößerungsverhältnis ermitteln.

In der Schreibweise der Artikel 5 und 7 gilt hier
\[
\begin{aligned}
n&=aa\sin u^2\\
N&=AA\sin U^2\\
\varphi\upsilon&=1
\end{aligned}
\]
\par\indent Also gilt
\[
\begin{aligned}
m&=\frac{A\sin U}{a\sin u}=\frac{A\sin U}{a\sin w}\mathord{.}\BareRoot{(1-\varepsilon\varepsilon\cos w^2)}\\
&=\frac{A}{a}\mathord{.}\frac{k(1-\varepsilon\varepsilon\cos w^2)^{\frac{1}{2}+\frac{1}{2}\varepsilon}}{\cos\frac{1}{2}w^2(1-\varepsilon\cos w)^{\varepsilon}+kk\sin\frac{1}{2}w^2(1+\varepsilon\cos w)^{\varepsilon}}
\end{aligned}
\]
\noindent und dieses Verhältnis hängt somit allein von der Breite ab. Die geringstmögliche Abweichung von vollkommener Ähnlichkeit erhält man, wenn man \(k\) so bestimmt, dass \(m\) an den äußersten Breiten gleich große Werte annimmt. Dadurch liegt \(m\) bei der mittleren Breite von selbst sehr nahe an seinem größten oder kleinsten Wert. Bezeichnet man die äußersten Werte von \(w\) mit \(w^{0}\) und \(w^{\prime}\), so erhält man auf diese Weise
\[
k=\BareRoot{\frac{\displaystyle\frac{\cos\frac{1}{2}{w^{0}}^{2}(1-\varepsilon\cos w^{0})^{\varepsilon}}{(1-\varepsilon\varepsilon\cos {w^{0}}^{2})^{\frac{1}{2}+\frac{1}{2}\varepsilon}}-\frac{\cos\frac{1}{2}{w^{\prime}}^{2}(1-\varepsilon\cos w^{\prime})^{\varepsilon}}{(1-\varepsilon\varepsilon\cos {w^{\prime}}^{2})^{\frac{1}{2}+\frac{1}{2}\varepsilon}}}{\displaystyle\frac{\sin\frac{1}{2}{w^{\prime}}^{2}(1+\varepsilon\cos w^{\prime})^{\varepsilon}}{(1-\varepsilon\varepsilon\cos {w^{\prime}}^{2})^{\frac{1}{2}+\frac{1}{2}\varepsilon}}-\frac{\sin\frac{1}{2}{w^{0}}^{2}(1+\varepsilon\cos w^{0})^{\varepsilon}}{(1-\varepsilon\varepsilon\cos {w^{0}}^{2})^{\frac{1}{2}+\frac{1}{2}\varepsilon}}}}
\]
\noindent Um zu ermitteln, bei welcher Breite \(m\) seinen größten oder kleinsten Wert annimmt, verwenden wir
\SourceLeaf{215}%
\[
\begin{aligned}
\frac{\mathrm{d}m}{m}&=\mathrm{cotang}\,U\mathord{.}\mathrm{d}u-\mathrm{cotang}\,w\mathord{.}\mathrm{d}w+\frac{\varepsilon\varepsilon\cos w\mathord{.}\sin w\mathord{.}\mathrm{d}w}{1-\varepsilon\varepsilon\cos w^2}\\
\frac{\mathrm{d}U}{\sin U}&=\frac{\mathrm{d}w}{\sin w}-\frac{\varepsilon\varepsilon\sin w\mathord{.}\mathrm{d}w}{1-\varepsilon\varepsilon\cos w^2}=\frac{(1-\varepsilon\varepsilon)\mathrm{d}w}{(1-\varepsilon\varepsilon\cos w^2)\sin w}
\end{aligned}
\]
\noindent und daraus folgt
\[
\frac{\mathrm{d}m}{m}=\frac{(1-\varepsilon\varepsilon)\mathrm{d}w}{\sin w(1-\varepsilon\varepsilon\cos w^2)}\mathord{.}(\cos U-\cos w)
\]
\noindent Daraus geht hervor, dass \(m\) dort seinen größten oder kleinsten Wert annimmt, wo \(U=w\) gilt. Bezeichnet man den Wert von \(w\) an dieser Stelle mit \(W\), so erhält man
\[
k=(\frac{1-\varepsilon\cos W}{1+\varepsilon\cos W})^{\frac{1}{2}\varepsilon}\quad\text{oder}\quad \cos W=\frac{1-k^{\frac{2}{\varepsilon}}}{\varepsilon(1+k^{\frac{2}{\varepsilon}})}
\]
\noindent Daraus lässt sich \(W\) bestimmen, wenn \(k\) nach der obigen Formel berechnet ist. In der Praxis kommt es jedoch wenig darauf an, dass die Werte von \(m\) an den äußersten Breiten genau übereinstimmen. Man kann sich damit begnügen, für \(90^{0}-W\) ungefähr die mittlere Breite zu wählen und daraus \(k\) abzuleiten. Den allgemeinen Zusammenhang zwischen \(U\) und \(w\) gibt dann die Formel
\[
\mathrm{tang}\tfrac{1}{2}U=\mathrm{tang}\tfrac{1}{2}w\left\{\frac{(1-\varepsilon\cos W)(1+\varepsilon\cos w)}{(1+\varepsilon\cos W)(1-\varepsilon\cos w)}\right\}^{\frac{1}{2}\varepsilon}
\]
\noindent Für die eigentliche Zahlenrechnung ist es jedoch günstiger, Reihen zu verwenden. Man kann ihnen verschiedene Formen geben, auf ihre Entwicklung gehen wir hier aber nicht ein.

Man sieht leicht, dass für \(w<W\) die Ungleichung \(U>w\) gilt, sodass \(\cos U-\cos w\) und damit auch \(\frac{\mathrm{d}m}{\mathrm{d}w}\) negativ sind. Für \(w>W\) gilt \(U<w\), sodass \(\frac{\mathrm{d}m}{\mathrm{d}w}\) positiv ist. Daher ist klar, dass für \(w=U=W\) der Wert von \(m\) stets ein Minimum annimmt, und zwar
\[
=\frac{A}{a}\BareRoot{(1-\varepsilon\varepsilon\cos W^2)}
\]
\noindent Wählt man also den Kugelradius \(A=\frac{a}{\BareRoot{(1-\varepsilon\varepsilon\cos W^2)}}\), dann ist die Abbildung unendlich kleiner Teile des Ellipsoids bei der Breite \(90^{0}-W\) dem Urbild ähnlich und sogar gleich. Bei anderen Breiten ist sie größer.

Man kann den Logarithmus von \(m\) mit Vorteil in eine Reihe nach aufeinanderfolgenden Potenzen von \(\cos U-\cos W\) entwickeln. Ihre ersten, für die Praxis ausreichenden Glieder sind
\SourceLeaf{216}%
\[
\begin{aligned}
\log\mathrm{hyp}.\,m&=\log\{\frac{A}{a}\BareRoot{(1-\varepsilon\varepsilon\cos W^2)}\}+\frac{\varepsilon\varepsilon}{2(1-\varepsilon\varepsilon)}\mathord{.}(\cos U-\cos W)^2\\
&\qquad-\frac{2\varepsilon^4\cos W}{3(1-\varepsilon\varepsilon)^2}\mathord{.}(\cos U-\cos W)^3\ .\ .\ .\ .
\end{aligned}
\]
\par\indent Überträgt man also zum Beispiel die Dänische Monarchie zwischen den Breitengrenzen \(53^{0}\) und \(58^{0}\) auf diese Weise auf die Kugeloberfläche und setzt \(W=34^{0}\,30^{\prime}\), so wird die Abbildung bei der Abplattung \(\frac{1}{303}\) an den Grenzen in ihren Längenmaßen nur um \(\frac{1}{530000}\) vergrößert.

Wir müssen uns hier damit begnügen, \textit{eine} Anwendung der Übertragung von Figuren in der höheren Geodäsie kurz anzudeuten, und eine angemessene Ausarbeitung für einen anderen Ort aufsparen.

\Article{14}
Einen Umstand unserer allgemeinen Lösung müssen wir noch etwas ausführlicher betrachten. In Artikel 5 haben wir gezeigt, dass es immer zwei Lösungen gibt. Bei der einen muss \(P+iQ\) eine Funktion von \(p+iq\) und \(P-iQ\) eine Funktion von \(p-iq\) sein. Bei der anderen ist \(P+iQ\) eine Funktion von \(p-iq\) und \(P-iQ\) eine Funktion von \(p+iq\). Wir wollen nun zeigen, dass bei der einen Lösung die Teile der Abbildung immer ähnlich angeordnet sind wie im Urbild, während sie bei der anderen seitenverkehrt liegen. Zugleich wollen wir das Kriterium angeben, nach dem sich das im Voraus unterscheiden lässt.

Zunächst bemerken wir, dass von vollkommener oder seitenverkehrter Ähnlichkeit nur die Rede sein kann, wenn man an jeder der beiden Flächen zwei Seiten unterscheidet und eine als obere, die andere als untere betrachtet. Da diese Wahl an sich etwas willkürlich ist, unterscheiden sich die beiden Lösungen im Wesentlichen nicht. Eine seitenverkehrte Ähnlichkeit wird zur vollkommenen, sobald man bei einer der Flächen die zuvor als obere betrachtete Seite zur unteren macht. In unserer Lösung konnte diese Unterscheidung daher keine Rolle spielen, denn die Flächen waren allein durch die Koordinaten ihrer Punkte bestimmt. Will man die Unterscheidung berücksichtigen, muss man die Flächen zunächst auf eine andere Weise festlegen, die sie einschließt. Zu diesem Zweck nehmen wir an, die erste Fläche sei durch die Gleichung \(\psi=0\) bestimmt, wobei \(\psi\) eine gegebene eindeutige Funktion von \(x,y,z\) ist. In allen Punkten der Fläche verschwindet also der
\SourceLeaf{217}
Wert von \(\psi\), und in allen Punkten des Raumes außerhalb der Fläche ist er von null verschieden. Beim Durchgang durch die Fläche geht der Wert von \(\psi\) also, wenigstens im Allgemeinen, vom Positiven ins Negative über und beim Durchgang in der Gegenrichtung vom Negativen ins Positive. Mit anderen Worten, der Wert von \(\psi\) ist auf der einen Seite positiv und auf der anderen negativ. Die erste betrachten wir als obere, die andere als untere Seite. Bei der zweiten Fläche verfahren wir genauso. Sie ist durch die Gleichung \(\Psi=0\) bestimmt, wobei \(\Psi\) eine gegebene eindeutige Funktion der Koordinaten \(X,Y,Z\) ist. Die Differentiation ergebe ferner
\[
\begin{aligned}
\mathrm{d}\psi&=e\,\mathrm{d}x+g\,\mathrm{d}y+h\,\mathrm{d}z\\
\mathrm{d}\Psi&=E\,\mathrm{d}X+G\,\mathrm{d}Y+H\,\mathrm{d}Z
\end{aligned}
\]
\noindent wobei \(e,g,h\) Funktionen von \(x,y,z\) und \(E,G,H\) Funktionen von \(X,Y,Z\) sind.

Die Überlegungen, mit denen wir zum angestrebten Ziel gelangen, sind an sich nicht schwierig, aber etwas ungewöhnlich. Wir wollen sie daher so klar wie möglich darstellen. Zwischen den beiden einander entsprechenden Darstellungen auf den Flächen mit den Gleichungen \(\psi=0\) und \(\Psi=0\) nehmen wir sechs Zwischendarstellungen in der Ebene an. Damit betrachten wir acht verschiedene Darstellungen.
\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{@{}lll@{}}
\multicolumn{3}{r}{\parbox{1.55in}{\raggedright als entsprechend gelten die Punkte mit den jeweiligen Koordinaten \(=\)}}\\[2pt]
1\textsuperscript{s}&das Urbild auf der Fläche mit der Gleichung \(\psi=0\) . .&\(x,\ y,\ z\)\\
2\textsuperscript{s}&Darstellung in der Ebene . . . . . . . . . . . . . . . . . . . . .&\(x,\ y,\ 0\)\\
3\textsuperscript{s}&\quad „\quad „\quad „\quad „\quad . . . . . . . . . . . . . . . . . . . . .&\(t,\ u,\ 0\)\\
4\textsuperscript{s}&\quad „\quad „\quad „\quad „\quad . . . . . . . . . . . . . . . . . . . . .&\(p,\ q,\ 0\)\\
5\textsuperscript{s}&\quad „\quad „\quad „\quad „\quad . . . . . . . . . . . . . . . . . . . . .&\(P,\ Q,\ 0\)\\
6\textsuperscript{s}&\quad „\quad „\quad „\quad „\quad . . . . . . . . . . . . . . . . . . . . .&\(T,\ U,\ 0\)\\
7\textsuperscript{s}&\quad „\quad „\quad „\quad „\quad . . . . . . . . . . . . . . . . . . . . .&\(X,\ Y,\ 0\)\\
8\textsuperscript{s}&Abbildung auf der Fläche mit der Gleichung \(\Psi=0\) . .&\(X,\ Y,\ Z\)
\end{tabular}\endgroup
\end{center}
\par\indent Wir wollen nun diese Darstellungen allein hinsichtlich der gegenseitigen \textit{Lage} der unendlich kleinen Linienelemente vergleichen %
\SourceLeaf{218}%
und das Größenverhältnis ganz beiseitelassen. Zwei Darstellungen gelten als ähnlich angeordnet, wenn von zwei Linienelementen, die von einem Punkt ausgehen, dem in der einen Darstellung rechts liegenden Element auch in der anderen das rechts liegende entspricht. Andernfalls nennen wir ihre Lage seitenverkehrt. In der Ebene bei Nr. 2---7 gilt stets die Seite mit den positiven Werten der dritten Koordinate als obere. Bei der ersten und der letzten Fläche hängt die Unterscheidung zwischen oberer und unterer Seite dagegen allein davon ab, ob \(\psi\) und \(\Psi\) positiv oder negativ sind, wie oben festgelegt.

Zunächst ist klar, dass die Darstellung 2 an jeder Stelle der ersten Fläche ähnlich angeordnet ist wie Darstellung 1, an der man bei unverändertem \(x\) und \(y\) durch einen positiven Zuwachs von \(z\) auf die obere Seite gelangt. Das ist offenbar überall dort der Fall, wo \(h\) positiv ist. Bei negativem \(h\) tritt das Gegenteil ein, und die Darstellungen sind seitenverkehrt angeordnet.

Entsprechend sind die Darstellungen 7 und 8 ähnlich oder seitenverkehrt angeordnet, je nachdem, ob \(H\) positiv oder negativ ist.

Zum Vergleich der Darstellungen 2 und 3 sei in der ersten \(\mathrm{d}s\) die Länge einer unendlich kleinen Linie vom Punkt mit den Koordinaten \(x,y\) zu einem anderen Punkt mit den Koordinaten \(x+\mathrm{d}x,y+\mathrm{d}y\). Ihre Neigung gegen die Abszissenachse sei \(l\) und wachse in dem Sinn, in dem man von der \(x\)-Achse zur \(y\)-Achse übergeht. Dann gilt
\[
\mathrm{d}x=\mathrm{d}s\mathord{.}\cos l,\quad \mathrm{d}y=\mathrm{d}s\mathord{.}\sin l
\]
\noindent In Darstellung 3 sei \(\mathrm{d}\sigma\) die Länge der Linie, die \(\mathrm{d}s\) entspricht. Ihre Neigung gegen die Abszissenachse sei im selben Sinn wie zuvor \(\lambda\), sodass
\[
\mathrm{d}t=\mathrm{d}\sigma\mathord{.}\cos\lambda,\quad \mathrm{d}u=\mathrm{d}\sigma\mathord{.}\sin\lambda
\]
\noindent In der Schreibweise aus Artikel 4 gilt also
\[
\begin{aligned}
\mathrm{d}s\mathord{.}\cos l&=\mathrm{d}\sigma(a\cos\lambda+a^{\prime}\sin\lambda)\\
\mathrm{d}s\mathord{.}\sin l&=\mathrm{d}\sigma(b\cos\lambda+b^{\prime}\sin\lambda)
\end{aligned}
\]
\noindent und folglich
\[
\mathrm{tang}\,l=\frac{b\cos\lambda+b^{\prime}\sin\lambda}{a\cos\lambda+a^{\prime}\sin\lambda}
\]

\SourceLeaf{219}%
\noindent Hält man nun \(x\) und \(y\) fest und lässt \(l,\lambda\) variieren, so ergibt die Differentiation
\[
\begin{aligned}
\frac{\mathrm{d}l}{\mathrm{d}\lambda}&=\frac{ab^{\prime}-ba^{\prime}}{(a\cos\lambda+a^{\prime}\sin\lambda)^2+(b\cos\lambda+b^{\prime}\sin\lambda)^2}\\
&=(ab^{\prime}-ba^{\prime})\mathord{.}\frac{\mathrm{d}\sigma^2}{\mathrm{d}s^2}
\end{aligned}
\]
\noindent Je nachdem, ob \(ab^{\prime}-ba^{\prime}\) positiv \textit{oder} negativ ist, wachsen \(l\) und \(\lambda\) immer zugleich \textit{oder} ändern sich in entgegengesetztem Sinn. Im ersten Fall sind die Darstellungen 2 und 3 also ähnlich angeordnet, im anderen seitenverkehrt.

Zusammen mit dem zuvor gefundenen Ergebnis folgt daraus, dass die Darstellungen 1 und 3 ähnlich oder seitenverkehrt angeordnet sind, je nachdem, ob \(\frac{ab^{\prime}-ba^{\prime}}{h}\) positiv oder negativ ist.

Auf der Fläche mit der Gleichung \(\psi=0\) gilt
\[
e\,\mathrm{d}x+g\,\mathrm{d}y+h\,\mathrm{d}z=0
\]
\noindent und damit auch
\[
(ea+gb+hc)\mathrm{d}t+(ea^{\prime}+gb^{\prime}+hc^{\prime})\mathrm{d}u=0
\]
\noindent unabhängig davon, wie man das Verhältnis von \(\mathrm{d}t\) und \(\mathrm{d}u\) wählt. Daher müssen die folgenden Gleichungen identisch gelten
\[
ea+gb+hc=0,\qquad ea^{\prime}+gb^{\prime}+hc^{\prime}=0
\]
\noindent woraus folgt, dass \(e,g,h\) der Reihe nach zu den Größen \(bc^{\prime}-cb^{\prime},ca^{\prime}-ac^{\prime},ab^{\prime}-ba^{\prime}\) proportional sind. Also gilt
\[
\frac{bc^{\prime}-cb^{\prime}}{e}=\frac{ca^{\prime}-ac^{\prime}}{g}=\frac{ab^{\prime}-ba^{\prime}}{h}
\]
\noindent Man kann daher einen beliebigen dieser drei Ausdrücke heranziehen oder mit der von Natur aus positiven Größe \(ee+gg+hh\) multiplizieren und die daraus entstehende symmetrische Größe
\[
ebc^{\prime}+gca^{\prime}+hab^{\prime}-ecb^{\prime}-gac^{\prime}-hba^{\prime}
\]
\noindent als Kriterium für die ähnliche oder seitenverkehrte Lage der Teile in den Darstellungen 1 und 3 verwenden.

Genauso hängt die ähnliche oder seitenverkehrte Lage der Teile in den Darstellungen 6 und 8 davon ab, ob die Größe
\[
\frac{BC^{\prime}-CB^{\prime}}{E}=\frac{CA^{\prime}-AC^{\prime}}{G}=\frac{AB^{\prime}-BA^{\prime}}{H}
\]
\SourceLeaf{220}%
\noindent oder, wenn man es vorzieht, die symmetrische Größe
\[
EBC^{\prime}+GCA^{\prime}+HAB^{\prime}-ECB^{\prime}-GAC^{\prime}-HBA^{\prime}
\]
\noindent positiv oder negativ ist.

Der Vergleich der Darstellungen 3 und 4 beruht auf ganz ähnlichen Überlegungen wie der von 2 und 3. Die ähnliche oder seitenverkehrte Lage der Teile hängt vom positiven oder negativen Vorzeichen der Größe
\[
(\frac{\mathrm{d}p}{\mathrm{d}t})\mathord{.}(\frac{\mathrm{d}q}{\mathrm{d}u})-(\frac{\mathrm{d}p}{\mathrm{d}u})\mathord{.}(\frac{\mathrm{d}q}{\mathrm{d}t})
\]
\noindent ab. Ebenso bestimmt das positive oder negative Vorzeichen von
\[
(\frac{\mathrm{d}P}{\mathrm{d}T})\mathord{.}(\frac{\mathrm{d}Q}{\mathrm{d}U})-(\frac{\mathrm{d}P}{\mathrm{d}U})\mathord{.}(\frac{\mathrm{d}Q}{\mathrm{d}T})
\]
\noindent die ähnliche oder seitenverkehrte Lage der Teile in den Darstellungen 5 und 6.

Beim Vergleich der Darstellungen 4 und 5 können wir schließlich auf die Untersuchung in Artikel 8 zurückgreifen. Daraus geht hervor, dass ihre kleinsten Teile ähnlich oder seitenverkehrt angeordnet sind, je nachdem, ob man die erste oder die zweite Lösung wählt, also entweder
\[
P+iQ=f(p+iq)\quad\text{und}\quad P-iQ=f^{\prime}(p-iq)
\]
\Needspace{5\baselineskip}
\noindent oder
\[
P+iQ=f(p-iq)\quad\text{und}\quad P-iQ=f^{\prime}(p+iq)
\]
\noindent setzt.

Wir folgern daraus, dass für eine Abbildung auf der Fläche mit der Gleichung \(\Psi=0\), deren kleinste Teile dem Urbild auf der Fläche mit der Gleichung \(\psi=0\) ähnlich und auch ähnlich angeordnet sein sollen, die Anzahl der negativen unter den folgenden vier Größen maßgeblich ist
\[
\begin{gathered}
\frac{ab^{\prime}-ba^{\prime}}{h},\quad (\frac{\mathrm{d}p}{\mathrm{d}t})\mathord{.}(\frac{\mathrm{d}q}{\mathrm{d}u})-(\frac{\mathrm{d}p}{\mathrm{d}u})\mathord{.}(\frac{\mathrm{d}q}{\mathrm{d}t}),\\
(\frac{\mathrm{d}P}{\mathrm{d}T})\mathord{.}(\frac{\mathrm{d}Q}{\mathrm{d}U})-(\frac{\mathrm{d}P}{\mathrm{d}U})\mathord{.}(\frac{\mathrm{d}Q}{\mathrm{d}T}),\quad \frac{AB^{\prime}-BA^{\prime}}{H}
\end{gathered}
\]
\noindent Ist keine oder eine gerade Anzahl von ihnen negativ, muss man die erste Lösung wählen. Sind eine oder drei negativ, muss man die zweite wählen. Die jeweils entgegengesetzte Wahl ergibt stets eine seitenverkehrte Ähnlichkeit.
\par\indent\SourceLeaf{221}%
Bezeichnet man die vier obigen Größen der Reihe nach mit \(r,s,S,R\), so lässt sich außerdem zeigen, dass immer
\[
\frac{r\BareRoot{(ee+gg+hh)}}{s}=\pm n,\qquad\frac{R\BareRoot{(EE+GG+HH)}}{S}=\pm N
\]
\noindent gilt, wobei \(n\) und \(N\) die Bedeutung aus Artikel 5 haben. Wir lassen den leicht zu findenden Beweis dieses Satzes hier beiseite, weil wir ihn für unseren Zweck nicht weiter brauchen.

\par\bigskip\Needspace{7\baselineskip}
\pdfbookmark[1]{Randbemerkungen in Gauss' Handexemplar}{de-abbildung-randbemerkungen}
\begin{center}[\textit{Randbemerkungen in} \textsc{Gauss}' \textit{Handexemplar}:]\end{center}
\begingroup\small
\par\indent[Artikel 10, neben der letzten Gleichung zur Bestimmung von \(\lambda\)] oder \(\lambda=\cos u^*\), wenn der kleinste Wert [des Vergrößerungsverhältnisses] bei \(u=u^*\) angenommen werden soll.

[Artikel 12, neben der Gleichung, mit der in diesem Druck die Größe \(w\) eingeführt wird] Das Zeichen \(\omega\) ist entgegen meiner Absicht gedruckt worden. Es sollte \(w\) sein.

[Artikel 13, neben den Gleichungen zur Abbildung, die durch die Funktion \(f\upsilon=\upsilon-i\log k\) bestimmt ist, stehen die entsprechenden Gleichungen für die Funktion \(f\upsilon=a\upsilon-i\log k\). Sie wurden später in die erste Abhandlung der \textit{Untersuchungen über Gegenstände der höhern Geodäsie} aufgenommen.]
\par\endgroup
\begin{center}\rule{1.2in}{.3pt}\end{center}

\clearpage
\SourceLeaf{222}
\thispagestyle{empty}
\pdfbookmark[0]{Allgemeine Untersuchungen über gekrümmte Flächen}{de-superficies}\hypertarget{de-superficies}{}\zlabel{de-superficies}
\vspace*{.5in}
\begin{center}
{\large ALLGEMEINE UNTERSUCHUNGEN}\par\bigskip
{\Large ÜBER GEKRÜMMTE FLÄCHEN}\par\vspace{50pt}
VON\par\vspace{55pt}
{\large CARL FRIEDRICH GAUSS}\par\vspace{45pt}
{\small DER KÖNIGLICHEN GESELLSCHAFT AM 8. OKTOBER 1827 VORGELEGT.}
\end{center}
\vfill
\begin{center}
\rule{.8\linewidth}{.3pt}\par\smallskip
\small Commentationes societatis regiae scientiarum Gottingensis recentiores. Bd. \textsc{vi}.\par
Göttingen \textsc{mdcccxxviii}.\par\smallskip
\rule{.8\linewidth}{.3pt}
\end{center}
\clearpage

\SourceLeaf{224}
\fancyhead[L]{\small ALLGEMEINE UNTERSUCHUNGEN ÜBER GEKRÜMMTE FLÄCHEN}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{de-superficies-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\begin{center}
ALLGEMEINE UNTERSUCHUNGEN\par\medskip
{\large ÜBER GEKRÜMMTE FLÄCHEN.}\par\medskip
\rule{.65in}{.3pt}
\end{center}
\Article{1}
\indent Untersuchungen über die Richtungen verschiedener Geraden im Raum gewinnen meist erheblich an Klarheit und Einfachheit, wenn man eine Kugeloberfläche mit dem Radius \(=1\) um einen beliebigen Mittelpunkt zu Hilfe nimmt. Jeder ihrer Punkte soll die Richtung der Geraden darstellen, die zu dem in diesem Punkt endenden Radius parallel sind. Da die Lage jedes Punktes im Raum durch drei Koordinaten bestimmt ist, nämlich durch seine Abstände von drei festen, paarweise aufeinander senkrecht stehenden Ebenen, sind zunächst die Richtungen der zu diesen Ebenen senkrechten Achsen zu betrachten. Die Punkte der Kugeloberfläche, die diese Richtungen darstellen, bezeichnen wir mit \((1),(2),(3)\). Der Abstand zwischen je zwei dieser Punkte beträgt also einen Quadranten. Für die Achsen setzen wir außerdem die Richtungen voraus, in denen die entsprechenden Koordinaten wachsen.

\Article{2}
\indent Es dürfte nützlich sein, hier einige Sätze zusammenzustellen, die bei solchen Fragen häufig verwendet werden.

I. Der Winkel zwischen zwei sich schneidenden Geraden wird durch den Bogen zwischen den Punkten der Kugeloberfläche gemessen, die den Richtungen der Geraden entsprechen.

II. Die Lage einer beliebigen Ebene lässt sich durch einen Großkreis auf der Kugeloberfläche darstellen, dessen Ebene zur gegebenen Ebene parallel ist.

\par\indent\SourceLeaf{225}%
III. Der Winkel zwischen zwei Ebenen ist gleich dem sphärischen Winkel zwischen den Großkreisen, die sie darstellen. Er wird daher auch durch den Bogen zwischen den Polen dieser Großkreise gemessen. Ebenso wird die Neigung einer Geraden gegen eine Ebene durch den Bogen gemessen, der vom Punkt, welcher der Richtung der Geraden entspricht, senkrecht zu dem Großkreis gezogen wird, der die Lage der Ebene darstellt.

IV. Bezeichnen \(x,y,z;\ x^{\prime},y^{\prime},z^{\prime}\) die Koordinaten zweier Punkte, \(r\) ihren Abstand und \(L\) den Punkt der Kugeloberfläche, der die Richtung der vom ersten zum zweiten Punkt gezogenen Geraden darstellt, so gilt
\[
x^{\prime}=x+r\cos(1)L,\qquad y^{\prime}=y+r\cos(2)L,\qquad z^{\prime}=z+r\cos(3)L
\]
\par\indent V. Daraus folgt leicht, dass allgemein gilt
\[
\cos(1)L^2+\cos(2)L^2+\cos(3)L^2=1
\]
\noindent und dass für einen beliebigen anderen Punkt \(L^{\prime}\) der Kugeloberfläche gilt
\[
\cos(1)L\mathord{.}\cos(1)L^{\prime}+\cos(2)L\mathord{.}\cos(2)L^{\prime}+\cos(3)L\mathord{.}\cos(3)L^{\prime}=\cos LL^{\prime}
\]
\par\indent VI. \textsc{Satz.} \textit{Bezeichnen \(L,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\) vier Punkte auf der Kugeloberfläche und \(A\) den Winkel, den die Bögen \(LL^{\prime},L^{\prime\prime}L^{\prime\prime\prime}\) in ihrem Schnittpunkt bilden, so gilt}
\[
\cos LL^{\prime\prime}\mathord{.}\cos L^{\prime}L^{\prime\prime\prime}-\cos LL^{\prime\prime\prime}\mathord{.}\cos L^{\prime}L^{\prime\prime}=\sin LL^{\prime}\mathord{.}\sin L^{\prime\prime}L^{\prime\prime\prime}\mathord{.}\cos A
\]
\par\indent\textit{Beweis.} Der Buchstabe \(A\) bezeichne auch den Schnittpunkt selbst, und wir setzen
\[
AL=t,\quad AL^{\prime}=t^{\prime},\quad AL^{\prime\prime}=t^{\prime\prime},\quad AL^{\prime\prime\prime}=t^{\prime\prime\prime}
\]
\noindent Dann gilt
\[
\begin{aligned}
\cos LL^{\prime\prime}&=\cos t\cos t^{\prime\prime}+\sin t\sin t^{\prime\prime}\cos A\\
\cos L^{\prime}L^{\prime\prime\prime}&=\cos t^{\prime}\cos t^{\prime\prime\prime}+\sin t^{\prime}\sin t^{\prime\prime\prime}\cos A\\
\cos LL^{\prime\prime\prime}&=\cos t\cos t^{\prime\prime\prime}+\sin t\sin t^{\prime\prime\prime}\cos A\\
\cos L^{\prime}L^{\prime\prime}&=\cos t^{\prime}\cos t^{\prime\prime}+\sin t^{\prime}\sin t^{\prime\prime}\cos A
\end{aligned}
\]
\noindent und damit
\[
\begin{aligned}
&\cos LL^{\prime\prime}\mathord{.}\cos L^{\prime}L^{\prime\prime\prime}-\cos LL^{\prime\prime\prime}\mathord{.}\cos L^{\prime}L^{\prime\prime}\\
&\quad=\cos A(\cos t\cos t^{\prime\prime}\sin t^{\prime}\sin t^{\prime\prime\prime}+\cos t^{\prime}\cos t^{\prime\prime\prime}\sin t\sin t^{\prime\prime}\\
&\qquad\qquad-\cos t\cos t^{\prime\prime\prime}\sin t^{\prime}\sin t^{\prime\prime}-\cos t^{\prime}\cos t^{\prime\prime}\sin t\sin t^{\prime\prime\prime})\\
&\quad=\cos A(\cos t\sin t^{\prime}-\sin t\cos t^{\prime})(\cos t^{\prime\prime}\sin t^{\prime\prime\prime}-\sin t^{\prime\prime}\cos t^{\prime\prime\prime})\\
&\quad=\cos A\mathord{.}\sin(t^{\prime}-t)\mathord{.}\sin(t^{\prime\prime\prime}-t^{\prime\prime})\\
&\quad=\cos A\mathord{.}\sin LL^{\prime}\mathord{.}\sin L^{\prime\prime}L^{\prime\prime\prime}
\end{aligned}
\]

\SourceLeaf{226}%
\noindent Von \(A\) gehen bei jedem der beiden Großkreise zwei Zweige aus. Dort entstehen also zwei Winkel, die einander zu \(180^{0}\) ergänzen. Unsere Untersuchung zeigt aber, dass wir die Zweige wählen müssen, deren Richtungen mit dem Durchlaufsinn von \(L\) nach \(L^{\prime}\) und von \(L^{\prime\prime}\) nach \(L^{\prime\prime\prime}\) übereinstimmen. Damit ist zugleich klar, dass wir zwischen den beiden Schnittpunkten der Großkreise frei wählen können. Anstelle des Winkels \(A\) kann man auch den Bogen zwischen den Polen der Großkreise verwenden, zu denen die Bögen \(LL^{\prime},L^{\prime\prime}L^{\prime\prime\prime}\) gehören. Offenbar sind dabei Pole zu wählen, die bezüglich der beiden Bögen gleich liegen, also etwa beide rechts oder beide links, wenn wir von \(L\) nach \(L^{\prime}\) und von \(L^{\prime\prime}\) nach \(L^{\prime\prime\prime}\) gehen.

VII. Seien \(L,L^{\prime},L^{\prime\prime}\) drei Punkte auf der Kugeloberfläche. Der Kürze halber setzen wir
\[
\begin{aligned}
\cos(1)L&=x,&\cos(2)L&=y,&\cos(3)L&=z\\
\cos(1)L^{\prime}&=x^{\prime},&\cos(2)L^{\prime}&=y^{\prime},&\cos(3)L^{\prime}&=z^{\prime}\\
\cos(1)L^{\prime\prime}&=x^{\prime\prime},&\cos(2)L^{\prime\prime}&=y^{\prime\prime},&\cos(3)L^{\prime\prime}&=z^{\prime\prime}
\end{aligned}
\]
\noindent sowie
\[
xy^{\prime}z^{\prime\prime}+x^{\prime}y^{\prime\prime}z+x^{\prime\prime}yz^{\prime}-xy^{\prime\prime}z^{\prime}-x^{\prime}yz^{\prime\prime}-x^{\prime\prime}y^{\prime}z=\Delta
\]
\noindent Es bezeichne \(\lambda\) den Pol des Großkreises, zu dem der Bogen \(LL^{\prime}\) gehört, und zwar denjenigen, der zu diesem Bogen genauso liegt wie der Punkt \((1)\) zum Bogen \((2)(3)\). Nach dem vorangegangenen Satz gilt \(yz^{\prime}-y^{\prime}z=\cos(1)\lambda\mathord{.}\sin(2)(3)\mathord{.}\sin LL^{\prime}\) oder wegen \((2)(3)=90^{0}\)
\[
\begin{aligned}
yz^{\prime}-y^{\prime}z&=\cos(1)\lambda\mathord{.}\sin LL^{\prime},\ \text{und ebenso}\\
zx^{\prime}-z^{\prime}x&=\cos(2)\lambda\mathord{.}\sin LL^{\prime}\\
xy^{\prime}-x^{\prime}y&=\cos(3)\lambda\mathord{.}\sin LL^{\prime}
\end{aligned}
\]
\noindent Multiplizieren wir diese Gleichungen der Reihe nach mit \(x^{\prime\prime},y^{\prime\prime},z^{\prime\prime}\) und addieren sie, so erhalten wir mit Hilfe des zweiten in \(V\) genannten Satzes
\[
\Delta=\cos\lambda L^{\prime\prime}\mathord{.}\sin LL^{\prime}
\]
\noindent Nun sind drei Fälle zu unterscheiden. Im \textit{ersten} Fall liegt \(L^{\prime\prime}\) auf demselben Großkreis, zu dem der Bogen \(LL^{\prime}\) gehört. Dann gilt \(\lambda L^{\prime\prime}=90^{0}\) und damit \(\Delta=0\). Liegt \(L^{\prime\prime}\) dagegen außerhalb dieses Großkreises, so tritt der \textit{zweite} Fall ein, wenn der Punkt auf derselben Seite wie \(\lambda\) liegt, und der \textit{dritte}, wenn er auf der entgegengesetzten Seite liegt. In diesen beiden Fällen bilden die Punkte \(L,L^{\prime},L^{\prime\prime}\)

\SourceLeaf{227}
ein sphärisches Dreieck. Im zweiten Fall liegen sie in derselben Reihenfolge wie die Punkte \((1),(2),(3)\), im dritten in umgekehrter Reihenfolge. Bezeichnen wir die Winkel dieses Dreiecks einfach mit \(L,L^{\prime},L^{\prime\prime}\) und das Lot, das auf der Kugeloberfläche vom Punkt \(L^{\prime\prime}\) zur Seite \(LL^{\prime}\) gezogen wird, mit \(p\), so gilt
\[
\sin p=\sin L\mathord{.}\sin LL^{\prime\prime}=\sin L^{\prime}\mathord{.}\sin L^{\prime}L^{\prime\prime},\quad\text{und}\quad\lambda L^{\prime\prime}=90^{0}\mp p
\]
\noindent wobei das obere Vorzeichen für den zweiten Fall gilt, das untere für den dritten. Daraus schließen wir
\[
\begin{aligned}
\pm\Delta&=\sin L\mathord{.}\sin LL^{\prime}\mathord{.}\sin LL^{\prime\prime}=\sin L^{\prime}\mathord{.}\sin LL^{\prime}\mathord{.}\sin L^{\prime}L^{\prime\prime}\\
&=\sin L^{\prime\prime}\mathord{.}\sin LL^{\prime\prime}\mathord{.}\sin L^{\prime}L^{\prime\prime}
\end{aligned}
\]
\noindent Offenbar lässt sich der erste Fall als im zweiten oder dritten enthalten auffassen. Man sieht leicht, dass \(\pm\Delta\) das Sechsfache des Volumens der Pyramide angibt, die von den Punkten \(L,L^{\prime},L^{\prime\prime}\) und dem Kugelmittelpunkt gebildet wird. Schließlich folgt daraus ohne Weiteres, dass derselbe Ausdruck \(\pm\tfrac{1}{6}\Delta\) allgemein das Volumen jeder Pyramide angibt, die vom Koordinatenursprung und von den Punkten mit den Koordinaten \(x,y,z;\ x^{\prime},y^{\prime},z^{\prime};\ x^{\prime\prime},y^{\prime\prime},z^{\prime\prime}\) gebildet wird.

\Article{3}
\indent Einer gekrümmten Fläche schreibt man in einem auf ihr liegenden Punkt \(A\) stetige Krümmung zu, wenn die Richtungen aller Geraden von \(A\) zu sämtlichen Punkten der Fläche, die von \(A\) unendlich wenig entfernt sind, unendlich wenig von ein und derselben durch \(A\) verlaufenden Ebene abweichen. Man sagt, dass diese Ebene die gekrümmte Fläche im Punkt \(A\) \textit{berührt}. Lässt sich diese Bedingung in einem Punkt nicht erfüllen, so ist dort die Stetigkeit der Krümmung unterbrochen, wie etwa an der Spitze eines Kegels. Die vorliegenden Untersuchungen beschränken sich auf solche gekrümmten Flächen oder Teile von Flächen, bei denen die Stetigkeit der Krümmung nirgends unterbrochen ist. Hier bemerken wir lediglich, dass die Verfahren zur Bestimmung der Lage der Tangentialebene an singulären Punkten, an denen die Stetigkeit der Krümmung unterbrochen ist, ihre Wirksamkeit verlieren und zu unbestimmten Ergebnissen führen müssen.

\Article{4}
\indent Die Lage der Tangentialebene lässt sich am einfachsten aus der Richtung der Geraden bestimmen, die im Punkt \(A\) senkrecht auf der Ebene steht. Diese Gerade heißt auch Normale der gekrümmten Fläche selbst. Die Richtung dieser Normalen stellen wir durch den Punkt \(L\) auf der Hilfskugel dar und setzen

\SourceLeaf{228}%
\[
\cos(1)L=X,\qquad\cos(2)L=Y,\qquad\cos(3)L=Z
\]
\noindent und bezeichnen die Koordinaten des Punktes \(A\) mit \(x,y,z\). Ferner seien \(x+\mathrm{d}x,y+\mathrm{d}y,z+\mathrm{d}z\) die Koordinaten eines anderen Punktes \(A^{\prime}\) auf der gekrümmten Fläche, \(\mathrm{d}s\) sein unendlich kleiner Abstand von \(A\) und \(\lambda\) der Punkt der Kugeloberfläche, der die Richtung des Elements \(AA^{\prime}\) darstellt. Dann gilt
\[
\mathrm{d}x=\mathrm{d}s\mathord{.}\cos(1)\lambda,\quad\mathrm{d}y=\mathrm{d}s\mathord{.}\cos(2)\lambda,\quad\mathrm{d}z=\mathrm{d}s\mathord{.}\cos(3)\lambda
\]
\noindent und da \(\lambda L=90^{0}\) gelten muss,
\[
X\cos(1)\lambda+Y\cos(2)\lambda+Z\cos(3)\lambda=0
\]
\noindent Durch Kombination dieser Gleichungen erhalten wir
\[
X\mathrm{d}x+Y\mathrm{d}y+Z\mathrm{d}z=0
\]
\par\indent Es gibt zwei allgemeine Methoden, eine gekrümmte Fläche zu beschreiben. Die \textit{erste} verwendet eine Gleichung zwischen den Koordinaten \(x,y,z\), und wir nehmen an, dass sie auf die Form \(W=0\) gebracht worden ist. Dabei ist \(W\) eine Funktion der unbestimmten Größen \(x,y,z\). Das totale Differential der Funktion \(W\) sei
\[
\mathrm{d}W=P\mathrm{d}x+Q\mathrm{d}y+R\mathrm{d}z
\]
\noindent dann gilt auf der gekrümmten Fläche
\[
P\mathrm{d}x+Q\mathrm{d}y+R\mathrm{d}z=0
\]
\noindent und folglich
\[
P\cos(1)\lambda+Q\cos(2)\lambda+R\cos(3)\lambda=0
\]
\noindent Da diese Gleichung ebenso wie die oben aufgestellte für die Richtungen aller Elemente \(\mathrm{d}s\) auf der gekrümmten Fläche gelten muss, erkennt man leicht, dass \(X,Y,Z\) zu \(P,Q,R\) proportional sein müssen. Da nun
\[
XX+YY+ZZ=1
\]
\noindent gilt, haben wir entweder
\begingroup\small
\[
X=\frac{P}{\BareRoot{(PP+QQ+RR)}},\quad Y=\frac{Q}{\BareRoot{(PP+QQ+RR)}},\quad Z=\frac{R}{\BareRoot{(PP+QQ+RR)}}
\]\endgroup

\noindent oder
\begingroup\small
\[
X=\frac{-P}{\BareRoot{(PP+QQ+RR)}},\quad Y=\frac{-Q}{\BareRoot{(PP+QQ+RR)}},\quad Z=\frac{-R}{\BareRoot{(PP+QQ+RR)}}
\]\endgroup

\par\indent\SourceLeaf{229}%
Die \textit{zweite} Methode stellt die Koordinaten als Funktionen zweier Variablen \(p,q\) dar. Die Differentiation dieser Funktionen ergebe
\[
\begin{aligned}
\mathrm{d}x&=a\mathrm{d}p+a^{\prime}\mathrm{d}q\\
\mathrm{d}y&=b\mathrm{d}p+b^{\prime}\mathrm{d}q\\
\mathrm{d}z&=c\mathrm{d}p+c^{\prime}\mathrm{d}q
\end{aligned}
\]
\noindent Setzen wir diese Werte in die oben angegebene Formel ein, so erhalten wir
\[
(aX+bY+cZ)\mathrm{d}p+(a^{\prime}X+b^{\prime}Y+c^{\prime}Z)\mathrm{d}q=0
\]
\noindent Da diese Gleichung unabhängig von den Werten der Differentiale \(\mathrm{d}p,\mathrm{d}q\) gelten muss, folgt unmittelbar
\[
aX+bY+cZ=0,\qquad a^{\prime}X+b^{\prime}Y+c^{\prime}Z=0
\]
\noindent Daraus schließen wir, dass \(X,Y,Z\) proportional zu den folgenden Größen sein müssen
\[
bc^{\prime}-cb^{\prime},\quad ca^{\prime}-ac^{\prime},\quad ab^{\prime}-ba^{\prime}
\]
\par\Needspace{10\baselineskip}\indent Setzen wir also der Kürze halber
\[
\BareRoot{((bc^{\prime}-cb^{\prime})^2+(ca^{\prime}-ac^{\prime})^2+(ab^{\prime}-ba^{\prime})^2)}=\Delta
\]
\noindent so gilt entweder
\[
X=\frac{bc^{\prime}-cb^{\prime}}{\Delta},\quad Y=\frac{ca^{\prime}-ac^{\prime}}{\Delta},\quad Z=\frac{ab^{\prime}-ba^{\prime}}{\Delta}
\]
\noindent oder
\[
X=\frac{cb^{\prime}-bc^{\prime}}{\Delta},\quad Y=\frac{ac^{\prime}-ca^{\prime}}{\Delta},\quad Z=\frac{ba^{\prime}-ab^{\prime}}{\Delta}
\]
\par\indent Zu diesen beiden allgemeinen Methoden kommt eine \textit{dritte} hinzu, bei der eine der Koordinaten, etwa \(z\), als Funktion der beiden übrigen \(x,y\) dargestellt wird. Diese Methode ist offenbar ein Spezialfall der ersten oder der zweiten Methode. Setzen wir hier
\[
\mathrm{d}z=t\mathrm{d}x+u\mathrm{d}y
\]
\noindent so gilt entweder
\[
X=\frac{-t}{\BareRoot{(1+tt+uu)}},\quad Y=\frac{-u}{\BareRoot{(1+tt+uu)}},\quad Z=\frac{1}{\BareRoot{(1+tt+uu)}}
\]
\noindent oder
\[
X=\frac{t}{\BareRoot{(1+tt+uu)}},\quad Y=\frac{u}{\BareRoot{(1+tt+uu)}},\quad Z=\frac{-1}{\BareRoot{(1+tt+uu)}}
\]

\SourceLeaf{230}%
\Article{5}
\indent Die beiden im vorigen Artikel gefundenen Lösungen beziehen sich offenbar auf gegenüberliegende Punkte der Kugeloberfläche oder, anders gesagt, auf entgegengesetzte Richtungen. Das entspricht der Natur der Sache, denn man kann die Normale nach jeder der beiden Seiten der gekrümmten Fläche ziehen. Will man die beiden an die Fläche angrenzenden Bereiche unterscheiden und den einen als Außenbereich, den anderen als Innenbereich bezeichnen, so lässt sich mithilfe des in Artikel 2 (VII) entwickelten Satzes auch jeder Normalen die zugehörige Lösung zuordnen, sobald ein Kriterium zur Unterscheidung der beiden Bereiche feststeht.

Bei der ersten Methode ist ein solches Kriterium aus dem Vorzeichen des Wertes der Größe \(W\) zu gewinnen. Im Allgemeinen trennt die gekrümmte Fläche diejenigen Teile des Raumes, in denen \(W\) einen positiven Wert annimmt, von denen, in denen der Wert von \(W\) negativ wird. Aus jenem Satz folgt leicht, dass man die erste Lösung wählen muss, wenn \(W\) zur Außenseite hin einen positiven Wert annimmt und man sich die Normale nach außen gezogen denkt. In jedem Fall lässt sich leicht entscheiden, ob auf der ganzen Fläche dieselbe Regel für das Vorzeichen von \(W\) gilt oder ob für verschiedene Teile verschiedene Regeln gelten. Solange die Koeffizienten \(P,Q,R\) endliche Werte haben und nicht alle drei zugleich verschwinden, verhindert das Stetigkeitsgesetz jeden Wechsel.

Folgen wir der zweiten Methode, so können wir uns auf der gekrümmten Fläche zwei Kurvenscharen vorstellen. Bei der einen ist \(p\) variabel und \(q\) konstant, bei der anderen ist \(q\) variabel und \(p\) konstant. Die gegenseitige Lage dieser Kurven in Bezug auf die Außenseite muss darüber entscheiden, welche Lösung zu wählen ist. Wir betrachten den Zweig einer Kurve der ersten Schar, der vom Punkt \(A\) bei wachsendem \(p\) ausgeht, den Zweig einer Kurve der zweiten Schar, der vom Punkt \(A\) bei wachsendem \(q\) ausgeht, und die nach außen gezogene Normale. Liegen diese drei Linien \textit{ebenso} wie die jeweiligen Achsen \(x,y,z\) vom Ursprung der Abszissen aus (wenn man sich zum Beispiel in jeder der beiden Dreiergruppen die erste Linie nach links, die zweite nach rechts und die dritte nach oben gerichtet denken kann), so ist die erste Lösung zu wählen. Ist die gegenseitige Lage der drei Linien derjenigen der Achsen \(x,y,z\) entgegengesetzt, so gilt die zweite Lösung.

Bei der dritten Methode ist zu prüfen, ob ein positiver Zuwachs von \(z\) bei unveränderten \(x\) und \(y\) zur Außenseite oder zur Innenseite führt. Für die nach außen gerichtete Normale gilt im ersten Fall die erste Lösung, im zweiten die zweite.

\SourceLeaf{231}%
\begingroup\brokenpenalty=10000\relax
\Article{6}
\indent Überträgt man die Richtung der Flächennormalen von der gekrümmten Fläche auf die Kugeloberfläche, so entspricht jedem bestimmten Punkt der gekrümmten Fläche ein bestimmter Punkt auf der Kugel. Ebenso wird jede Linie oder Figur auf der gekrümmten Fläche durch eine entsprechende Linie oder Figur auf der Kugel dargestellt. Beim Vergleich zweier Figuren, die sich auf diese Weise entsprechen, sodass die eine gleichsam ein Bild der anderen ist, sind zwei Gesichtspunkte zu beachten. Beim ersten betrachten wir allein die Größe, beim zweiten sehen wir von den Größenverhältnissen ab und betrachten allein die Lage.

Der erste Gesichtspunkt wird die Grundlage einiger Begriffe bilden, deren Aufnahme in die Lehre von den gekrümmten Flächen uns sinnvoll erscheint. Jedem von bestimmten Grenzen umschlossenen Teil einer gekrümmten Fläche schreiben wir eine \textit{Gesamt-} oder \textit{Integralkrümmung} zu, die durch den Flächeninhalt der entsprechenden Figur auf der Kugeloberfläche ausgedrückt wird. Von dieser Integralkrümmung ist sorgfältig eine Art spezifischer Krümmung zu unterscheiden, die wir das \textit{Krümmungsmaß} nennen werden. Es bezieht sich auf einen \textit{Punkt} der Fläche und bezeichnet den Quotienten, den man erhält, wenn man die Integralkrümmung des an den Punkt angrenzenden Flächenelements durch den Flächeninhalt des Elements selbst teilt. Es gibt damit das Verhältnis der einander entsprechenden unendlich kleinen Flächeninhalte auf der gekrümmten Fläche und auf der Kugeloberfläche an. Wir hoffen, dass sich der Nutzen dieser Neuerungen durch unsere späteren Ausführungen hinreichend erweisen wird. Was die Terminologie angeht, hielten wir es vor allem für wichtig, jede Mehrdeutigkeit auszuschließen. Daher hielten wir es für unangebracht, uns streng an die in der Lehre von den ebenen Kurven übliche, wenn auch nicht von allen gebilligte Terminologie anzulehnen. Nach dieser Analogie hätte man das Krümmungsmaß einfach Krümmung und die Integralkrümmung Amplitude nennen müssen. Warum aber sollten wir in der Wortwahl nicht frei sein, solange das Gemeinte Gehalt hat und die Bezeichnung keine falsche Auslegung nahelegt?

Die Lage einer Figur auf der Kugeloberfläche kann der Lage der entsprechenden Figur auf der gekrümmten Fläche ähnlich oder entgegengesetzt (umgekehrt) sein. Der erste Fall liegt vor, wenn zwei Linien, die auf der gekrümmten Fläche vom selben Punkt in verschiedenen, nicht entgegengesetzten Richtungen ausgehen, auf der Kugeloberfläche durch ähnlich liegende Linien dargestellt werden, etwa wenn das Bild der rechts liegenden Linie selbst rechts liegt. Der zweite Fall liegt vor, wenn das Gegenteil gilt. Wir werden diese beiden Fälle durch das positive oder negative \textit{Vorzeichen} des Krümmungsmaßes unterscheiden. Diese Unterscheidung ist aber offenbar nur möglich, wenn wir auf beiden Flächen %
%
\SourceLeaf{232}%
eine bestimmte Seite wählen, auf der wir uns die Figur liegend denken. Auf der Hilfskugel verwenden wir stets die vom Mittelpunkt abgewandte Außenseite. Auf der gekrümmten Fläche kann man ebenfalls die Außenseite oder die als Außenseite betrachtete Seite wählen, genauer gesagt die Seite, auf der man sich die Normale errichtet denkt. Denn an der Ähnlichkeit der Figuren ändert sich offenbar nichts, wenn man auf der gekrümmten Fläche sowohl die Figur als auch die Normale auf die Gegenseite überträgt, solange das Bild der Figur stets auf derselben Seite der Kugeloberfläche gezeichnet wird.

Das positive oder negative Vorzeichen, das wir dem \textit{Maß} der Krümmung je nach der Lage einer unendlich kleinen Figur zuschreiben, übertragen wir auch auf die Integralkrümmung einer endlichen Figur auf der gekrümmten Fläche. Wenn wir den Gegenstand jedoch in voller Allgemeinheit behandeln wollen, bedarf es einiger Erläuterungen, die wir hier nur kurz berühren. Solange die Figur auf der gekrümmten Fläche so beschaffen ist, dass den einzelnen Punkten in ihrem Inneren \textit{verschiedene} Punkte auf der Kugeloberfläche entsprechen, bedarf die Definition keiner weiteren Erklärung. Ist diese Bedingung nicht erfüllt, müssen bestimmte Teile der Figur auf der Kugeloberfläche zweimal oder mehrfach mitgezählt werden. Je nachdem, ob ihre Lage ähnlich oder umgekehrt ist, können sie sich dabei addieren oder aufheben. In diesem Fall denkt man sich die Figur auf der gekrümmten Fläche am einfachsten in Teile zerlegt, die jeder für sich die Bedingung erfüllen. Jedem Teil ordnet man seine Integralkrümmung zu, deren Betrag durch den Flächeninhalt der entsprechenden Figur auf der Kugeloberfläche und deren Vorzeichen durch deren Lage bestimmt wird. Schließlich ordnet man der ganzen Figur die Integralkrümmung zu, die sich durch Addition der Integralkrümmungen der einzelnen Teile ergibt. Allgemein ist also die Integralkrümmung einer Figur \(=\int k\,\mathrm{d}\sigma\), wobei \(\mathrm{d}\sigma\) das Flächenelement der Figur und \(k\) das Krümmungsmaß in einem beliebigen Punkt bezeichnet. Für die geometrische Darstellung dieses Integrals kommt es hauptsächlich auf Folgendes an. Dem Rand der Figur auf der gekrümmten Fläche entspricht unter der Einschränkung von Artikel 3 stets eine in sich zurücklaufende Linie auf der Kugeloberfläche. Schneidet sich diese Linie nirgends selbst, so teilt sie die gesamte Kugeloberfläche in zwei Teile, von denen einer der Figur auf der gekrümmten Fläche entspricht. Sein Flächeninhalt gibt die Integralkrümmung der Figur auf der gekrümmten Fläche an. Er ist positiv oder negativ zu nehmen, je nachdem, ob dieser Teil in Bezug auf seinen Rand ebenso liegt wie die ursprüngliche Figur in Bezug auf ihren Rand oder ob er umgekehrt liegt. Schneidet sich die Linie dagegen einmal oder mehrmals selbst, so ergibt sich eine komplizierte Figur, der man dennoch ebenso berechtigt einen bestimmten Flächeninhalt zuordnen kann wie Figuren ohne Knoten. So verstanden gibt dieser Flächeninhalt stets den richtigen Wert der Integralkrümmung an. Eine ausführlichere Darstellung %
%
\SourceLeaf{233}%
dieses Gegenstands für Figuren in größtmöglicher Allgemeinheit müssen wir uns jedoch für eine andere Gelegenheit vorbehalten.\par\endgroup

\Article{7}
Suchen wir nun eine Formel für das Krümmungsmaß in einem beliebigen Punkt einer gekrümmten Fläche. Bezeichnet \(\mathrm{d}\sigma\) den Flächeninhalt eines Elements dieser Fläche, so ist \(Z\mathrm{d}\sigma\) der Flächeninhalt seiner Projektion auf die Ebene der Koordinaten \(x,y\). Ist entsprechend \(\mathrm{d}\Sigma\) der Flächeninhalt des zugehörigen Elements auf der Kugeloberfläche, so ist \(Z\mathrm{d}\Sigma\) der Flächeninhalt seiner Projektion auf dieselbe Ebene. Das positive oder negative Vorzeichen von \(Z\) zeigt an, ob die Projektion ähnlich oder entgegengesetzt zum projizierten Element liegt. Offenbar stehen die Projektionen also hinsichtlich der Größe im selben Verhältnis und hinsichtlich der Lage in derselben Beziehung zueinander wie die Elemente selbst. Betrachten wir nun ein Dreieckselement auf der gekrümmten Fläche und nehmen an, die Koordinaten der drei Punkte, die seine Projektion bilden, seien
\[
\begin{array}{ll}
x,&y\\
x+\mathrm{d}x,&y+\mathrm{d}y\\
x+\delta x,&y+\delta y
\end{array}
\]
Der doppelte Flächeninhalt dieses Dreiecks wird durch die Formel
\[
\mathrm{d}x\mathord{.}\delta y-\mathrm{d}y\mathord{.}\delta x
\]
ausgedrückt, und zwar positiv oder negativ, je nachdem, ob die Seite vom ersten zum dritten Punkt in Bezug auf die Seite vom ersten zum zweiten Punkt ebenso liegt wie die Koordinatenachse \(y\) in Bezug auf die Koordinatenachse \(x\) oder ob sie entgegengesetzt liegt.

Entsprechend gilt für das zugehörige Element auf der Kugeloberfläche Folgendes. Haben die drei Punkte, die seine Projektion bilden, mit dem Kugelmittelpunkt als Ursprung die Koordinaten
\[
\begin{array}{ll}
X,&Y\\
X+\mathrm{d}X,&Y+\mathrm{d}Y\\
X+\delta X,&Y+\delta Y
\end{array}
\]
so ergibt sich für den doppelten Flächeninhalt dieser Projektion
\[
\mathrm{d}X\mathord{.}\delta Y-\mathrm{d}Y\mathord{.}\delta X
\]
Für das Vorzeichen dieses Ausdrucks gilt dasselbe wie oben. Somit ist an dieser Stelle der gekrümmten Fläche %
%
\SourceLeaf{234}%
das Krümmungsmaß
\[
k=\frac{\mathrm{d}X\mathord{.}\delta Y-\mathrm{d}Y\mathord{.}\delta X}{\mathrm{d}x\mathord{.}\delta y-\mathrm{d}y\mathord{.}\delta x}
\]
Nehmen wir nun an, die gekrümmte Fläche sei nach der dritten in Artikel 4 behandelten Methode gegeben, so sind \(X\) und \(Y\) Funktionen der Größen \(x,y\). Daraus ergibt sich
\[
\begin{aligned}
\mathrm{d}X&=(\tfrac{\mathrm{d}X}{\mathrm{d}x})\mathrm{d}x+(\tfrac{\mathrm{d}X}{\mathrm{d}y})\mathrm{d}y\\
\delta X&=(\tfrac{\mathrm{d}X}{\mathrm{d}x})\delta x+(\tfrac{\mathrm{d}X}{\mathrm{d}y})\delta y\\
\mathrm{d}Y&=(\tfrac{\mathrm{d}Y}{\mathrm{d}x})\mathrm{d}x+(\tfrac{\mathrm{d}Y}{\mathrm{d}y})\mathrm{d}y\\
\delta Y&=(\tfrac{\mathrm{d}Y}{\mathrm{d}x})\delta x+(\tfrac{\mathrm{d}Y}{\mathrm{d}y})\delta y
\end{aligned}
\]
Setzt man diese Werte in den vorhergehenden Ausdruck ein, so erhält man
\[
k=(\tfrac{\mathrm{d}X}{\mathrm{d}x})(\tfrac{\mathrm{d}Y}{\mathrm{d}y})-(\tfrac{\mathrm{d}X}{\mathrm{d}y})(\tfrac{\mathrm{d}Y}{\mathrm{d}x})
\]
\par\indent Setzen wir wie oben
\[
\frac{\mathrm{d}z}{\mathrm{d}x}=t,\qquad\frac{\mathrm{d}z}{\mathrm{d}y}=u
\]
und außerdem
\[
\frac{\mathrm{d}\mathrm{d}z}{\mathrm{d}x^2}=T,\qquad\frac{\mathrm{d}\mathrm{d}z}{\mathrm{d}x\mathord{.}\mathrm{d}y}=U,\qquad\frac{\mathrm{d}\mathrm{d}z}{\mathrm{d}y^2}=V
\]
oder
\[
\mathrm{d}t=T\mathrm{d}x+U\mathrm{d}y,\qquad\mathrm{d}u=U\mathrm{d}x+V\mathrm{d}y
\]
so erhalten wir aus den oben angegebenen Formeln
\[
X=-tZ,\qquad Y=-uZ,\qquad(1+tt+uu)ZZ=1
\]
und daraus
\[
\begin{aligned}
&\mathrm{d}X=-Z\mathrm{d}t-t\mathrm{d}Z\\
&\mathrm{d}Y=-Z\mathrm{d}u-u\mathrm{d}Z\\
&(1+tt+uu)\mathrm{d}Z+Z(t\mathrm{d}t+u\mathrm{d}u)=0
\end{aligned}
\]
oder
\[
\begin{aligned}
\mathrm{d}Z&=-Z^3(t\mathrm{d}t+u\mathrm{d}u)\\
\mathrm{d}X&=-Z^3(1+uu)\mathrm{d}t+Z^3tu\mathrm{d}u\\
\mathrm{d}Y&=+Z^3tu\mathrm{d}t-Z^3(1+tt)\mathrm{d}u\mathord{.}
\end{aligned}
\]

\SourceLeaf{235}%
also
\[
\begin{aligned}
\frac{\mathrm{d}X}{\mathrm{d}x}&=Z^3(-(1+uu)T+tuU)\\
\frac{\mathrm{d}X}{\mathrm{d}y}&=Z^3(-(1+uu)U+tuV)\\
\frac{\mathrm{d}Y}{\mathrm{d}x}&=Z^3(tuT-(1+tt)U)\\
\frac{\mathrm{d}Y}{\mathrm{d}y}&=Z^3(tuU-(1+tt)V)
\end{aligned}
\]
Setzen wir diese Werte in den vorhergehenden Ausdruck ein, so ergibt sich
\[
k=Z^6(TV-UU)(1+tt+uu)=Z^4(TV-UU)=\frac{TV-UU}{(1+tt+uu)^2}
\]
\Article{8}
Durch geeignete Wahl des Ursprungs und der Koordinatenachsen lässt sich leicht erreichen, dass für einen bestimmten Punkt \(A\) die Werte der Größen \(t,u,U\) verschwinden. Die ersten beiden Bedingungen sind bereits erfüllt, wenn man die Tangentialebene in diesem Punkt als Ebene der Koordinaten \(x,y\) wählt. Legt man außerdem den Ursprung dieser Koordinaten in den Punkt \(A\) selbst, so nimmt der Ausdruck für die Koordinate \(z\) offenbar die Form an
\[
z=\tfrac{1}{2}T^{0}xx+U^{0}xy+\tfrac{1}{2}V^{0}yy+\Omega
\]
wobei \(\Omega\) von höherer als zweiter Ordnung ist. Dreht man nun die Achsen \(x,y\) um einen Winkel \(M\), für den gilt
\[
\mathrm{tang}\,2M=\frac{2U^{0}}{T^{0}-V^{0}}
\]
so sieht man leicht, dass sich eine Gleichung der folgenden Form ergibt
\[
z=\tfrac{1}{2}Txx+\tfrac{1}{2}Vyy+\Omega
\]
Damit ist auch die dritte Bedingung erfüllt. Ist dies geschehen, so ist Folgendes klar.

I. Schneidet man die gekrümmte Fläche mit einer zu ihr normalen Ebene, die durch die Koordinatenachse \(x\) verläuft, so erhält man eine ebene Kurve, die im Punkt \(A\) den Krümmungsradius \(=\frac{1}{T}\) hat. Das positive oder negative Vorzeichen gibt an, ob die Kurve zu der Seite hin konkav oder konvex ist, in deren Richtung die Koordinaten \(z\) positiv sind.

II. Ebenso ist \(\frac{1}{V}\) der Krümmungsradius im Punkt \(A\) der ebenen Kurve, die beim Schnitt der gekrümmten Fläche mit der Ebene durch die Achsen \(y,z\) entsteht.

\par\indent\SourceLeaf{236}%
III. Setzt man \(x=r\cos\varphi,\ y=r\sin\varphi\), so erhält man
\[
z=\tfrac{1}{2}(T\cos\varphi^2+V\sin\varphi^2)rr+\Omega
\]
Daraus folgt, dass ein Schnitt mit einer Ebene, die in \(A\) normal zur Fläche ist und mit der Achse \(x\) den Winkel \(\varphi\) bildet, eine ebene Kurve mit folgendem Krümmungsradius im Punkt \(A\) ergibt
\[
=\frac{1}{T\cos\varphi^2+V\sin\varphi^2}
\]
\par\indent IV. Gilt also \(T=V\), so sind die Krümmungsradien in \textit{allen} Normalebenen gleich. Sind \(T\) und \(V\) dagegen ungleich, so liegt \(T\cos\varphi^2+V\sin\varphi^2\) für jeden Wert des Winkels \(\varphi\) zwischen \(T\) und \(V\). Daher gehören die Krümmungsradien der Hauptschnitte, die in I und II betrachtet wurden, offenbar zu den extremen Krümmungen. Haben \(T\) und \(V\) dasselbe Vorzeichen, so gehört der eine zur größten, der andere zur kleinsten Krümmung. Haben \(T\) und \(V\) hingegen entgegengesetzte Vorzeichen, so gehört der eine zur größten Konvexität, der andere zur größten Konkavität. Diese Folgerungen enthalten fast alles, was der berühmte \textsc{Euler} zuerst über die Krümmung gekrümmter Flächen gelehrt hat.

V. Das Krümmungsmaß der gekrümmten Fläche im Punkt \(A\) erhält die sehr einfache Form \(k=TV\). Daraus folgt der folgende Satz.

\textsc{Satz.} \textit{Das Krümmungsmaß in einem beliebigen Punkt der Fläche ist gleich einem Bruch mit dem Zähler eins und dem Produkt der beiden extremen Krümmungsradien in Schnitten durch Normalebenen als Nenner.}

Zugleich ist klar, dass das Krümmungsmaß bei konkav-konkaven oder konvex-konvexen Flächen positiv ist (der Unterschied ist unwesentlich), bei konkav-konvexen Flächen dagegen negativ. Besteht eine Fläche aus Teilen beider Arten, so muss das Krümmungsmaß an den Grenzen zwischen ihnen verschwinden. Auf die Beschaffenheit gekrümmter Flächen, deren Krümmungsmaß überall verschwindet, gehen wir weiter unten ausführlicher ein.

\Article{9}
Die am Ende von Artikel 7 angegebene allgemeine Formel für das Krümmungsmaß ist die einfachste von allen, da sie nur fünf Größen enthält. Zu einer komplizierteren Formel mit neun Größen gelangen wir, wenn wir

\SourceLeaf{237}%
die erste Methode zur Beschreibung der gekrümmten Fläche verwenden wollen. Wir behalten die Bezeichnungen aus Artikel 4 bei und setzen außerdem:
\[
\begin{array}{lll}
\dfrac{\mathrm{d}\mathrm{d}W}{\mathrm{d}x^2}=P^{\prime},&\dfrac{\mathrm{d}\mathrm{d}W}{\mathrm{d}y^2}=Q^{\prime},&\dfrac{\mathrm{d}\mathrm{d}W}{\mathrm{d}z^2}=R^{\prime}\\[6pt]
\dfrac{\mathrm{d}\mathrm{d}W}{\mathrm{d}y\mathord{.}\mathrm{d}z}=P^{\prime\prime},&\dfrac{\mathrm{d}\mathrm{d}W}{\mathrm{d}x\mathord{.}\mathrm{d}z}=Q^{\prime\prime},&\dfrac{\mathrm{d}\mathrm{d}W}{\mathrm{d}x\mathord{.}\mathrm{d}y}=R^{\prime\prime}
\end{array}
\]
sodass sich ergibt
\[
\begin{aligned}
\mathrm{d}P&=P^{\prime}\mathrm{d}x+R^{\prime\prime}\mathrm{d}y+Q^{\prime\prime}\mathrm{d}z\\
\mathrm{d}Q&=R^{\prime\prime}\mathrm{d}x+Q^{\prime}\mathrm{d}y+P^{\prime\prime}\mathrm{d}z\\
\mathrm{d}R&=Q^{\prime\prime}\mathrm{d}x+P^{\prime\prime}\mathrm{d}y+R^{\prime}\mathrm{d}z
\end{aligned}
\]
Da nun \(t=-\frac{P}{R}\) gilt, finden wir durch Differenzieren
\[
\begin{aligned}
RR\mathrm{d}t&=-R\mathrm{d}P+P\mathrm{d}R=(PQ^{\prime\prime}-RP^{\prime})\mathrm{d}x\\
&\quad +(PP^{\prime\prime}-RR^{\prime\prime})\mathrm{d}y+(PR^{\prime}-RQ^{\prime\prime})\mathrm{d}z
\end{aligned}
\]
oder nach Elimination von \(\mathrm{d}z\) mithilfe der Gleichung \(P\mathrm{d}x+Q\mathrm{d}y+R\mathrm{d}z=0\)
\[
\begin{aligned}
R^3\mathrm{d}t&=(-RRP^{\prime}+2PRQ^{\prime\prime}-PPR^{\prime})\mathrm{d}x\\
&\quad +(PRP^{\prime\prime}+QRQ^{\prime\prime}-PQR^{\prime}-RRR^{\prime\prime})\mathrm{d}y
\end{aligned}
\]
Ganz entsprechend erhalten wir
\[
\begin{aligned}
R^3\mathrm{d}u&=(PRP^{\prime\prime}+QRQ^{\prime\prime}-PQR^{\prime}-RRR^{\prime\prime})\mathrm{d}x\\
&\quad +(-RRQ^{\prime}+2QRP^{\prime\prime}-QQR^{\prime})\mathrm{d}y
\end{aligned}
\]
Daraus folgern wir
\[
\begin{aligned}
R^3T&=-RRP^{\prime}+2PRQ^{\prime\prime}-PPR^{\prime}\\
R^3U&=PRP^{\prime\prime}+QRQ^{\prime\prime}-PQR^{\prime}-RRR^{\prime\prime}\\
R^3V&=-RRQ^{\prime}+2QRP^{\prime\prime}-QQR^{\prime}
\end{aligned}
\]
Setzen wir diese Werte in die Formel aus Artikel 7 ein, so erhalten wir für das Krümmungsmaß \(k\) den folgenden symmetrischen Ausdruck:
\[
\begin{aligned}
&(PP+QQ+RR)^2k\\
&\quad=PP(Q^{\prime}R^{\prime}-P^{\prime\prime}P^{\prime\prime})+QQ(P^{\prime}R^{\prime}-Q^{\prime\prime}Q^{\prime\prime})+RR(P^{\prime}Q^{\prime}-R^{\prime\prime}R^{\prime\prime})\\
&\qquad+2QR(Q^{\prime\prime}R^{\prime\prime}-P^{\prime}P^{\prime\prime})+2PR(P^{\prime\prime}R^{\prime\prime}-Q^{\prime}Q^{\prime\prime})+2PQ(P^{\prime\prime}Q^{\prime\prime}-R^{\prime}R^{\prime\prime})
\end{aligned}
\]
\Article{10}
Eine noch kompliziertere Formel, die sich aus fünfzehn Größen zusammensetzt, erhalten wir, wenn wir dem zweiten allgemeinen Verfahren zur Beschreibung der Beschaffenheit

\SourceLeaf{238}%
gekrümmter Flächen folgen. Es ist jedoch von großer Bedeutung, auch diese Formel herzuleiten. Wir behalten die Zeichen aus Artikel 4 bei und setzen außerdem
\[
\begin{array}{lll}
\dfrac{\mathrm{d}\mathrm{d}x}{\mathrm{d}p^2}=\alpha,&\dfrac{\mathrm{d}\mathrm{d}x}{\mathrm{d}p\mathord{.}\mathrm{d}q}=\alpha^{\prime},&\dfrac{\mathrm{d}\mathrm{d}x}{\mathrm{d}q^2}=\alpha^{\prime\prime}\\[6pt]
\dfrac{\mathrm{d}\mathrm{d}y}{\mathrm{d}p^2}=\beta,&\dfrac{\mathrm{d}\mathrm{d}y}{\mathrm{d}p\mathord{.}\mathrm{d}q}=\beta^{\prime},&\dfrac{\mathrm{d}\mathrm{d}y}{\mathrm{d}q^2}=\beta^{\prime\prime}\\[6pt]
\dfrac{\mathrm{d}\mathrm{d}z}{\mathrm{d}p^2}=\gamma,&\dfrac{\mathrm{d}\mathrm{d}z}{\mathrm{d}p\mathord{.}\mathrm{d}q}=\gamma^{\prime},&\dfrac{\mathrm{d}\mathrm{d}z}{\mathrm{d}q^2}=\gamma^{\prime\prime}
\end{array}
\]
Der Kürze halber setzen wir ferner
\[
\begin{aligned}
bc^{\prime}-cb^{\prime}&=A\\
ca^{\prime}-ac^{\prime}&=B\\
ab^{\prime}-ba^{\prime}&=C
\end{aligned}
\]
Zunächst bemerken wir, dass \(A\mathrm{d}x+B\mathrm{d}y+C\mathrm{d}z=0\) gilt, oder auch \(\mathrm{d}z=-\frac{A}{C}\mathrm{d}x-\frac{B}{C}\mathrm{d}y\). Soweit also \(z\) als Funktion von \(x,y\) betrachtet wird, ergibt sich
\[
\begin{aligned}
\frac{\mathrm{d}z}{\mathrm{d}x}&=t=-\frac{A}{C}\\
\frac{\mathrm{d}z}{\mathrm{d}y}&=u=-\frac{B}{C}
\end{aligned}
\]
Ferner leiten wir aus \(\mathrm{d}x=a\mathrm{d}p+a^{\prime}\mathrm{d}q,\ \mathrm{d}y=b\mathrm{d}p+b^{\prime}\mathrm{d}q\) ab, dass
\[
\begin{aligned}
C\mathrm{d}p&=b^{\prime}\mathrm{d}x-a^{\prime}\mathrm{d}y\\
C\mathrm{d}q&=-b\mathrm{d}x+a\mathrm{d}y
\end{aligned}
\]
Daraus erhalten wir die totalen Differentiale von \(t,u\)
\[
\begin{aligned}
C^3\mathrm{d}t&=(A\tfrac{\mathrm{d}C}{\mathrm{d}p}-C\tfrac{\mathrm{d}A}{\mathrm{d}p})(b^{\prime}\mathrm{d}x-a^{\prime}\mathrm{d}y)\\
&\quad +(C\tfrac{\mathrm{d}A}{\mathrm{d}q}-A\tfrac{\mathrm{d}C}{\mathrm{d}q})(b\mathrm{d}x-a\mathrm{d}y)\\
C^3\mathrm{d}u&=(B\tfrac{\mathrm{d}C}{\mathrm{d}p}-C\tfrac{\mathrm{d}B}{\mathrm{d}p})(b^{\prime}\mathrm{d}x-a^{\prime}\mathrm{d}y)\\
&\quad +(C\tfrac{\mathrm{d}B}{\mathrm{d}q}-B\tfrac{\mathrm{d}C}{\mathrm{d}q})(b\mathrm{d}x-a\mathrm{d}y)
\end{aligned}
\]
Wenn wir nun in diese Formeln
\[
\begin{aligned}
\frac{\mathrm{d}A}{\mathrm{d}p}&=c^{\prime}\beta+b\gamma^{\prime}-c\beta^{\prime}-b^{\prime}\gamma\\
\frac{\mathrm{d}A}{\mathrm{d}q}&=c^{\prime}\beta^{\prime}+b\gamma^{\prime\prime}-c\beta^{\prime\prime}-b^{\prime}\gamma^{\prime}\\
\frac{\mathrm{d}B}{\mathrm{d}p}&=a^{\prime}\gamma+c\alpha^{\prime}-a\gamma^{\prime}-c^{\prime}\alpha\\
\frac{\mathrm{d}B}{\mathrm{d}q}&=a^{\prime}\gamma^{\prime}+c\alpha^{\prime\prime}-a\gamma^{\prime\prime}-c^{\prime}\alpha^{\prime}\\
\frac{\mathrm{d}C}{\mathrm{d}p}&=b^{\prime}\alpha+a\beta^{\prime}-b\alpha^{\prime}-a^{\prime}\beta\\
\frac{\mathrm{d}C}{\mathrm{d}q}&=b^{\prime}\alpha^{\prime}+a\beta^{\prime\prime}-b\alpha^{\prime\prime}-a^{\prime}\beta^{\prime}
\end{aligned}
\]

\SourceLeaf{239}%
einsetzen und berücksichtigen, dass die sich so ergebenden Werte der Differentiale \(\mathrm{d}t,\mathrm{d}u\) unabhängig von den Differentialen \(\mathrm{d}x,\mathrm{d}y\) jeweils den Größen \(T\mathrm{d}x+U\mathrm{d}y\) und \(U\mathrm{d}x+V\mathrm{d}y\) gleich sein müssen, so werden wir nach einigen recht naheliegenden Umformungen Folgendes finden:
\[
\begin{aligned}
C^3T&=\alpha Ab^{\prime}b^{\prime}+\beta Bb^{\prime}b^{\prime}+\gamma Cb^{\prime}b^{\prime}\\
&\quad-2\alpha^{\prime}Abb^{\prime}-2\beta^{\prime}Bbb^{\prime}-2\gamma^{\prime}Cbb^{\prime}\\
&\quad+\alpha^{\prime\prime}Abb+\beta^{\prime\prime}Bbb+\gamma^{\prime\prime}Cbb\\
C^3U&=-\alpha Aa^{\prime}b^{\prime}-\beta Ba^{\prime}b^{\prime}-\gamma Ca^{\prime}b^{\prime}\\
&\quad+\alpha^{\prime}A(ab^{\prime}+ba^{\prime})+\beta^{\prime}B(ab^{\prime}+ba^{\prime})+\gamma^{\prime}C(ab^{\prime}+ba^{\prime})\\
&\quad-\alpha^{\prime\prime}Aab-\beta^{\prime\prime}Bab-\gamma^{\prime\prime}Cab\\
C^3V&=\alpha Aa^{\prime}a^{\prime}+\beta Ba^{\prime}a^{\prime}+\gamma Ca^{\prime}a^{\prime}\\
&\quad-2\alpha^{\prime}Aaa^{\prime}-2\beta^{\prime}Baa^{\prime}-2\gamma^{\prime}Caa^{\prime}\\
&\quad+\alpha^{\prime\prime}Aaa+\beta^{\prime\prime}Baa+\gamma^{\prime\prime}Caa
\end{aligned}
\]
Setzen wir also der Kürze halber
\[
\begin{aligned}
A\alpha+B\beta+C\gamma&=D\qquad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(1)\\
A\alpha^{\prime}+B\beta^{\prime}+C\gamma^{\prime}&=D^{\prime}\qquad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(2)\\
A\alpha^{\prime\prime}+B\beta^{\prime\prime}+C\gamma^{\prime\prime}&=D^{\prime\prime}\qquad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(3)
\end{aligned}
\]
so ergibt sich
\[
\begin{aligned}
C^3T&=Db^{\prime}b^{\prime}-2D^{\prime}bb^{\prime}+D^{\prime\prime}bb\\
C^3U&=-Da^{\prime}b^{\prime}+D^{\prime}(ab^{\prime}+ba^{\prime})-D^{\prime\prime}ab\\
C^3V&=Da^{\prime}a^{\prime}-2D^{\prime}aa^{\prime}+D^{\prime\prime}aa
\end{aligned}
\]
Durch Ausmultiplizieren finden wir daraus
\[
C^6(TV-UU)=(DD^{\prime\prime}-D^{\prime}D^{\prime})(ab^{\prime}-ba^{\prime})^2=(DD^{\prime\prime}-D^{\prime}D^{\prime})CC
\]
und damit die Formel für das Krümmungsmaß
\[
k=\frac{DD^{\prime\prime}-D^{\prime}D^{\prime}}{(AA+BB+CC)^2}
\]
\Article{11}
Auf der eben gefundenen Formel bauen wir nun eine weitere auf, die zu den fruchtbarsten Sätzen in der Theorie der gekrümmten Flächen zu zählen ist. Führen wir die folgenden Bezeichnungen ein:

\SourceLeaf{240}%
\[
\begin{aligned}
aa+bb+cc&=E\\
aa^{\prime}+bb^{\prime}+cc^{\prime}&=F\\
a^{\prime}a^{\prime}+b^{\prime}b^{\prime}+c^{\prime}c^{\prime}&=G\\
a\alpha+b\beta+c\gamma&=m\qquad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(4)\\
a\alpha^{\prime}+b\beta^{\prime}+c\gamma^{\prime}&=m^{\prime}\qquad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(5)\\
a\alpha^{\prime\prime}+b\beta^{\prime\prime}+c\gamma^{\prime\prime}&=m^{\prime\prime}\qquad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(6)\\
a^{\prime}\alpha+b^{\prime}\beta+c^{\prime}\gamma&=n\qquad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(7)\\
a^{\prime}\alpha^{\prime}+b^{\prime}\beta^{\prime}+c^{\prime}\gamma^{\prime}&=n^{\prime}\qquad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(8)\\
a^{\prime}\alpha^{\prime\prime}+b^{\prime}\beta^{\prime\prime}+c^{\prime}\gamma^{\prime\prime}&=n^{\prime\prime}\qquad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(9)\\
AA+BB+CC&=EG-FF=\Delta
\end{aligned}
\]
\par\indent Eliminieren wir aus den Gleichungen 1, 4, 7 die Größen \(\beta,\gamma\), indem wir die Gleichungen der Reihe nach mit \(bc^{\prime}-cb^{\prime},\ b^{\prime}C-c^{\prime}B,\ cB-bC\) multiplizieren und addieren. So erhalten wir
\[
\begin{aligned}
&(A(bc^{\prime}-cb^{\prime})+a(b^{\prime}C-c^{\prime}B)+a^{\prime}(cB-bC))\alpha\\
&\quad=D(bc^{\prime}-cb^{\prime})+m(b^{\prime}C-c^{\prime}B)+n(cB-bC)
\end{aligned}
\]
eine Gleichung, die wir leicht in die folgende Form bringen:
\[
AD=\alpha\Delta+a(nF-mG)+a^{\prime}(mF-nE)
\]
Entsprechend ergibt die Elimination der Größen \(\alpha,\gamma\) oder \(\alpha,\beta\) aus denselben Gleichungen
\[
\begin{aligned}
BD&=\beta\Delta+b(nF-mG)+b^{\prime}(mF-nE)\\
CD&=\gamma\Delta+c(nF-mG)+c^{\prime}(mF-nE)
\end{aligned}
\]
Multiplizieren wir diese drei Gleichungen mit \(\alpha^{\prime\prime},\beta^{\prime\prime},\gamma^{\prime\prime}\) und addieren sie, so erhalten wir
\[
\begin{aligned}
DD^{\prime\prime}&=(\alpha\alpha^{\prime\prime}+\beta\beta^{\prime\prime}+\gamma\gamma^{\prime\prime})\Delta\\
&\quad+m^{\prime\prime}(nF-mG)+n^{\prime\prime}(mF-nE)\quad .\ .\ .\ .\quad(10)
\end{aligned}
\]
\par\indent Verfahren wir ebenso mit den Gleichungen 2, 5, 8, so ergibt sich
\[
\begin{aligned}
AD^{\prime}&=\alpha^{\prime}\Delta+a(n^{\prime}F-m^{\prime}G)+a^{\prime}(m^{\prime}F-n^{\prime}E)\\
BD^{\prime}&=\beta^{\prime}\Delta+b(n^{\prime}F-m^{\prime}G)+b^{\prime}(m^{\prime}F-n^{\prime}E)\\
CD^{\prime}&=\gamma^{\prime}\Delta+c(n^{\prime}F-m^{\prime}G)+c^{\prime}(m^{\prime}F-n^{\prime}E)
\end{aligned}
\]
Multipliziert man diese Gleichungen mit \(\alpha^{\prime},\beta^{\prime},\gamma^{\prime}\) und addiert sie, so erhält man:
\[
\begin{aligned}
D^{\prime}D^{\prime}&=(\alpha^{\prime}\alpha^{\prime}+\beta^{\prime}\beta^{\prime}+\gamma^{\prime}\gamma^{\prime})\Delta\\
&\quad+m^{\prime}(n^{\prime}F-m^{\prime}G)+n^{\prime}(m^{\prime}F-n^{\prime}E)
\end{aligned}
\]

\par\indent\SourceLeaf{241}%
Die Verbindung dieser Gleichung mit Gleichung (10) ergibt
\begingroup\fontsize{10}{12}\selectfont
\[
\begin{aligned}
DD^{\prime\prime}-D^{\prime}D^{\prime}&=(\alpha\alpha^{\prime\prime}+\beta\beta^{\prime\prime}+\gamma\gamma^{\prime\prime}-\alpha^{\prime}\alpha^{\prime}-\beta^{\prime}\beta^{\prime}-\gamma^{\prime}\gamma^{\prime})\Delta\\
&\quad+E(n^{\prime}n^{\prime}-nn^{\prime\prime})+F(nm^{\prime\prime}-2m^{\prime}n^{\prime}+mn^{\prime\prime})+G(m^{\prime}m^{\prime}-mm^{\prime\prime})
\end{aligned}
\]
\endgroup
Nun ist ersichtlich, dass die folgenden Beziehungen gelten
\[
\begin{gathered}
\frac{\mathrm{d}E}{\mathrm{d}p}=2m,\quad\frac{\mathrm{d}E}{\mathrm{d}q}=2m^{\prime},\quad\frac{\mathrm{d}F}{\mathrm{d}p}=m^{\prime}+n,\\
\frac{\mathrm{d}F}{\mathrm{d}q}=m^{\prime\prime}+n^{\prime},\quad\frac{\mathrm{d}G}{\mathrm{d}p}=2n^{\prime},\quad\frac{\mathrm{d}G}{\mathrm{d}q}=2n^{\prime\prime}
\end{gathered}
\]
oder auch
\[
\begin{array}{lll}
m=\tfrac{1}{2}\dfrac{\mathrm{d}E}{\mathrm{d}p},&m^{\prime}=\tfrac{1}{2}\dfrac{\mathrm{d}E}{\mathrm{d}q},&m^{\prime\prime}=\dfrac{\mathrm{d}F}{\mathrm{d}q}-\tfrac{1}{2}\dfrac{\mathrm{d}G}{\mathrm{d}p}\\[6pt]
n=\dfrac{\mathrm{d}F}{\mathrm{d}p}-\tfrac{1}{2}\dfrac{\mathrm{d}E}{\mathrm{d}q},&n^{\prime}=\tfrac{1}{2}\dfrac{\mathrm{d}G}{\mathrm{d}p},&n^{\prime\prime}=\tfrac{1}{2}\dfrac{\mathrm{d}G}{\mathrm{d}q}
\end{array}
\]
Ferner lässt sich die folgende Gleichung leicht bestätigen
\[
\begin{aligned}
&\alpha\alpha^{\prime\prime}+\beta\beta^{\prime\prime}+\gamma\gamma^{\prime\prime}-\alpha^{\prime}\alpha^{\prime}-\beta^{\prime}\beta^{\prime}-\gamma^{\prime}\gamma^{\prime}\\
&\quad=\frac{\mathrm{d}n}{\mathrm{d}q}-\frac{\mathrm{d}n^{\prime}}{\mathrm{d}p}=\frac{\mathrm{d}m^{\prime\prime}}{\mathrm{d}p}-\frac{\mathrm{d}m^{\prime}}{\mathrm{d}q}\\
&\quad=-\tfrac{1}{2}\mathord{.}\frac{\mathrm{d}\mathrm{d}E}{\mathrm{d}q^2}+\frac{\mathrm{d}\mathrm{d}F}{\mathrm{d}p\mathord{.}\mathrm{d}q}-\tfrac{1}{2}\mathord{.}\frac{\mathrm{d}\mathrm{d}G}{\mathrm{d}p^2}
\end{aligned}
\]
Setzen wir nun diese verschiedenen Ausdrücke in die am Ende des vorigen Artikels hergeleitete Formel für das Krümmungsmaß ein, so gelangen wir zu der folgenden Formel, die allein aus den Größen \(E,F,G\) und ihren Differentialquotienten erster und zweiter Ordnung gebildet ist:
\[
\begin{aligned}
4(EG-FF)^2k&=E(\tfrac{\mathrm{d}E}{\mathrm{d}q}\mathord{.}\tfrac{\mathrm{d}G}{\mathrm{d}q}-2\tfrac{\mathrm{d}F}{\mathrm{d}p}\mathord{.}\tfrac{\mathrm{d}G}{\mathrm{d}q}+(\tfrac{\mathrm{d}G}{\mathrm{d}p})^2)\\
&\quad+F(\tfrac{\mathrm{d}E}{\mathrm{d}p}\mathord{.}\tfrac{\mathrm{d}G}{\mathrm{d}q}-\tfrac{\mathrm{d}E}{\mathrm{d}q}\mathord{.}\tfrac{\mathrm{d}G}{\mathrm{d}p}-2\tfrac{\mathrm{d}E}{\mathrm{d}q}\mathord{.}\tfrac{\mathrm{d}F}{\mathrm{d}q}\\
&\qquad+4\tfrac{\mathrm{d}F}{\mathrm{d}p}\mathord{.}\tfrac{\mathrm{d}F}{\mathrm{d}q}-2\tfrac{\mathrm{d}F}{\mathrm{d}p}\mathord{.}\tfrac{\mathrm{d}G}{\mathrm{d}p})\\
&\quad+G(\tfrac{\mathrm{d}E}{\mathrm{d}p}\mathord{.}\tfrac{\mathrm{d}G}{\mathrm{d}p}-2\mathord{.}\tfrac{\mathrm{d}E}{\mathrm{d}p}\mathord{.}\tfrac{\mathrm{d}F}{\mathrm{d}q}+(\tfrac{\mathrm{d}E}{\mathrm{d}q})^2)\\
&\quad-2(EG-FF)(\tfrac{\mathrm{d}\mathrm{d}E}{\mathrm{d}q^2}-2\tfrac{\mathrm{d}\mathrm{d}F}{\mathrm{d}p\mathord{.}\mathrm{d}q}+\tfrac{\mathrm{d}\mathrm{d}G}{\mathrm{d}p^2})
\end{aligned}
\]
\Article{12}
Da allgemein gilt
\[
\mathrm{d}x^2+\mathrm{d}y^2+\mathrm{d}z^2=E\mathrm{d}p^2+2F\mathrm{d}p\mathord{.}\mathrm{d}q+G\mathrm{d}q^2
\]
ist ersichtlich, dass \(\BareRoot{(E\mathrm{d}p^2+2F\mathrm{d}p\mathord{.}\mathrm{d}q+G\mathrm{d}q^2)}\) der allgemeine Ausdruck für das Linienelement auf einer gekrümmten Fläche ist. Die im vorigen Artikel entwickelte Analyse zeigt also, dass man zur Bestimmung des Krümmungsmaßes keine endlichen Formeln braucht, die die Koordinaten

\SourceLeaf{242}%
 \(x,y,z\) als Funktionen der Unbestimmten \(p,q\) darstellen. Der allgemeine Ausdruck für die Größe eines beliebigen Linienelements genügt. Gehen wir nun zu einigen Anwendungen dieses überaus wichtigen Satzes über.

Nehmen wir an, unsere gekrümmte Fläche lasse sich auf eine andere, gekrümmte oder ebene Fläche abwickeln, sodass jedem durch die Koordinaten \(x,y,z\) bestimmten Punkt der ersten Fläche ein bestimmter Punkt der zweiten Fläche mit den Koordinaten \(x^{\prime},y^{\prime},z^{\prime}\) entspricht. Offenbar lassen sich also auch \(x^{\prime},y^{\prime},z^{\prime}\) als Funktionen der Unbestimmten \(p,q\) auffassen. Für das Element \(\BareRoot{(\mathrm{d}x^{\prime2}+\mathrm{d}y^{\prime2}+\mathrm{d}z^{\prime2})}\) ergibt sich daher ein Ausdruck der Form
\[
\BareRoot{(E^{\prime}\mathrm{d}p^2+2F^{\prime}\mathrm{d}p\mathord{.}\mathrm{d}q+G^{\prime}\mathrm{d}q^2)}
\]
wobei auch \(E^{\prime},F^{\prime},G^{\prime}\) Funktionen von \(p,q\) bezeichnen. Schon aus dem Begriff der \textit{Abwicklung} einer Fläche auf eine andere ergibt sich, dass entsprechende Elemente auf beiden Flächen notwendig gleich sind. Daraus ergeben sich die Identitäten
\[
E=E^{\prime},\quad F=F^{\prime},\quad G=G^{\prime}
\]
Die Formel des vorigen Artikels führt somit unmittelbar zu dem bemerkenswerten

\textsc{Satz.} \textit{Wird eine gekrümmte Fläche auf irgendeine andere Fläche abgewickelt, so bleibt das Krümmungsmaß in jedem einzelnen Punkt unverändert.}

Offenbar behält auch \textit{jeder endliche Teil der gekrümmten Fläche nach der Abwicklung auf eine andere Fläche dieselbe Integralkrümmung.}

Die auf eine Ebene abwickelbaren Flächen bilden den Spezialfall, auf den die Geometer ihre Untersuchungen bisher beschränkt haben. Unsere Theorie zeigt unmittelbar, dass das Krümmungsmaß solcher Flächen in jedem Punkt \(=0\) ist. Wird ihre Beschaffenheit daher nach der dritten Methode beschrieben, so gilt überall
\[
\frac{\mathrm{d}\mathrm{d}z}{\mathrm{d}x^2}\mathord{.}\frac{\mathrm{d}\mathrm{d}z}{\mathrm{d}y^2}-(\frac{\mathrm{d}\mathrm{d}z}{\mathrm{d}x\mathord{.}\mathrm{d}y})^2=0
\]
Dieses Kriterium ist zwar seit Langem bekannt, wird aber zumeist, zumindest nach unserem Urteil, mit geringerer Strenge bewiesen, als man sich wünschen könnte.
\Article{13}
Was wir im vorigen Artikel ausgeführt haben, hängt mit einer besonderen Betrachtungsweise von Flächen zusammen, die es in hohem Maße verdient, von Geometern sorgfältig weiterentwickelt zu werden. Betrachtet man nämlich eine Fläche losgelöst von ihrer Rolle als Grenze eines Körpers und fasst sie als einen

\SourceLeaf{243}%
biegsamen, undehnbaren Körper auf, von dessen Dimensionen eine als verschwindend gilt, so hängen die Eigenschaften der Fläche zum Teil von der Form ab, in die man sie sich gebracht denkt. Zum Teil sind sie absolut und bleiben unverändert, in welche Form man die Fläche auch biegt. Die Untersuchung dieser letzteren Eigenschaften eröffnet der Geometrie ein neues und fruchtbares Feld. Zu ihnen gehören das Krümmungsmaß und die Integralkrümmung in dem Sinne, in dem wir diese Ausdrücke gebrauchen. Hierher gehören ferner die Theorie der kürzesten Linien und mehrere andere Gegenstände, deren Behandlung wir uns für später vorbehalten. Bei dieser Betrachtungsweise gelten eine ebene Fläche und eine auf eine Ebene abwickelbare Fläche, etwa eine Zylinderfläche, eine Kegelfläche und dergleichen, als ihrem Wesen nach identisch. Die angemessene Methode, die Beschaffenheit einer so betrachteten Fläche allgemein auszudrücken, beruht stets auf der Formel \(\BareRoot{(E\mathrm{d}p^2+2F\mathrm{d}p\mathord{.}\mathrm{d}q+G\mathrm{d}q^2)}\), die das Element mit den beiden Unbestimmten \(p,q\) verknüpft. Bevor wir diesen Gegenstand weiterverfolgen, müssen wir jedoch die Grundsätze der Theorie der kürzesten Linien auf einer gegebenen gekrümmten Fläche voranstellen.
\Article{14}
Eine gekrümmte Linie im Raum wird im Allgemeinen dadurch angegeben, dass die Koordinaten \(x,y,z\) ihrer einzelnen Punkte als Funktionen einer einzigen Veränderlichen dargestellt werden, die wir mit \(w\) bezeichnen. Die Länge einer solchen Linie von einem beliebigen Anfangspunkt bis zu dem Punkt mit den Koordinaten \(x,y,z\) wird durch das Integral ausgedrückt
\[
\int\mathrm{d}w\mathord{.}\BareRoot{((\tfrac{\mathrm{d}x}{\mathrm{d}w})^2+(\tfrac{\mathrm{d}y}{\mathrm{d}w})^2+(\tfrac{\mathrm{d}z}{\mathrm{d}w})^2)}
\]
Nehmen wir an, dass die Lage der gekrümmten Linie eine unendlich kleine Änderung erfährt, sodass die Koordinaten der einzelnen Punkte die Variationen \(\delta x,\delta y,\delta z\) erhalten, so ergibt sich für die Variation der gesamten Länge
\[
=\int\frac{\mathrm{d}x\mathord{.}\mathrm{d}\delta x+\mathrm{d}y\mathord{.}\mathrm{d}\delta y+\mathrm{d}z\mathord{.}\mathrm{d}\delta z}{\BareRoot{(\mathrm{d}x^2+\mathrm{d}y^2+\mathrm{d}z^2)}}
\]
Diesen Ausdruck bringen wir in die folgende Form:
\[
\begin{aligned}
&\frac{\mathrm{d}x\mathord{.}\delta x+\mathrm{d}y\mathord{.}\delta y+\mathrm{d}z\mathord{.}\delta z}{\BareRoot{(\mathrm{d}x^2+\mathrm{d}y^2+\mathrm{d}z^2)}}\\
&-\int(\delta x\mathord{.}\mathrm{d}\frac{\mathrm{d}x}{\BareRoot{(\mathrm{d}x^2+\mathrm{d}y^2+\mathrm{d}z^2)}}+\delta y\mathord{.}\mathrm{d}\frac{\mathrm{d}y}{\BareRoot{(\mathrm{d}x^2+\mathrm{d}y^2+\mathrm{d}z^2)}}\\
&\quad+\delta z\mathord{.}\mathrm{d}\frac{\mathrm{d}z}{\BareRoot{(\mathrm{d}x^2+\mathrm{d}y^2+\mathrm{d}z^2)}})
\end{aligned}
\]
Ist die Linie zwischen ihren Endpunkten die kürzeste, so muss offenbar das, was hier unter dem Integralzeichen steht, verschwinden. Soweit die Linie auf einer

\SourceLeaf{244}%
gegebenen Fläche liegen soll, deren Beschaffenheit durch die Gleichung \(P\mathrm{d}x+Q\mathrm{d}y+R\mathrm{d}z=0\) ausgedrückt wird, müssen auch die Variationen \(\delta x,\delta y,\delta z\) der Gleichung \(P\delta x+Q\delta y+R\delta z=0\) genügen. Aus bekannten Prinzipien folgt leicht, dass die Differentiale
\[
\mathrm{d}\frac{\mathrm{d}x}{\BareRoot{(\mathrm{d}x^2+\mathrm{d}y^2+\mathrm{d}z^2)}},\quad
\mathrm{d}\frac{\mathrm{d}y}{\BareRoot{(\mathrm{d}x^2+\mathrm{d}y^2+\mathrm{d}z^2)}},\quad
\mathrm{d}\frac{\mathrm{d}z}{\BareRoot{(\mathrm{d}x^2+\mathrm{d}y^2+\mathrm{d}z^2)}}
\]
der Reihe nach zu den Größen \(P,Q,R\) proportional sein müssen. Nun sei \(\mathrm{d}r\) das Element der gekrümmten Linie, \(\lambda\) der Punkt auf der Kugeloberfläche, der die Richtung dieses Elements darstellt, und \(L\) der Punkt auf der Kugeloberfläche, der die Richtung der Normalen zur gekrümmten Fläche darstellt. Schließlich seien \(\xi,\eta,\zeta\) die Koordinaten des Punktes \(\lambda\) und \(X,Y,Z\) die Koordinaten des Punktes \(L\), jeweils bezogen auf den Mittelpunkt der Kugel. Damit gilt
\[
\mathrm{d}x=\xi\mathrm{d}r,\quad\mathrm{d}y=\eta\mathrm{d}r,\quad\mathrm{d}z=\zeta\mathrm{d}r
\]
Daraus schließen wir, dass sich für jene Differentiale \(\mathrm{d}\xi,\mathrm{d}\eta,\mathrm{d}\zeta\) ergeben. Da die Größen \(P\mathord{.}\ Q\mathord{.}\ R\) zu \(X,Y,Z\) proportional sind, wird die kürzeste Linie durch die Gleichungen gekennzeichnet
\[
\frac{\mathrm{d}\xi}{X}=\frac{\mathrm{d}\eta}{Y}=\frac{\mathrm{d}\zeta}{Z}
\]
Ferner ist leicht einzusehen, dass \(\BareRoot{(\mathrm{d}\xi^2+\mathrm{d}\eta^2+\mathrm{d}\zeta^2)}\) dem kleinen Bogen auf der Kugeloberfläche gleich ist, der den Winkel zwischen den Richtungen der Tangenten am Anfang und am Ende des Elements \(\mathrm{d}r\) misst. Der Ausdruck ist also \(=\frac{\mathrm{d}r}{\rho}\), wenn \(\rho\) den Krümmungsradius der kürzesten Linie an dieser Stelle bezeichnet. Somit gilt
\[
\rho\mathrm{d}\xi=X\mathrm{d}r,\quad\rho\mathrm{d}\eta=Y\mathrm{d}r,\quad\rho\mathrm{d}\zeta=Z\mathrm{d}r
\]
\Article{15}
Nehmen wir an, dass auf einer gekrümmten Fläche von einem gegebenen Punkt \(A\) unzählige kürzeste Kurven ausgehen. Wir unterscheiden sie durch den Winkel, den das Anfangselement jeder dieser Kurven mit dem Anfangselement einer als erste gewählten Linie bildet. Es sei \(\varphi\) dieser Winkel oder allgemeiner eine Funktion davon, und \(r\) sei die Länge einer solchen kürzesten Linie vom Punkt \(A\) bis zum Punkt mit den Koordinaten \(x,y,z\). Da bestimmten Werten der Veränderlichen \(r,\varphi\) bestimmte Punkte der Fläche entsprechen, lassen sich die Koordinaten \(x,y,z\) als Funktionen von \(r,\varphi\) auffassen. Wir behalten die Bezeichnungen \(\lambda,L,\xi,\eta,\zeta,X,Y,Z\) in derselben Bedeutung bei

\SourceLeaf{245}%
wie im vorigen Artikel, sofern sie sich allgemein auf einen unbestimmten Punkt einer beliebigen kürzesten Linie beziehen.

Alle kürzesten Linien derselben Länge \(r\) enden auf einer anderen Linie. Ihre von einem beliebigen Anfangspunkt aus gemessene Länge bezeichnen wir mit \(v\). Daher lässt sich \(v\) als Funktion der Unbestimmten \(r,\varphi\) auffassen. Bezeichnen wir mit \(\lambda^{\prime}\) den Punkt auf der Kugeloberfläche, der der Richtung des Elements \(\mathrm{d}v\) entspricht, und mit \(\xi^{\prime},\eta^{\prime},\zeta^{\prime}\) seine auf den Mittelpunkt der Kugel bezogenen Koordinaten, so gilt:
\[
\frac{\mathrm{d}x}{\mathrm{d}\varphi}=\xi^{\prime}\mathord{.}\frac{\mathrm{d}v}{\mathrm{d}\varphi},\quad
\frac{\mathrm{d}y}{\mathrm{d}\varphi}=\eta^{\prime}\mathord{.}\frac{\mathrm{d}v}{\mathrm{d}\varphi},\quad
\frac{\mathrm{d}z}{\mathrm{d}\varphi}=\zeta^{\prime}\mathord{.}\frac{\mathrm{d}v}{\mathrm{d}\varphi}
\]
Hieraus und aus
\[
\frac{\mathrm{d}x}{\mathrm{d}r}=\xi,\quad\frac{\mathrm{d}y}{\mathrm{d}r}=\eta,\quad\frac{\mathrm{d}z}{\mathrm{d}r}=\zeta
\]
folgt
\[
\begin{aligned}
\frac{\mathrm{d}x}{\mathrm{d}r}\mathord{.}\frac{\mathrm{d}x}{\mathrm{d}\varphi}+\frac{\mathrm{d}y}{\mathrm{d}r}\mathord{.}\frac{\mathrm{d}y}{\mathrm{d}\varphi}+\frac{\mathrm{d}z}{\mathrm{d}r}\mathord{.}\frac{\mathrm{d}z}{\mathrm{d}\varphi}
&=(\xi\xi^{\prime}+\eta\eta^{\prime}+\zeta\zeta^{\prime})\mathord{.}\frac{\mathrm{d}v}{\mathrm{d}\varphi}\\
&=\cos\lambda\lambda^{\prime}\mathord{.}\frac{\mathrm{d}v}{\mathrm{d}\varphi}
\end{aligned}
\]
Die linke Seite dieser Gleichung, die ebenfalls eine Funktion von \(r,\varphi\) ist, bezeichnen wir mit \(S\). Differenziert man sie nach \(r\), so ergibt sich:
\[
\begin{aligned}
\frac{\mathrm{d}S}{\mathrm{d}r}&=\frac{\mathrm{d}\mathrm{d}x}{\mathrm{d}r^2}\mathord{.}\frac{\mathrm{d}x}{\mathrm{d}\varphi}+\frac{\mathrm{d}\mathrm{d}y}{\mathrm{d}r^2}\mathord{.}\frac{\mathrm{d}y}{\mathrm{d}\varphi}+\frac{\mathrm{d}\mathrm{d}z}{\mathrm{d}r^2}\mathord{.}\frac{\mathrm{d}z}{\mathrm{d}\varphi}\\
&\quad+\tfrac{1}{2}\mathord{.}\frac{\mathrm{d}((\tfrac{\mathrm{d}x}{\mathrm{d}r})^2+(\tfrac{\mathrm{d}y}{\mathrm{d}r})^2+(\tfrac{\mathrm{d}z}{\mathrm{d}r})^2)}{\mathrm{d}\varphi}\\
&=\frac{\mathrm{d}\xi}{\mathrm{d}r}\mathord{.}\frac{\mathrm{d}x}{\mathrm{d}\varphi}+\frac{\mathrm{d}\eta}{\mathrm{d}r}\mathord{.}\frac{\mathrm{d}y}{\mathrm{d}\varphi}+\frac{\mathrm{d}\zeta}{\mathrm{d}r}\mathord{.}\frac{\mathrm{d}z}{\mathrm{d}\varphi}\\
&\quad+\tfrac{1}{2}\mathord{.}\frac{\mathrm{d}(\xi\xi+\eta\eta+\zeta\zeta)}{\mathrm{d}\varphi}
\end{aligned}
\]
Nun gilt \(\xi\xi+\eta\eta+\zeta\zeta=1\), das Differential dieser Summe ist also \(=0\). Wenn \(\rho\) auch hier den Krümmungsradius auf der Linie \(r\) bezeichnet, ergibt sich aus dem vorigen Artikel
\[
\frac{\mathrm{d}\xi}{\mathrm{d}r}=\frac{X}{\rho},\quad\frac{\mathrm{d}\eta}{\mathrm{d}r}=\frac{Y}{\rho},\quad\frac{\mathrm{d}\zeta}{\mathrm{d}r}=\frac{Z}{\rho}
\]
Damit erhalten wir
\[
\frac{\mathrm{d}S}{\mathrm{d}r}=\frac{1}{\rho}\mathord{.}(X\xi^{\prime}+Y\eta^{\prime}+Z\zeta^{\prime})\mathord{.}\frac{\mathrm{d}v}{\mathrm{d}\varphi}=\frac{1}{\rho}\mathord{.}\cos L\lambda^{\prime}\mathord{.}\frac{\mathrm{d}v}{\mathrm{d}\varphi}=0
\]
denn \(\lambda^{\prime}\) liegt offenbar auf dem Großkreis mit dem Pol \(L\). Daraus schließen wir, dass \(S\) von \(r\) unabhängig und somit eine Funktion allein von \(\varphi\) ist. Für \(r=0\) gilt aber offenbar \(v=0\) und folglich auch \(\frac{\mathrm{d}v}{\mathrm{d}\varphi}=0\) sowie \(S=0\), unabhängig von \(\varphi\). Daher muss allgemein \(S=0\) gelten, also \(\cos\lambda\lambda^{\prime}=0\), das heißt \(\lambda\lambda^{\prime}=90^{0}\). Daraus schließen wir

\par\indent\SourceLeaf{246}%
\textsc{Satz.} \textit{Zieht man auf einer gekrümmten Fläche von demselben Anfangspunkt aus unzählige kürzeste Linien gleicher Länge, so steht die Linie, die ihre Endpunkte verbindet, auf jeder von ihnen senkrecht.}

Wir hielten es für lohnend, diesen Satz aus der grundlegenden Eigenschaft der kürzesten Linien herzuleiten. Seine Richtigkeit lässt sich auch ohne Rechnung durch folgende Überlegung einsehen. Es seien \(AB,AB^{\prime}\) zwei kürzeste Linien gleicher Länge, die bei \(A\) einen unendlich kleinen Winkel einschließen. Nehmen wir an, einer der Winkel, die das Element \(BB^{\prime}\) mit den Linien \(BA,B^{\prime}A\) bildet, weiche um einen endlichen Betrag von einem rechten Winkel ab. Nach dem Gesetz der Stetigkeit ist dann der eine Winkel größer als ein rechter Winkel, der andere kleiner. Der Winkel bei \(B\) sei \(=90^{0}-\omega\). Auf der Linie \(BA\) wählen wir einen Punkt \(C\) so, dass \(BC=BB^{\prime}\mathord{.}\mathrm{cosec}\,\omega\) gilt. Da wir das unendlich kleine Dreieck \(BB^{\prime}C\) als eben behandeln dürfen, gilt \(CB^{\prime}=BC\mathord{.}\cos\omega\) und damit
\[
\begin{aligned}
AC+CB^{\prime}&=AC+BC\mathord{.}\cos\omega=AB-BC\mathord{.}(1-\cos\omega)\\
&=AB^{\prime}-BC(1-\cos\omega)
\end{aligned}
\]
das heißt, der Weg vom Punkt \(A\) zu \(B^{\prime}\) über den Punkt \(C\) ist kürzer als die kürzeste Linie. Q. E. A.
\Needspace{10\baselineskip}\Article{16}
Dem Satz des vorigen Artikels fügen wir einen weiteren hinzu, den wir so formulieren. \textit{Denken wir uns auf einer gekrümmten Fläche eine beliebige Linie, von deren einzelnen Punkten unzählige kürzeste Linien gleicher Länge unter rechten Winkeln und nach derselben Seite ausgehen. Die Kurve, die ihre anderen Endpunkte verbindet, schneidet jede von ihnen unter einem rechten Winkel.} Zum Beweis genügt in der vorangegangenen Analyse eine einzige Änderung. Hier muss \(\varphi\) die von einem beliebigen Punkt aus gemessene Länge der \textit{gegebenen} Kurve bezeichnen oder, wenn Sie es vorziehen, eine Funktion dieser Länge. Die gesamte Argumentation gilt dann auch hier, mit der Änderung, dass \(S=0\) für \(r=0\) bereits in der Voraussetzung selbst enthalten ist. Dieser zweite Satz ist übrigens allgemeiner als der vorige, den man als darin enthalten ansehen kann, wenn man als gegebene Linie einen unendlich kleinen Kreis um den Mittelpunkt \(A\) wählt. Schließlich bemerken wir, dass auch hier geometrische Überlegungen an die Stelle der Analyse treten können. Da sie jedoch hinreichend naheliegen, gehen wir hier nicht näher darauf ein.
\Article{17}
Wir kehren zu der Formel \(\BareRoot{(E\mathrm{d}p^2+2F\mathrm{d}p\mathord{.}\mathrm{d}q+G\mathrm{d}q^2)}\) zurück, die allgemein

\SourceLeaf{247}%
die Größe des Linienelements auf einer gekrümmten Fläche angibt. Untersuchen wir zunächst die geometrische Bedeutung der Koeffizienten \(E,F,G\). Schon in Artikel 5 haben wir darauf hingewiesen, dass man sich auf einer gekrümmten Fläche zwei Liniensysteme denken kann. Auf jeder Linie des ersten Systems ist allein \(p\) veränderlich und \(q\) konstant. Auf jeder Linie des zweiten Systems ist allein \(q\) veränderlich und \(p\) konstant. Jeder Punkt der Fläche kann als Schnittpunkt einer Linie des ersten Systems mit einer Linie des zweiten angesehen werden. Das an diesen Punkt angrenzende Element der ersten Linie, das der Änderung \(\mathrm{d}p\) entspricht, ist dann \(=\BareRoot{E}\mathord{.}\mathrm{d}p\). Das Element der zweiten Linie, das der Änderung \(\mathrm{d}q\) entspricht, ist \(=\BareRoot{G}\mathord{.}\mathrm{d}q\). Bezeichnen wir schließlich mit \(\omega\) den Winkel zwischen diesen Elementen, so sieht man leicht, dass \(\cos\omega=\frac{F}{\BareRoot{EG}}\) gilt. Der Flächeninhalt des parallelogrammförmigen Elements auf der gekrümmten Fläche zwischen den beiden Linien des ersten Systems zu \(q,q+\mathrm{d}q\) und den beiden Linien des zweiten Systems zu \(p,p+\mathrm{d}p\) ist \(\BareRoot{(EG-FF)}\mathrm{d}p\mathord{.}\mathrm{d}q\).

Eine beliebige Linie auf der gekrümmten Fläche, die zu keinem der beiden Systeme gehört, entsteht, wenn man \(p\) und \(q\) als Funktionen einer einzigen neuen Veränderlichen auffasst oder eine der beiden Größen als Funktion der anderen. Es sei \(s\) die Länge einer solchen Kurve, von einem beliebigen Anfangspunkt aus gemessen, wobei wahlweise die eine oder die andere Richtung als positiv gilt. Bezeichnen wir mit \(\theta\) den Winkel, den das Element \(\mathrm{d}s=\BareRoot{(E\mathrm{d}p^2+2F\mathrm{d}p\mathord{.}\mathrm{d}q+G\mathrm{d}q^2)}\) mit der durch seinen Anfangspunkt gezogenen Linie des ersten Systems bildet. Damit keine Mehrdeutigkeit bleibt, nehmen wir an, dass der Winkel stets von dem Zweig dieser Linie aus gemessen wird, auf dem \(p\) wächst, und nach der Seite hin positiv zählt, auf der \(q\) wächst. Mit diesen Festlegungen ergeben sich leicht die folgenden Beziehungen
\[
\begin{aligned}
\cos\theta\mathord{.}\mathrm{d}s&=\BareRoot{E}\mathord{.}\mathrm{d}p+\BareRoot{G}\mathord{.}\cos\omega\mathord{.}\mathrm{d}q=\frac{E\mathrm{d}p+F\mathrm{d}q}{\BareRoot{E}}\\
\sin\theta\mathord{.}\mathrm{d}s&=\BareRoot{G}\mathord{.}\sin\omega\mathord{.}\mathrm{d}q=\frac{\BareRoot{(EG-FF)}\mathord{.}\mathrm{d}q}{\BareRoot{E}}
\end{aligned}
\]
\Article{18}
Wir untersuchen nun, unter welcher Bedingung diese Linie die kürzeste ist. Da ihre Länge \(s\) durch das Integral
\[
s=\int\BareRoot{(E\mathrm{d}p^2+2F\mathrm{d}p\mathord{.}\mathrm{d}q+G\mathrm{d}q^2)}
\]
gegeben ist, verlangt die Bedingung für ein Minimum, dass die Variation dieses Integrals, die durch eine unendlich kleine Änderung des Linienverlaufs entsteht, \(=0\) ist. Für unseren Zweck lässt sich die Rechnung in diesem Fall leichter ausführen, wenn wir \(p\) als Funktion von \(q\) auffassen.

\SourceLeaf{248}%
Bezeichnen wir bei dieser Wahl die Variation mit dem Zeichen \(\delta\), so erhalten wir
\[
\begin{aligned}
\delta s&=\int\frac{(\tfrac{\mathrm{d}E}{\mathrm{d}p}\mathord{.}\mathrm{d}p^2+\tfrac{2\mathrm{d}F}{\mathrm{d}p}\mathord{.}\mathrm{d}p\mathord{.}\mathrm{d}q+\tfrac{\mathrm{d}G}{\mathrm{d}p}\mathrm{d}q^2)\delta p+(2E\mathrm{d}p+2F\mathrm{d}q)\mathrm{d}\delta p}{2\mathrm{d}s}\\
&=\frac{E\mathrm{d}p+F\mathrm{d}q}{\mathrm{d}s}\mathord{.}\delta p+\int\delta p\mathord{.}\{\frac{\tfrac{\mathrm{d}E}{\mathrm{d}p}\mathord{.}\mathrm{d}p^2+\tfrac{2\mathrm{d}F}{\mathrm{d}p}\mathord{.}\mathrm{d}p\mathord{.}\mathrm{d}q+\tfrac{\mathrm{d}G}{\mathrm{d}p}\mathord{.}\mathrm{d}q^2}{2\mathrm{d}s}-\mathrm{d}\mathord{.}\frac{E\mathrm{d}p+F\mathrm{d}q}{\mathrm{d}s}\}
\end{aligned}
\]
Offenbar muss das, was hier unter dem Integralzeichen steht, unabhängig von \(\delta p\) verschwinden. Somit gilt
\[
\begin{aligned}
\frac{\mathrm{d}E}{\mathrm{d}p}\mathord{.}\mathrm{d}p^2+\frac{2\mathrm{d}F}{\mathrm{d}p}\mathord{.}\mathrm{d}p\mathord{.}\mathrm{d}q+\frac{\mathrm{d}G}{\mathrm{d}p}\mathord{.}\mathrm{d}q^2&=2\mathrm{d}s\mathord{.}\mathrm{d}\mathord{.}\frac{E\mathrm{d}p+F\mathrm{d}q}{\mathrm{d}s}\\
&=2\mathrm{d}s\mathord{.}\mathrm{d}\mathord{.}\BareRoot{E}\mathord{.}\cos\theta\\
&=\frac{\mathrm{d}s\mathord{.}\mathrm{d}E\mathord{.}\cos\theta}{\BareRoot{E}}-2\mathrm{d}s\mathord{.}\mathrm{d}\theta\mathord{.}\BareRoot{E}\mathord{.}\sin\theta\\
&=\frac{(E\mathrm{d}p+F\mathrm{d}q)\mathrm{d}E}{E}-\BareRoot{(EG-FF)}\mathord{.}\mathrm{d}q\mathord{.}\mathrm{d}\theta\\
&=(\frac{E\mathrm{d}p+F\mathrm{d}q}{E})\mathord{.}(\frac{\mathrm{d}E}{\mathrm{d}p}\mathord{.}\mathrm{d}p+\frac{\mathrm{d}E}{\mathrm{d}q}\mathord{.}\mathrm{d}q)\\
&\quad-2\BareRoot{(EG-FF)}\mathord{.}\mathrm{d}q\mathord{.}\mathrm{d}\theta
\end{aligned}
\]
Daraus erhalten wir die folgende Bedingungsgleichung für eine kürzeste Linie:
\[
\begin{aligned}
\BareRoot{(EG-FF)}\mathord{.}\mathrm{d}\theta
&=\tfrac{1}{2}\frac{F}{E}\mathord{.}\frac{\mathrm{d}E}{\mathrm{d}p}\mathord{.}\mathrm{d}p+\tfrac{1}{2}\mathord{.}\frac{F}{E}\mathord{.}\frac{\mathrm{d}E}{\mathrm{d}q}\mathord{.}\mathrm{d}q\\
&\quad+\tfrac{1}{2}\mathord{.}\frac{\mathrm{d}E}{\mathrm{d}q}\mathord{.}\mathrm{d}p-\frac{\mathrm{d}F}{\mathrm{d}p}\mathrm{d}p-\tfrac{1}{2}\mathord{.}\frac{\mathrm{d}G}{\mathrm{d}p}\mathrm{d}q
\end{aligned}
\]
die sich auch so schreiben lässt
\[
\BareRoot{(EG-FF)}\mathord{.}\mathrm{d}\theta=\tfrac{1}{2}\frac{F}{E}\mathord{.}\mathrm{d}E+\tfrac{1}{2}\mathord{.}\frac{\mathrm{d}E}{\mathrm{d}q}\mathord{.}\mathrm{d}p-\frac{\mathrm{d}F}{\mathrm{d}p}\mathord{.}\mathrm{d}p-\tfrac{1}{2}\mathord{.}\frac{\mathrm{d}G}{\mathrm{d}p}\mathord{.}\mathrm{d}q
\]
Ferner lässt sich mithilfe der Gleichung
\[
\mathrm{cotg}\,\theta=\frac{E}{\BareRoot{(EG-FF)}}\mathord{.}\frac{\mathrm{d}p}{\mathrm{d}q}+\frac{F}{\BareRoot{(EG-FF)}}
\]
aus jener Gleichung der Winkel \(\theta\) eliminieren und so eine Differentialgleichung zweiter Ordnung zwischen \(p\) und \(q\) herleiten. Diese wäre jedoch komplizierter und für Anwendungen weniger brauchbar als die vorhergehende.
\Article{19}
Die allgemeinen Formeln, die wir in den Artikeln 11 und 18 für das Krümmungsmaß und die Richtungsänderung einer kürzesten Linie hergeleitet haben, werden viel einfacher, wenn die Größen \(p,q\) so gewählt sind, dass die Linien des ersten Systems die Linien des zweiten überall rechtwinklig schneiden, das heißt, dass allgemein \(\omega=90^{0}\) oder \(F=0\) gilt. Für das Krümmungsmaß ergibt sich dann

\SourceLeaf{249}%
\[
\begin{aligned}
4EEGGk&=E\mathord{.}\frac{\mathrm{d}E}{\mathrm{d}q}\mathord{.}\frac{\mathrm{d}G}{\mathrm{d}q}+E(\frac{\mathrm{d}G}{\mathrm{d}p})^2+G\mathord{.}\frac{\mathrm{d}E}{\mathrm{d}p}\mathord{.}\frac{\mathrm{d}G}{\mathrm{d}p}\\
&\quad+G(\frac{\mathrm{d}E}{\mathrm{d}q})^2-2EG(\frac{\mathrm{d}\mathrm{d}E}{\mathrm{d}q^2}+\frac{\mathrm{d}\mathrm{d}G}{\mathrm{d}p^2})
\end{aligned}
\]
und für die Änderung des Winkels \(\theta\)
\[
\BareRoot{EG}\mathord{.}\mathrm{d}\theta=\tfrac{1}{2}\mathord{.}\frac{\mathrm{d}E}{\mathrm{d}q}\mathord{.}\mathrm{d}p-\tfrac{1}{2}\mathord{.}\frac{\mathrm{d}G}{\mathrm{d}p}\mathord{.}\mathrm{d}q
\]
\par\indent Unter den verschiedenen Fällen, in denen diese Orthogonalitätsbedingung gilt, ist derjenige der wichtigste, in dem alle Linien eines der beiden Systeme, etwa des ersten, kürzeste Linien sind. Bei einem konstanten Wert von \(q\) ist der Winkel \(\theta\) hier also \(=0\). Die eben angegebene Gleichung für die Änderung des Winkels \(\theta\) zeigt daher, dass \(\frac{\mathrm{d}E}{\mathrm{d}q}=0\) gelten muss, dass also der Koeffizient \(E\) von \(q\) unabhängig sein muss. Somit muss \(E\) entweder konstant oder eine Funktion von \(p\) allein sein. Am einfachsten ist es, für \(p\) die Länge jeder Linie des ersten Systems selbst zu wählen, und zwar von dem Punkt aus gemessen, in dem sich alle Linien des ersten Systems treffen, wenn es einen solchen Punkt gibt, oder, falls sie keinen gemeinsamen Schnittpunkt haben, von einer beliebigen Linie des zweiten Systems aus. Mit diesen Festlegungen ist klar, dass \(p\) und \(q\) nun dieselben Größen bezeichnen, die wir in den Artikeln 15 und 16 durch \(r\) und \(\varphi\) ausgedrückt haben, und dass sich \(E=1\) ergibt. Die beiden vorhergehenden Formeln gehen damit in die folgenden über:
\[
\begin{aligned}
4GGk&=(\frac{\mathrm{d}G}{\mathrm{d}p})^2-2G\frac{\mathrm{d}\mathrm{d}G}{\mathrm{d}p^2}\\
\BareRoot{G}\mathord{.}\mathrm{d}\theta&=-\tfrac{1}{2}\mathord{.}\frac{\mathrm{d}G}{\mathrm{d}p}\mathord{.}\mathrm{d}q
\end{aligned}
\]
oder, wenn wir \(\BareRoot{G}=m\) setzen,
\[
k=-\frac{1}{m}\mathord{.}\frac{\mathrm{d}\mathrm{d}m}{\mathrm{d}p^2},\qquad\mathrm{d}\theta=-\frac{\mathrm{d}m}{\mathrm{d}p}\mathord{.}\mathrm{d}q
\]
Im Allgemeinen ist \(m\) eine Funktion von \(p,q\) und \(m\mathrm{d}q\) der Ausdruck für das Element einer beliebigen Linie des zweiten Systems. Im besonderen Fall, dass alle Linien \(p\) vom selben Punkt ausgehen, muss für \(p=0\) offenbar \(m=0\) gelten. Wählen wir in diesem Fall außerdem für \(q\) den Winkel, den das erste Element einer beliebigen Linie des ersten Systems mit dem Element einer beliebig ausgewählten dieser Linien bildet, so ist für einen unendlich kleinen Wert von \(p\) das Element der Linie des zweiten Systems, die man als einen mit dem Radius \(p\) beschriebenen Kreis auffassen kann, \(=p\mathrm{d}q\). Somit gilt für einen unendlich kleinen Wert von \(p,m=p\). Folglich gelten für \(p=0\) zugleich \(m=0\) und \(\frac{\mathrm{d}m}{\mathrm{d}p}=1\).
\Article{20}
Bleiben wir noch bei derselben Annahme. Es bezeichne also \(p\) allgemein die Länge einer kürzesten Linie, die von einem festen Punkt \(A\) zu einem beliebigen Punkt der Fläche gezogen wird,

\SourceLeaf{250}%
und \(q\) den Winkel, den das erste Element dieser Linie mit dem ersten Element einer gegebenen, von \(A\) ausgehenden kürzesten Linie bildet. Es sei \(B\) ein fester Punkt auf dieser Linie, auf der \(q=0\) gilt, und \(C\) ein anderer fester Punkt der Fläche, für den wir den Wert von \(q\) einfach mit \(A\) bezeichnen. Nehmen wir an, die Punkte \(B,C\) seien durch eine kürzeste Linie verbunden. Die von \(B\) aus gemessenen Strecken dieser Linie bezeichnen wir wie in Artikel 18 allgemein mit \(s\). Ebenso bezeichnen wir mit \(\theta\) den Winkel, den ein beliebiges Element \(\mathrm{d}s\) mit dem Element \(\mathrm{d}p\) bildet. Schließlich seien \(\theta^{0},\theta^{\prime}\) die Werte des Winkels \(\theta\) in den Punkten \(B,C\). Wir haben also auf der gekrümmten Fläche ein von kürzesten Linien begrenztes Dreieck. Seine Winkel bei \(B\) und \(C\) bezeichnen wir einfach mit denselben Buchstaben. Der erste ist die Ergänzung des Winkels \(\theta^{0}\) zu \(180^{0}\), der zweite der Winkel \(\theta^{\prime}\) selbst. Wer unsere Rechnung betrachtet, sieht leicht, dass alle Winkel in Zahlen anstelle von Graden ausgedrückt sind und der Winkel \(57^{0}\,17^{\prime}\,45^{\prime\prime}\), zu dem ein dem Radius gleicher Bogen gehört, als Einheit gilt. Bezeichnen wir also den Kreisumfang mit \(2\pi\), so müssen wir setzen
\[
\theta^{0}=\pi-B,\qquad\theta^{\prime}=C
\]
Untersuchen wir nun die Gesamtkrümmung dieses Dreiecks. Sie ist \(=\int k\mathrm{d}\sigma\), wobei \(\mathrm{d}\sigma\) ein Flächenelement des Dreiecks bezeichnet. Da dieses Element durch \(m\mathrm{d}p\mathord{.}\mathrm{d}q\) ausgedrückt wird, müssen wir das Integral \(\int\!\int km\mathrm{d}p\mathord{.}\mathrm{d}q\) über die ganze Dreiecksfläche bestimmen. Beginnen wir mit der Integration nach \(p\). Wegen \(k=-\frac{1}{m}\mathord{.}\frac{\mathrm{d}\mathrm{d}m}{\mathrm{d}p^2}\) erhalten wir \(\mathrm{d}q\mathord{.}(\mathrm{Const.}-\frac{\mathrm{d}m}{\mathrm{d}p})\) für die Gesamtkrümmung des Flächenstücks zwischen den Linien des ersten Systems, denen die Werte \(q,q+\mathrm{d}q\) der zweiten Veränderlichen entsprechen. Da diese Krümmung für \mbox{\(p=0\)} verschwinden muss, muss die durch die Integration eingeführte Konstante gleich dem Wert von \(\frac{\mathrm{d}m}{\mathrm{d}p}\) für \(p=0\) sein, also gleich eins. Wir erhalten somit \(\mathrm{d}q(1-\frac{\mathrm{d}m}{\mathrm{d}p})\), wobei für \(\frac{\mathrm{d}m}{\mathrm{d}p}\) der Wert am Ende dieses Flächenstücks auf der Linie \(CB\) einzusetzen ist. Auf dieser Linie gilt jedoch nach dem vorhergehenden Artikel \(\frac{\mathrm{d}m}{\mathrm{d}p}\mathord{.}\mathrm{d}q=-\mathrm{d}\theta\), sodass unser Ausdruck in \(\mathrm{d}q+\mathrm{d}\theta\) übergeht. Führen wir nun die zweite Integration von \(q=0\) bis \(q=A\) aus, so erhalten wir die Gesamtkrümmung des Dreiecks \(=A+\theta^{\prime}-\theta^{0}=A+B+C-\pi\).

Die Gesamtkrümmung ist gleich dem Flächeninhalt des Teils der Kugeloberfläche, der dem Dreieck entspricht, mit positivem oder negativem Vorzeichen, je nachdem, ob die gekrümmte Fläche, auf der das Dreieck liegt, konkav-konkav oder konkav-konvex ist. Als Flächeneinheit dient das Quadrat, dessen Seite die Längeneinheit (der Radius der Kugel) ist. Damit ist der Flächeninhalt der ganzen Kugeloberfläche \(=4\pi\). Der Teil der Kugeloberfläche,

\SourceLeaf{251}%
der dem Dreieck entspricht, verhält sich somit zur ganzen Kugeloberfläche wie \(\pm(A+B+C-\pi)\) zu \(4\pi\). Dieser Satz, der, wenn wir uns nicht täuschen, zu den elegantesten der Theorie der gekrümmten Flächen zu gehören scheint, lässt sich auch so aussprechen:

\textit{Um wie viel die Winkelsumme eines von kürzesten Linien gebildeten Dreiecks auf einer konkav-konkaven gekrümmten Fläche \(180^{0}\) übersteigt oder die Winkelsumme eines von kürzesten Linien gebildeten Dreiecks auf einer konkav-konvexen gekrümmten Fläche hinter \(180^{0}\) zurückbleibt, wird durch den Flächeninhalt des Teils der Kugeloberfläche gemessen, der diesem Dreieck über die Richtungen der Normalen entspricht, wenn man die ganze Kugeloberfläche mit 720 Grad gleichsetzt.}

Allgemeiner ist in einem beliebigen Vieleck mit \(n\) Seiten, die jeweils von kürzesten Linien gebildet werden, der Überschuss der Winkelsumme über \mbox{\(2n-4\)} rechte Winkel oder ihr Fehlbetrag gegenüber \(2n-4\) rechten Winkeln (je nach der Art der Flächenkrümmung) gleich dem Flächeninhalt des entsprechenden Vielecks auf der Kugeloberfläche, wenn man die ganze Kugeloberfläche mit 720 Grad gleichsetzt. Das ergibt sich unmittelbar aus dem vorhergehenden Satz, indem man das Vieleck in Dreiecke zerlegt.
\Article{21}
Geben wir den Zeichen \(p,q,E,F,G,\omega\) wieder die allgemeinen Bedeutungen, die sie oben hatten, und nehmen wir an, dass die Beschaffenheit der gekrümmten Fläche außerdem auf ähnliche Weise durch zwei andere Veränderliche \(p^{\prime},q^{\prime}\) bestimmt ist, wobei das allgemeine Linienelement ausgedrückt wird durch
\[
\BareRoot{(E^{\prime}\mathrm{d}p^{\prime2}+2F^{\prime}\mathrm{d}p^{\prime}\mathord{.}\mathrm{d}q^{\prime}+G^{\prime}\mathrm{d}q^{\prime2})}
\]
Jedem durch bestimmte Werte der Veränderlichen \(p,q\) festgelegten Punkt der Fläche entsprechen somit bestimmte Werte der Veränderlichen \(p^{\prime},q^{\prime}\). Diese sind daher Funktionen von \(p,q\), und wir nehmen an, dass ihre Differentiation ergibt
\[
\begin{aligned}
\mathrm{d}p^{\prime}&=\alpha\mathrm{d}p+\varbeta\mathrm{d}q\\
\mathrm{d}q^{\prime}&=\gamma\mathrm{d}p+\delta\mathrm{d}q
\end{aligned}
\]
Wir wollen nun die geometrische Bedeutung dieser Koeffizienten \(\alpha,\varbeta,\gamma,\delta\) untersuchen.

\textit{Vier} Liniensysteme kann man sich nun auf der gekrümmten Fläche vorstellen, für die jeweils \(q,p,q^{\prime},p^{\prime}\) konstant sind. Denken wir uns durch einen festen Punkt, dem die Werte \(p,q,p^{\prime},q^{\prime}\) der Veränderlichen entsprechen, die vier zu den einzelnen Systemen gehörenden Linien gezogen, so sind die Elemente dieser Linien, die den positiven Änderungen

\SourceLeaf{252}%
\(\mathrm{d}p,\mathrm{d}q,\mathrm{d}p^{\prime},\mathrm{d}q^{\prime}\) entsprechen,
\[
\BareRoot{E}\mathord{.}\mathrm{d}p,\qquad\BareRoot{G}\mathord{.}\mathrm{d}q,\qquad\BareRoot{E^{\prime}}\mathord{.}\mathrm{d}q^{\prime},\qquad\BareRoot{G^{\prime}}\mathord{.}\mathrm{d}q^{\prime}
\]
Die Winkel, welche die Richtungen dieser Elemente mit einer beliebigen festen Richtung bilden, bezeichnen wir mit \(M,N,M^{\prime},N^{\prime}\). Wir messen sie in dem Sinn, in dem die zweite Richtung zur ersten liegt, sodass \(\sin(N-M)\) positiv ist. Wir nehmen an (was zulässig ist), dass die vierte im selben Sinn zur dritten liegt, sodass auch \(\sin(N^{\prime}-M^{\prime})\) positiv ist. Betrachten wir unter diesen Festlegungen einen anderen Punkt, der vom ersten unendlich wenig entfernt ist und dem die Werte der Veränderlichen
\[
p+\mathrm{d}p,\quad q+\mathrm{d}q,\quad p^{\prime}+\mathrm{d}p^{\prime},\quad q^{\prime}+\mathrm{d}q^{\prime}
\]
entsprechen, so erkennt man bei ein wenig Aufmerksamkeit, dass allgemein, also unabhängig von den Werten der Änderungen \(\mathrm{d}p,\mathrm{d}q,\mathrm{d}p^{\prime},\mathrm{d}q^{\prime}\), gilt
\[
\begin{aligned}
&\BareRoot{E}\mathord{.}\mathrm{d}p\mathord{.}\sin M+\BareRoot{G}\mathord{.}\mathrm{d}q\mathord{.}\sin N\\
&=\BareRoot{E^{\prime}}\mathord{.}\mathrm{d}p^{\prime}\mathord{.}\sin M^{\prime}+\BareRoot{G^{\prime}}\mathord{.}\mathrm{d}q^{\prime}\mathord{.}\sin N^{\prime}
\end{aligned}
\]
denn jeder der beiden Ausdrücke ist einfach der Abstand des neuen Punkts von der Geraden, von der aus die Richtungswinkel gemessen werden. Nach der oben eingeführten Schreibweise gilt aber \(N-M=\omega\). Entsprechend setzen wir \(N^{\prime}-M^{\prime}=\omega^{\prime}\) und außerdem \(N-M^{\prime}=\psi\). Die soeben gefundene Gleichung lässt sich daher in der folgenden Form schreiben
\[
\begin{aligned}
&\BareRoot{E}\mathord{.}\mathrm{d}p\mathord{.}\sin(M^{\prime}-\omega+\psi)+\BareRoot{G}\mathord{.}\mathrm{d}q\mathord{.}\sin(M^{\prime}+\psi)\\
&=\BareRoot{E^{\prime}}\mathord{.}\mathrm{d}p^{\prime}\mathord{.}\sin M^{\prime}+\BareRoot{G^{\prime}}\mathord{.}\mathrm{d}q^{\prime}\mathord{.}\sin(M^{\prime}+\omega^{\prime})
\end{aligned}
\]
oder in dieser Form
\[
\begin{aligned}
&\BareRoot{E}\mathord{.}\mathrm{d}p\mathord{.}\sin(N^{\prime}-\omega-\omega^{\prime}+\psi)+\BareRoot{G}\mathord{.}\mathrm{d}q\mathord{.}\sin(N^{\prime}-\omega^{\prime}+\psi)\\
&=\BareRoot{E^{\prime}}\mathord{.}\mathrm{d}p^{\prime}\mathord{.}\sin(N^{\prime}-\omega^{\prime})+\BareRoot{G^{\prime}}\mathord{.}\mathrm{d}q^{\prime}\mathord{.}\sin N^{\prime}
\end{aligned}
\]

Da die Gleichung offenbar von der Ausgangsrichtung unabhängig sein muss, darf man diese beliebig wählen. Setzen wir in der zweiten Form \(N^{\prime}=0\) oder in der ersten \(M^{\prime}=0\), so erhalten wir die folgenden Gleichungen:
\[
\begin{aligned}
\BareRoot{E^{\prime}}\mathord{.}\sin\omega^{\prime}\mathord{.}\mathrm{d}p^{\prime}&=\BareRoot{E}\mathord{.}\sin(\omega+\omega^{\prime}-\psi)\mathord{.}\mathrm{d}p+\BareRoot{G}\mathord{.}\sin(\omega^{\prime}-\psi)\mathord{.}\mathrm{d}q\\
\BareRoot{G^{\prime}}\mathord{.}\sin\omega^{\prime}\mathord{.}\mathrm{d}q^{\prime}&=\BareRoot{E}\mathord{.}\sin(\psi-\omega)\mathord{.}\mathrm{d}p+\BareRoot{G}\mathord{.}\sin\psi\mathord{.}\mathrm{d}q
\end{aligned}
\]
Da diese Gleichungen identisch sein müssen mit
\[
\begin{aligned}
\mathrm{d}p^{\prime}&=\alpha\mathrm{d}p+\beta\mathrm{d}q\\
\mathrm{d}q^{\prime}&=\gamma\mathrm{d}p+\delta\mathrm{d}q
\end{aligned}
\]

\SourceLeaf{253}%
bestimmen sie die Koeffizienten \(\alpha\mathord{.}\ \beta,\ \gamma\mathord{.}\ \delta\). Es gilt
\[
\begin{aligned}
\alpha&=\BareRoot{\frac{E}{E^{\prime}}}\mathord{.}\frac{\sin(\omega+\omega^{\prime}-\psi)}{\sin\omega^{\prime}},&\quad\beta&=\BareRoot{\frac{G}{E^{\prime}}}\mathord{.}\frac{\sin(\omega^{\prime}-\psi)}{\sin\omega^{\prime}}\\
\gamma&=\BareRoot{\frac{E}{G^{\prime}}}\mathord{.}\frac{\sin(\psi-\omega)}{\sin\omega^{\prime}},&\delta&=\BareRoot{\frac{G}{G^{\prime}}}\mathord{.}\frac{\sin\psi}{\sin\omega^{\prime}}
\end{aligned}
\]
Hinzuzufügen sind die Gleichungen
\[
\begin{aligned}
\cos\omega&=\frac{F}{\BareRoot{EG}},&\cos\omega^{\prime}&=\frac{F^{\prime}}{\BareRoot{E^{\prime}G^{\prime}}},\\
\sin\omega&=\BareRoot{\frac{EG-FF}{EG}},&\sin\omega^{\prime}&=\BareRoot{\frac{E^{\prime}G^{\prime}-F^{\prime}F^{\prime}}{E^{\prime}G^{\prime}}}
\end{aligned}
\]
sodass die vier Gleichungen auch so geschrieben werden können
\[
\begin{aligned}
\alpha\BareRoot{(E^{\prime}G^{\prime}-F^{\prime}F^{\prime})}&=\BareRoot{EG^{\prime}}\mathord{.}\sin(\omega+\omega^{\prime}-\psi)\\
\beta\BareRoot{(E^{\prime}G^{\prime}-F^{\prime}F^{\prime})}&=\BareRoot{GG^{\prime}}\mathord{.}\sin(\omega^{\prime}-\psi)\\
\gamma\BareRoot{(E^{\prime}G^{\prime}-F^{\prime}F^{\prime})}&=\BareRoot{EE^{\prime}}\mathord{.}\sin(\psi-\omega)\\
\delta\BareRoot{(E^{\prime}G^{\prime}-F^{\prime}F^{\prime})}&=\BareRoot{GE^{\prime}}\mathord{.}\sin\psi
\end{aligned}
\]

Da die Substitutionen \(\mathrm{d}p^{\prime}=\alpha\mathrm{d}p+\varbeta\mathrm{d}q\) und \(\mathrm{d}q^{\prime}=\gamma\mathrm{d}p+\delta\mathrm{d}q\) das Trinom \(E^{\prime}\mathrm{d}p^{\prime2}+2F^{\prime}\mathrm{d}p^{\prime}\mathord{.}\mathrm{d}q^{\prime}+G^{\prime}\mathrm{d}q^{\prime2}\) in \(E\mathrm{d}p^2+2F\mathrm{d}p\mathord{.}\mathrm{d}q+G\mathrm{d}q^2\) überführen müssen, erhalten wir leicht
\[
EG-FF=(E^{\prime}G^{\prime}-F^{\prime}F^{\prime})(\alpha\delta-\varbeta\gamma)^2
\]
und da umgekehrt das letztere Trinom durch die Substitution
\[
(\alpha\delta-\varbeta\gamma)\mathrm{d}p=\delta\mathrm{d}p^{\prime}-\varbeta\mathrm{d}q^{\prime},\qquad(\alpha\delta-\varbeta\gamma)\mathrm{d}q=-\gamma\mathrm{d}p^{\prime}+\alpha\mathrm{d}q^{\prime}
\]
wieder in das erstere übergehen muss, finden wir
\[
\begin{aligned}
E\delta\delta-2F\gamma\delta+G\gamma\gamma&=\frac{EG-FF}{E^{\prime}G^{\prime}-F^{\prime}F^{\prime}}\mathord{.}E^{\prime}\\
E\beta\delta-F(\alpha\delta+\beta\gamma)+G\alpha\gamma&=-\frac{EG-FF}{E^{\prime}G^{\prime}-F^{\prime}F^{\prime}}\mathord{.}F^{\prime}\\
E\beta\beta-2F\alpha\beta+G\alpha\alpha&=\frac{EG-FF}{E^{\prime}G^{\prime}-F^{\prime}F^{\prime}}\mathord{.}G^{\prime}
\end{aligned}
\]
\Article{22}
Von der allgemeinen Untersuchung des vorhergehenden Artikels gehen wir zu einer sehr weitreichenden Anwendung über. Dabei behalten \(p\) und \(q\) ihre allgemeinste Bedeutung, und für \(p^{\prime},q^{\prime}\) wählen wir die Größen, die in Artikel 15 mit \(r,\varphi\) bezeichnet wurden. Diese Zeichen

\SourceLeaf{254}%
verwenden wir auch hier. Für einen beliebigen Punkt der Fläche sei \(r\) der kürzeste Abstand von einem festen Punkt, und \(\varphi\) sei der Winkel an diesem festen Punkt zwischen dem ersten Element von \(r\) und einer festen Richtung. Damit gilt \(E^{\prime}=1\), \(F^{\prime}=0\), \(\omega^{\prime}=90^{0}\). Außerdem setzen wir \(\BareRoot{G^{\prime}}=m\), sodass ein beliebiges Linienelement \(=\BareRoot{(\mathrm{d}r^2+mm\mathrm{d}\varphi^2)}\) ist. Die vier im vorhergehenden Artikel für \(\alpha,\beta,\gamma,\delta\) hergeleiteten Gleichungen ergeben somit:
\[
\begin{aligned}
\BareRoot{E}\mathord{.}\cos(\omega-\psi)&=\frac{\mathrm{d}r}{\mathrm{d}p}\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(1)\\
\BareRoot{G}\mathord{.}\cos\psi&=\frac{\mathrm{d}r}{\mathrm{d}q}\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(2)\\
\BareRoot{E}\mathord{.}\sin(\psi-\omega)&=m\mathord{.}\frac{\mathrm{d}\varphi}{\mathrm{d}p}\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(3)\\
\BareRoot{G}\mathord{.}\sin\psi&=m\mathord{.}\frac{\mathrm{d}\varphi}{\mathrm{d}q}\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(4)
\end{aligned}
\]
Die letzte und die vorletzte Gleichung jenes Artikels ergeben dagegen
\[
\begin{aligned}
EG-FF&=E(\frac{\mathrm{d}r}{\mathrm{d}q})^2-2F\mathord{.}\frac{\mathrm{d}r}{\mathrm{d}p}\mathord{.}\frac{\mathrm{d}r}{\mathrm{d}q}+G(\frac{\mathrm{d}r}{\mathrm{d}p})^2\quad .\ .\ .\ .\ .\ .\quad(5)\\
(E\mathord{.}\frac{\mathrm{d}r}{\mathrm{d}q}-F\mathord{.}\frac{\mathrm{d}r}{\mathrm{d}p})\mathord{.}\frac{\mathrm{d}\varphi}{\mathrm{d}q}&=(F\mathord{.}\frac{\mathrm{d}r}{\mathrm{d}q}-G\mathord{.}\frac{\mathrm{d}r}{\mathrm{d}p})\mathord{.}\frac{\mathrm{d}\varphi}{\mathrm{d}p}\quad .\ .\ .\ .\ .\ .\ .\quad(6)
\end{aligned}
\]

Aus diesen Gleichungen sind die Größen \(r,\varphi,\psi\) und, falls es nötig erscheint, \(m\) aus \(p\) und \(q\) zu bestimmen. Die Integration der Gleichung (5) liefert \(r\). Ist diese Größe gefunden, so liefert die Integration der Gleichung (6) \(\varphi\), und eine der beiden Gleichungen (1) und (2) liefert \(\psi\) selbst. Schließlich ergibt sich \(m\) aus einer der beiden Gleichungen (3) und (4).

Bei der allgemeinen Integration der Gleichungen (5) und (6) müssen zwei willkürliche Funktionen auftreten. Ihre Bedeutung ist leicht zu verstehen, wenn man bedenkt, dass diese Gleichungen über den hier betrachteten Fall hinaus ebenso gelten, wenn \(r\) und \(\varphi\) im allgemeineren Sinn von Artikel 16 aufgefasst werden. Dann ist \(r\) die Länge einer kürzesten Linie, die senkrecht zu einer fest vorgegebenen, beliebig gewählten Linie gezogen wird, und \(\varphi\) eine willkürliche Funktion der Länge des Abschnitts dieser Linie zwischen einer veränderlichen kürzesten Linie und einem beliebig gewählten festen Punkt. Die allgemeine Lösung muss daher all diese Möglichkeiten umfassen. Die willkürlichen Funktionen werden erst dann bestimmt, wenn jene beliebig gewählte Linie und die Funktion ihrer Abschnitte, die \(\varphi\) darstellen soll, vorgegeben sind. In unserem Fall können wir einen unendlich kleinen Kreis wählen, dessen Mittelpunkt der Punkt ist, von dem aus die Abstände \(r\) gemessen werden. Dann bezeichnet \(\varphi\) die Längen der Bögen dieses Kreises, geteilt durch den Radius,

\SourceLeaf{255}%
woraus leicht folgt, dass die Gleichungen (5) und (6) für unseren Fall vollständig ausreichen, sofern das, was sie unbestimmt lassen, so gewählt wird, dass \(r\) und \(\varphi\) für den Anfangspunkt und für Punkte in unendlich kleinem Abstand von ihm die richtigen Werte annehmen.

Was die Integration der Gleichungen (5) und (6) selbst betrifft, so lässt sie sich bekanntlich auf die Integration gewöhnlicher Differentialgleichungen zurückführen. Diese werden jedoch meist so verwickelt, dass wenig gewonnen ist. Die Entwicklung in Reihen bereitet dagegen keine Schwierigkeiten. Die Reihen genügen für praktische Zwecke bei kleinen Teilen der Fläche vollkommen, und die angegebenen Formeln bieten damit eine ergiebige Grundlage zur Lösung vieler sehr wichtiger Probleme. Hier werden wir jedoch nur ein einziges Beispiel ausarbeiten, um die Art der Methode zu zeigen.
\Article{23}
Betrachten wir den Fall, dass alle Linien, auf denen \(p\) konstant ist, kürzeste Linien sind, die die Linie mit \(\varphi=0\) rechtwinklig schneiden. Diese können wir als Abszissenlinie auffassen. Es sei \(A\) der Punkt, für den \(r=0\) gilt, \(D\) ein beliebiger Punkt der Abszissenlinie und \(AD=p\). Ferner sei \(B\) ein beliebiger Punkt auf der kürzesten Linie, die senkrecht auf \(AD\) steht, und zwar in \(D\), und es sei \(BD=q\). Dann lässt sich \(p\) als Abszisse und \(q\) als Ordinate von \(B\) auffassen. Auf dem Zweig der Abszissenlinie, dem \(\varphi=0\) entspricht, rechnen wir die Abszissen positiv. Dabei betrachten wir \(r\) stets als positive Größe. Die Ordinaten nehmen wir auf der Seite positiv, auf der \(\varphi\) zwischen 0 und \(180^{0}\) gemessen wird.

Nach dem Satz aus Artikel 16 gilt \(\omega=90^{0}\), \(F=0\). Außerdem gilt \(G=1\), und wir setzen \(\BareRoot{E}=n\). Somit ist \(n\) eine Funktion von \(p,q\). Für \(q=0\) muss sie \(=1\) sein. Wenden wir die in Artikel 18 angegebene Formel auf unseren Fall an, so zeigt sich, dass auf \textit{jeder} kürzesten Linie \(\mathrm{d}\theta=-\frac{\mathrm{d}n}{\mathrm{d}q}\mathord{.}\mathrm{d}p\) gelten muss. Dabei bezeichnet \(\theta\) den Winkel zwischen einem Element dieser Linie und dem Element der Linie, auf der \(q\) konstant ist. Da die Abszissenlinie selbst eine kürzeste Linie ist und auf ihr überall \(\theta=0\) gilt, muss für \(q=0\) überall \(\frac{\mathrm{d}n}{\mathrm{d}q}=0\) gelten. Entwickeln wir also \(n\) in eine Reihe nach aufsteigenden Potenzen von \(q\), so muss diese die folgende Form haben
\[
n=1+fqq+gq^3+hq^4+\text{etc.}
\]
wobei \(f,g,h\) usw. Funktionen von \(p\) sind. Wir setzen

\SourceLeaf{256}%
\[
\begin{aligned}
f&=f^{0}+f^{\prime}p+f^{\prime\prime}pp+\text{etc.}\\
g&=g^{0}+g^{\prime}p+g^{\prime\prime}pp+\text{etc.}\\
h&=h^{0}+h^{\prime}p+h^{\prime\prime}pp+\text{etc.}
\end{aligned}
\]
und so weiter, oder
\[
\begin{aligned}
n=1+f^{0}qq&+f^{\prime}pqq+f^{\prime\prime}ppqq+\text{etc.}\\
&+g^{0}q^3+g^{\prime}pq^3+\text{etc.}\\
&\phantom{+g^{0}q^3}+h^{0}q^4+\text{etc. etc.}
\end{aligned}
\]
\Article{24}
Die Gleichungen aus Artikel 22 ergeben in unserem Fall
\[
\begin{gathered}
n\sin\psi=\frac{\mathrm{d}r}{\mathrm{d}p},\quad\cos\psi=\frac{\mathrm{d}r}{\mathrm{d}q},\quad-n\cos\psi=m\mathord{.}\frac{\mathrm{d}\varphi}{\mathrm{d}p},\quad\sin\psi=m\mathord{.}\frac{\mathrm{d}\varphi}{\mathrm{d}q}\\
nn=nn(\frac{\mathrm{d}r}{\mathrm{d}q})^2+(\frac{\mathrm{d}r}{\mathrm{d}p})^2,\quad nn\mathord{.}\frac{\mathrm{d}r}{\mathrm{d}q}\mathord{.}\frac{\mathrm{d}\varphi}{\mathrm{d}q}+\frac{\mathrm{d}r}{\mathrm{d}p}\mathord{.}\frac{\mathrm{d}\varphi}{\mathrm{d}p}=0
\end{gathered}
\]
Mithilfe dieser Gleichungen, von denen die fünfte und die sechste bereits in den übrigen enthalten sind, lassen sich für \(r,\varphi,\psi,m\) oder für beliebige Funktionen dieser Größen Reihen entwickeln. Wir geben hier diejenigen an, die besondere Beachtung verdienen.

Da für unendlich kleine Werte von \(p,q\) die Beziehung \(rr=pp+qq\) gelten muss, beginnt die Reihe für \(rr\) mit den Gliedern \(pp+qq\). Die Glieder höherer Ordnung erhalten wir mit der Methode der unbestimmten Koeffizienten\footnote{Wir hielten es für überflüssig, die Rechnung hier wiederzugeben. Sie lässt sich durch einige Kunstgriffe etwas abkürzen.} mithilfe der Gleichung
\[
(\tfrac{1}{n}\mathord{.}\frac{\mathrm{d}rr}{\mathrm{d}p})^2+(\frac{\mathrm{d}rr}{\mathrm{d}q})^2=4rr
\]
und zwar
\[
\begin{aligned}
\relax[1]\quad rr={}&pp+\tfrac{2}{3}f^{0}ppqq+\tfrac{1}{2}f^{\prime}p^3qq+(\tfrac{2}{5}f^{\prime\prime}-\tfrac{4}{45}f^{0}f^{0})p^4qq\quad\text{etc.}\\
&+qq+\tfrac{1}{2}g^{0}ppq^3+\tfrac{2}{5}g^{\prime}p^3q^3\\
&+(\tfrac{2}{5}h^{0}-\tfrac{7}{45}f^{0}f^{0})ppq^4
\end{aligned}
\]

Dann erhalten wir aus der Formel \(r\sin\psi=\frac{1}{2n}\mathord{.}\frac{\mathrm{d}rr}{\mathrm{d}p}\)
\[
\begin{aligned}
\relax[2]\quad r\sin\psi={}&p-\tfrac{1}{3}f^{0}pqq-\tfrac{1}{4}f^{\prime}ppqq-(\tfrac{1}{5}f^{\prime\prime}+\tfrac{8}{45}f^{0}f^{0})p^3qq\quad\text{etc.}\\
&-\tfrac{1}{2}g^{0}pq^3-\tfrac{2}{5}g^{\prime}ppq^3\\
&-(\tfrac{3}{5}h^{0}-\tfrac{8}{45}f^{0}f^{0})pq^4
\end{aligned}
\]

\SourceLeaf{257}%
und ebenso aus der Formel \(r\cos\psi=\tfrac{1}{2}\mathord{.}\frac{\mathrm{d}rr}{\mathrm{d}q}\)
\[
\begin{aligned}
\relax[3]\quad r\cos\psi={}&q+\tfrac{2}{3}f^{0}ppq+\tfrac{1}{2}f^{\prime}p^3q+(\tfrac{2}{5}f^{\prime\prime}-\tfrac{4}{45}f^{0}f^{0})p^4q\quad\text{etc.}\\
&+\tfrac{3}{4}g^{0}ppqq+\tfrac{3}{5}g^{\prime}p^3qq\\
&+(\tfrac{4}{5}h^{0}-\tfrac{14}{45}f^{0}f^{0})ppq^3
\end{aligned}
\]
Damit ist zugleich der Winkel \(\psi\) bestimmt. Entsprechend entwickelt man zur Berechnung des Winkels \(\varphi\) zweckmäßiger die Reihen für \(r\cos\varphi\) und \(r\sin\varphi\). Dazu dienen die partiellen Differentialgleichungen
\[
\begin{aligned}
\frac{\mathrm{d}\mathord{.}r\cos\varphi}{\mathrm{d}p}&=n\cos\varphi\mathord{.}\sin\psi-r\sin\varphi\mathord{.}\frac{\mathrm{d}\varphi}{\mathrm{d}p}\\
\frac{\mathrm{d}\mathord{.}r\cos\varphi}{\mathrm{d}q}&=\cos\varphi\mathord{.}\cos\psi-r\sin\varphi\mathord{.}\frac{\mathrm{d}\varphi}{\mathrm{d}q}\\
\frac{\mathrm{d}\mathord{.}r\sin\varphi}{\mathrm{d}p}&=n\sin\varphi\mathord{.}\sin\psi+r\cos\varphi\mathord{.}\frac{\mathrm{d}\varphi}{\mathrm{d}p}\\
\frac{\mathrm{d}\mathord{.}r\sin\varphi}{\mathrm{d}q}&=\sin\varphi\mathord{.}\cos\psi+r\cos\varphi\mathord{.}\frac{\mathrm{d}\varphi}{\mathrm{d}q}\\
n\cos\psi\mathord{.}\frac{\mathrm{d}\varphi}{\mathrm{d}q}+\sin\psi\mathord{.}\frac{\mathrm{d}\varphi}{\mathrm{d}p}&=0
\end{aligned}
\]
deren Verbindung die folgenden Beziehungen liefert
\[
\begin{aligned}
\frac{r\sin\psi}{n}\mathord{.}\frac{\mathrm{d}\mathord{.}r\cos\varphi}{\mathrm{d}p}+r\cos\psi\mathord{.}\frac{\mathrm{d}\mathord{.}r\cos\varphi}{\mathrm{d}q}&=r\cos\varphi\\
\frac{r\sin\psi}{n}\mathord{.}\frac{\mathrm{d}\mathord{.}r\sin\varphi}{\mathrm{d}p}+r\cos\psi\mathord{.}\frac{\mathrm{d}\mathord{.}r\sin\varphi}{\mathrm{d}q}&=r\sin\varphi
\end{aligned}
\]
Hieraus lassen sich die Reihen für \(r\cos\varphi,r\sin\varphi\) leicht entwickeln. Ihre ersten Glieder müssen offenbar \(p\) beziehungsweise \(q\) sein. Man erhält
\[
\begin{aligned}
\relax[4]\quad r\cos\varphi={}&p+\tfrac{2}{3}f^{0}pqq+\tfrac{5}{12}f^{\prime}ppqq+(\tfrac{3}{10}f^{\prime\prime}-\tfrac{8}{45}f^{0}f^{0})p^3qq\quad\text{etc.}\\
&+\tfrac{1}{2}g^{0}pq^3+\tfrac{7}{20}g^{\prime}ppq^3\\
&+(\tfrac{2}{5}h^{0}-\tfrac{7}{45}f^{0}f^{0})pq^4
\end{aligned}
\]
\[
\begin{aligned}
\relax[5]\quad r\sin\varphi={}&q-\tfrac{1}{3}f^{0}ppq-\tfrac{1}{6}f^{\prime}p^3q-(\tfrac{1}{10}f^{\prime\prime}-\tfrac{7}{90}f^{0}f^{0})p^4q\quad\text{etc.}\\
&-\tfrac{1}{4}g^{0}ppqq-\tfrac{3}{20}g^{\prime}p^3qq\\
&-(\tfrac{1}{5}h^{0}+\tfrac{13}{90}f^{0}f^{0})ppq^3
\end{aligned}
\]
Durch Verbindung der Gleichungen [2], [3], [4], [5] ließe sich eine Reihe für \(rr\cos(\psi+\varphi)\) herleiten, daraus durch Division durch die Reihe [1] eine Reihe für \(\cos(\psi+\varphi)\) und aus dieser eine Reihe für den Winkel \(\psi+\varphi\) selbst. Eleganter erhält man dieselbe Reihe jedoch

\SourceLeaf{258}%
auf folgende Weise. Durch Differentiation der ersten und der zweiten der zu Beginn dieses Artikels angegebenen Gleichungen erhalten wir
\[
\sin\psi\mathord{.}\frac{\mathrm{d}n}{\mathrm{d}q}+n\cos\psi\mathord{.}\frac{\mathrm{d}\psi}{\mathrm{d}q}+\sin\psi\mathord{.}\frac{\mathrm{d}\psi}{\mathrm{d}p}=0
\]
woraus zusammen mit
\[
n\cos\psi\mathord{.}\frac{\mathrm{d}\varphi}{\mathrm{d}q}+\sin\psi\mathord{.}\frac{\mathrm{d}\varphi}{\mathrm{d}p}=0
\]
folgt
\[
\frac{r\sin\psi}{n}\mathord{.}\frac{\mathrm{d}n}{\mathrm{d}q}+\frac{r\sin\psi}{n}\mathord{.}\frac{\mathrm{d}(\psi+\varphi)}{\mathrm{d}p}+r\cos\psi\mathord{.}\frac{\mathrm{d}(\psi+\varphi)}{\mathrm{d}q}=0
\]
Aus dieser Gleichung gewinnen wir mit der Methode der unbestimmten Koeffizienten leicht die Reihe für \(\psi+\varphi\), wenn wir berücksichtigen, dass ihr erstes Glied \(\tfrac{1}{2}\pi\) sein muss, sofern der Radius als Einheit genommen wird und \(2\pi\) den Kreisumfang bezeichnet,
\[
\begin{aligned}
\relax[6]\quad\psi+\varphi={}&\tfrac{1}{2}\pi-f^{0}pq-\tfrac{2}{3}f^{\prime}ppq-(\tfrac{1}{2}f^{\prime\prime}-\tfrac{1}{6}f^{0}f^{0})p^3q\quad\text{etc.}\\
&-g^{0}pqq-\tfrac{3}{4}g^{\prime}ppqq\\
&-(h^{0}-\tfrac{1}{3}f^{0}f^{0})pq^3
\end{aligned}
\]

Es scheint sich zu lohnen, auch den Flächeninhalt des Dreiecks \(ABD\) in eine Reihe zu entwickeln. Dazu dient die folgende Bedingungsgleichung, die sich leicht aus recht naheliegenden geometrischen Überlegungen herleiten lässt und in der \(S\) den gesuchten Flächeninhalt bezeichnet:
\[
\frac{r\sin\psi}{n}\mathord{.}\frac{\mathrm{d}S}{\mathrm{d}p}+r\cos\psi\mathord{.}\frac{\mathrm{d}S}{\mathrm{d}q}=\frac{r\sin\psi}{n}\mathord{.}\int n\,\mathrm{d}q
\]
wobei die Integration bei \(q=0\) beginnt. Mit der Methode der unbestimmten Koeffizienten erhalten wir daraus
\[
\begin{aligned}
\relax[7]\quad S={}&\tfrac{1}{2}pq-\tfrac{1}{12}f^{0}p^3q-\tfrac{1}{20}f^{\prime}p^4q-(\tfrac{1}{30}f^{\prime\prime}-\tfrac{1}{60}f^{0}f^{0})p^5q\quad\text{etc.}\\
&-\tfrac{1}{12}f^{0}pq^3-\tfrac{3}{40}g^{0}p^3qq-\tfrac{1}{20}g^{\prime}p^4qq\\
&-\tfrac{7}{120}f^{\prime}ppq^3-(\tfrac{1}{15}h^{0}+\tfrac{2}{45}f^{\prime\prime}+\tfrac{1}{60}f^{0}f^{0})p^3q^3\\
&-\tfrac{1}{10}g^{0}pq^4-\tfrac{3}{40}g^{\prime}ppq^4\\
&-(\tfrac{1}{10}h^{0}-\tfrac{1}{30}f^{0}f^{0})pq^5
\end{aligned}
\]
\Article{25}
Die Formeln des vorhergehenden Artikels beziehen sich auf ein rechtwinkliges Dreieck aus kürzesten Linien. Wir gehen nun zum allgemeinen Fall über. Es sei \(C\) ein weiterer Punkt auf derselben kürzesten Linie

\SourceLeaf{259}%
\(DB\). Für diesen Punkt bleibt \(p\) gleich, und die Zeichen \(q^{\prime},r^{\prime},\varphi^{\prime},\psi^{\prime},S^{\prime}\) bezeichnen dasselbe wie \(q,r,\varphi,\psi,S\) für den Punkt \(B\). So entsteht ein Dreieck mit den Eckpunkten \(A,B,C\). Seine Winkel bezeichnen wir mit \(A,B,C\), die gegenüberliegenden Seiten mit \(a,b,c\) und seinen Flächeninhalt mit \(\sigma\). Das Krümmungsmaß in den Punkten \(A,B,C\) bezeichnen wir der Reihe nach mit \(\alpha,\varbeta,\gamma\). Nehmen wir also, wie es zulässig ist, an, dass \(p,q,q-q^{\prime}\) positiv sind, so gilt
\[
\begin{gathered}
A=\varphi-\varphi^{\prime},\quad B=\psi,\quad C=\pi-\psi^{\prime},\\
a=q-q^{\prime},\quad b=r^{\prime},\quad c=r,\quad\sigma=S-S^{\prime}
\end{gathered}
\]

Zunächst drücken wir den Flächeninhalt \(\sigma\) durch eine Reihe aus. Ersetzen wir in [7] jede auf \(B\) bezogene Größe durch die entsprechende Größe für \(C\), so ergibt sich die Formel für \(S^{\prime}\). Daraus erhalten wir bis zu Größen sechster Ordnung
\[
\begin{aligned}
\sigma=\tfrac{1}{2}p(q-q^{\prime})\{&1-\tfrac{1}{6}f^{0}(pp+qq+qq^{\prime}+q^{\prime}q^{\prime})\\
&-\tfrac{1}{60}f^{\prime}p(6pp+7qq+7qq^{\prime}+7q^{\prime}q^{\prime})\\
&-\tfrac{1}{20}g^{0}(q+q^{\prime})(3pp+4qq+4qq^{\prime}+4q^{\prime}q^{\prime})\}
\end{aligned}
\]
Mithilfe der Reihe [2], nämlich
\[
c\sin B=p(1-\tfrac{1}{3}f^{0}qq-\tfrac{1}{4}f^{\prime}pqq-\tfrac{1}{2}g^{0}q^3-\text{etc.})
\]
geht diese Formel in die folgende über
\[
\begin{aligned}
\sigma=\tfrac{1}{2}ac\sin B\{&1-\tfrac{1}{6}f^{0}(pp-qq+qq^{\prime}+q^{\prime}q^{\prime})\\
&-\tfrac{1}{60}f^{\prime}p(6pp-8qq+7qq^{\prime}+7q^{\prime}q^{\prime})\\
&-\tfrac{1}{20}g^{0}(3ppq+3ppq^{\prime}-6q^3+4qqq^{\prime}+4qq^{\prime}q^{\prime}+4q^{\prime3})\}
\end{aligned}
\]

Das Krümmungsmaß in einem beliebigen Punkt der Fläche ergibt sich (nach Artikel 19, in dem \(m,p,q\) das bezeichneten, was wir hier mit \(n,q,p\) bezeichnen)
\[
\begin{aligned}
&=-\frac{1}{n}\mathord{.}\frac{\mathrm{d}\mathrm{d}n}{\mathrm{d}q^2}=-\frac{2f+6gq+12hqq+\text{etc.}}{1+fqq+\text{etc.}}\\
&=-2f-6gq-(12h-2ff)qq-\text{etc.}
\end{aligned}
\]
Daraus folgt, wenn sich \(p,q\) auf den Punkt \(B\) beziehen,
\[
\varbeta=-2f^{0}-2f^{\prime}p-6g^{0}q-2f^{\prime\prime}pp-6g^{\prime}pq-(12h^{0}-2f^{0}f^{0})qq-\text{etc.}
\]
sowie
\[
\begin{aligned}
\gamma&=-2f^{0}-2f^{\prime}p-6g^{0}q^{\prime}-2f^{\prime\prime}pp-6g^{\prime}pq^{\prime}-(12h^{0}-2f^{0}f^{0})q^{\prime}q^{\prime}-\text{etc.}\\
\alpha&=-2f^{0}
\end{aligned}
\]

\SourceLeaf{260}%
Setzen wir diese Krümmungsmaße in die Reihe für \(\sigma\) ein, so erhalten wir den folgenden Ausdruck, der bis zu Größen sechster Ordnung (ausschließlich) genau ist:
\[
\begin{aligned}
\sigma=\tfrac{1}{2}ac\sin B\{&1+\tfrac{1}{120}\alpha(4pp-2qq+3qq^{\prime}+3q^{\prime}q^{\prime})\\
&+\tfrac{1}{120}\beta(3pp-6qq+6qq^{\prime}+3q^{\prime}q^{\prime})\\
&+\tfrac{1}{120}\gamma(3pp-2qq+qq^{\prime}+4q^{\prime}q^{\prime})\}
\end{aligned}
\]
Die Genauigkeit bleibt dieselbe, wenn wir für \(p,q,q^{\prime}\) die Größen \(c\sin B,c\cos B,c\cos B-a\) einsetzen. Dadurch ergibt sich
\[
\begin{aligned}
\relax[8]\quad\sigma=\tfrac{1}{2}ac\sin B\{&1+\tfrac{1}{120}\alpha(3aa+4cc-9ac\cos B)\\
&+\tfrac{1}{120}\beta(3aa+3cc-12ac\cos B)\\
&+\tfrac{1}{120}\gamma(4aa+3cc-9ac\cos B)\}
\end{aligned}
\]
Da aus dieser Gleichung alle Ausdrücke verschwunden sind, die sich auf die Linie \(AD\) beziehen, die senkrecht zu \(BC\) gezogen wurde, dürfen wir auch die Punkte \(A,B,C\) samt den zugehörigen Größen vertauschen. Damit gilt mit derselben Genauigkeit
\[
\begin{aligned}
\relax[9]\quad\sigma=\tfrac{1}{2}bc\sin A\{&1+\tfrac{1}{120}\alpha(3bb+3cc-12bc\cos A)\\
&+\tfrac{1}{120}\beta(3bb+4cc-9bc\cos A)\\
&+\tfrac{1}{120}\gamma(4bb+3cc-9bc\cos A)\}
\end{aligned}
\]
\[
\begin{aligned}
\relax[10]\quad\sigma=\tfrac{1}{2}ab\sin C\{&1+\tfrac{1}{120}\alpha(3aa+4bb-9ab\cos C)\\
&+\tfrac{1}{120}\beta(4aa+3bb-9ab\cos C)\\
&+\tfrac{1}{120}\gamma(3aa+3bb-12ab\cos C)\}
\end{aligned}
\]
\Article{26}
Es ist sehr nützlich, ein ebenes, geradliniges Dreieck zu betrachten, dessen Seiten die Längen \(a,b,c\) haben. Seine Winkel bezeichnen wir mit \(A^*,B^*,C^*\). Sie unterscheiden sich von den Winkeln des Dreiecks auf der gekrümmten Fläche, also von \(A,B,C\), um Größen zweiter Ordnung. Es lohnt sich, diese Unterschiede genau zu entwickeln. Die Rechnungen sind eher langwierig als schwierig, sodass es genügt, die wesentlichen Schritte anzugeben.

\Needspace{8\baselineskip}
Ersetzen wir in den Formeln [1], [4], [5] die auf \(B\) bezogenen Größen durch die entsprechenden Größen für \(C\), so erhalten wir Formeln für \(r^{\prime}r^{\prime},r^{\prime}\cos\varphi^{\prime},r^{\prime}\sin\varphi^{\prime}\). Die Entwicklung des Ausdrucks \(rr+r^{\prime}r^{\prime}-(q-q^{\prime})^2-2r\cos\varphi\mathord{.}r^{\prime}\cos\varphi^{\prime}-2r\sin\varphi\mathord{.}r^{\prime}\sin\varphi^{\prime}\), der die Form \(=bb+cc-aa-2bc\cos A=2bc(\cos A^*-\cos A)\) annimmt, liefert zusammen mit der Entwicklung

\SourceLeaf{261}%
des Ausdrucks \(r\sin\varphi\mathord{.}r^{\prime}\cos\varphi^{\prime}-r\cos\varphi\mathord{.}r^{\prime}\sin\varphi^{\prime}\), der die Form \(=bc\sin A\) annimmt, die folgende Formel
\[
\begin{aligned}
\cos A^*-\cos A=-(q-q^{\prime})p\sin A\{&\tfrac{1}{3}f^{0}+\tfrac{1}{6}f^{\prime}p+\tfrac{1}{4}g^{0}(q+q^{\prime})\\
&+(\tfrac{1}{10}f^{\prime\prime}-\tfrac{1}{45}f^{0}f^{0})pp+\tfrac{3}{20}g^{\prime}p(q+q^{\prime})\\
&+(\tfrac{1}{5}h^{0}-\tfrac{7}{90}f^{0}f^{0})(qq+qq^{\prime}+q^{\prime}q^{\prime})+\text{etc.}\}
\end{aligned}
\]
Daraus ergibt sich weiter, bis zu Größen fünfter Ordnung,
\[
\begin{aligned}
A^*-A=-(q-q^{\prime})p\{&\tfrac{1}{3}f^{0}+\tfrac{1}{6}f^{\prime}p+\tfrac{1}{4}g^{0}(q+q^{\prime})+\tfrac{1}{10}f^{\prime\prime}pp\\
&+\tfrac{3}{20}g^{\prime}p(q+q^{\prime})+\tfrac{1}{5}h^{0}(qq+qq^{\prime}+q^{\prime}q^{\prime})\\
&-\tfrac{1}{90}f^{0}f^{0}(7pp+7qq+12qq^{\prime}+7q^{\prime}q^{\prime})\}
\end{aligned}
\]
Kombinieren wir diese Formel mit der Beziehung
\[
2\sigma=ap(1-\tfrac{1}{6}f^{0}(pp+qq+qq^{\prime}+q^{\prime}q^{\prime}-\text{etc.}))
\]
und mit den im vorhergehenden Artikel angegebenen Werten der Größen \(\alpha,\varbeta,\gamma\), so erhalten wir bis zu Größen fünfter Ordnung
\[
\begin{aligned}
\relax[11]\quad A^*=A-\sigma\{&\tfrac{1}{6}\alpha+\tfrac{1}{12}\varbeta+\tfrac{1}{12}\gamma+\tfrac{2}{15}f^{\prime\prime}pp+\tfrac{1}{5}g^{\prime}p(q+q^{\prime})\\
&+\tfrac{1}{5}h^{0}(3qq-2qq^{\prime}+3q^{\prime}q^{\prime})\\
&+\tfrac{1}{90}f^{0}f^{0}(4pp-11qq+14qq^{\prime}-11q^{\prime}q^{\prime})\}
\end{aligned}
\]
Durch ganz entsprechende Rechnungen erhalten wir
\[
\begin{aligned}
\relax[12]\quad B^*=B-\sigma\{&\tfrac{1}{12}\alpha+\tfrac{1}{6}\varbeta+\tfrac{1}{12}\gamma+\tfrac{1}{10}f^{\prime\prime}pp+\tfrac{1}{10}g^{\prime}p(2q+q^{\prime})\\
&+\tfrac{1}{5}h^{0}(4qq-4qq^{\prime}+3q^{\prime}q^{\prime})\\
&-\tfrac{1}{90}f^{0}f^{0}(2pp+8qq-8qq^{\prime}+11q^{\prime}q^{\prime})\}
\end{aligned}
\]
\[
\begin{aligned}
\relax[13]\quad C^*=C-\sigma\{&\tfrac{1}{12}\alpha+\tfrac{1}{12}\varbeta+\tfrac{1}{6}\gamma+\tfrac{1}{10}f^{\prime\prime}pp+\tfrac{1}{10}g^{\prime}p(q+2q^{\prime})\\
&+\tfrac{1}{5}h^{0}(3qq-4qq^{\prime}+4q^{\prime}q^{\prime})\\
&-\tfrac{1}{90}f^{0}f^{0}(2pp+11qq-8qq^{\prime}+8q^{\prime}q^{\prime})\}
\end{aligned}
\]
Da die Summe \(A^*+B^*+C^*\) zwei rechten Winkeln entspricht, leiten wir daraus zugleich den Überschuss der Summe \(A+B+C\) über zwei rechte Winkel ab, nämlich
\[
\begin{aligned}
\relax[14]\quad A+B+C=\pi+\sigma\{&\tfrac{1}{3}\alpha+\tfrac{1}{3}\varbeta+\tfrac{1}{3}\gamma+\tfrac{1}{3}f^{\prime\prime}pp+\tfrac{1}{2}g^{\prime}p(q+q^{\prime})\\
&+(2h^{0}-\tfrac{1}{3}f^{0}f^{0})(qq-qq^{\prime}+q^{\prime}q^{\prime})\}
\end{aligned}
\]
Diese letzte Gleichung hätte sich auch aus Formel [6] herleiten lassen.

\SourceLeaf{262}
\Article{27}
\indent Ist die gekrümmte Fläche eine Kugel mit dem Radius \(=R\), so gilt
\[
\begin{gathered}
\alpha=\varbeta=\gamma=-2f^{0}=\frac{1}{RR};\quad f^{\prime\prime}=0,\quad g^{\prime}=0,\\
6h^{0}-f^{0}f^{0}=0\quad\text{oder}\quad k^{0}=\frac{1}{24R^4}
\end{gathered}
\]
Damit geht Formel [14] über in
\[
A+B+C=\pi+\frac{\sigma}{RR}
\]
Diese Gleichung gilt exakt. Die Formeln 11—13 liefern dagegen
\[
\begin{aligned}
A^*&=A-\frac{\sigma}{3RR}-\frac{\sigma}{180R^4}(2pp-qq+4qq^{\prime}-q^{\prime}q^{\prime})\\
B^*&=B-\frac{\sigma}{3RR}+\frac{\sigma}{180R^4}(pp-2qq+2qq^{\prime}+q^{\prime}q^{\prime})\\
C^*&=C-\frac{\sigma}{3RR}+\frac{\sigma}{180R^4}(pp+qq+2qq^{\prime}-2q^{\prime}q^{\prime})
\end{aligned}
\]
oder mit derselben Genauigkeit
\[
\begin{aligned}
A^*&=A-\frac{\sigma}{3RR}-\frac{\sigma}{180R^4}(bb+cc-2aa)\\
B^*&=B-\frac{\sigma}{3RR}-\frac{\sigma}{180R^4}(aa+cc-2bb)\\
C^*&=C-\frac{\sigma}{3RR}-\frac{\sigma}{180R^4}(aa+bb-2cc)
\end{aligned}
\]
Vernachlässigt man Größen vierter Ordnung, so ergibt sich daraus der bekannte Lehrsatz, den der angesehene \textsc{Legendre} zuerst aufgestellt hat.

\Article{28}
\indent Lässt man die Glieder vierter Ordnung weg, so nehmen unsere allgemeinen Formeln eine sehr einfache Gestalt an
\[
\begin{aligned}
A^*&=A-\tfrac{1}{12}\sigma(2\alpha+\varbeta+\gamma)\\
B^*&=B-\tfrac{1}{12}\sigma(\alpha+2\varbeta+\gamma)\\
C^*&=C-\tfrac{1}{12}\sigma(\alpha+\varbeta+2\gamma)
\end{aligned}
\]
An den Winkeln \(A,B,C\) auf einer nicht kugelförmigen Fläche müssen also unterschiedliche Korrekturen vorgenommen werden, damit die Sinus der korrigierten Winkel zu den gegenüberliegenden Seiten proportional werden. Die Unterschiede zwischen den Korrekturen sind im Allgemeinen von dritter Ordnung. Weicht die Fläche jedoch nur wenig von einer Kugel ab, so gehören diese Unterschiede einer höheren Ordnung an. Selbst bei den größten Dreiecken auf der Erdoberfläche, deren Winkel sich tatsächlich messen lassen, kann der Unterschied stets als

\SourceLeaf{263}%
nicht wahrnehmbar gelten. Im größten der Dreiecke, die wir in den vergangenen Jahren vermessen haben, nämlich zwischen den Punkten Hohenhagen, Brocken und Inselsberg, hatte die Winkelsumme beispielsweise einen Überschuss \(=14^{\prime\prime}85348\). Die Rechnung ergab die folgenden Korrekturen der Winkel.
\begin{center}
\begin{tabular}{ll}
Hohenhagen \(.\ .\ .\ .\ .\)&\(-4^{\prime\prime}95113\)\\
Brocken \(.\ .\ .\ .\ .\ .\)&\(-4{,}95104\)\\
Inselsberg\(.\ .\ .\ .\ .\ .\)&\(-4{,}95131\)
\end{tabular}
\end{center}
\Article{29}
\indent Zum Schluss wollen wir noch den Flächeninhalt eines Dreiecks auf einer gekrümmten Fläche mit dem Flächeninhalt eines geradlinigen Dreiecks vergleichen, dessen Seiten \(a,b,c\) sind. Den Flächeninhalt des letzteren bezeichnen wir mit \(\sigma^*\) \(=\tfrac{1}{2}bc\sin A^*=\tfrac{1}{2}ac\sin B^*=\tfrac{1}{2}ab\sin C^*\)

Bis zu Größen vierter Ordnung gilt
\[
\sin A^*=\sin A-\tfrac{1}{12}\sigma\cos A\mathord{.}(2\alpha+\beta+\gamma)
\]
oder mit derselben Genauigkeit
\[
\sin A=\sin A^*\mathord{.}(1+\tfrac{1}{24}bc\cos A\mathord{.}(2\alpha+\beta+\gamma))
\]
Setzen wir diesen Wert in Formel [9] ein, so erhalten wir bis zu Größen sechster Ordnung
\[
\begin{aligned}
\sigma=\tfrac{1}{2}bc\sin A^*\mathord{.}\{1&+\tfrac{1}{120}\alpha(3bb+3cc-2bc\cos A)\\
&+\tfrac{1}{120}\beta(3bb+4cc-4bc\cos A)\\
&+\tfrac{1}{120}\gamma(4bb+3cc-4bc\cos A)\}
\end{aligned}
\]
oder mit derselben Genauigkeit
\[
\begin{aligned}
\sigma=\sigma^*\{1&+\tfrac{1}{120}\alpha(aa+2bb+2cc)+\tfrac{1}{120}\beta(2aa+bb+2cc)\\
&+\tfrac{1}{120}\gamma(2aa+2bb+cc)\}
\end{aligned}
\]
Für eine Kugelfläche nimmt diese Formel folgende Gestalt an
\[
\sigma=\sigma^*(1+\tfrac{1}{24}\alpha(aa+bb+cc))
\]
Wie sich leicht bestätigen lässt, kann man mit derselben Genauigkeit auch die folgende Formel dafür verwenden
\[
\sigma=\sigma^*\BareRoot{\frac{\sin A\mathord{.}\sin B\mathord{.}\sin C}{\sin A^*\mathord{.}\sin B^*\mathord{.}\sin C^*}}
\]
Wendet man dieselbe Formel auf Dreiecke auf einer nicht kugelförmigen gekrümmten Fläche an, so ist der Fehler im Allgemeinen von fünfter Ordnung. Er ist jedoch bei allen Dreiecken, wie sie sich auf der Erdoberfläche vermessen lassen, nicht wahrnehmbar.
\par\medskip\centerline{\rule{.75in}{.3pt}}

\clearpage
\SourceLeaf{264}
\thispagestyle{empty}
\pdfbookmark[0]{Untersuchungen über Themen der höheren Geodäsie. Erste Abhandlung}{de-geodaesie1}\hypertarget{de-geodaesie1}{}\zlabel{de-geodaesie1}
\vspace*{.3in}
\begin{center}
{\large UNTERSUCHUNGEN}\par\bigskip
ÜBER\par\bigskip
{\Large THEMEN DER HÖHEREN GEODÄSIE}\par\vspace{25pt}
ERSTE ABHANDLUNG\par\vspace{35pt}
VON\par\vspace{35pt}
{\large CARL FRIEDRICH GAUSS}\par\vspace{35pt}
{\small DER KÖNIGLICHEN GESELLSCHAFT AM 23. OKTOBER 1843 VORGELEGT.}
\end{center}
\vfill
\begin{center}
\rule{.8\linewidth}{.3pt}\par\smallskip
Abhandlungen der Königl. Gesellschaft der Wissenschaften zu Göttingen. Band II.\par
Göttingen 1844.\par\smallskip
\rule{.8\linewidth}{.3pt}
\end{center}
\par\bigskip\begingroup\fontsize{9}{11}\selectfont\raggedright\noindent Die erste Abhandlung zur höheren Geodäsie ist aus \textit{Werke}, Band IV, in modernes Deutsch übertragen. Die beigefügten Tafeln sind derselben Ausgabe entnommen. Das historische Original bleibt gesondert erhalten. Der Anfang des \href{https://doi.org/10.3931/e-rara-2860}{Separatdrucks von 1844 der ETH-Bibliothek} wurde im OCR-Text verglichen. Terminologisch wurden \href{https://arxiv.org/abs/math/0409578}{Erhard Scholz} (2004), \href{https://doi.org/10.12902/zfv-0387-2022}{Miljenko Lapaine} (2022) und \href{https://en.wikisource.org/w/index.php?oldid=12858814}{J. W. L. Glaishers Beitrag zu mathematischen Tafeln} (1911) herangezogen.\par\endgroup
\clearpage

\SourceLeaf{266}
\fancyhead[L]{\small UNTERSUCHUNGEN ÜBER THEMEN DER HÖHEREN GEODÄSIE}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{de-geodaesie1-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\begin{center}
UNTERSUCHUNGEN\par\bigskip
ÜBER\par\bigskip
{\large THEMEN DER HÖHEREN GEODÄSIE.}\par\medskip
\rule{.65in}{.3pt}
\end{center}
\noindent\hspace*{\parindent}Bei den trigonometrischen Vermessungen, die sich über das ganze Königreich Hannover erstreckten und die ich teils selbst durchführte, teils leitete, wurden Wege eingeschlagen, die von den sonst üblichen abweichen. Das betrifft die Art der Messungen und noch mehr ihre anschließende mathematische Behandlung und die Gewinnung der Ergebnisse. Ursprünglich hatte ich vor, nach dem vollständigen Abschluss der Messungen diese samt allen von mir angewandten Verfahren in einem eigenen Werk darzustellen. Aus Gründen, die hier nicht zur Sache gehören, konnte ich diesen Plan bisher nicht ausführen. Daher wähle ich den Weg, das Besondere an meiner theoretischen Arbeit in einer Reihe von Abhandlungen bekannt zu machen. Das tue ich umso lieber, als ich so die Freiheit behalte, manche Untersuchungen ausführlich zu entwickeln, die für sich genommen von Interesse sind und mit den übrigen in engem Zusammenhang stehen, auch wenn ich sie bei meinen Vermessungen nicht unmittelbar angewandt habe. Das gilt insbesondere für den größten Teil der vorliegenden ersten Abhandlung.

\SourceLeaf{267}
\Article{1}
\indent Für die Aufgabe
\begin{quote}
die Teile einer gegebenen Fläche so auf einer anderen gegebenen Fläche abzubilden, dass das Bild dem Abgebildeten in den kleinsten Teilen ähnlich ist
\end{quote}
\noindent habe ich im Jahr 1822 eine allgemeine Lösung angegeben, die Herr Konferenzrat \textsc{Schumacher} im 3. Heft der Astronomischen Abhandlungen abdrucken ließ. Bei der Anwendung dieser Aufgabe auf die höhere Geodäsie, für die sie ein besonders ergiebiges Hilfsmittel ist, stellt sich das Bedürfnis nach einer eigenen Bezeichnung für Abbildungen ein, die der angegebenen Bedingung genügen. Ich werde sie daher \textit{konforme} Abbildungen oder Übertragungen nennen und diesem sonst unbestimmten Eigenschaftswort eine mathematisch genau festgelegte Bedeutung geben.

In der genannten Schrift ist die allgemeine Lösung, die eine beliebige Funktion enthält, auch auf mehrere \textit{bestimmte} Flächen angewandt. Das letzte dort behandelte Beispiel betrifft die konforme Übertragung der Oberfläche des Rotationsellipsoids auf die Kugelfläche. Zugleich ist dort [Art. 13] eine Wahl der beliebigen Funktion angegeben, die sich für eine sehr praktische Anwendung in der höheren Geodäsie nutzen lässt. Diese Anwendung wurde dort nur kurz angedeutet und eine ausführlichere Entwicklung vorbehalten. In der vorliegenden Abhandlung werde ich jedoch anstelle \textit{dieser} speziellen Lösung ein etwas abgeändertes und für geodätische Anwendungen noch viel besser geeignetes Verfahren zur konformen Übertragung der Ellipsoidfläche auf die Kugelfläche entwickeln. Dabei werde ich zugleich alles angeben, was für eine solche Anwendung erforderlich ist.

\Article{2}
\indent Wendet man die allgemeine Lösung der Aufgabe auf die Ellipsoid- und die Kugelfläche an, so ergibt sich die folgende Formel (1), die alle konformen Übertragungen der einen Fläche auf die andere umfasst.
\[
T+i\log\operatorname{cotg}\tfrac{1}{2}U=f(t+i\log\{\operatorname{cotg}\tfrac{1}{2}w\mathord{.}(\tfrac{1-e\cos w}{1+e\cos w})^{\frac{1}{2}e}\})
\]

Dabei haben die Zeichen folgende Bedeutungen.

\SourceLeaf{268}
\begin{list}{}{\setlength{\leftmargin}{1.5em}\setlength{\itemindent}{-1.5em}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}}
\item \(e\) ist die Exzentrizität der Ellipse, durch deren Drehung um ihre kleine Achse die Ellipsoidfläche entsteht.
\item \(t\) und \(90^{0}-w\) sind die Länge und Breite eines beliebigen Punkts auf dieser Fläche. Somit ist \(w\) der Winkel zwischen der Flächennormalen in diesem Punkt und der kleinen Achse.
\item \(T\) und \(90^{0}-U\) sind die Länge und Breite des entsprechenden Punkts auf der Kugelfläche.
\item \(i\) ist die imaginäre Einheit \(\BareRoot{-1}\).
\item \(f\) bezeichnet eine beliebig zu wählende Funktion.
\end{list}
\noindent Es werden stets natürliche Logarithmen verwendet.\par
\noindent Mit \(m\) bezeichnen wir das Vergrößerungsverhältnis. Dabei verhält sich jedes Linienelement auf der Ellipsoidfläche zum entsprechenden Linienelement auf der Kugelfläche wie 1 zu \(m\). Dieses Verhältnis hat an jeder Stelle der einen wie der anderen Fläche einen bestimmten Wert und kann sich von Stelle zu Stelle ändern.

Die einfachste Lösung erhält man, indem man die beliebige Funktion gleich ihrem Argument setzt, also
\[
f\upsilon=\upsilon
\]
Diese Art der Abbildung ist tatsächlich auch die geeignetste, wenn die \textit{ganze} Oberfläche des Ellipsoids auf die Kugelfläche übertragen werden soll. Bei geodätischen Rechnungen, für die immer nur ein verhältnismäßig kleiner Teil der Erdoberfläche in Betracht kommt, ist es jedoch, wie dort bereits bemerkt, viel vorteilhafter, der Funktion einen konstanten imaginären Anteil hinzuzufügen, also
\[
f\upsilon=\upsilon-i\log k
\]
Der Radius der Kugel und die Konstante \(k\) lassen sich dann so bestimmen, dass am mittleren Breitenkreis für das Vergrößerungsverhältnis \(m\) \(=1\) gilt und es sich bis zu einigen Grad nach Norden und Süden kaum merklich von 1 unterscheidet. Die praktische Verwendbarkeit für geodätische Rechnungen hängt vor allem davon ab, wie wenig sich dieses Verhältnis innerhalb des abgebildeten Gebiets ändert. Die Abweichung vom Wert 1 ist nämlich von zweiter Ordnung in Bezug auf

\SourceLeaf{269}%
den Abstand vom mittleren Breitenkreis und enthält außerdem die Abplattung oder das Quadrat von \(e\) als Faktor.

Dieser Vorteil lässt sich noch erheblich vergrößern, wenn man für die beliebige Funktion eine etwas abgeänderte, für die Rechnung fast ebenso bequeme Wahl trifft. Dazu zieht man eine zweite Konstante \(\alpha\) heran und setzt
\[
f\upsilon=\alpha\upsilon-i\log k
\]
Durch geeignete Wahl der beiden Konstanten kann man dann erreichen, dass die Abweichung des Vergrößerungsverhältnisses \(m\) vom Wert 1 in Bezug auf den Abstand vom mittleren Breitenkreis eine Größe dritter Ordnung ist, abgesehen vom Faktor \(ee\), der auch hier bestehen bleibt.

\Article{3}
\indent Bei dieser Wahl der Funktion \(f\) ergibt Formel 1 die folgenden Beziehungen.
\[
T=\alpha t \quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(2)
\]
\[
\operatorname{tang}\tfrac{1}{2}U=k\operatorname{tang}\tfrac{1}{2}w^\alpha(\tfrac{1+e\cos w}{1-e\cos w})^{\frac{1}{2}\alpha e} \quad .\ .\ .\ .\ .\ .\ .\ .\ .\quad(3)
\]
Für \(m\) erhält man aus den in der mehrfach erwähnten Schrift entwickelten Grundsätzen leicht den Ausdruck
\[
m=\frac{\alpha A\sin U\BareRoot{(1-ee\cos w^2)}}{a\sin w} \quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(4)
\]
wobei \(a\) die große Halbachse des Ellipsoids und \(A\) den Radius der Kugel bezeichnet.

Differenziert man Gleichung 3 in logarithmischer Form, so ergibt sich
\[
\frac{\mathrm{d}U}{\sin U}=\frac{\alpha\mathrm{d}w}{\sin w}-\frac{\alpha ee\sin w\mathrm{d}w}{1-ee\cos w^2}
\]
oder
\[
\frac{\mathrm{d}U}{\mathrm{d}w}=\frac{\alpha(1-ee)\sin U}{(1-ee\cos w^2)\sin w} \quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(5)
\]
Ebenso ergibt die Differentiation von Gleichung 4
\[
\begin{aligned}
\mathrm{d}\log m&=\operatorname{cotg}U\mathrm{d}U-\operatorname{cotg}w\mathrm{d}w+\frac{ee\cos w\mathord{.}\sin w\mathrm{d}w}{1-ee\cos w^2}\\
&=\operatorname{cotg}U\mathrm{d}U-\frac{(1-ee)\cos w\mathrm{d}w}{(1-ee\cos w^2)\sin w}
\end{aligned}
\]

\SourceLeaf{270}%
und folglich, wenn man mithilfe von 5 entweder \(\mathrm{d}U\) oder \(\mathrm{d}w\) eliminiert,
\[
\frac{\mathrm{d}\log m}{\mathrm{d}w}=\frac{(1-ee)(\alpha\cos U-\cos w)}{(1-ee\cos w^2)\sin w} \quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(6)
\]
\[
\frac{\mathrm{d}\log m}{\mathrm{d}U}=\operatorname{cotg}U-\frac{\cos w}{\alpha\sin U}=\frac{\alpha\cos U-\cos w}{\alpha\sin U} \quad .\ .\ .\ .\ .\ .\ .\quad(7)
\]

Differenziert man Gleichung 7 ein weiteres Mal, so erhält man
\[
\begin{aligned}
\frac{\mathrm{dd}\log m}{\mathrm{d}U^2}&=-\frac{1}{\sin U^2}+\frac{\cos U\cos w}{\alpha\sin U^2}+\frac{\sin w}{\alpha\sin U}\mathord{.}\frac{\mathrm{d}w}{\mathrm{d}U}\\
&=-\frac{1}{\sin U^2}+\frac{\cos U\cos w}{\alpha\sin U^2}+\frac{(1-ee\cos w^2)\sin w^2}{\alpha\alpha(1-ee)\sin U^2} \quad .\ .\ .\ .\ .\ .\quad(8)
\end{aligned}
\]

Soll \(m\) für eine bestimmte Breite (Normalbreite) gleich 1 sein und für andere Breiten nur um Größen dritter Ordnung von 1 abweichen, wobei die Breitenunterschiede als Größen erster Ordnung betrachtet werden, so bezeichnen wir die Normalbreite auf dem Ellipsoid mit \(P\) und die entsprechende Breite auf der Kugel mit \(Q\). Dann müssen für \(w=90^{0}-P\), \(U=90^{0}-Q\) nach den Gleichungen 4, 7 und 8 die folgenden Beziehungen gelten.
\[
A=\frac{a\cos P}{\alpha\cos Q\BareRoot{(1-ee\sin P^2)}} \quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(9)
\]
\[
\alpha\sin Q=\sin P \quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(10)
\]
\[
0=1-\frac{\sin P\sin Q}{\alpha}-\frac{(1-ee\sin P^2)\cos P^2}{\alpha\alpha(1-ee)}
\]
Setzt man in der letzten Gleichung für \(\sin Q\) seinen Wert aus 10 ein, so ergibt sich
\[
\alpha\alpha=1+\frac{ee\cos P^4}{1-ee} \quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(11)
\]

Diese Gleichung liefert also \(\alpha\), sobald für \(P\) ein bestimmter Wert gewählt ist. Anschließend lassen sich \(Q\) aus Gleichung 10 und \(A\) aus Gleichung 9 bestimmen. Schließlich ergibt sich \(k\) durch Einsetzen von \(w=90^{0}-P\), \(U=90^{0}-Q\) in die allgemeine Gleichung 3, nämlich
\[
k=\frac{\operatorname{tang}(45^{0}+\frac{1}{2}P)^\alpha}{\operatorname{tang}(45^{0}+\frac{1}{2}Q)}\mathord{.}(\tfrac{1-e\sin P}{1+e\sin P})^{\frac{1}{2}\alpha e} \quad .\ .\ .\ .\ .\ .\ .\ .\quad(12)
\]

\Article{4}
\indent Die Konstanten \(A,\alpha,k\) und die Normalbreite auf der Kugel \(Q\) wird man aus \(P\) und \(e\) mit besonderer Sorgfalt und Genauigkeit berechnen wollen, da all diese Größen als Grundlage für

\SourceLeaf{271}%
die Anwendung auf eine bestimmte Zone anzusehen sind. Einige Umformungen, die dabei helfen, verdienen daher hier einen Platz. Eine Umformung ist ohnehin \textit{notwendig}, wenn man von einer bestimmten Normalbreite auf der Kugel anstelle derjenigen auf dem Ellipsoid ausgeht, also von einem gegebenen Wert für \(Q\), und daraus die übrigen Größen berechnen will.

Führt man drei Hilfswinkel \(\varphi,\zeta,\eta\) so ein, dass
\[
\sin\varphi=e \quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(13)
\]
\[
\operatorname{tang}\zeta=\operatorname{tang}\varphi\cos P^2 \quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(14)
\]
\[
\operatorname{tang}\eta=\sin\zeta\operatorname{tang}P \quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(15)
\]
so erhält man
\[
\alpha=\frac{1}{\cos\zeta} \quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(16)
\]
\[
\sin Q=\cos\zeta\sin P \quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(17)
\]
\[
\cos\eta\cos Q=\cos P \quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(18)
\]
\[
\sin\eta=\operatorname{tang}\zeta\operatorname{tang}Q \quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(19)
\]
\[
\operatorname{tang}\tfrac{1}{2}(P-Q)=\operatorname{tang}\tfrac{1}{2}\zeta\mathord{.}\operatorname{tang}\tfrac{1}{2}\eta \quad .\ .\ .\ .\ .\ .\ .\ .\ .\quad(20)
\]
\[
\sin(2\zeta-\varphi)=e\cos2Q \quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(21)
\]

Gleichung 18 folgt leicht aus der Verbindung von 15 und 17. Ebenso ergibt sich 19 aus 15, 17 und 18, dann 20 aus 17, 18 und 19 und schließlich 21 aus 14 und 17.

Am genauesten rechnet man, wenn man bei gegebenem \(P\) die Formeln 14, 15 und 20 verwendet, um der Reihe nach \(\zeta,\eta,Q\) zu bestimmen. Ist dagegen \(Q\) gegeben, so leitet man aus den Gleichungen 21, 19 und 20 die Werte von \(\zeta,\eta,P\) ab. Zur Kontrolle kann man dann noch eine oder mehrere der übrigen Gleichungen verwenden. Führt man einen vierten Hilfswinkel \(\theta\) nach der Formel
\[
\sin\theta=e\sin P \quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(22)
\]
ein, so erhält man
\[
\cos\varphi=\cos\zeta\cos\eta\cos\theta \quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(23)
\]
\Needspace{9\baselineskip}
und die Formeln 9 und 12 nehmen die folgende Gestalt an.
\[
A=\frac{a\cos P}{\alpha\cos\theta\cos Q}=\frac{a\cos\eta}{\alpha\cos\theta}=\frac{a\cos\varphi}{\cos\theta^2}=\frac{a\cos\varphi}{1-ee\sin P^2}
\]
\[
k=\frac{\operatorname{tang}(45^{0}+\frac{1}{2}P)^\alpha}{\operatorname{tang}(45^{0}+\frac{1}{2}Q)\operatorname{tang}(45^{0}+\frac{1}{2}\theta)^{\alpha e}}
\]

\SourceLeaf{272}
\Article{5}
\indent Ich begleite die Vorschriften dieser ganzen Abhandlung mit einem numerischen Beispiel, das mit größter Genauigkeit durchgerechnet ist. Anderen, die ihre Messungen nach der hier vorgetragenen Methode auswerten wollen, kann es entweder als Rechnungsmuster für die Erstellung der erforderlichen Hilfstafeln oder unmittelbar als Hilfsmittel für einen großen Teil der gemäßigten Zone dienen. In den meisten Fällen wird man sich übrigens mit einer \textit{viel} geringeren Genauigkeit begnügen können.

Als Normalbreite wähle ich \(52^{0}\ 40^{\prime}\), was ungefähr dem mittleren Breitenkreis des Königreichs Hannover entspricht. Da aber ein runder Wert für die Normalbreite auf der Kugel in mancher Hinsicht vorteilhafter ist als einer für die Normalbreite auf dem Ellipsoid, setze ich
\[
Q=52^{0}\ 40^{\prime}\ 0^{\prime\prime}
\]
\indent Ich führe die Rechnung nach den neuesten von \textsc{Bessel} aus den Gradmessungen abgeleiteten Erddimensionen aus (Astronomische Nachrichten, Band 19, S. 116). Nimmt man die Toise als Einheit, so gilt
\[
\begin{aligned}
\log a&=6{,}5148235337\\
\log\cos\varphi&=9{,}9985458202
\end{aligned}
\]
Daraus folgt mithilfe der zehnstelligen Logarithmen
\[
\begin{aligned}
\varphi&=4^{0}\ 41^{\prime}\ 9^{\prime\prime}98262\\
\log e&=8{,}9122052079\\
\zeta&=1^{0}\ 43^{\prime}\ 26^{\prime\prime}80402\\
\eta&=2\quad15\quad42\ 34083\\
P&=52\quad42\quad2{,}53251\\
\log\alpha&=0{,}0001966553\\
\theta&=3^{0}\ 43^{\prime}\ 34^{\prime\prime}24669\\
\log\frac{1}{k}&=0{,}0016708804\\
\log A&=6{,}5152074703
\end{aligned}
\]
Nimmt man das französische gesetzliche Meter als Einheit, so ergibt sich
\[
\log A=6{,}8050274003
\]

\SourceLeaf{273}%
\noindent Wählte man hingegen nach den obigen Dimensionen den zehnmillionsten Teil des Erdquadranten selbst als Einheit, so ergäbe sich
\[
\log A=6{,}8049902365
\]
\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. 6}{de-geodaesie1-art-6}\centerline{\textbf{6}}\nobreak\smallskip
\indent Die Breite auf der Kugel lässt sich ohne Weiteres nach Formel 3 aus der Breite auf dem Ellipsoid berechnen, wenn die Rechnung nur für wenige Fälle erforderlich ist. Für umfangreichere Anwendungen ist es dagegen vorteilhaft, eine Reihe zu verwenden. Die für ihre Entwicklung nötigen Formeln sollen hier angegeben werden.

Ich bezeichne eine unbestimmte Breite auf dem Ellipsoid, also einen unbestimmten Wert von \(90^{0}-w\), mit \(P+p\) und die entsprechende Breite auf der Kugel, also den Wert von \(90^{0}-U\), mit \(Q+q\). Nach dem Satz von \textsc{Taylor} gilt
\[
q=\frac{\mathrm{d}U}{\mathrm{d}w}\mathord{.}p-\frac{1}{2}\mathord{.}\frac{\mathrm{dd}U}{\mathrm{d}w^2}\mathord{.}pp+\frac{1}{6}\mathord{.}\frac{\mathrm{d}^3U}{\mathrm{d}w^3}\mathord{.}p^3-\frac{1}{24}\mathord{.}\frac{\mathrm{d}^4U}{\mathrm{d}w^4}\mathord{.}p^4+\text{und so weiter}
\]
wobei für die Ableitungen diejenigen bestimmten Werte einzusetzen sind, die zu \(p=0\) oder zu \(w=90^{0}-P\), \(U=90^{0}-Q\) gehören. Entwickelt man die Ableitungen der Reihe nach in ihrer allgemeinen Form, so erhält man
\[
\frac{\mathrm{d}U}{\mathrm{d}w}=\frac{\alpha(1-ee)\sin U}{(1-ee\cos w^2)\sin w}
\]
\[
\begin{aligned}
\frac{\mathrm{dd}U}{\mathrm{d}w^2}={}&\frac{\alpha(1-ee)\sin U}{(1-ee\cos w^2)^2\sin w^2}\\
&\quad\{\alpha(1-ee)\cos U-\cos w+ee(\cos w^3-2\cos w\sin w^2)\}
\end{aligned}
\]
\[
\begin{aligned}
\frac{\mathrm{d}^3U}{\mathrm{d}w^3}={}&\frac{\alpha(1-ee)\sin U}{(1-ee\cos w^2)^3\sin w^3}\{\alpha\alpha(1-ee)^2(\cos U^2-\sin U^2)\\
&-3\alpha(1-ee)\cos U(\cos w-ee(\cos w^3-2\cos w\sin w^2))\\
&+2\cos w^2+\sin w^2-ee(4\cos w^4-2\sin w^4)\\
&+e^4(2\cos w^6-\cos w^4\sin w^2+6\cos w^2\sin w^4)\}
\end{aligned}
\]
Die beiden folgenden Ableitungen habe ich ebenfalls entwickelt. Um Platz zu sparen, gebe ich ihre allgemeinen Formen hier nicht an.

\Needspace{7\baselineskip}
Setzt man \(w=90^{0}-P\), \(U=90^{0}-Q\) ein und ersetzt zugleich
\par\noindent \(\alpha\sin Q\) durch den Wert \(\sin P\) (nach Gleichung 10) und
\par\noindent \(\alpha\cos Q\) durch den Wert \(\frac{\cos P}{\cos\zeta\cos\eta}=\frac{\cos\theta\cos P}{\cos\varphi}\) (nach den Gleichungen 18, 16, 23)
\par\noindent und schreibt man abkürzend \(\cos P=c\), \(\sin P=s\), so erhält man

\SourceLeaf{274}
\[
\begin{aligned}
\frac{\mathrm{d}U}{\mathrm{d}w}&=\frac{\cos\varphi}{\cos\theta}\\
\frac{\mathrm{dd}U}{\mathrm{d}w^2}&=-\frac{3ee\cos\varphi}{\cos\theta^3}\mathord{.}cs\\
\frac{\mathrm{d}^3U}{\mathrm{d}w^3}&=\frac{ee\cos\varphi}{\cos\theta^5}(3cc-3ss+ee(12ccss+3s^4))
\end{aligned}
\]
\[
\frac{\mathrm{d}^4U}{\mathrm{d}w^4}=\frac{ee\cos\varphi}{\cos\theta^7}\mathord{.}cs(16-ee(49cc-13ss)-e^4(56ccss+29s^4))
\]
\[
\begin{aligned}
\frac{\mathrm{d}^5U}{\mathrm{d}w^5}={}&\frac{ee\cos\varphi}{\cos\theta^9}(-16cc+12ss+ee(49c^4-378ccss+9s^4)\\
&+e^4(628c^4ss+174ccs^4-54s^6)+e^6(268c^4s^4+220ccs^6+33s^8))
\end{aligned}
\]
\indent Bei dieser Entwicklung von \(q\) in eine Reihe nach \(p\) wird stillschweigend vorausgesetzt, dass beide Größen in Teilen des Bogens ausgedrückt sind, der ebenso lang ist wie der Radius. Soll dagegen \(q\) Sekunden und \(p\) Grad bezeichnen, so muss man das erste Glied der Reihe mit dem Faktor \(3600\), das zweite mit dem Faktor \(\tfrac{3600\pi}{180}=20\pi\), das dritte mit dem Faktor \(3600(\tfrac{\pi}{180})^2=\tfrac{1}{9}\pi\pi\) und so weiter multiplizieren. Unter dieser Voraussetzung liefern die Formeln für unser Beispiel die folgenden Zahlenwerte. Ich schreibe sie so, dass lange Dezimalbrüche vermieden werden.
\[
\begin{aligned}
q={}&359556^{\prime\prime}69447\mathord{.}\frac{p}{100}\\
&+3041{,}386524\mathord{.}(\frac{p}{100})^2\\
&-946{,}260563\mathord{.}(\frac{p}{100})^3\\
&-4135{,}396057\mathord{.}(\frac{p}{100})^4\\
&+227{,}04342\mathord{.}(\frac{p}{100})^5
\end{aligned}
\]
\Needspace{20\baselineskip}
Da \(p\) bei der Anwendung nur wenige Einheiten betragen soll, konvergiert diese Reihe stets sehr schnell. Um die Richtigkeit dieser Zahlen zu bestätigen, habe ich die Rechnung für \(p=-6\) und für \(p=+6\), das heißt für
\[
\begin{aligned}
P+p&=46^{0}\ 42^{\prime}\ 2^{\prime\prime}53251\quad\text{und für}\\
P+p&=58\quad42\quad2{,}53251
\end{aligned}
\]
sowohl mit der Reihe als auch mit der endlichen Formel 3 durchgeführt. Die Reihe ergibt

\SourceLeaf{275}
\[
\begin{aligned}
Q+q&=46^{0}\ 40^{\prime}\ 37^{\prime\prime}69794\\
Q+q&=58\quad39\quad44{,}09285
\end{aligned}
\]
die endliche Formel dagegen
\[
\begin{aligned}
Q+q&=46^{0}\ 40^{\prime}\ 37^{\prime\prime}69794\\
Q+q&=58\quad39\quad44{,}09283
\end{aligned}
\]
Die Ergebnisse stimmen also so genau überein, wie es zehnstellige Logarithmen erlauben.

\Article{7}
\indent Auf ähnliche Weise lässt sich der Logarithmus von \(m\) in eine Reihe entwickeln. Ihre ersten Glieder sind
\[
\begin{aligned}
\log m={}&-\frac{\sin2\varphi^2}{6\cos\theta^4}\mathord{.}csp^3-\frac{\sin2\varphi^2}{24\cos\theta^6}(cc+11eess)p^4\\
&+\frac{\sin2\varphi^2}{120\cos\theta^8}\mathord{.}\frac{s}{c}(2cc-3ss-ee(40c^4-20ccss-6s^4)\\
&\qquad-e^4ss(104c^4+22ccss+3s^4))p^5
\end{aligned}
\]
Auch das folgende Glied habe ich (auf einem anderen Weg) entwickelt, allerdings nur bis zum Hauptteil seines Koeffizienten, der von der Ordnung \(ee\) ist. Ich erhielt
\[
+\frac{\sin2\varphi^2}{720\cos\theta^{10}}\mathord{.}\frac{1}{cc}(2c^4-18ccss-15s^4)p^6
\]
\indent Der Logarithmus, den diese Reihe ausdrückt, ist der hyperbolische Logarithmus, und \(p\) wird wie oben in Teilen des Radius angegeben. Will man den Logarithmus nach Briggs, wobei \(p\) Grad bezeichnet, so muss noch der Modul als Faktor hinzukommen und \(\tfrac{\pi p}{180}\) anstelle von \(p\) geschrieben werden. In dieser Form ergibt sich für unser Beispiel
\[
\begin{aligned}
\log m={}&-0{,}0049612433(\frac{p}{100})^3\\
&-0{,}0017329876(\frac{p}{100})^4\\
&-0{,}002393772(\frac{p}{100})^5\\
&-0{,}0124746(\frac{p}{100})^6
\end{aligned}
\]

\SourceLeaf{276}%
\noindent Wendet man diese Reihe auf die oben betrachteten Einzelfälle an, so erhält man
\[
\begin{aligned}
\text{für}\quad p&=-6,\quad\log m=+0{,}000001050448\\
\text{für}\quad p&=+6,\quad\log m=-0{,}000001096531
\end{aligned}
\]
Die endliche Formel 4, die man auch so schreiben kann,
\[
\begin{aligned}
m&=\frac{\alpha A\cos(Q+q)\BareRoot{(1-ee\sin(P+p)^2)}}{a\cos(P+p)}\\
&=\frac{\cos\eta\cos(Q+q)\BareRoot{(1-ee\sin(P+p)^2)}}{\cos\theta\cos(P+p)}
\end{aligned}
\]
ergibt bei einer Rechnung mit zehnstelligen Logarithmen bis auf die zehnte Ziffer genau dasselbe.
\Article{8}
\indent Für die umgekehrte Aufgabe, bei der \(q\) gegeben und \(p\) gesucht ist, ist die Entwicklung in eine Reihe noch wichtiger, da die endliche Formel 3 hier nur auf indirektem Weg zum Ziel führen könnte. Der Satz von \textsc{Taylor} ergibt
\[
p=\frac{\mathrm{d}w}{\mathrm{d}U}\mathord{.}q-\frac{\mathrm{dd}w}{2\mathrm{d}U^2}\mathord{.}qq+\frac{\mathrm{d}^3w}{6\mathrm{d}U^3}\mathord{.}q^3-\text{und so weiter}
\]
wobei für die Ableitungen diejenigen bestimmten Werte einzusetzen sind, die zu \(q=0\) oder zu \(U=90^{0}-Q\), \(w=90^{0}-P\) gehören. Für die allgemeinen Werte der ersten drei Ableitungen ergeben sich die folgenden Ausdrücke.
\[
\frac{\mathrm{d}w}{\mathrm{d}U}=\frac{(1-ee\cos w^2)\sin w}{\alpha(1-ee)\sin U}
\]
\[
\begin{aligned}
\frac{\mathrm{dd}w}{\mathrm{d}U^2}={}&\frac{(1-ee\cos w^2)\sin w}{\alpha\alpha(1-ee)^2\sin U^2}\\
&\quad(\alpha(1-ee)\cos U-\cos w+ee\cos w(\cos w^2-2\sin w^2))
\end{aligned}
\]
\[
\begin{aligned}
\frac{\mathrm{d}^3w}{\mathrm{d}U^3}={}&\frac{(1-ee\cos w^2)\sin w}{\alpha^3(1-ee)^3\sin U^3}\{\alpha\alpha(1-ee)^2(\cos U^2+2\sin U^2)\\
&-3\alpha(1-ee)\cos U\cos w(1-ee(\cos w^2-2\sin w^2))\\
&+\cos w^2-\sin w^2-ee(2\cos w^4-12\cos w^2\sin w^2+2\sin w^4)\\
&+e^4(\cos w^6-11\cos w^4\sin w^2+6\cos w^2\sin w^4)\}
\end{aligned}
\]
\indent Die beiden folgenden Koeffizienten habe ich ebenfalls vollständig entwickelt. Um Platz zu sparen, gebe ich sie hier nicht an, da sie nur Zwischengrößen auf dem Weg zu den Endergebnissen sind. Die Endergebnisse erhält man nach der %

\SourceLeaf{277}%
Substitution von \(90^{0}-P\), \(90^{0}-Q\) anstelle von \(w,U\) und nach Anwendung der in Artikel 6 angegebenen Umformung von \(\alpha\cos U\) und \(\alpha\sin U\), wobei man abkürzend \(c,s\) anstelle von \(\cos P,\sin P\) schreibt. Man erhält
\[
\begin{aligned}
p={}&\frac{\cos\theta}{\cos\varphi}\mathord{.}q\\
&-\frac{3ee}{2\cos\varphi^2}\mathord{.}csqq\\
&+\frac{ee}{2\cos\varphi^3\cos\theta}\{-cc+ss+ee(5ccss-s^4)\}q^3\\
&+\frac{ee}{24\cos\varphi^4\cos\theta^2}cs\{16+ee(41cc-77ss)-e^4(101ccss-61s^4)\}q^4
\end{aligned}
\]
\[
\begin{aligned}
&+\frac{ee}{120\cos\varphi^5\cos\theta^3}\{16cc-12ss+ee(41c^4-522ccss+81s^4)\\
&\quad-e^4(538c^4ss-1536ccs^4+126s^6)+e^6(857c^4s^4-1030ccs^6+57s^8)\}q^5\\
&+\text{und so weiter}
\end{aligned}
\]
\indent Daraus ergeben sich die Zahlenwerte für unser Beispiel ähnlich wie oben, wenn man \(p\) in Sekunden und \(q\) in Grad ausdrückt.
\[
\begin{aligned}
p={}&360443^{\prime\prime}852122(\frac{q}{100})\\
&-3052{,}649780(\frac{q}{100})^2\\
&+1002{,}642506(\frac{q}{100})^3\\
&+4119{,}589282(\frac{q}{100})^4\\
&-431{,}181623(\frac{q}{100})^5\quad\text{und so weiter}
\end{aligned}
\]
\Article{9}
\indent Auf ähnliche Weise wurde der hyperbolische Logarithmus von \(m\) in die folgende Reihe nach Potenzen von \(q\) entwickelt. Dabei wurde der Koeffizient von \(q^6\) auf einem anderen Weg hergeleitet, und zwar nur sein Hauptteil.
\[
\begin{aligned}
\log m={}&-\frac{2ee}{3\cos\varphi\cos\theta}\mathord{.}csq^3\\
&-\frac{ee}{6\cos\varphi^2\cos\theta^2}\mathord{.}cc(1-7eess)q^4\\
&+\frac{ee}{30\cos\varphi^3\cos\theta^3}\mathord{.}\frac{s}{c}\{2cc-3ss+ee(20c^4-10ccss+6s^4)\\
&\qquad-e^4(59c^4ss-8ccs^4+3s^6)\}q^5\\
&+\frac{ee}{180\cos\varphi^4\cos\theta^4}\mathord{.}\frac{1}{cc}(2c^4-18ccss-15s^4)q^6
\end{aligned}
\]

\SourceLeaf{278}
\par\indent Die Zahlenwerte in unserem Beispiel (für den Logarithmus nach Briggs und bei Angabe von \(q\) in Grad) sind
\[
\begin{aligned}
\log m={}&-0{,}0049796163\ 94(\frac{q}{100})^3\\
&-0{,}0016150307\ 6(\frac{q}{100})^4\\
&-0{,}0023973954(\frac{q}{100})^5\\
&-0{,}0125671(\frac{q}{100})^6
\end{aligned}
\]
\Article{10}
\indent Bei einer umfangreichen Vermessung, bei der sehr viele Punkte vom Sphäroid auf die Kugel oder umgekehrt übertragen werden, wird man lieber ein für alle Mal eine umfangreiche Tafel berechnen, statt jedes Mal auf die Formeln zurückzugreifen. Eine solche Tafel lässt sich aber bequemer verwenden, wenn man die Breite auf der Kugel, \(Q+q\), als Argument wählt, statt die Breite auf dem Sphäroid zu verwenden. Der Übergang von dieser zur Breite auf dem Sphäroid ist nämlich viel häufiger erforderlich als der umgekehrte. Wer im Rechnen erfahren ist, braucht wohl keinen Hinweis darauf, dass man für eine solche Tafel nur eine mäßige Anzahl von Einträgen direkt berechnet. Aus ihnen lassen sich die übrigen durch ein geeignetes Interpolationsverfahren mit derselben Genauigkeit und sehr wenig Mühe bestimmen. Dazu kommen also die in Artikel 8 und 9 angegebenen Reihen zur Anwendung. Gerade deshalb ist es vorteilhaft, bei \(P\) auf eine runde Zahl zu verzichten und für \(Q\) eine zu wählen.

Am Schluss dieser Abhandlung füge ich eine solche Tafel bei. Ihr liegt der Normalwert \(Q=52^{0} 40^{\prime}\) zugrunde (wie dem bisher betrachteten Beispiel), und sie erstreckt sich über zwölf Grad, von \(46^{0} 40^{\prime}\) bis \(58^{0} 40^{\prime}\), für alle Werte des Arguments \(Q+q\) in Schritten von einer Minute. Sie gibt den zugehörigen Wert von \(P+p\) auf fünf Dezimalstellen der Sekunde genau und den Logarithmus nach Briggs von \(m\) auf zehn Stellen, und zwar in Einheiten der zehnten Dezimalstelle. Außerdem gibt sie den in Sekunden ausgedrückten Wert von \(-\tfrac{\mathrm{d}m}{2m\mathrm{d}q}\) an. Die Verwendung dieser letzten Spalte wird weiter unten erklärt. Ich habe die Tafel mit so vielen Dezimalstellen angegeben, damit sie auch für die genaueste Berechnung einer trigonometrischen Vermessung, nämlich für eine

\SourceLeaf{279}%
Berechnung mit zehnstelligen Logarithmen, vollständig ausreicht. Wer diese Tafel zur Berechnung von Messungen innerhalb dieser Zone verwenden will, kann nach Belieben einige der letzten Dezimalstellen weglassen, wenn ihm eine geringere Genauigkeit genügt (und das ist der häufigste Fall). In welcher Form man die \textit{Resultate} einer Messung auch darstellt, sollte man dies konsequenterweise immer mit einer Genauigkeit tun, die der Genauigkeit der Messungen selbst entspricht. Aus den Zahlen der Resultate sollte man die \mbox{beobachteten} Größen immer wieder so genau zurückgewinnen können, wie sie gemessen wurden. Wählt man dafür also ausschließlich Längen und Breiten, so würde man selbst trigonometrischen Messungen von nur mäßiger Genauigkeit keineswegs gerecht, wenn man die Resultate nur mit der Genauigkeit angäbe, mit der sich Längen und Breiten auf astronomischem Weg bestimmen lassen. Dadurch erhielte man lediglich einen falschen Maßstab für die Güte der Arbeit und brächte sich häufig gerade um die aussagekräftigsten Prüfungen dieser Güte.

\Article{11}
\indent Die hier betrachtete konforme Abbildung der Ellipsoidfläche auf die Kugelfläche lässt sich auf mehr als eine Weise zur Berechnung trigonometrischer Messungen nutzen. In dieser Abhandlung geht es nur um die unmittelbare Anwendung. Andere, daraus abgeleitete Anwendungen für denselben Zweck bleiben einer zweiten Abhandlung vorbehalten.

Die unmittelbare Anwendung ist im Wesentlichen bereits in der oben genannten Schrift kurz umrissen. Ein aus kürzesten Linien, den sogenannten geodätischen Linien, gebildetes Dreieckssystem auf der Ellipsoidfläche wird auf der Kugelfläche durch ein Dreieckssystem dargestellt, dessen Winkel den entsprechenden Winkeln auf dem Sphäroid genau gleich sind. Sofern die Seiten keine Meridianbögen sind, weichen sie im strengen Sinn von Großkreisbögen ab, aber so wenig, dass man sie in den meisten Fällen als völlig mit ihnen zusammenfallend betrachten darf. Wo höchste Genauigkeit verlangt wird, lässt sich die Abweichung zumindest leicht mit der nötigen Genauigkeit berechnen. Dabei ist stets vorausgesetzt, dass

\SourceLeaf{280}
\begin{list}{}{\leftmargin=2em\rightmargin=0pt\itemindent=0pt\itemsep=0pt\parsep=0pt}
\item erstens die Dreiecke sich nicht allzu weit vom Normalparallelkreis entfernen und
\item zweitens die Dreiecke im Verhältnis ihrer Seiten zu einem ganzen Erdquadranten klein sind, wie es bei tatsächlich messbaren Dreiecken stets der Fall ist.
\end{list}
\noindent\hspace*{\parindent}Die auf die Kugelfläche übertragenen Dreiecksseiten schmiegen sich bei der oben betrachteten konformen Abbildung noch viel enger an Großkreisbögen an als bei der in der genannten Schrift vorgeschlagenen. Bei einem Abstand von \(2\tfrac{1}{2}\) Grad vom Normalparallelkreis ergab jene [nach Art. 13] eine lineare Vergrößerung um \(\tfrac{1}{530000}\). Nach der neuen Methode würde die Änderung nur \(\tfrac{1}{5800000}\) betragen.

Man kann daher zunächst eine Dreiecksseite auf geeignete Weise auf die Kugelfläche übertragen und dann das ganze System mithilfe der Winkel so berechnen, als läge es auf dieser Fläche selbst, nötigenfalls mit der eben angedeuteten Anpassung. Anschließend kann man für alle Punkte die Breiten und Längen bestimmen und von diesen mithilfe der oben angegebenen Formeln, oder genauer, für die Breiten mithilfe einer Hilfstafel wie der hier beigefügten, zu den Breiten und Längen auf der Ellipsoidfläche übergehen.

\Article{12}
\indent Es bleibt also noch zu bestimmen, wie weit eine auf die Kugelfläche übertragene geodätische Linie von dem Großkreisbogen zwischen denselben Endpunkten abweicht. Damit lässt sich zugleich in jedem Fall beurteilen, ob die Abweichung berücksichtigt werden muss. Die Aufgabe lässt sich auf mehr als eine Weise behandeln. Für den vorliegenden Zweck, bei dem die Reduktion immer nur sehr klein ausfallen kann, scheint das folgende Verfahren am besten geeignet.

Es sei \(L\) die betrachtete geodätische Linie auf dem Ellipsoid ohne festgelegte Begrenzung, \(M\) ihre konforme Abbildung auf der Kugelfläche, \(F\) und \(G\) die Endpunkte eines bestimmten Stücks von \(M\) und schließlich \(N\) ein Großkreis durch diese beiden Punkte. Jeder Punkt auf \(N\) werde durch seinen Abstand \(x\) von einem zunächst willkürlich auf \(N\) gewählten Ursprung bestimmt, jeder Punkt von \(M\) durch seinen senkrechten Abstand \(y\) von \(N\) und durch den zum Fußpunkt dieses Lots gehörenden Wert

\SourceLeaf{281}%
\(x\). Diese Koordinaten sind in Teilen des Radius zu verstehen. Man muss sie also noch mit \(A\) multiplizieren, wenn man sie als Längen angeben will, oder mit \(206265^{\prime\prime}\), wenn man sie im Bogenmaß angeben will.

Ein Element von \(M\) wird durch
\[
\BareRoot{(\cos y^2\mathrm{d}x^2+\mathrm{d}y^2)}
\]
oder durch \(\frac{\cos y}{\cos\psi}\mathord{.}\mathrm{d}x\) ausgedrückt, wenn man
\[
\frac{\mathrm{d}y}{\cos y\mathrm{d}x}=\operatorname{tang}\psi
\]
setzt. Dabei bezeichnet \(\psi\) also die Neigung des Elements gegenüber der Parallelen zu \(N\). Zur Veranschaulichung kann man sich vorstellen, dass die \(x\) von rechts nach links und die \(y\) von unten nach oben wachsen. Damit ist die Richtung positiver \(\psi\) von selbst bestimmt.

Das wie oben mit \(m\) bezeichnete Vergrößerungsverhältnis bei der Abbildung der Ellipsoidfläche auf die Kugelfläche lässt sich hier als Funktion von \(x\) und \(y\) auffassen. Die Länge des Elements von \(L\), das jenem Element von \(M\) entspricht, ist
\[
=\frac{A\cos y}{m\cos\psi}\mathord{.}\mathrm{d}x
\]
Setzt man zur Abkürzung
\[
\begin{aligned}
\log\operatorname{tang}(45^{0}+\tfrac{1}{2}y)&=u\\
\frac{\cos y}{m}&=n
\end{aligned}
\]
so ist auch \(n\) eine Funktion von \(x\) und \(y\) oder, was auf dasselbe hinausläuft, von \(x\) und \(u\). Damit hat man
\[
\operatorname{tang}\psi=\frac{\mathrm{d}u}{\mathrm{d}x}
\]
und das Element von \(L\)
\[
=\frac{An}{\cos\psi}\mathord{.}\mathrm{d}x
\]
\indent Die Beschaffenheit der Linie \(M\) wird also durch die Bedingung bestimmt, dass zwischen beliebigen vorgegebenen Grenzen das Integral \(\int\frac{n}{\cos\psi}\mathrm{d}x\) oder
\[
\int n\BareRoot{(1+\frac{\mathrm{d}u^2}{\mathrm{d}x^2})}\mathrm{d}x
\]

\SourceLeaf{282}%
minimal werden soll. Nach den Regeln der Variationsrechnung ergibt sich dafür die Gleichung
\[
\frac{\mathrm{d}n}{\mathrm{d}u}\mathord{.}\BareRoot{(1+\frac{\mathrm{d}u^2}{\mathrm{d}x^2})}\mathrm{d}x=\mathrm{d}\frac{\frac{n\mathrm{d}u}{\mathrm{d}x}}{\BareRoot{(1+\frac{\mathrm{d}u^2}{\mathrm{d}x^2})}}
\]
oder
\[
\frac{\mathrm{d}n}{\mathrm{d}u}\mathord{.}\frac{\mathrm{d}x}{\cos\psi}=\mathrm{d}\mathord{.}n\sin\psi
\]
Mit \(\tfrac{\mathrm{d}n}{\mathrm{d}u}\) ist die partielle Ableitung gemeint. Diese Formel ist exakt und gilt allgemein. Für unseren Zweck kommt jedoch nur das zwischen \(F\) und \(G\) liegende Stück der Kurve \(M\) in Betracht, an dessen sämtlichen Punkten \(u\) und \(\psi\) nur sehr kleine Werte haben können. Wir dürfen also \(1\) anstelle von \(\cos\psi\) und \(\operatorname{tang}\psi\) anstelle von \(\sin\psi\) schreiben und somit
\[
\frac{\mathrm{d}n}{\mathrm{d}u}\mathord{.}\mathrm{d}x=\mathrm{d}\mathord{.}n\operatorname{tang}\psi
\]
oder
\[
n\operatorname{tang}\psi=\int\frac{\mathrm{d}n}{\mathrm{d}u}\mathrm{d}x+\text{Const.}
\]
setzen. Zugleich dürfen wir in dieser Formel anstelle der Werte, die \(n\) und \(\tfrac{\mathrm{d}n}{\mathrm{d}u}\) auf der Linie \(M\) haben, diejenigen an den entsprechenden Punkten der Linie \(N\) (für \(u=0\) oder \(y=0\)) verwenden. Diese stimmen also mit den Werten von \(\tfrac{1}{m}\) und \(-\tfrac{\mathrm{d}m}{mm\mathrm{d}u}=-\tfrac{\mathrm{d}m}{mm\mathrm{d}y}\) überein.

Um die weiteren Entwicklungen zu erleichtern, sollen die Abszissen jetzt vom Punkt \(F\) an gezählt werden. In diesem Punkt setzen wir also \(x=0\), in \(G\) dagegen \(x=h\). Ferner setze ich \(\tfrac{\mathrm{d}m}{m\mathrm{d}y}=l\). Dies ist im Allgemeinen eine Funktion von \(x\) und \(y\), wird hier jedoch nur mit dem auf der Linie \(N\) oder für \(y=0\) geltenden Wert betrachtet, also als Funktion von \(x\) allein. Schließlich seien \(\psi^{0},m^{0},l^{0}\) die bestimmten Werte von \(\psi,m,l\) im Punkt \(F\) und \(\psi^{\prime},m^{\prime},l^{\prime}\) die im Punkt \(G\). Die obige Formel lautet danach
\[
\operatorname{tang}\psi=\frac{m\operatorname{tang}\psi^{0}}{m^{0}}-m\int\frac{l}{m}\mathrm{d}x
\]
wobei die Integration bei \(x=0\) beginnt. Nehmen wir nun an, dass \(l\) und \(m\) in die folgenden Reihen nach Potenzen von \(x\)

\SourceLeaf{283}%
\[
\begin{aligned}
l&=l^{0}+\lambda x+\lambda^{\prime}xx+\text{usw.}\\
m&=m^{0}(1+\mu x+\mu^{\prime}xx+\text{usw.})
\end{aligned}
\]
entwickelt sind, so ergibt die Rechnung
\[
\begin{aligned}
\operatorname{tang}\psi={}&(1+\mu x+\mu^{\prime}xx+\text{usw.})\operatorname{tang}\psi^{0}\\
&-l^{0}x-\tfrac{1}{2}(\lambda+l^{0}\mu)xx\\
&-(\tfrac{1}{3}\lambda^{\prime}+\tfrac{1}{6}\lambda\mu-\tfrac{1}{6}l^{0}\mu\mu+\tfrac{2}{3}l^{0}\mu^{\prime})x^3-\text{usw.}
\end{aligned}
\]
und daraus, weil \(u=\int\operatorname{tang}\psi\mathord{.}\mathrm{d}x\),
\[
\begin{aligned}
u={}&(x+\tfrac{1}{2}\mu xx+\tfrac{1}{3}\mu^{\prime}x^3+\text{usw.})\operatorname{tang}\psi^{0}\\
&-\tfrac{1}{2}l^{0}xx-\tfrac{1}{6}(\lambda+l^{0}\mu)x^3\\
&-(\tfrac{1}{12}\lambda^{\prime}+\tfrac{1}{24}\lambda\mu-\tfrac{1}{24}l^{0}\mu\mu+\tfrac{1}{6}l^{0}\mu^{\prime})x^4-\text{usw.}
\end{aligned}
\]
wobei keine Konstante hinzuzufügen ist, weil für \(x=0\) auch \(u=0\) gilt. Da nun auch für \(x=h\) die Gleichung \(u=0\) gilt, folgt aus dieser Gleichung
\[
\operatorname{tang}\psi^{0}=\tfrac{1}{2}l^{0}h+(\tfrac{1}{6}\lambda-\tfrac{1}{12}l^{0}\mu)hh+(\tfrac{1}{12}\lambda^{\prime}-\tfrac{1}{24}\lambda\mu)h^3+\text{usw.}
\]
Setzt man in der Gleichung für \(\psi\) auch für \(x\) den Wert \(h\) und für \(\operatorname{tang}\psi^{0}\) den eben gefundenen Wert ein, so ergibt sich
\[
\begin{aligned}
\operatorname{tang}\psi^{\prime}={}&-\tfrac{1}{2}l^{0}h-(\tfrac{1}{3}\lambda+\tfrac{1}{12}l^{0}\mu)hh\\
&-(\tfrac{1}{4}\lambda^{\prime}+\tfrac{1}{24}\lambda\mu-\tfrac{1}{12}l^{0}\mu\mu+\tfrac{1}{6}l^{0}\mu^{\prime})h^3\quad\text{usw.}
\end{aligned}
\]
\Needspace{19\baselineskip}
Da
\[
\begin{aligned}
l^{\prime}&=l^{0}+\lambda h+\lambda^{\prime}hh+\text{usw}\\
m^{\prime}&=m^{0}(1+\mu h+\mu^{\prime}hh+\text{usw.})
\end{aligned}
\]
gilt, erhält man
\[
\begin{aligned}
(\tfrac{1}{3}l^{0}+\tfrac{1}{6}l^{\prime})h\BareRoot[6]{\frac{m^{0}}{m^{\prime}}}={}&\tfrac{1}{2}l^{0}h+(\tfrac{1}{6}\lambda-\tfrac{1}{12}l^{0}\mu)hh\\
&+(\tfrac{1}{6}\lambda^{\prime}-\tfrac{1}{36}\lambda\mu+\tfrac{7}{144}l^{0}\mu\mu-\tfrac{1}{12}l^{0}\mu^{\prime})h^3\quad\text{usw.}
\end{aligned}
\]
\[
\begin{aligned}
-(\tfrac{1}{6}l^{0}+\tfrac{1}{3}l^{\prime})h\BareRoot[6]{\frac{m^{\prime}}{m^{0}}}={}&-\tfrac{1}{2}l^{0}h-(\tfrac{1}{3}\lambda+\tfrac{1}{12}l^{0}\mu)hh\\
&-(\tfrac{1}{3}\lambda^{\prime}+\tfrac{1}{18}\lambda\mu-\tfrac{5}{144}l^{0}\mu\mu+\tfrac{1}{12}l^{0}\mu^{\prime})h^3\quad\text{usw.}
\end{aligned}
\]
Diese Ausdrücke stimmen also in den ersten beiden Gliedern, das heißt bis zur Ordnung \(hh\), mit den obigen Werten von \(\operatorname{tang}\psi^{0},\operatorname{tang}\psi^{\prime}\) überein. Man kann diese bequemen Ausdrücke daher als hinreichend genaue Werte der Tangenten oder unter Hinzunahme des Faktors \(206265^{\prime\prime}\) als Werte der Winkel \(\psi^{0},\psi^{\prime}\) selbst annehmen.

Die Länge der Linie \(L\) selbst zwischen den Punkten auf dem Ellipsoid, denen auf der Kugel die Punkte \(F,G\) entsprechen, ist das Integral

\SourceLeaf{284}%
\[
A\int\frac{\cos y}{m\cos\psi}\mathrm{d}x
\]
von \(x=0\) bis \(x=h\). Man darf darin aber stets \(\cos y\) gleich eins setzen, \(\cos\psi=1\) wählen und für \(m\) den Wert verwenden, der auf der Linie \(M\) oder für \(y=0\) gilt. Damit wird das Integral
\[
\begin{aligned}
&=A\int\frac{\mathrm{d}x}{m^{0}(1+\mu x+\mu^{\prime}xx+\text{usw.})}\\
&=\frac{A}{m^{0}}(h-\tfrac{1}{2}\mu hh+(\tfrac{1}{3}\mu\mu-\tfrac{1}{3}\mu^{\prime})h^3-\text{usw.})
\end{aligned}
\]
Es genügt stets, dafür den bis zur Ordnung \(hh\) damit übereinstimmenden Wert
\[
\frac{Ah}{\BareRoot{m^{0}m^{\prime}}}
\]
zu verwenden.

\Article{13}
Die Größen \(l^{0},l^{\prime}\) werden auf folgende Weise bestimmt. Es sei \(\chi\) der Winkel, den der Großkreisbogen \(N\) an einer beliebigen Stelle in Richtung wachsender \(x\) mit dem von Norden nach Süden gerichteten Meridian bildet. Der Winkel wird vom Meridian zum Bogen von links nach rechts gezählt. Ferner sei \(S\) die Breite an jener Stelle und \(T\) die von einem beliebigen Meridian aus ostwärts gezählte Länge. An dieser Stelle gilt dann
\[
\begin{aligned}
\mathrm{d}S&=-\cos\chi\mathord{.}\mathrm{d}x+\sin\chi\mathord{.}\mathrm{d}y\\
\mathrm{d}T&=-\frac{\sin\chi}{\cos S}\mathrm{d}x-\frac{\cos\chi}{\cos S}\mathrm{d}y
\end{aligned}
\]
und damit ergibt sich der partielle Differentialquotient
\[
\frac{\mathrm{d}m}{m\mathrm{d}y}=\sin\chi\mathord{.}\frac{\mathrm{d}m}{m\mathrm{d}S}-\frac{\cos\chi}{\cos S}\mathord{.}\frac{\mathrm{d}m}{m\mathrm{d}T}
\]

Bei unserer konformen Abbildung ist \(m\) von der Länge unabhängig, das heißt, es gilt \(\tfrac{\mathrm{d}m}{m\mathrm{d}T}=0\). Damit erhält man
\[
l=\sin\chi\mathord{.}\frac{\mathrm{d}m}{m\mathrm{d}S}
\]

Bezeichnet man die Werte von \(\chi\) in den Punkten \(F\) und \(G\) mit \(V^{0}\) und \(180^{0}+V^{\prime}\) (sodass nach üblichem Sprachgebrauch \(V^{0}\) das Azimut des Großkreisbogens \(FG\) in \(F\) und \(V^{\prime}\) das Azimut des Großkreisbogens

\SourceLeaf{285}%
\(GF\) in \(G\) bezeichnet), und bezeichnet man ebenso die (immer negativen) Werte von \(\tfrac{206265^{\prime\prime}\mathrm{d}m}{2m\mathrm{d}S}\) in denselben Punkten mit \(-k^{0},-k^{\prime}\), so erhält man
\[
\begin{aligned}
206265^{\prime\prime}l^{0}&=-2k^{0}\sin V^{0}\\
206265^{\prime\prime}l^{\prime}&=+2k^{\prime}\sin V^{\prime}
\end{aligned}
\]

Rechnet man die im vorhergehenden Artikel angegebenen Ausdrücke für \(\psi^{0},\psi^{\prime}\) in Sekunden um und lässt die Faktoren \(\BareRoot[6]{\tfrac{m^{0}}{m^{\prime}}},\BareRoot[6]{\tfrac{m^{\prime}}{m^{0}}}\) weg, die hier nur unmerklich von eins abweichen, so erhält man
\[
\begin{aligned}
\psi^{0}&=-\tfrac{1}{3}h(2k^{0}\sin V^{0}-k^{\prime}\sin V^{\prime})\\
\psi^{\prime}&=-\tfrac{1}{3}h(2k^{\prime}\sin V^{\prime}-k^{0}\sin V^{0})
\end{aligned}
\]

Die dieser Abhandlung beigefügte Tafel gibt in der letzten Spalte unter der Überschrift \(k\) die Werte von \(k^{0},k^{\prime}\) für die entsprechenden Werte von \(S\) an, die in der ersten Spalte unter der Überschrift \(Q+q\) zu suchen sind. Da \(k\) stets positiv ist und \(\sin V^{0},\sin V^{\prime}\) immer entgegengesetzte Vorzeichen haben, ist \(\psi^{0}\) negativ und \(\psi^{\prime}\) positiv, wenn \(G\) westlich von \(F\) liegt, und umgekehrt. Bei der Rechnung ist zu beachten, dass \(h\) in diesen Formeln in Teilen des Radius angegeben ist. Der in einem beliebigen Längenmaß angegebene Abstand der Punkte \(F,G\) ist deshalb zuvor durch den im gleichen Maß ausgedrückten Wert von \(A\) zu teilen.

\begingroup\rightskip=0pt plus 1em
Bei unserer konformen Abbildung der Ellipsoidfläche auf die Kugelfläche wird ein Meridian der ersten Fläche wieder durch einen Meridian der zweiten dargestellt. Somit hat jedes Element von \(L\) dieselbe Neigung zum Meridian wie das entsprechende Element von \(M\). Folglich sind die Azimute der geodätischen Linie in ihren beiden Endpunkten \(V^{0}+\psi^{0}\) beziehungsweise \(V^{\prime}+\psi^{\prime}\). Sind umgekehrt diese Azimute gegeben, so erhält man die auf die Kugelfläche reduzierten Azimute, indem man \(-\psi^{0},-\psi^{\prime}\) anbringt. Bei der Berechnung dieser stets fast verschwindenden Reduktionen macht es offensichtlich keinen Unterschied, wenn man in den obigen Formeln anstelle von \(V^{0},V^{\prime}\) die Azimute auf dem Ellipsoid verwendet.\par\endgroup

\Article{14}
Um nach den angegebenen Vorschriften die Reduktionen der Richtungen für die Übertragung vom Ellipsoid auf die Kugel oder umgekehrt berechnen zu

\SourceLeaf{286}%
können, braucht man zwar Näherungswerte für die Längen der Linien, die orientierten Azimute und die Breiten der Endpunkte. Diese lassen sich nur durch eine vorläufige Berechnung der Dreiecke gewinnen. Das fällt aber überhaupt nicht ins Gewicht, da eine vorläufige Rechnung, die schon die Messungen Schritt für Schritt begleitet, ohnehin in vieler Hinsicht ratsam ist. Für die Zentrierung der exzentrisch gemessenen Winkel sowie für die Bestimmung des sphärischen oder sphäroidischen Exzesses der Winkelsumme jedes Dreiecks ist sie sogar notwendig. Für den ersten Zweck reicht bei der Geringfügigkeit jener Reduktionen stets schon eine sehr grobe Näherung aus, während die genaue Zentrierung bei etwas größerer Exzentrizität der Standpunkte bisweilen eine erheblich genauere Näherung erfordern kann. Ich habe die Vorschriften entwickelt, damit man, \textit{wenn} man jene Reduktionen berücksichtigen will, alles für ihre möglichst genaue Berechnung Nötige zur Hand hat oder, wenn man sie \textit{nicht} berücksichtigen will, leicht und genau erkennen kann, wie wenig man dadurch aufgibt. Im gesamten hannoverschen Dreiecksnetz sind die Reduktionen durchweg so außerordentlich gering, dass ihre Berücksichtigung völlig überflüssig erscheint. Über die ganzen zwölf Breitengrade, für die ich die Hilfsmittel beifüge, bleiben sie noch unter den Bruchteilen einer Bogensekunde, auf die man sich bei den meisten Messungen in der Rechnung gewöhnlich beschränkt. Um das besonders deutlich zu machen, füge ich hier noch die Zahlenrechnung für zwei Beispiele bei.

Im hannoverschen Dreiecksnetz treten die größten Reduktionen bei den Richtungen der Seiten des Dreiecks Brocken-Hohehagen-Inselsberg auf. Dieses Dreieck ist zugleich das größte und das vom Normalparallelkreis am weitesten entfernte. Bei allen übrigen Dreiecksseiten überschreiten die Reduktionen nirgends zwei Tausendstel einer Sekunde, und die meisten erreichen nicht einmal den Wert \(0^{\prime\prime}001\).

\Needspace{7\baselineskip}
Für diese Punkte gilt
\begin{center}
\begin{tabular}{l|c|c|r}
&\multicolumn{2}{c|}{Breite}&\\
&auf dem Ellipsoid&auf der Kugel&\(k\)\\\hline
Brocken&\(51^{0}\quad48^{\prime}\quad2^{\prime\prime}\)&\(51^{0}\quad46^{\prime}\quad3^{\prime\prime}\)&\(0^{\prime\prime}164\)\\
Hohehagen&\(51\quad28\quad31\)&\(51\quad26\quad35\)&\(0{,}303\)\\
Inselsberg&\(50\quad51\quad9\)&\(50\quad49\quad16\)&\(0{,}687\)
\end{tabular}
\end{center}

\SourceLeaf{287}
\hspace*{\parindent}Die Logarithmen der Dreiecksseiten in Toisen sind
\begin{center}
\begin{tabular}{lr}
Hohehagen-Inselsberg&\(4{,}6393865\)\\
Inselsberg-Brocken&\(4{,}7353929\)\\
Brocken-Hohehagen&\(4{,}5502669\)
\end{tabular}
\end{center}
\hspace*{\parindent}Die Azimute sind
\begin{center}
\begin{tabular}{lrrr}
&\multicolumn{3}{c}{Standpunkt Brocken}\\
Inselsberg&\(5^{0}\)&\(42^{\prime}\)&\(22^{\prime\prime}\)\\
Hohehagen&58&49&8\\
&\multicolumn{3}{c}{Standpunkt Hohehagen}\\
Brocken&238&9&2\\
Inselsberg&324&23&1\\
&\multicolumn{3}{c}{Standpunkt Inselsberg}\\
Hohehagen&144&55&51\\
Brocken&185&35&21
\end{tabular}
\end{center}
\hspace*{\parindent}Dabei braucht man zwischen den Werten auf dem Sphäroid und denen auf der Kugel nicht zu unterscheiden. Bei den Logarithmen der Abstände zeigt sich erst in der achten oder neunten Dezimalstelle ein Unterschied, bei den Azimuten erst in den Tausendsteln einer Sekunde. Für unseren Zweck sind Logarithmen mit vier Dezimalstellen und Azimute in Minuten bereits genauer als nötig. Die Rechnung nach den obigen Formeln ergibt damit die folgenden Reduktionen. Sie sind mit ihren Vorzeichen zu den Azimuten auf dem Sphäroid zu addieren, um die Azimute auf der Kugel zu erhalten.
\begin{center}
\begin{tabular}{lr}
Brocken-Inselsberg&\(+0^{\prime\prime}00055\)\\
Brocken-Hohehagen&\(+0{,}00196\)\\
Hohehagen-Brocken&\(-0{,}00238\)\\
Hohehagen-Inselsberg&\(-0{,}00332\)\\
Inselsberg-Hohehagen&\(+0{,}00428\)\\
Inselsberg-Brocken&\(-0{,}00083\)
\end{tabular}
\end{center}
\Needspace{9\baselineskip}
\hspace*{\parindent}Damit ergeben sich für die Reduktion der Winkel des Dreiecks auf dem Sphäroid (zwischen den geodätischen Linien) auf die Winkel des Kugeldreiecks (zwischen Großkreisbögen) die folgenden Änderungen

\SourceLeaf{288}%
\begin{center}
\begin{tabular}{lr}
Brocken&\(+0^{\prime\prime}00141\)\\
Hohehagen&\(-0{,}00094\)\\
Inselsberg&\(-0{,}00511\)
\end{tabular}
\end{center}
\hspace*{\parindent}Ein zweites Beispiel entnehme ich der trigonometrischen Vermessung der Schweiz\footnote{Ergebnisse der trigonometrischen Vermessungen in der Schweiz, herausgegeben von J. \textsc{Eschmann}. Zurich 1840. S. 79. 99. 189. 190. 196.}. Dort liegt das größte Hauptdreieck zwischen den Punkten Chasseral, Suchet und Berra genau an der Grenze des Bereichs unserer Hilfstafel. Für diese Punkte gilt
\begin{center}
\begin{tabular}{l|c|c|r}
&\multicolumn{2}{c|}{Breite.}&\\
&auf dem Ellipsoid&auf der Kugel&\(k\)\\\hline
Chasseral&\(47^{0}\quad8^{\prime}\quad1^{\prime\prime}\)&\(47^{0}\quad6^{\prime}\quad33^{\prime\prime}\)&\(6^{\prime\prime}137\)\\
Suchet&\(46\quad46\quad23\)&\(46\quad44\quad57\)&\(6{,}948\)\\
Berra&\(46\quad40\quad36\)&\(46\quad39\quad11\)&\(7{,}173\)
\end{tabular}
\end{center}
Die Logarithmen der Dreiecksseiten in Metern sind
\begin{center}
\begin{tabular}{lr}
Suchet-Berra&\(4{,}7474503\)\\
Berra-Chasseral&\(4{,}7133766\)\\
Chasseral-Suchet&\(4{,}7808768\)
\end{tabular}
\end{center}
Die Azimute
\begin{center}
\begin{tabular}{lrrr}
&\multicolumn{3}{c}{Standpunkt Chasseral}\\
Suchet&\(48^{0}\)&\(36^{\prime}\)&\(41^{\prime\prime}\)\\
Berra&349&21&54\\
&\multicolumn{3}{c}{Standpunkt Suchet}\\
Chasseral&228&10&40\\
Berra&280&47&19\\
&\multicolumn{3}{c}{Standpunkt Berra}\\
Suchet&101&18&40\\
Chasseral&169&27&22
\end{tabular}
\end{center}
\Needspace{12\baselineskip}
\hspace*{\parindent}Daraus ergeben sich die Reduktionen der sphäroidischen Azimute auf die Kugelazimute

\SourceLeaf{289}%
\begin{center}
\begin{tabular}{lr}
Chasseral-Suchet&\(+0^{\prime\prime}04536\)\\
Chasseral-Berra&\(-0{,}00966\)\\
Suchet-Chasseral&\(+0{,}06221\)\\
Suchet-Berra&\(+0{,}01014\)\\
Berra-Suchet&\(-0{,}04717\)\\
Berra-Chasseral&\(-0{,}06039\)
\end{tabular}
\end{center}
also auch hier ohne Einfluss auf die Rechnung, die in dem angeführten Werk auf Zehntelsekunden geführt wird.
\Article{15}
Die angegebenen Vorschriften lösen die in den Artikeln 12 und 13 behandelte Aufgabe mit einer Genauigkeit, die für die Anwendung mehr als ausreicht. Dennoch lohnt es sich, die Genauigkeit in einem besonderen Fall um eine weitere Ordnung zu steigern. Für den gleichmäßigen Abschluss einer Untersuchung, die später mitgeteilt werden soll, ist das sogar notwendig. In diesem besonderen Fall muss die Linie \(N\) den Normalparallelkreis in einem zwischen \(F\) und \(G\) gelegenen Punkt \(H\) treffen. Dann ist es günstiger, den Ursprung von \(x\) von \(F\), wo er oben lag, nach \(H\) zu verlegen. Entwickelt man \(l\) und \(m\) in Reihen nach aufsteigenden Potenzen von \(x\), so fallen dadurch in der ersten Reihe das erste und zweite Glied und in der zweiten Reihe das zweite und dritte Glied weg. Die Reihen haben also die folgende Form
\[
\begin{aligned}
l&=\lambda xx+\lambda^{\prime}x^3+\text{usw.}\\
m&=1+\mu x^3+\mu^{\prime}x^4+\text{usw.}
\end{aligned}
\]
\indent Für unseren Zweck ist von den Koeffizienten in diesen Reihen nur \(\lambda\) erforderlich. Der folgende Ausdruck dafür lässt sich leicht aus der in Artikel 9 für \(\log m\) angegebenen Formel und den Entwicklungen aus Artikel 13 herleiten
\[
\lambda=-\frac{2ee\cos P\sin P\sin\chi\cos\chi^2}{\cos\varphi\cos\theta}
\]
Dabei behalten \(e,P,\varphi,\theta\) die oben erläuterten Bedeutungen. Für \(\chi\) ist das im Punkt \(H\) geltende Azimut des Bogens \(N\) einzusetzen.

Verwendet man die obigen Reihen bei der Integration der Gleichungen

\SourceLeaf{290}%
\[
\begin{aligned}
\mathrm{d}\mathord{.}\frac{\operatorname{tang}\psi}{m}&=-\frac{l\mathrm{d}x}{m}\\
\mathrm{d}u&=\operatorname{tang}\psi\mathord{.}\mathrm{d}x
\end{aligned}
\]
so ergibt sich
\[
\begin{aligned}
\operatorname{tang}\psi&=\mathfrak{A}(1+\mu x^3+\mu^{\prime}x^4+\text{usw.})-\tfrac{1}{3}\lambda x^3-\tfrac{1}{4}\lambda^{\prime}x^4-\text{usw.}\\
u&=\mathfrak{B}+\mathfrak{A}(x+\tfrac{1}{4}\mu x^4+\tfrac{1}{5}\mu^{\prime}x^5+\text{usw.})-\tfrac{1}{12}\lambda x^4-\tfrac{1}{20}\lambda^{\prime}x^5-\text{usw.}
\end{aligned}
\]
\indent Die durch die Integration eingeführten Konstanten \(\mathfrak{A},\mathfrak{B}\) lassen sich aus der Bedingung bestimmen, dass \(u=0\) für die beiden Werte von \(x\) sein muss, die den Punkten \(F,G\) entsprechen. Es seien dies \(x=-\tfrac{1}{2}(h-\delta)\) und \(x=+\tfrac{1}{2}(h+\delta)\). Dabei bezeichnet \(\delta\) den Wert von \(2x\) in der Mitte zwischen \(F\) und \(G\) und ist im Allgemeinen eine Größe derselben Ordnung wie \(h\), oder höherer Ordnung, wenn \(H\) sehr nahe an dieser Mitte liegt. Daraus lässt sich leicht der folgende, bis einschließlich zur Ordnung \(h^3\) genaue Ausdruck für \(\mathfrak{A}\) herleiten
\[
\mathfrak{A}=\frac{\lambda((h+\delta)^4-(h-\delta)^4)}{192h}=\tfrac{1}{24}\lambda\delta(hh+\delta\delta)
\]
\indent Man setzt diesen Ausdruck in die Reihe für \(\operatorname{tang}\psi\) ein. Gibt man dann der Veränderlichen \(x\) die bestimmten Werte \(-\tfrac{1}{2}(h-\delta),+\tfrac{1}{2}(h+\delta)\), so ergibt sich, ebenfalls bis zur dritten Ordnung genau,
\[
\begin{aligned}
\operatorname{tang}\psi^{0}&=\tfrac{1}{24}\lambda h(hh-2h\delta+3\delta\delta)\\
\operatorname{tang}\psi^{\prime}&=-\tfrac{1}{24}\lambda h(hh-2h\delta+3\delta\delta)
\end{aligned}
\]
\indent Im besonderen Fall der später auszuarbeitenden Untersuchung kommt zu der oben genannten Bedingung noch hinzu, dass der Normalparallelkreis genau in der Mitte zwischen den beiden Parallelkreisen liegt, auf denen sich die Punkte \(F,G\) befinden. Daher sind schon die gekürzten Ausdrücke
\[
\begin{aligned}
\operatorname{tang}\psi^{0}&=\tfrac{1}{24}\lambda h^3\\
\operatorname{tang}\psi^{\prime}&=-\tfrac{1}{24}\lambda h^3
\end{aligned}
\]
bis zur dritten Ordnung genau, wie sich leicht auf folgende Weise zeigen lässt. Bezeichnet man die Breite von \(F\) mit \(Q+q\) und die von \(G\) mit \(Q-q\), so ergeben sich aus den sphärischen Dreiecken (\(F,H\), Pol) und (\(G,H\), Pol) die Gleichungen

\SourceLeaf{291}%
\[
\begin{aligned}
\sin(Q+q)&=\sin Q\cos\tfrac{1}{2}(h-\delta)+\cos Q\sin\tfrac{1}{2}(h-\delta)\cos\chi\\
\sin(Q-q)&=\sin Q\cos\tfrac{1}{2}(h+\delta)-\cos Q\sin\tfrac{1}{2}(h+\delta)\cos\chi
\end{aligned}
\]
und ihre Summe, geteilt durch \(2\cos Q\), ergibt
\[
\operatorname{tang}Q\mathord{.}(\cos q-\cos\tfrac{1}{2}h\mathord{.}\cos\tfrac{1}{2}\delta)=-\cos\tfrac{1}{2}h\sin\tfrac{1}{2}\delta\cos\chi
\]
\indent Da nun \(\cos q-\cos\tfrac{1}{2}h\mathord{.}\cos\tfrac{1}{2}\delta\) offenbar eine Größe zweiter Ordnung ist, sind auch \(\sin\tfrac{1}{2}\delta\cos\chi\) und \(\delta\cos\chi\) von dieser Ordnung. Da \(\lambda\) den Faktor \(\cos\chi^2\) enthält, ist folglich \(\lambda hh\delta\) von vierter und \(\lambda h\delta\delta\) von fünfter Ordnung. Damit ist es gerechtfertigt, diese Glieder wegzulassen.

Unter der angegebenen Voraussetzung ist das Endergebnis dieser Entwicklung somit in den folgenden Formeln enthalten. Darin stehen anstelle der Tangenten von \(\psi^{0},\psi^{\prime}\) die Bögen selbst
\[
\begin{aligned}
\psi^{0}&=-\frac{ee\cos P\sin P\sin\chi\cos\chi^2h^3}{12\cos\varphi\cos\theta}\\
\psi^{\prime}&=+\frac{ee\cos P\sin P\sin\chi\cos\chi^2h^3}{12\cos\varphi\cos\theta}
\end{aligned}
\]
\Article{16}
Die Berechnung des Dreiecksnetzes auf der Kugel gliedert sich in drei Hauptteile:
\begin{list}{}{\setlength{\leftmargin}{1.8em}\setlength{\labelwidth}{1.4em}\setlength{\labelsep}{.4em}\setlength{\itemsep}{0pt}}
\item[1)] die Ausgleichung der Winkel nach allen Bedingungsgleichungen, die sich aus der Beschaffenheit des Netzes ergeben.
\item[2)] die Berechnung sämtlicher Dreiecksseiten.
\item[3)] \begingroup\rightskip=0pt plus 1em
die Bestimmung der Längen und Breiten der Dreieckspunkte zusammen mit der Orientierung der Dreiecksseiten, die von jedem dieser Punkte ausgehen.\par\endgroup
\end{list}
\hspace*{\parindent}Die Längen und Breiten auf der Kugel werden dann in die wahren Längen und Breiten auf dem Sphäroid umgerechnet. Die Längen werden durch den konstanten Divisor \(\alpha\) geteilt. Für die Breiten verwendet man die hier beigefügte Hilfstafel oder eine andere, eigens auf ähnliche Weise erstellte Tafel, wenn es einen Grund gibt, einen anderen Normalparallelkreis zu wählen.

Die beiden ersten, auf bekannten Grundlagen beruhenden Arbeiten übergehe ich und füge hier noch einiges zur dritten hinzu. Diese läuft auf die Lösung der folgenden Aufgabe hinaus\footnote{Da diese Aufgabe hier für sich betrachtet wird, können einige Buchstaben hier ohne Nachteil in einer anderen Bedeutung als oben verwendet werden.}: Aus der in Bogenteilen ausgedrückten

\SourceLeaf{292}%
Länge einer Dreiecksseite \(r\), ihrem Azimut \(T\) am Anfangspunkt und dessen Breite \(S\) sind das Azimut \(T^{\prime}\pm180^{0}\) der Seite am anderen Endpunkt, dessen Breite \(S^{\prime}\) und der Längenunterschied \(\lambda\) der beiden Punkte abzuleiten. Dabei geht es lediglich um die Auflösung eines sphärischen Dreiecks. Die Aufgabe verdient hier nur deshalb einen Platz, weil die üblichen Formeln etwas umgeformt werden müssen, wenn man nach der Bemerkung in Artikel 10 für die Ergebnisse dieselbe Genauigkeit erreichen will, mit der \(r\) gegeben ist, ohne Logarithmen mit mehr Stellen heranzuziehen. Damit man je nach Bedarf zwischen den verschiedenen Lösungsarten wählen kann, gebe ich zuerst diejenigen an, die auf den bekannten elementaren Formeln der sphärischen Trigonometrie beruhen.

Erste Methode
\[
\begin{aligned}
\operatorname{tang}s&=\cos T\operatorname{tang}r\\
\operatorname{tang}\lambda&=\frac{\operatorname{tang}T\sin s}{\cos(S-s)}\\
\operatorname{tang}S^{\prime}&=\cos\lambda\operatorname{tang}(S-s)\\
\sin T^{\prime}&=\frac{\sin T\cos S}{\cos S^{\prime}}
\end{aligned}
\]
\indent Zweite Methode
\[
\begin{aligned}
\operatorname{tang}R&=\frac{\operatorname{tang}S}{\cos T}\\
\operatorname{tang}T^{\prime}&=\frac{\operatorname{tang}T\cos R}{\cos(R-r)}\\
\operatorname{tang}S^{\prime}&=\cos T^{\prime}\operatorname{tang}(R-r)\\
\sin\lambda&=\frac{\sin r\sin T}{\cos S^{\prime}}=\frac{\sin r\sin T^{\prime}}{\cos S}
\end{aligned}
\]
\indent Dritte Methode
\[
\begin{aligned}
\sin(45^{0}+\tfrac{1}{2}S^{\prime})\sin\tfrac{1}{2}(T^{\prime}+\lambda)&=\sin(45^{0}+\tfrac{1}{2}(S+r))\sin\tfrac{1}{2}T\\
\sin(45^{0}+\tfrac{1}{2}S^{\prime})\cos\tfrac{1}{2}(T^{\prime}+\lambda)&=\sin(45^{0}+\tfrac{1}{2}(S-r))\cos\tfrac{1}{2}T\\
\cos(45^{0}+\tfrac{1}{2}S^{\prime})\sin\tfrac{1}{2}(T^{\prime}-\lambda)&=\cos(45^{0}+\tfrac{1}{2}(S+r))\sin\tfrac{1}{2}T\\
\cos(45^{0}+\tfrac{1}{2}S^{\prime})\cos\tfrac{1}{2}(T^{\prime}-\lambda)&=\cos(45^{0}+\tfrac{1}{2}(S-r))\cos\tfrac{1}{2}T
\end{aligned}
\]
\indent Was die Kürze der Rechnung angeht, hat die dritte Methode einen gewissen Vorteil gegenüber den beiden anderen, während diese im Allgemeinen etwas genauere Ergebnisse liefern können, insbesondere für \(\lambda\), das sich damit stets mit völlig ausreichender Genauigkeit bestimmen lässt. Dagegen wird \(T^{\prime}\) durch die erste Methode vergleichsweise ungenau bestimmt, wenn es nahe an einem rechten Winkel liegt. Verlangt man aber alle drei Ergebnisse mit gleichmäßiger und aus der Sicht von Artikel 10 ausreichender Genauigkeit,

\SourceLeaf{293}%
so ist die folgende Umformung für eine direkte, strenge Lösung am günstigsten. Die beiden ersten Formeln bleiben dabei dieselben wie in der ersten Methode.

Vierte Methode
\[
\begin{aligned}
\operatorname{tang}s&=\cos T\operatorname{tang}r\\
\operatorname{tang}\lambda&=\frac{\operatorname{tang}T\sin s}{\cos(S-s)}\\
\operatorname{tang}t&=\sin T\sin r\operatorname{tang}(S-s)\\
\sin\tau&=\sin T\operatorname{tang}\tfrac{1}{2}r\sin s\\
\sin\sigma&=\operatorname{tang}t\operatorname{tang}\tfrac{1}{2}\lambda\cos(S-s)\\
S^{\prime}&=S-s-\sigma\\
T^{\prime}&=T-t-\tau
\end{aligned}
\]
\indent Diese vierte Methode lässt an Genauigkeit nichts zu wünschen übrig. Bei der unmittelbaren Rechnung in dieser Form muss man jedoch etwas mühsam interpolieren, um die kleinen Bögen aus den Logarithmen der Tangenten oder Sinus zu bestimmen. Diesen Nachteil kann man leicht umgehen, indem man die trigonometrischen Funktionen in Reihen entwickelt. Damit kann man die Rechnungen ohne Genauigkeitsverlust mit den Logarithmen der Zahlen durchführen. Es genügt, hier nur die wichtigsten Schritte dieser Umformung anzugeben.

Es sei
\[
\begin{aligned}
r\cos T&=s^{0}\\
r\sin T&=v
\end{aligned}
\]
Bezeichnet man dann zur Abkürzung die Größe eines Bogens von einer Sekunde in Teilen des Radius oder den Bruch \(\tfrac{\pi}{648000}\) mit \(\rho\) und betrachtet \(r\) als Größe erster Ordnung, so gilt bis zu Größen fünfter Ordnung ausschließlich
\[
s=s^{0}(1+\tfrac{1}{3}\rho\rho rr-\tfrac{1}{3}\rho\rho s^{0}s^{0})=s^{0}(1+\tfrac{1}{3}\rho\rho vv)
\]
Setzt man dann außerdem
\[
\begin{aligned}
v\operatorname{tang}(S-s)&=t^{0}\\
\frac{v}{\cos(S-s)}&=\lambda^{0}
\end{aligned}
\]
so erhält man

\SourceLeaf{294}%
\[
\begin{aligned}
t&=t^{0}(1-\tfrac{1}{6}\rho\rho rr-\tfrac{1}{3}\rho\rho t^{0}t^{0})\\
\lambda&=\lambda^{0}(1-\tfrac{1}{6}\rho\rho s^{0}s^{0}-\tfrac{1}{3}\rho\rho t^{0}t^{0})\\
\sigma&=\tfrac{1}{2}\rho vt^{0}(1-\tfrac{1}{12}\rho\rho rr-\tfrac{1}{4}\rho\rho s^{0}s^{0}-\tfrac{1}{4}\rho\rho t^{0}t^{0})\\
\tau&=\tfrac{1}{2}\rho vs^{0}(1+\tfrac{5}{12}\rho\rho rr-\tfrac{1}{2}\rho\rho s^{0}s^{0})
\end{aligned}
\]
für \(t\) und \(\lambda\) bis zur fünften, für \(\sigma\) und \(\tau\) bis zur sechsten Ordnung, jeweils ausschließlich. Noch bequemer und ebenso genau ist es, gleich die Logarithmen zu verwenden. Bezeichnet man zur Abkürzung das Produkt der Größe \(\tfrac{1}{12}\rho\rho\) und des Moduls der Logarithmen nach Briggs mit \(\mu\), so erhalten die Formeln folgende Gestalt:
\[
\begin{aligned}
\log s&=\log s^{0}+4\mu rr-4\mu s^{0}s^{0}\\
\log t&=\log t^{0}-2\mu rr-4\mu t^{0}t^{0}\\
\log\lambda&=\log\lambda^{0}-2\mu s^{0}s^{0}-4\mu t^{0}t^{0}\\
\log\sigma&=\log\tfrac{1}{2}\rho vt^{0}-\mu rr-3\mu s^{0}s^{0}-3\mu t^{0}t^{0}\\
\log\tau&=\log\tfrac{1}{2}\rho vs^{0}+5\mu rr-6\mu s^{0}s^{0}
\end{aligned}
\]
\indent Diese fünf Formeln bilden zusammen mit den vorangegangenen für \(s^{0},t^{0},\lambda^{0}\) eine fünfte Lösungsart. Ihr Kennzeichen ist, dass Näherungswerte für \(s,t,\lambda,\sigma,\tau\) durch kleine, sehr leicht zu berechnende Korrekturen an den Logarithmen zu genauen Werten werden. Die dabei verwendeten konstanten Logarithmen sind
\[
\begin{aligned}
\log\rho&=4{,}6855748668&&(-10)\\
\log\tfrac{1}{2}\rho&=4{,}3845448712&&(-10)\\
\log\mu&=7{,}9297527989&&(-20)
\end{aligned}
\]
oder, wenn die Korrekturen unmittelbar in Einheiten der siebten Dezimalstelle erscheinen sollen,
\[
\log\mu=4{,}9297527989\qquad(-10)
\]
Von diesen Logarithmen werden hier jedoch nur die ersten Ziffern verwendet.
\Article{17}
Die Beziehungen zwischen den Größen \(r,S,S^{\prime},T,T^{\prime},\lambda\) lassen sich aber viel einfacher ausdrücken, wenn man vom Mittel der beiden Breiten

\SourceLeaf{295}%
und vom Mittel der beiden Azimute ausgeht. Schreiben wir
\[
\tfrac{1}{2}(S+S^{\prime})=B,\quad\tfrac{1}{2}(T+T^{\prime})=A,\quad S-S^{\prime}=b,\quad T-T^{\prime}=a
\]
so erhalten wir zunächst die Formeln
\[
\begin{aligned}
\sin\tfrac{1}{2}r\sin A&=\sin\tfrac{1}{2}\lambda\cos B\\
\sin\tfrac{1}{2}r\cos A&=\cos\tfrac{1}{2}\lambda\sin\tfrac{1}{2}b\\
\cos\tfrac{1}{2}r\sin\tfrac{1}{2}a&=\sin\tfrac{1}{2}\lambda\sin B\\
\cos\tfrac{1}{2}r\cos\tfrac{1}{2}a&=\cos\tfrac{1}{2}\lambda\cos\tfrac{1}{2}b
\end{aligned}
\]
Betrachtet man also \(A,B,r\) als gegeben, so bestimmt man \(a\) und \(\lambda\) aus den Formeln
\[
\begin{aligned}
\sin A\operatorname{tang}B\operatorname{tang}\tfrac{1}{2}r&=\sin\tfrac{1}{2}a\\
\frac{\sin A\sin\tfrac{1}{2}r}{\cos B}&=\sin\tfrac{1}{2}\lambda
\end{aligned}
\]
und anschließend \(b\) aus
\[
\frac{\cos A\operatorname{tang}\tfrac{1}{2}r}{\cos\tfrac{1}{2}a}=\operatorname{tang}\tfrac{1}{2}b
\]
oder aus
\[
\frac{\cos A\sin\tfrac{1}{2}r}{\cos\tfrac{1}{2}\lambda}=\sin\tfrac{1}{2}b
\]
Da \(r,a,\lambda,b\) klein sind, wird man jedoch lieber die folgenden Formeln verwenden. Sie sind viel bequemer und bis zur fünften Ordnung ausschließlich genau:
\[
\begin{aligned}
a^{0}&=r\sin A\operatorname{tang}B\\
\lambda^{0}&=\frac{r\sin A}{\cos B}\\
b^{0}&=r\cos A\\
\log a&=\log a^{0}+\mu rr+\tfrac{1}{2}\mu a^{0}a^{0}\\
\log\lambda&=\log\lambda^{0}-\tfrac{1}{2}\mu rr+\tfrac{1}{2}\mu\lambda^{0}\lambda^{0}\\
\log b&=\log b^{0}+\tfrac{1}{2}\mu a^{0}a^{0}+\mu\lambda^{0}\lambda^{0}
\end{aligned}
\]
Wie man sieht, ist die dritte Korrektur gleich der Summe aus der ersten und dem Doppelten der zweiten.

Für unsere Aufgabe liefern diese Formeln zwar keine direkte Lösung, doch kann man sie zur Kontrolle oder als knappe, übersichtliche Zusammenfassung der direkten Lösung verwenden. Wer aber etwas Übung im numerischen Rechnen hat, kann sie auch leicht für eine indirekte Lösung nutzen und wird dieser wegen ihrer Bequemlichkeit und Genauigkeit vor allen anderen Lösungen den Vorzug geben, besonders wenn für andere Zwecke schon eine grobe Näherung vorliegt.
\par\medskip\centerline{\rule{.25\textwidth}{.3pt}}

\clearpage
\SourceLeaf{296}
\pdfbookmark[0]{Tafeln.}{de-geodaesie1-tafeln}\hypertarget{de-geodaesie1-tafeln}{}\zlabel{de-geodaesie1-tafeln}
\thispagestyle{empty}
\vspace*{.32\textheight}
\begin{center}\Large TAFELN.\end{center}
\clearpage

\clearpage
\SourceLeaf{298}
\begingroup
\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{3pt}
\GaussNewcommand{\arraystretch}{1.08}
\begin{center}

\end{center}
\endgroup

\clearpage
\SourceLeaf{306}
\thispagestyle{empty}
\pdfbookmark[0]{Untersuchungen über Themen der höheren Geodäsie. Zweite Abhandlung}{de-geodaesie2}\hypertarget{de-geodaesie2}{}\zlabel{de-geodaesie2}
\vspace*{.3in}
\begin{center}
{\large UNTERSUCHUNGEN}\par\bigskip
ÜBER\par\bigskip
{\Large THEMEN DER HÖHEREN GEODÄSIE}\par\vspace{25pt}
ZWEITE ABHANDLUNG\par\vspace{35pt}
VON\par\vspace{35pt}
{\large CARL FRIEDRICH GAUSS}\par\vspace{35pt}
{\small DER KÖNIGLICHEN GESELLSCHAFT AM I. SEPTEMBER MDCCCXLVI VORGELEGT.}
\end{center}
\vfill
\begin{center}
\rule{.8\linewidth}{.3pt}\par\smallskip
Abhandlungen der Königl. Gesellschaft der Wissenschaften zu Göttingen. Band III.\par
Göttingen 1847.\par\smallskip
\rule{.8\linewidth}{.3pt}
\end{center}
\par\bigskip\begingroup\fontsize{9}{11}\selectfont\raggedright\noindent Die vollständige zweite Abhandlung zur höheren Geodäsie ist aus \textit{Werke}, Band IV, in modernes Deutsch übertragen. Der Titel, die Einleitung und die Artikel 18--35 des \href{https://doi.org/10.3931/e-rara-2861}{Separatdrucks von 1847 der ETH-Bibliothek} wurden im OCR-Text verglichen.\par\endgroup
\clearpage

\SourceLeaf{308}
\fancyhead[L]{\small UNTERSUCHUNGEN ÜBER THEMEN DER HÖHEREN GEODÄSIE}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{de-geodaesie2-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\begin{center}
UNTERSUCHUNGEN\par\bigskip
ÜBER\par\bigskip
{\large THEMEN DER HÖHEREN GEODÄSIE.}\par\medskip
\rule{.65in}{.3pt}
\end{center}
\noindent\hspace*{\parindent}Zu den Hauptaufgaben der höheren Geodäsie gehört es, aus der Länge einer Dreiecksseite auf der Erdoberfläche, dem Azimut an einem ihrer Endpunkte und der geografischen Breite dieses Endpunkts das Azimut am anderen Endpunkt, dessen Breite und den Längenunterschied beider Punkte abzuleiten. Für die Kugeloberfläche ist der Zusammenhang zwischen diesen sechs Größen am Schluss der ersten Abhandlung in der einfachsten und für die genaueste Rechnung geeigneten Form angegeben. Diese Form lässt sich auch leicht zur bequemen Lösung der Aufgabe selbst verwenden. Daraus ergibt sich der Wunsch nach einer entsprechenden Lösungsart, die unmittelbar für die Ellipsoidoberfläche gilt. Eine solche zu entwickeln ist das Ziel der vorliegenden Abhandlung. Zuvor soll jedoch die Lösung für die Kugeloberfläche noch deutlicher dargestellt werden. Um Verweise zu erleichtern, setze ich die Nummerierung der Artikel aus der ersten Abhandlung fort.

\Article{18}
Um den Grad der Genauigkeit der Formeln aus Artikel 17 besser beurteilen zu können, muss man noch die Glieder der nächsthöheren Ordnung entwickeln. Es lohnt sich jedoch,

\SourceLeaf{309}%
das Verfahren anzugeben, mit dem sich diese Entwicklung beliebig weit fortführen lässt.

Ich erlaube mir einige Änderungen an den dort verwendeten Bezeichnungen, teils um den Druck zu erleichtern, teils um die Bezeichnungen in den einzelnen Teilen der vorliegenden Abhandlung etwas symmetrischer zu gestalten. Zunächst bedeuten hier
\begin{list}{}{\setlength{\leftmargin}{1.4em}\setlength{\itemindent}{-1.4em}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}}
\item \(r\) den Abstand der beiden Punkte voneinander, wobei der Radius der Kugel als Einheit dient.
\item \(B+\frac12b\) und \(B-\frac12b\) die Breiten am ersten und zweiten Endpunkt von \(r\).
\item \(T+\frac12t\) und \(T-\frac12t\pm180^{0}\) die Azimute des zweiten Endpunkts vom ersten aus beziehungsweise des ersten Endpunkts vom zweiten aus.
\item \(l\) den Längenunterschied.
\end{list}
\noindent Es wird angenommen, dass das Azimut von Süden nach Westen gezählt wird und \(l\) positiv ist, wenn der zweite Punkt weiter westlich liegt als der erste.

Ferner setzen wir
\[
\begin{aligned}
\beta&=r\cos T\\
\tau&=r\sin T\mathord{.}\operatorname{tang}B\\
\lambda&=\frac{r\sin T}{\cos B}
\end{aligned}
\]
Diese Größen entsprechen dem, was in Artikel 17 mit \(b^{0},a^{0},\lambda^{0}\) bezeichnet wurde, nämlich den bis zur dritten Ordnung ausschließlich genauen Werten von \(b,t,l\). Zwischen ihnen gilt die Gleichung
\[
rr+\tau\tau=\beta\beta+\lambda\lambda
\]
Die Ordnungen sind hier stets so zu verstehen, dass \(r\) als Größe erster Ordnung betrachtet wird.

\indent Zur Abkürzung schreiben wir außerdem
\[
\begin{aligned}
\frac{2\operatorname{tang}\frac12r}{r}&=m\\
\frac{2\sin\frac12r}{r}&=n
\end{aligned}
\]
Zur beabsichtigten Entwicklung gelangt man am leichtesten, indem man die Gleichung
\[
x=\sin y
\]

\SourceLeaf{310}%
in die Reihe
\[
\log y=\log x+\tfrac16xx+\tfrac{11}{180}x^4+\tfrac{191}{5670}x^6+\tfrac{2497}{113400}x^8+\text{usw.}
\]
umformt. Diese Reihe lässt sich leicht aus der bekannten Reihe
\[
y=x(1+\tfrac16xx+\tfrac3{40}x^4+\tfrac5{112}x^6+\tfrac{35}{1152}x^8+\text{usw.})
\]
ableiten. Wendet man diese Reihe zunächst auf die Gleichung
\[
\operatorname{tang}B\mathord{.}\sin T\mathord{.}\operatorname{tang}\tfrac12r=\sin\tfrac12t
\]
oder
\[
\tfrac12m\tau=\sin\tfrac12t
\]
an und setzt \(x=\frac12m\tau\) und \(y=\frac12t\), so ergibt sich (I)
\[
\begin{aligned}
\log t={}&\log\tau+\log m+\tfrac1{24}mm\tau\tau+\tfrac{11}{2880}m^4\tau^4\\
&+\tfrac{191}{362880}m^6\tau^6+\tfrac{2497}{29030400}m^8\tau^8+\text{usw.}
\end{aligned}
\]

\indent Ebenso ergibt sich aus der Anwendung auf die Gleichung
\[
\frac{\sin T\sin\frac12r}{\cos B}=\sin\tfrac12l
\]
oder
\[
\tfrac12n\lambda=\sin\tfrac12l
\]
die Reihe (II)
\[
\begin{aligned}
\log l={}&\log\lambda+\log n+\tfrac1{24}nn\lambda\lambda+\tfrac{11}{2880}n^4\lambda^4\\
&+\tfrac{191}{362880}n^6\lambda^6+\tfrac{2497}{29030400}n^8\lambda^8+\text{usw.}
\end{aligned}
\]

\indent Die dritte Anwendung erfolgt auf die Gleichung
\[
\frac{\cos B\operatorname{tang}\frac12l}{\operatorname{tang}T}=\sin\tfrac12b
\]
nachdem sie mit den Substitutionen
\[
\begin{aligned}
\operatorname{tang}\tfrac12l&=\frac{n\lambda}{2\BareRoot{(1-\frac14nn\lambda\lambda)}}\\
\frac{\cos B}{\operatorname{tang}T}&=\frac\beta\lambda
\end{aligned}
\]
in die folgende Form gebracht worden ist
\[
\frac{n\beta}{2\BareRoot{(1-\frac14nn\lambda\lambda)}}=\sin\tfrac12b
\]
Dann ergibt sich (III)

\SourceLeaf{311}
\[
\begin{aligned}
\log b={}&\log\beta+\log n+\tfrac18nn\lambda\lambda+\tfrac1{64}n^4\lambda^4+\tfrac1{384}n^6\lambda^6+\tfrac1{2048}n^8\lambda^8+\text{usw.}\\
&+\tfrac1{24}\beta\beta(nn+\tfrac14n^4\lambda\lambda+\tfrac1{16}n^6\lambda^4+\tfrac1{64}n^8\lambda^6+\text{usw.})\\
&+\tfrac{11}{2880}\beta^4(n^4+\tfrac12n^6\lambda\lambda+\tfrac3{16}n^8\lambda^4+\text{usw.})\\
&+\tfrac{191}{362880}\beta^6(n^6+\tfrac34n^8\lambda\lambda+\text{usw.})\\
&+\tfrac{2497}{29030400}\beta^8(n^8+\text{usw.})\\
&+\text{usw.}
\end{aligned}
\]
oder, indem man die Glieder gleicher Ordnung zusammenfasst,
\[
\begin{aligned}
\log b={}&\log\beta+\log n\\
&+\tfrac1{24}nn(\beta\beta+3\lambda\lambda)\\
&+\tfrac1{2880}n^4(11\beta^4+30\beta\beta\lambda\lambda+45\lambda^4)\\
&+\tfrac1{362880}n^6(191\beta^6+693\beta^4\lambda\lambda+945\beta\beta\lambda^4+945\lambda^6)\\
&+\tfrac1{29030400}n^8(2497\beta^8+11460\beta^6\lambda\lambda+20790\beta^4\lambda^4\\
&\qquad\qquad+18900\beta\beta\lambda^6+14175\lambda^8)\\
&+\text{usw.}
\end{aligned}
\]

\indent Um die Gleichungen I, II und III vollständig zu entwickeln, setzt man in ihnen noch ein
\[
\begin{aligned}
\log m&=\tfrac1{12}rr+\tfrac7{1440}r^4+\tfrac{31}{90720}r^6+\tfrac{127}{4838400}r^8+\text{usw.}\\
mm&=1+\tfrac16rr+\tfrac{17}{720}r^4+\tfrac{31}{10080}r^6+\text{usw.}\\
m^4&=1+\tfrac13rr+\tfrac3{40}r^4+\text{usw.}\\
m^6&=1+\tfrac12rr+\text{usw.}\\
&\text{usw.}\\
\log n&=-\tfrac1{24}rr-\tfrac1{2880}r^4-\tfrac1{181440}r^6-\tfrac1{9676800}r^8-\text{usw.}\\
nn&=1-\tfrac1{12}rr+\tfrac1{360}r^4-\tfrac1{20160}r^6+\text{usw.}\\
n^4&=1-\tfrac16rr+\tfrac1{80}r^4-\text{usw.}\\
n^6&=1-\tfrac14rr+\text{usw.}\\
&\text{usw.}
\end{aligned}
\]

\indent Für die Logarithmen von \(t,l,b\), genauer für die Unterschiede zwischen diesen Logarithmen und den Näherungswerten \(\log\tau,\log\lambda,\log\beta\), erhält man also zusammengesetzte Reihen, die folgendermaßen fortschreiten
\begin{list}{}{\setlength{\leftmargin}{1.4em}\setlength{\itemindent}{0pt}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}}
\item für \(\log t\) nach den geraden Potenzen von \(\tau\) und \(r\) und deren Produkten,
\item für \(\log l\) ebenso nach den Potenzen von \(\lambda\) und \(r\),
\item für \(\log b\) nach den Potenzen von \(\beta,\lambda\) und \(r\),
\end{list}

\SourceLeaf{312}%
und die angegebenen Zahlen erfassen die Entwicklung bis einschließlich der Größen achter Ordnung. Damit werden \(t,l,b\) selbst bis einschließlich der Größen neunter Ordnung oder bis zur elften Ordnung ausschließlich bestimmt.

Die Entwicklung von \(\log b\) lässt sich auch auf andere Weise ausführen, nämlich nach Potenzen von \(\beta,\tau\) und \(r\). Setzt man
\[
z=\operatorname{tang}y
\]
so wird
\[
y=z-\tfrac13z^3+\tfrac15z^5-\tfrac17z^7+\tfrac19z^9-\text{usw.}
\]
und hieraus
\[
\log y=\log z-\tfrac13zz+\tfrac{13}{90}z^4-\tfrac{251}{2835}z^6+\tfrac{3551}{56700}z^8-\text{usw.}
\]
Wendet man diese Reihe an auf die Gleichung
\[
\operatorname{tang}\tfrac12b=\frac{\operatorname{tang}\frac12t}{\operatorname{tang}B\mathord{.}\operatorname{tang}T}
\]
nachdem man sie mit den Substitutionen
\[
\begin{aligned}
\operatorname{tang}B\mathord{.}\operatorname{tang}T&=\frac\tau\beta\\
\operatorname{tang}\tfrac12t&=\frac{m\tau}{2\BareRoot{(1-\frac14mm\tau\tau)}}
\end{aligned}
\]
in die folgende Form gebracht hat
\[
\frac{\beta m}{2\BareRoot{(1-\frac14mm\tau\tau)}}=\operatorname{tang}\tfrac12b
\]
so ergibt sich
\[
\begin{aligned}
\log b={}&\log\beta+\log m+\tfrac18mm\tau\tau+\tfrac1{64}m^4\tau^4+\tfrac1{384}m^6\tau^6+\tfrac1{2048}m^8\tau^8+\text{usw.}\\
&-\tfrac1{12}\beta\beta(mm+\tfrac14m^4\tau\tau+\tfrac1{16}m^6\tau^4+\tfrac1{64}m^8\tau^6+\text{usw.})\\
&+\tfrac{13}{1440}\beta^4(m^4+\tfrac12m^6\tau\tau+\tfrac3{16}m^8\tau^4+\text{usw.})\\
&-\tfrac{251}{181440}\beta^6(m^6+\tfrac34m^8\tau\tau+\text{usw.})\\
&+\tfrac{3551}{14515200}\beta^8(m^8+\text{usw.})\\
&+\text{usw.}
\end{aligned}
\]
oder, indem man die Glieder gleicher Ordnung zusammenfasst,

\SourceLeaf{313}
\[
\begin{aligned}
\log b={}&\log\beta+\log m\\
&-\tfrac1{24}mm(2\beta\beta-3\tau\tau)\\
&+\tfrac1{2880}m^4(26\beta^4-60\beta\beta\tau\tau+45\tau^4)\\
&-\tfrac1{362880}m^6(502\beta^6-1638\beta^4\tau\tau+1890\beta\beta\tau^4-945\tau^6)\\
&+\tfrac1{29030400}m^8(7102\beta^8-30120\beta^6\tau\tau+49140\beta^4\tau^4\\
&\qquad\qquad-37800\beta\beta\tau^6+14175\tau^8)\\
&-\text{usw.}
\end{aligned}
\]

\indent Setzt man die oben angegebenen Werte von \(\log m,mm,m^4\) usw. ein, so erhält man die gesuchte Reihe. Sie lässt sich übrigens auch unmittelbar aus der ersten Reihe nach Potenzen von \(\beta,\lambda,r\) herleiten, indem man \(rr-\beta\beta-\tau\tau\) für \(\lambda\lambda\) einsetzt.

\Article{19}
Für unseren Zweck genügt es, die Formeln bis zur vierten Ordnung einschließlich genau anzugeben. Sie lauten
\[
\begin{aligned}
\log t={}&\log\tau+\tfrac1{24}(2rr+\tau\tau)+\tfrac1{2880}(14r^4+20rr\tau\tau+11\tau^4)\\
\log l={}&\log\lambda-\tfrac1{24}(rr-\lambda\lambda)-\tfrac1{2880}(r^4+10rr\lambda\lambda-11\lambda^4)\\
\log b={}&\log\beta-\tfrac1{24}(rr-\beta\beta-3\lambda\lambda)\\
&-\tfrac1{2880}(r^4+10rr\beta\beta+30rr\lambda\lambda-11\beta^4-30\beta\beta\lambda\lambda-45\lambda^4)
\end{aligned}
\]
Anstelle der letzten Formel kann man auch eine der folgenden verwenden:
\[
\begin{aligned}
\log b={}&\log\beta+\tfrac1{24}(2rr-2\beta\beta+3\tau\tau)\\
&+\tfrac1{2880}(14r^4-40rr\beta\beta+60rr\tau\tau+26\beta^4-60\beta\beta\tau\tau+45\tau^4)\\
\log b={}&\log\beta+\tfrac1{24}(2\lambda\lambda+\tau\tau)\\
&-\tfrac1{2880}(12\beta\beta\lambda\lambda-12\beta\beta\tau\tau-14\lambda^4-32\lambda\lambda\tau\tau+\tau^4)\\
\log b={}&\log\beta+\tfrac1{24}(2\lambda\lambda+\tau\tau)\\
&-\tfrac1{2880}(12rr\lambda\lambda-12rr\tau\tau-26\lambda^4-8\lambda\lambda\tau\tau-11\tau^4)
\end{aligned}
\]
In all diesen Formeln sind \(r,\beta,\lambda,\tau,b,l,t\) in Einheiten des Radius ausgedrückt, und die Logarithmen sind als natürliche Logarithmen zu verstehen. Sollen dagegen diese sieben Größen in Bogensekunden ausgedrückt und Logarithmen nach Briggs verwendet werden, so ändern sich die Formeln nur in zwei Punkten. Der gemeinsame Zahlenkoeffizient der Glieder zweiter Ordnung, \(\frac1{24}\), ist durch \(\frac12\mu\) zu ersetzen und der gemeinsame Zahlenkoeffizient der Glieder vierter Ordnung, \(\frac1{2880}\), durch \(\nu\). Dabei bezeichnen \(\mu,\nu\) die Produkte der Größen \(\frac1{12}\rho\rho\) und \(\frac1{2880}\rho^4\)

\SourceLeaf{314}%
mit dem Modul der Logarithmen nach Briggs, wobei \(\rho\) in der in Artikel 16 angegebenen Bedeutung zu verstehen ist (und damit auch \(\mu\)). Für diese konstanten Faktoren gilt
\[
\begin{aligned}
\log\mu&=7.9297527989\,(-20)\\
\log\nu&=4.9206912908\,(-30)
\end{aligned}
\]

\indent Bis zu den Gliedern zweiter Ordnung stimmen diese Ergebnisse mit denen aus Artikel 17 überein. Die vorangehende weitere Entwicklung sollte nur deutlich machen, dass die Glieder zweiter Ordnung selbst für die genaueste Rechnung völlig ausreichen. Tatsächlich erreichen die Glieder vierter Ordnung im gesamten hannoverschen Dreiecksnetz in keinem Fall zwei Einheiten der zehnten Dezimalstelle. Nur in ein paar Fällen überschreiten sie \textit{eine} Einheit der zehnten Dezimalstelle.

\Article{20}
Will man mit unseren Formeln, die vom Mittelwert der Breiten und Azimute an beiden Orten ausgehen und nicht von der Breite und dem Azimut an einem Ort, die zu Beginn dieser Abhandlung genannte Aufgabe lösen, so muss man indirekt vorgehen, genauer gesagt durch schrittweise Annäherung, die man beliebig weit treiben kann. Man beginnt mit irgendeinem Näherungswert von \(T\) (fehlt jede andere Kenntnis oder Schätzung, so kann man zunächst das gegebene Azimut am ersten Ort nehmen) und leitet daraus einen viel genaueren Wert ab. Mit diesem wiederholt man dann dieselbe Rechnung und fährt so lange fort, bis sich die Ergebnisse nicht mehr ändern. Bei den ersten Rechnungen braucht man nur 4 oder 5 Stellen der Logarithmen zu berücksichtigen und darf \(\beta\) und \(\tau\) anstelle der korrigierten \(b\) und \(t\) verwenden. Um \(\lambda\) und \(l\) braucht man sich daher bei diesen ersten Rechnungen noch nicht zu kümmern. Bezeichnet man am ersten Ort die Breite mit \(B^{0}\) und das Azimut mit \(T^{0}\), so lauten die Formeln der Reihe nach:
\[
\begin{aligned}
\varbeta&=r\cos T\\
B&=B^{0}-\tfrac12\varbeta\\
\tau&=r\sin T\operatorname{tang}B\\
T&=T^{0}-\tfrac12\tau
\end{aligned}
\]

\SourceLeaf{315}%
Sobald sich der Wert von \(T\) bei Verwendung fünfstelliger Logarithmen nicht mehr ändert, berechnet man \(\lambda\) nach der Formel
\[
\lambda=r\sin T\sec B
\]
und führt dann eine neue Rechnung mit sieben Dezimalstellen durch. Dabei zieht man die logarithmischen Korrekturen mithilfe der Formeln
\[
\begin{aligned}
\log b&=\log\beta+\mu\lambda\lambda+\tfrac12\mu\tau\tau\\
\log t&=\log\tau+\mu rr+\tfrac12\mu\tau\tau
\end{aligned}
\]
heran und setzt \(B=B^{0}-\frac12b\) und \(T=T^{0}-\frac12t\). Eine weitere Wiederholung ergibt in der Regel dieselben oder kaum merklich veränderte Ergebnisse. Erst dann fügt man auch die Berechnung von \(l\) nach der Formel
\[
\log l=\log\lambda-\tfrac12\mu rr+\tfrac12\mu\lambda\lambda
\]
hinzu. Um an einem Beispiel zu zeigen, wie schnell die Annäherung verläuft (was hauptsächlich davon abhängt, wie klein \(r\) ist), gebe ich hier die wichtigsten Schritte der Rechnung vom Dreieckspunkt Brocken zum Punkt Inselsberg an. Das ist die längste Dreiecksseite im hannoverschen Dreiecksnetz, viel länger als die Seiten, die sonst bei trigonometrischen Vermessungen vorkommen.

Bei der nach den Grundlagen der ersten Abhandlung ausgearbeiteten konformen Abbildung auf die Kugeloberfläche beträgt die Breite des Brockens \(B^{0}=51^{0}\,46^{\prime}\,3^{\prime\prime}\,6345\), das Azimut der Seite Brocken-Inselsberg beträgt \(T^{0}=5^{0}\,42^{\prime}\,21^{\prime\prime}\,7704\), und der Logarithmus dieser Seite ist in Toisen \(=4{,}7353929\), in Einheiten des Radius \(=8{,}22018543\) oder in Bogensekunden, wie in unseren Formeln vorausgesetzt, \(\log r=3{,}5346106\). Setzt man zunächst \(T=5^{0}\,42^{\prime}\), so erhält man
\[
\begin{aligned}
\varbeta&=3408^{\prime\prime}\\
B&=51^{0}\,17^{\prime}\,40^{\prime\prime}\\
\tau&=424^{\prime\prime}
\end{aligned}
\]
und folglich den besseren Näherungswert
\[
T=5^{0}\,38^{\prime}\,50^{\prime\prime}
\]

\SourceLeaf{316}%
Die mit diesem Wert wiederholte Rechnung ergibt
\[
\begin{aligned}
\varbeta&=3407^{\prime\prime}\,9\\
B&=51^{0}\,17^{\prime}\,39^{\prime\prime}\,7\\
\tau&=420^{\prime\prime}\,55\\
T&=5^{0}\,38^{\prime}\,51^{\prime\prime}\,5
\end{aligned}
\]
Mit diesem Wert von \(T\) beginnt nun die genauere Rechnung, bei der auch die logarithmische Korrektur einbezogen wird. In Einheiten der siebten Dezimalstelle ergibt sich
\[
\begin{aligned}
\mu rr&=99.76\\
\mu\lambda\lambda&=2.47\\
\mu\tau\tau&=1.50
\end{aligned}
\]
folglich
\[
\begin{aligned}
\mu\lambda\lambda+\tfrac12\mu\tau\tau&=+3\\
\mu rr+\tfrac12\mu\tau\tau&=+101\\
-\tfrac12\mu rr+\tfrac12\mu\lambda\lambda&=-49
\end{aligned}
\]
und
\[
\begin{aligned}
\log\varbeta&=3.5324974\\
\log b&=3.5324977\\
b&=3407^{\prime\prime}\,9852\\
B&=51^{0}\,17^{\prime}\,39^{\prime\prime}\,6419\\
\log\tau&=2.6238492\\
\log t&=2.6238593\\
t&=420^{\prime\prime}\,5904\\
T&=5^{0}\,38^{\prime}\,51^{\prime\prime}\,4752
\end{aligned}
\]
Wiederholt man die Rechnung mit diesem Wert von \(T\) noch einmal, so ändert sich \(b\) überhaupt nicht, und \(t\) wird zu \(420^{\prime\prime}\,5898\). Man erhält daher
\begin{center}Breite des Punktes Inselsberg\end{center}
\[
B^{0}-\varbeta=50^{0}\,49^{\prime}\,15^{\prime\prime}\,6493
\]
\begin{center}Azimut der Dreiecksseite Inselsberg-Brocken\end{center}
\[
T^{0}-\tau+180^{0}=185^{0}\,35^{\prime}\,21^{\prime\prime}\,1806
\]

\SourceLeaf{317}%
Schließlich ergibt sich
\[
\begin{aligned}
\log\lambda&=2.7315487\\
\log l&=2.7315438\\
l&=538^{\prime\prime}\,9442=0^{0}\,8^{\prime}\,58^{\prime\prime}\,9442.
\end{aligned}
\]

\indent Wie bequem dieses Verfahren ist, merkt man allerdings erst in vollem Umfang, wenn man sich die kleinen Hilfsmittel der Rechenmechanik für solche Verfahren zu eigen gemacht hat. Eine Anleitung dazu wäre hier fehl am Platz. Ich weise nur darauf hin, dass man das, was im obigen Beispiel wie vier Rechnungen aussieht, als eine einzige Rechnung schreiben soll. Bei jeder neuen Überarbeitung ergänzt oder verbessert man dabei nur die letzten Ziffern. Jedenfalls braucht man immer nur die letzte Rechnung aufzubewahren. Darin liegt ein großer Vorteil, besonders bei umfangreichen Vermessungen. Man hat dann für alle Dreiecksseiten den ganzen wesentlichen Kern der Rechnung auf kleinstmöglichem Raum und in der übersichtlichsten Form vor sich, sodass man die Richtigkeit nach Belieben prüfen kann.

\Article{21}
Ich gehe nun zur Hauptaufgabe selbst über. Sie verlangt für die Ellipsoidoberfläche ein ähnliches Verfahren wie das oben für die Kugeloberfläche angegebene. Die Lösung dieser allerdings etwas verwickelten Aufgabe soll hier auf zwei ganz verschiedenen Wegen hergeleitet werden. Die zuerst gegebene Herleitung beruht auf der konformen Abbildung der Ellipsoidoberfläche auf die Kugeloberfläche, deren Theorie in der ersten Abhandlung entwickelt wurde. Die Gewinnung dieser Lösung kann daher als die \textit{erste mittelbare} Anwendung dieser Theorie für die Zwecke der höheren Geodäsie gelten. (Vgl. Artikel 11.)

Es seien nun \(B+\frac12b\) und \(B-\frac12b\) die Breiten zweier Punkte auf der Ellipsoidoberfläche, \(l\) ihr Längenunterschied und \(r\) das zwischen ihnen liegende Stück einer geodätischen Linie (hier in einer beliebigen Einheit gemessen). Die Azimute der Linie am ersten und am zweiten Endpunkt seien \(T+\frac12t\) und \(T-\frac12t\pm180^{0}\). Es geht also darum, \(b,l\) und \(t\) aus \(r,B\) und \(T\) durch Formeln zu bestimmen, die den oben

\SourceLeaf{318}%
für die Kugeloberfläche angegebenen entsprechen und in diese übergehen, wenn man die Exzentrizität \(=0\) setzt oder die beiden Halbachsen der erzeugenden Ellipse einander gleich und \(=1\) setzt.

\Needspace{17\baselineskip}
Wie oben in Artikel 3 bezeichne ich die Breite des Normalparallelkreises, der der konformen Abbildung auf die Kugeloberfläche zugrunde liegt, für die Ellipsoidoberfläche mit \(P\) und für die Kugeloberfläche mit \(Q\). Zugleich nehme ich an, dass dieser Normalparallelkreis so gewählt ist, dass \(Q\) dem arithmetischen Mittel der Breiten der beiden betreffenden Punkte auf der Kugeloberfläche entspricht. Die Breiten selbst seien \(Q+\frac12q\) und \(Q-\frac12q\). Ferner sollen \(a,A,\alpha,e,\varphi,\theta\) ihre Bedeutungen aus den Artikeln 2, 3, 4 ff. der ersten Abhandlung behalten. Dabei bezeichnet
\begin{list}{}{\setlength{\leftmargin}{1em}\setlength{\itemindent}{0pt}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}}
\item \(a\) die große Halbachse des Ellipsoids oder den Radius des Äquators,
\item \(A\) den Radius der Kugel,
\item \(1:\alpha\) das konstante Verhältnis der Längenunterschiede auf dem Ellipsoid zu den entsprechenden Längenunterschieden auf der Kugel,
\item \(e=\sin\varphi\) die Exzentrizität der erzeugenden Ellipse,
\item \(\sin\theta=e\sin P\).
\end{list}

\indent Den Großkreisbogen zwischen den beiden Punkten auf der Kugeloberfläche bezeichne ich mit \(s\), die Azimute dieses Bogens am ersten und zweiten Endpunkt mit \(U+\frac12u\) und \(U-\frac12u\pm180^{0}\). Berücksichtigt man außerdem, dass der Längenunterschied zwischen beiden Punkten \(=\alpha l\) ist, so erhält man zunächst die vier exakten Formeln
\[
\begin{aligned}
\sin\tfrac12s\mathord{.}\cos U&=\cos\tfrac12\alpha l\mathord{.}\sin\tfrac12q\\
\sin\tfrac12s\mathord{.}\sin U&=\sin\tfrac12\alpha l\mathord{.}\cos Q\\
\cos\tfrac12s\mathord{.}\cos\tfrac12u&=\cos\tfrac12\alpha l\mathord{.}\cos\tfrac12q\\
\cos\tfrac12s\mathord{.}\sin\tfrac12u&=\sin\tfrac12\alpha l\mathord{.}\sin Q
\end{aligned}
\]
und daraus die Näherungsformeln
\[
\begin{aligned}
q&=s\mathord{.}\cos U(1+\tfrac1{24}qq-\tfrac1{24}ss+\tfrac18\alpha\alpha ll)\quad .\ .\ .\ .\ .\ .\ .\quad(1)\\
\alpha l&=s\mathord{.}\frac{\sin U}{\cos Q}(1-\tfrac1{24}ss+\tfrac1{24}\alpha\alpha ll)\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(2)\\
u&=s\mathord{.}\sin U\mathord{.}\operatorname{tang}Q(1+\tfrac1{12}ss+\tfrac1{24}uu)\quad .\ .\ .\ .\ .\ .\ .\ .\quad(3)
\end{aligned}
\]
Es braucht kaum erwähnt zu werden, dass \(l,q,s,u\) in diesen drei Gleichungen in Einheiten des Radius ausgedrückt sind. Man sieht leicht, dass die Gleichungen

\SourceLeaf{319}%
bis zur fünften Ordnung ausschließlich richtig sind, wenn man \(s\) als Größe erster Ordnung betrachtet. Ebenso sieht man, dass man in den eingeklammerten Gliedern auf der rechten Seite \(q,\alpha l\) und \(u\) ohne Genauigkeitsverlust durch \(s\mathord{.}\cos U\), \(s\mathord{.}\frac{\sin U}{\cos Q}\), \(s\mathord{.}\sin U\mathord{.}\operatorname{tang}Q\) ersetzen darf.

\Article{22}
Zunächst müssen die Größen \(B,b,T,t,r\), die sich auf die Ellipsoidoberfläche beziehen, mit ihren Entsprechungen auf der Kugeloberfläche \(Q,q,U,u,As\) verglichen werden. Alle Gleichungen, die dafür hier aufgestellt werden, sind mindestens bis zur dritten Ordnung einschließlich genau. Dass diese Bedingung erfüllt ist, lässt sich aus der Herleitung selbst leicht erkennen.

Wendet man die in Artikel 8 angegebene Reihe auf unsere beiden Punkte an, so sind die dort allgemein mit \(p\) und \(q\) bezeichneten Größen in unserer jetzigen Schreibweise auszudrücken
\begin{center}
\begin{tabular}{ll}
für den ersten Punkt durch & \(B+\frac12b-P\) und \(\frac12q\)\\
für den zweiten Punkt durch & \(B-\frac12b-P\) und \(-\frac12q\)
\end{tabular}
\end{center}
und damit haben wir die beiden Gleichungen
\begingroup\fontsize{10}{12}\selectfont
\[
\begin{aligned}
B+\tfrac12b={}&P+\frac{\cos\theta}{2\cos\varphi}\mathord{.}q-\frac{3ee}{8\cos\varphi^2}\mathord{.}\cos P\mathord{.}\sin P\mathord{.}qq\\
&+\frac{ee}{16\cos\varphi^3\cos\theta}(-\cos P^2+\sin P^2+ee(5\cos P^2\mathord{.}\sin P^2-\sin P^4))q^3\\
B-\tfrac12b={}&P-\frac{\cos\theta}{2\cos\varphi}\mathord{.}q-\frac{3ee}{8\cos\varphi^2}\mathord{.}\cos P\mathord{.}\sin P\mathord{.}qq\\
&-\frac{ee}{16\cos\varphi^3\cos\theta}(-\cos P^2+\sin P^2+ee(5\cos P^2\mathord{.}\sin P^2-\sin P^4))q^3
\end{aligned}
\]
\endgroup
Durch Addition und Subtraktion ergibt sich also
\[
\begin{aligned}
B={}&P-\frac{3ee}{8\cos\varphi^2}\mathord{.}\cos P\mathord{.}\sin P\mathord{.}qq\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(4)\\
b={}&\frac{\cos\theta}{\cos\varphi}\mathord{.}q+\frac{ee}{8\cos\varphi^3\cos\theta}(-\cos P^2+\sin P^2\\
&\qquad+ee(5\cos P^2\mathord{.}\sin P^2-\sin P^4))q^3\qquad(5)
\end{aligned}
\]
Man sieht übrigens leicht, dass Gleichung (4) um Größen vierter Ordnung ungenau ist, Gleichung (5) dagegen nur um Größen fünfter Ordnung.

Um \(T\) und \(t\) mit \(U\) und \(u\) zu vergleichen, muss man die am Schluss von Artikel 15 hergeleiteten Formeln verwenden. Ihnen lag eine Voraussetzung

\SourceLeaf{320}%
zugrunde, die in der vorliegenden Untersuchung erfüllt ist. Man muss nur beachten, dass \(\psi^{0}\) und \(\psi^{\prime}\) dort genau \(T+\frac12t-(U+\frac12u)\) und \(T-\frac12t-(U-\frac12u)\) hier entsprechen, dass \(h\) dort dasselbe wie \(s\) hier bedeutet und schließlich, dass sich das dortige \(\chi\) von der hier mit \(U\) bezeichneten Größe im Allgemeinen nur um eine Größe zweiter Ordnung unterscheiden kann, der Unterschied aber in jedem Fall mindestens von erster Ordnung ist. So ergibt sich bis zur dritten Ordnung einschließlich genau
\[
\begin{aligned}
T+\tfrac12t&=U+\tfrac12u-\frac{ee\cos P\mathord{.}\sin P\mathord{.}\sin U\mathord{.}\cos U^2}{12\cos\varphi\cos\theta}\mathord{.}s^3\\
T-\tfrac12t&=U-\tfrac12u+\frac{ee\cos P\mathord{.}\sin P\mathord{.}\sin U\mathord{.}\cos U^2}{12\cos\varphi\cos\theta}\mathord{.}s^3
\end{aligned}
\]
und folglich mit derselben Genauigkeit
\[
\begin{aligned}
T&=U\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(6)\\
t&=u-\frac{ee\cos P\mathord{.}\sin P\mathord{.}\sin U\mathord{.}\cos U^2}{6\cos\varphi\cos\theta}\mathord{.}s^3\quad .\ .\ .\ .\ .\ .\ .\ .\ .\quad(7)
\end{aligned}
\]

\indent Der Vergleich der Länge der geodätischen Linie auf dem Ellipsoid mit dem Großkreisbogen auf der Kugel wurde in Artikel 15 für den hier betrachteten Fall zwar nicht eigens ausgeführt, lässt sich aber sehr leicht ergänzen. In der dortigen Schreibweise ist die Länge des geodätischen Bogens
\[
=A\int\frac{\cos y}{m\cos\psi}\mathord{.}\mathrm{d}x
\]
wobei die Integration von \(x=-\frac12(h-\delta)\) bis \(x=+\frac12(h+\delta)\) reicht. Da \(y\) und \(\psi\) nur Größen dritter Ordnung sind, sieht man leicht, dass das Weglassen des Faktors \(\frac{\cos y}{\cos\psi}\) im Wert des Integrals nur einen Fehler siebter Ordnung hervorrufen kann. Die Länge ist also bis zur fünften Ordnung einschließlich genau
\[
\begin{aligned}
=A\int\frac{\mathrm{d}x}{m}&=A\int\mathrm{d}x(1-\mu x^3-\mu^{\prime}x^4)\\
&=A(x-\tfrac14\mu x^4-\tfrac15\mu^{\prime}x^5)+\text{Const.}\\
&=A\{h-\tfrac18(h^3\delta+h\delta^3)\mu-\tfrac1{80}(h^5+10h^3\delta\delta+5h\delta^4)\mu^{\prime}\}
\end{aligned}
\]
Die Koeffizienten \(\mu,\mu^{\prime}\) lassen sich angeben, indem man in der Reihe
\[
m=1-\frac{2ee\cos P\mathord{.}\sin P}{3\cos\varphi\cos\theta}\mathord{.}q^3-\frac{ee\cos P^2}{6\cos\varphi^2\cos\theta^2}(1-7ee\sin P^2)q^4\quad .\ .\ .\ .
\]
(die sich unmittelbar aus der in Artikel 9 angegebenen Reihe ergibt) für \(q\) die Substitution

\SourceLeaf{321}
\[
q=-\cos\chi\mathord{.}x-\tfrac12\operatorname{tang}Q\mathord{.}\sin\chi^2xx\quad .\ .\ .
\]
vornimmt (ihre Herleitung ist einfach und kann hier entfallen) und das Ergebnis mit der Reihe
\[
m=1+\mu x^3+\mu^{\prime}x^4\quad .\ .\ .
\]
vergleicht. Für unseren gegenwärtigen Zweck genügt es jedoch zu zeigen, dass die gesuchte Länge des geodätischen Bogens von \(Ah\) um höchstens eine Größe fünfter Ordnung abweicht. Da \(h^5+10h^3\delta\delta+5h\delta^4\) ersichtlich eine solche Größe ist, braucht der entwickelte Wert von \(\mu^{\prime}\) hier nicht angegeben zu werden. Für \(\mu\) ergibt sich dagegen der Wert
\[
\mu=\frac{2ee\cos P\mathord{.}\sin P}{3\cos\varphi\cos\theta}\mathord{.}\cos\chi^3
\]
und da \(\delta\cos\chi\) nach Artikel 15 eine Größe zweiter Ordnung ist, ist offenbar auch \((h^3\delta+h\delta^3)\mu\) eine Größe fünfter Ordnung.

Da \(h\) dasselbe bedeutet, was jetzt mit \(s\) bezeichnet wird, gilt demnach bis zur fünften Ordnung ausschließlich genau
\[
s=\frac rA\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(8)
\]

\indent Damit schließlich alles für die weitere Entwicklung Nötige an einer Stelle steht, gebe ich hier noch die folgenden exakten Gleichungen an, die schon in der ersten Abhandlung (Artikel 4, 6 und 3) verwendet wurden,
\[
\begin{aligned}
A&=\frac{a\cos\varphi}{\cos\theta^2}\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(9)\\
\cos Q&=\frac{\cos\theta\cos P}{\alpha\cos\varphi}\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(10)\\
\sin Q&=\frac{\sin P}{\alpha}
\end{aligned}
\]
sowie die Gleichung, die sich aus der Verbindung der beiden letzten ergibt
\[
\operatorname{tang}Q=\frac{\cos\varphi\operatorname{tang}P}{\cos\theta}\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(11)
\]

\Article{23}
Für unseren Zweck brauchen diese Gleichungen jetzt nur noch passend kombiniert zu werden.

\SourceLeaf{322}%
\par\noindent\hspace*{\parindent} Zunächst ergibt sich aus der Verbindung der Gleichungen (1), (2) und (3), dass \(qq+\alpha\alpha ll-uu-ss\) eine Größe vierter Ordnung ist. Daher kann man anstelle von (2) auch schreiben
\[
l=\frac{s\mathord{.}\sin U}{\alpha\mathord{.}\cos Q}(1-\tfrac1{24}qq+\tfrac1{24}uu)
\]
oder, wenn man nach (8), (9) und (10)
\[
s=\frac{r\cos\theta^2}{a\cos\varphi},\qquad \alpha\cos Q=\frac{\cos\theta\cos P}{\cos\varphi}
\]
schreibt, erhält man
\[
l=\frac{r\cos\theta\sin U}{a\cos P}(1-\tfrac1{24}qq+\tfrac1{24}uu)
\]
Mit Gleichung (4) und einer einfachen Rechnung lässt sich ferner \(\frac{\cos\theta}{\cos P}=\frac{\BareRoot{(1-ee\sin P^2)}}{\cos P}\) wie folgt entwickeln
\[
\frac{\cos\theta}{\cos P}=\frac{\BareRoot{(1-ee\sin B^2)}}{\cos B}(1+\frac{3ee\sin P^2}{8(1-ee\sin P^2)}\mathord{.}qq)
\]
Dieser Ausdruck ist bis zur vierten Ordnung ausschließlich genau. Schreibt man zugleich gemäß Gleichung (6) \(T\) für \(U\), so ergibt sich
\[
l=\frac{r\BareRoot{(1-ee\sin B^2)}\mathord{.}\sin T}{a\cos B}(1-\frac{1-10ee\sin P^2}{24(1-ee\sin P^2)}\mathord{.}qq+\tfrac1{24}uu)
\]
Im eingeklammerten Teil kann man noch \(\frac{\cos\varphi}{\BareRoot{(1-ee\sin P^2)}}\mathord{.}b\) für \(q\), dann \(t\) für \(u\) und schließlich \(B\) für \(P\) einsetzen. Wie man aus den Gleichungen (5), (7) und (4) leicht sieht, bleibt bei all diesen Ersetzungen der Grad der Genauigkeit erhalten. Schreiben wir außerdem zur Abkürzung
\[
\BareRoot{(1-ee\sin B^2)}=k
\]
so erhalten wir (I)
\[
l=\frac{kr\sin T}{a\cos B}(1-\frac{(1-10ee\sin B^2)\cos\varphi^2}{24k^4}\mathord{.}bb+\tfrac1{24}tt)
\]

\Article{24}
Auf ähnliche Weise geht Gleichung (1) über in
\[
q=s\cos U(1-\tfrac1{12}qq+\tfrac1{12}ss+\tfrac18uu)
\]
und damit Gleichung (5) in

\SourceLeaf{323}%
\[
\begin{aligned}
b={}&\frac{r\cos\theta^3\cos U}{a\cos\varphi^2}\{1-[\tfrac1{12}+\frac{ee}{8\cos\varphi^2\cos\theta^2}(\cos P^2-\sin P^2\\
&\qquad-ee(5\cos P^2\sin P^2-\sin P^4))]qq+\tfrac1{12}ss+\tfrac18uu\}
\end{aligned}
\]
Für \(\cos\theta^3=(1-ee\sin P^2)^{\frac32}\) erhält man mithilfe von (4) leicht die Entwicklung bis zur hier benötigten Ordnung
\[
\cos\theta^3=(1-ee\sin B^2)^{\frac32}(1-\frac{9e^4\cos P^2\sin P^2}{8\cos\varphi^2(1-ee\sin P^2)}\mathord{.}qq)
\]
Damit geht die vorhergehende Gleichung über in
\[
\begin{aligned}
b={}&\frac{r(1-ee\sin B^2)^{\frac32}\cos U}{a\cos\varphi^2}\{1-[\tfrac1{12}+\frac{ee}{8\cos\varphi^2(1-ee\sin P^2)}(\cos P^2-\sin P^2\\
&\qquad+ee(4\cos P^2\sin P^2+\sin P^4))]qq+\tfrac1{12}ss+\tfrac18uu\}
\end{aligned}
\]
oder in einer etwas anderen Form
\[
\begin{aligned}
b={}&\frac{rk^3\cos U}{a\cos\varphi^2}\{1-\frac{1}{24\cos\varphi^2(1-ee\sin P^2)}\\
&\qquad(2+ee-(8ee-14e^4)\sin P^2-9e^4\sin P^4)qq\\
&\qquad+\tfrac1{12}ss+\tfrac18uu\}
\end{aligned}
\]
Schreibt man darin nun noch
\[
\begin{aligned}
&\frac{\cos\varphi\mathord{.}b}{\BareRoot{(1-ee\sin P^2)}}\quad\text{anstatt }q,\quad\text{wegen }(5)\\
&\frac{rr(1-ee\sin P^2)^2}{aa\cos\varphi^2}\quad\text{anstatt }ss,\quad\text{wegen }(8)\text{ und }(9)\\
&T\text{ und }t\text{ anstatt }U\text{ und }u,\quad\text{wegen }(6)\text{ und }(7)
\end{aligned}
\]
und schließlich
\[
B\text{ für }P\text{ wegen }(4),
\]
was alles ohne Genauigkeitsverlust geschehen kann, so erhält man (II)
\[
\begin{aligned}
b={}&\frac{rk^3}{a\cos\varphi^2}\mathord{.}\cos T\{1-\frac1{24k^4}(2+ee-(8ee-14e^4)\sin B^2-9e^4\sin B^4)\mathord{.}bb\\
&\qquad+\frac{k^4}{12aa\cos\varphi^2}\mathord{.}rr+\tfrac18tt\}
\end{aligned}
\]

\Article{25}
\begingroup\raggedright
\hspace*{1.2em}Die Gleichungen (1) und (3) zeigen, dass sich \(qqu\) von \(s^3\cos U^2\sin U\operatorname{tang}Q\) oder, nach (11), von \(\frac{s^3\cos\varphi\cos U^2\sin U\mathord{.}\operatorname{tang}P}{\cos\theta}\) nur um eine Größe fünfter Ordnung unterscheidet. Daher kann man Gleichung (7) auch so schreiben\par\endgroup
\[
t=u(1-\frac{ee\cos P^2}{6\cos\varphi^2}\mathord{.}qq)
\]

\SourceLeaf{324}%
oder wenn man für \(u\) den Wert aus (3) einsetzt und nach (8), (9) und (11)
\[
s=\frac{r\cos\theta^2}{a\cos\varphi}=\frac{r\cos\theta\operatorname{tang}P}{a\operatorname{tang}Q}
\]
setzt, erhält man
\[
t=\frac{r\cos\theta\operatorname{tang}P\mathord{.}\sin U}{a}(1+\tfrac1{24}uu+\tfrac1{12}ss-\frac{ee\cos P^2}{6\cos\varphi^2}\mathord{.}qq)
\]
Für \(\cos\theta\mathord{.}\operatorname{tang}P=\BareRoot{(1-ee\sin P^2)}\mathord{.}\operatorname{tang}P\) erhält man nach (4) den bis zur hier benötigten Ordnung entwickelten Wert
\[
\BareRoot{(1-ee\sin B^2)}\mathord{.}\operatorname{tang}B(1+\frac{3ee-6e^4\sin P^2+3e^4\sin P^4}{8\cos\varphi^2(1-ee\sin P^2)}\mathord{.}qq)
\]
und folglich
\[
\begin{aligned}
t={}&\frac{rk\operatorname{tang}B\sin U}{a}(1+\frac{5ee+(4ee-14e^4)\sin P^2+5e^4\sin P^4}{24\cos\varphi^2(1-ee\sin P^2)}\mathord{.}qq\\
&\qquad+\tfrac1{12}ss+\tfrac1{24}uu)
\end{aligned}
\]
Nimmt man hier nun noch dieselben Ersetzungen wie im vorigen Artikel vor, so erhält man als Endergebnis (III)
\[
\begin{aligned}
t={}&\frac{rk\operatorname{tang}B\mathord{.}\sin T}{a}(1+\frac{5ee+(4ee-14e^4)\sin B^2+5e^4\sin B^4}{24k^4}\mathord{.}bb\\
&\qquad+\frac{k^4}{12aa\cos\varphi^2}\mathord{.}rr+\tfrac1{24}tt)
\end{aligned}
\]

\indent Die drei Formeln I, II, III enthalten im Wesentlichen die Lösung unserer Aufgabe. Aus ihrer Herleitung folgt unmittelbar, dass sie bis zur dritten Ordnung einschließlich genau sind. Dass ihre Genauigkeit tatsächlich noch eine Ordnung weiter reicht, der Fehler also bei jeder der Formeln von fünfter Ordnung ist, ließe sich leicht durch einige ergänzende Zwischenentwicklungen zeigen. Man könnte es auch daran zeigen, dass in den Ausdrücken ihrer Natur nach keine Größen gerader Ordnung vorkommen können. Darauf gehe ich hier jedoch nicht weiter ein, da die \textit{zweite} Herleitung der Formeln in den folgenden Artikeln (26---32) von selbst dasselbe Ergebnis liefert.

\Article{26}
Diese Untersuchung ist als eigenständig und unabhängig von allem Vorhergehenden zu betrachten. Der Übersicht halber und um Unklarheiten zu vermeiden, werden daher alle verwendeten Bezeichnungen bei ihrer Einführung erklärt. Die meisten Buchstaben aus der ersten Herleitung behalten ihre dortige Bedeutung. Zwei von ihnen (\(u\) und \(s\)), die dort nur Hilfsgrößen darstellen%

\SourceLeaf{325}%
und in den Ergebnissen nicht mehr vorkommen, können hier jedoch ohne Weiteres für einen anderen Zweck verwendet werden.

Durch die beiden Punkte auf der Oberfläche des Ellipsoids, auf die sich die Aufgabe bezieht, ziehe man eine geodätische Linie von zunächst unbestimmter Ausdehnung und wähle darauf einen beliebigen Anfangspunkt. Das Stück dieser Linie vom Anfangspunkt bis zu einem unbestimmten Punkt werde mit \(u\) bezeichnet. Am letztgenannten Punkt wird die geodätische Linie in Richtung wachsender \(u\) und der Meridian von Norden nach Süden orientiert. Der Winkel, den die geodätische Linie dort mit dem Meridian bildet, heiße \(X\). Breite und Länge des unbestimmten Punkts seien \(Y\) und \(Z\). Ich nehme an, dass die Längen von Westen nach Osten und die Azimute \(X\) von Süden in Richtung Westen zunehmen. Bezeichnet man nun wie bisher die große Halbachse und die Exzentrizität der erzeugenden Ellipse mit \(a\) und \(e\), so gilt aus bekannten Gründen
\[
\begin{aligned}
\frac{\mathrm{d}Y}{\mathrm{d}u}&=-\frac{\cos X(1-ee\sin Y^2)^{\frac32}}{(1-ee)a}\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(1)\\
\frac{\mathrm{d}Z}{\mathrm{d}u}&=-\frac{\sin X(1-ee\sin Y^2)^{\frac12}}{a\cos Y}\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(2)
\end{aligned}
\]
Ferner ist nach einem bekannten Lehrsatz die Größe
\[
\frac{\sin X\cos Y}{\BareRoot{(1-ee\sin Y^2)}}
\]
für alle Punkte derselben geodätischen Linie konstant. Durch logarithmisches Differenzieren folgt daraus
\[
\operatorname{cotang}X\,\mathrm{d}X=(\operatorname{tang}Y-\frac{ee\cos Y\sin Y}{1-ee\sin Y^2})\mathrm{d}Y=\frac{(1-ee)\operatorname{tang}Y}{1-ee\sin Y^2}\mathord{.}\mathrm{d}Y
\]
und in Verbindung mit (1) daher
\[
\frac{\mathrm{d}X}{\mathrm{d}u}=-\frac{\sin X\operatorname{tang}Y(1-ee\sin Y^2)^{\frac12}}{a}\quad .\ .\ .\ .\ .\ .\ .\ .\ .\quad(3)
\]

\indent Wir wollen unsere Aufgabe jedoch allgemeiner fassen und
\[
\frac{\mathrm{d}X}{\mathrm{d}u}=x,\qquad\frac{\mathrm{d}Y}{\mathrm{d}u}=y,\qquad\frac{\mathrm{d}Z}{\mathrm{d}u}=z
\]
setzen, wobei wir zunächst nur voraussetzen, dass \(x,y,z\) beliebige gegebene Funktionen der beiden Variablen \(X\) und \(Y\) sind. Durch weiteres Differenzieren erhält man

\SourceLeaf{326}%
\[
\begin{aligned}
\mathrm{d}x&=x^{\prime}\mathrm{d}X+x^{\prime\prime}\mathrm{d}Y\\
\mathrm{d}y&=y^{\prime}\mathrm{d}X+y^{\prime\prime}\mathrm{d}Y\\
\mathrm{d}z&=z^{\prime}\mathrm{d}X+z^{\prime\prime}\mathrm{d}Y
\end{aligned}
\]
und dann durch nochmaliges Differenzieren
\[
\begin{aligned}
\mathrm{d}x^{\prime}&=x^{\prime\prime\prime}\mathrm{d}X+x^{\prime\prime\prime\prime}\mathrm{d}Y,&\qquad \mathrm{d}x^{\prime\prime}&=x^{\prime\prime\prime\prime}\mathrm{d}X+x^{\mathrm{v}}\mathrm{d}Y\\
\mathrm{d}y^{\prime}&=y^{\prime\prime\prime}\mathrm{d}X+y^{\prime\prime\prime\prime}\mathrm{d}Y,&\mathrm{d}y^{\prime\prime}&=y^{\prime\prime\prime\prime}\mathrm{d}X+y^{\mathrm{v}}\mathrm{d}Y\\
\mathrm{d}z^{\prime}&=z^{\prime\prime\prime}\mathrm{d}X+z^{\prime\prime\prime\prime}\mathrm{d}Y,&\mathrm{d}z^{\prime\prime}&=z^{\prime\prime\prime\prime}\mathrm{d}X+z^{\mathrm{v}}\mathrm{d}Y
\end{aligned}
\]
Soweit \(Z\) implizit nur von \(u\) abhängt, ergibt sich demnach
\[
\begin{aligned}
\frac{\mathrm{d}Z}{\mathrm{d}u}&=z\\
\frac{\mathrm{dd}Z}{\mathrm{d}u^2}&=xz^{\prime}+yz^{\prime\prime}\\
\frac{\mathrm{d}^3Z}{\mathrm{d}u^3}&=xx^{\prime}z^{\prime}+xy^{\prime}z^{\prime\prime}+x^{\prime\prime}yz^{\prime}+yy^{\prime\prime}z^{\prime\prime}+xxz^{\prime\prime\prime}+2xyz^{\prime\prime\prime\prime}+yyz^{\mathrm{v}}
\end{aligned}
\]

\indent Die aufeinanderfolgenden Ableitungen von \(X\) und \(Y\) lassen sich auf dieselbe Weise entwickeln oder unmittelbar aus denen von \(Z\) ableiten, indem man dort für \(z\) jeweils \(x\) beziehungsweise \(y\) mit denselben Ableitungszeichen oder ohne solche einsetzt.

\Article{27}
Es seien nun die \textit{bestimmten} Werte, die die vier Größen \(u,X,Y,Z\) an den beiden Punkten annehmen, auf die sich unsere Aufgabe bezieht, der Reihe nach
\[
\begin{array}{lllll}
\text{für den ersten Punkt}&R-\tfrac12r,&T+\tfrac12t,&B+\tfrac12b,&L+\tfrac12l\\
\text{für den zweiten Punkt}&R+\tfrac12r,&T-\tfrac12t,&B-\tfrac12b,&L-\tfrac12l
\end{array}
\]
und ebenso seien ihre Werte an dem Punkt der geodätischen Linie, der zwischen beiden in der Mitte liegt, der Reihe nach \(R,\mathrm{T},\mathrm{B},\mathrm{L}\). Dabei sind die kursiven Buchstaben \(T,B,L\) von den aufrechten Buchstaben \(\mathrm{T},\mathrm{B},\mathrm{L}\) sorgfältig zu unterscheiden.

Ferner sollen die achtzehn unbestimmten Größen, die als Funktionen von \(X\) und \(Y\) auftreten,
\[
\begin{aligned}
&x,\ x^{\prime},\ x^{\prime\prime},\ x^{\prime\prime\prime},\ x^{\prime\prime\prime\prime},\ x^{\mathrm{v}}\\
&y,\ y^{\prime},\ y^{\prime\prime},\ y^{\prime\prime\prime},\ y^{\prime\prime\prime\prime},\ y^{\mathrm{v}}\\
&z,\ z^{\prime},\ z^{\prime\prime},\ z^{\prime\prime\prime},\ z^{\prime\prime\prime\prime},\ z^{\mathrm{v}}
\end{aligned}
\]

\SourceLeaf{327}%
durch die Substitution \(X=T,\ Y=B\) die bestimmten Werte
\[
\begin{aligned}
&f,\ f^{\prime},\ f^{\prime\prime},\ f^{\prime\prime\prime},\ f^{\prime\prime\prime\prime},\ f^{\mathrm{v}}\\
&g,\ g^{\prime},\ g^{\prime\prime},\ g^{\prime\prime\prime},\ g^{\prime\prime\prime\prime},\ g^{\mathrm{v}}\\
&h,\ h^{\prime},\ h^{\prime\prime},\ h^{\prime\prime\prime},\ h^{\prime\prime\prime\prime},\ h^{\mathrm{v}}
\end{aligned}
\]
annehmen, hingegen durch die Substitution \(X=\mathrm{T},\ Y=\mathrm{B}\) die folgenden
\[
\begin{aligned}
&\mathrm{f},\ \mathrm{f}^{\prime},\ \mathrm{f}^{\prime\prime},\ \mathrm{f}^{\prime\prime\prime},\ \mathrm{f}^{\prime\prime\prime\prime},\ \mathrm{f}^{\mathrm{v}}\\
&\mathrm{g},\ \mathrm{g}^{\prime},\ \mathrm{g}^{\prime\prime},\ \mathrm{g}^{\prime\prime\prime},\ \mathrm{g}^{\prime\prime\prime\prime},\ \mathrm{g}^{\mathrm{v}}\\
&\mathrm{h},\ \mathrm{h}^{\prime},\ \mathrm{h}^{\prime\prime},\ \mathrm{h}^{\prime\prime\prime},\ \mathrm{h}^{\prime\prime\prime\prime},\ \mathrm{h}^{\mathrm{v}}
\end{aligned}
\]
Mit dem Satz von \textsc{Taylor} wird der Wert von \(Z\) für \(u=R-\frac12r\) in die Reihe
\[
\mathrm{L}-\tfrac12r\mathord{.}\frac{\mathrm{d}Z}{\mathrm{d}u}+\tfrac18rr\mathord{.}\frac{\mathrm{dd}Z}{\mathrm{d}u^2}-\tfrac1{48}r^3\mathord{.}\frac{\mathrm{d}^3Z}{\mathrm{d}u^3}+\text{u.\,s.\,w.}
\]
entwickelt und der Wert für \(u=R+\frac12r\) in die Reihe
\[
\mathrm{L}+\tfrac12r\mathord{.}\frac{\mathrm{d}Z}{\mathrm{d}u}+\tfrac18rr\mathord{.}\frac{\mathrm{dd}Z}{\mathrm{d}u^2}+\tfrac1{48}r^3\mathord{.}\frac{\mathrm{d}^3Z}{\mathrm{d}u^3}+\text{u.\,s.\,w.}
\]
wobei für die Ableitungen die bestimmten Werte einzusetzen sind, die zu \(u=R\) gehören, also
\[
\begin{aligned}
\frac{\mathrm{d}Z}{\mathrm{d}u}&=\mathrm{h}\\
\frac{\mathrm{dd}Z}{\mathrm{d}u^2}&=\mathrm{fh}^{\prime}+\mathrm{gh}^{\prime\prime}\\
\frac{\mathrm{d}^3Z}{\mathrm{d}u^3}&=\mathrm{ff^{\prime}h}^{\prime}+\mathrm{fg^{\prime}h}^{\prime\prime}+\mathrm{f^{\prime\prime}gh}^{\prime}+\mathrm{gg^{\prime\prime}h}^{\prime\prime}+\mathrm{ffh}^{\prime\prime\prime}+2\mathrm{fgh}^{\prime\prime\prime\prime}+\mathrm{ggh}^{\mathrm{v}}
\end{aligned}
\]
Da die beiden Werte von \(Z\) jeweils \(=L+\frac12l\) und \(L-\frac12l\) sind, erhält man
\begingroup\fontsize{10}{12}\selectfont
\[
\begin{aligned}
L={}&\mathrm{L}+\tfrac18(\mathrm{fh}^{\prime}+\mathrm{gh}^{\prime\prime})rr\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad(4)\\
l={}&-\mathrm{h}r-\tfrac1{24}(\mathrm{ff^{\prime}h}^{\prime}+\mathrm{fg^{\prime}h}^{\prime\prime}+\mathrm{f^{\prime\prime}gh}^{\prime}+\mathrm{gg^{\prime\prime}h}^{\prime\prime}+\mathrm{ffh}^{\prime\prime\prime}+2\mathrm{fgh}^{\prime\prime\prime\prime}+\mathrm{ggh}^{\mathrm{v}})r^3\ .\ .\quad(5)
\end{aligned}
\]
\endgroup
wobei die erste Gleichung bis ausschließlich zu Größen vierter Ordnung und die zweite bis ausschließlich zu Größen fünfter Ordnung genau ist\footnote{Die Ordnungen werden so bemessen, dass \(\frac ra\) als Größe erster Ordnung gilt. Man erkennt leicht, dass die Koeffizienten von \(r,\ rr,\ r^3\) usw. die Divisoren \(a,\ aa,\ a^3\) usw. implizit enthalten.}.

\SourceLeaf{328}%
\par\noindent\hspace*{\parindent} Bei der obigen Entwicklung wurde für \(Z\) nur vorausgesetzt, dass es eine von \(u\) abhängige veränderliche Größe ist, deren Ableitung \(\frac{\mathrm{d}Z}{\mathrm{d}u}=z\) durch irgendeine Funktion von \(X\) und \(Y\) ausgedrückt wird. Deshalb kann man die gefundenen Ergebnisse unmittelbar auf jede andere veränderliche Größe übertragen, für die dieselben Voraussetzungen gelten, insbesondere auf \(X\) oder \(Y\) selbst. Man muss nur anstelle von \(L,\mathrm{L},l\) und den verschieden markierten Formen von \(\mathrm{h}\) entsprechend \(T,\mathrm{T},t\) und die verschiedenen Formen von \(\mathrm{f}\) oder \(B,\mathrm{B},b\) und die verschiedenen Formen von \(\mathrm{g}\) einsetzen. Gleichung (4), von der hier sonst kein direkter Gebrauch gemacht wird, liefert zunächst die folgenden beiden Gleichungen, die ebenfalls bis zur vierten Ordnung ausschließlich genau sind.
\[
\begin{aligned}
T&=\mathrm{T}+\tfrac18(\mathrm{ff}^{\prime}+\mathrm{f}^{\prime\prime}\mathrm{g})rr\\
B&=\mathrm{B}+\tfrac18(\mathrm{fg}^{\prime}+\mathrm{gg}^{\prime\prime})rr
\end{aligned}
\]
Daraus folgt zunächst, dass sich \(h\) und \(\mathrm{h}\) als Werte von \(z\), je nachdem, ob man \(T\) und \(B\) oder \(\mathrm{T}\) und \(\mathrm{B}\) für \(X\) und \(Y\) einsetzt, um eine Größe zweiter Ordnung unterscheiden. Dieser Unterschied wird bis zur vierten Ordnung ausschließlich genau durch die Formel bestimmt
\[
h=\mathrm{h}+\tfrac18(\mathrm{ff}^{\prime}+\mathrm{f}^{\prime\prime}\mathrm{g})rr\mathord{.}(\tfrac{\mathrm{d}z}{\mathrm{d}X})+\tfrac18(\mathrm{fg}^{\prime}+\mathrm{gg}^{\prime\prime})rr(\tfrac{\mathrm{d}z}{\mathrm{d}Y})
\]
wobei für die partiellen Ableitungen \((\frac{\mathrm{d}z}{\mathrm{d}X})\) und \((\frac{\mathrm{d}z}{\mathrm{d}Y})\) oder \(z^{\prime},z^{\prime\prime}\) ihre bestimmten Werte bei \(X=\mathrm{T},\ Y=\mathrm{B}\) einzusetzen sind, nämlich \(\mathrm{h}^{\prime}\) und \(\mathrm{h}^{\prime\prime}\). Es gilt also mit Genauigkeit bis zur vierten Ordnung
\[
\mathrm{h}=h-\tfrac18(\mathrm{ff^{\prime}h}^{\prime}+\mathrm{fg^{\prime}h}^{\prime\prime}+\mathrm{f^{\prime\prime}gh}^{\prime}+\mathrm{gg^{\prime\prime}h}^{\prime\prime})rr
\]
und durch Einsetzen dieses Werts in Gleichung (5) erhält man mit Genauigkeit bis zur fünften Ordnung ausschließlich
\[
\begin{aligned}
l={}&-hr+\tfrac1{24}(2\mathrm{ff^{\prime}h}^{\prime}+2\mathrm{fg^{\prime}h}^{\prime\prime}+2\mathrm{f^{\prime\prime}gh}^{\prime}+2\mathrm{gg^{\prime\prime}h}^{\prime\prime}\\
&\qquad-\mathrm{ffh}^{\prime\prime\prime}-2\mathrm{fgh}^{\prime\prime\prime\prime}-\mathrm{ggh}^{\mathrm{v}})r^3
\end{aligned}
\]

\indent Aus denselben Gründen, aus denen sich \(\mathrm{h}\) von \(h\) unterscheidet, werden sich auch \(\mathrm{f},\mathrm{f}^{\prime},\mathrm{f}^{\prime\prime}\) usw., \(\mathrm{g},\mathrm{g}^{\prime},\mathrm{g}^{\prime\prime}\) usw. und \(\mathrm{h}^{\prime},\mathrm{h}^{\prime\prime}\) usw. von \(f,f^{\prime},f^{\prime\prime}\) usw., \(g,g^{\prime},g^{\prime\prime}\) usw. und \(h^{\prime},h^{\prime\prime}\) usw. jeweils um Größen zweiter Ordnung unterscheiden. Im gerade angegebenen Ausdruck für \(l\) kann man daher die ersteren Größen durch die letzteren ersetzen, ohne die Genauigkeit zu verringern. Es gilt also ebenfalls mit Genauigkeit bis zur fünften Ordnung ausschließlich

\SourceLeaf{329}%
\[
\begin{aligned}
l={}&-hr+\tfrac1{24}(2ff^{\prime}h^{\prime}+2f^{\prime\prime}gh^{\prime}+2fg^{\prime}h^{\prime\prime}+2gg^{\prime\prime}h^{\prime\prime}\\
&\qquad-ffh^{\prime\prime\prime}-2fgh^{\prime\prime\prime\prime}-ggh^{\mathrm{v}})r^3\ .\ .\quad(6)
\end{aligned}
\]
Nach der obigen Bemerkung darf man nun auch in dieser Gleichung \(l\) durch \(t\) oder durch \(b\) ersetzen, sofern man
\[
\begin{array}{rl}
\text{anstatt}&h,\ h^{\prime},\ h^{\prime\prime},\ h^{\prime\prime\prime},\ h^{\prime\prime\prime\prime},\ h^{\mathrm{v}}\\
\text{im erstern Falle}&f,\ f^{\prime},\ f^{\prime\prime},\ f^{\prime\prime\prime},\ f^{\prime\prime\prime\prime},\ f^{\mathrm{v}}\\
\text{und im andern}&g,\ g^{\prime},\ g^{\prime\prime},\ g^{\prime\prime\prime},\ g^{\prime\prime\prime\prime},\ g^{\mathrm{v}}
\end{array}
\]
einsetzt. Damit ergibt sich
\[
\begin{aligned}
t={}&-fr+\tfrac1{24}(2ff^{\prime}f^{\prime}+2f^{\prime}f^{\prime\prime}g+2ff^{\prime\prime}g^{\prime}+2f^{\prime\prime}gg^{\prime\prime}\\
&\qquad-fff^{\prime\prime\prime}-2ff^{\prime\prime\prime\prime}g-f^{\mathrm{v}}gg)r^3\ .\ .\quad(7)\\
b={}&-gr+\tfrac1{24}(2ff^{\prime}g^{\prime}+2f^{\prime\prime}gg^{\prime}+2fg^{\prime}g^{\prime\prime}+2gg^{\prime\prime}g^{\prime\prime}\\
&\qquad-ffg^{\prime\prime\prime}-2fgg^{\prime\prime\prime\prime}-ggg^{\mathrm{v}})r^3\ .\ .\quad(8)
\end{aligned}
\]

\Article{28}
Die drei Formeln (6), (7), (8) enthalten bereits das Wesentliche zur Lösung unserer Aufgabe. Um sie zu vervollständigen, bleibt nur noch eine mechanische Rechnung, nämlich die Werte der verschiedenen Ableitungen herzuleiten und einzusetzen. Bei dieser Entwicklung schreiben wir gleich anstelle der unbestimmten Werte \(x,x^{\prime}\) usw., \(y\) usw. die zu \(X=T,\ Y=B\) gehörigen bestimmten Werte \(f,f^{\prime}\) usw., \(g\) usw. Setzen wir zur Abkürzung noch
\[
\begin{aligned}
\cos B&=c\\
\sin B&=s\\
\BareRoot{(1-ee\sin B^2)}&=k
\end{aligned}
\]
so erhalten wir die folgenden achtzehn Werte
\[
\begin{aligned}
f&=-\frac{k\sin T}{ac}\mathord{.}s\\
f^{\prime}&=-\frac{k\cos T}{ac}\mathord{.}s\\
f^{\prime\prime}&=-\frac{\sin T}{akcc}\mathord{.}(1-2eess+ees^4)\\
f^{\prime\prime\prime}&=+\frac{k\sin T}{ac}\mathord{.}s\\
f^{\prime\prime\prime\prime}&=-\frac{\cos T}{akcc}\mathord{.}(1-2eess+ees^4)\\
f^{\mathrm{v}}&=-\frac{\sin T}{ak^3c^3}\mathord{.}((2-3ee)s+(ee+2e^4)s^3-(2ee+e^4)s^5+e^4s^7)
\end{aligned}
\]

\SourceLeaf{330}%
\[
\begin{aligned}
g&=-\frac{k^3\cos T}{a(1-ee)}\\
g^{\prime}&=+\frac{k^3\sin T}{a(1-ee)}\\
g^{\prime\prime}&=+\frac{3kee\cos T}{a(1-ee)}\mathord{.}cs\\
g^{\prime\prime\prime}&=+\frac{k^3\cos T}{a(1-ee)}\\
g^{\prime\prime\prime\prime}&=-\frac{3kee\sin T}{a(1-ee)}\mathord{.}cs\\
g^{\mathrm{v}}&=+\frac{3ee\cos T}{a(1-ee)k}\mathord{.}(1-(2+2ee)ss+3ees^4)\\
h&=-\frac{k\sin T}{ac}\\
h^{\prime}&=-\frac{k\cos T}{ac}\\
h^{\prime\prime}&=-\frac{\sin T}{acck}\mathord{.}(1-ee)s\\
h^{\prime\prime\prime}&=+\frac{k\sin T}{ac}\\
h^{\prime\prime\prime\prime}&=-\frac{\cos T}{acck}\mathord{.}(1-ee)s\\
h^{\mathrm{v}}&=-\frac{(1-ee)\sin T}{ac^3k^3}\mathord{.}(1+ss-2ees^4)
\end{aligned}
\]

\Article{29}
Wir wollen nun die drei Gleichungen (7), (8), (6) in die folgende Form bringen
\[
\begin{aligned}
t&=-fr(1+Frr)\\
b&=-gr(1+Grr)\\
l&=-hr(1+Hrr)
\end{aligned}
\]
wobei
\[
\begin{aligned}
-fr&=\frac{k\sin T\mathord{.}\operatorname{tang}B}{a}\mathord{.}r\\
-gr&=\frac{k^3\cos T}{a(1-ee)}\mathord{.}r\\
-hr&=\frac{k\sin T}{a\cos B}\mathord{.}r
\end{aligned}
\]
der Reihe nach die bis zur dritten Ordnung ausschließlich genauen Näherungswerte von \(t,b,l\) sind. Zur Abkürzung sollen sie mit \(\tau,\beta,\lambda\) bezeichnet werden. Jede der Größen \(F,G,H\) ist eine Summe aus sieben Termen, nämlich

\SourceLeaf{331}%
\[
\begin{aligned}
F={}&-\tfrac1{12}f^{\prime}f^{\prime}-\frac{f^{\prime}f^{\prime\prime}g}{12f}-\tfrac1{12}f^{\prime\prime}g^{\prime}-\frac{f^{\prime\prime}gg^{\prime\prime}}{12f}+\tfrac1{24}ff^{\prime\prime\prime}+\tfrac1{12}f^{\prime\prime\prime\prime}g+\frac{f^{\mathrm{v}}gg}{24f}\\
G={}&-\frac{ff^{\prime}g^{\prime}}{12g}-\tfrac1{12}f^{\prime\prime}g^{\prime}-\frac{fg^{\prime}g^{\prime\prime}}{12g}-\tfrac1{12}g^{\prime\prime}g^{\prime\prime}+\frac{ffg^{\prime\prime\prime}}{24g}+\tfrac1{12}fg^{\prime\prime\prime\prime}+\tfrac1{24}gg^{\mathrm{v}}\\
H={}&-\frac{ff^{\prime}h^{\prime}}{12h}-\frac{f^{\prime\prime}gh^{\prime}}{12h}-\frac{fg^{\prime}h^{\prime\prime}}{12h}-\frac{gg^{\prime\prime}h^{\prime\prime}}{12h}+\frac{ffh^{\prime\prime\prime}}{24h}+\frac{fgh^{\prime\prime\prime\prime}}{12h}+\frac{ggh^{\mathrm{v}}}{24h}
\end{aligned}
\]

\Article{30}
Die Werte der sieben Bestandteile von \(F\) ergeben sich der Reihe nach
\[
\begin{aligned}
1)\quad&-\frac{kk\cos T^2}{12aacc}\mathord{.}ss\\
2)\quad&-\frac{kk\cos T^2}{12aa(1-ee)cc}\mathord{.}(1-2eess+ees^4)\\
3)\quad&+\frac{kk\sin T^2}{12aa(1-ee)cc}\mathord{.}(1-2eess+ees^4)\\
4)\quad&+\frac{eekk\cos T^2}{4aa(1-ee)^2}\mathord{.}(1-2eess+ees^4)\\
5)\quad&-\frac{kk\sin T^2}{24aacc}\mathord{.}ss\\
6)\quad&+\frac{kk\cos T^2}{12aa(1-ee)cc}\mathord{.}(1-2eess+ees^4)\\
7)\quad&+\frac{kk\cos T^2}{24aa(1-ee)^2cc}\mathord{.}(2-3ee+(ee+2e^4)ss-(2ee+e^4)s^4)
\end{aligned}
\]
Hier heben sich die Bestandteile 2 und 6 gegenseitig auf. Die Bestandteile 1, 4 und 7 ergeben zusammen
\[
+\frac{kk\cos T^2}{24aa(1-ee)^2}\mathord{.}(2+3ee+(2ee-12e^4)ss+5e^4s^4)
\]
die Bestandteile 3 und 5 dagegen
\[
+\frac{kk\sin T^2}{24aa(1-ee)cc}\mathord{.}(2-(1+3ee)ss+2ees^4)
\]
oder, da \(2-(1+3ee)ss+2ees^4\) mit \(2cckk+(1-ee)ss\) identisch ist,
\[
+\frac{k^4\sin T^2}{12aa(1-ee)}+\frac{kk\sin T^2}{24aacc}\mathord{.}ss
\]
Ersetzt man nun noch \(\frac{k^4\sin T^2}{12aa(1-ee)}\) durch
\[
\frac{k^4}{12aa(1-ee)}-\frac{k^4\sin T^2}{12aa(1-ee)}
\]
und fasst alles zusammen, so erhält man
\begingroup\fontsize{10}{12}\selectfont
\[
F=\frac{k^4}{12aa(1-ee)}+\frac{kk\sin T^2\operatorname{tang}B^2}{24aa}+\frac{kk\cos T^2}{24aa(1-ee)^2}\mathord{.}(5ee+(4ee-14e^4)ss+5e^4s^4)
\]
\endgroup

\SourceLeaf{332}%
und daraus gemäß \(t=\tau(1+Frr)\),
\[
\begin{aligned}
t=\tau\{1+\frac{k^4}{12aa(1-ee)}\mathord{.}rr+\tfrac1{24}\tau\tau\\
{}+\frac1{24k^4}(5ee+(4ee-14e^4)ss+5e^4s^4)\beta\beta\}\quad .\ .\quad(9)
\end{aligned}
\]
\Article{31}
Für die sieben Bestandteile von \(G\) ergeben sich die folgenden Werte
\[
\begin{aligned}
1)\quad&+\frac{kk\sin T^2}{12aacc}\mathord{.}ss\\
2)\quad&+\frac{kk\sin T^2}{12aa(1-ee)cc}\mathord{.}(1-2eess+ees^4)\\
3)\quad&-\frac{eekk\sin T^2}{4aa(1-ee)}\mathord{.}ss\\
4)\quad&-\frac{3e^4kk\cos T^2}{4aa(1-ee)^2}\mathord{.}ccss\\
5)\quad&-\frac{kk\sin T^2}{24aacc}\mathord{.}ss\\
6)\quad&+\frac{eekk\sin T^2}{4aa(1-ee)}\mathord{.}ss\\
7)\quad&-\frac{eekk\cos T^2}{8aa(1-ee)^2}\mathord{.}(1-(2+2ee)ss+3ees^4)
\end{aligned}
\]
Hier heben sich die Teile 3 und 6 gegenseitig auf. Fasst man von den übrigen Teilen 1, 2 und 5 einerseits und 4 und 7 andererseits zusammen, so erhält man
\[
\begin{aligned}
&+\frac{kk\sin T^2}{24aa(1-ee)cc}\mathord{.}(2+(1-5ee)ss+2ees^4)\\
&-\frac{eekk\cos T^2}{8aa(1-ee)^2}\mathord{.}(1-(2-4ee)ss-3ees^4)
\end{aligned}
\]
Da \(2+(1-5ee)ss+2ees^4\) mit \(2cckk+3(1-ee)ss\) identisch ist, geht das erste Glied über in
\[
\frac{k^4\sin T^2}{12aa(1-ee)}+\frac{kk\sin T^2}{8aacc}\mathord{.}ss
\]
Zerlegen wir hier \(\frac{k^4\sin T^2}{12aa(1-ee)}\) in \(\frac{k^4}{12aa(1-ee)}-\frac{kk\cos T^2}{12aa(1-ee)}\mathord{.}(1-eess)\), so ergibt die Zusammenfassung aller Teile
\[
\begin{aligned}
G={}&\frac{k^4}{12aa(1-ee)}+\frac{kk\sin T^2\operatorname{tang}B^2}{8aa}\\
&-\frac{kk\cos T^2}{24aa(1-ee)^2}\mathord{.}(2+ee-(8ee-14e^4)ss-9e^4s^4)
\end{aligned}
\]
und daraus gemäß \(b=\beta(1+Grr)\),
\[
\begin{aligned}
b=\beta\{1+\frac{k^4}{12aa(1-ee)}\mathord{.}rr+\tfrac18\tau\tau\\
{}-\frac1{24k^4}\mathord{.}(2+ee-(8ee-14e^4)ss-9e^4s^4)\beta\beta\}\quad .\ .\quad(10)
\end{aligned}
\]

\SourceLeaf{333}%
\Article{32}
Schließlich ergeben sich für die sieben Bestandteile von \(H\) die folgenden Werte
\[
\begin{aligned}
1)\quad&-\frac{kk\cos T^2}{aacc}\mathord{.}ss\\
2)\quad&-\frac{kk\cos T^2}{12aa(1-ee)cc}\mathord{.}(1-2eess+ees^4)\\
3)\quad&+\frac{kk\sin T^2}{12aacc}\mathord{.}ss\\
4)\quad&+\frac{eekk\cos T^2}{4aa(1-ee)}\mathord{.}ss\\
5)\quad&-\frac{kk\sin T^2}{24aacc}\mathord{.}ss\\
6)\quad&+\frac{kk\cos T^2}{12aacc}\mathord{.}ss\\
7)\quad&+\frac{kk\cos T^2}{24aa(1-ee)cc}\mathord{.}(1+ss-2ees^4)
\end{aligned}
\]
Die Glieder 1 und 6 heben sich gegenseitig auf. Fasst man die übrigen zusammen, so erhält man
\[
H=\frac{kk\sin T^2}{24aacc}\mathord{.}ss-\frac{kk\cos T^2}{24aa(1-ee)}\mathord{.}(1-10eess)
\]
woraus sich gemäß \(l=\lambda(1+Hrr)\) ergibt
\[
l=\lambda(1+\tfrac1{24}\tau\tau-\frac{1-ee}{24k^4}\mathord{.}(1-10eess)\beta\beta)\quad .\ .\ .\ .\ .\ .\quad(11)
\]

Die Formeln 9, 10, 11, die die Lösung unserer Aufgabe enthalten, unterscheiden sich von den Formeln III, II, I (Art. 25, 24, 23) nur darin, dass in den ersteren innerhalb der Klammern \(\tau\) und \(\beta\) dort stehen, wo in den letzteren \(t\) und \(b\) stehen. Wie man leicht sieht, entstehen dadurch in den Endergebnissen nur Unterschiede fünfter Ordnung. Da die ersteren Formeln, wie aus ihrer Herleitung hervorgeht, bis zur fünften Ordnung (diese ausgenommen) genau sind, ist bewiesen, dass auch die nach der ersten Methode gefundenen Formeln I, II, III (Art. 23---25) dieselbe Genauigkeit besitzen.

\Needspace{6\baselineskip}
\Article{33}
Für die numerische Berechnung wird man die Formeln 9, 10, 11 vorzugsweise in die folgende logarithmische Form bringen, bei der der Grad der Genauigkeit offensichtlich unverändert bleibt. Dabei bezeichnet \(M\) den Modulus des gewählten Logarithmensystems.

\SourceLeaf{334}%
\[
\begin{aligned}
\log t={}&\log\tau+\frac{Mk^4}{12aa(1-ee)}\mathord{.}rr+\tfrac1{24}M\tau\tau\\
&+\frac M{24k^4}(5ee+(4ee-14e^4)ss+5e^4s^4)\beta\beta\\
\log b={}&\log\beta+\frac{Mk^4}{12aa(1-ee)}\mathord{.}rr+\tfrac18M\tau\tau\\
&-\frac M{24k^4}(2+ee-(8ee-14e^4)ss-9e^4s^4)\beta\beta\\
\log l={}&\log\lambda+\tfrac1{24}M\tau\tau-\frac{(1-ee)M}{24k^4}(1-10eess)\beta\beta
\end{aligned}
\]

Wie man leicht sieht, wird in allen bisher entwickelten Formeln vorausgesetzt, dass die Größen \(t,\tau,b,\beta,l,\lambda\) in Teilen des Radius ausgedrückt sind. Sollen diese Größen in Bogensekunden ausgedrückt und dieselben Bezeichnungen für sie beibehalten werden, so muss man den Formeln für \(\tau,\beta,\lambda\) (Art. 29) noch den Faktor \(\frac1\rho\) hinzufügen. In den Gleichungen 9, 10, 11 und den daraus abgeleiteten logarithmischen Gleichungen muss man dagegen den Gliedern, die \(\tau\tau\) oder \(\beta\beta\) enthalten, noch den Faktor \(\rho\rho\) hinzufügen. Dabei bezeichnet \(\rho\), wie schon in Art. 16 und 19, die Länge eines Bogens von einer Bogensekunde in Teilen des Radius. Behält man nun auch für \(\mu\) die oben verwendete Bedeutung bei, nämlich
\[
\mu=\tfrac1{12}M\rho\rho
\]
und schreibt zur Abkürzung
\[
\begin{aligned}
(1)&=\frac{k}{a\rho}\\
(2)&=\frac{k^3}{a(1-ee)\rho}\\
(3)&=\frac{Mk^4}{12aa(1-ee)}\\
(4)&=\frac{\mu}{2k^4}(5ee+(4ee-14e^4)ss+5e^4s^4)\\
(5)&=\frac{\mu}{2k^4}(2+ee-(8ee-14e^4)ss-9e^4s^4)\\
(6)&=\frac{(1-ee)\mu}{2k^4}(1-10eess)\\
(7)&=\tfrac12\mu
\end{aligned}
\]
so ist unsere Lösung in den folgenden sechs Formeln enthalten
\[
\begin{aligned}
\tau&=(1)r\sin T\operatorname{tang}B\\
\beta&=(2)r\cos T\\
\lambda&=(1)r\sin T\sec B\\
\log t&=\log\tau+(3)rr+(4)\beta\beta+(7)\tau\tau\\
\log b&=\log\beta+(3)rr-(5)\beta\beta+3(7)\tau\tau\\
\log l&=\log\lambda-(6)\beta\beta+(7)\tau\tau
\end{aligned}
\]

\SourceLeaf{335}%
\Article{34}
Von den sieben Koeffizienten (1), (2) usw. ist der letzte konstant. Es gilt
\[
\log(7)=7{,}6287228032(-20)
\]
und
\[
\log3(7)=8{,}1058440580(-20)
\]
Sobald man feste Werte für die Abmessungen des Ellipsoids gewählt hat, werden die übrigen Koeffizienten zu Funktionen der Breite \(B\). Man kann sie also in einer Tafel mit \(B\) als Argument zusammenstellen. Steht eine solche Tafel zur Verfügung, so ist die Rechnung nach dieser Methode für das Ellipsoid ebenso bequem wie für die Kugel.

Am Schluss dieser Abhandlung füge ich eine solche Tafel für die Zone von \(51^{0}\) bis \(54^{0}\) bei, in der die Werte von \(B\) in Schritten von einer Minute fortschreiten. Dazu bemerke ich Folgendes.

Die Tafel hängt von den Parametern des Ellipsoids nur insofern ab, als ihr eine bestimmte Abplattung oder ein bestimmter Wert von \(e\) zugrunde liegt. Es ist der Wert, den die letzte von \textsc{Bessel} ausgeführte Rechnung ergeben hat und der auch der Tafel zur ersten Abhandlung zugrunde liegt (siehe Art. 5). Damit der Zahlenwert von \(a\) nur von der Abplattung abhängt, dient als Einheit anstelle der Toise oder eines anderen willkürlichen Maßes der zehnmillionste Teil des Erdmeridians. Damit lässt sich \(a\) unmittelbar aus \(e\) bestimmen, und zwar mithilfe der Gleichung
\[
\begin{aligned}
\pi a(1-\tfrac14ee-\frac{1\mathord{.}3}{4\mathord{.}16}e^4-\frac{1\mathord{.}3\mathord{.}15}{4\mathord{.}16\mathord{.}36}e^6\\
{}-\frac{1\mathord{.}3\mathord{.}15\mathord{.}35}{4\mathord{.}16\mathord{.}36\mathord{.}64}e^8
-\frac{1\mathord{.}3\mathord{.}15\mathord{.}35\mathord{.}63}{4\mathord{.}16\mathord{.}36\mathord{.}64\mathord{.}100}e^{10}-\text{usw.})\\
=20000000
\end{aligned}
\]
deren Bildungsgesetz offensichtlich ist, oder mithilfe der gleichwertigen Gleichung
\[
a=\frac{20000000}{\pi}(1+\tfrac14ee+\tfrac7{64}e^4+\tfrac{15}{256}e^6+\tfrac{579}{16384}\mathord{.}e^8+\tfrac{1515}{65536}e^{10}+\text{usw.})
\]
Mit jenem Wert von \(e\) erhält man so die folgenden Ergebnisse.
\[
\begin{aligned}
a&=6376851{,}447\\
\log a&=6{,}8046062999
\end{aligned}
\]
Bei der Anwendung unserer Tafel muss selbstverständlich auch \(r\) zunächst in derselben Einheit ausgedrückt werden. Für diese Umrechnung muss man, ausgehend von dem Wert, den

\SourceLeaf{336}%
\textsc{Bessel} für \(a\) in Toisen angegeben hat (Art. 5), dem Logarithmus, falls \(r\) ursprünglich in Toisen ausgedrückt war, den folgenden Betrag hinzufügen
\[
0{,}2897827662
\]
oder, falls \(r\) ursprünglich in französischen gesetzlichen Metern angegeben war, vom Logarithmus den folgenden Betrag abziehen
\[
0{,}0000371638
\]

Die Glieder mit den Faktoren (3), (4) usw. lassen sich als Korrekturen auffassen, die aus den angenäherten Logarithmen \(\log\tau,\log\beta,\log\lambda\) die berichtigten Logarithmen \(\log t,\log b,\log l\) machen. Diese Korrekturen sind in allen Fällen, für die unsere Methode bestimmt ist, sehr kleine Dezimalbrüche. Da man jene Logarithmen in der Regel siebenstellig berechnet, ist es bequem, auch die Korrekturen unmittelbar in Einheiten der siebten Dezimalstelle zu erhalten. Dazu setzt man für die Koeffizienten (3), (4) usw. das Zehnmillionenfache der im vorigen Artikel angegebenen Werte ein oder erhöht ihre Logarithmen um sieben Einheiten. So sind sie in unserer Tafel angesetzt. Dementsprechend setzt man auch
\[
\begin{aligned}
\log(7)&=4{,}62872\ (-10)\\
\log3(7)&=5{,}10584\ (-10)
\end{aligned}
\]
Auch in dieser Form sind (3), (4), (5), (6) ebenso wie (1) und (2) noch echte Brüche, ihre Logarithmen also an sich negativ. In der Tafel stehen sie in der üblichen Form, indem für jeden Logarithmus zehn Einheiten geborgt sind.

\Article{35}
Alles, was oben (Art. 20) über die Lösung derselben Aufgabe auf der Kugeloberfläche gesagt wurde, gilt fast unverändert und mit nur geringfügigen Anpassungen auch für die Anwendung unserer Formeln auf die zu Beginn dieser Abhandlung gestellte Aufgabe. Die tatsächlich gegebenen Größen, nämlich die Breite und das Azimut am ersten Ort, bezeichne man mit \(B^{0}\) und \(T^{0}\). Zunächst geht man von einem Näherungswert für \(T\) aus (wenn sonst keine Angaben vorliegen, kann man dafür %

\SourceLeaf{337}%
\(T^{0}\) ansetzen) und rechnet nach den vier Formeln
\[
\begin{aligned}
\varbeta&=(2)r\cos T\\
B&=B^{0}-\tfrac12\varbeta\\
\tau&=(1)r\sin T\operatorname{tang}B\\
T&=T^{0}-\tfrac12\tau
\end{aligned}
\]
Den Wert von (2) sollte man der Tafel mit dem Argument \(B\) entnehmen. Beim ersten Mal kann man das Argument \(B^{0}\) verwenden, sofern man nicht glaubt, einen genaueren Wert von \(B\) durch Schätzung vorwegnehmen zu können. Den Wert von (1) entnimmt man der Tafel mit dem gerade gefundenen Wert von \(B\).

Man wiederholt dieselbe Rechnung mit dem durch die vierte Gleichung gefundenen Wert von \(T\) und entnimmt (1) und (2) mit dem bereits verbesserten \(B\) der Tafel. Falls nötig, wiederholt man die Rechnung erneut, bis das Ergebnis stabil bleibt, also bis man durch die vierte Formel denselben Wert von \(T\) erhält, von dem man zuletzt ausgegangen ist. Für alle diese Rechnungen verwendet man nur fünfstellige Logarithmen.

Bei den weiteren Wiederholungen rechnet man mit siebenstelligen Logarithmen, bezieht die logarithmischen Korrekturen von \(\log\tau\) und \(\log\beta\) mit ein und setzt \(B=B^{0}-\tfrac12b,\ T=T^{0}-\tfrac12t\). Erst wenn auch diese Rechnung stabile Ergebnisse geliefert hat, berechnet man \(\lambda\) und \(l\) nach den Formeln am Schluss von Artikel 33. Zur Erläuterung dieser Vorschriften folgen hier die wichtigsten Schritte eines Beispiels, das wie oben in Artikel 20 bei der Rechnung auf der Kugel von der Dreiecksseite Brocken-Inselsberg ausgeht.

Bei der Rechnung auf dem Ellipsoid beträgt die Breite des Brockens
\[
=51^{0}\ 48^{\prime}\ 1^{\prime\prime}\ 9294=B^{0}
\]
und das Azimut der Seite Brocken-Inselsberg beträgt
\[
=5^{0}\ 42^{\prime}\ 21^{\prime\prime}\ 7699=T^{0}
\]
Der Logarithmus der Dreiecksseite in Toisen stimmt bis zur siebten Dezimalstelle mit dem in der konformen Abbildung auf der Kugeloberfläche überein, nämlich \(=4{,}7353929\). In der Einheit, die unserer Hilfstafel zugrunde liegt, ist somit \(\log r=5{,}0251757\).

\SourceLeaf{338}%
\par\indent Für die erste Näherung setzt man \(T=5^{0}\ 42^{\prime}\ 22^{\prime\prime}\) und liest in der Tafel zum Argument \(51^{0}\ 48^{\prime}\) den logarithmischen Wert \((2)=8{,}51004\) ab. So erhält man \(\varbeta=3412^{\prime\prime},\ B=51^{0} 19^{\prime}36^{\prime\prime}\). Setzt man damit \(\log(1)=8{,}50893\), so erhält man \(\tau=425\) und \(T=5^{0}\ 38^{\prime}\ 49^{\prime\prime}\). Eine neue Rechnung mit diesem Wert, bei der man mit dem zuvor gefundenen Wert von \(B\) nun \(\log(2)=8{,}51007\) setzt, ergibt
\[
\varbeta=3413^{\prime\prime},\quad B=51^{0}\ 19^{\prime}\ 35^{\prime\prime},\quad\tau=420^{\prime\prime}\ 5,\quad T=5^{0}\ 38^{\prime}\ 51^{\prime\prime}\ 5
\]
Mit dem gefundenen Wert von \(B\) entnimmt man der Tafel
\[
\begin{aligned}
\log(1)&=8{,}5089337\\
\log(2)&=8{,}5100716\\
\log(3)&=1{,}94876\\
\log(4)&=3{,}32553\\
\log(5)&=4{,}92770\\
\log(6)&=4{,}61132
\end{aligned}
\]
Mit \(T=5^{0}\ 38^{\prime}\ 51^{\prime\prime}\ 5\) erhält man zunächst \(\log\varbeta=3{,}5331341\) oder \(\varbeta=3412^{\prime\prime}\ 983\). Setzt man nochmals \(\varbeta\) statt \(b\) ein, erhält man \(B=51^{0} 19^{\prime}35^{\prime\prime}\ 4379\). Damit ergibt sich ferner \(\log\tau=2{,}6238475\). Als Nächstes findet man in Einheiten der siebten Dezimalstelle
\[
\begin{aligned}
(3)rr&=99{,}80\\
(4)\beta\beta&=2{,}46\\
(5)\beta\beta&=98{,}62\\
(6)\beta\beta&=47{,}60\\
3(7)\tau\tau&=2{,}26\\
(7)\tau\tau&=0{,}75
\end{aligned}
\]
und damit die logarithmischen Korrekturen
\[
\begin{aligned}
\text{von}\quad\log\beta\quad .\ .\ .\ .\ .\quad&+\phantom{10}3\\
\log\tau\quad .\ .\ .\ .\ .\quad&+103\\
\log\lambda\quad .\ .\ .\ .\ .\quad&-\phantom{1}47
\end{aligned}
\]
Man hätte diese Rechnung auch schon mit den früheren Werten von \(\log\beta\) und \(\log\tau\) durchführen können und hätte dasselbe Ergebnis erhalten. Dann hätten sich mit \(\log b=3{,}5331344\) sofort die Werte \(b=3412^{\prime\prime}\ 985\) und \(B=51^{0} 19^{\prime}35^{\prime\prime}4369\)

\SourceLeaf{339}%
ergeben. Auf \(\log\tau\) hat das keinen Einfluss, sodass wir \(\log t=2{,}6238578,\ t=420^{\prime\prime}\ 5889,\ T=5^{0} 38^{\prime}51^{\prime\prime}4755\) erhalten. Würde man die Rechnung mit diesem Wert von \(T\) noch einmal durchführen, so bliebe \(B\) unverändert. Für \(\log\tau\) erhielte man \(2{,}6238470\), also \(\log t=2{,}6238573,\ t=420^{\prime\prime}\ 5884\) und damit \(T=5^{0} 38^{\prime}51^{\prime\prime}4757\). Eine weitere Rechnung mit diesem Wert würde gar keine Änderung mehr ergeben. Offenbar hätte man bereits beim vorigen Ergebnis stehen bleiben können, da bei siebenstelligen Logarithmen die vierte Dezimalstelle der Sekunde noch um eine oder einige Einheiten schwanken kann. Das Endergebnis lautet also
\[
\begin{gathered}
\text{Breite von Inselsberg}=B^{0}-b=50^{0}\ 51^{\prime}\ 8^{\prime\prime}\ 9444\\
\text{Azimut der Seite Inselsberg-Brocken}=180^{0}+T^{0}-t\\
=185^{0}\ 35^{\prime}\ 21^{\prime\prime}\ 1815
\end{gathered}
\]
Für den Längenunterschied findet man schließlich
\[
\begin{aligned}
\log\lambda&=2{,}7313519\\
\log l&=2{,}7313472\\
l&=538^{\prime\prime}7002=0^{0}\ 8^{\prime}\ 58^{\prime\prime}\ 7002
\end{aligned}
\]

Die Bemerkungen am Schluss von Artikel 20 brauchen hier nicht wiederholt zu werden, da sie auch hier ihre volle Gültigkeit behalten.
\par\medskip\centerline{\rule{.25\textwidth}{.3pt}}

\clearpage
\SourceLeaf{340}
\pdfbookmark[0]{Tafel.}{de-geodaesie2-tafel}\hypertarget{de-geodaesie2-tafel}{}\zlabel{de-geodaesie2-tafel}
\thispagestyle{empty}
\vspace*{.32\textheight}
\begin{center}\Large TAFEL.\end{center}
\clearpage

\clearpage
\SourceLeaf{342}
\begingroup
\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{5pt}
\GaussNewcommand{\arraystretch}{1.09}
\begin{center}
\begin{tabular}{||r||r|r|r|r|r|r||}
\hline\hline
\(B\)&\(\log(1)\)&\(\log(2)\)&\(\log(3)\)&\(\log(4)\)&\(\log(5)\)&\(\log(6)\)\\
\hline
\(51^{\circ}\ 0^{\prime}\) & \(8.5089417\) & \(8.5100959\) & \(1.94879\) & \(3.32421\) & \(4.92773\) & \(4.61145\)\\
\(1\) & \(13\) & \(47\) & \(79\) & \(27\) & \(73\) & \(45\)\\
\(2\) & \(09\) & \(34\) & \(79\) & \(34\) & \(73\) & \(44\)\\
\(3\) & \(05\) & \(22\) & \(79\) & \(41\) & \(72\) & \(43\)\\
\(4\) & \(8.5089401\) & \(8.5100909\) & \(78\) & \(48\) & \(72\) & \(43\)\\
\(5\) & \(8.5089397\) & \(8.5100897\) & \(78\) & \(55\) & \(72\) & \(42\)\\
\(6\) & \(93\) & \(85\) & \(78\) & \(61\) & \(72\) & \(41\)\\
\(7\) & \(88\) & \(72\) & \(78\) & \(68\) & \(72\) & \(41\)\\
\(8\) & \(84\) & \(60\) & \(78\) & \(75\) & \(72\) & \(40\)\\
\(9\) & \(80\) & \(47\) & \(78\) & \(82\) & \(71\) & \(39\)\\[3pt]
\(10\) & \(8.5089376\) & \(8.5100835\) & \(1.94877\) & \(3.32488\) & \(4.92771\) & \(4.61138\)\\
\(11\) & \(72\) & \(23\) & \(77\) & \(3.32495\) & \(71\) & \(38\)\\
\(12\) & \(68\) & \(8.5100810\) & \(77\) & \(3.32502\) & \(71\) & \(37\)\\
\(13\) & \(64\) & \(8.5100798\) & \(77\) & \(09\) & \(71\) & \(36\)\\
\(14\) & \(59\) & \(85\) & \(77\) & \(15\) & \(71\) & \(36\)\\
\(15\) & \(55\) & \(73\) & \(77\) & \(22\) & \(70\) & \(35\)\\
\(16\) & \(51\) & \(61\) & \(76\) & \(29\) & \(70\) & \(34\)\\
\(17\) & \(47\) & \(48\) & \(76\) & \(36\) & \(70\) & \(34\)\\
\(18\) & \(43\) & \(36\) & \(76\) & \(42\) & \(70\) & \(33\)\\
\(19\) & \(39\) & \(23\) & \(76\) & \(49\) & \(70\) & \(32\)\\[3pt]
\(20\) & \(8.5089335\) & \(8.5100711\) & \(1.94876\) & \(3.32556\) & \(4.92770\) & \(4.61132\)\\
\(21\) & \(31\) & \(8.5100699\) & \(76\) & \(63\) & \(69\) & \(31\)\\
\(22\) & \(26\) & \(86\) & \(75\) & \(69\) & \(69\) & \(30\)\\
\(23\) & \(22\) & \(74\) & \(75\) & \(76\) & \(69\) & \(29\)\\
\(24\) & \(18\) & \(61\) & \(75\) & \(83\) & \(69\) & \(29\)\\
\(25\) & \(14\) & \(49\) & \(75\) & \(90\) & \(69\) & \(28\)\\
\(26\) & \(10\) & \(37\) & \(75\) & \(3.32596\) & \(69\) & \(27\)\\
\(27\) & \(06\) & \(24\) & \(75\) & \(3.32603\) & \(68\) & \(27\)\\
\(28\) & \(8.5089302\) & \(12\) & \(74\) & \(10\) & \(68\) & \(26\)\\
\(29\) & \(8.5089298\) & \(8.5100600\) & \(74\) & \(17\) & \(68\) & \(25\)\\[3pt]
\(30\) & \(8.5089293\) & \(8.5100587\) & \(1.94874\) & \(3.32623\) & \(4.92768\) & \(4.61125\)\\
\(31\) & \(89\) & \(75\) & \(74\) & \(30\) & \(68\) & \(24\)\\
\(32\) & \(85\) & \(62\) & \(74\) & \(37\) & \(68\) & \(23\)\\
\(33\) & \(81\) & \(50\) & \(74\) & \(44\) & \(67\) & \(23\)\\
\(34\) & \(77\) & \(38\) & \(73\) & \(50\) & \(67\) & \(22\)\\
\(35\) & \(73\) & \(25\) & \(73\) & \(57\) & \(67\) & \(21\)\\
\(36\) & \(69\) & \(13\) & \(73\) & \(64\) & \(67\) & \(20\)\\
\(37\) & \(65\) & \(8.5100501\) & \(72\) & \(70\) & \(67\) & \(20\)\\
\(38\) & \(60\) & \(8.5100488\) & \(73\) & \(77\) & \(67\) & \(19\)\\
\(39\) & \(56\) & \(76\) & \(73\) & \(84\) & \(66\) & \(18\)\\[3pt]
\(40\) & \(8.5089252\) & \(8.5100463\) & \(1.94872\) & \(3.32691\) & \(4.92766\) & \(4.61118\)\\
\(41\) & \(48\) & \(51\) & \(72\) & \(3.32697\) & \(66\) & \(17\)\\
\(42\) & \(44\) & \(39\) & \(72\) & \(3.32704\) & \(66\) & \(16\)\\
\(43\) & \(40\) & \(26\) & \(72\) & \(11\) & \(66\) & \(16\)\\
\(44\) & \(36\) & \(14\) & \(72\) & \(17\) & \(66\) & \(15\)\\
\(45\) & \(32\) & \(0.5100402\) & \(72\) & \(24\) & \(65\) & \(14\)\\
\(46\) & \(27\) & \(8.5100389\) & \(71\) & \(31\) & \(65\) & \(14\)\\
\(47\) & \(23\) & \(77\) & \(71\) & \(37\) & \(65\) & \(13\)\\
\(48\) & \(19\) & \(65\) & \(71\) & \(44\) & \(65\) & \(12\)\\
\(49\) & \(15\) & \(52\) & \(71\) & \(51\) & \(65\) & \(11\)\\[3pt]
\(50\) & \(8.5089211\) & \(8.5100340\) & \(1.94871\) & \(3.32757\) & \(4.92765\) & \(4.61111\)\\
\hline\hline
\end{tabular}
\end{center}
\endgroup
\clearpage

\clearpage
\SourceLeaf{343}
\begingroup
\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{5pt}
\GaussNewcommand{\arraystretch}{1.09}
\begin{center}
\begin{tabular}{||r||r|r|r|r|r|r||}
\hline\hline
\(B\)&\(\log(1)\)&\(\log(2)\)&\(\log(3)\)&\(\log(4)\)&\(\log(5)\)&\(\log(6)\)\\
\hline
\(51^{\circ}\ 50^{\prime}\) & \(8.5089211\) & \(8.5100340\) & \(1.94871\) & \(3.32757\) & \(4.92765\) & \(4.61111\)\\
\(51\) & \(07\) & \(28\) & \(71\) & \(64\) & \(64\) & \(10\)\\
\(52\) & \(8.5089203\) & \(15\) & \(70\) & \(71\) & \(64\) & \(09\)\\
\(53\) & \(8.5089199\) & \(8.5100303\) & \(70\) & \(78\) & \(64\) & \(09\)\\
\(54\) & \(95\) & \(8.5100291\) & \(70\) & \(84\) & \(64\) & \(08\)\\
\(55\) & \(90\) & \(78\) & \(70\) & \(91\) & \(64\) & \(07\)\\
\(56\) & \(86\) & \(66\) & \(70\) & \(3.32798\) & \(64\) & \(07\)\\
\(57\) & \(82\) & \(54\) & \(70\) & \(3.32804\) & \(63\) & \(06\)\\
\(58\) & \(78\) & \(41\) & \(69\) & \(11\) & \(63\) & \(05\)\\
\(59\) & \(74\) & \(29\) & \(69\) & \(18\) & \(63\) & \(05\)\\[3pt]
\(52\ 0\) & \(8.5089170\) & \(8.5100217\) & \(1.94869\) & \(3.32824\) & \(4.92763\) & \(4.61104\)\\
\(1\) & \(66\) & \(8.5100204\) & \(69\) & \(31\) & \(63\) & \(03\)\\
\(2\) & \(62\) & \(8.5100192\) & \(69\) & \(38\) & \(63\) & \(02\)\\
\(3\) & \(58\) & \(80\) & \(69\) & \(44\) & \(62\) & \(02\)\\
\(4\) & \(53\) & \(67\) & \(68\) & \(51\) & \(62\) & \(01\)\\
\(5\) & \(49\) & \(55\) & \(68\) & \(58\) & \(62\) & \(00\)\\
\(6\) & \(45\) & \(43\) & \(68\) & \(64\) & \(62\) & \(4.61100\)\\
\(7\) & \(41\) & \(30\) & \(68\) & \(71\) & \(62\) & \(4.61099\)\\
\(8\) & \(37\) & \(18\) & \(68\) & \(78\) & \(62\) & \(98\)\\
\(9\) & \(33\) & \(8.5100106\) & \(68\) & \(84\) & \(61\) & \(98\)\\[3pt]
\(10\) & \(8.5089129\) & \(8.5100094\) & \(1.94868\) & \(3.32891\) & \(4.92761\) & \(4.61097\)\\
\(11\) & \(25\) & \(81\) & \(67\) & \(3.32898\) & \(61\) & \(96\)\\
\(12\) & \(21\) & \(69\) & \(67\) & \(3.32904\) & \(61\) & \(96\)\\
\(13\) & \(17\) & \(57\) & \(67\) & \(11\) & \(61\) & \(95\)\\
\(14\) & \(12\) & \(44\) & \(67\) & \(17\) & \(61\) & \(94\)\\
\(15\) & \(08\) & \(32\) & \(67\) & \(24\) & \(60\) & \(94\)\\
\(16\) & \(04\) & \(20\) & \(67\) & \(31\) & \(60\) & \(93\)\\
\(17\) & \(8.5089100\) & \(8.5100007\) & \(66\) & \(37\) & \(60\) & \(92\)\\
\(18\) & \(8.5089096\) & \(8.5099995\) & \(66\) & \(44\) & \(60\) & \(91\)\\
\(19\) & \(92\) & \(83\) & \(66\) & \(51\) & \(60\) & \(91\)\\[3pt]
\(20\) & \(8.5089088\) & \(8.5099971\) & \(1.94866\) & \(3.32957\) & \(4.92760\) & \(4.61090\)\\
\(21\) & \(84\) & \(58\) & \(66\) & \(64\) & \(59\) & \(89\)\\
\(22\) & \(80\) & \(46\) & \(66\) & \(71\) & \(59\) & \(89\)\\
\(23\) & \(76\) & \(34\) & \(65\) & \(77\) & \(59\) & \(88\)\\
\(24\) & \(71\) & \(21\) & \(65\) & \(84\) & \(59\) & \(87\)\\
\(25\) & \(67\) & \(8.5099909\) & \(65\) & \(90\) & \(59\) & \(87\)\\
\(26\) & \(63\) & \(8.5099897\) & \(65\) & \(3.32997\) & \(59\) & \(86\)\\
\(27\) & \(59\) & \(85\) & \(65\) & \(3.33004\) & \(58\) & \(85\)\\
\(28\) & \(55\) & \(72\) & \(65\) & \(10\) & \(58\) & \(85\)\\
\(29\) & \(51\) & \(60\) & \(64\) & \(17\) & \(58\) & \(84\)\\[3pt]
\(30\) & \(8.5089047\) & \(8.5099848\) & \(1.94864\) & \(3.33024\) & \(4.92758\) & \(4.61083\)\\
\(31\) & \(43\) & \(36\) & \(64\) & \(30\) & \(58\) & \(83\)\\
\(32\) & \(39\) & \(23\) & \(64\) & \(37\) & \(58\) & \(82\)\\
\(33\) & \(35\) & \(8.5099811\) & \(64\) & \(43\) & \(57\) & \(81\)\\
\(34\) & \(31\) & \(8.5099799\) & \(64\) & \(50\) & \(57\) & \(80\)\\
\(35\) & \(27\) & \(86\) & \(63\) & \(57\) & \(57\) & \(80\)\\
\(36\) & \(22\) & \(74\) & \(63\) & \(63\) & \(57\) & \(79\)\\
\(37\) & \(18\) & \(62\) & \(63\) & \(70\) & \(57\) & \(78\)\\
\(38\) & \(14\) & \(50\) & \(63\) & \(76\) & \(57\) & \(78\)\\
\(39\) & \(10\) & \(37\) & \(63\) & \(83\) & \(56\) & \(77\)\\[3pt]
\(40\) & \(8.5089006\) & \(8.5099725\) & \(1.94863\) & \(3.33090\) & \(4.92756\) & \(4.61076\)\\
\hline\hline
\end{tabular}
\end{center}
\endgroup
\clearpage

\clearpage
\SourceLeaf{344}
\begingroup
\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{5pt}
\GaussNewcommand{\arraystretch}{1.09}
\begin{center}
\begin{tabular}{||r||r|r|r|r|r|r||}
\hline\hline
\(B\)&\(\log(1)\)&\(\log(2)\)&\(\log(3)\)&\(\log(4)\)&\(\log(5)\)&\(\log(6)\)\\
\hline
\(52^{\circ}\ 40^{\prime}\) & \(8.5089006\) & \(8.5099725\) & \(1.94863\) & \(3.33090\) & \(4.92756\) & \(4.61076\)\\
\(41\) & \(8.5089002\) & \(13\) & \(62\) & \(3.33096\) & \(56\) & \(76\)\\
\(42\) & \(8.5088998\) & \(8.5099701\) & \(62\) & \(3.33103\) & \(56\) & \(75\)\\
\(43\) & \(94\) & \(8.5099688\) & \(62\) & \(09\) & \(56\) & \(74\)\\
\(44\) & \(90\) & \(76\) & \(62\) & \(16\) & \(56\) & \(74\)\\
\(45\) & \(86\) & \(64\) & \(62\) & \(22\) & \(55\) & \(73\)\\
\(46\) & \(82\) & \(52\) & \(62\) & \(29\) & \(55\) & \(72\)\\
\(47\) & \(78\) & \(40\) & \(61\) & \(36\) & \(55\) & \(72\)\\
\(48\) & \(73\) & \(27\) & \(61\) & \(42\) & \(55\) & \(71\)\\
\(49\) & \(69\) & \(15\) & \(61\) & \(49\) & \(55\) & \(70\)\\[3pt]
\(50\) & \(8.5088965\) & \(8.5099603\) & \(1.94861\) & \(3.33155\) & \(4.92755\) & \(4.61070\)\\
\(51\) & \(61\) & \(8.5099591\) & \(61\) & \(62\) & \(54\) & \(69\)\\
\(52\) & \(57\) & \(78\) & \(61\) & \(69\) & \(54\) & \(68\)\\
\(53\) & \(53\) & \(66\) & \(60\) & \(75\) & \(54\) & \(67\)\\
\(54\) & \(49\) & \(54\) & \(60\) & \(82\) & \(54\) & \(67\)\\
\(55\) & \(45\) & \(42\) & \(60\) & \(88\) & \(54\) & \(66\)\\
\(56\) & \(41\) & \(29\) & \(60\) & \(3.33195\) & \(54\) & \(65\)\\
\(57\) & \(37\) & \(17\) & \(60\) & \(3.33201\) & \(53\) & \(65\)\\
\(58\) & \(33\) & \(8.5099505\) & \(60\) & \(08\) & \(53\) & \(64\)\\
\(59\) & \(29\) & \(8.5099493\) & \(59\) & \(14\) & \(53\) & \(63\)\\[3pt]
\(53\ 0\) & \(8.5088925\) & \(8.5099481\) & \(1.94859\) & \(3.33221\) & \(4.92753\) & \(4.61063\)\\
\(1\) & \(20\) & \(68\) & \(59\) & \(28\) & \(53\) & \(62\)\\
\(2\) & \(16\) & \(56\) & \(59\) & \(34\) & \(53\) & \(61\)\\
\(3\) & \(12\) & \(44\) & \(59\) & \(41\) & \(52\) & \(61\)\\
\(4\) & \(08\) & \(32\) & \(59\) & \(47\) & \(52\) & \(60\)\\
\(5\) & \(04\) & \(20\) & \(59\) & \(54\) & \(52\) & \(59\)\\
\(6\) & \(8.5088900\) & \(8.5099407\) & \(58\) & \(60\) & \(52\) & \(59\)\\
\(7\) & \(8.5088896\) & \(8.5099395\) & \(58\) & \(67\) & \(52\) & \(58\)\\
\(8\) & \(92\) & \(83\) & \(58\) & \(73\) & \(52\) & \(57\)\\
\(9\) & \(88\) & \(71\) & \(58\) & \(80\) & \(51\) & \(57\)\\[3pt]
\(10\) & \(8.5088884\) & \(8.5099359\) & \(1.94858\) & \(3.33286\) & \(4.92751\) & \(4.61056\)\\
\(11\) & \(80\) & \(46\) & \(58\) & \(93\) & \(51\) & \(55\)\\
\(12\) & \(76\) & \(34\) & \(57\) & \(3.33299\) & \(51\) & \(54\)\\
\(13\) & \(72\) & \(22\) & \(57\) & \(3.33306\) & \(51\) & \(54\)\\
\(14\) & \(68\) & \(8.5099310\) & \(57\) & \(13\) & \(51\) & \(53\)\\
\(15\) & \(64\) & \(8.5099298\) & \(57\) & \(19\) & \(51\) & \(52\)\\
\(16\) & \(60\) & \(86\) & \(57\) & \(26\) & \(50\) & \(52\)\\
\(17\) & \(55\) & \(73\) & \(57\) & \(32\) & \(50\) & \(51\)\\
\(18\) & \(51\) & \(61\) & \(56\) & \(39\) & \(50\) & \(50\)\\
\(19\) & \(47\) & \(49\) & \(56\) & \(45\) & \(50\) & \(50\)\\[3pt]
\(20\) & \(8.5088843\) & \(8.5099237\) & \(1.94856\) & \(3.33352\) & \(4.92750\) & \(4.61049\)\\
\(21\) & \(39\) & \(25\) & \(56\) & \(58\) & \(50\) & \(48\)\\
\(22\) & \(35\) & \(13\) & \(56\) & \(65\) & \(49\) & \(48\)\\
\(23\) & \(31\) & \(8.5099200\) & \(56\) & \(71\) & \(49\) & \(47\)\\
\(24\) & \(27\) & \(8.5099188\) & \(55\) & \(78\) & \(49\) & \(46\)\\
\(25\) & \(23\) & \(76\) & \(55\) & \(84\) & \(49\) & \(46\)\\
\(26\) & \(19\) & \(64\) & \(55\) & \(91\) & \(49\) & \(45\)\\
\(27\) & \(15\) & \(52\) & \(55\) & \(3.33397\) & \(49\) & \(44\)\\
\(28\) & \(11\) & \(40\) & \(55\) & \(3.33404\) & \(48\) & \(44\)\\
\(29\) & \(07\) & \(27\) & \(55\) & \(10\) & \(48\) & \(43\)\\[3pt]
\(30\) & \(8.5088803\) & \(8.5099115\) & \(1.94854\) & \(3.33417\) & \(4.92748\) & \(4.61042\)\\
\hline\hline
\end{tabular}
\end{center}
\endgroup
\clearpage

\clearpage
\SourceLeaf{345}
\begingroup
\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{5pt}
\GaussNewcommand{\arraystretch}{1.09}
\begin{center}
\begin{tabular}{||r||r|r|r|r|r|r||}
\hline\hline
\(B\)&\(\log(1)\)&\(\log(2)\)&\(\log(3)\)&\(\log(4)\)&\(\log(5)\)&\(\log(6)\)\\
\hline
\(53^{\circ}\ 30^{\prime}\) & \(8.5088803\) & \(8.5099115\) & \(1.94854\) & \(3.33417\) & \(4.92748\) & \(4.61042\)\\
\(31\) & \(8.5088799\) & \(8.5099103\) & \(54\) & \(23\) & \(48\) & \(42\)\\
\(32\) & \(95\) & \(8.5099091\) & \(54\) & \(30\) & \(48\) & \(41\)\\
\(33\) & \(91\) & \(79\) & \(54\) & \(36\) & \(48\) & \(40\)\\
\(34\) & \(87\) & \(67\) & \(54\) & \(43\) & \(47\) & \(39\)\\
\(35\) & \(83\) & \(55\) & \(54\) & \(49\) & \(47\) & \(39\)\\
\(36\) & \(78\) & \(42\) & \(53\) & \(56\) & \(47\) & \(38\)\\
\(37\) & \(74\) & \(30\) & \(53\) & \(62\) & \(47\) & \(37\)\\
\(38\) & \(70\) & \(18\) & \(53\) & \(69\) & \(47\) & \(37\)\\
\(39\) & \(66\) & \(8.5099006\) & \(53\) & \(75\) & \(47\) & \(36\)\\[3pt]
\(40\) & \(8.5088762\) & \(8.5098994\) & \(1.94853\) & \(3.33481\) & \(4.92746\) & \(4.61035\)\\
\(41\) & \(58\) & \(82\) & \(53\) & \(88\) & \(46\) & \(35\)\\
\(42\) & \(54\) & \(70\) & \(53\) & \(3.33494\) & \(46\) & \(34\)\\
\(43\) & \(50\) & \(58\) & \(52\) & \(3.33501\) & \(46\) & \(33\)\\
\(44\) & \(46\) & \(45\) & \(52\) & \(07\) & \(46\) & \(33\)\\
\(45\) & \(42\) & \(33\) & \(52\) & \(14\) & \(46\) & \(32\)\\
\(46\) & \(38\) & \(21\) & \(52\) & \(20\) & \(45\) & \(31\)\\
\(47\) & \(34\) & \(8.5098909\) & \(52\) & \(27\) & \(45\) & \(31\)\\
\(48\) & \(30\) & \(8.5098897\) & \(52\) & \(33\) & \(45\) & \(30\)\\
\(49\) & \(26\) & \(85\) & \(51\) & \(40\) & \(45\) & \(29\)\\[3pt]
\(50\) & \(8.5088722\) & \(8.5098873\) & \(1.94851\) & \(3.33546\) & \(4.92745\) & \(4.61029\)\\
\(51\) & \(18\) & \(61\) & \(51\) & \(53\) & \(45\) & \(28\)\\
\(52\) & \(14\) & \(49\) & \(51\) & \(59\) & \(44\) & \(27\)\\
\(53\) & \(10\) & \(36\) & \(51\) & \(65\) & \(44\) & \(27\)\\
\(54\) & \(06\) & \(24\) & \(51\) & \(72\) & \(44\) & \(26\)\\
\(55\) & \(8.5088702\) & \(12\) & \(50\) & \(78\) & \(44\) & \(25\)\\
\(56\) & \(8.5088698\) & \(8.5098800\) & \(50\) & \(85\) & \(44\) & \(25\)\\
\(57\) & \(94\) & \(8.5098788\) & \(50\) & \(91\) & \(44\) & \(24\)\\
\(58\) & \(90\) & \(76\) & \(50\) & \(3.33598\) & \(43\) & \(23\)\\
\(59\) & \(86\) & \(64\) & \(50\) & \(3.33604\) & \(43\) & \(23\)\\[3pt]
\(54^{\circ}\ 0\) & \(8.5088682\) & \(8.5098752\) & \(1.94850\) & \(3.33611\) & \(4.92743\) & \(4.61022\)\\
\multicolumn{7}{||c||}{\rule{0pt}{140pt}}\\
\hline\hline
\end{tabular}
\end{center}
\endgroup
\clearpage

\fancyhead[L]{\small ANZEIGEN.}
\SourceLeaf{346}
\pdfbookmark[0]{Anzeigen. Disquisitiones generales circa superficies curvas.}{de-anzeigen-curvas}\hypertarget{de-anzeigen-curvas}{}\zlabel{de-anzeigen-curvas}
\begin{center}
\Large ANZEIGEN.\par\medskip
\normalsize\rule{.85\textwidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad 5. November 1827.\par
\rule{.85\textwidth}{.3pt}
\end{center}
\hspace*{\parindent}Am 8. Oktober überreichte Herr Hofrat \textsc{Gauss} der Königlichen Sozietät einen Vortrag.
\begin{center}\textit{Disquisitiones generales circa superficies curvas.}\end{center}
\hspace*{\parindent}Die Geometer haben sich eingehend mit allgemeinen Untersuchungen über gekrümmte Flächen beschäftigt, und ihre Ergebnisse machen einen bedeutenden Teil der höheren Geometrie aus. Doch ist der Gegenstand noch so weit davon entfernt, erschöpft zu sein, dass man vielmehr sagen kann, bisher sei erst ein kleiner Teil eines höchst fruchtbaren Feldes bebaut worden. Schon vor einigen Jahren hat der Verfasser versucht, diesem Gebiet eine neue Seite abzugewinnen, indem er die Aufgabe löste, alle Darstellungen einer gegebenen Fläche auf einer anderen zu finden, bei denen die kleinsten Teile ähnlich bleiben. Die vorliegende Abhandlung soll weitere neue Gesichtspunkte eröffnen und einen Teil der dadurch zugänglichen neuen Wahrheiten entwickeln. Wir werden hier darüber berichten, soweit sich dies ohne zu große Weitschweifigkeit verständlich machen lässt. Vorab müssen wir jedoch darauf hinweisen, dass sowohl die neuen Begriffsbildungen als auch die Lehrsätze teilweise noch Einschränkungen oder genauere Bestimmungen erfordern, wenn die größtmögliche Allgemeinheit erfasst werden soll. Diese müssen hier übergangen werden.

\SourceLeaf{347}%
\par\indent Bei Untersuchungen, in denen viele Richtungen gerader Linien im Raum eine Rolle spielen, bezeichnet man diese Richtungen zweckmäßig durch Punkte auf der Oberfläche einer festen Kugel. Es sind die Endpunkte der Radien, die zu den jeweiligen Geraden parallel gezogen werden. Mittelpunkt und Radius dieser \textit{Hilfskugel} sind ganz beliebig. Als Radius kann man die Längeneinheit wählen. Dieses Verfahren stimmt im Wesentlichen mit dem Verfahren überein, das in der Astronomie ständig angewandt wird. Dort bezieht man alle Richtungen auf eine gedachte Himmelskugel mit unendlich großem Radius. Die sphärische Trigonometrie und einige weitere Lehrsätze dienen dann zur Lösung der Aufgaben, die sich beim Vergleich der verschiedenen Richtungen ergeben können. Der Verfasser hat diesen Lehrsätzen noch einen neuen hinzugefügt, der sich häufig anwenden lässt.

Bezeichnet man die Richtung der in jedem Punkt einer gekrümmten Fläche auf ihr errichteten Normalen nach dem beschriebenen Verfahren durch den entsprechenden Punkt auf der Kugeloberfläche, so ordnet man jedem Punkt der gekrümmten Fläche einen Punkt auf der Oberfläche der Hilfskugel zu. Dann entspricht im Allgemeinen jeder Linie auf der gekrümmten Fläche eine Linie auf der Hilfskugel und jedem Flächenstück der einen ein Flächenstück der anderen. Je weniger das Flächenstück von einer Ebene abweicht, desto kleiner ist der entsprechende Teil der Kugeloberfläche. Es liegt daher nahe, den Flächeninhalt des entsprechenden Kugelstücks als Maß für die Totalkrümmung des gekrümmten Flächenstücks zu verwenden. Der Verfasser nennt diesen Flächeninhalt daher die \textit{ganze Krümmung} des entsprechenden Stücks der gekrümmten Fläche. Neben der Größe kommt auch die \textit{Lage} der Teile in Betracht. Ganz unabhängig von ihrem Größenverhältnis kann die Lage in den beiden Flächenstücken ähnlich oder umgekehrt sein. Ein positives oder negatives Vorzeichen der Totalkrümmung kann diese beiden Fälle unterscheiden. Diese Unterscheidung hat jedoch nur dann eine bestimmte Bedeutung, wenn man die Figuren auf bestimmten Seiten der beiden Flächen betrachtet. Der Verfasser nimmt bei der Kugelfläche die Außenseite und bei der gekrümmten Fläche diejenige Seite, auf der man sich die Normale errichtet denkt. Daraus folgt, dass bei konvex-konvexen oder konkav-konkaven Flächen, die sich nicht wesentlich unterscheiden, das positive Vorzeichen gilt und %

\SourceLeaf{348}%
bei konkav-konvexen Flächen das negative. Besteht das betrachtete Stück der gekrümmten Fläche in dieser Hinsicht aus Teilen verschiedener Art, so sind genauere Bestimmungen erforderlich, die hier übergangen werden müssen.

Vergleicht man die Flächeninhalte zweier einander entsprechender Stücke der gekrümmten Fläche und der Oberfläche der Hilfskugel, so gelangt man zu einem neuen Begriff, ähnlich wie aus dem Vergleich von Volumen und Masse der Begriff der Dichte hervorgeht. Als \textit{Krümmungsmaß} in einem Punkt der gekrümmten Fläche bezeichnet der Verfasser den Wert des Bruchs, dessen Nenner der Flächeninhalt eines unendlich kleinen Stücks der gekrümmten Fläche an diesem Punkt ist. Im Zähler steht der Flächeninhalt des entsprechenden Stücks der Hilfskugel, also die ganze Krümmung dieses Elements. Im Sinne des Verfassers entsprechen die ganze Krümmung und das Krümmungsmaß bei gekrümmten Flächen also dem, was man bei gekrümmten Linien als Amplitude beziehungsweise als Krümmung schlechthin bezeichnet. Er hatte Bedenken, die beiden letzteren Ausdrücke auf gekrümmte Flächen zu übertragen, weil sie eher aus Gewohnheit als wegen ihrer Eignung gebräuchlich sind. Auf die Bezeichnungen selbst kommt es weniger an als darauf, dass prägnante Sätze ihre Einführung rechtfertigen.

Die Aufgabe, das Krümmungsmaß in jedem Punkt einer gekrümmten Fläche zu finden, nimmt je nach der Art, wie die Fläche gegeben ist, verschiedene Formen an. Am einfachsten ist es, die Punkte im Raum allgemein durch drei rechtwinklige Koordinaten \(x,y.\ z\) zu kennzeichnen und eine Koordinate als Funktion der beiden anderen darzustellen. So erhält man den einfachsten Ausdruck für das Krümmungsmaß. Zugleich ergibt sich ein bemerkenswerter Zusammenhang zwischen diesem Maß und den Krümmungen der Kurven, die beim Schnitt der gekrümmten Fläche mit Ebenen senkrecht zu ihr entstehen. Bekanntlich hat \textsc{Euler} zuerst gezeigt, dass zwei dieser Schnittebenen, die einander unter einem rechten Winkel schneiden, die Eigenschaft haben, dass in der einen der größte, in der anderen der kleinste Krümmungsradius auftritt oder, genauer gesagt, dass in ihnen die beiden extremen Krümmungen vorkommen. Aus dem erwähnten Ausdruck für das Krümmungsmaß folgt nun, dass es einem Bruch mit dem Zähler eins und dem Produkt der beiden extremen Krümmungsradien als Nenner gleich ist. Weniger einfach ist der Ausdruck für das Krümmungsmaß, wenn

\SourceLeaf{349}%
die gekrümmte Fläche durch eine Gleichung zwischen \(x,y,z\) bestimmt ist. Noch komplizierter wird er, wenn die Fläche dadurch gegeben ist, dass \(x,y,z\) als Funktionen zweier neuer Variablen \(p,q\) dargestellt sind. Im letzten Fall enthält der Ausdruck fünfzehn Elemente, nämlich die partiellen Ableitungen erster und zweiter Ordnung von \(x,y,z\) nach \(p\) und \(q\). Seine Bedeutung liegt vor allem darin, dass er zu einem anderen Ausdruck führt, der zu den bemerkenswertesten Sätzen dieser Theorie gehört. Bei dieser Darstellung der gekrümmten Fläche hat der allgemeine Ausdruck für ein beliebiges Linienelement auf ihr,
\[
\text{oder für}\quad\BareRoot(\mathrm{d}x^2+\mathrm{d}y^2+\mathrm{d}z^2),\quad\text{die Form}\quad\BareRoot(E\mathrm{d}x^2+2F\mathrm{d}x\mathord{.}\mathrm{d}y+G\mathrm{d}y^2)
\]
wobei \(E,F.\ G\) wiederum Funktionen von \(p\) und \(q\) sind. Der erwähnte neue Ausdruck für das Krümmungsmaß enthält nur diese Größen und ihre partiellen Ableitungen erster und zweiter Ordnung. Zur Bestimmung des Krümmungsmaßes genügt also der allgemeine Ausdruck für ein Linienelement, ohne dass die Ausdrücke für die Koordinaten \(x,y,z\) selbst bekannt sein müssen. Daraus folgt unmittelbar der bemerkenswerte Lehrsatz, dass beim Abwickeln einer gekrümmten Fläche oder eines Stücks davon auf eine andere Fläche das Krümmungsmaß in jedem Punkt unverändert bleibt. Als Sonderfall folgt daraus, dass auf einer gekrümmten Fläche, die sich in eine Ebene abwickeln lässt, das Krümmungsmaß überall \(=0\) ist. Daraus ergibt sich unmittelbar die charakteristische Gleichung der in eine Ebene abwickelbaren Flächen, wenn man \(z\) als Funktion von \(x\) und \(y\) auffasst,
\[
\frac{\mathrm{dd}z}{\mathrm{d}x^2}\mathord{.}\frac{\mathrm{dd}z}{\mathrm{d}y^2}-(\frac{\mathrm{dd}z}{\mathrm{d}x\mathord{.}\mathrm{d}y})^2=0
\]
eine Gleichung, die zwar schon lange bekannt ist, nach dem Urteil des Verfassers aber bisher ohne den erforderlichen strengen Beweis geblieben war.

Diese Sätze eröffnen einen neuen Blick auf die Theorie der gekrümmten Flächen und damit ein weites, noch ganz unbebautes Untersuchungsfeld. Betrachtet man Flächen als Körper mit einer verschwindenden Dimension, lässt ihre Rolle als Grenzen von Körpern beiseite und fasst sie zugleich als biegsam und undehnbar auf, so erkennt man, dass zwei wesentlich verschiedene Arten von

\SourceLeaf{350}%
Beziehungen zu unterscheiden sind. Die einen setzen eine bestimmte Gestalt der Fläche im Raum voraus. Die anderen sind unabhängig von den verschiedenen Gestalten, die die Fläche annehmen kann. Um die letzteren geht es hier. Nach dem zuvor Gesagten gehört das Krümmungsmaß dazu. In dieselbe Gruppe fällt, wie man leicht sieht, auch die Untersuchung der auf der Fläche konstruierten Figuren, ihrer Winkel, ihrer Flächeninhalte und ihrer Totalkrümmung, das Verbinden von Punkten durch kürzeste Linien und dergleichen. Alle derartigen Untersuchungen müssen davon ausgehen, dass die Natur der gekrümmten Fläche an sich durch den Ausdruck für ein beliebiges Linienelement in der Form \(\BareRoot(E\mathrm{d}p^2+2F\mathrm{d}p\mathord{.}\mathrm{d}q+G\mathrm{d}q^2)\) gegeben ist. Der Verfasser hat einen Teil seiner seit mehreren Jahren auf diesem Gebiet angestellten Untersuchungen in die vorliegende Abhandlung aufgenommen. Er hat sich auf Untersuchungen beschränkt, die vom Ausgangspunkt nicht zu weit entfernt sind und zum Teil als allgemeine Hilfsmittel für viele weitere Untersuchungen dienen können. In unserer Anzeige müssen wir uns noch stärker beschränken und uns mit einigen Beispielen begnügen. Dazu mögen die folgenden Lehrsätze dienen.

Gehen auf einer gekrümmten Fläche unendlich viele kürzeste Linien gleicher Länge von einem einzigen Anfangspunkt aus, so schneidet die Linie durch ihre Endpunkte jede von ihnen unter einem rechten Winkel. Zieht man in jedem Punkt einer beliebigen Linie auf einer gekrümmten Fläche kürzeste Linien gleicher Länge senkrecht zu dieser Linie, so stehen sie alle auch senkrecht auf der Linie, die ihre anderen Endpunkte verbindet. Beide Lehrsätze, von denen der zweite als Verallgemeinerung des ersten gelten kann, werden sowohl analytisch als auch durch einfache geometrische Überlegungen bewiesen. \textit{Der Überschuss der Winkelsumme eines aus kürzesten Linien gebildeten Dreiecks über zwei rechte Winkel ist gleich der Totalkrümmung des Dreiecks.} Als Winkeleinheit wird dabei der Winkel angenommen, dem ein Bogen von der Länge des Radius entspricht \((57^{0}\ 17^{\prime}\ 45^{\prime\prime})\). Als Einheit für die ganze Krümmung, aufgefasst als ein Stück der Oberfläche der Hilfskugel, dient der Flächeninhalt eines Quadrats, dessen Seite gleich dem Radius dieser Kugel ist. Dieser wichtige Lehrsatz lässt sich offenbar auch so ausdrücken. Der Überschuss der Winkel eines aus kürzesten Linien gebildeten Dreiecks über zwei rechte Winkel verhält sich zu acht rechten Winkeln wie das Stück der Oberfläche der %

\SourceLeaf{351}%
Hilfskugel, das diesem Dreieck als ganze Krümmung entspricht, zur gesamten Oberfläche der Hilfskugel. Allgemein ist der Überschuss der Winkel eines Vielecks mit \(n\) Seiten über \(2n-4\) rechte Winkel gleich der ganzen Krümmung des Vielecks, wenn seine Seiten kürzeste Linien sind.

Die allgemeinen Untersuchungen der Abhandlung werden an ihrem Schluss noch auf die Theorie der aus kürzesten Linien gebildeten Dreiecke angewandt. Davon führen wir hier nur einige Hauptsätze an. Seien \(a,b,c\) die Seiten eines solchen Dreiecks, aufgefasst als Größen erster Ordnung, \(A,B,C\) die gegenüberliegenden Winkel, \(\alpha,\beta,\gamma\) die Krümmungsmaße in den Eckpunkten und \(\sigma\) der Flächeninhalt des Dreiecks. Dann ist, bis auf Größen vierter Ordnung, \(\tfrac13(\alpha+\beta+\gamma)\sigma\) der Überschuss der Summe \(A+B+C\) über zwei rechte Winkel. Mit derselben Genauigkeit lauten ferner die Winkel eines ebenen geradlinigen Dreiecks mit den Seiten \(a,b,c\) der Reihe nach
\[
\begin{aligned}
&A-\tfrac1{12}(2\alpha+\beta+\gamma)\sigma\\
&B-\tfrac1{12}(\alpha+2\beta+\gamma)\sigma\\
&C-\tfrac1{12}(\alpha+\beta+2\gamma)\sigma
\end{aligned}
\]
Man sieht sofort, dass der letzte Lehrsatz den bekannten, zuerst von \textsc{Legendre} aufgestellten Satz verallgemeinert. Nach diesem erhält man bis auf Größen vierter Ordnung die Winkel des geradlinigen Dreiecks, indem man jeden Winkel des sphärischen Dreiecks um ein Drittel des sphärischen Exzesses vermindert. Auf einer nichtsphärischen Fläche muss man also ungleiche Winkelkorrekturen anbringen. Die Ungleichheit ist im Allgemeinen eine Größe dritter Ordnung. Weicht jedoch die ganze Fläche nur wenig von der Kugelgestalt ab, so enthält diese Ungleichheit zusätzlich einen Faktor von der Ordnung der Abweichung von der Kugelgestalt. Für die höhere Geodäsie ist es zweifellos wichtig, die Ungleichheiten dieser Korrekturen berechnen zu können und sich dadurch ganz davon zu überzeugen, dass sie für alle messbaren Dreiecke auf der Erdoberfläche völlig unmerklich sind. So ergeben sich zum Beispiel im größten Dreieck der vom Verfasser ausgeführten Triangulation, dessen größte Seite fast 15 geografische Meilen lang ist und dessen Winkelsumme zwei rechte Winkel um fast 15 Sekunden übersteigt, für die drei Reduktionen der Winkel auf die %

\SourceLeaf{352}%
Winkel eines geradlinigen Dreiecks die Werte \(4^{\prime\prime}95113,\ 4^{\prime\prime}95104,\ 4^{\prime\prime}95131\). Der Verfasser hat auch die in den obigen Ausdrücken fehlenden Glieder vierter Ordnung entwickelt. Für die Kugelfläche nehmen sie eine sehr einfache Form an. Bei messbaren Dreiecken auf der Erdoberfläche sind sie jedoch völlig unmerklich. Im angeführten Beispiel hätten sie die erste Reduktion nur um zwei Einheiten der fünften Dezimalstelle vermindert und die dritte um ebenso viel vergrößert.


\Needspace{10\baselineskip}
\pdfbookmark[0]{Anzeigen. Untersuchungen über Themen der höheren Geodäsie. 1843.}{de-anzeigen-geodaesie-erste}\hypertarget{de-anzeigen-geodaesie-erste}{}\zlabel{de-anzeigen-geodaesie-erste}
\begin{center}
\rule{.85\textwidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad 6. November 1843.\par
\rule{.85\textwidth}{.3pt}
\end{center}
\hspace*{\parindent}Am 23. Oktober überreichte Hofrat \textsc{Gauss} der Königlichen Sozietät einen Vortrag mit dem Titel
\begin{center}\textit{Untersuchungen über Themen der höheren Geodäsie},\end{center}
\noindent über den hier kurz berichtet werden soll.

Beim trigonometrischen Teil der Gradmessung, die der Verfasser in den Jahren 1821---1827 ausführte, und bei den späteren damit zusammenhängenden trigonometrischen Vermessungen, die sich über das ganze Königreich Hannover erstreckten, wurden andere Wege eingeschlagen als sonst üblich. Das gilt für die Art, wie die Messungen vorgenommen wurden, und noch mehr für ihre anschließende mathematische Behandlung und die Gewinnung der Ergebnisse. Einige der für Hofrat \textsc{Gauss} charakteristischen Methoden sind zwar bereits bekannt gemacht worden, teils von ihm selbst in verschiedenen schon vor Langem erschienenen Aufsätzen, teils von anderen, die nach mündlichen oder brieflichen Mitteilungen bei ihren eigenen trigonometrischen Messungen davon Gebrauch gemacht hatten. Doch der bedeutendere Teil dieser Methoden ist bisher noch nicht dargestellt worden. Es sind diejenigen, die sich am stärksten von den sonst gebräuchlichen unterscheiden und für deren Verständnis eine tiefere mathematische Begründung erforderlich ist. Der Verfasser hatte früher vor, nach dem vollständigen Abschluss der Messungen diese selbst zusammen mit allen von ihm angewandten Verfahren in einem eigenen Werk darzulegen. Umstände, deren Erläuterung nicht hierhergehört, haben dieses Vorhaben vorerst aufgeschoben. Deshalb hat er sich dafür entschieden, in einer Reihe einzelner Abhandlungen zu veröffentlichen, was an der %

\SourceLeaf{353}%
Theorie für seinen Ansatz charakteristisch ist. Das hat den weiteren Vorteil, dass sich manche Untersuchungen von eigenständigem Interesse ausführlicher entwickeln lassen, als es beim früheren Plan mit einer gleichmäßigen Behandlung der Themen vereinbar gewesen wäre. Diese Untersuchungen sind mit den übrigen eng verwandt, bereiten sie vor und rücken sie in ein helleres Licht. Das gilt auch dann, wenn sie bei den betreffenden Messungen selbst nicht unmittelbar angewandt wurden.

Zu solchen Untersuchungen gehört insbesondere diejenige, die den Gegenstand der vorliegenden \textit{ersten} Abhandlung bildet. Ihr Hauptinhalt ist eine Methode, nach der sich ein Dreiecksnetz auf der Oberfläche eines Rotationsellipsoids ohne jeden Verlust an Genauigkeit so berechnen lässt, als läge es auf einer Kugeloberfläche. Die Methode beruht auf der Lösung eines viel umfassenderen Problems. Der Verfasser gab sie in einer 1822 verfassten Denkschrift an, die Konferenzrat \textsc{Schumacher} im dritten Heft der \textit{Astronomischen Abhandlungen} unter folgendem Titel zum Druck brachte: \textit{Allgemeine Auflösung der Aufgabe, die Theile einer gegebenen Fläche auf einer andern gegebenen Fläche so abzubilden, dass die Abbildung dem Abgebildeten in den kleinsten Theilen ähnlich wird.} Der Verfasser hat diejenigen Abbildungen einer Fläche auf eine andere, die die angegebene Bedingung erfüllen, \textit{konforme Abbildungen} genannt. Das kürzt die Darstellung ab, und als besonders ergiebiges Hilfsmittel für die Rechnungen der höheren Geodäsie verdienen sie einen eigenen Namen. Das sonst vage Adjektiv ist hier also stets in einem genau bestimmten Sinn zu verstehen. Die \textsc{Mercator}-Projektion und die stereografische Projektion sind bekannte Beispiele für konforme Abbildungen der Kugeloberfläche auf die Ebene.

Es braucht kaum eigens erwähnt zu werden, dass die Ähnlichkeit in den kleinsten (unendlich kleinen) Teilen sorgfältig von der Ähnlichkeit in allen endlichen Teilen zu unterscheiden ist. Letztere lässt sich nur in besonderen Fällen erreichen, wenn sich nämlich die erste Fläche auf die zweite selbst oder auf eine ihr ähnliche abwickeln lässt. Wenn die Konformität im Allgemeinen aber \textit{nur} in der Ähnlichkeit der kleinsten Teile besteht, ist das \textit{Vergrößerungsverhältnis}, also das Verhältnis der einander entsprechenden unendlich kleinen Linien auf beiden Flächen, eine Zahl, die %

\SourceLeaf{354}%
sich von Stelle zu Stelle auf den Flächen ändert. Bei der \textsc{Mercator}-Projektion ist die Vergrößerungszahl zum Beispiel umso größer, je weiter die betreffenden Stellen vom Äquator entfernt sind. Bei der stereografischen Projektion ist sie umso größer, je weiter die Stellen vom Augenpunkt entfernt sind.

Jede gegebene Fläche lässt sich auf unendlich viele Arten konform auf eine andere gegebene Fläche abbilden. Die allgemeine Lösung umfasst sie alle, indem sie eine beliebige Funktion enthält, die frei oder entsprechend dem jeweiligen Zweck gewählt werden kann. Soll nur ein Teil der einen Fläche abgebildet werden, wählt man in der Regel am besten eine konforme Abbildung, bei der die Schwankungen des Vergrößerungsverhältnisses innerhalb des abzubildenden Flächenteils in möglichst engen Grenzen bleiben.

Die Aufgabe, die Ellipsoidoberfläche konform auf die Kugeloberfläche abzubilden, wird in der angeführten Schrift unter den Beispielen eigens behandelt. Der allgemeinen Lösung sind zwei besondere Lösungen beigefügt. Die eine eignet sich vor allem für die Abbildung der gesamten Ellipsoidoberfläche. Die andere ist weit zweckmäßiger, wenn nur ein mäßig großer Teil der als ellipsoidisch betrachteten Erdoberfläche konform auf eine Kugeloberfläche abgebildet werden soll, wie es bei konkreten Anwendungen in der Geodäsie stets der Fall ist. Wie gut diese zweite Abbildungsart die oben genannte Anforderung erfüllt, lässt sich einem dort angeführten Beispiel entnehmen. Innerhalb einer Zone von fünf Breitengraden beträgt die Schwankung des Vergrößerungsverhältnisses nur \(\frac1{530000}\). Dort ist ferner in groben Zügen angedeutet, wie sich eine konforme Abbildung überhaupt zur Berechnung eines Dreiecksnetzes verwenden lässt. Die eigentliche Ausführung und die Anwendung auf diese bestimmte Abbildungsart blieben einer späteren Bearbeitung vorbehalten.

Die vorliegende Abhandlung soll nun diese Verpflichtung einlösen, wenn auch etwas anders als ursprünglich vorgesehen. Ihr liegt eine dritte besondere Lösung der Aufgabe zugrunde, die sich von der eben erwähnten unterscheidet und den angestrebten Zweck noch vollkommener erreicht. Hier müssen wir uns damit begnügen, nur eine allgemeine Vorstellung davon zu geben.

\SourceLeaf{355}%
\par\indent Bei einer konformen Abbildung auf die Kugeloberfläche wird ein Dreiecksnetz auf dem Sphäroid, dessen Seiten sogenannte geodätische Linien sind, durch ein entsprechendes Dreiecksnetz dargestellt. Wie schon aus dem Begriff der Konformität unmittelbar folgt, sind dessen Winkel den entsprechenden Winkeln des ursprünglichen Netzes \textit{genau} gleich. Die Seiten werden im strengen mathematischen Sinn zwar keine Großkreisbögen, weichen aber nur sehr wenig von ihnen ab. Lassen sich diese Abweichungen im ganzen Netz so klein halten, dass sie bei der geforderten Rechengenauigkeit als vernachlässigbar gelten dürfen, so ist klar, dass man nach der Übertragung einer Seite des sphäroidischen Netzes auf die Kugeloberfläche das ganze Netz ohne Weiteres wie ein Netz aus gewöhnlichen sphärischen Dreiecken berechnen kann. Erst am Schluss braucht man von den Längen und Breiten auf der Kugeloberfläche zu denen auf dem Sphäroid zurückzugehen, sofern die Endergebnisse der Messung in dieser Form verlangt werden. Dieser Übergang ist entweder mit den Formeln der gewählten Abbildungsart oder mithilfe einer im Voraus berechneten Hilfstafel möglich. In den Fällen dagegen, in denen die Abweichung groß genug ist, um berücksichtigt zu werden, braucht jeder aus den Messungen gewonnene Winkel vor der genauen Rechnung auf der Kugel zunächst eine kleine Reduktion. Das erhöht den Aufwand nur geringfügig, wenn sich die Zahlenwerte der Reduktionen leicht berechnen lassen.

Bei der in der vorliegenden Abhandlung entwickelten Abbildung kann die Abweichung der Kurve, die einen geodätischen Bogen auf der Kugeloberfläche darstellt, vom Großkreisbogen zwischen denselben Endpunkten in der Nähe eines bestimmten Parallelkreises (des Normalparallelkreises) stets als vernachlässigbar gelten. Diesen Parallelkreis kann man frei wählen. Richtet man die gesamte Rechnung für ein bestimmtes Dreiecksnetz selbst von Anfang an ein, so legt man ihn am besten etwa durch die Mitte des ganzen Netzes. Je weiter man sich von diesem Normalparallelkreis nach Norden oder Süden entfernt. desto größer können diese Abweichungen werden. die außerdem sowohl von der Länge der Dreiecksseiten als auch von ihrer Lage zum Meridian abhängen. Selbst in sehr beträchtlicher Entfernung vom Normalparallelkreis bleiben sie jedoch stets so %

\SourceLeaf{356}%
gering, dass man es bei den meisten Messungen kaum für die geringe Mühe wert halten wird, sie zu berücksichtigen.

In der Abhandlung wird die Theorie aller dieser und weiterer damit zusammenhängender Rechnungen vollständig entwickelt und an einer durchgehenden Musterrechnung erläutert. Eine Hilfstafel ist beigefügt, die zwar zunächst für die Zone bestimmt ist, in der das hannoversche Dreiecksnetz liegt, sich aber ohne Weiteres auch für Vermessungen verwenden lässt, die weit über diese Zone hinausreichen. Sie erstreckt sich nämlich über eine Zone von zwölf Breitengraden, in deren Mitte der gewählte Normalparallelkreis auf \(52^{0}\,40^{\prime}\) Breite liegt. Die Tafel ist so genau berechnet, dass sie selbst ausreicht, wenn ein Dreiecksnetz mit zehnstelligen Logarithmen berechnet werden soll. Ihre Genauigkeit ist also weit höher als diejenige, die man in den meisten Fällen beibehalten wird. Die geringe Platzersparnis, die das Weglassen einiger Dezimalstellen gebracht hätte, schien jedoch zu unbedeutend, um beim Abdruck etwas davon wegzulassen.

Merklich und unmerklich sind bei Rechnungen relative Begriffe. Es lohnt sich daher, sie anhand von ein paar Beispielen aus der Abhandlung auf ein bestimmtes Maß zurückzuführen.

Im hannoverschen Dreiecksnetz ist das größte Dreieck, das zugleich am weitesten vom Normalparallelkreis entfernt liegt, das zwischen den Punkten Brocken, Hohenhagen und Inselsberg gebildete. In ihm kommen daher auch die größten Werte der Richtungsreduktionen vor, und zwar an der Seite Hohenhagen-Inselsberg, wo die Reduktion des Azimuts am ersten Endpunkt \(-0^{\prime\prime}00332\) und am anderen \(+0^{\prime\prime}00428\) beträgt. Im ganzen Netz gibt es nur noch zwei weitere Dreiecksseiten, bei denen die Reduktionen \(0^{\prime\prime}001\) überschreiten. Bei allen übrigen bleiben sie unter diesem Wert.

Das größte Hauptdreieck der trigonometrischen Vermessungen der Schweiz ist das zwischen den Punkten Chasseral, Suchet und Berra gelegene. Es berührt gerade die Südgrenze, bis zu der sich die Hilfstafel erstreckt, sodass sich die Richtungsreduktionen noch mit ihrer Hilfe berechnen lassen. Die größte Reduktion betrifft das Azimut von Chasseral in Suchet und beträgt \(+0^{\prime\prime}06221\).

Daraus ist ersichtlich, dass in der ganzen Zone, in der das hannoversche Dreiecksnetz liegt, die Reduktion ganz entfallen kann, wenn die Rechnung auf

\SourceLeaf{357}%
Hundertstel einer Sekunde geführt wird. Sogar in der ganzen Zone von zwölf Grad, die die Hilfstafel umfasst, kann man die Reduktionen außer Acht lassen, wenn man bei der Rechnung nur Zehntel einer Sekunde festhält.


\Needspace{11\baselineskip}
\pdfbookmark[0]{Anzeigen. Untersuchungen über Themen der höheren Geodäsie. 1846.}{de-anzeigen-geodaesie-zweite}\hypertarget{de-anzeigen-geodaesie-zweite}{}\zlabel{de-anzeigen-geodaesie-zweite}
\begin{center}
\rule{.85\textwidth}{.3pt}\par
Nachrichten von der K. Gesellschaft der Wissenschaften zu Göttingen.\par 28. September 1846.\par
\rule{.85\textwidth}{.3pt}
\end{center}
\hspace*{\parindent}Am 1. September überreichte der Geheime Hofrat \textsc{Gauss} der Königlichen Gesellschaft der Wissenschaften einen Vortrag mit dem Titel
\begin{center}\textit{Untersuchungen über Themen der höheren Geodäsie, zweite Abhandlung},\end{center}
\noindent über dessen Inhalt und Zusammenhang mit der ersten Abhandlung hier kurz berichtet werden soll.

In der ersten Abhandlung wurde eine neue Methode zur Behandlung geodätischer Messungen vorgestellt. Ihr Hauptmerkmal besteht darin, dass die meisten Rechnungen ganz oder fast so geführt werden, als läge das Dreiecksnetz auf einer Kugeloberfläche statt auf einem Sphäroid, und zwar ohne jede Einbuße bei der höchsten Genauigkeit der Ergebnisse. Eine der Hauptaufgaben der geodätischen Rechnung besteht darin, aus der Länge einer Dreiecksseite, die eine geodätische Linie ist, der Breite eines Endpunkts und dem Azimut, unter dem dort der andere Endpunkt erscheint, die Breite dieses anderen Endpunkts, das dortige Azimut der Dreiecksseite und den Längenunterschied der beiden Punkte abzuleiten. Bei jener Methode beschränkt sich diese Aufgabe darauf, ein sphärisches Dreieck aufzulösen. Dennoch sind ihr in der genannten Abhandlung ein paar Seiten gewidmet, weil die gewöhnlichen Formeln der sphärischen Trigonometrie ohne Logarithmen mit mehr Stellen den Ergebnissen nicht immer eine ganz ausreichende Genauigkeit geben würden. Deshalb sind gewisse Umformungen dieser Formeln nötig. Außerdem können die Seiten von Dreiecken, deren Winkel tatsächlich gemessen werden, im Vergleich zu den Abmessungen des %

\SourceLeaf{358}%
gesamten Erdkörpers immer nur kleine Größen sein. Das erlaubt Umformungen, durch die die Formeln erheblich flexibler und bequemer werden. Obwohl die umgeformten Ausdrücke eigentlich nur Näherungsformeln sind, können sie sogar dieselbe oder eine noch höhere Genauigkeit erreichen als die absolut strengen Formeln. Das wird man. nicht paradox finden, wenn man bedenkt, dass diese doch immer mithilfe trigonometrischer Tafeln angewandt werden müssen, deren Genauigkeit endlich und durch die Zahl der Dezimalstellen begrenzt ist. Unter den verschiedenen Formeln, die in der ersten Abhandlung für den genannten Zweck angegeben wurden, zeichnet sich besonders die Kombination am Schluss aus. Sie stellt den Zusammenhang zwischen jenen sechs Größen in der für die Rechnung bequemsten Form dar und bietet selbst bei den größten tatsächlich messbaren Dreiecken mehr als genug Genauigkeit. Dadurch musste der Wunsch nach entsprechenden Formeln entstehen, die unmittelbar für die Ellipsoidoberfläche gelten. Ihre Entwicklung bildet den Hauptinhalt der vorliegenden \textit{zweiten} Abhandlung.

Die genannten Formeln für die Kugeloberfläche ließen sich aus ganz elementaren Sätzen gewinnen. Ihre Gegenstücke für die Ellipsoidoberfläche zu ermitteln, erfordert dagegen eine Reihe ziemlich verwickelter Rechenschritte. Daher ist es zweifellos willkommen, wenn mehr als ein Weg zum selben Ziel aufgezeigt wird. Der Verfasser hatte alle diese Untersuchungen bereits vor mehr als dreißig Jahren für seinen eigenen Gebrauch durchgeführt, aber bisher keinen besonderen Anlass zur Veröffentlichung gefunden. In der vorliegenden Abhandlung teilt er nun \textit{zwei} völlig verschiedene Herleitungen mit, die am Ende zu genau denselben Ergebnissen führen. Eine davon beruht auf der Theorie der konformen Abbildung der Ellipsoidoberfläche auf die Kugeloberfläche. In dieser Hinsicht schließt die zweite Abhandlung an die erste an. Im Übrigen sind beide insofern als ganz unabhängig voneinander anzusehen, als es freisteht, die geodätischen Rechnungen ausschließlich nach der Methode der ersten oder ausschließlich nach der Methode der zweiten Abhandlung zu führen.

Die Aufgabe, von der geografischen Lage eines Punkts auf der Sphäroidoberfläche zu der eines anderen Punkts überzugehen, der mit ihm durch eine %

\SourceLeaf{359}%
geodätische Linie bekannter Länge und Richtung verbunden ist, ist seit Langem auf vielfältige Weise behandelt worden. Um aus den verschiedenen Methoden eine für den eigenen Gebrauch geeignete zu wählen, muss man einige Umstände berücksichtigen. Es kommt zum Beispiel darauf an, ob man die Aufgabe nur für einen oder einige wenige konkrete Fälle lösen muss oder für sehr viele. Im letzteren Fall ist es wichtig, dass die Methode die abschließende Rechnung jeweils möglichst bequem und übersichtlich macht, auch wenn ihre Anwendung vielleicht erst gewisse allgemeine Vorarbeiten erfordert. Ebenso wichtig ist, ob man alle Ergebnisse einer ausgedehnten trigonometrischen Vermessung in der Form geografischer Länge und Breite und ausschließlich \textit{nur} in \textit{dieser} Form verlangt oder ob die Lage sämtlicher Punkte daneben auch in einer anderen Form angegeben wird, etwa in rechtwinkligen Koordinaten. Im letzteren Fall ist es weniger nötig, die geografische Lage mit allerhöchster Genauigkeit anzugeben.

Die von \textsc{Dusejour}, \textsc{Legendre}, \textsc{Delambre} und anderen angegebenen Formeln berücksichtigen nur die erste Potenz der Abplattung. Das wird in der Praxis kaum ins Gewicht fallen, da die Abplattung des Erdsphäroids nun einmal nur ein kleiner Bruch ist. Die neue Methode ist völlig unabhängig davon, wie klein die Abplattung ist. Das soll hier aber nicht als praktisch wichtiger Vorzug geltend gemacht werden. Die besseren jener Methoden mögen in den meisten Fällen eine ausreichende Genauigkeit bieten, auch wenn ein mathematisch hinreichender Nachweis dafür fehlt. Dagegen lässt sich sagen, dass die neue Methode bei gegebenen Voraussetzungen eine bequemere Rechnung ergibt, deren wesentlicher Inhalt sich auf erheblich kleinerem Raum darstellen lässt. Die von \textsc{Bessel} im Jahr 1825 angegebene Lösung trägt das Gepräge großer mathematischer Vollendung und setzt auch keineswegs voraus, dass der Abstand der beiden Punkte im Vergleich zu den Abmessungen des ganzen Erdsphäroids klein ist. In theoretischer Hinsicht ist das zweifellos ein Vorzug dieser Methode. Bei der Beurteilung ihres praktischen Werts sind aber folgende Umstände zu berücksichtigen. Die Methode unterscheidet überhaupt nicht zwischen großen und kleineren Entfernungen, sondern erfordert in allen Fällen gleich lange Rechnungen,

\SourceLeaf{360}%
verzichtet also auf die Vorteile, die sich aus der kleineren Entfernung, dem in der Praxis ungleich häufigeren Fall, mit anderen Methoden ziehen lassen. Die \textsc{Bessel}sche Methode wird sich daher sinnvoll nur anwenden lassen, wenn die beiden Punkte über eine längere Kette von Dreiecken miteinander verbunden sind und nicht unmittelbar durch die Seite eines tatsächlich gemessenen Dreiecks. Dann muss man aber mit Recht fragen. wie man die \textit{Daten} für die Aufgabe erhalten soll, nämlich die wirkliche Länge der geodätischen Linie zwischen beiden Punkten und den Winkel, den sie an einem Endpunkt mit dem Meridian bildet? Diese Bestimmung durch eine bloß \textit{sphärische} Rechnung der Übergangsdreiecke vorzunehmen, wie \textsc{Bessel} es bei der wenig ausgedehnten preußischen Gradmessung getan hat, wäre bei viel größerer Entfernung nicht mehr zulässig. Soll dieser Übergang aber sphäroidisch berechnet werden, so erfordert das allein schon ebenso viel Arbeit wie die unmittelbare Bestimmung der Breite, der Länge und des Rückazimuts für jeden folgenden Punkt. Diese Bemerkungen gelten auch für die Lösungsmethode von \textsc{Ivory}, die der von \textsc{Bessel} sehr ähnlich ist, den eigentlichen praktischen Bedarf aber wenig berücksichtigt.

Über die Methode der vorliegenden Abhandlung sei hier noch Folgendes bemerkt.

Die Formeln geben unmittelbar die \textit{Differenzen} zwischen den beiden Breiten und zwischen den beiden Azimuten sowie den Längenunterschied an. Auf der Kleinheit dieser Differenzen beruht die Genauigkeit der Rechnung ohne Logarithmen mit mehr Stellen, sofern bei den Azimuten das eine von der Südseite und das andere von der Nordseite des Meridians aus gezählt wird. Die Symmetrie und Einfachheit der Formeln beruht dagegen darauf, dass sie zunächst vom Mittel der beiden Breiten und vom Mittel der beiden Azimute abhängen, statt von der Breite und dem Azimut an einem Endpunkt. Daraus folgt, dass sich die Formeln zur Lösung der oben formulierten Aufgabe nur durch ein indirektes Verfahren oder durch schrittweise Annäherung anwenden lassen. Geübte Rechner, die mit den Hilfsmitteln solcher Rechenschritte vertraut sind, werden darin kaum eine Schwierigkeit sehen, zumal fast immer angenommen werden kann, dass bei der genauen %

\SourceLeaf{361}%
Ausführung der Rechnung bereits sehr gute Näherungswerte der zu bestimmenden Größen vorliegen. Genau genommen haben auch alle anderen Lösungsarten des Problems, insbesondere die von \textsc{Bessel}, teilweise den Charakter indirekter Rechenschritte. Das Wesentliche bleibt aber, dass von den wiederholten Annäherungen nur die letzte aufbewahrt werden muss. Sie enthält den gesamten Kern der Rechnung und ist so kurz und übersichtlich wie bei keiner anderen Methode.

Die Formeln zur Lösung der Aufgabe auf der Sphäroidoberfläche unterscheiden sich von denen für die Kugeloberfläche lediglich dadurch, dass gewisse Zwischengrößen, die bei diesen konstant sind. bei jenen von der Breite abhängen. Diese Größen lassen sich folglich in einer Hilfstafel zusammenstellen, deren Argument die Breite ist. Steht eine solche Hilfstafel zur Verfügung, so ist die Rechnung auf der Sphäroidoberfläche in jedem konkreten Fall genauso leicht wie auf der Kugeloberfläche. Für die Zone von 51---54 Grad Breite, die für das hannoversche Dreiecksnetz ausreicht, ist am Schluss der Abhandlung eine solche Hilfstafel beigefügt. Ihr liegt der Wert der Abplattung zugrunde, den \textsc{Bessel} aus allen bisherigen Gradmessungen abgeleitet hat und der schon der ersten Abhandlung zugrunde lag. Wer dieselbe Methode auf ein Dreiecksnetz außerhalb dieser Zone anwenden will, muss zunächst jene Hilfstafel für seinen Zweck weiter ausdehnen oder, falls er eine andere Abplattung zugrunde legen will, erst eine neue Hilfstafel erstellen. Bei der Bearbeitung eines großen Dreiecksnetzes fällt eine solche Vorarbeit überhaupt nicht ins Gewicht. Die Bequemlichkeit der Anwendung wiegt die dafür aufgewandte Mühe reichlich auf. Für den Fall dagegen, dass man nur eine oder ein paar konkrete Lösungen der betreffenden Aufgabe sucht, sollte die Methode nicht in erster Linie bestimmt sein.


\clearpage
\SourceLeaf{362}%
\pdfbookmark[0]{Anzeigen. Mollweide: Archimedes. 1808.}{de-anzeigen-mollweide-1808}\hypertarget{de-anzeigen-mollweide-1808}{}\zlabel{de-anzeigen-mollweide-1808}
\begin{center}
\rule{.85\textwidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad 9. Januar 1808.\par
\rule{.85\textwidth}{.3pt}
\end{center}
\hspace*{\parindent}\textsc{Archimedes} bestimmte bekanntlich in seiner Schrift \textit{Circuli dimensio} die Grenzen für den Umfang des Kreises, indem er ihn zwischen den Umfang eines umbeschriebenen und den eines einbeschriebenen 96-Ecks einschloss. Diese Zahlen berechnet er, oder genauer gesagt bestimmt er eine größere Zahl als die erste und eine kleinere als die zweite, indem er schrittweise vom Sechseck zum Zwölfeck, von diesem zum 24-Eck und so weiter fortschreitet. Für beide 96-Ecke geht er daher, in unserer Ausdrucksweise, von einem Näherungswert der irrationalen Größe \(\BareRoot{3}\) aus. Der eine, nämlich \(\frac{265}{153}\), ist etwas zu klein, der andere, \(\frac{1351}{780}\). etwas zu groß. Jener wird bei den umbeschriebenen, dieser bei den einbeschriebenen Vielecken verwendet. Bei genauerem Hinsehen zeigt sich, dass diese Näherungswerte in der Folge \(\frac21,\frac53,\frac74,\frac{19}{11},\frac{26}{15}\) und so weiter vorkommen. Ihre Glieder sind abwechselnd größer und kleiner als \(\BareRoot{3}\), und jedes weicht weniger davon ab als irgendein anderer durch kleinere Zahlen ausgedrückter Bruch. Der Bruch \(\frac{265}{153}\) ist nämlich das achte und \(\frac{1351}{780}\) das elfte Glied der Folge. Es scheint also, dass \textsc{Archimedes} diese Näherungswerte nach einer Methode gefunden hat, nicht durch Zufall. Da er sich aber selbst überhaupt nicht dazu äußert, wie er zu ihnen gelangt ist, und sich auch sonst kein Hinweis darauf findet, dass die Alten unsere Methoden zur Lösung solcher Aufgaben kannten, ist hier Raum für Vermutungen. Professor \textsc{Mollweide} in Halle hat die Frage in einer kurzen Abhandlung untersucht, die er kürzlich der Königlichen Sozietät, deren Korrespondent er ist, unter folgendem Titel eingesandt hat:
\begin{center}\textit{De methodo ab Archimede adhibita ad rationem, in qua inter se sunt latus trianguli aequilateri et radius circuli circumscripti, numeris veritati proxime exprimendam}\end{center}
\noindent Er gibt darin ein Verfahren an, das dem Stand der Arithmetik der Alten entspricht und daher vielleicht genau dasjenige ist, das \textsc{Archimedes} verwendet hat. Herr M. bezeichnet die Seite des Dreiecks mit \(AC\) und den Radius des %

\SourceLeaf{363}%
umbeschriebenen Kreises mit \(AB\), ferner eine Strecke \(=AC-AB\) mit \(CF\). Durch Schlüsse in der bei den alten Geometern üblichen Form leitet er die folgenden Proportionen ab:
\par
{\fontsize{10}{12}\selectfont
\[
\begin{aligned}
AC:AB&=5AB+2CF:3AB+CF=19AB+7CF:11AB+4CF\\
&=71AB+26CF:41AB+15CF=265AB+97CF:153AB+56CF\\
&=989AB+362CF:571AB+209CF
\end{aligned}
\]
}
Aus der vorletzten folgt dann leicht \(AC:AB>265:153\). Aus der letzten folgt bei Einführung einer Strecke \(BD=2AB-AC=AB-CF\)
\[
AC:AB=1351AB-362BD:780AB-209BD<1351:780
\]
Wir räumen gern ein, dass Herr M., der sich mit der bei den alten Geometern üblichen Form arithmetischer Schlüsse sehr vertraut gemacht hat, den Gedankengang des \textsc{Archimedes} tatsächlich erraten haben könnte. Umso weniger lässt sich darüber entscheiden, als solche Untersuchungen auf sehr vielfältige Weise angegangen werden können. Auch gibt es sonst Anzeichen dafür, dass der große Grieche manche keineswegs gewöhnlichen Wahrheiten und Kunstgriffe gekannt haben muss, selbst aus der höheren Arithmetik.

Eine Frage bleibt hier noch offen. Warum ist \textsc{Archimedes}, wenn er seine Näherungswerte methodisch gefunden hat. bei den größeren bis zum elften Glied gegangen, während er bei den kleineren nur bis zum achten ging? Man sollte meinen, dass er sich bei jenen mit dem neunten Glied \(\frac{362}{209}\) begnügt hätte, das auf jeden Fall ausgereicht hätte, um die untere Grenze \(3\frac{10}{71}\) zu bestimmen. Man könnte sich vielleicht zu dem Schluss verleiten lassen, dass \textsc{Archimedes} den Bruch \(\frac{1351}{780}\) doch durch eine Art glücklichen Zufall gefunden hat und ihm der einfachere \(\frac{362}{209}\) entgangen ist. Herr M. glaubt, \textsc{Archimedes} habe jenen Bruch gewählt, weil er der einfachste unter denen mit einem Zähler in der Größenordnung der Tausender sei, so wie er den Bruch \(\frac{265}{153}\) als den einfachsten aus der Größenordnung der Hunderter gewählt habe. Dieser Grund scheint uns jedoch nicht befriedigend. Wir halten es für wahrscheinlicher, dass er den Bruch \(\frac{1351}{780}\) vorzog, weil sich damit im weiteren Verlauf der Rechnung zufällig eine bequeme Vereinfachung ergab. So ließ sich beim 24-Eck eine äußerst nahe Grenze für das Verhältnis, das in unserer Ausdrucksweise \(1:\operatorname{cotang}7^{0}\,30^{\prime}\) ist, sehr %

\SourceLeaf{364}%
einfach durch \(240:1823\) ausdrücken. Auf diesen Vorteil hätte er verzichten müssen, wenn er ursprünglich vom Bruch \(\frac{362}{209}\) ausgegangen wäre.

Am Ende der Abhandlung bemerkt Herr M. noch, dass auch \textsc{Columella} in \textit{de re rustica} V, 2 einen der Näherungswerte von \(\BareRoot{3}\), nämlich \(\frac{26}{15}\), verwendet hat. Für den Flächeninhalt des gleichseitigen Dreiecks setzt er die Summe eines Drittels und eines Zehntels des auf seiner Seite errichteten Quadrats an.


\Needspace{10\baselineskip}
\pdfbookmark[0]{Anzeigen. Monge: Géométrie descriptive. 1813.}{de-anzeigen-monge-1813}\hypertarget{de-anzeigen-monge-1813}{}\zlabel{de-anzeigen-monge-1813}
\begin{center}
\rule{.85\textwidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad 31. Juli 1813.\par
\rule{.85\textwidth}{.3pt}
\end{center}
\hspace*{\parindent}\textit{Géométrie descriptive par} \textsc{Gaspard Monge}, \textit{de l’institut des sciences etc. Nouvelle édition. Avec un supplément par} \textsc{M. Hachette}, \textit{instituteur à l’école impériale polytechnique etc.} Paris, bei \textsc{J. Klostermann} dem Jüngeren. 162 und 118 Seiten im Quartformat.

Die Geometrie untersucht räumliche Verhältnisse. Sie gliedert sich in zwei große Gebiete, je nachdem, ob der Raum nur in zwei Dimensionen, also in der Ebene, oder in allen drei Dimensionen zugleich betrachtet wird. Es ist leicht einzusehen, dass das zweite Gebiet seiner Natur nach viel umfangreicher sein und weit mehr unterschiedliche Fragen und Untersuchungen bieten muss als das erste. Wenn also schon in unserer elementaren Geometrie die Geometrie der Ebene mehr Raum einnimmt als die Geometrie des Raumes, liegt das nur daran, dass diese verhältnismäßig viel weniger entwickelt und ausgearbeitet ist. Gerade Untersuchungen der zweiten Art hat man in neuerer Zeit tatsächlich lieber mit den Mitteln der Analysis behandelt und sie damit gewissermaßen der Geometrie entzogen, die sich allein auf die unmittelbare Anschauung stützt. Die Vorzüge der analytischen gegenüber der geometrischen Behandlung sind unbestreitbar. Ihre Kürze und Einfachheit, ihr gleichmäßiges Vorgehen und vor allem ihre Allgemeinheit treten gewöhnlich umso deutlicher hervor, je schwieriger und verwickelter die Untersuchungen sind. Gleichwohl bleibt es sehr wichtig, auch die geometrische Methode weiter zu pflegen. In manchen einzelnen %

\SourceLeaf{365}%
Fällen führt sie unmittelbarer und auf kürzerem Weg zum Ziel als die Analysis, besonders wenn diese nicht geschickt eingesetzt wird. Dann hat sie eine ihr eigene Eleganz. Darüber hinaus bleibt sie vor allem in formaler Hinsicht und beim frühen Studium der Jugend unentbehrlich. Sie beugt Einseitigkeit vor, schärft den Sinn für Strenge und Klarheit und verleiht den Einsichten eine Lebendigkeit und Unmittelbarkeit, die analytische Methoden weit weniger fördern und mitunter sogar gefährden. Aus diesen Gründen sieht man mit Freude, dass einige französische Geometer in den letzten Jahrzehnten begonnen haben, sich mit besonderer Sorgfalt dem Teil der Geometrie zu widmen, der die Beziehungen zwischen Punkten und Linien außerhalb einer gemeinsamen Ebene, die Beziehungen verschiedener Ebenen zueinander sowie Linien doppelter Krümmung und gekrümmte Flächen untersucht. Soweit sie dabei ausschließlich geometrische Methoden anwenden, pflegen sie dieses Gebiet als eigenes Fach unter dem Namen \textit{Géométrie descriptive}. An dem vorliegenden Werk über diese Wissenschaft müssen wir besonders die große Klarheit und Knappheit der Darstellung, den wohlgeordneten Übergang vom Leichteren zum Schwierigeren und den Reichtum an neuen Sichtweisen und gelungenen Ausführungen loben. Wir empfehlen deshalb sein Studium als kräftige Nahrung für den Geist, die zweifellos viel dazu beitragen kann, den echten geometrischen Geist zu beleben und zu erhalten, den man in der neueren Mathematik sonst manchmal vermisst. Neben der rein wissenschaftlichen Seite dieser Untersuchungen ist ihr vielfältiger Nutzen für die Künste zu berücksichtigen, die es mit räumlichen Verhältnissen zu tun haben, insbesondere für das Zeichnen, die Landvermessung, die Baukunst und den Festungsbau. Auch in dieser Hinsicht hat der Verfasser seine Schrift durch verschiedene Anwendungen interessanter zu machen gewusst, obwohl er sie meist eher angedeutet als tatsächlich ausgeführt hat.

\par
\SourceLeaf{366}%


\Needspace{8\baselineskip}
\pdfbookmark[0]{Anzeigen. Herschel: Satz von Cotes. 1814.}{de-anzeigen-herschel-1814}\hypertarget{de-anzeigen-herschel-1814}{}\zlabel{de-anzeigen-herschel-1814}
\begin{center}
\rule{.85\textwidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad 14. Februar 1814.\par
\rule{.85\textwidth}{.3pt}
\end{center}
\hspace*{\parindent}\textit{Philosophical Transactions of the Royal Society of London for the Year} 1813. IV und 304 Seiten. 26 Seiten \textit{Meteorological Journal} und 8 Seiten \textit{Index} im Quartformat.

\textit{Mathematische und astronomische Abhandlungen. --- Über eine bemerkenswerte Anwendung des Satzes von} \textsc{Cotes}, \textit{von} \textsc{J. F. W. Herschel} (Sohn des Astronomen). Es sei \(n\) eine beliebige ganze Zahl, \(n\omega=360^{0}\) und \(N\) ein beliebiger Winkel. Unter diesen Voraussetzungen gibt der Satz von \textsc{Cotes} durch einen einfachen Ausdruck das Produkt aller Radiusvektoren an, denen auf einem Kegelschnitt, astronomisch gesprochen, die wahren Anomalien \(N,\ N+\omega,\ N+2\omega,\ N+3\omega\mathpunct{.}\mathpunct{.}\mathpunct{.}\mathpunct{.}N+(n-1)\omega\) entsprechen. Diese und andere ähnliche Entwicklungen, die den Gegenstand des Aufsatzes bilden, bieten an sich keine besonderen Schwierigkeiten. Der Aufsatz ist wegen der Art der Behandlung dennoch mit Vergnügen zu lesen. Einige neuere mathematische Schriftsteller verwenden die Schreibweise \(\cos^2 A\) für das Quadrat von \(\cos A\), ganz gegen jede Analogie. Nach dieser müsste sie den Kosinus eines Bogens \(=\cos A\) bezeichnen. Was der Verfasser über diese Schreibweise sagt, findet unsere volle Zustimmung.


\Needspace{8\baselineskip}
\pdfbookmark[0]{Anzeigen. Mollweide: Commentationes mathematico-philologicae. 1814.}{de-anzeigen-mollweide-1814}\hypertarget{de-anzeigen-mollweide-1814}{}\zlabel{de-anzeigen-mollweide-1814}
\begin{center}
\rule{.85\textwidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad 2. Mai 1814.\par
\rule{.85\textwidth}{.3pt}
\end{center}
\hspace*{\parindent}\textit{Commentationes mathematico-philologicae tres, sistentes explicationem duorum locorum difficilium, alterius} \textsc{Virgilii}, \textit{alterius} \textsc{Platonis}, \textit{itemque examinationem duorum mensurarum praeceptorum} \textsc{Columellae}. \textit{Adjecta est epistola ad v.\,cl.} J. G. \textsc{Schneider} \textit{de excerptis geometricis} \textsc{Epaphroditi} \textit{et} \textsc{Vitruvii Rufi} \textit{scripta ab auctore harum commentationum} \textsc{Carolo Brandano Mollweide}, \textit{astron. in acad. Lipsiensi professore.} Leipzig 1813. 122 Seiten im Oktavformat, mit einer Kupfertafel.

[Die Anzeige der ersten Abhandlung ist im Band zur Astronomie der Werke von \textsc{Gauss} abgedruckt.]

Die zweite Abhandlung über eine dunkle Stelle in \textsc{Platon}s Menon war schon 1805 der hiesigen Königlichen Gesellschaft der Wissenschaften als Manuskript vorgelegt worden, %

\SourceLeaf{367}%
und ein kurzer Auszug daraus wurde schon damals in unserer Zeitschrift mitgeteilt (1805, Stück 124). Wir bemerken hier also nur, dass es sich um die Stelle handelt, an der Sokrates durch ein Beispiel aus der Geometrie anschaulich machen will, wie man sich auf die Lösung einer Aufgabe vorbereitet, indem man vorher gewisse genauere Bestimmungen annimmt. Die geometrische Aufgabe, die Sokrates dafür wählt, ist die Frage, ob sich ein gegebenes Dreieck einem gegebenen Kreis einbeschreiben lässt. Die Worte aber, mit denen er zunächst gewisse Einschränkungen für die Art des Dreiecks festlegen will, haben den Auslegern viel Mühe bereitet. Herr \textsc{Mollweide} zeigt mit großem gelehrtem Scharfsinn, dass die bezeichnete Eigenschaft darin besteht, dass sich das Dreieck in zwei andere zerlegen lässt, die dem ganzen Dreieck ähnlich sind. Das ist freilich im Grunde nur eine gekünstelte Umschreibung des \textit{rechtwinkligen} Dreiecks. Herr M. beweist, dass diese Eigenschaft nur dem rechtwinkligen Dreieck zukommen kann, auf eine viel kunstvollere und umständlichere Weise, als hier nötig gewesen wäre. Das folgt nämlich unmittelbar aus der Gleichheit der drei Winkel \(ABC,ADB,BDC\) (S.~46).

Auch die dritte Abhandlung war unserer Sozietät schon früher als Manuskript vorgelegt worden, und in unseren \textit{gelehrten Anzeigen} war darüber berichtet worden (1807, Stück 74). Sie erscheint hier mit erheblichen Ergänzungen. Darin werden zwei von \textsc{Columella} gelehrte Näherungsverfahren zur Berechnung des Flächeninhalts eines gleichseitigen Dreiecks und eines Kreissegments erläutert. Auf S.~71 findet sich eine kleine Übereilung. Dort wird behauptet, kein anderer Bruch, dessen Zähler und Nenner unter 100 liegen, komme dem wahren Verhältnis des gleichseitigen Dreiecks zum Quadrat über derselben Seite so nahe wie \(\frac{13}{30}\). Tatsächlich sind die beiden Brüche \(\frac{29}{67}\) und \(\frac{42}{97}\) genauer.

Der Brief an den verdienten Professor \textsc{Schneider} in Breslau enthält einige Anmerkungen zu den Auszügen, die \textsc{Hase} in \textsc{Bredow}s \textit{Epistolae Parisienses} aus den freilich sehr unbedeutenden mathematischen Schriften des \textsc{Vitruvius Rufus} und des \textsc{Epaphroditus} mitgeteilt hat.

\par
\SourceLeaf{368}%


\Needspace{9\baselineskip}
\pdfbookmark[0]{Anzeigen. Kries: Mathematische Geographie. 1814.}{de-anzeigen-kries-1814}\hypertarget{de-anzeigen-kries-1814}{}\zlabel{de-anzeigen-kries-1814}
\begin{center}
\rule{.85\textwidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad 13. Juni 1814.\par
\rule{.85\textwidth}{.3pt}
\end{center}
\hspace*{\parindent}\textit{Lehrbuch der mathematischen Geographie von} \textsc{Friedrich Kries}, Professor am Gymnasium in Gotha. Mit sieben Kupfertafeln. 236 Seiten im Oktavformat. Leipzig, bei \textsc{G. J. Göschen}.

Mit diesem Lehrbuch für eine Wissenschaft, die für jeden gebildeten Menschen in so vieler Hinsicht von Interesse ist, wollte der Verfasser einen geeigneten Mittelweg finden. Auf der einen Seite stehen die dürftigen und oberflächlichen Abrisse, die den Lehrbüchern der politischen Geografie gewöhnlich vorangestellt werden. Sie zählen nur die wichtigsten Ergebnisse auf, ohne sie mathematisch zu begründen oder zu erläutern. Auf der anderen Seite stehen die umfangreicheren Werke, die vertiefte und weniger verbreitete Kenntnisse der höheren Mathematik voraussetzen. Von einem solchen Werk erwartet man nur eine zweckmäßige Auswahl aus dem Bekannten, die geordnet, gründlich und klar dargestellt wird. Neue Erkenntnisse, die die Wissenschaft selbst weiterbringen, erwartet man dabei nicht. Dieses Ziel hat der Verfasser tatsächlich erreicht. In zehn Abschnitten behandelt er die Gestalt des Erdkörpers im Allgemeinen, die mathematische Einteilung der Erdkugel und ihre Größe, ihre Drehung um ihre Achse und die damit verbundenen Erscheinungen sowie die Mittel, die geografische Breite eines Ortes zu bestimmen und eine Meridianlinie zu ziehen. Er behandelt die Bewegung der Erde um die Sonne, die Einteilung der Himmels- und der Erdkugel in Bezug auf diese Bewegung und die Erscheinungen, die sie auf der Erde hervorruft, sowie die Zeitbestimmung und die Mittel zur Bestimmung der geografischen Länge. Die letzten Abschnitte behandeln die sphäroidische Gestalt der Erde, die Herstellung von Erdgloben und Landkarten und den Gebrauch eines Erdglobus zur Lösung mathematisch-geografischer Aufgaben. Wir können dieser Anordnung und Auswahl im Allgemeinen nur zustimmen, obwohl unserer Ansicht nach hier und da noch einige Themen hätten aufgenommen werden können, die unerwähnt bleiben. Andere, etwa die verschiedenen Arten der Kartenprojektion, hätten dafür vielleicht etwas kürzer behandelt werden können. So hätten wir uns zum Beispiel eine Anleitung gewünscht, wie man den Flächeninhalt einzelner Länder berechnet,

\SourceLeaf{369}%
wenn auch nur für eine kugelförmige Erde, und wie man den Abstand einzelner Punkte auf der Erdoberfläche voneinander bestimmt. Überhaupt hätten wir gewünscht, dass die sphärische Trigonometrie nicht so vollständig ausgeklammert worden wäre. Auch bei der sphäroidischen Gestalt der Erde hätte wohl \textit{deutlicher} herausgearbeitet werden können, wie der Begriff der geografischen Breite gegenüber dem Fall der Kugel geändert werden muss und wie die relative Lage zum Erdäquator, zur Erdachse und zum Erdmittelpunkt von dieser Breite abhängt. Doch das sind Kleinigkeiten, die dem Gesamtwert des Buches keinen Abbruch tun. Der Verfasser kann sie leicht berücksichtigen, falls eine neue Auflage nötig werden sollte, wie es bei einem für den Unterricht sehr empfehlenswerten Buch durchaus möglich ist.


\Needspace{7\baselineskip}
\pdfbookmark[0]{Anzeigen. Schwab und Metternich: Parallel-Linien. 1816.}{de-anzeigen-schwab-metternich-1816}\hypertarget{de-anzeigen-schwab-metternich-1816}{}\zlabel{de-anzeigen-schwab-metternich-1816}
\begin{center}
\rule{.85\textwidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad 20. April 1816.\par
\rule{.85\textwidth}{.3pt}
\end{center}
\hspace*{\parindent}\textit{Commentatio in primum elementorum} \textsc{Euclidis} \textit{librum, qua veritatem geometriae principiis ontologicis niti evincitur, omnesque propositiones, axiomatum geometricorum loco habitae, demonstrantur. Auctore} \textsc{J. C. Schwab}, \textit{Regi Württembergiae a consiliis aulicis secretioribus, academiae scientiarum Petropolitanae, Berolinensis et Harlemensis Sodali.} (65 Seiten im Oktavformat.) Stuttgart 1814. Typis \textsc{J. F. Steinkopf}.

\textit{Vollständige Theorie der Parallel-Linien. Nebst einem Anhange, in welchem der erste Grundsatz zur Technik der geraden Linie angegeben wird. Herausgegeben von} \textsc{Matthias Metternich}, \textit{Doctor der Philosophie, Professor der Mathematik, Mitglied der gelehrten Gesellschaft nützlicher Wissenschaften zu Erfurt.} 44 Seiten im Oktavformat. Mainz 1815. Auf Kosten des Verfassers in Kommission bei \textsc{Florian Kupferberg}.

Über wenige Gegenstände der Mathematik dürfte so viel geschrieben worden sein wie über die Lücke am Anfang der Geometrie bei der Begründung der Theorie der Parallelen. Selten vergeht ein Jahr, in dem kein neuer Versuch unternommen wird, diese Lücke zu schließen. Wenn wir ehrlich und offen sprechen wollen, können wir aber nicht sagen, dass wir im Wesentlichen weitergekommen wären als \textsc{Euklid} vor 2000 Jahren. %

\SourceLeaf{370}%
Ein solches aufrichtiges und unumwundenes Eingeständnis scheint uns der Würde der Wissenschaft angemessener als das eitle Bemühen, die Lücke, die man nicht schließen kann, hinter einem unhaltbaren Geflecht von Scheinbeweisen zu verbergen.

Der Verfasser der ersten Schrift hatte bereits vor 15 Jahren in einer kleinen Abhandlung, \textit{Tentamen novae parallelarum theoriae notione situs fundatae}, einen ähnlichen Versuch unternommen, indem er alles auf den Begriff der Identität der Lage zu stützen suchte. Er definiert Parallelen als Geraden, die dieselbe Lage haben. Daraus schließt er, dass jede dritte Gerade sie notwendig unter gleichen Winkeln schneiden muss, weil diese Winkel lediglich das Maß dafür seien, wie sehr sich die Lage dieser dritten Geraden von den Lagen der beiden Parallelen unterscheidet. Diese Beweisart wird in der vorliegenden neuen Schrift wiederholt, und wir könnten kaum sagen, dass sie durch die eingeflochtenen philosophischen Betrachtungen an Stärke gewonnen hätte. Der Behauptung auf S.~24, Notionem situs e geometria adeo non excludi posse, ut potius notionibus eius fundamentalibus annumeranda sit, \textit{dudum omnes agnovere geometrae}, muss jeder Geometer in dem Sinn widersprechen, in dem der Verfasser den Begriff der Lage in seinem Beweis gebraucht. Gehen wir von der Definition des Verfassers aus, Situs est modus, quo plura coëxistunt vel iuxta se existunt in spatio, so ist Lage ein reiner Verhältnisbegriff. Man kann durchaus sagen, dass zwei Geraden \(A,B\) eine bestimmte Lage zueinander haben, die mit der gegenseitigen Lage zweier anderer Geraden \(C,D\) übereinstimmt. In seinem Beweis verwendet der Verfasser das Wort Lage jedoch als absoluten Begriff, indem er von der Identität der Lage zweier Geraden spricht, die nicht zusammenfallen. Diese Bedeutung ist offenkundig leer und haltlos, solange wir nicht wissen, was wir unter einer solchen Identität verstehen und woran wir sie erkennen sollen. Soll man sie an der Gleichheit der Winkel mit \textit{einer} dritten Geraden erkennen, dann wissen wir ohne vorherigen Beweis noch nicht, ob dieselbe Gleichheit auch für die Winkel mit einer vierten Geraden gilt. Soll die Gleichheit der Winkel mit \textit{jeder} anderen Geraden das Kriterium sein, dann wissen wir wiederum nicht, ob gleiche Lage ohne Zusammenfallen möglich ist. Wir stehen also \textit{nach} dem Beweis des Verfassers genau da, wo wir \textit{vor} ihm standen.

Ein großer Teil der Schrift befasst sich mit der gegen \textsc{Kant} gerichteten Behauptung,

\SourceLeaf{371}%
dass die Gewissheit der Geometrie nicht in der Anschauung begründet sei. Sie beruhe auf Definitionen, dem Identitätsprinzip und dem Satz vom Widerspruch. \textsc{Kant} wollte wohl nicht bestreiten, dass diese logischen Hilfsmittel ständig gebraucht werden, um den Wahrheiten der Geometrie eine Form zu geben und sie miteinander zu verknüpfen. Doch wer mit dem Wesen der Geometrie vertraut ist, kann wohl kaum verkennen, dass sie für sich allein nichts leisten und nur taube Blüten treiben, wenn die befruchtende lebendige Anschauung des Gegenstandes nicht überall wirksam ist. Der Widerspruch von Herrn \textsc{Schwab} scheint übrigens zum Teil nur auf einem Missverständnis zu beruhen. Jedenfalls scheint uns nach dem 16. Abschnitt seiner Schrift, der von Anfang bis Ende gerade das Anschauungsvermögen in Anspruch nimmt und zuletzt beweisen soll, postulata \textsc{Euclidis} in generaliora resolvi posse, non sensu et \textit{intuitione} sed \textit{intellectu} fundata, dass Herr \textsc{Schwab} mit diesen Bezeichnungen für verschiedene Zweige des Erkenntnisvermögens etwas anderes gemeint haben muss als der Königsberger Philosoph.

Obwohl der Verfasser der zweiten Schrift seinen Gegenstand ganz anders und wirklich mathematisch behandelt hat, können wir das Ergebnis doch nicht günstiger beurteilen. Wir wollen hier nicht den ganzen Gang seines Beweisversuchs darlegen und begnügen uns damit, den Punkt hervorzuheben, auf den es im Grunde ankommt. Man stelle sich zwei Geraden vor, die einander im Punkt \(N\) unter rechten Winkeln schneiden, und fälle von einem Punkt \(S\), der außerhalb dieser Geraden, aber in derselben Ebene liegt, die Senkrechten \(ST\) und \(SM\) auf die Geraden. Nun ist zu beweisen, dass \(MST\) ein rechter Winkel ist. Der Verfasser versucht einen Widerspruchsbeweis. Zuerst nimmt er an, \(MST\) sei spitz, fällt von \(T\) auf \(MS\) die Senkrechte \(Tp\) und beweist, dass \(p\) zwischen \(S\) und \(M\) liegen muss. Dann fällt er von \(p\) auf \(NT\) die Senkrechte \(pq\), wobei \(q\) zwischen \(T\) und \(N\) liegen wird. Danach fällt er von \(q\) auf \(MS\) die Senkrechte \(qp^{\prime}\), wobei \(p^{\prime}\) zwischen \(p\) und \(M\) liegen wird. Dann fällt er wieder von \(p^{\prime}\) auf \(NT\) die Senkrechte \(p^{\prime}q^{\prime}\), und so weiter. Diese Schritte lassen sich ohne Ende fortsetzen. So werden von der Linie \(MS\) nacheinander die Stücke \(Sp,pp^{\prime}\) und so weiter abgeschnitten, die jeweils eine angebbare Größe haben und deren Anzahl unbegrenzt ist. Der Verfasser meint nun, dass dies ein Widerspruch sei, weil \(MS\) auf diese Weise am Ende notwendig ausgeschöpft werden müsste.

\SourceLeaf{372}%
Es ist kaum zu begreifen, wie er sich auf diese Weise selbst täuschen konnte. Er erhebt sogar selbst den Einwand, dass die Summe der Stücke \(Sp,pp^{\prime}\) und so weiter, wenn die Stücke immer kleiner werden, trotz ihrer unaufhörlich wachsenden Anzahl über eine gewisse Grenze nicht hinauswachsen könnte. Er meint, den Einwand dadurch entkräften zu können, dass jene Stücke, auch wenn sie immer kleiner werden, doch stets größer bleiben als \textit{eine angebbare Größe}. Denn diese Stücke sind Katheten rechtwinkliger Dreiecke und folglich immer größer als der Unterschied zwischen der Hypotenuse und der anderen Kathete. Fast scheint es, als hätte eine grammatische Zweideutigkeit den Verfasser in die Irre geführt, nämlich der doppelte Sinn des Artikels \textit{eine} in eine angebbare Größe. Der Schluss des Verfassers wäre nur dann richtig, wenn sich zeigen ließe, dass die Stücke \(Sp,pp^{\prime}\) und so weiter stets größer bleiben. als \textit{eine bestimmte} angebbare Größe, zum Beispiel als der Unterschied zwischen der Hypotenuse \(pT\) und der Kathete \(ST\). Das lässt sich aber nicht beweisen. Es lässt sich nur zeigen, dass jedes Stück stets größer bleibt als eine angebbare Größe, die für jedes Stück eine andere ist. So ist \(Sp\) größer als der Unterschied zwischen \(pT\) und \(ST\), ferner \(pp^{\prime}\) größer als der Unterschied zwischen \(qp^{\prime}\) und \(qp\) und so weiter. Damit verliert der Beweis seine ganze Kraft.

Auf dieselbe Weise, auf die er seinen Beweis führen zu können glaubte, könnte er auch beweisen, dass in einem ebenen Dreieck \(ABC\), in dem \(B\) ein rechter Winkel ist, \(C\) nicht spitz sein könne. Er müsste nur von \(B\) die Senkrechte \(BD\) auf die Hypotenuse \(AC\) fällen, dann die Senkrechte \(DE\) auf \(AB\) und so ohne Ende die Senkrechten \(EF,FG,GH\) und so weiter abwechselnd auf \(AC\) und \(AB\). Die Stücke \(CD,DF,FH\) und so weiter sind stets größer als der angebbare Unterschied zwischenHypotenuse und einer Kathete \textit{desjenigen} rechtwinkligen Dreiecks, in dem jeweils das betreffende Stück die andere Kathete ist. Trotzdem schöpft ihre Summe die Hypotenuse \(AC\) offenbar nie aus, wie groß man ihre Anzahl auch wählt.

Wir müssten fast bedauern, bei so bekannten und einfachen Dingen so lange verweilt zu haben, wenn diese Schrift nicht durch die Art, wie sie schon vor ihrem Erscheinen in öffentlichen Blättern angekündigt wurde, mehr Aufmerksamkeit als gewöhnlich auf sich gezogen hätte. Dem Verfasser scheint es übrigens wirklich um die Wahrheit zu gehen. Wir bemerken daher nur noch, dass der Verfasser anschließend auf ganz ähnliche und damit ebenso untaugliche Weise beweisen %

\SourceLeaf{373}%
will, dass der Winkel \(MST\) nicht stumpf sein kann. Hier besteht allerdings ein wesentlicher Unterschied, denn die Unmöglichkeit dieses Falls lässt sich tatsächlich mit aller Strenge beweisen. Hier ist aber nicht der Ort, das weiter auszuführen.


\Needspace{7\baselineskip}
\pdfbookmark[0]{Anzeigen. Müller: Theorie der Parallelen. 1822.}{de-anzeigen-mueller-1822}\hypertarget{de-anzeigen-mueller-1822}{}\zlabel{de-anzeigen-mueller-1822}
\begin{center}
\rule{.85\textwidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad 28. Oktober 1822.\par
\rule{.85\textwidth}{.3pt}
\end{center}
\hspace*{\parindent}\textit{Theorie der Parallelen, von} \textsc{Carl Reinhard Müller}, \textit{Doktor der Philosophie, außerordentlichem Professor der Mathematik usw.} 40 Seiten im Quartformat. Marburg 1822.

Der Rezensent hat schon vor sechs Jahren in diesen Blättern seine Überzeugung ausgesprochen, dass alle bisherigen Versuche, die Theorie der Parallelen streng zu beweisen oder die Lücke in der \textsc{Euklid}ischen Geometrie zu schließen, uns diesem Ziel nicht nähergebracht haben. Er kann dieses Urteil nur auf alle späteren Versuche ausdehnen, die ihm bekannt geworden sind. Dennoch bleiben manche dieser Versuche, obwohl sie ihr eigentliches Hauptziel verfehlen, wegen des darin gezeigten Scharfsinns für Freunde der Geometrie lesenswert, und. Der Rezensent glaubt in dieser Hinsicht die vorliegende, anlässlich einer Schulprüfung veröffentlichte kleine Schrift besonders hervorheben zu müssen. Den ganzen einfallsreichen Gedankengang des Verfassers hier ausführlich darzulegen, würde für unsere Blätter zu weit führen und wäre auch überflüssig, da die Schrift selbst gelesen zu werden verdient. Sie hat aber wie alle übrigen Versuche eine schwache Stelle, und sie herauszuarbeiten ist der Zweck dieser Anzeige. Wir finden diese schwache Stelle auf S.~15 im Beweis des Lehrsatzes von Artikel~15. Dieser Satz ist der eigentliche Nerv der ganzen Theorie, die fällt, sobald sich der Satz nicht streng beweisen lässt. Wir geben deshalb zunächst den Lehrsatz wieder. Die zugehörige Figur kann jeder leicht selbst zeichnen.

Wenn jeder Winkel an der Grundseite \(ON\) eines gleichschenkligen Dreiecks größer ist als der Winkel an der Spitze \(A\) und man in \(O\) an die Seite \(OA\) einen Winkel von der Größe des Winkels \(A\) anträgt, dessen anderer Schenkel \(OL\) die Gerade \(AN\) im Punkt \(L\) zwischen \(A\) und \(N\) trifft, und wenn man dann

\SourceLeaf{374}%
von \(AO\) ein Stück \(OM=NL\) abschneidet und \(ML\) zieht, wenn man ferner in \(M\) an \(MA\) wieder einen Winkel von der Größe des Winkels \(A\) anträgt, dessen anderer Schenkel \(MC\) die Gerade \(AN\) im Punkt \(C\) zwischen \(A\) und \(L\) trifft, darauf von \(AM\) ein Stück \(MB=LC\) abschneidet und \(BC\) zieht und diese Konstruktion dann in ähnlicher Weise fortsetzt, sodass auf der Geraden \(OA\) die Punkte \(O,M,B,E,G,K\) usw. und auf der Geraden \(NA\) die Punkte \(N,L,C,D,F,H\) usw. liegen, so wird behauptet, dass die Stücke \(OM,MB,BE,EG,GK\) usw. oder die ihnen jeweils gleichen Stücke \(NL,LC,CD,DF,FH\) usw. eine abnehmende Progression bilden.

Der Verfasser versucht, diesen Lehrsatz durch Widerspruch zu beweisen. Er zählt die anderen möglichen Fälle auf, die sich bei einem falschen Lehrsatz ergeben könnten, und versucht zu zeigen, dass jeder von ihnen ausgeschlossen ist. Er behauptet nämlich, dass unter dieser Voraussetzung einer der folgenden fünf Fälle eintreten müsste. Die aufeinanderfolgenden Stücke, von \(OM\) an gerechnet, wären
\par\noindent\hspace*{\parindent}1) alle einander gleich, oder
\par\noindent\hspace*{\parindent}2) jedes folgende größer als das vorhergehende, oder
\par\noindent\hspace*{\parindent}3) einige gleich groß und das darauf folgende größer oder kleiner, oder
\par\noindent\hspace*{\parindent}4) einige aufeinanderfolgende Stücke nähmen fortschreitend ab und die darauf folgenden fortschreitend zu oder
\par\noindent\hspace*{\parindent}5) sie würden abwechselnd größer und kleiner.
\par\noindent In dieser Aufzählung fehlt der mögliche Fall, dass die Stücke zunächst fortschreitend zu- und dann fortschreitend abnehmen. Nach der eigenen Überzeugung des Rezensenten (deren tiefer liegende Gründe hier aber nicht angeführt werden können) wäre es gerade die Hauptsache und die eigentliche Lösung des Gordischen Knotens, diesen Fall zu erledigen. Allerdings kann man zugeben, dass diese Auslassung hier insofern wenig ausmacht, als die Beweisweise des Verfassers, mit der er den dritten Fall ausschließen will, sich von selbst auch auf diesen Fall erstrecken ließe, falls sie zulässig wäre. Doch gerade diesem angeblichen Beweis dafür, dass der dritte Fall ausgeschlossen ist, können wir keine Gültigkeit zugestehen. Der Verfasser stellt die Sache folgendermaßen dar. Nimmt man etwa im dritten Fall an, dass die beiden ersten Stücke gleich sind und das dritte größer ist, so wäre \(DC\) also größer als \(CL\). Nun ist aber \(AML\) ebenfalls ein gleichschenkliges Dreieck, das dieselbe Grundbedingung erfüllt wie das ursprüngliche Dreieck \(AON\). Wenn also jener dritte Fall mit seinem angenommenen Unterfall gelten würde,

\SourceLeaf{375}%
müsste \(DC=CL\) sein, im Widerspruch zum zuvor gefundenen Ergebnis. Wir glauben, dass wir bei diesem Schritt des Beweises den entscheidenden Punkt nach der Auffassung des Verfassers noch etwas klarer und bestimmter angedeutet haben als er selbst. Dadurch wird aber, wie uns scheint, auch seine Schwäche leichter erkennbar. Denn hier wird offenbar ganz willkürlich angenommen, dass bei allen gleichschenkligen Dreiecken mit dem Winkel \(A\) an der Spitze und größeren Winkeln an der Grundseite, wenn man die im Lehrsatz angegebene Konstruktion an ihnen ausführt, die Folge der abgeschnittenen Stücke im Hinblick darauf, ob sie gleich bleiben, größer oder kleiner werden, immer, unabhängig von der Größe der Seiten. notwendig dieselbe sein müsse. Diese Annahme kann unmöglich als selbstverständlich gelten. Da sich allein darauf der versuchte Beweis stützt, dass der dritte (wie auch der vierte und fünfte) Fall ausgeschlossen ist, und der ganze Artikel kein anderes Mittel bietet, den ausgelassenen Fall auszuschließen, glauben wir, damit das oben ausgesprochene Urteil hinreichend gerechtfertigt zu haben. Der gesamten übrigen einfallsreichen Durchführung in den folgenden Artikeln lassen wir aber gerne volle Gerechtigkeit widerfahren.


\Needspace{10\baselineskip}
\pdfbookmark[0]{Anzeigen. Opérations géodésiques et astronomiques. 1830.}{de-anzeigen-operations-1830}\hypertarget{de-anzeigen-operations-1830}{}\zlabel{de-anzeigen-operations-1830}
\begin{center}
\rule{.85\textwidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad 27. Februar 1830.\par
\rule{.85\textwidth}{.3pt}
\end{center}
\hspace*{\parindent}\textit{Opérations géodésiques et astronomiques pour la mesure d’un arc du parallèle moyen, exécutées en Piémont et en Savoie par une commission composée d’officiers de l’état major général et d’astronomes Piémontais et Autrichiens en} 1821, 1822, 1823. \textit{Milan, de l’imprimerie impériale et royale: Tome premier} 1825. 238 Seiten. \textit{Tome second} 1827. 412 Seiten im Quartformat. Dazu ein Heft mit Figuren, Karten und sechs Rundansichten.

Die Idee zu der großen Längengradmessung, zu deren Hauptbestandteilen die in diesem Werk veröffentlichten Arbeiten gehören, ging ursprünglich von \textsc{Laplace} aus. Seit 1802 hatten französische Ingenieure in Oberitalien ausgedehnte Dreiecksmessungen ausgeführt, zunächst für topografisch-militärische

\SourceLeaf{376}%
Zwecke. Um 1811 war ein Dreiecksnetz von Fiume bis Turin fertiggestellt. Es erstreckte sich somit in Richtung eines Parallelkreises auf dem 45. Breitengrad über sieben Längengrade. Um diese Arbeiten auch für die weitergehende wissenschaftliche Erforschung der Erdgestalt zu nutzen, beschloss die damalige französische Regierung auf \textsc{Laplace}’ Vorschlag, das Dreiecksnetz nach Westen bis zum Atlantik zu erweitern und die für eine Längengradmessung erforderlichen Arbeiten damit zu verbinden. Die Arbeit wurde sofort mit Eifer begonnen, durch die damaligen Ereignisse für einige Zeit unterbrochen und bald mit gleichem Einsatz fortgesetzt. 1818 war das Dreiecksnetz über das französische Gebiet vom Atlantik bei Bordeaux bis an die Grenze Savoyens vermessen. Zur Vollendung des geodätischen Teils fehlte damit nur noch das Stück im Herrschaftsgebiet des Königs von Sardinien. Die dortige und die österreichische Regierung erkannten beide die wissenschaftliche Bedeutung dieses großen Unternehmens mit Nachdruck an und beschlossen, eine Kommission aus Astronomen und Offizieren beider Staaten mit den noch ausstehenden geodätischen Arbeiten und den in Italien erforderlichen astronomischen Arbeiten zu beauftragen. Diese Arbeiten bilden den Inhalt des vorliegenden Werks, das, wie es scheint, von den Astronomen \textsc{Carlini} und \textsc{Plana} gemeinsam redigiert wurde.

Der erste Band ist ausschließlich den geodätischen Arbeiten gewidmet. Die beiden östlichen Endpunkte des Dreiecksnetzes in Frankreich, der Mont Colombier und der Mont Granier (unweit von Chambery), bilden die Seite, an der die neue Messung ansetzen musste. Sie war bis zur westlichsten Seite des Netzes in der Lombardei, Massé --- Superga (bei Turin), fortzuführen. In diesem Gelände mit den höchsten Gebirgen Europas hätte man erwarten können, leicht große Dreiecke bilden zu können und mit sehr wenigen Zwischenpunkten auszukommen --- der Mont Granier liegt nur 150000 Meter von Superga entfernt. Doch gerade auf dieser mäßig langen Strecke hatte man im Gegenteil mit den größten Schwierigkeiten zu kämpfen. Die höheren Gipfel sind gar nicht oder nur schwer zugänglich, die Baustoffe für die Signale lassen sich nur mit größter Anstrengung hinaufschaffen, und heftige Stürme bedrohen

\SourceLeaf{377}%
die Signale und erschweren die Beobachtungen selbst erheblich. Diese Umstände veranlassten die Vermesser, verhältnismäßig viele recht kleine Dreiecke zu bilden. Es sind sechzehn, und die kürzeste Verbindungsseite ist nur 18671 Meter lang. Wir dürfen jedoch nicht unerwähnt lassen, dass Heliotrope damals in Italien noch unbekannt waren. Sie machen alle Signale ganz entbehrlich und erlauben es, die Winkel in den allergrößten Dreiecken ebenso leicht und genau zu messen wie im kleinsten.

Die Winkel wurden mit achtzölligen Theodoliten von \textsc{Reichenbach} gemessen. Die piemontesischen und österreichischen Offiziere arbeiteten getrennt und bestimmten jeweils alle Winkel des Netzes unabhängig voneinander. Man erhielt also für jeden einzelnen Winkel zwei Bestimmungen und nahm aus ihnen, unter Berücksichtigung der Zahl der jeweils eingegangenen Messreihen, den Mittelwert als endgültigen Wert an. Die Ergebnisse der piemontesischen Offiziere beruhen meist auf sechs Reihen mit je 10 Wiederholungen, die der österreichischen größtenteils auf zwei, einige auf drei oder vier Reihen. Alle Messungen sind sehr ausführlich abgedruckt. Wer die einzelnen Beobachtungen angestellt hat, ist allerdings nicht angegeben.

Bei einer so umfangreichen Vermessung ist die erreichte Genauigkeit der Winkelbestimmungen von großem Interesse. Die Winkelsummen der einzelnen Dreiecke bieten dafür einen Anhaltspunkt, der unter Umständen allerdings etwas trügerisch sein kann. Darf man die vorliegenden Messungen danach beurteilen, so ist ihre Genauigkeit in der Tat bewundernswert. Der größte Fehler der Winkelsumme bei den 16 Dreiecken beträgt nur \(1^{\prime\prime}16\). Der mittlere Fehler beträgt \(0^{\prime\prime}70\), und der mittlere Fehler der einzelnen Winkel wäre demnach nur \(0^{\prime\prime}40\). Möglichkeiten zur Prüfung durch Diagonalrichtungen oder durch Bildung von Polygonen fehlen ganz. Der Vergleich der beiden Bestimmungen jedes der 48 Winkel deutet aber ganz entschieden auf eine bei Weitem größere Ungenauigkeit der Ergebnisse hin. Wir finden hier 13 Fälle, in denen der Unterschied über \(3^{\prime\prime}\) liegt, darunter 5, in denen er über \(5^{\prime\prime}\) steigt. In einem Fall, gleich im ersten Dreieck, weicht die auf 80 Wiederholungen gestützte Bestimmung der piemontesischen Offiziere von der auf 48 Wiederholungen beruhenden Bestimmung der österreichischen Offiziere sogar um \(9^{\prime\prime}2\) ab. Bei so großen Unterschieden drängt sich die Vermutung auf, dass eine richtige Beurteilung der tatsächlichen Genauigkeit der Messungen auch von weiteren Umständen abhängt, über die das Werk uns nichts mitteilt.

\par
\SourceLeaf{378}%
Wir glauben, noch einige Bemerkungen hinzufügen zu müssen. Bei sämtlichen Messungen wurde der Index zu Beginn jeder Reihe stets auf 0 zurückgestellt. Dieses Verfahren können wir nicht gutheißen, weil dadurch, so sehr man auch die Zahl der Reihen erhöht, stets derselbe vom Teilungsfehler abhängige konstante Fehler im Ergebnis verbleiben muss. --- Bei den Messungen der piemontesischen Offiziere ist jedes Mal der Zustand der Luft angegeben. Unter 414 Messreihen zählen wir 320, bei denen Windstille, und 94, bei denen Wind vermerkt ist. Ein so günstiges Verhältnis hätte man an so hoch gelegenen Standpunkten kaum erwartet (der höchste liegt 3534 Meter über dem Meeresspiegel).

Der zweite Band enthält in zehn Abschnitten die Arbeiten der Astronomen. Die ersten beiden Abschnitte enthalten die Bestimmungen von Längenunterschieden durch Pulversignale für die Längengradmessung. Die ersten Versuche dieser Art fanden im September 1821 statt. Die Pulversignale wurden auf der Rocca Melone gegeben und an der 170,000 Meter entfernten Mailänder Sternwarte und auf dem nahen Mont Cenis beobachtet. Für die Zeitbestimmung am letzteren Ort war im Garten des Hospizes eine kleine Sternwarte errichtet und darin ein Passagenfernrohr von \textsc{Fortin} aufgestellt worden. Es scheint jedoch nicht von hervorragender Qualität gewesen zu sein, wie für die Zapfen, einen wesentlichen Teil des Instruments, ausdrücklich bemerkt wird. Die Rocca Melone war von hier aus nicht sichtbar. Um die Signale zu sehen, musste man eine etwas entfernte Stelle aufsuchen und die Zeit mit einem Chronometer von \textsc{Earnshaw} dorthin übertragen. Auch die Beobachtungen am Passagenfernrohr wurden meist nach diesem Chronometer notiert. Die Aufzeichnungen machte ein Gehilfe auf ein Zeichen des Beobachters hin. Alle diese Umstände mindern freilich zusammengenommen das Vertrauen in die. Genauigkeit des Endergebnisses, auch wenn die drei Teilergebnisse der drei Beobachtungstage sehr gut übereinstimmen. Dazu kommt, dass man hier die Zeit aus Sternen bestimmte, in Mailand dagegen aus Sonnendurchgängen, und schließlich, dass man beim Passagenfernrohr von \textsc{Fortin} den rechten Winkel zwischen der optischen Achse und der Drehachse offenbar gar nicht justierte. Zumindest wird dieser wichtige Umstand bei diesen Beobachtungen überhaupt nicht erwähnt.

Bei den ähnlichen Arbeiten im Jahr 1822 ging man

\SourceLeaf{379}%
in jeder Hinsicht vorsichtiger vor. Mit Pulversignalen auf dem Mont Tabor verband man den Mont Cenis mit dem Mont Colombier, mit Pulversignalen auf dem Berg Pierre sur autre den Mont Colombier mit dem französischen Dreieckspunkt Puy d’Usson. Zugleich gab man auch auf dem Mont Colombier selbst Signale, um diesen Ort mit der Genfer Sternwarte zu verbinden. Auf dem Mont Cenis und dem Mont-Colombier bestimmte man die Zeit aus Beobachtungen an Passagenfernrohren von \textsc{Lenoir}\footnote{Nach einigen Umständen zu schließen, scheint man 1821 und 1822 auf dem Mont Cenis dasselbe Passagenfernrohr verwendet zu haben, obwohl hier ein anderer Hersteller genannt wird.} und \textsc{Grindel}. Am französischen Standort gründete die Zeitbestimmung auf absoluten Sternhöhen, die mit einem Repetitionskreis gemessen wurden (vgl. \textit{Conn. des tems} 1829 und unsere Anzeige vom 10. Januar 1828). Auf dem Mont Cenis musste man sich jedes Mal drei Wegstunden vom Hospiz entfernen, um die Signale sehen zu können. Schließlich finden wir hier noch die Bestimmung des Längenunterschieds zwischen den Sternwarten von Turin und Mailand durch Pulversignale auf dem S. Bernardo di Fenera zu drei verschiedenen Zeiten \(1823\mathpunct{.}\mathpunct{.}\mathpunct{.}1824\). Dabei waren alle Umstände so günstig, wie sie bei Arbeiten dieser Art nur sein können.

Der dritte Abschnitt enthält die Breitenbestimmungen der Sternwarten auf dem Mont Cenis, auf dem Mont Colombier und in Turin, die beiden ersten mit Repetitionskreisen von \textsc{Troughton} und \textsc{Reichenbach}, die letzte mit dem Meridiankreis von \textsc{Reichenbach}. Die letzten Beobachtungen erreichen nicht ganz den Grad an Übereinstimmung, den man sonst von diesen Instrumenten gewohnt ist. Die Verfasser haben selbst darauf hingewiesen. und lassen offen, ob solche Anomalien wirklich bestehen oder auf einem Fehler bei der Handhabung des Instruments beruhen, der sich künftig aufklären lässt. Der Rezensent räumt ein, dass bei den vielen Vorsichtsmaßnahmen, die dieses Instrument verlangt, niemand, der nicht vor Ort ist, auch nur eine plausible Vermutung dazu äußern kann. Die Art, wie sich die Verfasser zu den Anomalien geäußert haben, veranlasst ihn jedoch, aus eigener Erfahrung ein Beispiel dafür anzuführen, wie geringfügige Umstände Beobachtungen manchmal beeinträchtigen können. Im Laufe mehrerer Jahre war die schöne Übereinstimmung der Beobachtungen an einem Meridiankreis, der dem Turiner vollkommen glich, nur ein einziges Mal

\SourceLeaf{380}%
eine Zeit lang gestört, und der Kollimationsfehler schwankte beträchtlich, wie es zuvor \textit{nie} vorgekommen war. Zunächst wurde die Ursache vergeblich in mancherlei anderen Umständen gesucht. Sie fand sich in einem kleinen Knoten des Fadens, der um die den Verschluss der Libelle sichernde Blasenhaut gebunden war. Der Knoten war ein klein wenig zu dick und berührte die Innenfläche der Hülse. Nachdem er weggeschnitten war, sodass die Glasröhre nur noch die leicht vorstehenden Schraubenspitzen berührte, waren die Beständigkeit des Kollimationsfehlers und die frühere schöne Übereinstimmung aller Beobachtungen sogleich wiederhergestellt. Auch bei den hier behandelten Turiner Beobachtungen bemerken wir beträchtliche Schwankungen des Kollimationsfehlers. Wir meinen die kleineren, die zufällig scheinen. Die größeren Änderungen um mehrere Minuten hatten ohne Zweifel ihren guten, dem Astronomen bekannten Grund, auch wenn er bei den Beobachtungen nicht genannt ist. Heute, da man ein so vorzügliches Mittel hat, den Kollimationsfehler jederzeit ohne Umlegen zu bestimmen, lässt sich die Ursache ähnlicher Anomalien umso leichter finden.

\begingroup\rightskip=0pt plus 1em
Der vierte Abschnitt beschreibt den Anschluss des Mont Cenis an das Dreiecksnetz durch eine besondere Triangulierung und eine kurze, auf dem Bergplateau gemessene Basislinie sowie die astronomische Bestimmung des Azimuts der Verbindungslinie Mont Cenis --- Bellecombe. Letztere wurde zweimal vorgenommen. Die Ergebnisse aus den Jahren 1821, 1822, mit Repetitionskreisen von \textsc{Throughton} und \textsc{Reichenbach}, weichen um \(8^{\prime\prime}6\) voneinander ab. Man nahm den Mittelwert aus beiden, obwohl die spätere Bestimmung bei Weitem zuverlässiger scheint.\par
\endgroup

Ebenso enthalten die beiden folgenden Abschnitte die astronomischen Bestimmungen der Azimute der Richtungslinien Mont Colombier --- Mont Granier und Turin neue Sternwarte --- Superga. In allen drei Fällen dienten die Meridianzeichen der jeweiligen Passagenfernrohre als Grundlage für diese Bestimmungen. Schließlich finden sich im sechsten Abschnitt noch die Arbeiten, mit denen eine frühere astronomische Azimutbestimmung von \textsc{Oriani} an der Mailänder Sternwarte auf die Orientierung der Seite Mailand Domturm --- Busto im französischen Dreiecksnetz übertragen wurde.

Im siebten Abschnitt werden nun aus diesen umfangreichen Arbeiten die Ergebnisse für die Längengradmessung abgeleitet. Man bezog die Messungen

\SourceLeaf{381}%
auf den Parallelkreis, auf dem der Krümmungsradius des Meridians gleich dem Radius eines Kreises ist, dessen Umfang dem gesamten elliptischen Meridian entspricht. Bei der zugrunde gelegten Abplattung 0,00324 ergibt sich für die Breite dieses Parallelkreises \(45^{0}\,3^{\prime}\,29^{\prime\prime}2\). Die geodätischen Messungen ergeben für den ganzen Bogen dieses Parallelkreises zwischen den Meridianen von Mailand (Sternwarte) und Usson 475121,06 Meter, während die Beobachtungen der Pulversignale für den Längenunterschied \(6^{0}\,1^{\prime}\,41^{\prime\prime}7\) ergeben haben. Diese Zahlen kann man als das Hauptergebnis der Messungen betrachten. Durch den Vergleich eines solchen Längengradbogens mit dem Ergebnis einer Breitengradmessung lässt sich theoretisch die Erdabplattung bestimmen. Aus einem solchen Vergleich ihres Ergebnisses mit dem Bogen von Greenwich bis Formentera finden die Verfasser die Abplattung \(\frac{1}{241}\). Wie wenig zuverlässig dieses Verfahren ist, zeigt sich am auffälligsten, wenn man anstelle des ganzen Bogens die einzelnen Stücke auf ähnliche Weise behandelt. Beim Vergleich desselben Meridianbogens mit dem Stück d’Usson --- Colombier findet der Rezensent so die Abplattung \(\frac{1}{169}\), mit dem zweiten Stück Colombier --- Mont Cenis \(\frac{1}{226}\), mit dem vierten, Turin --- Mailand, \(\frac{1}{110}\), mit dem dritten Stück Mont Cenis --- Turin dagegen eine Verlängerung von \(\frac{1}{82}\). Für die genauere Bestimmung der Erddimensionen ist hiervon also wenig zu erwarten. Umso wichtiger sind die Ergebnisse als neue Bestätigung der Unregelmäßigkeit der Erdgestalt, die gerade in Oberitalien im größten Maßstab auftritt. Am deutlichsten treten diese Unregelmäßigkeiten hervor, wenn man die astronomisch bestimmten Längenunterschiede mit denen vergleicht, die aus den geodätischen Messungen nach einer plausiblen Annahme über die Erdgestalt im Großen berechnet wurden. Die Verfasser haben diese Rechnung mit der Abplattung 0,00324 und dem Äquatorradius 6376986 Meter durchgeführt. So ergeben sich die westlichen Längenunterschiede gegenüber Mailand in Zeitmaß
\begin{center}
\begin{tabular}{l|r@{\quad}l|r@{\quad}l|r}
&\multicolumn{2}{c|}{astronomisch}&\multicolumn{2}{c|}{geodätisch}&Unterschied\\
Turin & \(5^{\prime}\) & \(58^{\prime\prime}85\) & \(6^{\prime}\) & \(0^{\prime\prime}93\) & \(-2^{\prime\prime}08\)\\
Mont Cenis & \(9\) & \(0,20\) & \(8\) & \(59,49\) & \(+0,71\)\\
Colombier & \(13\) & \(44,23\) & \(13\) & \(43,84\) & \(+0,39\)\\
D’Usson & \(24\) & \(6,78\) & \(24\) & \(8,02\) & \(-1,24\)
\end{tabular}
\end{center}

\SourceLeaf{382}%
\hspace*{\parindent}Je weniger sich hier der anomale Verlauf verkennen lässt, desto interessanter wird die Frage, ob die astronomisch bestimmten Azimute der Dreiecksseiten ähnliche Anomalien zeigen. Nach einem Satz, den \textsc{Laplace} zwar unter besonderen Einschränkungen aufgestellt hat, der sich aber weit verallgemeinern lässt, steht die Konvergenz der Meridiane tatsächlich in einem notwendigen und von der Erdgestalt unabhängigen Zusammenhang mit dem Längenunterschied. sodass sich beim Fortschreiten entlang einer Kette geodätischer Linien die Unregelmäßigkeiten der einen aus denen des anderen \textit{a priori} berechnen lassen. Wie wir berichtet haben, wurden die astronomischen Azimutbestimmungen an den vier Hauptorten Mailand, Turin, Mont Cenis und Colombier mit großer Sorgfalt vorgenommen. Daher haben die Verfasser die Orientierungen an den drei zuletzt genannten Orten mit denen verglichen, die sich ergeben, wenn man die Orientierung in Mailand mithilfe der geodätischen Messungen überträgt. Dabei legten sie die zuvor angegebenen Abmessungen des Erdsphäroids zugrunde. Die Differenzen sind
\begin{center}\begin{tabular}{lr}
für Turin & \(-5^{\prime\prime}5\)\\
Mont Cenis & \(-51,2\)\\
Colombier & \(-25,2\)
\end{tabular}\end{center}
Auch hier erkennt man also außerordentlich große Anomalien. Berechnet man daraus nach dem erwähnten Satz die Anomalien der Längenunterschiede (indem man durch das Fünfzehnfache des Sinus der Breite von Mailand teilt und das Vorzeichen ändert), so erhält man Werte, die von den unmittelbar gefundenen ganz verschieden sind, nämlich
\begin{center}\begin{tabular}{l|r|r}
& \multicolumn{1}{c|}{Berechnete} & \multicolumn{1}{c}{Unterschied zur}\\
& \multicolumn{1}{c|}{Anomalie} & \multicolumn{1}{c}{beobachteten Anomalie}\\
Turin & \(+0^{\prime\prime}52\) & \(+2^{\prime\prime}60\)\\
Mont Cenis & \(+4,81\) & \(+4,11\)\\
Colombier & \(+2,34\) & \(+1,95\)
\end{tabular}\end{center}
Die Verfasser bemerken über \textit{diese} Unterschiede lediglich, dass sie zu groß seien, um sie der Anhäufung der Fehler bei den Winkelmessungen zuschreiben zu können. Sie lassen uns also im Dunkeln darüber, was wir davon halten sollen. Nach unserer Ansicht sind diese drei Zahlen von größter

\SourceLeaf{383}%
Bedeutung, weil sie uns einen unbestreitbaren Maßstab für die Genauigkeit der Arbeiten selbst geben. Abgesehen von Rechenfehlern können sie bis auf unmerkliche Kleinigkeiten nichts anderes sein als die zusammengefassten Fehler aus den astronomischen Längenbestimmungen, den Azimutbestimmungen und den Winkelmessungen im Dreiecksnetz. Diese Einflüsse lassen sich freilich nicht voneinander trennen, doch ist das Vorliegen des Gesamtfehlers unabhängig von den Unregelmäßigkeiten der Erdgestalt eine unleugbare Tatsache, auch wenn man seine bisherige Einschätzung der bei allen drei Arbeiten erreichten \textit{absoluten} Genauigkeit merklich herabsetzen muss. Vermutlich hat jede ihren Anteil beigetragen. obwohl wir dazu neigen, die größere Hälfte den gemessenen Dreieckswinkeln zuzuschreiben. Die meisten Arbeiten, die in diese Vergleiche eingehen, finden wir zwar in diesem Werk. Die Winkelmessungen zwischen Mailand und Superga, die in früheren Jahren von französischen Ingenieuren ausgeführt wurden, sind aber nur in abgekürzter und bereits ausgeglichener Form wiedergegeben, sodass sich der Grad ihrer Genauigkeit überhaupt nicht beurteilen lässt. In der \textit{Connaissance des tems} von 1829, S.\,288, finden wir immerhin, dass dabei Fehler in den Winkelsummen bis zu \(6^{\prime\prime}8\) vorkommen. Auch das für die Übertragung der Orientierung bei der Verbindung der Sternwarten von Mailand und Turin sehr wichtige Dreieck aus Superga und der alten und der neuen Sternwarte in Turin (S.\,254) scheint nicht ganz mit der erforderlichen Genauigkeit gemessen worden zu sein. Zur Klärung dieser so wichtigen Frage wäre es sehr wünschenswert, dass die dortigen Astronomen wenigstens zwischen den beiden Sternwarten eine neue geodätische Verbindung herstellen. Mit zwei Heliotropen und dem von beiden Sternwarten sichtbaren Standort S.\,Bernardo di Fenera wäre das äußerst leicht. Wenn von dort auch nur einer der übrigen früheren Zwischenpunkte sichtbar ist, woran kaum zu zweifeln ist, würde die ganze Arbeit nur die Messung von vier Winkeln erfordern.

Im achten Abschnitt finden wir eine sehr interessante und verdienstvolle Arbeit, eine vollständige Wiederholung der von \textsc{Beccaria} 1762\,.\,.\,.\,1764 durchgeführten Breitengradmessung. Bekanntlich ließ sich ihr Ergebnis mit den in anderen Ländern gemessenen Graden überhaupt nicht in Einklang bringen. Die Krümmung des Bogens zwischen den Endpunkten Mondovi und Andrate

\SourceLeaf{384}%
war viel geringer, als sie bei einer als regelmäßig vorausgesetzten Erdgestalt sein sollte. Die neue Messung hat gezeigt, dass \textsc{Beccaria} bei der astronomischen Bestimmung dieser Krümmung tatsächlich einen Fehler von \(13^{\prime\prime}41\) begangen hat (der bei der Unvollkommenheit seiner Instrumente sehr verzeihlich ist). Das Vorzeichen dieses Fehlers ist aber das Gegenteil des vermuteten, und die Anomalie vergrößert sich somit noch um diesen Betrag. Die aus den geodätischen Messungen mit den oben angegebenen Elementen berechnete Amplitude beträgt nämlich (auf \textsc{Beccarias} Endpunkte bezogen) \(1^{0}\,8^{\prime}\,18^{\prime\prime}91\), die aus \textsc{Beccarias} astronomischen Beobachtungen folgende \(1^{0}\,7^{\prime}\,44^{\prime\prime}30\) und die neu bestimmte \(1^{0}\,7^{\prime}\,31^{\prime\prime}07\). Die neue Messung wurde mit so guten Hilfsmitteln und mit so außerordentlicher Sorgfalt durchgeführt, dass man sich gezwungen sieht, diesen großen Unterschied von \(47^{\prime\prime}84\) fast ganz als eine Unregelmäßigkeit der Erdgestalt anzusehen, die bemerkenswerteste Tatsache dieser Art, die bisher in den Annalen der höheren Geodäsie vorgekommen ist. Höchstwahrscheinlich ist die Anziehung der Alpenketten, die diese Messung im Norden und Süden begrenzen, eine Hauptursache dieses Phänomens. Ebenso wahrscheinlich hat die ungleiche Dichte der tieferen Erdschichten, vielleicht bis in große Tiefe hinab, einen mindestens ebenso großen Anteil daran. Zumindest lassen sich ähnliche, sehr beträchtliche Unterschiede zwischen ganz in der Ebene liegenden Punkten (z.\,B. eine Anomalie von \(21^{\prime\prime}9\) zwischen Mailand und Parma) kaum anders erklären. Wir fügen hinzu, dass sich mit der zunehmenden Zahl sorgfältig ausgeführter Gradmessungen immer mehr die Überzeugung durchsetzt, dass solche Abweichungen nur ihrer Größe nach als Ausnahmen gelten dürfen und dass sie sich in größerem oder kleinerem Maßstab überall zeigen. Die Verfasser haben eine interessante vergleichende Übersicht über die astronomisch bestimmten und die aus geodätischen Messungen berechneten Polhöhen an 34 Punkten gegeben, die über halb Europa verstreut und durch Dreiecke miteinander verbunden sind. Freilich kann man sie nur als einen unvollkommenen Versuch ansehen, da sie zum größten Teil lediglich auf unbeglaubigten, bruchstückhaften Mitteilungen über die Ergebnisse der geodätischen Messungen beruht. Leider sind nämlich die meisten dieser Messungen in Frankreich, Italien, Österreich und Bayern immer noch nicht veröffentlicht.

Derselbe Abschnitt enthält außerdem eine neue Messung einer kurzen Basislinie bei Turin, die einige Umstände der von Herrn~%

\SourceLeaf{385}%
\textsc{von} \textsc{Zach} dort 1809 durchgeführten Triangulierung deutlicher erkennen lässt.

Im folgenden Abschnitt findet man verschiedene interessante Beobachtungen und Untersuchungen zum Zustand der Atmosphäre. Es sind dies gleichzeitige meteorologische Beobachtungen im Hospiz auf dem Mont Cenis und in Mailand, eine barometrische Höhenbestimmung des ersteren Orts und des Mont Colombier, eine trigonometrische Höhenbestimmung des Mont-blanc (4802,7 Meter) und des Monte Rosa (4619,6 Meter) und schließlich Untersuchungen zur terrestrischen Refraktion. Diese wird aus den Höhenwinkeln dreier Berge, Rocca Melone, Monte Viso und Monte Rosa, bestimmt, die an drei Punkten (Mailand, Turin, Mondovi) beobachtet wurden. Dabei werden die absoluten Höhen der drei Standpunkte als bekannt vorausgesetzt und die Höhen der beobachteten Punkte eliminiert. Dieses Verfahren kann wenig Sicherheit bieten und hat, wie eine genauere Prüfung zeigt, auch wenig Übereinstimmung ergeben. Wir möchten daher dem Endergebnis für das Verhältnis der Erdkrümmung zur \textit{gesamten} Refraktion (5,28 zu 1) wenig Gewicht beimessen. Die Rechnung aus sechs Paaren gegenseitiger Zenitdistanzen zwischen Hauptdreieckspunkten ergibt dieses Verhältnis im Mittel viel kleiner, nämlich 1 zu 0,1235, in sehr enger Übereinstimmung mit den Ergebnissen der hannoverschen und livländischen Gradmessung.

Der zehnte Abschnitt befasst sich mit der oft behandelten Aufgabe, aus der Breite des einen Endpunkts einer gegebenen Dreiecksseite und ihrem Azimut an diesem Endpunkt dieselben Größen für den anderen Endpunkt sowie den Längenunterschied auf dem elliptischen Sphäroid zu finden. Die Herleitung enthält nur eine Umformung der Formeln von \textsc{Legendre}, um die wahre Breite anstelle der sogenannten reduzierten Breite einzuführen. Die Formeln sind bis einschließlich der Größen dritter Ordnung genau, sofern man die Abplattung und die Dreiecksseite (den Erdradius als Einheit genommen) als Größen erster Ordnung betrachtet. Bei der Anwendung auf die vorliegenden Messungen hat man die Größen dritter Ordnung weggelassen, weil das für die Praxis genau genug sei. Das kann man allerdings nur zugestehen, sofern man die Ergebnisse lediglich zum Vergleich mit den astronomischen Bestimmungen verwenden will. Dazu ist es in der Tat unnötig, jene mit viel größerer Genauigkeit zu berechnen, als diese zulassen. Geht man aber von einem anderen Gesichtspunkt aus und berechnet die geodätischen Ergebnisse so genau, wie es

\SourceLeaf{386}%
die Messungen selbst erlauben, sodass man aus jenen (den geodätischen Längen und Breiten) die gemessenen Winkel rückwärts wenigstens mit derselben Genauigkeit berechnen kann, mit der sie gemessen wurden, so reichen die abgekürzten Formeln bei Weitem nicht aus. Bei sehr großen Dreiecken wäre es dann sogar wünschenswert, auch noch die Glieder vierter Ordnung berücksichtigen zu können. Bei einer anderen Form der Rechnung lässt sich das mit sehr flexiblen Methoden erreichen. Hier ist jedoch nicht der Ort, das weiter auszuführen, und wir begnügen uns damit, auf dieses Bedürfnis der höheren Geodäsie hinzuweisen. Das Werk selbst bietet verschiedene Fälle, in denen die großen Vorteile einer solchen Behandlung spürbar werden. So wurden z.\,B. die bei den Azimutbestimmungen an der Turiner Sternwarte vorgenommenen Einschneidungen der Dreieckspunkte Masse, Monte Soglio und Rocca Melone überhaupt nicht genutzt. Unter der genannten Voraussetzung hätten sie ohne Mühe eine sehr wertvolle Kontrolle und eine größere Genauigkeit ermöglicht.


\Needspace{10\baselineskip}
\pdfbookmark[0]{Anzeigen. Mémorial du dépôt général de la guerre. 1830.}{de-anzeigen-memorial-1830}\hypertarget{de-anzeigen-memorial-1830}{}\zlabel{de-anzeigen-memorial-1830}
\begin{center}
\rule{.85\textwidth}{.3pt}\par
Göttingische gelehrte Anzeigen.\quad 29. April 1830.\par
\rule{.85\textwidth}{.3pt}
\end{center}
\hspace*{\parindent}\textit{Mémorial du dépôt général de la guerre, imprimé par ordre du ministre.} Bd.\,I, 1829 (für 1802---1803), 696 Seiten. Bd.\,III, 1826 (für 1825), 466 Seiten. Bd.\,IV, 1828 (für 1826), 494 Seiten. Bd.\,V, 1829 (für 1827---1828), 490 Seiten im Quartformat. Mit zahlreichen Karten und Plänen. Paris bei \textsc{Picquet}.

Die Militärzeitschrift mit dem oben genannten Titel wurde 1802 auf Anregung des Generals \textsc{Andreossy}, des damaligen Direktors des Depots, gegründet. Man wollte nach und nach einen Teil der Schätze dieser bedeutenden Einrichtung, die während der Revolutionskriege ins Unermessliche bereichert worden war, für die Kriegswissenschaft und ihre Hilfswissenschaften, Geschichte, Topografie, Geodäsie, Statistik und so weiter, nutzbar machen. Dazu wollte man die Muße des gerade eingetretenen Friedens nutzen. So erschienen die ersten Hefte der Zeitschrift rasch nacheinander. Als der Krieg jedoch bald wieder ausbrach, geriet ihr Erscheinen allmählich erneut ins Stocken, und mit dem siebten

\SourceLeaf{387}%
Heft (1810) wurde sie ganz eingestellt. General \textsc{Guilleminot}, der 1822 die Leitung des Depots übernahm, fasste als Erster den Plan, die Zeitschrift regelmäßig fortzusetzen. Sein kommissarischer Stellvertreter, General \textsc{Delachasse de Verigny}, arbeitete den Plan bis zur Ausführungsreife aus. Zugleich beschloss man, die Form etwas zu ändern und auch die sieben älteren Hefte. deren Exemplare vergriffen waren, in dem für die Fortsetzung gewählten Quartformat neu zu drucken. Für diesen Neudruck der früheren Hefte sind die ersten beiden Bände der neuen Ausgabe vorgesehen. Der erste liegt uns zusammen mit drei Bänden der Fortsetzung vor, der zweite soll demnächst nachgeliefert werden.

Das \textit{Dépôt de la guerre} wurde erstmals 1688 unter der Regierung \textsc{Ludwigs} XIV. vom Minister \textsc{Louvois} gegründet. Anfangs war es jedoch nur ein Archiv, in dem der gesamte amtliche Schriftverkehr der Armee hinterlegt wurde. Seine heutige Gestalt gewann es erst nach und nach, als sich sein Aufgabenbereich erweiterte und seine Organisation festigte. Seinen besonderen, großartigen Charakter erhielt es erst, seit es zur zentralen Stelle geworden ist, an der alle Ergebnisse der Arbeit eines selbstständigen Korps, der Ingenieurgeografen, zusammenlaufen. Einen Eindruck vom Umfang der Tätigkeit der Einrichtung gibt die Tatsache, dass ihre jährlichen Kosten 1801 auf 110000 Franken veranschlagt wurden. Darin waren die Gehälter des Personals noch nicht enthalten. Diese beliefen sich 1793 auf 231100 Franken.

An eine Zeitschrift, die aus einer so überaus reichen Quelle schöpfen kann, darf man hohe Ansprüche stellen. Sie werden umso besser erfüllt, je mehr die Herausgeber darauf achten, wichtiges, der Öffentlichkeit bisher unzugängliches Material zu veröffentlichen und alles auszuschließen, was die Wissenschaft nicht weiterbringt.

Wir finden die älteren Artikel viel weiter von diesem Ideal entfernt als die neuere Fortsetzung. Abgesehen von einem Aufsatz über die Hydrographie eines Teils von Frankreich und einer Notiz zur Geschichte des \textit{Dépôt de la guerre} hätten die Artikel des ersten Bandes tatsächlich ebenso gut geschrieben werden können, wenn es das \textit{Dépôt} gar nicht gegeben hätte. Ohne das Interesse zu bestreiten, das mehrere Aufsätze vor dreißig Jahren wecken konnten und zum Teil noch heute wecken, kann

\SourceLeaf{388}%
man doch einen großen Teil des Inhalts nur als Abhandlungen ansehen, in denen elementare Gegenstände eher breit als gründlich behandelt werden. Es wäre jedoch unpassend, diese Arbeiten. die einer längst vergangenen Zeit angehören, heute noch im Einzelnen zu kritisieren.

Weit gehaltvoller erscheint dagegen die neue Fortsetzung, in der Militärs, Historiker und Geografen viel Lehrreiches finden. Wir nennen hier nur die Darstellung der Schlacht bei Marengo, die Geschichte des Feldzugs in Deutschland im Jahr 1800 (die beinahe den ganzen fünften Band füllt) und die militärische Beschreibung des Einzugsgebiets der Donau, alles durch zahlreiche Karten und Pläne erläutert. Hinzu kommen die Verhandlungen einer eigens eingesetzten Kommission über die zweckmäßigste Darstellung des Geländes. Sie erörtern die Frage von vielen Seiten und veranschaulichen sie mit einer beträchtlichen Anzahl von Probezeichnungen nach unterschiedlichen Methoden. Mit Interesse wird man im Briefwechsel des Grafen \textsc{de Gisors} mit seinem Vater, dem Herzog \textsc{de Belle-Isle}, die Gespräche lesen, die der Graf ein Jahr vor Ausbruch des Siebenjährigen Krieges mit \textsc{Friedrich} dem Zweiten über militärische Fragen führte. Das gilt auch für eine Reihe bisher ungedruckter, teilweise eigenhändiger Briefe \textsc{Ludwigs} XIV., denen ein Faksimile beigegeben ist. Allerdings können sie nicht alle Leser von dem Standpunkt aus betrachten, den die Herausgeber den französischen Lesern nahelegen wollen, wenn sie in der Einleitung dazu bemerken: \textsc{Montesquieu} \textit{regarde comme le devoir de tout écrivain homme de bien de contribuer, autant qu’il est en lui, à donner à ses concitoyens des raisons d’aimer ceux à qui ils doivent obéir. Rien n’entre mieux dans cette noble pensée de} \textsc{Montesquieu}, \textit{que la publication de ces lettres et de celles qui pourront les suivre, et tout le monde reconnaîtra dans les successeurs du grand roi tout ce que son coeur avait de paternel et son âme d’héroïque.} Schließlich dürfen wir die Berichte im 3. und 4. Band über die neue große Karte von Frankreich nicht mit Stillschweigen übergehen. Ihre Ausführung wurde durch eine königliche Verordnung vom 6. August 1817 angeordnet. Zunächst wollte man die Aufnahme im Maßstab 1 zu 10000 und den Stich im Maßstab 1 zu 50000 ausführen. Dabei veranschlagte man insgesamt 611 Blätter, jedes 800 Millimeter breit und 500 Millimeter hoch, und glaubte, die ganze Arbeit in 20 Jahren vollenden zu können. Man ließ diesen Plan jedoch bald fallen und reduzierte den Maßstab für die

\SourceLeaf{389}%
Aufnahme auf 1 zu 40000 und für den Stich auf 1 zu 80000. Danach veranschlagte man die Anzahl der Blätter (in derselben Größe wie oben) auf 208, die erforderliche Zeit auf 15 Jahre, die Kosten für die Arbeit, den Stich und den Druck von 3000 Exemplaren auf 4232000 Franken und schließlich den Verkaufspreis für jedes Blatt auf 7 Franken 50 Centimen oder für die ganze Karte auf 1560 Franken. Die gesamte Arbeit fällt in die Zuständigkeit des Depots. Man rechnet dabei aber mit der Mitwirkung der Katasterbehörde, obwohl aus dem Bericht nicht recht klar wird, in welchem Umfang. Wie es scheint, erwartet man von dieser (einem anderen Ministerium unterstellten) Behörde sämtliche Detailarbeiten, sodass den Ingenieurgeografen bei der Aufnahme nur die trigonometrischen Arbeiten und die Höhenbestimmungen zufallen. Diese Abhängigkeit von einer anderen Behörde, mit der es anscheinend keine recht harmonische Zusammenarbeit gibt (das Scheitern des ersten Plans wird der unzureichenden Unterstützung durch die Katasterbehörde zugeschrieben), könnte den erhofften raschen Fortgang dieses großen Unternehmens erheblich beeinträchtigen. Nach Abschluss der Arbeit soll noch ein umfangreiches Verzeichnis erscheinen, das sowohl die Zahlenwerte für Lage und Höhe der trigonometrischen Punkte als auch alle ihnen zugrunde liegenden Messungen bekannt macht. Damit würden freilich alle Wünsche erfüllt. Doch es ist zu befürchten, dass dieser Zeitpunkt noch sehr weit entfernt ist. Auch für weitergehende wissenschaftliche Fragen sind vor allem die Dreiecke und Dreieckspunkte erster Ordnung von größtem Interesse. Wir können daher den lebhaften Wunsch nicht unterdrücken, dass man die vollständige Veröffentlichung der Dreiecke erster Ordnung (die alle bereits gemessen sind) nicht so lange hinausschiebt und sie zum Nutzen der Wissenschaft sogleich zugänglich macht. Wer sich für höhere Geodäsie interessiert, wäre umso dankbarer, wenn die künftigen Bände des Memorials diese Wünsche erfüllten. da sie in den bisher erschienenen, in anderer Hinsicht so gehaltreichen Bänden am wenigsten berücksichtigt wurden und die wenigen theoretischen Abhandlungen und Hilfstafeln keinen Ersatz für die fehlenden \textit{Tatsachen} bieten, die das Depot doch so reichlich liefern könnte.
\begin{center}\rule{.3\textwidth}{.3pt}\end{center}


\clearpage
\SourceLeaf{390}
\fancyhead[L]{\small VERSCHIEDENE AUFSÄTZE.}
\pdfbookmark[0]{Verschiedene Aufsätze.}{de-verschiedene-aufsaetze}\hypertarget{de-verschiedene-aufsaetze}{}\zlabel{de-verschiedene-aufsaetze}
\pdfbookmark[1]{Bestimmung der größten Ellipse. 1810.}{de-groesste-ellipse-1810}
\begin{center}
{\Large VERSCHIEDENE AUFSÄTZE.}\par\bigskip
\rule{.85\textwidth}{.3pt}\par
v.\ \textsc{Zach}. Monatliche Correspondenz für Erd- und Himmelskunde. August 1810.\par
\rule{.85\textwidth}{.3pt}\par\bigskip
BESTIMMUNG DER GRÖSSTEN ELLIPSE\par\medskip
DIE DIE VIER SEITEN EINES GEGEBENEN VIERECKS BERÜHRT.\par\bigskip
\rule{.15\textwidth}{.3pt}
\end{center}
\hspace*{\parindent}Die Lage aller Punkte in der Ebene des Vierecks bestimme ich durch Abszissen und Ordinaten. Die Abszissenachse und ihren Ursprung wähle ich zunächst ganz nach Belieben. Zur Bestimmung des Vierecks verwende ich anstelle seiner Eckpunkte die Schnittpunkte seiner Seiten mit den Senkrechten, die vom Ursprung der Abszissenachse auf diese Seiten gefällt werden. Diese Senkrechten seien \(a,a^{\prime},a^{\prime\prime},a^{\prime\prime\prime}\), und ihre Neigungen gegen die Abszissenachse seien \(A,A^{\prime},A^{\prime\prime},A^{\prime\prime\prime}\), sodass die Koordinaten der genannten vier Schnittpunkte lauten
\[
\begin{array}{ll}
a\cos A,&a\sin A\\
a^{\prime}\cos A^{\prime},&a^{\prime}\sin A^{\prime}\\
a^{\prime\prime}\cos A^{\prime\prime},&a^{\prime\prime}\sin A^{\prime\prime}\\
a^{\prime\prime\prime}\cos A^{\prime\prime\prime},&a^{\prime\prime\prime}\sin A^{\prime\prime\prime}
\end{array}
\]

\par
\SourceLeaf{391}%
Ferner sei \(r\). der Abstand des Mittelpunkts der gesuchten Ellipse vom Ursprung der Abszissenachse und \(\varphi\) der Winkel, den die vom Ursprung zum Mittelpunkt gezogene Gerade mit der Abszissenachse bildet. Die Koordinaten des Ellipsenmittelpunkts seien also \(r\cos\varphi,r\sin\varphi\). Daraus ergibt sich leicht für die Senkrechte von diesem Mittelpunkt auf die erste Seite des Vierecks die Länge
\[
=a-r\cos(A-\varphi)
\]
Die Senkrechten auf die übrigen drei Seiten lassen sich ebenso ausdrücken.

Bezeichnet man die große Halbachse der Ellipse mit \(\alpha\), die kleine Halbachse mit \(\beta\) und deren Neigung gegen die Abszissenachse mit \(\psi\), so ist offenbar \(A-\psi\) die Neigung der Senkrechten vom Mittelpunkt auf die erste Seite des Vierecks gegen die kleine Halbachse. Soll jene Seite die Ellipse berühren, so lässt sich diese Senkrechte aus bekannten Gründen durch
\[
\BareRoot{[\alpha\alpha\sin(A-\psi)^2+\beta\beta\cos(A-\psi)^2]}
\]
ausdrücken. Man hat also die Gleichung
\[
a-r\cos(A-\varphi)=\BareRoot{[\alpha\alpha\sin(A-\psi)^2+\beta\beta\cos(A-\psi)^2]}
\]
und ebenso drei weitere gleichartige Gleichungen, wenn man \(a\) und \(A\) durch die Zeichen für die übrigen Seiten ersetzt. Beseitigt man also die Wurzel und setzt der Kürze halber
\[
\begin{aligned}
rr-\alpha\alpha-\beta\beta&=t\\
\alpha\alpha-\beta\beta&=u
\end{aligned}
\]
so lauten unsere vier Gleichungen
\begingroup\fontsize{10}{12}\selectfont
\[
\begin{array}{rl}
\mathrm{I.}&2aa+t-4ar\cos(A-\varphi)+rr\cos2(A-\varphi)-u\cos2(A-\psi)=0\\
\mathrm{II.}&2a^{\prime}a^{\prime}+t-4a^{\prime}r\cos(A^{\prime}-\varphi)+rr\cos2(A^{\prime}-\varphi)-u\cos2(A^{\prime}-\psi)=0\\
\mathrm{III.}&2a^{\prime\prime}a^{\prime\prime}+t-4a^{\prime\prime}r\cos(A^{\prime\prime}-\varphi)+rr\cos2(A^{\prime\prime}-\varphi)-u\cos2(A^{\prime\prime}-\psi)=0\\
\mathrm{IV.}&2a^{\prime\prime\prime}a^{\prime\prime\prime}+t-4a^{\prime\prime\prime}r\cos(A^{\prime\prime\prime}-\varphi)+rr\cos2(A^{\prime\prime\prime}-\varphi)-u\cos2(A^{\prime\prime\prime}-\psi)=0
\end{array}
\]
\endgroup
Multipliziert man die erste Gleichung mit \(\sin2(A^{\prime\prime}-A^{\prime})\), die zweite mit \(\sin2(A-A^{\prime\prime})\), die dritte mit \(\sin2(A^{\prime}-A)\) und addiert die Produkte, so erhält man (siehe Art.\,78 meiner \textit{Theoria motus corporum coelestium})

\SourceLeaf{392}%
\[
\begin{aligned}
\mathrm{V.}\quad&2aa\sin2(A^{\prime\prime}-A^{\prime})+2a^{\prime}a^{\prime}\sin2(A-A^{\prime\prime})+2a^{\prime\prime}a^{\prime\prime}\sin2(A^{\prime}-A)\\
&\quad+t[\sin2(A^{\prime\prime}-A^{\prime})+\sin2(A-A^{\prime\prime})+\sin2(A^{\prime}-A)]\\
&\quad-4ar\cos(A-\varphi)\sin2(A^{\prime\prime}-A^{\prime})\\
&\quad-4a^{\prime}r\cos(A^{\prime}-\varphi)\sin2(A-A^{\prime\prime})\\
&\quad-4a^{\prime\prime}r\cos(A^{\prime\prime}-\varphi)\sin2(A^{\prime}-A)=0
\end{aligned}
\]
\par
Die Summe, mit der \(t\) hier multipliziert wird, lässt sich auch durch
\[
4\sin(A^{\prime\prime}-A^{\prime})\sin(A^{\prime\prime}-A)\sin(A^{\prime}-A)
\]
ausdrücken.

Behandelt man die Gleichungen I, II, IV auf ähnliche Weise, erhält man eine entsprechende Gleichung VI, die sich von V nur dadurch unterscheidet, dass \(a^{\prime\prime},A^{\prime\prime}\) durch \(a^{\prime\prime\prime},A^{\prime\prime\prime}\) ersetzt wird. Eliminiert man aus den beiden Gleichungen V und VI die Größe \(t\), so sieht man leicht, dass sich eine Gleichung der Form
\[
\mathrm{VII.}\qquad B+Cr\cos\varphi+Dr\sin\varphi=0
\]
ergibt, wobei \(B,C,D\) bekannte Größen bezeichnen. Ihre Werte lassen sich leicht bestimmen, doch werden wir bald zeigen, wie sich diese Rechnung vermeiden lässt. Aus Gleichung VII geht hervor, dass der Mittelpunkt jeder Ellipse, die die vier Seiten unseres Vierecks berührt, auf einer Geraden liegt. Diese ist gegen die Abszissenachse um einen Winkel mit der Tangente \(=-\frac{C}{D}\) geneigt, und der Schnittpunkt hat die Abszisse \(-\frac{B}{C}\). Die Lage dieser Geraden lässt sich aber viel leichter mit folgender Überlegung bestimmen. Eine Diagonale des Vierecks kann man als eine verschwindende Ellipse auffassen, die die Seiten des Vierecks berührt. Ihr Mittelpunkt liegt dann offenbar in der Mitte der Diagonale. Daraus folgt leicht, dass die oben genannte Gerade, der geometrische Ort der Mittelpunkte aller Ellipsen, die die vier Seiten des Vierecks berühren, die Verbindungslinie der Mittelpunkte beider Diagonalen sein muss. Sie lässt sich demnach leicht finden. Dazu füge ich noch zwei Bemerkungen hinzu.

1) Fallen beide Mittelpunkte zusammen (in diesem Fall ist das Viereck ein Parallelogramm), so entfällt freilich diese Bestimmung der

\SourceLeaf{393}%
Geraden. In diesem Fall lässt sich aber leicht zeigen, dass der gemeinsame Mittelpunkt notwendig auch der Mittelpunkt der Ellipse selbst ist.

2) Verlängert man zwei gegenüberliegende Seiten des Vierecks bis zu ihrem Schnittpunkt und ebenso die beiden anderen, so kann man auch die Strecke zwischen diesen beiden Schnittpunkten als verschwindende Ellipse auffassen, die die vier Seiten des Vierecks berührt. Ihr Mittelpunkt muss also auf derselben Geraden liegen, die die Mittelpunkte der beiden Diagonalen verbindet. Diese allgemeine Eigenschaft jedes Vierecks ist meines Wissens bisher noch nicht bemerkt worden. Ich werde sie weiter unten auf einfache Weise direkt beweisen.

Um die Rechnungen noch weiter abzukürzen, nehme ich nun an, dass diese Gerade selbst als Abszissenachse gewählt wurde und folglich \(\varphi=0\) gilt. Der Ursprung der Abszissen bleibt wie zuvor beliebig. Gerade die Wahl \(\varphi=0\) macht eine der vier Grundgleichungen entbehrlich. Zur Bestimmung der vier unbekannten Größen \(t,u,r,\psi\) haben wir also zum einen die drei Gleichungen
\[
\begin{aligned}
2aa+t-4ar\cos A+rr\cos2A-u\cos2(A-\psi)&=0\\
2a^{\prime}a^{\prime}+t-4a^{\prime}r\cos A^{\prime}+rr\cos2A^{\prime}-u\cos2(A^{\prime}-\psi)&=0\\
2a^{\prime\prime}a^{\prime\prime}+t-4a^{\prime\prime}r\cos A^{\prime\prime}+rr\cos2A^{\prime\prime}-u\cos2(A^{\prime\prime}-\psi)&=0
\end{aligned}
\]
und zum anderen die Bedingung, dass der Flächeninhalt der Ellipse, dem das Produkt \(\alpha\beta\) offenbar proportional ist. und folglich auch \(4\alpha\alpha\beta\beta\) oder \((rr-t)^2-uu\) maximal sein soll.

Setzt man der Kürze halber \(rr-t=\theta\) und
\[
\begin{aligned}
b&=2(a-r\cos A)^2\\
b^{\prime}&=2(a^{\prime}-r\cos A^{\prime})^2\\
b^{\prime\prime}&=2(a^{\prime\prime}-r\cos A^{\prime\prime})^2
\end{aligned}
\]
so werden die obigen Gleichungen zu
\[
\begin{aligned}
\theta+u\cos2(A-\psi)&=b\\
\theta+u\cos2(A^{\prime}-\psi)&=b^{\prime}\\
\theta+u\cos2(A^{\prime\prime}-\psi)&=b^{\prime\prime}
\end{aligned}
\]

\SourceLeaf{394}%
woraus sich nach den entsprechenden Rechnungen leicht ergibt
\[
\begin{aligned}
&4\theta\sin(A^{\prime\prime}-A^{\prime})\sin(A-A^{\prime\prime})\sin(A^{\prime}-A)\\
&\qquad=b\sin2(A^{\prime\prime}-A^{\prime})+b^{\prime}\sin2(A-A^{\prime\prime})+b^{\prime\prime}\sin2(A^{\prime}-A)
\end{aligned}
\]
\[
\begin{aligned}
&4uu\sin(A^{\prime\prime}-A^{\prime})^2\sin(A-A^{\prime\prime})^2\sin(A^{\prime}-A)^2\\
&\qquad=bb\sin(A^{\prime\prime}-A^{\prime})^2\\
&\qquad\quad+b^{\prime}b^{\prime}\sin(A-A^{\prime\prime})^2\\
&\qquad\quad+b^{\prime\prime}b^{\prime\prime}\sin(A^{\prime}-A)^2\\
&\qquad\quad+2b^{\prime}b^{\prime\prime}\cos(A^{\prime\prime}-A^{\prime})\sin(A-A^{\prime\prime})\sin(A^{\prime}-A)\\
&\qquad\quad+2bb^{\prime\prime}\sin(A^{\prime\prime}-A^{\prime})\cos(A-A^{\prime\prime})\sin(A^{\prime}-A)\\
&\qquad\quad+2bb^{\prime}\sin(A^{\prime\prime}-A^{\prime})\sin(A-A^{\prime\prime})\cos(A^{\prime}-A)
\end{aligned}
\]
und daraus
\[
\begin{aligned}
&4(\theta\theta-uu)\sin(A^{\prime\prime}-A^{\prime})^2\sin(A-A^{\prime\prime})^2\sin(A^{\prime}-A)^2\\
&\qquad=-bb\sin(A^{\prime\prime}-A^{\prime})^4\\
&\qquad\quad-b^{\prime}b^{\prime}\sin(A-A^{\prime\prime})^4\\
&\qquad\quad-b^{\prime\prime}b^{\prime\prime}\sin(A^{\prime}-A)^4\\
&\qquad\quad+2b^{\prime}b^{\prime\prime}\sin(A-A^{\prime\prime})^2\sin(A^{\prime}-A)^2\\
&\qquad\quad+2bb^{\prime\prime}\sin(A^{\prime\prime}-A^{\prime})^2\sin(A^{\prime}-A)^2\\
&\qquad\quad+2bb^{\prime}\sin(A^{\prime\prime}-A^{\prime})^2\sin(A^{\prime\prime}-A)^2
\end{aligned}
\]
\par
Ich habe diese Formeln hier aufgenommen, weil sie bisweilen auch in anderen Fällen nützlich sind. Man sieht leicht, dass der Ausdruck auf der rechten Seite das Produkt der vier Faktoren ist.
\[
\begin{array}{l}
+\BareRoot{b}.\sin(A^{\prime\prime}-A^{\prime})+\BareRoot{b^{\prime}}.\sin(A-A^{\prime\prime})+\BareRoot{b^{\prime\prime}}.\sin(A^{\prime}-A)\\
-\BareRoot{b}.\sin(A^{\prime\prime}-A^{\prime})+\BareRoot{b^{\prime}}.\sin(A-A^{\prime\prime})+\BareRoot{b^{\prime\prime}}.\sin(A^{\prime}-A)\\
+\BareRoot{b}.\sin(A^{\prime\prime}-A^{\prime})-\BareRoot{b^{\prime}}.\sin(A-A^{\prime\prime})+\BareRoot{b^{\prime\prime}}.\sin(A^{\prime}-A)\\
+\BareRoot{b}.\sin(A^{\prime\prime}-A^{\prime})+\BareRoot{b^{\prime}}.\sin(A-A^{\prime\prime})-\BareRoot{b^{\prime\prime}}.\sin(A^{\prime}-A)
\end{array}
\]
\par
Setzt man hier für \(b,b^{\prime},b^{\prime\prime}\) ihre Werte ein und schreibt der Kürze halber
\[
a\sin(A^{\prime\prime}-A^{\prime})+a^{\prime}\sin(A-A^{\prime\prime})+a^{\prime\prime}\sin(A^{\prime}-A)=M
\]
so ist
\[
(\theta\theta-uu)\sin(A^{\prime\prime}-A^{\prime})^2\sin(A-A^{\prime\prime})^2\sin(A^{\prime}-A)^2
\]
gleich dem Produkt der vier Faktoren

\SourceLeaf{395}%
\[
\begin{array}{l}
M\\
M-2(a-r\cos A)\sin(A^{\prime\prime}-A^{\prime})\\
M-2(a^{\prime}-r\cos A^{\prime})\sin(A-A^{\prime\prime})\\
M-2(a^{\prime\prime}-r\cos A^{\prime\prime})\sin(A^{\prime}-A)
\end{array}
\]
Man hat also offenbar eine Gleichung der Form
\[
\gamma+\delta r+\varepsilon rr+\zeta r^3=\theta\theta-uu=4\alpha\alpha\beta\beta
\]
mit den gegebenen Größen \(\gamma,\delta,\varepsilon,\zeta\). Aus der Bedingung für das Maximum ergibt sich dann offenbar \(r\) aus der folgenden quadratischen Gleichung
\[
\delta+2\varepsilon r+3\zeta rr=0
\]
\par
Noch leichter lassen sich die Koeffizienten dieser Gleichung mit folgender Überlegung finden. Bei jeder Ellipse, die die vier Seiten des Vierecks berührt und deren Mittelpunkt die Abszisse \(r\) hat, ist das Vierfache des Produkts aus den Quadraten der großen und der kleinen Halbachse allgemein
\[
=\gamma+\delta r+\varepsilon rr+\zeta r^3
\]
also muss dieser Ausdruck notwendig \(=0\) werden, wenn man für \(r\) einen Wert einsetzt, der einer der drei oben betrachteten verschwindenden Ellipsen entspricht. Diese drei Werte sind die Abstände der Mittelpunkte der beiden Diagonalen des Vierecks und des Mittelpunkts der Strecke, die die Schnittpunkte der beiden Seitenpaare des Vierecks verbindet, vom Ursprung der Abszissen. Ich bezeichne diese drei Punkte mit \(C,D,E\) und ihre Abszissen mit \(c,d,e\). Dann muss offenbar
\[
r^3+\tfrac{\varepsilon}{\zeta}rr+\tfrac{\delta}{\zeta}r+\tfrac{\gamma}{\zeta}
\]
mit dem Produkt \((r-c)(r-d)(r-e)\) identisch sein. Folglich lautet die obige quadratische Gleichung
\[
3rr-2r(c+d+e)+cd+ce+de=0
\]
Die Wurzeln sind
\[
\tfrac{c+d+e}{3}+\tfrac13\BareRoot{(cc+dd+ee+cd+ce+de)}
\]

\SourceLeaf{396}%
und
\[
\tfrac{c+d+e}{3}-\tfrac13\BareRoot{(cc+dd+ee+cd+ce+de)}
\]

Der Wurzelausdruck \(\BareRoot{(cc+dd+ee+cd+ce+de)}\) lässt sich auch in die Form
\[
\BareRoot{[(d-c)^2+(d-c)(e-d)+(e-d)^2]}
\]
bringen. Er entspricht folglich der dritten Seite eines Dreiecks mit den beiden Seiten \(d-c\) und \(e-d\) und dem eingeschlossenen Winkel \(=120^{0}\). Errichtet man also über \(CD\) ein gleichseitiges Dreieck mit der Spitze \(F\), dann ist \(EF\) gleich diesem Wurzelausdruck, sodass sich die beiden Werte von \(r\) leicht konstruieren lassen. Man kann leicht zeigen, dass der eine Wert zwischen \(c\) und \(d\), der andere zwischen \(d\) und \(e\) liegen muss und dass nur der erste tatsächlich dem Mittelpunkt der größten Ellipse entspricht. Für den anderen Wert erreicht nämlich
\[
\gamma+\delta r+\varepsilon rr+\zeta r^3
\]
kein Maximum, sondern ein Minimum oder vielmehr den größten \textit{negativen} Wert, dem also nur ein imaginärer Wert von \(\alpha\beta\) entsprechen kann. Man sieht leicht, dass sich dieser imaginäre Wert auf eine Hyperbel beziehen muss.

Sobald der Mittelpunkt der gesuchten Ellipse gefunden ist, lassen sich die übrigen unbekannten Größen ohne Schwierigkeit bestimmen. Aus \(\theta\) und \(r\) findet man \(t\). Aus \(t\) und \(u\) ergeben sich dann \(\alpha\) und \(\beta\) und aus einer oder mehreren der obigen Gleichungen \(\psi\). Damit sind sowohl die Abmessungen als auch die Lage der Ellipse vollständig bestimmt.

Ich muss noch darauf hinweisen, dass die hier gelöste Aufgabe von der kürzlich in der \textit{Monatl. Corresp.} gestellten etwas abweicht. Es gibt nämlich Fälle, in denen die größte Ellipse, die sich \textit{innerhalb} eines Vierecks zeichnen lässt, eine seiner vier Seiten nicht berührt. Diese Fälle näher zu betrachten, ist aber hier nicht meine Absicht.

\par\medskip\Needspace{4\baselineskip}
\pdfbookmark[2]{Direkter Beweis des obigen Satzes über Vierecke.}{de-ellipse-directer-beweis}
\begin{center}\textit{Direkter Beweis des obigen Satzes über Vierecke.}\end{center}
\hspace*{\parindent}Es seien \(A,B,C,D\) die vier Eckpunkte des Vierecks, \(E\) der Schnittpunkt von \(AB\) und \(DC\), \(F\) der Schnittpunkt von \(BC\) und \(AD\) und \(G,H\) und \(I\)

\SourceLeaf{397}%
die Mittelpunkte von \(AC,BD\) und \(EF\). Bei ganz beliebig gewählter Abszissenachse und beliebigem Ursprung bezeichne ich die Koordinaten dieser neun Punkte mit \(a,a^{\prime}\quad b,b^{\prime}\quad c,c^{\prime}\quad d,d^{\prime}\) und so weiter. Da nun die drei Punkte \(A,B,E\) auf einer Geraden liegen, erfüllen ihre Koordinaten die folgende Bedingungsgleichung
\[
a(e^{\prime}-b^{\prime})+b(a^{\prime}-e^{\prime})+e(b^{\prime}-a^{\prime})=0
\]
Ebenso gilt, da \(ADF,BCF,DCE\) Geraden sind,
\[
\begin{aligned}
a(f^{\prime}-d^{\prime})+d(a^{\prime}-f^{\prime})+f(d^{\prime}-a^{\prime})&=0\\
b(c^{\prime}-f^{\prime})+c(f^{\prime}-b^{\prime})+f(b^{\prime}-c^{\prime})&=0\\
c(e^{\prime}-d^{\prime})+d(c^{\prime}-e^{\prime})+e(d^{\prime}-e^{\prime})&=0
\end{aligned}
\]

Addiert man diese vier Gleichungen, erhält man
\[
(a+c)(e^{\prime}+f^{\prime}-b^{\prime}-d^{\prime})+(b+d)(a^{\prime}+c^{\prime}-e^{\prime}-f^{\prime})+(e+f)(b^{\prime}+d^{\prime}-a^{\prime}-c^{\prime})=0
\]
oder, da offenbar
\[
\begin{array}{lll}
\tfrac12(a+c)=g,&\tfrac12(b+d)=h,&\tfrac12(e+f)=i\\
\tfrac12(a^{\prime}+c^{\prime})=g^{\prime},&\tfrac12(b^{\prime}+d^{\prime})=h^{\prime},&\tfrac12(e^{\prime}+f^{\prime})=i^{\prime}
\end{array}
\]
gilt,
\[
g(i^{\prime}-h^{\prime})+h(g^{\prime}-i^{\prime})+i(h^{\prime}-g^{\prime})=0
\]
Dies ist die Bedingungsgleichung dafür, dass \(G,H,I\) auf einer Geraden liegen.
\par\bigskip\centerline{\rule{.25\textwidth}{.3pt}}


\clearpage
\SourceLeaf{398}
\fancyhead[L]{\small ZUSÄTZE ZUR GEOMETRIE DER STELLUNG.}
\pdfbookmark[1]{Zusätze zur Geometrie der Stellung von Carnot. 1810.}{de-carnot-zusaetze}
\begin{center}
{\Large ZUSÄTZE.}\par\bigskip
ZUR GEOMETRIE DER STELLUNG VON CARNOT\par\bigskip
ÜBERSETZT VON SCHUMACHER.\quad 1810.\par\bigskip
\rule{.1\textwidth}{.3pt}
\end{center}
\par\medskip\Needspace{5\baselineskip}
\pdfbookmark[2]{I.}{de-carnot-zusatz-i}
\centerline{\textbf{I.}}\nobreak\smallskip
\{Die folgende analytische Behandlung der bemerkenswerten Punkte eines Dreiecks verdanke ich der Güte von Professor \textsc{Gauss}. \textsc{Schumacher}.\}

Es seien \(A,A^{\prime},A^{\prime\prime}\) die drei Eckpunkte eines Dreiecks und ihre jeweiligen Koordinaten
\[
\begin{array}{ll}
x,&y\\x^{\prime},&y^{\prime}\\x^{\prime\prime},&y^{\prime\prime}
\end{array}
\]
\par
Die Koordinaten der Punkte \(B,B^{\prime},B^{\prime\prime}\), die die Seiten \(A^{\prime}A^{\prime\prime},A^{\prime\prime}A,AA^{\prime}\) halbieren, sind offenbar
\[
\begin{array}{ll}
\tfrac12(x^{\prime}+x^{\prime\prime}),&\tfrac12(y^{\prime}+y^{\prime\prime})\\
\tfrac12(x^{\prime\prime}+x),&\tfrac12(y^{\prime\prime}+y)\\
\tfrac12(x+x^{\prime}),&\tfrac12(y+y^{\prime})
\end{array}
\]
\par
Auf den Geraden \(AB,A^{\prime}B^{\prime},A^{\prime\prime}B^{\prime\prime}\), die bei Bedarf nach vorn oder hinten verlängert werden, trage man von \(A,A^{\prime},A^{\prime\prime}\) aus Strecken ab, die zu den jeweiligen Strecken vom Eckpunkt zur gegenüberliegenden Seitenmitte proportional sind und sich zu ihnen wie \(n:1\) verhalten. Trägt man sie nach hinten ab, so ist \(n\) als negativ anzusehen. Die Endpunkte dieser Strecken seien \(C,C^{\prime},C^{\prime\prime}\). Ihre Koordinaten lauten

\SourceLeaf{399}%
\[
\begin{array}{ll}
x+n\tfrac12(x^{\prime}+x^{\prime\prime}-2x),&y+n\tfrac12(y^{\prime}+y^{\prime\prime}-2y)\\
x^{\prime}+n\tfrac12(x^{\prime\prime}+x-2x^{\prime}),&y^{\prime}+n\tfrac12(y^{\prime\prime}+y-2y^{\prime})\\
x^{\prime\prime}+n\tfrac12(x+x^{\prime}-2x^{\prime\prime}),&y^{\prime\prime}+n\tfrac12(y+y^{\prime}-2y^{\prime\prime})
\end{array}
\]
oder, wenn man
\[
\begin{aligned}1-n&=\alpha\\\tfrac12n&=\beta\end{aligned}
\]
setzt,
\[
\begin{array}{ll}
\alpha x+\beta(x^{\prime}+x^{\prime\prime}),&\alpha y+\beta(y^{\prime}+y^{\prime\prime})\\
\alpha x^{\prime}+\beta(x^{\prime\prime}+x),&\alpha y^{\prime}+\beta(y^{\prime\prime}+y)\\
\alpha x^{\prime\prime}+\beta(x+x^{\prime}),&\alpha y^{\prime\prime}+\beta(y+y^{\prime})
\end{array}
\]
\par
Von den Punkten \(C,C^{\prime},C^{\prime\prime}\) fällt man Senkrechte auf \(A^{\prime}A^{\prime\prime},A^{\prime\prime}A,AA^{\prime}\) und sucht die Lage der drei Schnittpunkte dieser Senkrechten. Die Koordinaten des Schnittpunkts der beiden letzten Senkrechten seien
\[
\xi,\quad\eta
\]
Sie lassen sich mithilfe des folgenden Lehrsatzes bestimmen.

Wenn
\[
\begin{array}{ll}
a,&b\\a^{\prime},&b^{\prime}\\a^{\prime\prime},&b^{\prime\prime}\\a^{\prime\prime\prime},&b^{\prime\prime\prime}
\end{array}
\]
die Koordinaten von vier Punkten sind und die Gerade durch den ersten und zweiten Punkt senkrecht auf der Geraden durch den dritten und vierten Punkt steht, gilt
\begingroup\small
\[
\begin{aligned}
\tfrac{b^{\prime}-b}{a^{\prime}-a}&=\text{Tangente der Neigung der ersten Geraden gegen die Abszissenachse}\\
\tfrac{b^{\prime\prime\prime}-b^{\prime\prime}}{a^{\prime\prime\prime}-a^{\prime\prime}}&=\text{Tangente der Neigung der zweiten Geraden gegen die Abszissenachse}
\end{aligned}
\]
\endgroup
Da die eine Neigung um \(90^{0}\) größer als die andere ist, ist das Produkt der beiden Tangenten folglich \(=-1\), also
\[
\tfrac{b^{\prime}-b}{a^{\prime}-a}.\tfrac{b^{\prime\prime\prime}-b^{\prime\prime}}{a^{\prime\prime\prime}-a^{\prime\prime}}=-1
\]
In unserem Fall gilt also

\SourceLeaf{400}%
\[
\begin{aligned}
\tfrac{\alpha y^{\prime}+\beta(y^{\prime\prime}+y)-\eta}{\alpha x^{\prime}+\beta(x^{\prime\prime}+x)-\xi}.\tfrac{y^{\prime\prime}-y}{x^{\prime\prime}-x}&=-1\\
\tfrac{\alpha y^{\prime\prime}+\beta(y+y^{\prime})-\eta}{\alpha x^{\prime\prime}+\beta(x+x^{\prime})-\xi}.\tfrac{y-y^{\prime}}{x-x^{\prime}}&=-1
\end{aligned}
\]
Daraus ergibt sich leicht durch Elimination
\[
\begin{aligned}
\xi&=\tfrac{(y-y^{\prime})(y^{\prime}-y^{\prime\prime})(y^{\prime\prime}-y)(\alpha-\beta)}{y(x^{\prime\prime}-x^{\prime})+y^{\prime}(x-x^{\prime\prime})+y^{\prime\prime}(x^{\prime}-x)}\\
&\quad+\alpha.\tfrac{xy(x^{\prime\prime}-x^{\prime})+x^{\prime}y^{\prime}(x-x^{\prime\prime})+x^{\prime\prime}y^{\prime\prime}(x^{\prime}-x)}{y(x^{\prime\prime}-x^{\prime})+y^{\prime}(x-x^{\prime\prime})+y^{\prime\prime}(x^{\prime}-x)}\\
&\quad+\beta.\tfrac{y(x^{\prime\prime}x^{\prime\prime}-x^{\prime}x^{\prime})+y^{\prime}(xx-x^{\prime\prime}x^{\prime\prime})+y^{\prime\prime}(x^{\prime}x^{\prime}-xx)}{y(x^{\prime\prime}-x^{\prime})+y^{\prime}(x-x^{\prime\prime})+y^{\prime\prime}(x^{\prime}-x)}
\end{aligned}
\]
\par
Der Wert von \(\eta\) folgt aus dem Wert von \(\xi\), wenn man darin alle \(x,x^{\prime},x^{\prime\prime}\) mit den entsprechenden \(y,y^{\prime},y^{\prime\prime}\) vertauscht, wie man auch von vornherein leicht einsehen kann.

Die Koordinaten des Schnittpunkts der ersten und der letzten Senkrechten ergeben sich, wie man leicht sieht, aus \(\xi\) und \(\eta\), wenn man \(x\) mit \(x^{\prime}\) und \(y\) mit \(y^{\prime}\) vertauscht. Dabei ändern \(\xi\) und \(\eta\) ihre Werte jedoch nicht, denn die Koordinaten der Punkte \(A,A^{\prime},A^{\prime\prime}\) gehen offenbar in beide Ausdrücke auf gleiche Weise ein. Daher fällt dieser zweite Schnittpunkt mit dem ersten zusammen, und aus demselben Grund fällt der dritte Schnittpunkt ebenfalls von selbst mit den beiden ersten zusammen.

Für den Schwerpunkt gilt übrigens offenbar
\[
n=\tfrac23
\]
also
\[
\alpha=\beta=\tfrac13
\]
und daher
\[
\begin{aligned}\xi&=\tfrac13(x+x^{\prime}+x^{\prime\prime})\\\eta&=\tfrac13(y+y^{\prime}+y^{\prime\prime})\end{aligned}
\]
\par
Für den Mittelpunkt des umschriebenen Kreises gilt
\[
n=1
\]
also
\[
\alpha=0,\quad\beta=\tfrac12
\]
\par
Für den Schnittpunkt der Senkrechten aus \(A\) und den übrigen Eckpunkten selbst gilt
\[
n=0
\]

\SourceLeaf{401}%
oder
\[
\alpha=1,\quad\beta=0
\]
\par
Der Nenner in den Ausdrücken für \(\xi,\eta\) ist der doppelte Flächeninhalt des Dreiecks.

\par\medskip\Needspace{5\baselineskip}
\pdfbookmark[2]{II.}{de-carnot-zusatz-ii}
\centerline{\textbf{II.}}\nobreak\smallskip
Dass sich die Senkrechten von den Eckpunkten eines Dreiecks auf die gegenüberliegenden Seiten in einem Punkt schneiden, lässt sich sehr einfach zeigen.

\begingroup\rightskip=0pt plus 1em
Das gegebene Dreieck sei \(BDF\), und die genannten Senkrechten seien \(\overline{BI},\overline{DG},\overline{FH}\).\par
\endgroup

Man ziehe durch jeden Eckpunkt des Dreiecks eine Parallele zur gegenüberliegenden Seite. Diese Geraden schneiden sich in den Punkten \(A,C,E\). Folglich steht \(\overline{FH}\) auch auf \(\overline{AE}\) senkrecht, \(\overline{GD}\) auf \(\overline{CE}\) und \(\overline{BI}\) auf \(\overline{AC}\). Außerdem gilt
\[
\begin{aligned}\overline{AB}&=\overline{BC}\\\overline{ED}&=\overline{DC}\\\overline{AF}&=\overline{FE}\end{aligned}
\]
Beschreibt man nun einen Kreis um das Dreieck \(ACE\), so liegt sein Mittelpunkt sowohl auf \(\overline{BI}\) als auch auf \(\overline{DG}\) und auf \(\overline{FH}\). Diese drei Geraden müssen sich also in einem Punkt schneiden.

\textsc{Puissant} gibt in seinem Recueil des propositions de Géométrie einen eleganten analytischen Beweis und fügt einen geometrischen hinzu, der nicht denselben Wert hat.

\par\medskip\Needspace{5\baselineskip}
\pdfbookmark[2]{Erste handschriftliche Bemerkung.}{de-carnot-handschriftlich-i}
\begin{center}[\textit{Erste handschriftliche Bemerkung.}]\end{center}
\hspace*{\parindent}Sind \(\alpha,\beta,\gamma\) die komplexen Zahlen, die in natürlicher Reihenfolge zu den drei Eckpunkten eines Dreiecks gehören, \(A,B,C\) die drei Winkel und \(u\) die komplexe Zahl für den Mittelpunkt des [umschriebenen] Kreises, so gilt
\begingroup\footnotesize
\[
\begin{aligned}
2u&=\alpha+\beta+(\beta-\alpha)\operatorname{cotg}C.i=\alpha(1-i\operatorname{cotg}C)+\beta(1+i\operatorname{cotg}C)\\
&\hphantom{=\alpha+\beta+(\beta-\alpha)\operatorname{cotg}C.i}=\beta(1-i\operatorname{cotg}A)+\gamma(1+i\operatorname{cotg}A)\\
&\hphantom{=\alpha+\beta+(\beta-\alpha)\operatorname{cotg}C.i}=\gamma(1-i\operatorname{cotg}B)+\alpha(1+i\operatorname{cotg}B)
\end{aligned}
\]
\endgroup

\SourceLeaf{402}%
\par
Ist \(t\) die komplexe Zahl für den Schwerpunkt, so gilt \(3t=\alpha+\beta+\gamma\) und damit
\[
\begin{aligned}
3t-2u&=\alpha+(\beta-\gamma)\operatorname{cotg}A.i\\
&=\beta+(\gamma-\alpha)\operatorname{cotg}B.i\\
&=\gamma+(\alpha-\beta)\operatorname{cotg}C.i
\end{aligned}
\]
\par
Dieser Ausdruck \(3t-2u\) ist die komplexe Zahl für den Punkt, in dem sich die drei Senkrechten von den Eckpunkten auf die gegenüberliegenden Seiten schneiden.

Daraus folgt durch Subtraktion
\[
\begin{aligned}
0&=\alpha-\beta+\{\alpha\operatorname{cotg}B+\beta\operatorname{cotg}A-\gamma(\operatorname{cotg}A+\operatorname{cotg}B)\}.i\\
0&=\beta-\gamma+\{\beta\operatorname{cotg}C+\gamma\operatorname{cotg}B-\alpha(\operatorname{cotg}B+\operatorname{cotg}C)\}.i\\
0&=\gamma-\alpha+\{\gamma\operatorname{cotg}A+\alpha\operatorname{cotg}C-\beta(\operatorname{cotg}C+\operatorname{cotg}A)\}.i
\end{aligned}
\]
\par\medskip\Needspace{5\baselineskip}
\pdfbookmark[2]{Zweite handschriftliche Bemerkung.}{de-carnot-handschriftlich-ii}
\begin{center}[\textit{Zweite handschriftliche Bemerkung.}]\end{center}
\hspace*{\parindent}Es seien \(a,b,c,d\) vier Punkte auf dem Umfang eines Kreises mit dem Radius \(1\) und zugleich die komplexen Zahlen, die diesen Punkten entsprechen [wobei die dem Mittelpunkt entsprechende komplexe Zahl gleich \(0\) gesetzt wird]. Ferner seien \(p,q,r\) die Schnittpunkte der Geraden \(\tfrac{ab}{cd},\tfrac{ac}{bd},\tfrac{ad}{bc}\) und \(p^*\) der Mittelpunkt der Kreissehne, an deren Endpunkten sich die Tangenten in \(p\) schneiden. Ebenso seien \(q^*,r^*\) definiert. Wenn die Buchstaben mit Strich jeweils die zugehörigen konjugierten Zahlen bezeichnen, gilt
\[
\begin{aligned}
p&=\frac{abc+abd-acd-bcd}{ab-cd}=a-\frac{b(a-c)(a-d)}{ab-cd}\\
q&=\frac{abc+acd-abd-bcd}{ac-bd}=a-\frac{c(a-b)(a-d)}{ac-bd}\\
r&=\frac{acd+abd-abc-bcd}{ad-bc}=a-\frac{d(a-b)(a-c)}{ad-bc}
\end{aligned}
\]
\[
p-q=(a-d)(b-c)\frac{abd+acd-abc-bcd}{(ab-cd)(ac-bd)}=\frac{(a-d)(b-c)(ad-bc)r}{(ab-cd)(ac-bd}
\]
\[
p^*=\frac1{p^{\prime}}=\frac{ab-cd}{a+b-c-d}=a-\frac{(a-c)(a-d)}{a+b-c-d}
\]
\begingroup\footnotesize
\[
p^*-q=\frac{(a-d)(b-c)(ad-bc)}{(ac-bd)(a+b-c-d)}=p^*.\frac{(a-d)(b-c)(ad-bc)}{(ab-cd)(ac-bd)}=p^*\frac{p-q}{r}
\]
\endgroup
oder \(p^*(q+r-p)=qr\), ebenso \(q^*(p+r-q)=pr\) und \(r^*(p+q-r)=pq\)

\SourceLeaf{403}%
\[
\left.\begin{aligned}
\frac{r-q}{p^*-q}&=\frac{(a-b)(d-c)(ab-cd)^2}{(a-d)(b-c)(ad-bc)^2}.pp^{\prime}\\
\frac{r-q}{p^*-r}&=\frac{(a-b)(d-c)(ab-cd)^2}{(a-c)(b-d)(ac-bd)^2}.pp^{\prime}\\
\frac{p^*-r}{p^*-q}&=\frac{(a-c)(b-d)(ac-bd)^2}{(a-d)(b-c)(ad-bc)^2}
\end{aligned}\right\}\ \text{sind reelle Zahlen}
\]
oder \(p^*,q,r\) liegen auf einer Geraden senkrecht zu \(0p^*p\)
\par\medskip\Needspace{5\baselineskip}
\pdfbookmark[2]{V.}{de-carnot-zusatz-v}
\centerline{\textbf{V.}}\nobreak\smallskip
\{Einem gegebenen Kreis ein Vieleck einbeschreiben, dessen Seiten durch ebenso viele gegebene Punkte gehen. \textsc{Schumacher}.\}

Der Radius des Kreises sei \(r\), die Koordinaten der Eckpunkte des Vielecks seien
\[
\begin{array}{llll}
r\cos\varphi,&r\cos\varphi^{\prime},&r\cos\varphi^{\prime\prime}&\text{etc.}\\
r\sin\varphi,&r\sin\varphi^{\prime},&r\sin\varphi^{\prime\prime}&\text{etc.}
\end{array}
\]
und die Koordinaten der gegebenen Punkte, durch die die verlängerten Seiten des Vielecks gehen (die Seiten, die jeweils den ersten mit dem zweiten, den zweiten mit dem dritten Eckpunkt und so weiter verbinden), seien
\[
\begin{array}{llll}
a\cos A,&a^{\prime}\cos A^{\prime},&a^{\prime\prime}\cos A^{\prime\prime}&\text{etc.}\\
a\sin A,&a^{\prime}\sin A^{\prime},&a^{\prime\prime}\sin A^{\prime\prime}&\text{etc.}
\end{array}
\]
\par
Liegen drei Punkte mit den Koordinaten \(x,y;\ x^{\prime},y^{\prime};\ x^{\prime\prime},y^{\prime\prime}\) auf einer Geraden, so gilt die Bedingungsgleichung
\[
xy^{\prime}+x^{\prime}y^{\prime\prime}+x^{\prime\prime}y-x^{\prime}y-x^{\prime\prime}y^{\prime}-xy^{\prime\prime}=0
\]
Daraus folgt
\[
\left.\begin{aligned}
rr\cos\varphi\sin\varphi^{\prime}+ra\cos\varphi^{\prime}\sin A+ar\cos A\sin\varphi\\
-rr\cos\varphi^{\prime}\sin\varphi-ar\cos A\sin\varphi^{\prime}-ra\cos\varphi\sin A
\end{aligned}\right\}=0
\]
oder
\[
r\sin(\varphi^{\prime}-\varphi)-a\sin(\varphi^{\prime}-A)+a\sin(\varphi-A)=0
\]
oder
\[
r\cos\tfrac12(\varphi^{\prime}-\varphi)=a\cos\tfrac12(\varphi^{\prime}+\varphi-2A)
\]

\SourceLeaf{404}%
\par
Entwickelt man diese beiden Kosinus, dividiert dann durch \(\cos\tfrac12\varphi\cos\tfrac12\varphi^{\prime}\) und bezeichnet \(\operatorname{tang}\tfrac12\varphi\) .mit \(t\), \(\operatorname{tang}\tfrac12\varphi^{\prime}\) mit \(t^{\prime}\)
\[
\text{und}\quad\frac{a\sin A}{r-a\cos A}=\alpha,\quad\frac{r+a\cos A}{r-a\cos A}=\beta,\quad\text{so wird}
\]
\[
\text{I.}\qquad t=\tfrac{1-\alpha t^{\prime}}{\alpha-\beta t^{\prime}}
\]
\par
Ganz ähnlich erhält man, wenn man
\[
\operatorname{tang}\tfrac12\varphi^{\prime\prime}=t^{\prime\prime}\quad\frac{a^{\prime}\sin A^{\prime}}{r^{\prime}-a^{\prime}\cos A^{\prime}}=\alpha^{\prime},\quad\frac{r+a^{\prime}\cos A^{\prime}}{r-a^{\prime}\cos A^{\prime}}=\beta^{\prime}
\]
setzt,
\[
\text{II.}\qquad t^{\prime}=\tfrac{1-\alpha^{\prime}t^{\prime\prime}}{\alpha^{\prime}-\beta^{\prime}t^{\prime\prime}}\ \text{usw.}
\]
\par
Daran sieht man, dass sich ebenso viele Gleichungen ergeben, wie das Vieleck Seiten hat. Verbindet man sie miteinander, erhält man schließlich eine quadratische Gleichung für \(t\).
\par\medskip\Needspace{5\baselineskip}
\pdfbookmark[2]{VI.}{de-carnot-zusatz-vi}
\centerline{\textbf{VI.}}\nobreak\smallskip
\textsc{Aufgabe}. Drei Kreise sind nach Lage und Größe gegeben. Man soll einen vierten Kreis zeichnen, der alle drei berührt.

\textit{Lösung}. Man lege die senkrecht aufeinander stehenden Achsen durch den Mittelpunkt des einen Kreises und bezeichne die Abstände von diesen Geraden wie folgt
\[
\begin{array}{rl}
\text{des Mittelpunkts des zweiten Kreises}\quad .\ .\ .\ .\ .&a,\quad b\\
\text{des dritten Kreises}\quad .\ .\ .\ .\ .&a^{\prime},\quad b^{\prime}\\
\text{des gesuchten}\quad .\ .\ .\ .\ .&x,\quad y
\end{array}
\]
\par
Der Abstand des Mittelpunkts des ersten Kreises vom Mittelpunkt des gesuchten Kreises sei \(=z\). Dann ist
\begin{list}{}{\setlength{\leftmargin}{3em}\setlength{\labelwidth}{2.5em}\setlength{\labelsep}{.5em}}
\item[\(z-c\)] der Abstand des Mittelpunkts des zweiten Kreises vom Mittelpunkt des gesuchten Kreises,
\item[\(z-c^{\prime}\)] der Abstand des Mittelpunkts des dritten Kreises vom Mittelpunkt des gesuchten Kreises,
\end{list}

\SourceLeaf{405}%
wobei \(c\) den Unterschied zwischen den Radien des ersten und des zweiten Kreises und \(c^{\prime}\) den Unterschied zwischen den Radien des ersten und des dritten Kreises bezeichnet.

Wir haben die folgenden Gleichungen
\[
\begin{aligned}
xx+yy&=zz\\
(x-a)^2+(y-b)^2&=(z-c)^2\\
(x-a^{\prime})^2+(y-b^{\prime})^2&=(z-c^{\prime})^2
\end{aligned}
\]
Setzt man
\[
\begin{aligned}x&=z\cos\varphi\\y&=z\sin\varphi\end{aligned}
\]
so erhält man aus den vorigen Gleichungen
\[
\begin{aligned}
aa+bb-cc&=2az\cos\varphi+2bz\sin\varphi-2cz\\
a^{\prime}a^{\prime}+b^{\prime}b^{\prime}-c^{\prime}c^{\prime}&=2a^{\prime}z\cos\varphi+2b^{\prime}z\sin\varphi-2c^{\prime}z
\end{aligned}
\]
Dividiert man die erste Gleichung durch \(a\cos\varphi+b\sin\varphi-c\), die zweite durch \(a^{\prime}\cos\varphi+b^{\prime}\sin\varphi-c^{\prime}\) und zieht sie dann voneinander ab, erhält man
\[
\frac{a^{\prime}a^{\prime}+b^{\prime}b^{\prime}-c^{\prime}c^{\prime}}{a^{\prime}\cos\varphi+b^{\prime}\sin\varphi-c^{\prime}}-\frac{aa+bb-cc}{a\cos\varphi+b\sin\varphi-c}=0
\]
oder, wenn wir schreiben
\[
\begin{aligned}a^{\prime}a^{\prime}+b^{\prime}b^{\prime}-c^{\prime}c^{\prime}&=A^{\prime}\\aa+bb-cc&=A\end{aligned}
\]
ergibt sich
\[
(A^{\prime}a-Aa^{\prime})\cos\varphi+(A^{\prime}b-Ab^{\prime})\sin\varphi=A^{\prime}c-Ac^{\prime}
\]
Setzen wir nun
\[
\begin{aligned}A^{\prime}a-Aa^{\prime}&=R\cos M\\A^{\prime}b-Ab^{\prime}&=R\sin M\\A^{\prime}c-Ac^{\prime}&=N\end{aligned}
\]
so geht unsere Gleichung über in
\[
R\cos(\varphi-M)=N
\]
Darin ist außer \(\varphi\) alles gegeben. Man erhält daraus zwei Werte für \(\varphi\), zwischen denen man je nach der gewünschten Art der Berührung wählen muss.

\SourceLeaf{406}%
\par\medskip\Needspace{6\baselineskip}
\pdfbookmark[2]{VII.}{de-carnot-zusatz-vii}
\centerline{\textbf{VII.}}\nobreak\smallskip
\begin{center}\textit{Herleitung der Grundformeln der sphärischen Trigonometrie.}\end{center}
\hspace*{\parindent}Sind \(a,b,c\) die Seiten und \(A,B,C\) die gegenüberliegenden Winkel eines sphärischen Dreiecks, so gilt
\[
\cos a=\cos b.\cos c+\sin b.\sin c.\cos A
\]
wie \textsc{Lagrange} für den Fall, dass sowohl \(b\) als auch \(c\) kleiner als \(90^{0}\) sind, elegant bewiesen hat. Der Beweis lässt sich jedoch leicht auf alle anderen Fälle ausdehnen.

Die folgenden Fälle sind möglich.
\[
\text{I.}\quad .\ .\ .\ .\ .\ .\qquad b<90^{0},\quad c<90^{0}
\]
\par
Hier gilt der Beweis unmittelbar.
\[
\text{II.}\quad .\ .\ .\ .\ .\ .\qquad b>90^{0},\quad c>90^{0}
\]
\par
Man verlängere die Seiten \(b\) und \(c\) über die Punkte \(B\) und \(C\) hinaus bis zu ihrem Schnittpunkt \(A^{\prime}\) und bestimme den Wert von \(a\) anhand des Dreiecks \(A^{\prime}BC\).
\[
\text{III.}\quad .\ .\ .\ .\ .\ .\qquad b>90^{0},\quad c<90^{0}
\]
\par
Man verlängere die Seiten \(b\) und \(a\) über die Punkte \(A\) und \(B\) hinaus bis zu ihrem Schnittpunkt \(C^{\prime}\). Im Dreieck \(C^{\prime}AB\) folgt dann aus Fall I
\[
\cos(180^{0}-a)=\cos c.\cos(180^{0}-b)+\sin c.\sin(180^{0}-b).\cos(180^{0}-A)
\]
Das ist mit der Grundformel identisch.

Der Fall \(b<90^{0}\) und \(c>90^{0}\) ist im Wesentlichen derselbe.
\[
\text{IV.}\quad .\ .\ .\ .\ .\ .\qquad b=90^{0},\quad A=90^{0}
\]
\par
Hier ist \(C\) der Pol von \(AB\), also gilt notwendig auch \(a=90^{0}\). Damit ist die Formel
\[
\cos a=\cos b.\cos c+\sin b.\sin c.\cos A
\]
unmittelbar ersichtlich. Der Fall \(c=90^{0},\ A=90^{0}\) ist im Wesentlichen derselbe.

\SourceLeaf{407}%
\[
\text{V.}\quad .\ .\ .\ .\ .\ .\ .\qquad b=90^{0},\quad A\gtrless90^{0}
\]
\par
1) \(c=90^{0}\). Dann ist \(A\) der Pol von \(c\), also gilt \(b=90^{0}\) und \(a=A\). Die Gleichung
\[
\cos a=\cos b.\cos c+\sin b.\sin c.\cos A
\]
ist unmittelbar ersichtlich.

2) \(c<90^{0}\). Hier verlängert man \(c\) über \(B\) hinaus bis zur Länge \(90^{0}\). Aus der Betrachtung des Dreiecks folgt dann
\[
\cos a=\cos(90^{0}-c).\cos A+\sin(90^{0}-c).\sin A.\cos90^{0}
\]
oder
\[
\cos a=\sin c.\cos A
\]
Somit ist die Formel auch in diesem Fall richtig.

3) \(c>90^{0}\). Hier schneidet man von \(c\) den Bogen \(90^{0}\) im Punkt \(R\) ab. Aus der Betrachtung des Dreiecks \(BRC\) folgt dann
\[
\cos a=\cos(c-90^{0}).\cos A+\sin(c-90^{0}).\sin A.\cos90^{0}
\]
oder
\[
\cos a=\sin c.\cos A
\]
wie im vorigen Fall.

Die Fälle, in denen \(b<90^{0}\) oder \(b>90^{0}\) und zugleich \(c=90^{0}\) gilt, sind im Wesentlichen dieselben wie die beiden vorigen.

Die Aufzählung aller möglichen Fälle liefert somit den Beweis.
\begin{center}
\begin{tabular}{ll}
Beide Seiten kleiner als \(90^{0}\)&aus I\\
Beide Seiten größer als \(90^{0}\)&aus II\\
Eine größer, die andere kleiner als \(90^{0}\)&aus III\\
Beide \(=90^{0}\)&aus IV und V.\,1.\\
Eine \(=90^{0}\), die andere kleiner&aus IV und V.\,2.\\
Eine \(=90^{0}\), die andere größer&aus IV und V.\,3.\\
\end{tabular}
\end{center}
\hspace*{\parindent}Wir können daher allgemein annehmen, dass gilt
\[
\text{(A)}\quad .\ .\ .\ .\ .\quad\cos a=\cos b.\cos c+\sin b.\sin c.\cos A
\]
und ebenso

\SourceLeaf{408}%
\[
\text{(2)}\quad .\ .\ .\ .\ .\quad\cos b=\cos a.\cos c+\sin a.\sin c.\cos B
\]
Dividiert man (A) durch \(\sin c\), multipliziert (2) mit \(\operatorname{cotg}c\) und addiert, erhält man
\[
\frac{\cos a}{\sin c}=\frac{\cos a\cos c^2}{\sin c}+\sin b.\cos A+\sin a.\cos c.\cos B
\]
also
\[
\text{(3)}\quad .\ .\ .\quad\cos a.\sin c=\sin b.\cos A+\sin a.\cos c.\cos B
\]
und ebenso
\[
\text{(4)}\quad .\ .\ .\quad\cos c.\sin a=\sin b.\cos C+\sin c.\cos a.\cos B
\]
\par
Multipliziert man (4) mit \(\cos B\) und addiert (3), erhält man
\[
\text{(5)}\quad .\ .\quad\cos a.\sin c.\sin B^2=\sin b.\cos A+\sin b.\cos B.\cos C
\]
und ebenso
\[
\text{(6)}\quad .\ .\quad\cos a.\sin b.\sin C^2=\sin c.\cos A+\sin c.\cos B.\cos C
\]
\par
Multipliziert man (5) mit \(\frac{\sin c}{\cos a}\) und zieht davon (6), multipliziert mit \(\frac{\sin b}{\cos a}\), ab, so erhalten wir
\[
\text{(7)}\quad .\ .\ .\ .\ .\quad\sin c^2.\sin B^2-\sin b^2.\sin C^2=0
\]
oder
\[
\text{(B)}\quad .\ .\ .\ .\ .\ .\quad\sin c.\sin B=\sin b.\sin C
\]
Dividiert man (A,\,5) durch \(\sin b\) und zieht davon (B), multipliziert mit \(\frac{\cos a\sin B}{\sin b}\), ab, ergibt sich
\[
\text{(C)}\quad .\ .\ .\ .\quad\cos A=-\cos B.\cos C+\sin B.\sin C.\cos a
\]
Dividiert man schließlich (A,\,4) durch \(\sin c\) und zieht davon (B), multipliziert mit \(\frac{\operatorname{cotg}C}{\sin c}\), ab, ergibt sich
\[
\text{(D)}\quad .\ .\ .\ .\quad\operatorname{cotg}c.\sin a-\operatorname{cotg}C.\sin B=\cos a.\cos B
\]
\par
Aus diesen vier Grundformeln folgen unmittelbar die sogenannten \textsc{Neper}schen Analogien und die Vereinfachungen, die möglich sind, wenn das sphärische Dreieck rechtwinklig sein soll.

\{Man vergleiche diese Herleitung mit der von \textsc{Lagrange} im sechsten Heft des \textit{Journal de l’Ecole Polytechnique}.\}

\SourceLeaf{409}%
\par\medskip\Needspace{6\baselineskip}
\pdfbookmark[2]{Handschriftliche Bemerkung über sphärische und ebene Dreiecke}{de-carnot-handschriftlich-sphaerisch}
[Handschriftliche Bemerkung darüber, wie sich die Beziehungen zwischen den Elementen eines sphärischen Dreiecks auf die Beziehungen zwischen den Elementen ebener Dreiecke zurückführen lassen:]
\begin{center}\textit{Sphärisches Dreieck}\end{center}
\[
\begin{array}{cc}\text{Winkel}&\text{Seiten}\\ A&a\\B&b\\C&c\end{array}
\]
\Needspace{7\baselineskip}
\begin{center}\textit{Ebene Dreiecke}\end{center}
\[
\begin{array}{ll}
A&\sin\tfrac12a\\
90^{0}-\tfrac12A+\tfrac12B-\tfrac12C&\sin\tfrac12b\cos\tfrac12c\\
90^{0}-\tfrac12A-\tfrac12B+\tfrac12C&\sin\tfrac12c\cos\tfrac12b
\end{array}
\]
\[
\begin{array}{ll}
180^{0}-A&\cos\tfrac12a\\
\tfrac12A+\tfrac12B+\tfrac12C-90^{0}&\sin\tfrac12b\sin\tfrac12c\\
90^{0}+\tfrac12A-\tfrac12B-\tfrac12C&\cos\tfrac12b\cos\tfrac12c
\end{array}
\]
\[
\begin{array}{ll}
B&\sin\tfrac12b\\
90^{0}-\tfrac12A-\tfrac12B+\tfrac12C&\sin\tfrac12c\cos\tfrac12a\\
90^{0}+\tfrac12A-\tfrac12B-\tfrac12C&\sin\tfrac12a\cos\tfrac12c
\end{array}
\]
\[
\begin{array}{ll}
180^{0}-B&\cos\tfrac12b\\
\tfrac12A+\tfrac12B+\tfrac12C-90^{0}&\sin\tfrac12a\sin\tfrac12c\\
90^{0}-\tfrac12A+\tfrac12B-\tfrac12C&\cos\tfrac12a\cos\tfrac12c
\end{array}
\]
\[
\begin{array}{ll}
C&\sin\tfrac12c\\
90^{0}-\tfrac12A+\tfrac12B-\tfrac12C&\sin\tfrac12b\cos\tfrac12a\\
90^{0}+\tfrac12A-\tfrac12B-\tfrac12C&\sin\tfrac12a\cos\tfrac12b
\end{array}
\]
\[
\begin{array}{ll}
180^{0}-C&\cos\tfrac12c\\
\tfrac12A+\tfrac12B+\tfrac12C-90^{0}&\sin\tfrac12a\sin\tfrac12b\\
90^{0}-\tfrac12A-\tfrac12B+\tfrac12C&\cos\tfrac12a\cos\tfrac12b
\end{array}
\]

\SourceLeaf{410}%
\par
Das lässt sich auch durch die folgenden sechs Gleichungen ausdrücken
\begingroup\footnotesize
\[
\begin{aligned}
\frac{\sin A}{\sin a}=\frac{\sin B}{\sin b}=\frac{\sin C}{\sin c}&=-\frac{\cos\tfrac12(A+B+C)}{2\sin\tfrac12a.\sin\tfrac12b.\sin\tfrac12c}\\
=\frac{\cos\tfrac12(-A+B+C)}{2\sin\tfrac12a.\cos\tfrac12b.\cos\tfrac12c}&=\frac{\cos\tfrac12(A-B+C)}{2\cos\tfrac12a.\sin\tfrac12b.\cos\tfrac12c}=\frac{\cos\tfrac12(A+B-C)}{2\cos\tfrac12a.\cos\tfrac12b.\sin\tfrac12c}
\end{aligned}
\]
\endgroup
oder durch diese
\[
\begin{aligned}
\sin A\sin b\sin c&=\sin B\sin a\sin c=\sin C\sin a\sin b\\
&=-4\cos\tfrac12(+A+B+C).\cos\tfrac12a.\cos\tfrac12b.\cos\tfrac12c\\
&=4\cos\tfrac12(-A+B+C).\cos\tfrac12a.\sin\tfrac12b.\sin\tfrac12c\\
&=4\cos\tfrac12(+A-B+C).\sin\tfrac12a.\cos\tfrac12b.\sin\tfrac12c\\
&=4\cos\tfrac12(+A+B-C).\sin\tfrac12a.\sin\tfrac12b.\cos\tfrac12c
\end{aligned}
\]
Diese Größe ist das Sechsfache des Volumens der Pyramide, deren Ecken die drei Eckpunkte des sphärischen Dreiecks und der Mittelpunkt der Kugel sind, wenn man den Radius der Kugel \(=1\) setzt. Ferner ist diese Größe
\[
=4\operatorname{cotang}r.\sin\tfrac12a.\sin\tfrac12b.\sin\tfrac12c
\]
wobei \(r\) der sphärische Radius des um das Dreieck beschriebenen Kreises ist. Sie ist auch
\[
=4\cos r.\sin\alpha.\sin\tfrac12b.\sin\tfrac12c
\]
wobei [\(2\alpha,2\beta,2\gamma\) die Winkel bezeichnen, die zwischen je zwei der zu den Eckpunkten \(A,B,C\) gezogenen sphärischen Radien und gegenüber den Seiten \(a,b,c\) liegen, oder] \(\alpha,\beta,\gamma\) die Winkel des ebenen Dreiecks \(ABC\) sind. Denn \(2\sin\tfrac12a,\ 2\sin\tfrac12b,\ 2\sin\tfrac12c\) sind dessen Seiten und folglich ist \(4\sin\alpha.\sin\tfrac12b.\sin\tfrac12c\) sein doppelter Flächeninhalt. Dasselbe Dreieck lässt sich zugleich als Grundfläche der obigen Pyramide mit der Höhe \(\cos r\) betrachten, woraus sich die Richtigkeit unmittelbar ergibt.
\par\Needspace{12\baselineskip}
[Aus der obigen sechsfachen Gleichung leitet \textsc{Gauss} an anderer Stelle die von ihm so oft angewandten Formeln her:]
\[
\begin{aligned}
\cos\tfrac12A.\sin\tfrac12(b-c)&=\sin\tfrac12(B-C).\sin\tfrac12a\\
\sin\tfrac12A.\sin\tfrac12(b+c)&=\cos\tfrac12(B-C).\sin\tfrac12a\\
\cos\tfrac12A.\cos\tfrac12(b-c)&=\sin\tfrac12(B+C).\cos\tfrac12a\\
\sin\tfrac12A.\cos\tfrac12(b+c)&=\cos\tfrac12(B+C).\cos\tfrac12a
\end{aligned}
\]


\clearpage
\SourceLeaf{411}%
\fancyhead[L]{\small VERSCHIEDENE AUFSÄTZE.}
\pdfbookmark[1]{Lösung einer geometrischen Aufgabe.}{de-aufloesung-geometrische-1823}
\begin{center}
\rule{.8\textwidth}{.4pt}\\[4pt]
Astronomische Nachrichten. Nr. 42. November 1823.\\[4pt]
\rule{.8\textwidth}{.4pt}\\[12pt]
\textit{Lösung einer geometrischen Aufgabe.}
\end{center}
\hspace*{\parindent}\{In der Beschreibung der Leipziger Sternwarte von Professor \textsc{Möbius} findet sich auf S.\,61 die folgende kleine geometrische Aufgabe.
\begin{quote}
Beliebige 5 Punkte \(A,B,C,D,E\) in einer Ebene werden paarweise durch Geraden verbunden. Man kennt die Flächeninhalte der so entstehenden 5 Dreiecke \(EAB,ABC,BCD,CDE,DEA\) und soll daraus den Flächeninhalt des Fünfecks \(ABCDE\) bestimmen.
\end{quote}
Hofrat \textsc{Gauss}, der diesen Sommer einige Wochen bei mir verbrachte, schrieb, als er das Buch sah, die folgende Lösung hinein.

Man bezeichne die 5 Punkte mit \(1,2\ 3,4,5\), die
\begin{center}
\begin{tabular}{lrl}
Winkel&\(213\)&mit \(p\)\\
&\(214\)&— \(q\)\\
&\(215\)&— \(r\)\\\hline
Seiten&\(12\)&— \(t\)\\
&\(13\)&— \(u\)\\
&\(14\)&— \(v\)\\
&\(15\)&— \(w\)\\\hline
Dreiecke&\(123\)&— \(a\)\\
&\(234\)&— \(b\)\\
&\(345\)&— \(c\)\\
&\(451\)&— \(d\)\\
&\(512\)&— \(e\)\\
&\(124\)&— \(x\)\\
&\(134\)&— \(y\)\\
&\(135\)&— \(z\)\\\hline
Fünfeck&\(12345\)&— \(\omega\)
\end{tabular}
\end{center}

\SourceLeaf{412}%
\par
Damit gelten die folgenden Beziehungen
\[
\left.\begin{aligned}
tu.\sin p&=2a\\ tv.\sin q&=2x\\ tw.\sin r&=2e\\
vw.\sin(r-q)&=2d\\ uw.\sin(r-p)&=2z\\ uv.\sin(q-p)&=2y
\end{aligned}\right\}\quad
\begin{gathered}\text{daraus folgt mithilfe des Lemmas der}\\
\textit{Th. M. C. C.}\\ ad-xz+ey=0\qquad\text{(I)}\end{gathered}
\]
\begingroup\small
\[
\left.\begin{aligned}b+d+x&=\omega\\a+d+y&=\omega\\a+c+z&=\omega\end{aligned}\right\}\quad
\begin{gathered}\text{setzt man die Werte für }x,y,z\text{ daraus in (I) ein,}\\\text{so erhält man}\end{gathered}
\]
\endgroup
\[ad-(\omega-b-d)(\omega-a-c)+e(\omega-a-d)=0\]
oder ausmultipliziert
\[\omega\omega-(a+b+c+d+e)\omega+(ab+bc+cd+de+ea)=0\]
\begin{flushright}\textsc{Schumacher}.\}\end{flushright}


\par\bigskip\Needspace{7\baselineskip}
\pdfbookmark[1]{Handbuch der Schiffahrtskunde. 1850.}{de-schiffahrtskunde-1850}
\begin{center}Handbuch der Schiffahrtskunde von C. \textsc{Rümker}. 1850. Seite 76.\par\medskip
\textit{Lösung einer geometrischen Aufgabe.}\end{center}
\hspace*{\parindent}An drei Punkten \((1),(2),(3)\), die auf einer Geraden \(\mathrm{(I)}\) in bekannten Abständen voneinander liegen, \(A\) von \((1)\) nach \((2)\) und \(B\) von \((2)\) nach \((3)\), wurden die Winkel \(\vartheta,\vartheta^{\prime},\vartheta^{\prime\prime}\) zwischen zwei anderen Punkten \((4),(5)\) gemessen, deren gegenseitiger Abstand \(=2c\) ebenfalls bekannt ist. Gesucht ist die Lage der ersten drei Punkte relativ zu den beiden letzten. Damit nichts unbestimmt bleibt, setze ich voraus, dass alle drei Winkel von \((4)\) nach \((5)\) im selben Drehsinn zunehmend gemessen wurden und dass auf der Geraden \(\mathrm{(I)}\) die Abstände in einer festgelegten Richtung positiv gezählt werden. Würde man also aus irgendeinem Grund den Punkt zwischen den beiden anderen anders als mit \((2)\) bezeichnen, hätten \(A\) und \(B\) verschiedene Vorzeichen. Außerdem soll \(c\) positiv sein.

\SourceLeaf{413}%
\par
Als Abszissenachse wähle ich die Gerade \(\mathrm{(II)}\), die \((4),(5)\) in ihrem Mittelpunkt \((6)\) im rechten Winkel schneidet. Ich zähle die Abszissen von \((6)\) aus auf der Seite von \((4),(5)\) positiv, auf der der Winkel von \((4)\) nach \((5)\) kleiner als \(180^{0}\) erscheint, also auf der rechten Seite, wenn man die Winkel von links nach rechts wachsen lässt. Die Ordinaten seien in der Richtung von \((6)\) nach \((5)\) positiv. Auf \(\mathrm{(II)}\) bezeichne ich die Punkte mit den Abszissen
\[c.\operatorname{cotang}\vartheta=n-a,\quad c.\operatorname{cotang}\vartheta^{\prime}=n,\quad c.\operatorname{cotang}\vartheta^{\prime\prime}=n+b\]
mit \((1^*),(2^*),(3^*)\). Das sind die Mittelpunkte der drei Kreise, die jeweils durch \((1),(2),(3)\) und zugleich alle durch \((4)\) und \((5)\) gehen. Die Radien dieser Kreise sind
\[\frac c{\sin\vartheta}=\BareRoot{(cc+(n-a)^2)},\quad\frac c{\sin\vartheta^{\prime}}=\BareRoot{(cc+nn)},\quad\frac c{\sin\vartheta^{\prime\prime}}=\BareRoot{(cc+(n+b)^2)}\]
oder, wenn man \(\frac c{\sin\vartheta^{\prime}}=r\) setzt, ergeben sich für die beiden anderen \(\BareRoot{(rr-2an+aa)},\BareRoot{(rr+2bn+bb)}\). Schließlich sei \((7)\) der Schnittpunkt von \(\mathrm{(I)}\) und \(\mathrm{(II)}\). \(T\) und \(t\) seien die Abstände der Punkte \((2)\) und \((2^*)\) von \((7)\), und \(\varphi\) sei der Winkel zwischen den gleichnamigen Strahlen dieser Geraden, gemessen von \(\mathrm{(I)}\) nach \(\mathrm{(II)}\) und im gewählten Drehsinn positiv. Somit ist die Abszisse von \((7)=n-t\), und damit lauten die Koordinaten der drei Beobachtungsorte
\[\begin{array}{rcll}(1)&.\ .\ .\ .\ .&n-t+(T-A).\cos\varphi,&(T-A).\sin\varphi\\
(2)&.\ .\ .\ .\ .&n-t+T.\cos\varphi,&T.\sin\varphi\\
(3)&.\ .\ .\ .\ .&n-t+(T+B)\cos\varphi,&(T+B).\sin\varphi\end{array}\]
\par
Die drei unbekannten Größen \(t,T,\varphi\) lassen sich aus den folgenden Gleichungen bestimmen, wobei \(x\) zur Abkürzung für \(\cos\varphi\) steht.
\[\begin{aligned}tt+TT-2tTx&=rr\quad.\ .\ .\ .\ .\ .\ [1]\\
(t-a)^2+(T-A)^2-2(t-a)(T-A)x&=rr-2an+aa\\
(t+b)^2+(T+B)^2-2(t+b)(T+B)x&=rr+2bn+bb\end{aligned}\]
\par
Anstelle der beiden letzten Gleichungen verwende ich die folgenden, die sich ergeben, wenn man die beiden letzten Gleichungen jeweils von der ersten abzieht.
\[\begin{aligned}2at+2AT-2an-AA&=(2At+2aT-2aA)x\quad.\ .\ .\ [2]\\
2bt+2BT-2bn+BB&=(2Bt+2bT+2bB)x\quad.\ .\ .\ [3]\end{aligned}\]

\SourceLeaf{414}%
Aus \(-\frac12b[2]+\frac12a[3]\) und \(\frac12B[2]-\frac12A[3]\) folgt, wenn man zur Abkürzung
\[\begin{gathered}aB-bA=\lambda,\quad ab(A+B)=f,\quad\tfrac12AB(A+B)+\lambda n=g\\
AB(a+b)=F,\quad\tfrac12aBB+\tfrac12bAA=G\end{gathered}\]
schreibt,
\[\begin{gathered}\lambda T+G=\lambda(t+f)x,\quad\lambda t-g=(\lambda T-F)x\quad\text{oder}\quad\lambda(t-Tx)=g-Fx\end{gathered}\]
und damit
\[\begin{aligned}\lambda t&=\frac{+g-(F+G)x+fxx}{1-xx}\quad.\ .\ .\ .\ .\ .\ .\ .\ [4]\\
\lambda T&=\frac{-G+(f+g)x-Fxx}{1-xx}\quad.\ .\ .\ .\ .\ .\ .\ .\ [5]\end{aligned}\]
\par
Gleichung \([1]\) in der Form \((t-Tx)^2+TT(1-xx)=rr\) ergibt
\[\lambda\lambda rr-(g-Fx)^2=\lambda\lambda TT(1-xx)\quad.\ .\ .\ .\ .\ .\ [6]\]
\par
Setzt man darin den Wert von \(\lambda T\) aus \([5]\) ein, erhält man die kubische Gleichung
\[\begin{aligned}&2fFx^3-(ff+2fg+FF+2FG+\lambda\lambda rr)xx\\
&\quad+(2fG+2gF+2gG)x+\lambda\lambda rr-gg-GG=0\quad.\ .\ [7]\end{aligned}\]
\par
Nachdem \(x\) auf diese Weise bestimmt ist, findet man die Koordinaten des Punktes \((2)\) aus den obigen Ausdrücken. Setzt man dort für \(t-Tx\) und \(T\) die zuvor angegebenen Werte ein, nehmen sie folgende Form an
\[n-\frac{g-Fx}{\lambda},\qquad\frac{-G+(f+g)x-Fxx}{\lambda\BareRoot{(1-xx)}}\]
und man findet die beiden anderen Punkte \((1)\) und \((3)\), indem man zu diesen Werten jeweils \(-Ax,-A\BareRoot{(1-xx)}\) und \(+Bx,+B\BareRoot{(1-xx)}\) addiert.

Da jedem Kosinus zwei Winkelwerte entsprechen, oder, was dasselbe ist, da der Wurzelausdruck \(\BareRoot{(1-xx)}\) sowohl positiv als auch negativ genommen werden kann, liefert jede zulässige Wurzel der Gleichung zwei Lösungen, nämlich zwei zur Geraden \(\mathrm{(II)}\) symmetrische Lagen der Punkte \((1),(2),(3)\). Das ist schon für sich genommen klar. Ist allerdings \(+1\) oder \(-1\) eine Wurzel der Gleichung \([7]\), lässt sich die obige Formel für die Ordinate nicht verwenden, weil Zähler und Nenner dann null werden. Stattdessen muss man

\SourceLeaf{415}%
nach \([6]\) die folgende Formel anwenden
\[\BareRoot{\left\{rr-\left(\frac{g\mp F}{\lambda}\right)^2\right\}}\]
\par
Auch hier liefert eine Wurzel also zwei Lösungen, nämlich die symmetrischen Lagen der Punkte \((1),(2),(3)\) auf entgegengesetzten Seiten von \(\mathrm{(II)}\) in gleichem Abstand. Für \(x=+1\) hat die positive Richtung auf \(\mathrm{(I)}\) denselben Sinn wie auf \(\mathrm{(II)}\), für \(x=-1\) den entgegengesetzten. Ausgenommen werden muss nur der Fall, in dem ohne Rücksicht auf das Vorzeichen \(\lambda r=g-F\) (für \(x=+1\)) oder \(=g+F\) (für \(x=-1\)) gilt. Dann fallen die beiden symmetrischen Lagen von \(\mathrm{(I)}\) zusammen und stimmen mit der Geraden \(\mathrm{(II)}\) selbst überein.

Von den Wurzeln der Gleichung \([7]\) sind offenbar die imaginären und die reellen außerhalb der Grenzen \(-1\) und \(+1\) auszuschließen, ebenso die Wurzel \(+1\) oder \(-1\) selbst, wenn \(\lambda r\) ohne Rücksicht auf das Vorzeichen kleiner ist als \(g-F\) beziehungsweise \(g+F\). Es lässt sich außerdem beweisen, dass stets mindestens eine der drei Wurzeln zu den auszuschließenden gehört und dass es daher insgesamt nie mehr als vier verschiedene Lösungen mit reellen Koordinaten geben kann. Genau genommen bildet \textit{ein ganz singulärer} Fall insofern eine Ausnahme von der ersten Aussage, als dabei keine Wurzel ausgeschlossen wird. Es ist der bereits erwähnte Fall, in dem für \(x=\pm1\) die Ordinate~\(=0\) wird und in dem, wie sich leicht beweisen lässt, die betreffende Wurzel doppelt zählt. Der Ausdruck links vom Gleichheitszeichen in Gleichung \([7]\) enthält also den Faktor \((x\mp1)^2\). Die Gleichung hat dann nur zwei verschiedene Wurzeln, von denen die zweite durchaus ebenfalls zulässig sein kann. Dieser Ausnahmefall berührt die Schlussfolgerung selbst somit nicht.

Schließlich ist noch zu bemerken, dass es auch unter den Lösungen in reellen Zahlen physisch unzulässige geben kann. Vom Kreis mit Mittelpunkt \((1)\) durch \((4)\) und \((5)\) bildet nur ein bestimmter Bogen den geometrischen Ort des Punktes \((1)\), nämlich der Bogen auf der positiven Seite von \((4),(5)\), wenn \(\vartheta\) kleiner als \(180^{0}\) ist, und den Bogen auf der negativen Seite, wenn \(\vartheta\) ein überstumpfer Winkel ist. Dasselbe gilt für die beiden anderen Kreise. Diese physische Bedingung ist in unserer Lösung noch nicht berücksichtigt. Von den verschiedenen in reellen Zahlen gefundenen Lösungen sind also nur diejenigen zulässig, bei denen die Werte, die sich für die Abszissen der drei Punkte \((1),(2),(3)\)

\SourceLeaf{416}%
ergeben, jeweils dieselben Vorzeichen haben wie die Sinuswerte von \(\vartheta,\vartheta^{\prime},\vartheta^{\prime\prime}\).

Ich darf auch nicht unerwähnt lassen, dass die angegebene allgemeine Lösung der Aufgabe in singulären Fällen entweder ihre Anwendbarkeit ganz verliert oder einer gewissen Anpassung bedarf. Ich beschränke mich hier jedoch darauf, die wichtigsten Punkte anzudeuten.

I. Ist einer der beobachteten Winkel \(=0\) oder \(=180^{0}\), so ist es vorteilhaft, den betreffenden Beobachtungsort als \((1)\) oder \((3)\) anzusetzen, auch wenn er zwischen den beiden anderen liegt. Wählt man Letzteres, bleiben alle Teile der allgemeinen Lösung gültig. Man muss lediglich \(b\) als unendlich groß betrachten und als Symbol in den Rechnungen beibehalten. In allen Ergebnissen fällt es dann von selbst weg. An mehr als einem Punkt darf der Winkel aber offenbar nicht \(0\) oder \(180^{0}\) sein, denn das kommt nur vor, wenn alle drei auf der Geraden \((4),(5)\) liegen. Dann wäre die Aufgabe unbestimmt.

II. Sind zwei der beobachteten Winkel gleich, so fallen zwei der Punkte \((1^*),(2^*),(3^*)\) zusammen, oder eine der Größen \(a,b,a+b\) wird \(=0\), also auch \(fF=0\). In diesem Fall geht die kubische Gleichung in eine quadratische über. Man sieht außerdem leicht, dass der erste Koeffizient der kubischen Gleichung \textit{nur} dann verschwindet, wenn zwei Winkel gleich sind.

III. Die angegebene Lösung ist nicht anwendbar, wenn die Größen \(A,B\) zu \(a,b\) proportional sind, also \(\lambda=0\) gilt. In diesem Fall wurde die kubische Gleichung zu Unrecht herangezogen. Sie enthält eine sachfremde Wurzel und die richtige Wurzel zweimal. Dann sind nämlich die beiden Kombinationen, durch die aus \([2]\) und \([3]\) die Gleichungen \([4]\) und \([5]\) abgeleitet wurden, offenkundig \textit{nicht verschieden}. Diese Gleichungen werden daher identisch, und jede für sich ergibt \(x=\frac A{2a}=\frac B{2b}\). Offenbar muss man dann aber noch eine der beiden Gleichungen \([2],[3]\) heranziehen. Ihre Kombination mit \([1]\) ergibt leicht \(cx=(t-n)\BareRoot{(1-xx)}\). Daraus folgt, dass die Gerade \(\mathrm{(I)}\) entweder durch den Punkt \((4)\) oder durch den Punkt \((5)\) geht, und

\SourceLeaf{417}%
für den betreffenden singulären Fall gibt es tatsächlich immer vier Lösungen. Man legt entweder durch \((4)\) oder durch \((5)\) eine der beiden Geraden, deren Winkel mit der Abszissenachse die Größe \(\frac A{2a}=\frac B{2b}\) als Kosinus hat. Ob diese Lösungen reell sind, hängt davon ab, dass diese Größe nicht größer als \(1\) ist. Bei genau diesem Wert reduzieren sich die vier Lösungen auf zwei.
\par\bigskip\begin{center}\rule{.16\textwidth}{.3pt}\end{center}


\clearpage\SourceLeaf{418}%
\thispagestyle{empty}
\pdfbookmark[0]{Allgemeines Koordinatenverzeichnis.}{de-coordinaten-verzeichniss}\hypertarget{de-coordinaten-verzeichniss}{}\zlabel{de-coordinaten-verzeichniss}
\begin{center}\Large ALLGEMEINES\par\medskip KOORDINATENVERZEICHNIS\par\bigskip
\normalsize ZUSAMMENGESTELLT\par\medskip AUS DEN FOLGENDEN TEILVERZEICHNISSEN\end{center}
\smallskip
\begin{list}{}{\setlength{\leftmargin}{2.5em}\setlength{\labelwidth}{2.3em}\setlength{\labelsep}{.2em}\setlength{\itemsep}{3pt}\setlength{\parsep}{0pt}}
\item[Nr. 1)] Gesamtverzeichnis von 1828. [Gradmessung 1821. 1822. 1823 und deren Fortsetzung bis Jever 1824. 1825 ausgeführt von C. F. \textsc{Gauss}.]
\item[2)] Eichsfeld 1828. [Messungen des Hauptmanns \textsc{Müller} und des Leutnants \textsc{Gauss}.]
\item[3)] Hildesheim 1828. [Messungen des Leutnants \textsc{Hartmann}.]
\item[4)] Hildesheim 1829. [Messungen des Leutnants \textsc{Hartmann}.]
\item[5)] Westfalen 1829. Messungen des Leutnants \textsc{Gauss} und des Leutnants \textsc{Hartmann}.]
\item[6)] Westfalen 1830. [Messungen des Leutnants \textsc{Hartmann}.]
\item[6*)] \textsc{Hartmanns} Messungen von 1831, soweit sie nicht durch 12 ersetzt werden.
\item[7)] Lüneburg. [Messungen des Hauptmanns \textsc{Müller} im Jahre 1830 und des Leutnants \textsc{Gauss} in den Jahren 1830 und 1831.]
\item[8)] Harz 1833. [Messungen des Leutnants \textsc{Hartmann}.]
\item[9)] Mittelweser 1833. 1834. [Messungen des Hauptmanns \textsc{Müller} und des Leutnants \textsc{Gauss}.]
\item[10)] Oberweser (Göttingen) 1836. Messungen des Hauptmanns \textsc{Müller}.]
\item[11)] Aller 1838. Messungen des Hauptmanns \textsc{Müller}.]
\item[12)] Ostfriesland 1841. [Messungen des Hauptmanns \textsc{Müller}.]
\item[13)] Bremen 1839. [Messungen des Hauptmanns \textsc{Müller}.]
\item[14)] Bremen 1843. 1844. [Messungen des Leutnants \textsc{Gauss}.]
\end{list}
\begin{center}1844. Dez. 13.\end{center}

\clearpage\SourceLeaf{420}%
\fancyhead[L]{\small KOORDINATENVERZEICHNIS.}
\begin{center}[NACHLASS.]\par\bigskip KOORDINATENVERZEICHNIS.\end{center}
\begin{center}\begingroup\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{4pt}
\endgroup\end{center}
\clearpage
\pdfbookmark[1]{KOORDINATEN IN DEN TEILVERZEICHNISSEN.}{de-coordinaten-partiell}
\begin{center}\textbf{[KOORDINATEN IN DEN TEILVERZEICHNISSEN.]}\end{center}
\begin{center}\begingroup\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{4pt}
%
\endgroup\end{center}

Zur Bedeutung der Koordinaten ist Folgendes zu bemerken.

Will man sich nur eine allgemeine Vorstellung davon machen, so kann man die erste Zahl als Angabe dafür ansehen, wie weit der betreffende Ort südlich (beim \(+\)-Zeichen) oder nördlich (beim \(-\)-Zeichen) der Göttinger Sternwarte liegt. Die zweite Zahl gibt dagegen an, wie weit er westlich (bei \(+\)) oder östlich (bei \(-\)) liegt.

Die Krümmung der Erdoberfläche ist dabei bereits so berücksichtigt, dass sich beim Eintragen dieser Koordinaten in eine Ebene ein \textit{konformes}, das heißt in den kleinsten Teilen ähnliches Bild ergibt. Meine geodätischen Abhandlungen enthalten bereits einen Teil der näheren Ausführungen dazu, und spätere Abhandlungen werden dies noch ausführlicher darlegen.

Der genaue Ursprung der Koordinaten in der Sternwarte ist übrigens der Mittelpunkt der Achse des Reichenbachschen Meridiankreises.

Als Einheit der Koordinaten wurde diejenige Länge gewählt, die nach dem besten Kenntnisstand von 1821 als der zehnmillionste Teil des Quadranten des Erdmeridians gelten konnte, nämlich 443,307885 Pariser Linien. Sie unterscheidet sich etwas, wenn auch nur sehr wenig, vom sogenannten gesetzlichen französischen Meter. Dieser war bekanntlich auf 443,296 Pariser Linien festgesetzt worden. Obwohl in späterer Zeit (seit 1821) weitere Bestimmungen des zehnmillionsten Teils des Erdmeridianquadranten gewonnen wurden, und zwar stets deutlich größer als der eben angeführte gesetzliche Meter), habe ich es doch vorgezogen, bei der einmal gewählten Einheit zu bleiben, da man jede einzelne Zahl leicht in jede beliebige andere Einheit umrechnen kann, sobald das Verhältnis bekannt ist.


\clearpage\SourceLeaf{451}%
\fancyhead[L]{\scriptsize BEMERKUNGEN.}
\pdfbookmark[1]{BEMERKUNGEN.}{de-bemerkungen-coordinaten}
\begin{center}\textbf{BEMERKUNGEN.}\end{center}

\indent Der Einheit der Koordinaten sowie den verschiedenen Reduktionen der Messung sollten vermutlich die von \textsc{Walbeck} ermittelten Erddimensionen zugrunde gelegt werden.

\textsc{Walbeck} und \textsc{Brummer}. De forma et magnitudine telluris. Aboae 1819 S. 16: ‘Der mittlere Grad oder \(\frac{1}{90}\) eines Meridianquadranten \(=57009^{t}{,}76\). Elliptizität \(=\frac{1}{302{,}78}\)’ [Handschriftliche Bemerkung von \textsc{Gauss}: mittlerer Meridiangrad] \(=\) ‘\(57009^{t}{,}7584\). Der Meter also \(=443^{l}{,}307885\), Verhältnis \(=37299:37300\) Logarithmus \(=0{,}00001164\).’

\textsc{Gauss}. Bestimmung des Breitenunterschiedes zwischen den Sternwarten von Göttingen und Altona. Göttingen 1828. Art. 20. — ‘Wenn man meine Dreiecke so berechnet, als lägen sie auf der Oberfläche eines elliptischen Sphäroids, dessen Dimensionen \textsc{Walbeck} aus der Gesamtheit der bisherigen Gradmessungen abgeleitet hat und das nach unserer besten gegenwärtigen Kenntnis der wirklichen Gestalt \textit{im Ganzen} am nächsten kommt (Abplattung \(\frac{1}{302{,}76}\), der dreihundertsechzigste Teil des Erdmeridians \(=57009{,}746\) Toisen), und dabei von der Polhöhe von Göttingen \(=51^{\circ}\ 31^{\prime}\ 37^{\prime\prime}85\) ausgeht’..

Danach scheint \textsc{Gauss} mehrfach mit der Abplattung \(\frac{1}{302{,}76}\) anstelle der \textsc{Walbeck}schen \(\frac{1}{302{,}78}\) gerechnet zu haben. Tatsächlich liegt die erstere Zahl auch mehreren der noch im handschriftlichen Nachlass vorhandenen Hilfstafeln zugrunde.

\textsc{Gauss} an \textsc{Schumacher}. Göttingen 1830 April 18 ‘Zweite Hilfstafel, Anmerkung: ‘Bei den früher von mir mitgeteilten Koordinaten ist die Einheit \(\frac{1}{10000000}\) des Erdquadranten nach \textsc{Walbeck}s Dimensionen. Um sie also in Koordinaten umzurechnen, denen die Einheit \(\frac{1}{10000000}\) des Erdquadranten nach \textsc{Schmidt}s neuesten zugrunde liegt, muss man sie zuerst mit \(\frac{57009758}{57008551}\) oder mit \(1+\frac{1}{47245}\) multiplizieren.’

\textsc{Gauss}. Bestimmung des Breitenunterschiedes zwischen Göttingen und Altona. Art. 19. ‘Nach der trigonometrischen Verbindung der Sternwarten von Göttingen und Altona liegt Altona 115163,725 Toisen nördlich und 7,211 Toisen westlich von Göttingen. Diese Zahlen beziehen sich auf die Standorte der Meridiankreise. Sie beruhen auf dem Wert der Dreiecksseite Hamburg-Hohenhorn von 13841,815 Toisen, und dieser beruht auf der Basis, die Herr Professor \textsc{Schumacher} 1820 in Holstein gemessen hat. Da der Vergleich der dabei verwendeten Messstangen mit der Normaltoise aber noch nicht \textit{definitiv} abgeschlossen ist, wird die oben angegebene Entfernung künftig noch im gleichen Verhältnis geändert werden müssen wie die Basis selbst. Diese Änderung kann aber jedenfalls nur sehr gering sein.’

Herr Geheimer Staatsrat \textsc{Andrae} in Kopenhagen bemerkt zur Revision der Basis in einem Schreiben vom 5. März 1865, abgedruckt im Generalbericht über die mitteleuropäische Gradmessung für das Jahr 1864, Seite 6. 7. ‘Die von \textsc{Schumacher} angegebene Länge der \textit{Braacker Basis}: 3014,5799 Toisen, die bei den früheren Berechnungen sowohl der dänischen Triangulation als auch der unter der Leitung von \textsc{Gauss} ausgeführten hannoverschen Triangulation verwendet wurde, konnte nur als vorläufiges Ergebnis der Basismessung gelten, da die Reduktion auf den Meeresspiegel und mehrere andere Korrekturen noch nicht berücksichtigt waren. Da diese Reduktionen erheblich größer sind als die Unsicherheiten der mit großer Sorgfalt ausgeführten Messungen selbst, war eine neue Bestimmung nötig. Herr Professor Dr. \textsc{Peters} in Altona hat auch die Güte gehabt, sämtliche Korrekturen ausführlich und mit größter Genauigkeit zu berechnen. Damit ergibt sich die Länge der Basis nun wie folgt:

\SourceLeaf{452}%
\begin{center}
\begin{tabular}{@{}l p{.54\linewidth} r@{}}
\(a.\)&\raggedright Länge von 1505 Messstangen ohne Korrektur \(.\ .\ .\ .\ .\ .\ .\ .\ .\)&\(3010{,}00000\) Toisen\\
\(b.\)&\raggedright Summe der mit den Glaskeilen gemessenen Abstände und der zu berücksichtigenden ganzen und halben Durchmesser der Ablotungszylinder \(.\)&\(+3{,}58389\) T.\\
\(c.\)&\raggedright Länge der Ergänzungsstange \(.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\)&\(+1{,}22106\) T.\\
\(d.\)&\raggedright Korrektur für die Neigung der Ablotungszylinder gegenüber der Lotlinie~\(.\)&\(-0{,}00008\) T.\\
\(e.\)&\raggedright Korrektur für die Abweichung der Stangen von der Fluchtlinie \(.\ .\ .\ .\ .\)&\(-0{,}00051\) T.\\
\(f.\)&\raggedright Korrektur für die fehlerhaften Längen der Messstangen \(.\ .\ .\ .\ .\ .\ .\)&\(-0{,}10245\) T.\\
\(g.\)&\raggedright Korrektur für die Abweichung der Temperatur der Messstangen von \(13^{\circ}\) R.&\(-0{,}19906\) T.\\
\(h.\)&\raggedright Reduktion auf die Meeresoberfläche \(.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\)&\(-0{,}02264\) T.\\\cline{3-3}
&\raggedright Länge der Braacker Basis nach der neuen Berechnung \(.\ .\ .\ .\ .\)&\(=3014{,}48021\) Toisen
\end{tabular}
\end{center}

Doch auch diese Berechnung hat einen Schwachpunkt, nämlich die unter \(g\) aufgeführte Korrektur für die Temperatur der Messstangen. Eine Beschreibung des bei der Basismessung verwendeten Apparats mit Abbildungen hat \textsc{Schumacher} in der Schrift ‘Schreiben an Dr. \textsc{Olbers} in Bremen etc. etc.’, Altona 1821’, veröffentlicht. Daraus geht hervor, dass die Temperaturen nicht mit Metallthermometern, sondern mit gewöhnlichen, eingelegten Thermometern bestimmt wurden. Das ist schon für sich genommen ein misslicher Umstand. Noch viel schwerer wiegt aber, dass die Ausdehnbarkeit der Stangen nur aus einigen abends und morgens im Feld vorgenommenen Messungen ihrer Längen abgeleitet wurde. Dem lässt sich jedoch abhelfen. Im Jahr 1853 wurde nämlich die Stange Nr. IV. des Basisapparats von \textsc{Schumacher} nach Pulkowa gebracht, um sie direkt mit den dort gesammelten Maßnormalen zu vergleichen. Bei dieser Gelegenheit wurde auch die Ausdehnung dieser Stange für \(100^{\circ}\) ermittelt. Berechnet man den von \textsc{Struve} (siehe ‘Arc du méridien entre le Danube et la mer glaciale’, S. 51) angegebenen Wert der Ausdehnungskoeffizienten, so erhält man für die Korrektur unter \(g\) \(-0{,}22812\) statt \(-0{,}19906\).

Mit dieser Berichtigung, die auch Professor \textsc{Peters} übernimmt, erhält man dann für die Länge der \textit{Braacker Basis}
\[
=3014{,}451\ \text{Toisen},
\]
und dieser Wert ist als \textit{endgültig} anzusehen. Ich füge hinzu, dass die Angabe in diesen Toisen auf dem Vergleich mit dem Pulkowaer \textsc{Fortin}-Normal beruht. Da dieses aber bis auf eine verschwindende Kleinigkeit mit der \textsc{Bessel}schen Toise übereinstimmt, kann die Länge auch ohne Weiteres als in \textsc{Bessel}schen Toisen ausgedrückt gelten.’

Das obige Koordinatenverzeichnis ergibt für die Länge der Basis \(5875{,}3614\) der dort verwendeten Einheiten oder \(3014{,}5757\) Toisen bei einem Erdmeridian von \(360\times57009{,}746\) Toisen.

\textsc{Eduard Schmidt. Gauss} an \textsc{Schumacher}: Göttingen 1830 April 30. ‘Um Ihr Vertrauen in \textsc{Schmidt}s Berechnung zu stärken, bemerke ich, dass er die beiden Hauptelemente der Erddimensionen viermal berechnet hat. — — Das Ergebnis (IV) hat er mir handschriftlich mitgeteilt. Es ist dasselbe, das meinen neuen Hilfstafeln zugrunde liegt, nämlich die Abplattung \(\frac{1}{297{,}732}\) und \(\frac{\text{Erdquadrant}}{90}=57008^{\mathrm{T}}551\).’

\textsc{Bessel}. ‘Ueber einen Fehler in der Berechnung der französischen Gradmessung und seinen Einfluss auf die Bestimmung der Figur der Erde.’ Astronomische Nachrichten Nr. 438, Band 19. Seite 116. 1841 Dezember 2. ‘Mittlerer Grad des Meridians \(=57013{,}109\) Toisen, große Halbachse \(a=3272077{,}14\) Toisen, kleine Halbachse \(b=3261139{,}33\) Toisen, \(a:b=299{,}1528:298{,}1528\)’

Bei der Anwendung der in den obigen Verzeichnissen angegebenen Koordinaten sind diese also vorläufig, bis die Basis und die Verbindungsdreiecke bis \textit{Hamburg — Hohenhorn} neu gemessen worden sind, mit dem folgenden Korrekturfaktor zu multiplizieren:

\SourceLeaf{453}%
\Needspace{6\baselineskip}
\[
\dfrac{3014{,}48021}{3014{,}5757}=\operatorname{num}(\log=-0{,}00001376)
\]
\noindent für die Basislänge nach \textsc{Peters} und für die oben angeführten Erddimensionen, die \textsc{Gauss} in der ‘Breitenbestimmung’ angegeben hat,
\par

\Needspace{6\baselineskip}
\[
\dfrac{3014{,}451}{3014{,}5757}=\operatorname{num}(\log=-0{,}00001797)
\]
\noindent für die Basislänge nach \textsc{Peters} und \textsc{Andrae} und für die oben angeführten Erddimensionen, die \textsc{Gauss} in der ‘Breitenbestimmung’ angegeben hat,
\par

\Needspace{6\baselineskip}
\[
\dfrac{3014{,}48021}{3014{,}5757}.\dfrac{57009{,}746}{57009{,}7584}=\operatorname{num}(\log=-0{,}00001386)
\]
\noindent für die Basislänge nach \textsc{Peters} und für \textsc{Walbeck}s Erddimensionen,
\par

\Needspace{6\baselineskip}
\[
\dfrac{3014{,}451}{3014{,}5757}.\dfrac{57009{,}746}{57009{,}7584}=\operatorname{num}(\log=-0{,}00001806)
\]
\noindent für die Basislänge nach \textsc{Peters} und \textsc{Andrae} und für \textsc{Walbeck}s Erddimensionen,
\par

\Needspace{6\baselineskip}
\[
\dfrac{3014{,}48021}{3014{,}5757}.\dfrac{57009{,}746}{57008{,}551}=\operatorname{num}(\log=-0{,}00000466)
\]
\noindent für die Basislänge nach \textsc{Peters} und für \textsc{Schmidt}s IV. Bestimmung der Erddimensionen,
\par

\Needspace{6\baselineskip}
\[
\dfrac{3014{,}451}{3014{,}5757}.\dfrac{57009{,}746}{57008{,}551}=\operatorname{num}(\log=-0{,}00000887)
\]
\noindent für die Basislänge nach \textsc{Peters} und \textsc{Andrae} und für \textsc{Schmidt}s IV. Bestimmung der Erddimensionen
\par

\Needspace{6\baselineskip}
\[
\dfrac{3014{,}48021}{3014{,}5757}.\dfrac{57009{,}746}{57013{,}109}=\operatorname{num}(\log=-0{,}00003938)
\]
\noindent für die Basislänge nach \textsc{Peters} und für \textsc{Bessel}s Erddimensionen,
\par

\Needspace{6\baselineskip}
\[
\dfrac{3014{,}451}{3014{,}5757}.\dfrac{57009{,}746}{57013{,}109}=\operatorname{num}(\log=-0{,}00004359)
\]
\noindent für die Basislänge nach \textsc{Peters} und \textsc{Andrae} und für \textsc{Bessel}s Erddimensionen.
\par

Die von \textsc{Schmidt} und von \textsc{Bessel} berechneten Erddimensionen setzen voraus, dass die Längenangabe von \textsc{Schumacher} für seine Braacker Basis zugrunde gelegt wird. Eine Neuberechnung der von ihnen berücksichtigten Gradmessungen mit dieser berichtigten Basislänge würde etwas andere Zahlen für die Erddimensionen ergeben. Da mehrere neue Gradmessungen voraussichtlich bald abgeschlossen sein werden, müssen diese Zahlen aber auch in kurzer Zeit durch bessere Bestimmungen ersetzt werden.

Die hier im Abdruck zusätzlich aus den Teilverzeichnissen aufgenommenen Koordinaten stimmen entweder mit denen im Gesamtverzeichnis überein oder beruhen auf weniger genauen Bestimmungen. sie können aber die nachfolgenden ‘Abrisse’ erläutern. In \textsc{Gauss}’ Nachlass befinden sich von den Teilverzeichnissen nur Nr. 1 bis 11. Ein neuer Vergleich ergab für mich die folgenden Berichtigungen:
\begin{center}\small\begin{tabular}{@{}p{.39\linewidth}rrp{.16\linewidth}@{}}
Im Gesamtverzeichnis steht:&\(-26619{,}9\)&\(-12689{,}5\)&Lauenberge\\
Im Teilverzeichnis (3) steht:&\(-26619{,}9\)&\(+12689{,}5\)&Lauenberge
\end{tabular}\end{center}
\begin{center}\begin{tabular}{@{}rrp{.55\linewidth}@{}}
\(-233491{,}171\)&\(+181317{,}782\)&Norden, Türmchen auf der hohen Kirche. Nr. 12.\\
\(-249451{,}172\)&\(+162280{,}007\)&Langeoog, F. J. \textsc{Pauls} Haus, östlicher Giebelstock. Nr. 12.
\end{tabular}\end{center}

Um die im Koordinatenverzeichnis angegebenen Punkte leichter wiederzuerkennen, kann man die auf dieser Vermessung beruhende ‘\textsc{Papen}sche Karte vom Königreich Hannover’ mit Vorteil nutzen.

Die Überschriften \(+\) südlich und \(+\) westlich habe ich hinzugefügt, damit der Rechner die Zeichen leichter richtig versteht.
\begin{flushright}\textsc{Schering.}\end{flushright}
\begin{center}\rule{.23\linewidth}{.3pt}\end{center}


\clearpage
\SourceLeaf{454}%
\pdfbookmark[0]{Abrisse}{de-abrisse}\hypertarget{de-abrisse}{}\zlabel{de-abrisse}
\fancyhead[LO]{ABRISSE}
\fancyhead[RE]{ABRISSE}
\begingroup
\fontsize{10.5}{13}\selectfont
\setlength{\tabcolsep}{3pt}
\setlength{\LTpre}{2pt}
\setlength{\LTpost}{2pt}

\endgroup

\par\Needspace{7\baselineskip}\medskip\begin{small}\noindent\textbf{Quellenhinweis.} Die Abrisse von 1821--1825 mit den Tafeln aus den dänischen Messungen folgen den \href{https://gdz.sub.uni-goettingen.de/id/PPN236005081}{\textit{Werken}, Band~IV (1873), S.~449--464}. Der eigene Text zum Eichsfeld auf S.~465 ist der Auszug der historischen Ausgabe aus den Messungen von Hauptmann Müller und Leutnant Gauss im Jahr 1828. Beide Texte sind durch KI in modernes Deutsch übertragen. Die \href{https://github.com/KokunoYumeto/gauss-collected-works/releases/tag/gauss-original-language-2026-10-24}{originalsprachliche Ausgabe} steht gesondert zur Verfügung.\par\end{small}

\clearpage
\SourceLeaf{470}%
\pdfbookmark[1]{Abrisse 1828 im Eichsfeld}{de-abrisse-470}
\begingroup
\fontsize{10.5}{12.3}\selectfont
\setlength{\tabcolsep}{3pt}
\setlength{\LTpre}{2pt}
\setlength{\LTpost}{2pt}

\endgroup

\par\medskip\begin{small}\noindent\textbf{Quellenhinweis.} Die Vermessungsauszüge von Westfalen 1829 bis zur Zusammenführung der Messungen von 1843 und 1844 folgen den \href{https://gdz.sub.uni-goettingen.de/id/PPN236005081}{\textit{Werken}, Band~IV (1873), S.~466--480}. Die Überschriften bewahren die Namen der Vermesser aus der historischen Ausgabe. Die Texte wurden durch KI in modernes Deutsch übertragen. Die \href{https://github.com/KokunoYumeto/gauss-collected-works/releases/tag/gauss-original-language-2026-10-24}{originalsprachliche Ausgabe} steht gesondert zur Verfügung.\par\end{small}

\clearpage
\SourceLeaf{486}%
\fancyhead[L]{\small BERICHTE ÜBER DIE GRADMESSUNG.}
\pdfbookmark[0]{Bericht über die Ergebnisse der trigonometrischen Messungen.}{de-bericht-resultate-1848}\hypertarget{de-bericht-resultate-1848}{}\zlabel{de-bericht-resultate-1848}
\begin{center}\large [BERICHT ÜBER DIE ERGEBNISSE DER TRIGONOMETRISCHEN MESSUNGEN.]\end{center}
\par
— — —

Von den Rechnungen, mit denen aus dem Rohmaterial der Messungen [in den Journalen, die in der Reinschrift 35 Hefte füllen] die Endergebnisse [im Koordinatenverzeichnis] gewonnen wurden, habe ich dem Umfang nach nur einen sehr kleinen Teil in meine jetzigen Vorlagen aufnehmen können.

Wäre es in der Tat möglich, alle diese Rechnungen vollständig und in ganzer Ausführlichkeit wieder aufzustellen, so könnten sie leicht vier- oder sechsmal so viele Bände füllen [wie die Journale jetzt in gebundener Form ergeben]. Teils ist aber der größere Teil der Einzelheiten dieser Rechnungen überhaupt nicht aufbewahrt, teils befinden sich die noch immer sehr umfangreichen Bündel der aufbewahrten Papiere in einer Form, die eine vollständige und geordnete Wiederherstellung \textit{aller} Rechnungen fast darauf hinauslaufen ließe, meine gesamte Arbeit noch einmal zu wiederholen. Ich habe mich deshalb darauf beschränkt, den Teil der Zwischenrechnungen geordnet herauszuziehen, der als der aussagekräftigste und nützlichste gelten muss, nämlich die tabellarische Zusammenstellung aller an den verschiedenen Beobachtungsplätzen festgelegten und orientierten Richtungswinkel, wobei eine Parallele zum Göttinger Meridian den Null- oder Ausgangspunkt bildet. Diese tabellarischen Darstellungen sind unter der Bezeichnung \textit{Abrisse}\footnote{Die Gesamtzahl wird etwas über 450 betragen.} in sechs Heften zusammengefasst. Dabei hat mir Professor \textsc{Goldschmidt} in mehrfacher Hinsicht geholfen und zugleich die Reinschriften größtenteils selbst angefertigt. — — —

Zur Entschuldigung dafür, dass diese Arbeit so spät abgeschlossen wurde, muss ich noch bemerken, dass die Verspätung hauptsächlich dadurch entstand, dass zur Klärung der zahlreichen Zweifel, die sowohl bei den Abschriften als noch mehr bei der Anfertigung der Abrisse auftraten, nicht selten erst langwierige Nachforschungen nötig waren. — — —

Sobald es Zeit, Gesundheit und Kräfte erlauben, werden auf meine beiden ersten Abhandlungen über geodätische Probleme noch ein paar andere folgen, die näher auf die besonderen Gegenstände eingehen.

Göttingen, den 15. März 1848.
\begin{flushright}C. F. \textsc{Gauss}.\end{flushright}

\par\Needspace{8\baselineskip}\bigskip
\SourceLeaf{487}%
\pdfbookmark[0]{Entwurf zur Gradmessung. 30. Mai 1819.}{de-entwurf-gradmessung-mai1819}\hypertarget{de-entwurf-gradmessung-mai1819}{}\zlabel{de-entwurf-gradmessung-mai1819}
\begin{center}\large [ENTWURF ZUR GRADMESSUNG.]\end{center}
\par
— — — Über Gradmessungen im Allgemeinen und darüber, inwiefern sie einen der interessantesten Gegenstände menschlichen Wissens bilden, brauche ich in einem Schreiben an Ew. — — nichts zu sagen. Die großen Vorteile und die neue Aufklärung noch dunkler Punkte, die von der Vervielfachung solcher Unternehmungen zu erwarten sind, hängen aber auch davon ab, dass diese in möglichst großem Maßstab durchgeführt werden. Vereinzelte Gradmessungen in Europa, die nur einen kleinen Bereich umfassen, könnten jetzt, nach den großen Arbeiten in Frankreich und England, nur einen sehr untergeordneten Wert haben. Dagegen wären noch eine oder ein paar weitere ähnliche Messungen von beträchtlicher Ausdehnung in Europa für die Kenntnis der Gestalt der Erde gewiss ungemein wichtig.

Ein Blick auf die Karte Europas und auf den Kulturstand der verschiedenen Nationen zeigt, dass außer der großen Linie von den Balearen bis zu den Orkneyinseln nur noch in zwei Richtungen ähnliche Unternehmungen durchführbar sein werden, 1) im Russischen Reich und 2) durch die Halbinsel Jütland und ganz Deutschland bis zum Mittelmeer. Nach den Nachrichten, die mir zugegangen sind, scheint es einige Aussichten auf die Ausführung einer Messung im erstgenannten Reich zu geben. Für die andere gibt es aber mehr als eine Aussicht. Der erste wesentliche Schritt ist bereits tatsächlich geschehen. Die vom König von Dänemark angeordnete Gradmessung von der Nordspitze Jütlands bis Lauenburg ist bereits seit zwei Jahren im Gange. Dafür, dass sie ganz so ausgeführt wird, wie es der heutige Stand der Wissenschaften und Künste möglich und notwendig macht, bürgen die Geschicklichkeit und Einsicht des dänischen Astronomen, die Vortrefflichkeit seiner Instrumente und die Großzügigkeit, mit der der König von Dänemark alles genehmigt, was zur Vollkommenheit der Messung für notwendig oder wünschenswert gehalten wird.

Die dänische Gradmessung soll außer dem erwähnten Meridianbogen auch die Messung eines Breitenkreisbogens von der Westküste Jütlands bis Kopenhagen umfassen. Natürlich kann hier nur vom ersten Teil des Plans die Rede sein. Jener Bogen umfasst für sich genommen schon \(4\frac12\) Grad, und die Messung ist daher auch für sich betrachtet von beträchtlicher Ausdehnung. Ungleich wichtiger erscheint sie aber, wenn man sie als Anfang jener großen Messung betrachtet, die sich bis zur Insel Elba, also bis auf \(16^{\circ}\), ausdehnen ließe. Dass diese Unternehmung früher oder später einmal in einer solchen Ausdehnung ausgeführt wird, ist wohl mehr als eine wirklichkeitsferne Hoffnung, zumal in einigen dazwischenliegenden Ländern, namentlich in Thüringen und Bayern, tatsächlich schon manche Vorarbeiten geleistet worden sind. Die Fortsetzung der dänischen Messung durch das Königreich Hannover ist aber die erste und wesentlichste Voraussetzung für die spätere Verwirklichung jenes Plans. Schon durch diese Fortsetzung allein würde der Bogen um 2 Grad vergrößert. Würde dann auch noch die Gothaer Sternwarte durch ein Dreiecksnetz mit der Göttinger verbunden, was auch in mancher anderen Hinsicht sehr wünschenswert und leicht durchführbar wäre, so wäre damit schon ein Bogen von 7 Grad verwirklicht.

Ich brauche nur kurz zu erwähnen, dass die Messung eines Meridianbogens von Hamburg bis Göttingen auch in anderer als rein wissenschaftlicher Hinsicht von großer Bedeutung wäre. Falls über kurz oder lang eine den heutigen Anforderungen entsprechende Vermessung des ganzen Königreichs Hannover beschlossen werden sollte, würde das zu diesem Zweck angelegte Dreiecksnetz die sicherste Grundlage bieten, um die weiteren Triangulationen nach Osten und Westen daran anzuschließen. Und falls eine solche Gesamtvermessung in naher Aussicht stehen sollte, ließe sich mit der Gradmessung noch der Nebenzweck erreichen, dass sie auch zur Vorbereitung geeigneter Personen auf jene Arbeit dienen könnte.

\par
\SourceLeaf{488}%
Ich habe noch hinzuzufügen, dass ich Sr. — — — über diesen Gegenstand bereits vor einem Jahr eine ausführliche Denkschrift vorgelegt habe. Er erkannte die Bedeutung der Fortsetzung der dänischen Messungen und sicherte wenigstens sofort die Möglichkeit dazu, indem er mir befahl, Lüneburg an die südlichen Punkte jener Messung anzuschließen, die zum Teil aus vergänglichen Signalpunkten bestanden. Dies ist im vergangenen Herbst geschehen und hat die künftige Fortsetzung vom Verlust der gefährdeten Punkte unabhängig gemacht.

Wenn Ew. — — diesen Ideen Ihren Beifall schenken und sie für wert halten, sich für ihre Verwirklichung einzusetzen, muss ich davon ausgehen, dass eine möglichst vollkommene Ausführung beabsichtigt ist, die neben jeder anderen ehrenvoll bestehen kann. In diesem Sinne würde ich die Ausführung, wenn sie mir anvertraut würde, gerne übernehmen und eine vielleicht länger als einen Sommer dauernde Unterbrechung meiner rein astronomischen Arbeiten für kein Opfer halten.

Was den Kostenaufwand für die Verlängerung der dänischen Gradmessung durch das Königreich Hannover betrifft, lässt er sich wegen seiner Abhängigkeit von mancherlei unvorhersehbaren Umständen freilich unmöglich mit einiger Genauigkeit im Voraus angeben. So hat die Witterung einen wesentlichen Einfluss auf die Dauer und damit auf die Kosten. Ich wüsste von keiner Gradmessung, deren Kosten öffentlich bekannt gemacht worden wären. Auch wenn ich vom dänischen Astronomen Auskunft über die bisherigen Kosten seiner Gradmessung erhalten könnte, ließen sich daraus die Kosten ähnlicher Unternehmungen im Königreich Hannover wegen der großen Verschiedenheit der örtlichen Verhältnisse doch nur sehr unsicher schätzen. So werden etwa in Hannover die Fuhrkosten für den Transport von Personen und Instrumenten einen sehr beträchtlichen Teil der Gesamtkosten ausmachen. In Dänemark fallen diese Kosten fast ganz aus der Rechnung, da die Fuhrleistungen dort ex officio in natura erbracht werden. Doch glaube ich, alles wohl erwogen, dass die Summe von 1500 Pfund Sterling zur Deckung aller Kosten ausreichen würde. Dass darüber anschließend Rechnung gelegt würde, versteht sich von selbst.

Professor \textsc{Schumacher} hat bei seiner Gradmessung außer ein paar Schreibgehilfen zwei Offiziere im Hauptmannsrang als Gehilfen. Ihre Aufgabe ist es, die Gegend vorher zu bereisen, geeignete Punkte für Dreiecksstationen auszusuchen und sie nach vorläufigen Messungen vor Ort Prof. S. zur Auswahl vorzuschlagen. Danach sorgen sie an den ausgewählten Punkten für die Errichtung von Signalen, wo es nötig ist, und treffen die übrigen notwendigen Vorkehrungen. Mit einem Wort, sie treffen alle Vorbereitungen, damit der Astronom überall ohne großen Zeitverlust mit der Beobachtung beginnen kann. Schließlich übernehmen sie, wo es nötig ist, bei den Beobachtungen die Nebenarbeiten. Für solche Gehilfen kommt es daher weniger auf besonders tiefe mathematische oder astronomische Einsichten an als vielmehr auf lebhaften Eifer für die Sache, größte Pünktlichkeit, Sinn für höchste Genauigkeit, eine gewisse praktische Geschicklichkeit, einige Kenntnisse im Bauwesen und eine gewisse Vertrautheit mit dem Geschäftsgang der Behörden in unserem Land, mit denen man in solchen Angelegenheiten zu tun hat. Auch für die hannoversche Gradmessung wäre kein größeres Personal nötig als für die dänische. Sobald ein Beschluss gefasst ist, würde ich mich unverzüglich darum bemühen, selbst geeignete Gehilfen auszusuchen. Natürlich läge es aber im Ermessen von Ew. — —, ob es vielleicht ratsam wäre, \textit{in der oben erwähnten Hinsicht} noch mehrere Personen als Freiwillige bei den Messungen zugegen sein zu lassen, damit sie sich auf anspruchsvollere geodätische Arbeiten vorbereiten können. — —

Göttingen, den 30. Mai 1819.
\begin{flushright}\textsc{Carl Friedrich Gauss}.\end{flushright}

\par\bigskip
\SourceLeaf{489}%
\pdfbookmark[0]{Entwurf zur Gradmessung. 1819.}{de-entwurf-gradmessung-1819}\hypertarget{de-entwurf-gradmessung-1819}{}\zlabel{de-entwurf-gradmessung-1819}
\begin{center}\large [ENTWURF ZUR GRADMESSUNG.]\end{center}
\par
— — —

Durch einen Brief von Professor \textsc{Schumacher} habe ich erfahren, dass der dänische Gesandte in London, Graf \textsc{Bourke}, während des Aufenthalts des Professors dort mit Graf \textsc{Münster} über den Nutzen der Fortsetzung der dänischen Gradmessung durch das Königreich Hannover gesprochen hat. Letzterer hat darum gebeten, dass ich ihm über diesen Gegenstand schreibe. Ich musste diese Mitteilung als einen Befehl auffassen. Das warme Interesse, das Ew. — — an dieser wissenschaftlichen Angelegenheit genommen und schon im vergangenen Jahr durch Maßnahmen, die die Möglichkeit einer solchen Fortsetzung sicherten, bekundet haben, verpflichtet mich, Ew. — — sofort davon zu unterrichten. Es gibt mir zugleich die Gewissheit, dass Sie meine Bitte, die Sache in London nach Möglichkeit zu unterstützen, wohlwollend aufnehmen werden. Ich darf umso weniger zögern, diese Bitte auszusprechen, als ich dabei einzig aus reiner Liebe zur Wissenschaft handle. Ohne diese Liebe und ohne die lebhafte Überzeugung von der großen Bedeutung eines solchen Unternehmens würde ich nach meiner persönlichen Neigung ein längeres Fernbleiben von den rein astronomischen Arbeiten eher als ein Opfer ansehen. Auch der ehrwürdige Sir \textsc{Joseph Banks} hat, wie mir Professor \textsc{Schumacher} schreibt, die Idee einer weiteren Fortsetzung dieser Gradmessung auf dem Kontinent mit großer Wärme aufgegriffen und jede Mitwirkung versprochen.

Professor \textsc{Schumacher} wird Ew. — — bei seiner Durchreise durch Hannover selbst gesagt haben, dass er nach England gereist ist, um den berühmten großen Zenitsektor in Empfang zu nehmen, der bei der englischen Gradmessung verwendet wurde und ihm für seine astronomischen Beobachtungen geliehen wird. Gleich nach seiner Rückkehr wird er am südlichen Endpunkt seiner Messungen in Lauenburg mit diesen Beobachtungen beginnen. Bei der Aussicht auf eine Fortsetzung der dänischen Gradmessung durch das Königreich Hannover wäre es zweifellos in vieler Hinsicht für beide Gradmessungen sehr wünschenswert, wenn ich \textit{diese} Beobachtungen gemeinsam mit ihm anstellte. \textit{Ohne} diese Zusammenarbeit ist es leicht denkbar, dass künftig Abweichungen oder Zweifel auftreten könnten, die sich dann nur schwer klären ließen und denen \textit{durch} diese Zusammenarbeit vorgebeugt würde. So sind ja gerade über die astronomischen Beobachtungen, die am nördlichen Endpunkt der französischen Gradmessung in Dünkirchen angestellt wurden, später Bedenken aufgekommen. Deshalb hielt man es für nötig, dass englische und französische Kommissare im vergangenen Herbst mit dem genannten Zenitsektor gemeinsam neue Beobachtungen anstellten. Und wie ich höre, soll eben dieser Zenitsektor, sobald Professor \textsc{Schumacher} ihn zurückgegeben hat, zu einer nochmaligen Wiederholung der Beobachtungen auf den Balearen dorthin verschifft werden. Nur wenn ich selbst mit diesem Instrument beobachte und diese Erfahrungen mit denen vergleiche, die ich am Meridiankreis von \textsc{Repsold} gemacht habe, und noch mehr mit denen, die ich künftig mit dem Kreis von \textsc{Reichenbach} machen werde, könnte ich beurteilen, ob eben dieser Zenitsektor für die künftigen Beobachtungen im Königreich Hannover notwendig oder besonders wünschenswert sein wird. Selbst wenn die Fortsetzung der Gradmessung nicht zustande käme, wären die Erfahrungen, die ich mit dem Zenitsektor, einem in seiner Art einzigartigen Instrument, machte, für meine künftigen Beobachtungen an den Meridianinstrumenten der hiesigen Sternwarte nicht ohne wesentlichen Nutzen. Als Beleg dafür, für wie wichtig man die Beobachtungen in Lauenburg hält, darf ich noch anführen, dass mir Doktor \textsc{Olbers} von seiner Absicht geschrieben hat, nach Lauenburg zu kommen, um das Instrument kennenzulernen und den Beobachtungen beizuwohnen.

\par
\SourceLeaf{490}%
Ich stelle es Ew. — — in aller Ergebenheit anheim, diese Gründe zu prüfen und darüber zu entscheiden. Ich füge nur noch hinzu, dass mich diese Abwesenheit hinsichtlich der zwei Vorlesungen, die ich in diesem Sommer zu halten habe, freilich etwas einschränken würde. Bei der kleinen Zahl der Zuhörer könnte ich mich jedoch mit ihnen darauf verständigen, die ausfallenden Stunden teils vorzuholen, teils nachzuholen. Um die Dauer meiner Abwesenheit möglichst zu begrenzen, würde ich mit Prof. \textsc{Schumacher} (den ich jeden Tag hier zurückerwarte) vorläufig eine mündliche Vereinbarung treffen, damit er in Lauenburg vorher alle Vorbereitungen treffen und die Beobachtungen unmittelbar nach meiner Ankunft beginnen könnten. Da das Wetter zu dieser Jahreszeit den Beobachtungen gewöhnlich nicht ungünstig ist, wäre zu erwarten, dass meine Abwesenheit etwa nicht länger dauern müsste als die Badereisen, die manche meiner Kollegen um dieselbe Zeit wohl unternehmen.

Ich nutze diese Gelegenheit, um Ew. — — noch mitzuteilen, dass die vom Mechaniker \textsc{Rumpf} gefertigte Vorrichtung zur Umlegung des \textsc{Reichenbach}schen Durchgangsfernrohrs nun in diesen Tagen montiert wird und dass dann auch mit diesem Instrument sofort die regelmäßigen Beobachtungen beginnen werden.

— — —

Göttingen, den\hspace{3em}1819.
\begin{flushright}C. F. \textsc{Gauss}.\end{flushright}

\par\bigskip
\pdfbookmark[0]{Anzeige über die Fortsetzung der dänischen Gradmessungen. 1820.}{de-anzeige-gradmessung-1820}\hypertarget{de-anzeige-gradmessung-1820}{}\zlabel{de-anzeige-gradmessung-1820}
\begin{center}\large ANZEIGE DES HOFRATS GAUSS ÜBER DIE FORTSETZUNG DER DÄNISCHEN GRADMESSUNGEN DURCH DAS KÖNIGREICH HANNOVER.\end{center}
\par
— — —

Zenitsektoren galten bisher auch für die bedeutendsten Sternwarten als unerlässlich. Heute machen die neu konstruierten Meridiankreise, namentlich die von \textsc{Reichenbach}, jene Instrumente gewissermaßen entbehrlich. Zumindest leistet nach meinen bisherigen Erfahrungen der hiesige, seit Februar dieses Jahres im Gebrauch befindliche Meridiankreis alles, was ein Zenitsektor leisten könnte, ebenso vollkommen. Es könnte daher überflüssig scheinen, bei der Gradmessung noch an einen Zenitsektor zu denken, wenn nicht die folgenden zwei wichtigen Umstände zu berücksichtigen wären.

1) Der Meridiankreis erfordert eine sehr solide Aufstellung, die nur auf einer eigentlichen Sternwarte möglich ist, und ist überhaupt als fest aufgestelltes, nicht als transportables Instrument zu betrachten. Die \textit{wichtigsten} Beobachtungen, für die bei der Gradmessung ein Zenitsektor oder der Meridiankreis verwendet werden, werden zwar die an der hiesigen Sternwarte anzustellenden sein, die insofern als südlicher Endpunkt betrachtet werden muss. Und Beobachtungen dieser Art auf unserer Seite am nördlichen Ende sind oder scheinen überflüssig, weil dafür schon die von dänischer Seite in Lauenburg angestellten Beobachtungen dienen können. Doch könnte sich im Lauf der Arbeit die Notwendigkeit ergeben, ähnliche Beobachtungen an einem Zwischenpunkt im Königreich Hannover, etwa in Celle oder Hannover, anzustellen. Wissenschaftlich interessant wäre das in jedem Fall. Es wäre nur mithilfe eines transportablen Zenitsektors möglich.

2) Da der Gebrauch, den man bei einer Gradmessung von den hier besprochenen Beobachtungen macht, ganz auf dem \textit{Vergleich} der an den verschiedenen Hauptpunkten gemachten Beobachtungen \textit{untereinander} beruht und also demnächst die Göttinger und vielleicht die Celler oder andere Beobachtungen von unserer Seite mit denen verglichen werden müssen, die von dänischer Seite in Lauenburg, Lysabbel (auf der Insel Alsen) und

\SourceLeaf{491}%
Skagen angestellt wurden, könnte es dem Vertrauen schaden, das die Ergebnisse für sich beanspruchen sollen, wenn jene Beobachtungen mit verschiedenen Instrumenten und sogar mit Instrumenten ganz verschiedener Art gewonnen worden wären. Am besten wird es daher sein, wenn die hiesigen Beobachtungen sowohl am Meridiankreis als auch am Zenitsektor angestellt werden, und zwar an \textit{demselben} Zenitsektor, mit dem an allen anderen Orten beobachtet wurde.

Der Zenitsektor, mit dem die dänischen Bestimmungen in Lauenburg, Lysabbel und Skagen sowie in Kopenhagen in den Jahren 1819 und 1820 vorgenommen wurden, ist eben derselbe, mit dem der verstorbene General \textsc{Mudge} bei der englischen Gradmessung im Jahr 1802 beobachtet hat. Mit eben diesem Instrument wurde im Jahr 1818 von englischen und französischen Gelehrten gemeinsam in Dünkirchen, dem nördlichsten Endpunkt der französischen Gradmessung, eine Reihe von Beobachtungen angestellt. Danach lieh es die englische Regierung für die dänische Gradmessung für 2 Jahre aus. All diese Umstände machen es umso wünschenswerter, dass dieses Instrument auch bei der hannoverschen Gradmessung verwendet wird. Dabei wird es besonders wichtig und lehrreich sein, es durch gleichzeitige und an einem einzigen Ort angestellte Beobachtungen mit dem hiesigen Reichenbachschen Meridiankreis zu vergleichen.

Es besteht kein Zweifel, dass dieses Instrument für die hannoversche Gradmessung mit derselben Bereitwilligkeit ausgeliehen wird wie für die dänische. — — — Ich füge noch folgende Umstände hinzu. Dieser von \textsc{Ramsdon} gefertigte Zenitsektor gehört dem Board of Ordnance und untersteht in letzter Instanz dem Herzog von \textsc{Wellington}, mittelbar aber nach dem vor Kurzem eingetretenen Tod des Generals \textsc{Mudge} dem Oberstleutnant \textsc{Colby}.

Aus der vorstehenden Darstellung geht hervor, dass sich der Zeitpunkt, zu dem die größeren, besondere Vorkehrungen erfordernden Arbeiten der Gradmessung beginnen können, im Augenblick noch nicht bestimmt angeben lässt. In jedem Fall wird im Lauf des gegenwärtigen Jahres nur ein Teil der astronomischen Beobachtungen an der hiesigen Sternwarte (mit denen ich bereits angefangen habe) und höchstens einige Vorarbeiten in der hiesigen Umgebung geleistet werden können.

Göttingen, den 11. August 1820.
\begin{flushright}C. F. \textsc{Gauss}.\end{flushright}

\par\bigskip
\pdfbookmark[0]{P. M. über die Anwesenheit des Hofrats Gauss bei einem Teil der dänischen Gradmessung.}{de-pm-gradmessung}\hypertarget{de-pm-gradmessung}{}\zlabel{de-pm-gradmessung}
\begin{center}\large P. M. ÜBER DIE ANWESENHEIT DES HOFRATS GAUSS BEI EINEM TEIL DER ARBEITEN DER DÄNISCHEN GRADMESSUNG.\end{center}
\par
Über die im königlich dänischen Gebiet angeordnete und dem dänischen Astronomen \textsc{Schumacher} übertragene Gradmessung, ihren Zweck, die Vorteile, die man für die Wissenschaften davon erwarten darf, sowie über die dabei eingesetzten Hilfsmittel hatte ich schon früher die Ehre, Ew. — — in aller Ergebenheit zu berichten. Es freut mich umso mehr, dass gerade jetzt ein anderer Astronom, Doktor \textsc{Olbers}, der im vergangenen Jahr ebenfalls Augenzeuge der Arbeiten in Lauenburg war, in der Zeitschrift Allgemeine Geographische Ephemeriden (Bd. 17, Heft 3) Ansichten über dieses Unternehmen veröffentlicht hat, die ganz mit meinen übereinstimmen. Mein eigenes Urteil über die Person des dänischen Astronomen könnte nämlich insofern vielleicht befangen erscheinen, als dieser früher (1809) seine Ausbildung an der hiesigen Universität abgeschlossen hatte.

\par\SourceLeaf{492}%
Im bevorstehenden Sommer wird er zuerst an der Nordspitze Jütlands die astronomischen Beobachtungen anstellen. Danach wird er in Lauenburg mit neuen Instrumenten die vorjährigen Messungen wiederholen und die Azimute bestimmen sowie bei Hamburg eine einige Meilen lange Grundlinie messen. Meine Anwesenheit wird nur für einen Teil der Arbeiten in Lauenburg und für die Basismessung gewünscht. Für die Arbeiten an der Nordspitze Jütlands wird sie nicht gewünscht. Die dänische Regierung scheint mir mit ihrem Wunsch nach meiner Anwesenheit bei diesen heiklen Arbeiten davon ausgegangen zu sein, dass eine gemeinsame Beratung bei dieser allein zum Wohl der Wissenschaft unternommenen Arbeit förderlich sein werde. Durch bloßen Briefwechsel ließe sich das der Natur der Sache nach nur unvollkommen oder gar nicht erreichen. Zweitens soll die ganze Gradmessung künftig in einem eigenen Werk in vollem Umfang der gelehrten Welt bekannt gemacht werden. Die Anwesenheit eines Zeugen bei einigen der wichtigsten Arbeiten wird daher dazu beitragen, die Authentizität der Gradmessung zu stärken. So lud Frankreich im Jahr 1798 zur Basismessung bei Paris alle Staaten, die sich damals mit Frankreich nicht im Krieg befanden, ein, geeignete Astronomen zu entsenden. Dänemark, die Schweiz, Holland, Spanien und andere Staaten taten dies. Diese beiden Erwägungen beziehen sich zunächst nur auf die dänischen Gradmessungen für sich genommen. Unter der Voraussetzung, dass früher oder später eine weitere Fortsetzung durch Hannover angeordnet werden könnte, scheint es aber noch besonders wichtig, dass ein Astronom von unserer Seite das Vertrauen gebührend würdigen kann, das diejenigen Arbeiten besonders verdienen, an die eine solche Fortsetzung unmittelbar anschließen müsste.

Nach diesen Überlegungen bin ich sehr gern bereit, der für mich schmeichelhaften Aufforderung zu folgen. Ich werde den dänischen Astronomen bitten, mich möglichst früh darüber zu unterrichten, wann diese Arbeiten vorgenommen werden, damit ich meine übrigen Angelegenheiten danach einrichten kann. Bei den Vorlesungen wird das wohl keine Schwierigkeiten bereiten, da die Arbeiten erst im Spätsommer beginnen werden. Es wird mir zwar leidtun, die in ihrer Art einzigartige große ringförmige Sonnenfinsternis am 7. September aller Wahrscheinlichkeit nach hier nicht mehr beobachten zu können. Ich werde mich aber damit trösten, dass sie hier doch von Prof. \textsc{Harding} beobachtet werden kann und dass sie auch in Holstein ringförmig erscheinen wird. Dort wird es leicht möglich sein, für die Beobachtung dieses bemerkenswerten Phänomens gute Hilfsmittel zu beschaffen, wenn sie auch den hiesigen nicht ganz gleichkommen. — — —

Göttingen, den 27. Februar 1820.
\begin{flushright}C. F. \textsc{Gauss}.\end{flushright}

\par\bigskip\Needspace{8\baselineskip}
\pdfbookmark[0]{P. M. über die hannoversche Gradmessung.}{de-pm-hannoversche-gradmessung}\hypertarget{de-pm-hannoversche-gradmessung}{}\zlabel{de-pm-hannoversche-gradmessung}
\begin{center}\large P. M. ÜBER DIE HANNOVERSCHE GRADMESSUNG.\end{center}
\par
— — — In meinem früheren Bericht habe ich bereits dargelegt, dass mehrere Hauptinstrumente für diese Arbeit unentbehrlich sind. Solange noch nicht einmal feststand, woher sie zu bekommen wären, konnten die eigentlichen Arbeiten natürlich noch nicht beginnen, abgesehen von einigen astronomischen Vorarbeiten an der hiesigen Sternwarte, mit denen ich schon im vergangenen Sommer angefangen habe. Inzwischen habe ich diese wichtigsten Geräte, namentlich einen größeren, möglichst vollkommenen Theodoliten und ein sogenanntes Universalinstrument, bei dem bedeutendsten heute lebenden Instrumentenmacher bestellt, bei von \textsc{Reichenbach} in München. Er hat die Bestellung angenommen und versprochen, die Instrumente Anfang Mai beziehungsweise im Juli dieses Jahres zu liefern.

\par\SourceLeaf{493}%
Inzwischen habe ich auf mehreren Wegen versucht, Nachrichten einzuholen, die in mehrfacher Hinsicht für die hannoversche Gradmessung wichtig sein werden. Diese gewinnt dadurch an Bedeutung, dass sie einerseits die ausgedehnte dänische Messung fortsetzt und andererseits noch viel weiter nach Süden fortgesetzt werden kann. Es freut mich daher, jetzt berichten zu können, dass ein beträchtlicher Teil der letztgenannten Arbeiten, die früher nur als möglich und wünschenswert dargestellt werden konnten, bereits tatsächlich ausgeführt worden ist. Die königlich preußische Regierung beabsichtigt nämlich, mehrere Hauptprovinzen der preußischen Monarchie vermessen zu lassen. Nach den heute als allein zulässig anerkannten Grundsätzen legt sie dieser Vermessung zunächst eine große Triangulation zugrunde. Sie hat bereits die Triangulation \textit{wirklich} ausführen lassen, die die preußischen Rheinprovinzen mit den älteren Provinzen verbindet und sich durch Nassau, Kurhessen, Thüringen und so weiter bis Halle erstreckt. Der königlich preußische Generalleutnant von \textsc{Müffling} hat mir diese Triangulation vollständig mitgeteilt. Nach eigener sorgfältiger Prüfung habe ich mich überzeugt, dass sie mit so großer Sorgfalt und Genauigkeit ausgeführt wurde, dass sie den Triangulationen bei den besten Gradmessungen an die Seite gestellt werden kann und einige sogar noch übertrifft. Diese Dreiecke führen zum Teil ganz nahe an den südlichen Grenzen des Königreichs Hannover vorbei. Wenn meine eigenen künftigen Messungen also gehörig daran angeschlossen werden, wozu mir Generalleutnant von \textsc{Müffling} bereits die nötigsten Auskünfte gegeben hat, wird die dänisch-hannoversche Gradmessung schon dadurch bis zur Sternwarte Seeberg bei Gotha und bis zum Inselsberg fortgesetzt sein. Nach Südwesten wird dadurch und durch die Darmstädter und französischen Messungen auch die Verbindung mit den Sternwarten von Mannheim und Paris erreicht sein.

Auch über die Messungen, die der französische Oberst \textsc{Epailly} während der französischen Besetzung in den Jahren 1803—1805 im Kurfürstentum Hannover ausführte, habe ich auf mehreren Wegen und zum Teil unmittelbar vom Dépot de la guerre mehrere wichtige, wenn auch unvollständige Nachrichten erhalten. Ein früherer Versuch, sie auf diplomatischem Weg vollständig mitgeteilt zu bekommen, war vergeblich. Ich habe noch einige Hoffnung, dass mir \textit{sämtliche} Dreiecke mitgeteilt werden. Sollte künftig einmal eine allgemeine Triangulation des ganzen Königreichs Hannover beschlossen werden, wofür die Gradmessung von Hamburg bis zur südlichen Grenze des Königreichs die solideste Grundlage liefern wird, so könnte der Besitz jener Messungen von \textsc{Epailly} unstreitig außerordentlich nützlich werden. Was mir davon mitgeteilt wurde, setzt mich zumindest in die Lage, eine solche mögliche Nutzung bei der Anordnung meiner eigenen Dreiecke im Voraus zu berücksichtigen und sie gewissermaßen vorzubereiten. — Unter den mir zugegangenen Aktenstücken über die Messung von \textsc{Epailly} befindet sich übrigens auch ein Bericht des Obersten \textsc{Epailly} selbst an General \textsc{Samson}. Dadurch habe ich freilich schon im Voraus von den großen \textit{Schwierigkeiten} der Triangulationen erfahren, die durch mancherlei örtliche Umstände besonders im Lüneburger Land entstehen. Diese Schwierigkeiten fand der französische Geodät selbst im ‘pays conquis’ fast unüberwindlich. Ich darf sie nur mit kräftiger Unterstützung der Regierung und der zuständigen Behörden zu überwinden hoffen.

Auch für mancherlei andere Erfordernisse der bevorstehenden Messungen habe ich im Lauf dieses Winters geeignete Vorkehrungen getroffen. Der erwartete große Theodolit von \textsc{Reichenbach} ist für die endgültige Messung der Winkel mit höchster Genauigkeit bestimmt. Für das Aufsuchen der Standpunkte, die Erkundung der von jedem aus sichtbaren Punkte und die vorläufigen Messungen ist aber ein anderer Theodolit erforderlich, der sich leicht transportieren, schnell aufstellen und einfach handhaben lässt. Dazu kommt, dass das Hauptinstrument größter Schonung bedarf. Zu diesem Zweck

\SourceLeaf{494}%
sind die Theodolite, wie sie der englische Instrumentenmacher \textsc{Troughton} anfertigt, am bequemsten und brauchbarsten. Prof. \textsc{Schumacher} war so freundlich, mir seinen für diesen Zweck zum Einkaufspreis abzutreten. Er hofft, bis zu dem Zeitpunkt, zu dem er selbst in diesem Jahr wieder einen braucht, einen anderen aus England zu erhalten. — Manche Winkelmessungen werden sich kaum anders als nachts mit Argandlampen und parabolischen Reflektoren anstellen lassen, die über sehr große Entfernungen sichtbar gemacht werden können. Damit es bei Bedarf daran nicht fehlt, habe ich mehrere solche Reflektoren bei einem sehr geschickten Instrumentenmacher bestellt, dem Hofmechaniker \textsc{Körner} in Jena, der auch ähnliche Arbeiten für die preußischen Messungen geliefert hat. Er hat versprochen, sie bis Ostern fertigzustellen. Mehrere andere im Voraus besprochene Apparate lasse ich hier unerwähnt.

Nach all diesen Vorkehrungen glaube ich nun, die Arbeiten im kommenden Frühjahr beginnen zu können. Wenn die Instrumentenmacher alle ihre Versprechen gehörig einhalten, kann das Werk dann weiterhin rasch voranschreiten. In jedem Fall werden aber die vielfältigen Vorarbeiten, die Bereisung der Gegenden, das Aussuchen der Stationen, der Bau von Signaltürmen, die vorläufigen Messungen und dergleichen — (den zuvor erwähnten Theodoliten von \textsc{Troughton} habe ich bereits) — zunächst mehrere Monate ausfüllen. Und selbst wenn der ungünstige Fall einträte, dass der erwartete größere Theodolit von \textsc{Reichenbach} auch dann noch nicht geliefert wäre, wenn die Vorarbeiten so weit fortgeschritten sind, dass die Messungen selbst beginnen können, müsste die Arbeit nicht zum Stillstand kommen. Nötigenfalls könnte ich mit den Winkelmessungen anfangen, für die die übrigen Hilfsmittel der Sternwarte ausreichen. Ja selbst im schlimmsten Fall, der hoffentlich nicht eintritt, dass die Lieferung des Theodoliten sich noch länger verzögert, würde ich nur die Reihenfolge der Arbeiten ändern. Ich würde den Rest des Sommers für die astronomischen Arbeiten mit dem Zenitsektor hier in Göttingen verwenden, die sonst, wenn der ganze Sommer der Triangulation gewidmet werden kann, einer späteren Zeit vorbehalten bleiben.

Göttingen, den 20. März 1821.
\begin{flushright}C. F. \textsc{Gauss}.\end{flushright}

\par\bigskip\Needspace{13\baselineskip}
\pdfbookmark[0]{Druckfehler.}{de-druckfehler}\hypertarget{de-druckfehler}{}\zlabel{de-druckfehler}
\begin{center}\large DRUCKFEHLER.\end{center}
\par\noindent Auf Seite 296 statt
\begin{center}
\begin{tabular}{c|c|c|c}
\(Q+q\)&\(P+p\)&\(\log m\)&\(k\)\\
&&\(+\)&\\
\(52^{\circ}\ 30^{\prime}\)&\(52^{\circ}\ 32^{\prime}\ 1^{\prime\prime}78428\)&&\(0^{\prime\prime}006\)
\end{tabular}
\end{center}
\noindent lies
\begin{center}
\begin{tabular}{c|c|c|c}
\(Q+q\)&\(P+p\)&\(\log m\)&\(k\)\\
&&\(-\)&\\
\(52^{\circ}\ 30^{\prime}\)&\(52^{\circ}\ 32^{\prime}\ 1^{\prime\prime}78428\)&&\(0^{\prime\prime}006\)
\end{tabular}
\end{center}

\clearpage
\SourceLeaf{495}%
\fancyhead[L]{\small INHALT.}
\pdfbookmark[0]{Inhalt.}{de-inhalt}\hypertarget{de-inhalt}{}\zlabel{de-inhalt}
\begin{center}\Large INHALT.\par\bigskip GAUSS WERKE BAND IV.\par\medskip\large WAHRSCHEINLICHKEITSRECHNUNG UND GEOMETRIE.\end{center}
\begingroup\fontsize{10.5}{13}\selectfont\interlinepenalty=10000
\par\medskip\Needspace{5\baselineskip}
\begin{center}WAHRSCHEINLICHKEITSRECHNUNG.\end{center}
\par\medskip\Needspace{5\baselineskip}
\noindent\textit{Abhandlungen.}\par
\par\noindent\hangindent=1em Theorie der Kombination von Beobachtungen, die den kleinsten Fehlern ausgesetzt ist. Erster Teil \hfill\penalty0\hbox{}\nobreak\hfill\mbox{1821 Febr. 15 Seite 1}\par
\par\noindent\hangindent=1em Zweiter Teil . . . . . . . . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1823 Febr. 2 — 27}\par
\par\noindent\hangindent=1em Ergänzung zur Theorie der Kombination von Beobachtungen, die den kleinsten Fehlern ausgesetzt ist . . . . . . . . . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1826 Sept. 16 — 55}\par
\par\medskip\Needspace{5\baselineskip}
\noindent\textit{Anzeigen eigener Abhandlungen.}\par
\par\noindent\hangindent=1em Theorie der Kombination von Beobachtungen, die den kleinsten Fehlern ausgesetzt ist. Erster Teil \hfill\penalty0\hbox{}\nobreak\hfill\mbox{1821 Febr. 26 — 95}\par
\par\noindent\hangindent=1em Zweiter Teil . . . . . . . . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1823 Febr. 24 — 100}\par
\par\noindent\hangindent=1em Ergänzung zur Theorie der Kombination von Beobachtungen usw. . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1826 Sept. 25 — 104}\par
\par\medskip\Needspace{5\baselineskip}
\noindent\textit{Aufsatz.}\par
\par\noindent\hangindent=1em Bestimmung der Genauigkeit der Beobachtungen . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1816 März . . — 109}\par
\par\medskip\Needspace{5\baselineskip}
\noindent\textit{Nachlass.}\par
\par\noindent\hangindent=1em Anwendung der Wahrscheinlichkeitsrechnung auf die Bestimmung der Bilanz für Witwenkassen . . . . . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1845 Jan. 9 — 119}\par
\par\noindent\hangindent=1em Tafeln zur Bestimmung von Leibrenten . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{— 174}\par
\par\noindent\hangindent=1em Einrichtung und Gebrauch dieser Tafeln . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{— 184}\par
\par\medskip\Needspace{5\baselineskip}
\begin{center}GEOMETRIE.\end{center}
\par\medskip\Needspace{5\baselineskip}
\noindent\textit{Abhandlungen.}\par
\par\noindent\hangindent=1em Allgemeine Lösung der Aufgabe, die Teile einer gegebenen Fläche auf einer anderen gegebenen Fläche so abzubilden, dass die Abbildung dem Abgebildeten in den kleinsten Teilen ähnlich wird . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1822 Dez. . . — 189}\par
\par\noindent\hangindent=1em Allgemeine Untersuchungen über gekrümmte Flächen . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1827 Okt. 8 — 217}\par
\par\noindent\hangindent=1em Untersuchungen über Themen der höheren Geodäsie. Erste Abhandlung \hfill\penalty0\hbox{}\nobreak\hfill\mbox{1843 Okt. 23 — 259}\par
\par\noindent\hangindent=1em Zweite Abhandlung . . . . . . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1846 Sept. 1 — 301}\par
\endgroup

\par\SourceLeaf{496}%
\begingroup\fontsize{10.5}{13}\selectfont\interlinepenalty=10000
\par\medskip\Needspace{5\baselineskip}
\noindent\textit{Anzeigen eigener Abhandlungen.}\par
\par\noindent\hangindent=1em Allgemeine Untersuchungen über gekrümmte Flächen . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1827 Nov. 5 Seite 341}\par
\par\noindent\hangindent=1em Untersuchungen über Themen der höheren Geodäsie. Erste Abhandlung \hfill\penalty0\hbox{}\nobreak\hfill\mbox{1843 Nov. 6 — 347}\par
\par\noindent\hangindent=1em Zweite Abhandlung . . . . . . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1846 Sept. 28 — 352}\par
\par\medskip\Needspace{5\baselineskip}
\noindent\textit{Anzeigen fremder Schriften.}\par
\par\noindent\hangindent=1em \textsc{Mollweide}. De methodo ab Archimede adhibita ad rationem, in qua inter se sunt latus trianguli et radius circuli circumscripti, numeris veritati proxime exprimendam . . . . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1808 Januar 9 — 357}\par
\par\noindent\hangindent=1em \textsc{Monge}. Géométrie descriptive . . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1813 Juli 31 — 359}\par
\par\noindent\hangindent=1em J. \textsc{Herschel}. Über eine bemerkenswerte Anwendung des \textsc{Cotes}schen Lehrsatzes \hfill\penalty0\hbox{}\nobreak\hfill\mbox{1814 Febr. 14 — 361}\par
\par\noindent\hangindent=1em \textsc{Mollweide}. Über eine dunkle Stelle in \textsc{Platon}s Menon . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1814 Mai 2 — 361}\par
\par\noindent\hangindent=1em \textsc{Kries}. Lehrbuch der mathematischen Geografie . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1814 Juni 13 — 363}\par
\par\noindent\hangindent=1em \textsc{Schwab}. Commentatio in primum elementorum \textsc{Euclidis} librum, qua veritatem geometriae principiis ontologicis niti evincitur, omnesque propositiones, axiomatum geometricorum loco habitae, demonstrantur . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1816 April 20 — 364}\par
\par\noindent\hangindent=1em \textsc{Metternich}. Vollständige Theorie der parallelen Linien . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1816 April 20 — 364}\par
\par\noindent\hangindent=1em \textsc{Müller}. Theorie der Parallelen . . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1822 Okt. 28 — 368}\par
\par\noindent\hangindent=1em Opérations géodésique et astronomiques pour la mesure d’un arc du parallèle moyen, exécutées en Piemont et Savoie en 1821, 1822, 1823 . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1830 Febr. 27 — 370}\par
\par\noindent\hangindent=1em Mémorial du dépôt général de la guerre, imprimé par ordre du ministre. Paris 1826 . . . 1829 . . . . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1830 April 29 — 381}\par
\par\medskip\Needspace{5\baselineskip}
\noindent\textit{Verschiedene Aufsätze.}\par
\par\noindent\hangindent=1em Bestimmung der größten Ellipse, die die vier Seiten eines gegebenen Vierecks berührt . . . . . . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1810 August — 385}\par
\par\noindent\hangindent=1em Die bemerkenswerten Punkte eines Dreiecks . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1810 — 393}\par
\par\noindent\hangindent=1em Das Viereck im Kreis . . . . . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1810 — 397}\par
\par\noindent\hangindent=1em Ein Kreis, der drei gegebene Kreise berührt . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1810 — 399}\par
\par\noindent\hangindent=1em Grundformeln der sphärischen Trigonometrie . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1810 — 401}\par
\par\noindent\hangindent=1em Das vollständige Fünfeck und seine Dreiecke . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1823 Nov. — 406}\par
\par\noindent\hangindent=1em Geometrische Aufgabe aus der Schifffahrtskunde . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1850 — 407}\par
\par\medskip\Needspace{5\baselineskip}
\noindent\textit{Gradmessung und Landesvermessung.}\par
\par\noindent\hangindent=1em Allgemeines Koordinatenverzeichnis . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1844 Dez. 13 — 413}\par
\par\noindent\hangindent=1em \textsc{Schering}. Bemerkungen . . . . . . . . . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{— 446}\par
\par\noindent\hangindent=1em Abrisse der an den verschiedenen Stationen der Gradmessung 1821, 1822, 1823 und ihrer Fortsetzung bis Jever 1824, 1825 festgesetzten Richtungen . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{— 449}\par
\par\noindent\hangindent=1em Abrisse der Messungen im Eichsfeld 1828 . . . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{— 465}\par
\par\noindent\hangindent=1em Abrisse der Messungen in Westfalen 1829 . . . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{— 466}\par
\par\noindent\hangindent=1em Abrisse der Messungen in Ostfriesland 1830. 1881 . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{— 467}\par
\par\noindent\hangindent=1em Abrisse der Messungen im Lüneburger Land 1831. 1832 . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{— 470}\par
\par\noindent\hangindent=1em Abrisse der Messungen im Harz 1833 . . . . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{— 472}\par
\par\noindent\hangindent=1em Abrisse der Messungen an der Mittelweser 1833 . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{— 483}\par
\par\noindent\hangindent=1em Abrisse der Messungen an der Oberweser 1836 . . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{— 473}\par
\par\noindent\hangindent=1em Abrisse der Messungen in der Allergegend 1838 . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{— 475}\par
\par\noindent\hangindent=1em Abrisse der Messungen in Ostfriesland 1841 . . . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{— 476}\par
\endgroup

\par\SourceLeaf{497}%
\begingroup\fontsize{10.5}{13}\selectfont\interlinepenalty=10000
\par\noindent\hangindent=1em Abrisse der Messungen im Bremer Land 1839. 1843. 1844 . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{Seite 478}\par
\par\noindent\hangindent=1em Abrisse aus der Zusammenführung der Messungen von 1843. 1844 . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{— 480}\par
\par\noindent\hangindent=1em Bericht über die Ergebnisse der trigonometrischen Messungen . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1848 März 15 — 481}\par
\par\noindent\hangindent=1em Entwurf zur Gradmessung . . . . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1819 Mai 30 — 484}\par
\par\noindent\hangindent=1em Über die Fortsetzung der dänischen Gradmessung durch Hannover . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1820 Aug. 11 — 485}\par
\par\noindent\hangindent=1em Über \textsc{Gauss}’ Anwesenheit bei einem Teil der Arbeiten der dänischen Gradmessung . . . . . . . . . . . . . . . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1820 Febr. 27 — 486}\par
\par\noindent\hangindent=1em Promemoria über die hannoversche Gradmessung . . . . . . .\hfill\penalty0\hbox{}\nobreak\hfill\mbox{1821 März 20 — 487}\par
\endgroup
\par\bigskip\Needspace{7\baselineskip}\begin{center}GÖTTINGEN,\par\medskip GEDRUCKT IN DER DIETERICHSCHEN UNIVERSITÄTSDRUCKEREI\par\medskip\textsc{W. Fr. Kaestner.}\end{center}

\clearpage
\endgroup
\clearpage
\pagenumbering{arabic}
\markboth{}{}
\renewcommand{\EdPrefix}{notes-}
\pdfbookmark[-1]{Part IV. Editorial notes on the sources}{notes-edition}
\hypertarget{part-notes}{}\zlabel{part-notes}
\thispagestyle{empty}\vspace*{3cm}\begin{center}{\LARGE Part IV\par}\medskip{\Large Editorial notes on the sources\par}\end{center}\bigskip
\noindent The English and the modern German edition attach notes to individual pieces: where a piece first appeared, which printing the translation follows, and how unclear readings were settled. They are AI-written, like the translations, and stand here together, first the notes of the English edition, then those of the modern German edition, each in the order of the volume.\par
\clearpage
\begingroup
\providecommand{\GaussBetaFont}{}
\GaussNewcommand{\varbeta}{\mathord{\text{\GaussGlyph{03D0}{GaussBetaSymbol.pdf}}}}
\setlength{\parindent}{1.2em}\setlength{\parskip}{0pt plus .3pt}
\setlength{\emergencystretch}{1.4em}
\pagestyle{fancy}\fancyhf{}
\fancyhead[L]{\small COMBINATION OF OBSERVATIONS}
\fancyfoot[C]{\thepage}\GaussNewcommand{\headrulewidth}{.25pt}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{native-#1}{}\label{native-#1}}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{theoria-prior-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\GaussNewcommand{\thefootnote}{*)}
\GaussNewcommand{\HistoricalNote}[1]{\footnote{\csname HistoricalNoteText#1\endcsname}}
\widowpenalty=10000\clubpenalty=10000\displaywidowpenalty=10000
\raggedbottom
\GaussNewcommand{\BareRoot}[2][]{\mathord{{}^{#1}\!\surd}#2}
\ifdefined\ReaderWideBox\else\newsavebox{\ReaderWideBox}\fi
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}}

\selectlanguage{english}
\fancyhead[L]{\small Editorial notes on the sources}
\par\medskip\begin{small}\noindent\textbf{Source note.} The notice of 5 November 1827, first published in \textit{Göttingische gelehrte Anzeigen}, no.~177, pp.~1761--1768, is translated from \textit{Werke}, Band~IV (1873), pp.~341--347. James Caddall Morehead and Adam Miller Hiltebeitel's 1902 English translation (pp.~45--49) was consulted in the \href{https://www.gutenberg.org/ebooks/36856}{Project Gutenberg 36856 TeX edition} of 25 July 2011, produced by Andrew D. Hwang with special thanks to Brenda Lewis. The German source governs the wording and notation.\par\end{small}

\par\medskip\begin{small}\noindent\textbf{Source note.} The notice of 6 November 1843 in \textit{Göttingische gelehrte Anzeigen} is translated from \textit{Werke}, Band~IV (1873), pp.~347--352. It reports on the \hyperlink{geodaesie1.0}{first higher-geodesy memoir}.\par\end{small}

\par\medskip\begin{small}\noindent\textbf{Source note.} The notice of 28 September 1846 in \textit{Nachrichten von der K. Gesellschaft der Wissenschaften zu Göttingen} is translated from \textit{Werke}, Band~IV (1873), pp.~352--356. It reports on the \hyperlink{geodaesie2.0}{second higher-geodesy memoir}.\par\end{small}

\par\medskip\begin{small}\noindent\textbf{Source note.} The notice of 9 January 1808 in \textit{Göttingische gelehrte Anzeigen} is translated from \textit{Werke}, Band~IV (1873), pp.~357--359. Related historical discussions appear in \href{https://tonywilliams1990.github.io/great_works/Archimedes/The_Works_of_Archimedes.pdf}{Thomas Little Heath, \textit{The Works of Archimedes} (1897)}, PDF p.~45, and \href{https://www.e-rara.ch/download/pdf/5691450.pdf}{Moritz Cantor, \textit{Vorlesungen über Geschichte der Mathematik}}, chap.~XV, p.~272 and note.\par\end{small}

\par\medskip\begin{small}\noindent\textbf{Source note.} The notice of 31 July 1813 in \textit{Göttingische gelehrte Anzeigen}, pp.~1206--1208, is translated from \textit{Werke}, Band~IV (1873), pp.~359--360. The notice reviews the \href{https://www.e-rara.ch/zut/content/titleinfo/16072281}{1811 edition of Monge’s \textit{Géométrie descriptive}}, with Hachette’s supplement. \href{https://mariuskempe.github.io/Writing/Gauss.pdf}{Marius Kempe’s English translation} was consulted for comparison.\par\end{small}

\par\medskip\begin{small}\noindent\textbf{Source note.} The notice of 14 February 1814 in \textit{Göttingische gelehrte Anzeigen} is translated from \textit{Werke}, Band~IV (1873), p.~361. It reviews \href{https://doi.org/10.1098/rstl.1813.0005}{J.~F.~W. Herschel's paper on Cotes's theorem}, communicated by William Herschel, \textit{Philosophical Transactions of the Royal Society of London}, vol.~103 (1813), pp.~8--26.\par\end{small}

\par\medskip\begin{small}\noindent\textbf{Source note.} The notice of 2 May 1814 in \textit{Göttingische gelehrte Anzeigen} is translated from \textit{Werke}, Band~IV (1873), pp.~361--362. It reviews \href{https://www.e-rara.ch/zut/content/titleinfo/15849974}{Karl Brandan Mollweide's \textit{Commentationes mathematico-philologicae tres}} (Leipzig, 1813). The copy at ETH-Bibliothek Zürich, Rar~21664, contains the right-triangle theorem on p.~46 and the discussion of Columella's approximation on p.~71.\par\end{small}

\par\medskip\begin{small}\noindent\textbf{Source note.} The notice of 13 June 1814 in \textit{Göttingische gelehrte Anzeigen} is translated from \textit{Werke}, Band~IV (1873), pp.~363--364. It reviews \href{https://archive.org/details/10080856bsb}{Friedrich Christian Kries's \textit{Lehrbuch der mathematischen Geographie}} (Leipzig, G.~J. Göschen, 1814). The digitized copy is from the Bayerische Staatsbibliothek, Math.a.~134~m.\par\end{small}

\par\medskip\begin{small}\noindent\textbf{Source note.} The notice of 20 April 1816 is translated from \textit{Werke}, Band~IV (1873), pp.~364--368. The title page and p.~24 of \href{https://gdz.sub.uni-goettingen.de/id/PPN603351808}{Johann Christoph Schwab's \textit{Commentatio} (Stuttgart, 1814)} were consulted in the SUB Göttingen copy, 8 MATH III, 65. The Latin quotations follow Gauss's review. Matthias Metternich's work is cited in its Mainz 1815 edition. Francesco Valentini's \href{https://doi.org/10.3931/e-rara-91963}{German--Italian dictionary} records the mathematical sense of \textit{angebliche Größe}, rendered here as \textit{assignable magnitude}.\par\end{small}

\par\medskip\begin{small}\noindent\textbf{Source note.} The notice of 28 October 1822 is translated from \href{https://gdz.sub.uni-goettingen.de/id/PPN236005081}{\textit{Werke}, Band~IV (1873), pp.~368--370}. It reviews Carl Reinhard Müller's \textit{Theorie der Parallelen} (Marburg, 1822). The phrase \textit{abweichende Progression} is rendered as \textit{decreasing progression} in light of the other cases in Gauss's list.\par\end{small}

\par\medskip\begin{small}\noindent\textbf{Source note.} The notice of 27 February 1830 is translated from \href{https://gdz.sub.uni-goettingen.de/id/PPN236005081}{\textit{Werke}, Band~IV (1873), pp.~370--381}. The reviewed \textit{Opérations géodésiques et astronomiques} appeared in Milan in 1825 and 1827. The \href{https://doi.org/10.3931/e-rara-139800}{ETH-Bibliothek Zürich copy, Rar 56271}, comprises two text volumes and a separate volume of plates.\par\end{small}

\par\medskip\begin{small}\noindent\textbf{Source note.} The notice of 29 April 1830 is translated from \href{https://gdz.sub.uni-goettingen.de/id/PPN236005081}{\textit{Werke}, Band~IV (1873), pp.~381--384}. Gauss reviews volumes I, III, IV and V of the \textit{Mémorial du dépôt général de la guerre}. The \href{https://catalogue.bnf.fr/ark:/12148/cb422589596}{Bibliothèque nationale de France catalogue} records the series and its relationship to the earlier \textit{Mémorial topographique et militaire}.\par\end{small}

\par\medskip\begin{small}\noindent\textbf{Source note.} Gauss's paper appeared in v.\ Zach's \textit{Monatliche Correspondenz für Erd- und Himmelskunde}, August 1810. This translation follows the reprint in \href{https://gdz.sub.uni-goettingen.de/id/PPN236005081}{\textit{Werke}, Band~IV (1873), pp.~385--392}.\par\end{small}

\par\medskip\begin{small}\noindent\textbf{Source note.} This translation follows the text in \href{https://gdz.sub.uni-goettingen.de/id/PPN236005081}{\textit{Werke}, Band~IV (1873), pp.~393--405}, including the three handwritten remarks. The published additions appear in the second volume of Heinrich Christian Schumacher's German translation of Lazare Carnot's \href{https://doi.org/10.3931/e-rara-56170}{\textit{Geometrie der Stellung}} (Altona, 1810).\par\end{small}

\par\medskip\begin{small}\noindent\textbf{Source note.} This translation follows \href{https://gdz.sub.uni-goettingen.de/id/PPN236005081}{\textit{Werke}, Volume~IV (1873), pp.~406--407}. Heinrich Christian Schumacher introduces and records Gauss’s solution in \href{https://www.digitale-sammlungen.de/de/view/bsb10049427?page=204}{\textit{Astronomische Nachrichten}, no.~42 (November~1823), cols.~343--344}. The problem is by August Ferdinand Möbius (1823, p.~61, \href{https://www.e-rara.ch/download/pdf/5633522.pdf}{reprinted in \textit{Gesammelte Werke}, Volume~I, p.~394}).\par\end{small}

\par\medskip\begin{small}\noindent\textbf{Source note.} The English translation follows \href{https://gdz.sub.uni-goettingen.de/id/PPN236005081}{Gauss’s \textit{Werke}, Volume~IV (1873), pp.~407--412}, which cites Carl Rümker’s \textit{Handbuch der Schiffahrtskunde} (1850), p.~76. The solution also appears in \href{https://www.e-rara.ch/download/pdf/14097000.pdf}{Rümker’s 1844 edition, pp.~81--84}. H.~G. Dworschak’s separate English translation appeared in \href{https://cms.math.ca/wp-content/uploads/crux-pdfs/Crux_v3n09_Nov.pdf#page=14}{\textit{Eureka} 3(9), November~1977, pp.~253--257}, under Problem~233, proposed by Viktors Linis.\par\end{small}

\par\medskip\begin{small}\noindent\textbf{Source note.} The English translation of the register dated 13 December 1844 follows \href{https://gdz.sub.uni-goettingen.de/id/PPN236005081}{Gauss’s \textit{Werke}, Volume~IV (1873), pp.~413--445}.\par\end{small}

\par\medskip\begin{small}\noindent\textbf{Source note.} These remarks by Ernst Schering follow \href{https://gdz.sub.uni-goettingen.de/download/pdf/PPN236005081/LOG_0046.pdf}{\textit{Werke}, Volume~IV (1873), pp.~446--448}. Heinrich Christian Schumacher describes the baseline apparatus in his \href{https://doi.org/10.3931/e-rara-111723}{1821 letter to Wilhelm Olbers}.\par\end{small}

\clearpage
\endgroup
\begingroup
\providecommand{\GaussBetaFont}{}
\GaussNewcommand{\varbeta}{\mathord{\text{\GaussGlyph{03D0}{GaussBetaSymbol.pdf}}}}
\setlength{\parindent}{1.2em}\setlength{\parskip}{0pt plus .3pt}
\setlength{\emergencystretch}{1.4em}
\pagestyle{fancy}\fancyhf{}
\fancyhead[L]{\small KOMBINATION VON BEOBACHTUNGEN}
\fancyfoot[C]{\thepage}\GaussNewcommand{\headrulewidth}{.25pt}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{native-#1}{}\label{native-#1}}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{theoria-prior-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\GaussNewcommand{\thefootnote}{*)}
\GaussNewcommand{\HistoricalNote}[1]{\footnote{\csname HistoricalNoteText#1\endcsname}}
\widowpenalty=10000\clubpenalty=10000\displaywidowpenalty=10000
\raggedbottom
\GaussNewcommand{\BareRoot}[2][]{\mathord{{}^{#1}\!\surd}#2}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}}

\selectlanguage{ngerman}
\fancyhead[L]{\small Anmerkungen zu den Quellen}
\par\medskip\begin{small}\noindent\textbf{Quellenhinweis.} Die Anzeige vom 5.~November 1827 erschien in den \textit{Göttingischen gelehrten Anzeigen}, Stück~177, S.~1761--1768. Der deutsche Text in \textit{Werke}, Band~IV (1873), S.~341--347, ist die Grundlage der Übertragung in modernes Deutsch. Zum Vergleich diente die englische Übersetzung von James Caddall Morehead und Adam Miller Hiltebeitel (1902), S.~45--49, in der \href{https://www.gutenberg.org/ebooks/36856}{TeX-Ausgabe des Project Gutenberg 36856} vom 25.~Juli 2011, erstellt von Andrew D. Hwang mit besonderem Dank an Brenda Lewis.\par\end{small}

\par\medskip\begin{small}\noindent\textbf{Quellenhinweis.} Die Anzeige vom 6.~November 1843 in den \textit{Göttingischen gelehrten Anzeigen} ist nach \textit{Werke}, Band~IV (1873), S.~347--352, in modernes Deutsch übertragen. Sie berichtet über die \hyperlink{geodaesie1.0}{erste Abhandlung zur höheren Geodäsie}.\par\end{small}

\par\medskip\begin{small}\noindent\textbf{Quellenhinweis.} Die Anzeige vom 28.~September 1846 in den \textit{Nachrichten von der K. Gesellschaft der Wissenschaften zu Göttingen} ist nach \textit{Werke}, Band~IV (1873), S.~352--356, in modernes Deutsch übertragen. Sie berichtet über die \hyperlink{geodaesie2.0}{zweite Abhandlung zur höheren Geodäsie}.\par\end{small}

\par\medskip\begin{small}\noindent\textbf{Quellenhinweis.} Die Anzeige vom 9.~Januar 1808 in den \textit{Göttingischen gelehrten Anzeigen} ist nach \textit{Werke}, Band~IV (1873), S.~357--359, in modernes Deutsch übertragen. Verwandte historische Erörterungen finden sich in \href{https://tonywilliams1990.github.io/great_works/Archimedes/The_Works_of_Archimedes.pdf}{Thomas Little Heath, \textit{The Works of Archimedes} (1897)}, PDF-S.~45, und \href{https://www.e-rara.ch/download/pdf/5691450.pdf}{Moritz Cantor, \textit{Vorlesungen über Geschichte der Mathematik}}, Kap.~XV, S.~272 mit Anmerkung.\par\end{small}

\par\medskip\begin{small}\noindent\textbf{Quellenhinweis.} Die Anzeige vom 31.~Juli 1813 in den \textit{Göttingischen gelehrten Anzeigen}, S.~1206--1208, ist nach \textit{Werke}, Band~IV (1873), S.~359--360, in modernes Deutsch übertragen. Besprochen wird die \href{https://www.e-rara.ch/zut/content/titleinfo/16072281}{Ausgabe von Monges \textit{Géométrie descriptive} von 1811} mit Hachettes Ergänzung. Zum Vergleich wurde \href{https://mariuskempe.github.io/Writing/Gauss.pdf}{Marius Kempes englische Übersetzung} herangezogen.\par\end{small}

\par\medskip\begin{small}\noindent\textbf{Quellenhinweis.} Die Anzeige vom 14.~Februar 1814 in den \textit{Göttingischen gelehrten Anzeigen} ist nach \textit{Werke}, Band~IV (1873), S.~361, in modernes Deutsch übertragen. Besprochen wird \href{https://doi.org/10.1098/rstl.1813.0005}{J.~F.~W. Herschels Abhandlung zum Satz von Cotes}, vorgelegt von William Herschel, \textit{Philosophical Transactions of the Royal Society of London}, Bd.~103 (1813), S.~8--26.\par\end{small}

\par\medskip\begin{small}\noindent\textbf{Quellenhinweis.} Die Anzeige vom 2.~Mai 1814 in den \textit{Göttingischen gelehrten Anzeigen} ist nach \textit{Werke}, Band~IV (1873), S.~361--362, in modernes Deutsch übertragen. Besprochen werden \href{https://www.e-rara.ch/zut/content/titleinfo/15849974}{Karl Brandan Mollweides \textit{Commentationes mathematico-philologicae tres}} (Leipzig 1813). Das Exemplar der ETH-Bibliothek Zürich, Rar~21664, enthält auf S.~46 den Satz über das rechtwinklige Dreieck und auf S.~71 die Erörterung der Näherung von Columella.\par\end{small}

\par\medskip\begin{small}\noindent\textbf{Quellenhinweis.} Die Anzeige vom 13.~Juni 1814 in den \textit{Göttingischen gelehrten Anzeigen} ist nach \textit{Werke}, Band~IV (1873), S.~363--364, in modernes Deutsch übertragen. Besprochen wird \href{https://archive.org/details/10080856bsb}{Friedrich Christian Kries' \textit{Lehrbuch der mathematischen Geographie}} (Leipzig, G.~J. Göschen, 1814). Das digitalisierte Exemplar stammt aus der Bayerischen Staatsbibliothek, Math.a.~134~m.\par\end{small}

\par\medskip\begin{small}\noindent\textbf{Quellenhinweis.} Die Anzeige vom 20.~April 1816 ist nach \textit{Werke}, Band~IV (1873), S.~364--368, in modernes Deutsch übertragen. Das Titelblatt und S.~24 von \href{https://gdz.sub.uni-goettingen.de/id/PPN603351808}{Johann Christoph Schwabs \textit{Commentatio} (Stuttgart 1814)} wurden im Exemplar der SUB Göttingen, 8 MATH III, 65, eingesehen. Die lateinischen Zitate folgen der Anzeige von Gauss. Matthias Metternichs Werk wird nach der Mainzer Ausgabe von 1815 zitiert. Francesco Valentinis \href{https://doi.org/10.3931/e-rara-91963}{deutsch-italienisches Wörterbuch} belegt die mathematische Bedeutung von \textit{angebliche Größe}, hier als \textit{angebbare Größe} wiedergegeben.\par\end{small}

\par\medskip\begin{small}\noindent\textbf{Quellenhinweis.} Die Anzeige vom 28.~Oktober 1822 ist nach \href{https://gdz.sub.uni-goettingen.de/id/PPN236005081}{\textit{Werke}, Band~IV (1873), S.~368--370}, in modernes Deutsch übertragen. Sie bespricht Carl Reinhard Müllers \textit{Theorie der Parallelen} (Marburg 1822). Der Ausdruck \textit{abweichende Progression} ist im Zusammenhang mit den übrigen Fällen in Gauß' Aufzählung als \textit{abnehmende Progression} wiedergegeben.\par\end{small}

\par\medskip\begin{small}\noindent\textbf{Quellenhinweis.} Die Anzeige vom 27.~Februar 1830 ist nach \href{https://gdz.sub.uni-goettingen.de/id/PPN236005081}{\textit{Werke}, Band~IV (1873), S.~370--381}, in modernes Deutsch übertragen. Die besprochenen \textit{Opérations géodésiques et astronomiques} erschienen 1825 und 1827 in Mailand. Das \href{https://doi.org/10.3931/e-rara-139800}{Exemplar der ETH-Bibliothek Zürich, Rar 56271}, umfasst zwei Textbände und einen gesonderten Tafelband.\par\end{small}

\par\medskip\begin{small}\noindent\textbf{Quellenhinweis.} Die Anzeige vom 29.~April 1830 ist nach \href{https://gdz.sub.uni-goettingen.de/id/PPN236005081}{\textit{Werke}, Band~IV (1873), S.~381--384}, in modernes Deutsch übertragen. Gauss bespricht die Bände I, III, IV und V des \textit{Mémorial du dépôt général de la guerre}. Der \href{https://catalogue.bnf.fr/ark:/12148/cb422589596}{Katalog der Bibliothèque nationale de France} verzeichnet die Reihe und ihren Zusammenhang mit dem früheren \textit{Mémorial topographique et militaire}.\par\end{small}

\par\medskip\begin{small}\noindent\textbf{Quellenhinweis.} Gauß' Aufsatz erschien in v.\ Zachs \textit{Monatliche Correspondenz für Erd- und Himmelskunde}, August 1810. Die Übertragung in modernes Deutsch folgt dem Abdruck in \href{https://gdz.sub.uni-goettingen.de/id/PPN236005081}{\textit{Werke}, Band~IV (1873), S.~385--392}.\par\end{small}

\par\medskip\begin{small}\noindent\textbf{Quellenhinweis.} Die Übertragung in modernes Deutsch folgt dem Text in \href{https://gdz.sub.uni-goettingen.de/id/PPN236005081}{\textit{Werke}, Band~IV (1873), S.~393--405}, einschließlich der drei handschriftlichen Bemerkungen. Die gedruckten Zusätze erschienen im zweiten Band von Heinrich Christian Schumachers deutscher Übersetzung der \href{https://doi.org/10.3931/e-rara-56170}{\textit{Geometrie der Stellung}} von Lazare Carnot (Altona, 1810).\par\end{small}

\par\medskip\begin{small}\noindent\textbf{Quellenhinweis.} Die Übertragung in modernes Deutsch folgt den \href{https://gdz.sub.uni-goettingen.de/id/PPN236005081}{\textit{Werken}, Band~IV (1873), S.~406--407}. Heinrich Christian Schumacher leitet Gauß’ Lösung ein und gibt sie in den \href{https://www.digitale-sammlungen.de/de/view/bsb10049427?page=204}{\textit{Astronomischen Nachrichten}, Nr.~42 (November~1823), Sp.~343--344}, wieder. Die Aufgabe stammt von August Ferdinand Möbius (1823, S.~61, \href{https://www.e-rara.ch/download/pdf/5633522.pdf}{wiederabgedruckt in den \textit{Gesammelten Werken}, Band~I, S.~394}).\par\end{small}

\par\medskip\begin{small}\noindent\textbf{Quellenhinweis.} Die Übertragung in modernes Deutsch folgt \href{https://gdz.sub.uni-goettingen.de/id/PPN236005081}{Gauß’ \textit{Werken}, Band~IV (1873), S.~407--412}, die Carl Rümkers \textit{Handbuch der Schiffahrtskunde} (1850), S.~76, anführen. Die Lösung steht auch in \href{https://www.e-rara.ch/download/pdf/14097000.pdf}{Rümkers Ausgabe von 1844, S.~81--84}. Die eigenständige englische Übersetzung von H.~G. Dworschak erschien in \href{https://cms.math.ca/wp-content/uploads/crux-pdfs/Crux_v3n09_Nov.pdf#page=14}{\textit{Eureka} 3(9), November~1977, S.~253--257}, zur Aufgabe~233 von Viktors Linis.\par\end{small}

\par\medskip\begin{small}\noindent\textbf{Quellenhinweis.} Das Verzeichnis vom 13. Dezember 1844 ist nach \href{https://gdz.sub.uni-goettingen.de/id/PPN236005081}{Gauß’ \textit{Werken}, Band~IV (1873), S.~413--445}, in modernem Deutsch wiedergegeben.\par\end{small}

\par\medskip\begin{small}\noindent\textbf{Quellenhinweis.} Diese Bemerkungen von Ernst Schering sind nach den \href{https://gdz.sub.uni-goettingen.de/download/pdf/PPN236005081/LOG_0046.pdf}{\textit{Werken}, Band~IV (1873), S.~446--448}, in modernem Deutsch wiedergegeben. Heinrich Christian Schumacher beschreibt den Basisapparat in seinem \href{https://doi.org/10.3931/e-rara-111723}{Brief an Wilhelm Olbers von 1821}.\par\end{small}

\clearpage
\endgroup
\end{document}